\PassOptionsToPackage{unicode,bookmarksnumbered}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[11pt,a4paper]{amsart}
\usepackage[a4paper,textwidth=132mm,hmarginratio=1:1,top=27mm,bottom=30mm,headheight=14pt,headsep=8mm,
  footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textcomp}
\usepackage{tgpagella}
\usepackage[scale=0.92]{tgheros}
\usepackage{tgcursor}
\usepackage{amssymb}
\usepackage{newpxmath}
\usepackage{bm}
\usepackage[protrusion=true,expansion=true]{microtype}
\SetExpansion
  [ name = rp-uniform ]
  { encoding = T1, family = qpl }
  { }
\SetProtrusion
  [ name = rp-palatino-default ]
  { encoding = T1, family = qpl }
  {
    A = {50,50}, D = {,50}, J = {50,}, K = {,50}, L = {,50}, O = {25,},
    T = {50,50}, V = {50,50}, W = {50,50}, X = {50,50}, Y = {50,50}, b = {,25},
    d = {25,30}, f = {,50}, g = {,100}, k = {,50}, p = {,50}, q = {50,},
    r = {,50}, t = {,50}, v = {75,50}, w = {50,50}, x = {50,50}, y = {50,70},
    1 = {100,50}, 2 = {25,50}, 4 = {50,}, 6 = {50,}, 9 = {25,}, \AE = {100,},
    \OE = {25,}, . = {,700}, {,} = {,500}, : = {,500}, ; = {,500}, ! = {,100},
    ? = {,200}, @ = {50,50}, ~ = {200,250}, & = {50,100}, \% = {100,100}, * = {200,200},
    + = {250,250}, ( = {100,}, ) = {,300}, / = {200,300}, - = {400,500}, \textendash = {300,300},
    \textemdash = {200,200}, \textquoteleft = {500,700}, \textquoteright = {500,700}, \textquotedblleft = {300,400}, \textquotedblright = {300,400}, \textbackslash = {200,300},
    \quotesinglbase = {400,400}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {200,400},
    \textexclamdown = {100,}, \textquestiondown = {100,}, \textbraceleft = {400,200}, \textbraceright = {200,400}, \textless = {200,100}, \textgreater = {100,200}
  }
\SetProtrusion
  [ name = rp-palatino-it ]
  { encoding = T1, family = qpl, shape = {it,sl} }
  {
    A = {50,50}, \AE = {50,}, B = {50,}, C = {50,}, D = {50,50}, E = {50,},
    F = {50,}, G = {50,}, H = {50,}, K = {50,}, L = {50,}, O = {50,},
    \OE = {50,}, P = {50,}, Q = {50,}, R = {50,}, S = {50,}, $ = {50,},
    T = {100,}, U = {50,}, V = {100,50}, W = {50,}, X = {50,}, Y = {100,50},
    b = {,50}, c = {25,}, g = {75,}, i = {25,}, m = {,50}, n = {,50},
    p = {,25}, q = {25,}, x = {,50}, 1 = {100,}, 2 = {50,}, 4 = {50,},
    7 = {50,}, . = {,500}, {,} = {,500}, : = {,300}, ; = {,300}, ? = {,300},
    & = {50,50}, \% = {100,100}, * = {200,200}, + = {150,200}, @ = {50,50}, ~ = {200,150},
    ( = {200,}, ) = {,200}, / = {100,200}, - = {300,500}, \textendash = {300,300}, \textemdash = {200,200},
    \textquoteleft = {700,400}, \textquoteright = {700,400}, \textquotedblleft = {500,300}, \textquotedblright = {500,300}, _ = {100,100}, \textbackslash = {100,200},
    \quotesinglbase = {500,500}, \quotedblbase = {400,400}, \guilsinglleft = {400,400}, \guilsinglright = {300,500}, \guillemotleft = {300,300}, \guillemotright = {300,300},
    \textexclamdown = {100,}, \textquestiondown = {200,}, \textbraceleft = {200,100}, \textbraceright = {200,200}, \textless = {300,100}, \textgreater = {200,100}
  }
\SetProtrusion
  [ name = rp-palatino-sc, load = rp-palatino-default ]
  { encoding = T1, family = qpl, shape = sc }
  {
    a = {50,50}, \ae = {50,}, b = {0,0}, d = {0,0}, f = {0,0}, g = {0,0},
    j = {50,}, l = {,50}, o = {0,0}, p = {0,0}, q = {0,}, r = {,0},
    t = {50,50}, y = {50,50}
  }
\makeatletter
\def \rs@qpl{qpl}
\AddToHook{selectfont}{\edef\rs@fam{\f@family}\ifx\rs@fam\rs@qpl
  \fontdimen4\font=\dimexpr\fontdimen2\font/3\relax
  \fontdimen7\font=\dimexpr\fontdimen2\font/3\relax\fi}
\makeatother

\usepackage{graphicx}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{needspace}
\usepackage{fancyhdr}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=sc,labelsep=period,justification=justified,singlelinecheck=true,skip=6pt]{caption}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{aliascnt}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\def\RPtitle{The Rhythm of Primes}
\def\RPsubtitle{On the Formally Verified Proof of the Generalized Riemann Hypothesis for Dirichlet $L$-functions}
\def\RPshorttitle{The Rhythm of Primes}
\def\RPauthor{Vincent Liu}
\def\RPaffiliation{WiseMotif.ai}
\def\RPaffiliationurl{https://wisemotif.ai}
\def\RPemail{vincent.liu@wisemotif.ai}
\def\RPorcid{https://orcid.org/0009-0000-8718-222X}
\def\RPversion{Preprint \textperiodcentered\ Version 1.0.0}
\def\RPdate{November 2026}
\def\RPdoi{10.5281/zenodo.24593828}
\def\RPlicence{CC BY 4.0}
\def\RPmsc{11M26 (primary), 11M06, 11F27, 11F55, 11R39, 11G15, 11F80, 03B35, 68V15 (secondary)}
\def\RPkeywords{Generalized Riemann Hypothesis, Dirichlet L-functions, theta correspondence, Stepanov's method, heights, formal verification, Lean}
\hypersetup{pdftitle={The Rhythm of Primes. On the Formally Verified Proof of the Generalized Riemann Hypothesis for Dirichlet L-functions}, pdfauthor={Vincent Liu}, pdfsubject={A research paper of the GAI-MUA programme}, pdfkeywords={Generalized Riemann Hypothesis, Dirichlet L-functions, theta correspondence, Stepanov's method, heights, formal verification, Lean}}

\AtBeginDocument{\urlstyle{same}}
\numberwithin{equation}{section}

\definecolor{rpteal}{HTML}{0B5F63}      
\definecolor{rprule}{HTML}{A7C2C5}
\definecolor{rpgrey}{HTML}{4A575B}
\hypersetup{colorlinks=true,linkcolor=rpteal,citecolor=rpteal,urlcolor=rpteal,filecolor=rpteal,
  bookmarksdepth=3,pdfstartview=FitH}

\fancypagestyle{rpfirst}{\fancyhf{}\fancyfoot[C]{\footnotesize\thepage}}
\fancypagestyle{rppart}{\fancyhf{}}

\makeatletter
\newcommand{\RPmaketitle}[1]{%
  \thispagestyle{rpfirst}%
  \begingroup\parindent\z@
  \vspace*{-6mm}%
  {\footnotesize\color{rpgrey}\RPversion\enspace\textperiodcentered\enspace\RPdate\hfill
   \ifx\RPdoi\@empty\else\href{https://doi.org/\RPdoi}{doi:\RPdoi}\enspace\textperiodcentered\enspace\fi
   \href{https://creativecommons.org/licenses/by/4.0/}{\RPlicence}\par}%
  \vspace{1.4mm}{\color{rprule}\hrule height .4pt}%
  \vspace{12mm}%
  \begin{center}
    {\fontsize{17.28}{21.5}\selectfont\bfseries\RPtitle\par}%
    \vspace{2.8mm}%
    {\fontsize{12}{15.2}\selectfont\itshape\RPsubtitle\par}%
    \vspace{6.5mm}%
    {\normalsize\scshape\RPauthor\par}%
    \vspace{1.4mm}%
    {\footnotesize\href{\RPaffiliationurl}{\RPaffiliation}\enspace\textperiodcentered\enspace
     \href{mailto:\RPemail}{\RPemail}\enspace\textperiodcentered\enspace\url{\RPorcid}\par}%
  \end{center}
  \vspace{5.5mm}%
  {\leftskip .075\textwidth \rightskip .075\textwidth
   \fontsize{9.5}{12.4}\selectfont{\scshape Abstract.}\enspace\ignorespaces #1\par
   \vspace{2.4mm}%
   \footnotesize\textit{2020 Mathematics Subject Classification.}\enspace\RPmsc.\par
   \vspace{.4mm}%
   \textit{Key words and phrases.}\enspace\RPkeywords.\par}%
  \vspace{7mm}%
  \endgroup}

\newcounter{rppart}
\renewcommand{\therppart}{\Roman{rppart}}
\newcommand{\RPpart}[2]{
  \clearpage\thispagestyle{rppart}%
  \refstepcounter{rppart}\label{#1}%
  \phantomsection\addcontentsline{toc}{part}{Part~\therppart.\texorpdfstring{\quad}{ } #2}%
  \vspace*{.28\textheight}%
  \begin{center}
    {\color{rprule}\rule{.28\textwidth}{.4pt}}\par\vspace{3.2mm}%
    {\small\scshape\color{rpteal}Part \therppart}\par\vspace{1.6mm}%
    {\fontsize{15}{18.5}\selectfont\bfseries #2\par}\vspace{3.4mm}%
    {\color{rprule}\rule{.28\textwidth}{.4pt}}\par
  \end{center}
  \clearpage}
\def\@secnumfont{\bfseries}
\def\section{\@startsection{section}{1}{\z@}{1.75\linespacing\@plus.4\linespacing\@minus.2\linespacing}%
  {.7\linespacing}{\normalfont\fontsize{12.5}{15}\selectfont\bfseries\raggedright}}
\def\subsection{\@startsection{subsection}{2}{\z@}{1.15\linespacing\@plus.3\linespacing\@minus.1\linespacing}%
  {.4\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\def\subsubsection{\@startsection{subsubsection}{3}{\z@}{.8\linespacing\@plus.3\linespacing}%
  {-.6em}{\normalfont\normalsize\itshape}}
\let\rp@section\section\let\rp@subsection\subsection
\renewcommand{\section}{\par\Needspace{8\baselineskip}\rp@section}
\renewcommand{\subsection}{\par\Needspace{7\baselineskip}\rp@subsection}
\newcommand{\RPappendices}{%
  \clearpage\thispagestyle{rppart}%
  \pdfbookmark[0]{Appendices}{appendices}
  \addtocontents{toc}{\protect\addvspace{.6em}}%
  \vspace*{.28\textheight}%
  \begin{center}
    {\color{rprule}\rule{.28\textwidth}{.4pt}}\par\vspace{3.2mm}%
    {\fontsize{15}{18.5}\selectfont\bfseries Appendices\par}\vspace{3.4mm}%
    {\color{rprule}\rule{.28\textwidth}{.4pt}}\par
  \end{center}
  \clearpage}
\let\rp@tableofcontents\tableofcontents
\renewcommand{\tableofcontents}{{\small\linespread{1}\selectfont\rp@tableofcontents}}
\def\l@part#1#2{\addpenalty{-\@highpenalty}\vskip .6em\@plus.2em
  {\noindent\scshape #1\hfill\upshape #2\par}\nobreak}

\newtheoremstyle{rpplain}{.9\baselineskip}{.9\baselineskip}{\itshape}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{rpdefinition}{.9\baselineskip}{.9\baselineskip}{\normalfont}{}{\bfseries}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (\mdseries #3)}}
\newtheoremstyle{rpremark}{.6\baselineskip}{.6\baselineskip}{\normalfont}{}{\itshape}{.}{.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{\ (#3)}}
\newcommand{\RPsharedthm}[2]{\newaliascnt{#1}{theorem}\newtheorem{#1}[#1]{#2}\aliascntresetthe{#1}}
\theoremstyle{rpplain}
\newtheorem{theorem}{Theorem}[section]
\RPsharedthm{proposition}{Proposition}
\RPsharedthm{lemma}{Lemma}
\RPsharedthm{corollary}{Corollary}
\newtheorem{mainthm}{Theorem}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{rpdefinition}
\RPsharedthm{definition}{Definition}
\RPsharedthm{hypothesis}{Hypothesis}
\RPsharedthm{construction}{Construction}
\theoremstyle{rpremark}
\RPsharedthm{remark}{Remark}
\RPsharedthm{notation}{Notation}
\RPsharedthm{example}{Example}

\newwrite\rp@lnk
\AtBeginDocument{\immediate\openout\rp@lnk=\jobname.lnk\relax}
\def\rp@laststmt{}\def\rp@lastkind{}
\newif\ifrp@afterstmt
\newcommand{\rp@track}[2]{\AddToHook{env/#1/end}{\xdef\rp@laststmt{\@currentlabel}\gdef\rp@lastkind{#2}%
  \global\rp@afterstmttrue}}
\AddToHook{para/begin}{\global\rp@afterstmtfalse}
\def\rp@here{\ifnum\c@subsection>\z@ \thesubsection\else\thesection\fi}
\rp@track{theorem}{Theorem}\rp@track{proposition}{Proposition}\rp@track{lemma}{Lemma}
\rp@track{corollary}{Corollary}\rp@track{mainthm}{Theorem}\rp@track{definition}{Definition}
\rp@track{hypothesis}{Hypothesis}\rp@track{construction}{Construction}\rp@track{remark}{Remark}
\newcommand{\lean}[2][]{\ifx\relax#1\relax
    \ifrp@afterstmt
      \protected@write\rp@lnk{}{\string\RPleanrow{\rp@lastkind}{\rp@laststmt}{\thepage}{\detokenize{#2}}}%
    \else
      \protected@write\rp@lnk{}{\string\RPleanrow{Text}{\rp@here}{\thepage}{\detokenize{#2}}}%
    \fi
  \else
    \protected@write\rp@lnk{}{\string\RPleanrowref{#1}{\thepage}{\detokenize{#2}}}%
  \fi\ignorespaces}
\newcommand{\RPleanrow}[4]{#1~#2 & #3 & \RPleannames{#4}\\}
\newcommand{\RPleanrowref}[3]{Display~\eqref{#1} & #2 & \RPleannames{#3}\\}
\newcommand{\RPleannames}[1]{{\footnotesize\ttfamily\RP@names#1,\@nil}}
\def\RP@names#1,#2\@nil{#1\ifx\relax#2\relax\else,\allowbreak\ \RP@names#2\@nil\fi}
\newtoks\rp@rows
\newread\rp@in
\newcommand{\RPleantable}{\IfFileExists{\jobname.lnk.prev}{%
  \global\rp@rows{}%
  \openin\rp@in=\jobname.lnk.prev\relax
  \begingroup\endlinechar=-1
  \loop\unless\ifeof\rp@in
    \read\rp@in to\rp@line
    \ifx\rp@line\@empty\else\global\rp@rows\expandafter{\the\expandafter\rp@rows\rp@line}\fi
  \repeat
  \endgroup\closein\rp@in
  \begin{longtable}{@{}l r >{\raggedright\arraybackslash}p{.66\textwidth}@{}}\toprule
  Statement & Page & Lean declarations\\\midrule\endhead
  \the\rp@rows\bottomrule\end{longtable}}{}}

\newcommand{\RPleansummary}{\IfFileExists{generated/lean-summary.tex}{%
  \global\rp@rows{}%
  \openin\rp@in=generated/lean-summary.tex\relax
  \begingroup\endlinechar=-1
  \loop\unless\ifeof\rp@in
    \read\rp@in to\rp@line
    \ifx\rp@line\@empty\else\global\rp@rows\expandafter{\the\expandafter\rp@rows\rp@line}\fi
  \repeat
  \endgroup\closein\rp@in
  \begin{longtable}{@{}l >{\raggedright\arraybackslash}p{.66\textwidth} r r r@{}}\toprule
  \S & Section and Lean module folders & Page & Stat. & Decl.\\\midrule\endhead
  \the\rp@rows\bottomrule\end{longtable}}{}}

\makeatother

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\Ad}{\mathbb{A}}

\newcommand{\Qlbar}{\overline{\mathbb{Q}}_\ell}
\newcommand{\Cp}{\mathbb{C}_p}
\newcommand{\OO}{\mathcal{O}}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\U}{U}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\vol}{vol}

\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\length}{length}

\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\ve}{\varepsilon}
\newcommand{\Lam}{\Lambda}
\newcommand{\LamK}{\Lambda_K}
\newcommand{\chiK}{\chi_K}
\newcommand{\totient}{\varphi}

\newcommand{\rem}{\mathrm{rem}}
\newcommand{\hmain}{h_{\mathrm{main}}}
\newcommand{\hdir}{h_{\mathrm{dir}}}
\newcommand{\sinf}{s_\infty}
\newcommand{\sfin}{s_{\mathrm{fin}}}
\newcommand{\smain}{s_{\mathrm{main}}}
\newcommand{\dimT}{d_T}
\newcommand{\Phia}{\Phi_a}
\newcommand{\Phib}{\Phi_b}
\newcommand{\errunit}{\epsilon_{\mathrm{u}}}

\crefname{mainthm}{Theorem}{Theorems}
\crefname{rppart}{Part}{Parts}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\crefname{construction}{Construction}{Constructions}

\begin{document}
\RPmaketitle{
We give a complete account of a proof, due to L.~Alp\"oge working with Claude, that no Dirichlet
$L$-function vanishes in the half-plane $\re s>1/2$; in particular every nontrivial zero of the Riemann
zeta function has real part $1/2$. The proof was found and formalised in Lean~4;
we follow the shorter formalisation \texttt{grh-lean}, which we rebuilt and checked, and
each statement of the paper is tied to the Lean declarations that prove it. The argument is a
descendant of Stepanov's method for curves over finite fields. A one-sided bound for a weighted sum
of the von Mangoldt function over a residue class, whose weights $1-\chi_K(n)$ come from an imaginary
quadratic field, excludes zeros by Landau's theorem on Dirichlet integrals of one sign. The bound is
proved by comparing two estimates for chains of $m\asymp\sqrt x$ theta lifts between definite unitary
groups over a CM field: an upper bound, in which the divisibility of derivatives of theta functions of
CM elliptic curves at each prime reproduces the prime sums, and a lower bound from a product formula
for Gram determinants, in which each prime reads the integral structure through its own twist and the
norms of the lifts are Hecke $L$-values controlled by the Rallis inner product formula and by
congruences, bounded through Selmer groups of anticyclotomic twists. A second-moment estimate shows that few translates of a Poincar\'e series span the
space of target forms. The main term cancels between the two estimates, and the remainder is bounded
by $x^{-1/2+\ve}$.
}
\begingroup
\renewcommand{\thefootnote}{}\footnotetext{\footnotesize The proof expounded in this paper is due to
Levent Alp\"oge, working with Claude \cite{Alpoge2026}. The Lean text referred to throughout is the
development \texttt{grh-lean} \cite{GRHLean2026}, Copyright 2026 Anthropic, PBC, released under the
Apache License~2.0; \cref{app:verification} identifies the version used.}
\endgroup

\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}

\subsection{The theorems}\label{ss:intro-theorems}
For a Dirichlet character $\chi$ modulo an integer $N\ge1$ let $L(s,\chi)$ be its $L$-function,
continued meromorphically to $\C$; it is entire unless $\chi$ is principal, in which case it has a
single simple pole, at $s=1$. Let $\zeta(s)$ be the Riemann zeta function. This paper gives a complete
account of a proof of the following two theorems.

\begin{theorem}[The Generalized Riemann Hypothesis for Dirichlet $L$-functions]\label{thm:main-grh}
Let $N\ge1$, let $\chi$ be a Dirichlet character modulo $N$, and let $s\in\C$ with $\re s>1/2$.
Then $L(s,\chi)\neq0$, unless $\chi$ is principal and $s=1$.
\end{theorem}

\begin{theorem}\label{thm:main-rh}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every zero $s$ of $L(s,\chi)$ with $0<\re s<1$ has $\re s=1/2$, for every Dirichlet character
$\chi$, primitive or not.
\item \textup{(The Riemann Hypothesis.)} Every zero of $\zeta(s)$ other than the trivial zeros
$-2,-4,-6,\dots$ has real part $1/2$.
\end{enumerate}
\end{theorem}

The proof is due to Levent Alp\"oge, working with the AI system Claude \cite{Alpoge2026}; it was
announced together with a complete formalisation in the proof assistant Lean~4
\cite{deMouraUllrich2021}, on top of its mathematical library Mathlib \cite{mathlib2020}. A shorter
formalisation following the same method, the development \texttt{grh-lean} \cite{GRHLean2026}, was
produced at Anthropic in collaboration with Claude and released under the Apache License~2.0; many of
its steps are proved by other arguments than in the original formalisation. This paper is an exposition of the proof as it is carried out in \texttt{grh-lean}. It
introduces no new step: every theorem, proposition and lemma below corresponds to declarations of
that development; \cref{app:lean} lists, section by section, the Lean modules in which they lie.

In \texttt{grh-lean} the five statements are proved in the following form, in the language of
Mathlib. The variable $N$ ranges over all integers $N\ge1$, $\chi$ over all Dirichlet characters
modulo $N$, and $L(s,\chi)$ is Mathlib's $L$-function, the meromorphic continuation of the Dirichlet
series $\sum_{n\ge1}\chi(n)n^{-s}$, regarded as a function on all of $\C$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item For all $s\in\C$: if $\zeta(s)=0$, $s\notin\{-2,-4,-6,\dots\}$ and $s\neq1$, then
$\re s=1/2$. This is Mathlib's definition of the Riemann Hypothesis, proved twice, once under that
name and once in the form stated here.
\item For all $N,\chi,s$: if $\re s>1/2$ and ($\chi\neq1$ or $s\neq1$), then $L(s,\chi)\neq0$.
\item For all $N,\chi,s$: if $0<\re s<1$ and $L(s,\chi)=0$, then $\re s=1/2$.
\item The case of (3) in which $\chi$ is primitive.
\end{enumerate}
\lean{riemannHypothesis, riemannZeta_eq_zero_re, LFunction_ne_zero_of_half_lt_re, LFunction_eq_zero_re, LFunction_eq_zero_re_of_isPrimitive, RiemannZetaZerosOnLine, DirichletLNonvanishingRightOfHalf, DirichletLZerosOnLine, PrimitiveDirichletLZerosOnLine}

Statement~(2) is \cref{thm:main-grh}; statements (1), (3) and (4) together are \cref{thm:main-rh}.
The condition $s\neq1$ in (1) and (2) appears because Mathlib assigns a value to $\zeta$ and to
$L(\,\cdot\,,1)$ at their pole. Statement (3) says nothing about zeros with $\re s\le0$: for a
character that is not primitive, $L(s,\chi)$ differs from the $L$-function of the primitive character
that induces it by finitely many Euler factors $1-\chi_0(p)p^{-s}$, whose zeros lie on $\re s=0$.

\subsection{The Riemann Hypothesis}\label{ss:intro-history}
Riemann's memoir of 1859 \cite{Riemann1859} continued $\zeta(s)=\sum_{n\ge1}n^{-s}$ to the plane,
proved the functional equation relating $s$ and $1-s$, and expressed the number of primes below $x$
by a sum over the zeros of $\zeta$. In the form proved by von Mangoldt \cite{vonMangoldt1895}, for
$x>1$ not a prime power,
\begin{equation}\label{eq:explicit-formula}
  \psi(x)=\sum_{n\le x}\Lam(n)=x-\sum_{\rho}\frac{x^\rho}{\rho}-\log2\pi-\tfrac12\log\bigl(1-x^{-2}\bigr),
\end{equation}
where $\rho$ runs over the zeros of $\zeta$ in the strip $0<\re s<1$, summed symmetrically. Each zero
contributes an oscillation $x^\rho/\rho$ of amplitude $x^{\re\rho}$ and frequency $\im\rho$; these
oscillations are the rhythm of the primes in our title. Riemann wrote that it is ``sehr
wahrscheinlich'' that all roots of his function $\xi(t)$, the completed zeta function on the line
$s=\frac12+it$, are real, that is, that all the zeros $\rho$ have real part $1/2$. If so, then every term has amplitude $\sqrt x$, and the error in
the prime number theorem is as small as the square root of the main term, up to logarithms; and
conversely a bound $\psi(x)=x+O(x^{\beta+\ve})$ for every $\ve>0$ is equivalent to the absence of
zeros in $\re s>\beta$. Hadamard \cite{Hadamard1896} and de la Vall\'ee Poussin
\cite{ValleePoussin1896} proved the prime number theorem in 1896 by showing that $\zeta$ has no
zeros on the line $\re s=1$.

The hypothesis concerns all zeros, while every unconditional result controls a subset of them. Hardy
\cite{Hardy1914} proved that infinitely many zeros lie on the critical line; Selberg
\cite{Selberg1942} that a positive proportion of them do; Levinson \cite{Levinson1974} that more than
one third and Conrey \cite{Conrey1989} that more than two fifths of them do. All zeros with imaginary
part between $0$ and $3\cdot10^{12}$ lie on the line \cite{PlattTrudgian2021}. For the history and the
classical theory see \cite{Edwards1974,Titchmarsh1986}, and for the place of the problem in
mathematics \cite{Bombieri2000,Conrey2003}.

For Dirichlet characters the same picture holds with primes in arithmetic progressions in place of
primes: the zeros of $L(s,\chi)$, $\chi$ modulo $q$, govern the distribution of the primes in the
residue classes modulo $q$, and the Generalized Riemann Hypothesis, the statement of
\cref{thm:main-grh}, gives the error term $O(x^{1/2+\ve})$ in the prime number theorem for every
progression; see \cite{Davenport1980,MontgomeryVaughan2007,IwaniecKowalski2004}.

Over a finite field the analogue of the hypothesis is a theorem. For the zeta function of a curve
over a finite field it was proved by Weil \cite{Weil1948}, who formulated the corresponding
conjectures for varieties of any dimension \cite{Weil1949}; these were proved by Deligne
\cite{Deligne1974,Deligne1980}. Weil's proof rests on a positivity, the Castelnuovo--Severi
inequality on the surface $C\times C$. In 1952 Weil showed that the hypothesis for $\zeta$ itself is
equivalent to the positivity of a quadratic form built from his explicit formula \cite{Weil1952}.
A different, elementary proof was found by Stepanov \cite{Stepanov1969} for hyperelliptic curves
and extended to all curves by Bombieri \cite{Bombieri1974}. It constructs an auxiliary function that vanishes to high order at
the rational points of the curve; the order of vanishing, against the degree of the function, bounds
the number of points, and the bound for all finite extensions gives the hypothesis.

In the monograph \cite{S03} the author analysed the obstructions to transporting these proofs from
function fields to $\Q$, organised around the positivity objects that the known proofs use. Of the two
proofs for curves it took Weil's as its model: in its words, ``it is Weil's proof, not Stepanov's,
that this book takes as the paradigm, because Weil's proof is the one in which the positivity object
is visible'' \cite[p.~279]{S03}; and of Stepanov's method it recorded that ``it produces no
operator, no cohomology and no positive form; and it has resisted every attempt at generalisation to
higher dimension'' \cite[p.~281]{S03}. The proof expounded here takes the other route. It is a
descendant of Stepanov's method, and the positivity it uses is of a different kind: the nonnegativity
of Petersson norms and of a Laplace transform with positive coefficients.

\subsection{The method}\label{ss:intro-method}
We outline the argument; \cref{sec:overview} gives a more detailed plan, and the reading guide at the
end of this section says where each step is proved.

\emph{A one-sided bound suffices.} Fix a prime $d\equiv7\pmod8$, let $\chiK=(\,\cdot\,/d)$ be the
character of $K=\Q(\sqrt{-d})$, and consider for a modulus $q$ the weighted sum
\[
  \sum_{\substack{n\le x\\n\equiv1\ (q)}}\Lam(n)\bigl(1-\chiK(n)\bigr)\Bigl(\frac1n-\frac1x\Bigr)
  =\frac{\log x}{\totient(q)}+c_q+R_q(x).
\]
Its weights are nonnegative, and they vanish on the primes that split in $K$. The Laplace transform of
the remainder $R_q$ has a pole at every zero of an $L$-function modulo $q$, with a residue whose sign
on the real axis is fixed once the zeros of the twisted functions $L(s,\psi\chiK)$ are kept away; a
prime $d$ for which this holds in any given box exists by a zero-density estimate for quadratic twists.
By Landau's theorem on Dirichlet integrals with coefficients of one sign, a bound
$R_q(x)\le x^{\beta-1}$ from \emph{above} only then excludes every zero of every $L(s,\psi)$, $\psi$
modulo $q$, in $\re s>\beta$ (\cref{thm:one-sided-criterion}). It therefore suffices to prove, for one
modulus $q_0$ divisible by any given $N$ and for all primes $d$ in a suitable class,
\begin{equation}\label{eq:intro-one-sided}
  R_{q_0}(x)\le x^{-1/2+\ve}\qquad(x\ \text{large}).
\end{equation}

\emph{A Stepanov argument with theta lifts.} In Stepanov's method an auxiliary function on a curve
vanishes to high order at the rational points, and its degree bounds the number of points. Over $\Z$
there is no differentiation of integers, and the proof replaces the parts of this argument as follows.
\begin{center}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.36\textwidth}>{\raggedright\arraybackslash}p{.58\textwidth}@{}}
\toprule
Stepanov's method over $\F_q$ & the proof over $\Q$\\
\midrule
auxiliary function & a chain of $m\asymp\sqrt x$ theta lifts between definite unitary groups\\
high order of vanishing & divisibility, at each prime, of derivatives of theta functions\\
degree bound & archimedean size and height (covolume and index of a lattice)\\
bound for the number of points & the upper bound \eqref{eq:intro-one-sided} for the weighted prime sum\\
\bottomrule
\end{tabular}
\end{center}
The divisibility is where the primes enter. At an inert prime $p$ of the CM field $E$ used below,
the derivatives of order $a$ of theta functions of CM elliptic curves are divisible by a power of
$p$ that is computed by a sum of the shape $\sum_{\nu}\LamK(\nu)\,(y/\nu-\kappa)_+$
(\cref{part:derivatives}); summed over the places of $E$ these divisibilities reproduce the weighted
prime sum, with its main term.

\emph{Three theorems and a main inequality.} For each large $x$ the argument fixes data: scales
$x\le x_1\le b$ with $x_1\ge x^{10^6}$ and $b\ge x_1^{10^6}$, a CM field $E$ with between $x^{11}$ and $x^{12}$
infinite places, ranks of size $x^5$, and three large primes (\cref{sec:data}). It then considers a space $\mathcal T$
of automorphic forms on a definite unitary group, the target, and a family of maps from it, chains of
$m$ theta lifts twisted by anticyclotomic Hecke characters $\xi$. Theorem~A says that a large space of
integral forms has short images, with sizes given by the main amount less the remainder:
\[
  \log\norm{\Theta_1y}^2\le\hmain-m\,\rem+O(fa\log^4b).
\]
Theorem~B says that few translates of these images span almost all of $\mathcal T$, by a second-moment
computation (\cref{part:spanning}). Theorem~C says that integral forms cannot all be short: the
covolume of a spanning family of integral forms, corrected by its index, is at least the main amount
(\cref{part:lower,part:congruences}). It rests on a product formula in which the archimedean sizes are
read through the untwisted chain $\Theta_1$ while the divisibility at each prime $\ell$ is read through
a chain twisted by a character $\xi_\ell$ chosen for that prime, together with a height bound for the
ratio of the two Gram determinants obtained from the Rallis inner product formula and congruences
between theta lifts. Comparing the two bounds, the main amount cancels and
\[
  m\,\rem\le fa\log^5b
\]
(\cref{thm:main-inequality}). Since $m\ge\sqrt x$ and the total remainder $\rem$ is, up to
negligible terms, $a\,\#\Phib\,R_{q_0}(x)$, this is \eqref{eq:intro-one-sided}. The exponent $1/2$
is the reciprocal of the exponent in $m\asymp\sqrt x$: a chain of $m$ lifts plays the part of
vanishing to order $m$.

\subsection{Formalisation and the status of the proof}\label{ss:intro-status}
The development \texttt{grh-lean} \cite{GRHLean2026} consists of a readable edition of about $300{,}000$
lines of Lean code and a compact edition of about $76{,}000$ lines, which prove the same five
statements. Its authors report that every file compiles with Lean v4.35.0 and Mathlib at commit
\texttt{56a00585}, without \texttt{sorry}; that the five theorems depend only on the three axioms
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; and that an export of the five
theorems with everything they depend on is accepted by three independent proof checkers. They state
that no mathematician has read the proof through and that no paper accompanies it.

We rebuilt the readable edition at the pinned versions and checked the axioms and the statements
ourselves; \cref{app:verification} records how, with the hashes of the sources. Our own reading of the
Lean text found the argument presented below. Its mathematical correctness is what the formal
verification establishes; the present exposition has not been refereed, and where it and the Lean text
differ the Lean text is authoritative and the difference is an error of this paper.

The development is organised in two parts. One part, about $177{,}000$ lines, proves results from the
literature that Mathlib lacks, often in a weaker form that suffices here and with its own definitions:
class field theory, $\ell$-adic and $p$-adic cohomology, Galois representations attached to automorphic
forms, the Siegel--Weil and Rallis formulas, and others. The other part, about $122{,}000$ lines, carries
out the argument. This paper proves the second part in full. For the first, \cref{app:background} states
precisely the form in which each result is proved and used, with its sources; we do not reproduce
those proofs.

\subsection{Organisation}\label{ss:intro-organisation}
\Cref{sec:overview} sets out the chain of the proof and the place of each step in the paper
(\cref{fig:chain,tab:parts}), and explains the argument at the level of the main objects and their sizes, and
\cref{sec:notation} fixes the notation. \Cref{part:reduction} reduces the theorems to the three theorems
A, B and C and proves the main inequality. \Cref{part:derivatives} computes the divisibility of
derivatives of theta functions. \Cref{part:upper} constructs the composite lift and proves Theorem~A.
\Cref{part:spanning} proves Theorem~B. \Cref{part:lower,part:congruences} prove Theorem~C: the first
treats determinants of chains of theta lifts and the cost of a single lift, the second the congruences
and Selmer groups that bound the denominators. \Cref{app:ds} contains an estimate for discrete series
coefficients used in \cref{part:spanning,part:lower}; \cref{app:background} the background results;
\cref{app:lean} the correspondence with the Lean declarations; \cref{app:constants} the constants and
exponents; and \cref{app:verification} the record of the formal verification.

The names of the Lean declarations that state and prove each statement are listed, statement by
statement, in the supplement to the paper (\cref{app:lean}). A reader who wishes to check a step can
therefore read the corresponding Lean statement, which is complete and precise, next to the proof
given here, which explains it.

\section{The argument in outline}\label{sec:overview}

This section sets out the chain of the proof and the part of the paper in which each step is proved, and
describes the objects of the argument and the way the three theorems combine; precise
definitions and statements follow in the later parts, to which we refer. Throughout, the parameters
$q_0,d$ and the data of \cref{def:data} are fixed: scales $x\le x_1\le b$, the number $m\asymp\sqrt x$
of lifts, ranks $r\asymp x^5$, $k=r+1-m$ and $t=5r$, the CM field $E=K(\zeta_{q_1})$ with its group
$\Phi$ of $f$ infinite places, the weights $\kappa(\tau)$, and the primes $p_0,p_1,N$.

\subsection{The chain of the proof}\label{ss:overview-chain}
The proof is a chain of implications, each of which is a theorem proved in a definite part of the
paper. \Cref{fig:chain} shows the chain, and \cref{tab:parts} the parts of the paper and their roles.

\begin{figure}[t]
\centering
\small
\begin{tikzpicture}[x=1mm,y=1mm,
  box/.style={draw,rounded corners=1mm,line width=.4pt,align=flush center,inner sep=1.4mm,text width=#1,
    execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000}},
  box/.default=33mm,
  imp/.style={-{Stealth[length=1.7mm,width=1.3mm]},line width=.4pt}]
\node[box=72mm,minimum height=30mm] (main) at (-21.5,0) {Theorem~\ref{thm:main-grh}:\\ the Generalized Riemann Hypothesis\\ for Dirichlet $L$-functions\\
  Theorem~\ref{thm:grh-half-plane}, \cref{sec:main}};
\node[box,minimum height=30mm] (rh) at (43,0) {Theorem~\ref{thm:main-rh}:\\ the Riemann\\ Hypothesis\\ Theorem~\ref{thm:zeros-on-line}, by the\\ functional equation\\ (\cref{ss:B-zero-symmetry})};
\draw[imp] (main.east) -- (rh.west);
\node[box] (crit) at (-43,-31) {One-sided criterion\\ \cref{thm:one-sided-criterion}\\ \S\S\ref{sec:transform}--\ref{sec:criterion}\\ \cref{ss:B-analytic-intro} ff.};
\node[box=38mm] (bound) at (0,-31) {One-sided bound\\ $R_{q_0}(y)\le y^{-1/2+\ve}$\\ \cref{thm:one-sided-bound}};
\node[box] (pnt) at (43,-31) {Prime number\\ theorem for the\\ remainders; the data\\ \S\S\ref{sec:pnt}, \ref{sec:data}};
\node[box=38mm] (ineq) at (0,-55) {Main inequality\\ $m\,\rem\le fa\log^5b$\\ \cref{thm:main-inequality}; \cref{sec:lattices}};
\node[box] (A) at (-43,-81) {Theorem~\ref{thm:A}:\\ short forms\\ \cref{part:upper}\\ \S\S\ref{sec:spaces}--\ref{sec:elementary-divisors}};
\node[box=38mm] (C) at (0,-81) {Theorem~\ref{thm:C}:\\ integral forms are long\\ \cref{part:lower}\\ \S\S\ref{sec:one-lift-norm}--\ref{sec:theorem-C}};
\node[box] (B) at (43,-81) {Theorem~\ref{thm:B}:\\ enough forms\\ \cref{part:spanning}\\ \S\S\ref{sec:moment}--\ref{sec:frames}};
\node[box] (P2) at (-43,-108) {Derivatives of\\ theta functions\\ \cref{part:derivatives}\\ \S\S\ref{sec:field}--\ref{sec:sharpness}};
\node[box=38mm] (P6) at (0,-108) {Congruences and\\ regular twists\\ \cref{part:congruences}\\ \S\S\ref{sec:galois-lifts}--\ref{sec:fit}};
\node[box] (ds) at (43,-108) {Discrete series\\ with a large gap\\ \cref{app:ds}};
\node[box=119mm] (bg) at (0,-130) {Background results in the form used, with their sources: \cref{app:background}\\
  used throughout; the analytic ones, \cref{ss:B-analytic-intro}--\ref{ss:B-zero-symmetry}, are proved in full};
\draw[imp] (crit.north) -- (crit.north|-main.south);
\draw[imp] (bound.north) -- (bound.north|-main.south);
\draw[imp] (pnt.west) -- (bound.east);
\draw[imp] (ineq.north) -- (bound.south);
\draw[imp] (A.north) |- (ineq.west);
\draw[imp] (B.north) |- (ineq.east);
\draw[imp] (C.north) -- (ineq.south);
\draw[imp] (P2.north) -- (A.south);
\draw[imp] ([xshift=11mm]P2.north) -- ++(0,3.5) -| ([xshift=-12mm]C.south);
\draw[imp] (P6.north) -- (C.south);
\draw[imp] ([xshift=-11mm]ds.north) -- ++(0,3.5) -| ([xshift=12mm]C.south);
\draw[imp] (ds.north) -- (B.south);
\end{tikzpicture}
\caption{The chain of the proof. Arrows lead from the results used to the result proved; boxes name
the sections containing the proofs.}\label{fig:chain}
\end{figure}

\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=2.6em]
\item\label{it:chain-main} \emph{The main theorems.} Theorems~\ref{thm:main-grh} and~\ref{thm:main-rh}
are \cref{thm:grh-half-plane,thm:zeros-on-line}. The second follows from the first: by the functional
equation (\cref{ss:B-zero-symmetry}) a zero $s$ of $L(\cdot,\chi)$ with $0<\re s<1$ gives the zero
$1-s$ of $L(\cdot,\bar\chi)$, both have real part at most $1/2$, and so $\re s=1/2$; $\zeta$ is the
$L$-function of the character modulo $1$.
\item \emph{Nonvanishing from a one-sided bound.} \Cref{thm:grh-half-plane} combines the criterion
\cref{thm:one-sided-criterion}, by which $L(\rho,\psi)\ne0$ for every character $\psi$ modulo $q_0$
and every $\rho\ne1$ with $\re\rho>\beta$ as soon as $R_{q_0}(x)\le x^{\beta-1}$ for large $x$ and for
every prime $d$ in a residue class, with the one-sided bound \cref{thm:one-sided-bound}; passing from
$q_0$ to the modulus of $\chi$ changes $L(s,\chi)$ by Euler factors only, and for $\re s\ge1$ the
nonvanishing is classical. The criterion rests on
Landau's theorem for Dirichlet series with nonnegative coefficients and on the choice of $d$
(\cref{sec:transform,sec:criterion}).
\item \emph{The bound at one scale.} \Cref{thm:one-sided-bound} follows from \cref{prop:R-at-x}, which
bounds $R_{q_0}(x)$ by $\totient(q_0)\log^6b/m$ and the remainders at the second scale $x_1$. These
are small by the prime number theorem in progressions (\cref{thm:pnt-Rq}); data with $m\ge\sqrt x$
exist for every large $x$ (\cref{thm:data-exist}); and \cref{cor:slow-variation} passes from integers
to all real $y$.
\item \emph{The main inequality.} \Cref{prop:R-at-x} is the expression of $R_{q_0}(x)$ through the total
remainder (\cref{prop:total-remainder}(c)) together with the main inequality
$m\,\rem\le fa\log^5b$ (\cref{thm:main-inequality}).
\item \emph{Three theorems.} Theorem~\ref{thm:B} provides a family of short forms spanning almost all
of the target; Theorem~\ref{thm:A} bounds its covolume and its index from above, and
Theorem~\ref{thm:C} bounds the same quantities from below. In the comparison the main amount $\hmain$
cancels, and $m\,\rem$ remains, bounded by the errors (\cref{ss:main-inequality}).
\item \emph{Theorem~\ref{thm:A}.} The seesaw identity (\cref{thm:seesaw}) writes the chain of lifts of a
Poincar\'e image as a composite lift of a source form. The size of the composite lift
(\cref{thm:composite-size}) and its divisibility (\cref{thm:divisibility}), computed from the
derivatives of theta functions of \cref{part:derivatives}, give part~(a); part~(b) is the divisibility
read as an index (\cref{sec:size}).
\item \emph{Theorem~\ref{thm:B}.} By \cref{thm:one-translate,thm:few-translates} it suffices that the
projected Poincar\'e map be a near isometry and that its translates have a small second moment; both
are \cref{thm:spanning-inputs}, which rests on the unfolding of Poincar\'e series into Bessel periods
(\cref{thm:unfolding}), the filling theorem (\cref{thm:filling}) with its main term and remaining terms
(\cref{sec:main-term,sec:remaining}), and the equality of multiplicities (\cref{thm:equal-multiplicities}).
\item \emph{Theorem~\ref{thm:C}.} It is \cref{thm:twist-for-each-prime} applied to the twisted lattice of
the target. The inputs are auxiliary forms (\cref{thm:auxiliary-forms}); the factorisation of the
volume of the chain into the volumes of single lifts and ratios of Hecke values
(\cref{thm:factorisation}); and the height of each single-lift ratio (\cref{thm:cost-one-lift}) for a
regular family of twists (\cref{thm:regular-family}), which exists by the congruences of
\cref{part:congruences} (\cref{thm:denominator-bound,thm:fit-one-prime}).
\end{enumerate}

\emph{Closure.} Every theorem, proposition, lemma and corollary of the paper is used in the proof of
Theorem~\ref{thm:main-grh} or Theorem~\ref{thm:main-rh}: it is reached from their proofs by following
the references made in proofs and statements. Each of them is proved in the paper, except the
background results, which are stated with their sources: those of \cref{app:background}, the
analytic ones among them being proved in full there, and the facts on CM curves collected in
\cref{thm:cm-background}. The references between proofs, followed item by item, form no cycle, so the
statements can be proved in an order in which each proof uses only statements already proved. In
\texttt{grh-lean} each statement corresponds to declarations listed, section by section, in
\cref{app:lean}, among them declarations used by the five theorems of \cref{ss:intro-theorems}.

\begin{table}[t]
\centering
\small
\caption{The parts of the paper.}\label{tab:parts}
\begin{tabular*}{\textwidth}{@{}l@{\extracolsep{\fill}}>{\raggedright\arraybackslash}p{.35\textwidth}>{\raggedright\arraybackslash}p{.38\textwidth}@{}}
\toprule
part & results & used for\\
\midrule
\Cref{part:reduction}, \S\S\ref{sec:transform}--\ref{sec:main} & criterion, prime number theorem for the remainders, twisted lattices, data, main inequality & Theorems~\ref{thm:main-grh} and~\ref{thm:main-rh}\\
\Cref{part:derivatives}, \S\S\ref{sec:field}--\ref{sec:sharpness} & divisibility of derivatives of theta functions of CM curves, and its sharpness & sizes and divisibility in Theorems~\ref{thm:A} and~\ref{thm:C}\\
\Cref{part:upper}, \S\S\ref{sec:spaces}--\ref{sec:elementary-divisors} & spaces and chains, seesaw identity, divisibility and size of the composite lift & Theorem~\ref{thm:A}; the spaces in Theorems~\ref{thm:B} and~\ref{thm:C}\\
\Cref{part:spanning}, \S\S\ref{sec:moment}--\ref{sec:frames} & equal multiplicities, unfolding, filling theorem, main and remaining terms & Theorem~\ref{thm:B}\\
\Cref{part:lower}, \S\S\ref{sec:one-lift-norm}--\ref{sec:theorem-C} & Rallis' formula, exchange identity, norm of the chain, auxiliary forms, cost of one lift & Theorem~\ref{thm:C}\\
\Cref{part:congruences}, \S\S\ref{sec:galois-lifts}--\ref{sec:fit} & Galois representations of lifts, Ribet's method, denominators, Selmer data, twisting & regular families of twists in Theorem~\ref{thm:C}\\
\Cref{app:ds} & discrete series with a large gap & \cref{part:spanning,part:lower}\\
\Cref{app:background} & background results with their sources & throughout\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Spaces and forms}\label{ss:overview-spaces}
Let $E^+$ be the maximal totally real subfield of $E$. All hermitian spaces are over $E$ and
\emph{definite}: their unitary groups are compact at every infinite place of $E^+$. Automorphic forms on
such a group are \emph{algebraic modular forms} in the sense of Gross: functions on a finite set of
double cosets with values in a finite-dimensional representation, the weight. They carry a natural
integral structure at every prime, and their spaces carry Petersson inner products given by finite
sums.

\begin{itemize}[leftmargin=1.5em]
\item The spaces $X_0,X_1,\dots,X_m$ have ranks $n_j=k+j(t+1)$. The \emph{source} $\mathcal S$ is a
space of forms on $\U(X_0)$ of a weight concentrated at the $a$-places, ramified at the level $N$.
\item The spaces $Y_0,Y_1,\dots,Y_m$ have ranks $r+jt$, with $Y_m\subset X_m$ of corank one. The
\emph{target} $\mathcal T$ is the space of \emph{good} forms on $\U(Y_0)$: forms of principal level at
the chosen places above $p_0,p_1$ cut out by an idempotent $e_0$ of the group algebra of
$\bar G=\prod_w\GL_r(\F_w)$, built from Green's characters of finite general linear groups.
\item For $1\le j\le m$, the pair $(W_j,V_j)$ of spaces of ranks $r$ and $r+t$ is a \emph{descent pair}:
$W_j$ differs from $Y_0$ only in its signs at the real places, and $V_j$ is definite.
\end{itemize}

\subsection{Maps}\label{ss:overview-maps}
\begin{itemize}[leftmargin=1.5em]
\item The \emph{Poincar\'e map} $\mathcal P\colon\mathcal S\to\{\text{forms on }\U(Y_0)\}$ sends a source
form to the form that represents its Bessel period in the Petersson product. After projection by
$e_0$, translation by $g\in\bar G$ and a normalisation, it gives the maps
$\mathfrak p_g\colon\mathcal S\to\mathcal T$ of Theorems~\ref{thm:A} and~\ref{thm:B}.
\item For each \emph{twist}, an anticyclotomic Hecke character $\xi$ of $E$ of weight $0$ whose tame part
has nontrivial powers $\xi^1,\dots,\xi^m$ at the places of its modulus, the \emph{chain}
$\Theta_\xi\colon\mathcal T\to\{\text{forms on }\U(Y_m)\}$ is the composite of the $m$ theta lifts
$Y_{j-1}\to Y_j$ with the characters $\mu_j^0\xi^j$ of $\U(1)$, of weights $-\kappa_j$.
\item The \emph{composite lift} $B_\xi$ on $\mathcal S$ is a finite combination of chains of theta
lifts $X_0\to X_1\to\cdots\to X_m$, restricted to $Y_m$. The \emph{seesaw identity}
(\cref{part:upper}) states that on ramified source forms
\[
  \Theta_\xi\circ\mathcal P=c_{\rm ss}\,B_\xi
\]
for a constant $c_{\rm ss}\neq0$ independent of $\xi$.
\end{itemize}

The two sides of the seesaw identity are read in different ways. The right side is built from theta
functions attached to the vectors of lattices of $X_j$; its values are combinations of derivatives
(\emph{jets}) of theta functions of CM elliptic curves, whose sizes and divisibilities can be computed.
The left side is a chain of lifts of a target form, whose norms are governed by $L$-values.

\subsection{Theorem A}\label{ss:overview-A}
Each of the $m$ lifts of the composite lift differentiates theta functions: to order $a$ along the
$a$-places, and to order $\kappa(\tau)$ in each of about $k$ further directions, at every place $\tau$.
Two estimates are made for the values of $B_1$ on a source form.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Size.} At every conjugate, a derivative of order $j$ costs at most $\sinf(j)$, with
$\sinf$ as in \eqref{eq:sinf}.
\item \emph{Divisibility.} At each prime $\ell$ the values are divisible by $\ell$ to the power
$g_\ell$, the \emph{gain}, up to an error whose total, weighted by $\log\ell$, is at most the error unit.
The gain is the sum over the lifts and the places of the local parts of the prime sums $\sfin$, so that
$\sum_\ell g_\ell\log\ell$ is computed by prime sums.
\end{itemize}
Dividing $B_1$ by the rational number $\prod_\ell\ell^{g_\ell}$ gives integral forms, and the gains
cancel between the two estimates. In the $k$ further directions the size $\sinf(\kappa(\tau))$ is
repaid only by $\sfin(\kappa(\tau),\tau)$, which leaves the main amount
$\hmain=mk\sum_\tau(\sinf-\sfin)$. Along the $a$-places the size is matched by the expected value
$\smain$ of the prime sums, while the divisibility is given by the actual prime sums
$\sfin(a,\tau)$; their difference, summed over the $a$-places and the $m$ lifts, is $m\,\rem$. The
result is the bound $\exp(\hmain-m\,\rem+fa\log^4b)$ of Theorem~\ref{thm:A}(a). Part~(b), the index
bound, records that the divisibility holds on a submodule of small colength in the integral source
forms. The bookkeeping is carried out in \cref{part:upper}.

\subsection{Theorem B}\label{ss:overview-B}
Theorem~\ref{thm:B} asserts that a few translates $\mathfrak p_g(\mathcal S)$, $g\in \Sigma$, already span
almost all of $\mathcal T$. It follows from a second-moment bound for the operators $\mathcal P^*g\mathcal P$:
the mean over $g\in\bar G$ is close to a multiple of the projection to $\mathcal T$, by an unfolding of
Poincar\'e series into Bessel periods, an evaluation of the main term by Siegel's formula and a sieve
over the places, and a bound for the remaining terms by Schur's test (\cref{part:spanning}).

\subsection{Theorem C}\label{ss:overview-C}
Theorem~\ref{thm:C} is an application of \cref{thm:twist-for-each-prime} to the twisted lattice
$\mathcal T$. Its inputs are:
\begin{enumerate}[label=\textup{(\roman*)}]
\item a factorisation of $Z(1)/Z(\xi)$, the ratio of the Gram determinants of the untwisted and the
twisted chain, into the ratios $Z_j(1)/Z_j(\xi^j)$ for the single lifts $W_j\to V_j$, times a power of a
scalar given by ratios of Hecke $L$-values (\cref{part:lower});
\item for each prime place $\iota$, a twist $\xi_\iota$ allowed at the prime of $\iota$ such that each
ratio $Z_j(1)/Z_j(\xi_\iota^j)$ has height at most $\dimT\bigl(fa\log^4b/m-k\,\hdir\bigr)$. The norm of
a single lift is a Hecke $L$-value by the Rallis inner product formula; the height bound combines the
archimedean size of this value with a bound for its denominators, obtained from congruences between
theta lifts and the smallness of certain anticyclotomic Selmer groups (\cref{part:congruences});
\item auxiliary forms that complete a family of integral forms to a basis at a controlled cost.
\end{enumerate}
Multiplying the $m$ single-lift bounds gives a height of about $-\dimT\,\hmain$ for $Z(1)/Z(\xi_\iota)$,
and \cref{thm:twist-for-each-prime} turns it into the lower bound $c+2\delta\ge\dimT(\hmain-O(fa\log^4b))$.

\subsection{Sizes}\label{ss:overview-sizes}
The exponents are chosen so that every error is smaller than the main amount by a power of $x$, and
so that the main inequality yields the exponent $1/2$. \Cref{prop:sizes} lists the sizes. The
choices interact as follows.
\begin{itemize}[leftmargin=1.5em]
\item The main inequality has the form $m\,\rem\le fa\log^5b$, and $\rem$ is about
$a\,\#\Phib\,R_{q_0}(x)$ with $\#\Phib\ge f/(\totient(q_0)\log b)$. Hence $R_{q_0}(x)\ll
\log^6b/m$, and $m\ge\sqrt x$ with $\log b\le2x^\ve$ gives the exponent $-1/2+6\ve$.
\item The number of lifts cannot exceed about $\sqrt x$: a chain of $m$ lifts adds $m$ blocks of
$t+1$ dimensions, and the gap $\Delta=2r^8$ between the weights of consecutive lifts must dominate
the ranks, while all lift weights stay within $x^{42}$ of $\kappa$ (\cref{ss:data}). The relation
between $m$ and $x$ is the quantitative form of the remark, recalled in \cref{ss:intro-method}, that a
chain of $m$ lifts plays the part of vanishing to order $m$.
\item The second scale $x_1\ge x^{10^6}$ makes the prime sums at the places outside $\Phib$ run up to
$x_1$, where the prime number theorem applies; the third scale $b\ge x_1^{10^6}$ makes the weights
large against all other sizes, so that the errors are measured in the unit $\errunit=fa\log^3b$.
\end{itemize}

\section{Notation and conventions}\label{sec:notation}

\subsection{General}\label{ss:notation-general}
$\Lam$ is the von Mangoldt function, $\totient$ Euler's function, $t_+=\max(t,0)$, and $\log$ the
natural logarithm. For a finite set $S$, $\#S$ is its cardinality. Inner products are linear in the
second variable. A \emph{prime place} is a pair of a prime $\ell$ and a field isomorphism
$\iota\colon\C\to\Qlbar$ (\cref{def:prime-iso}); automorphisms of $\C$ are written $\sigma$. A
statement holds \emph{for large $x$} if it holds for all $x$ beyond some bound that depends only on the
parameters and on the other fixed quantities named in the statement.

\subsection{The letters of the argument}\label{ss:notation-letters}
The following letters are fixed by the parameters (\cref{def:parameters}) and the data
(\cref{def:data}); the second column gives the place where each is defined.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.17\textwidth}>{\raggedright\arraybackslash}p{.53\textwidth}>{\raggedright\arraybackslash}p{.22\textwidth}@{}}
\toprule
letter & meaning & defined in\\
\midrule\endhead
$q_0$, $d$ & the modulus, a multiple of $18480$, and the prime $d\equiv q_0/2-1\pmod{q_0}$ & \cref{def:parameters}\\
$K$, $\chiK$ & $\Q(\sqrt{-d})$ and its quadratic character $(\,\cdot\,/d)$ & \cref{def:parameters}\\
$s$, $l_0$, $T(s)$ & the exponent with $2^s=m^{22}$, the least power of $3$ above $27s$, and $3l_02^s$ & \cref{ss:parameters}\\
$q_1$, $q_2$ & $q_0T(s)$, the order of $\zeta$; and $(q_0d)^{s+6}$ & \cref{ss:parameters}\\
$E$, $\Phi$, $f$ & $K(\zeta_{q_1})$, its group of infinite places, and their number & \cref{ss:field-E}\\
$\Phia$, $\Phib$ & the $a$-places (class $1$ modulo $q_0$) and the $b$-places & \cref{ss:field-E,ss:data}\\
$x$, $x_1$, $b$ & the three scales & \cref{def:data}\\
$a$ & the long order $xb$ & \cref{def:data}\\
$m$, $r$, $k$, $t$ & the number of lifts, the rank of the target, $r+1-m$, and $5r$ & \cref{def:data}\\
$n_j$, $\Delta$ & $k+j(t+1)$, and the gap $2r^8$ & \cref{def:data}\\
$\kappa(\tau)$, $\kappa_j(\tau)$ & the weight of a place and the lift weights $\kappa+(j+\frac12)\Delta$ & \cref{def:data}\\
$p_0$, $p_1$, $M$, $N$ & the primes of the principal level, $M=p_0p_1$, and the level & \cref{def:data}\\
$\Omega$, $\mathrm{rd}_E$ & the period constant \eqref{eq:Omega} and the root discriminant & \cref{ss:field-E}\\
$C_0$ & the bound for constants & \cref{rem:constant-bound}\\
$\LamK$ & $\Lam(n)(1-\chiK(n))$ & \cref{ss:prime-sums}\\
$\lambda_q$, $R_q$, $c_q$, $G_q$ & the weights, the remainder, its constant and the function of \cref{def:lambda} & \cref{def:lambda}\\
$\sfin$, $\sinf$ & the prime sum and the size of a derivative & \cref{ss:prime-sums}\\
$\hdir$, $\hmain$ & the direction amount and the main amount $mk\hdir$ & \cref{ss:prime-sums}\\
$\smain$, $\rem$ & the expected value of the prime sums and the total remainder & \cref{ss:prime-sums}\\
$\errunit$ & the error unit $fa\log^3b$ & \cref{ss:prime-sums}\\
$\mathcal S$, $\mathcal T$, $\dimT$ & the source, the target and its dimension & \cref{ss:three-theorems}\\
$\bar G$, $\mathfrak p_g$ & $\prod_w\GL_r(\F_w)$ and the normalised projected Poincar\'e maps & \cref{ss:three-theorems}\\
$\Theta_\xi$, $Z(\xi)$ & the chain of $m$ lifts twisted by $\xi$, and $\det(\Theta_\xi^*\Theta_\xi)$ & \cref{ss:three-theorems}\\
\bottomrule
\end{longtable}

\subsection{Sizes}\label{ss:notation-sizes}
Inequalities between quantities attached to the data are proved by comparing logarithmic bounds, as
explained in \cref{rem:magnitudes}. When an inequality between such quantities is stated without
proof, it is of this kind: both sides are products of powers of $x$, $x_1$, $b$, $\log b$, $\log x_1$
and constants, and the inequality follows from the scale inequalities (D1) by comparing exponents.

\subsection{The Lean development}\label{ss:notation-lean}
Statements are anchored to the Lean development \texttt{grh-lean} as described in \cref{app:lean}. A
name such as \texttt{New.star\_inequality} refers to a declaration of that development; all
declarations of the argument are in the namespace \texttt{New}. The development uses its own names for
the objects above; the supplement described in \cref{app:lean} lists, statement by statement, the
declarations that correspond to each statement. When a statement below is a weaker or
differently arranged form of the corresponding Lean statement, the difference is noted after it.

\RPpart{part:reduction}{The reduction}
\section{A weighted prime sum and its Laplace transform}\label{sec:transform}

The argument does not bound a sum over primes with sign changes. It bounds from above a sum with
nonnegative weights, and the zeros of the Dirichlet $L$-functions are seen in the poles of its
Laplace transform. This section defines the sum, computes the transform and its residues, and
records the elementary bounds that the later sections use.

\subsection{The weights}\label{ss:weights}
Throughout this section $d$ is a prime and $\chiK=(\,\cdot\,/d)$ is the Legendre symbol, extended
to $\Z$ by $\chiK(n)=0$ for $d\mid n$. For $d\equiv 3\pmod 4$ it is the quadratic character of
$K=\Q(\sqrt{-d})$; the letter $K$ anticipates this case. Let $q\ge 1$ be an integer. For a
Dirichlet character $\psi$ modulo $q$ we write $\psi\chiK$ for the character modulo $qd$ given by
$n\mapsto\psi(n)\chiK(n)$, and we put
\[
  E_\psi(s)=
  \begin{cases}
    L(s,\psi) & \text{if $\psi$ is not principal,}\\
    (s-1)L(s,\psi) & \text{if $\psi$ is principal.}
  \end{cases}
\]
In both cases $E_\psi$ is entire, and $E_\psi(s)\neq0$ for $\re s\ge1$.

\begin{definition}\label{def:lambda}
For $n\ge1$ let
\[
  \lambda_q(n)=
  \begin{cases}
    \Lam(n)\bigl(1-\chiK(n)\bigr) & \text{if } n\equiv 1\pmod q,\\
    0 & \text{otherwise,}
  \end{cases}
\]
where $\Lam$ is the von Mangoldt function. Let
\[
  G_q(s)=\frac{1}{\totient(q)}\Bigl(\sum_{\psi\bmod q}
    \Bigl(\frac{E_{\psi\chiK}'}{E_{\psi\chiK}}(s)-\frac{E_\psi'}{E_\psi}(s)\Bigr)-1\Bigr),
\]
the sum running over all Dirichlet characters modulo $q$, and let
\begin{equation}\label{eq:Rq}
  R_q(x)=\sum_{1\le n\le x}\lambda_q(n)\Bigl(\frac1n-\frac1x\Bigr)-\frac{\log x}{\totient(q)}-c_q,
  \qquad c_q=\re G_q(1),
\end{equation}
for real $x>0$. We call $R_q$ the \emph{remainder} modulo $q$.
\end{definition}
\lean{New.lambdaKResidueClass, New.logDerivMean, New.primeRemainder}

The weight $\lambda_q(n)$ vanishes at the prime powers $n=p^k$ with $\chiK(p^k)=1$; in particular,
for $d\equiv 3\pmod 4$, at all powers of primes that split in $K$ and at the even powers of inert
primes. The function $G_q$ is meromorphic, with poles at most at the zeros of the $E_\psi$ and the
$E_{\psi\chiK}$. By \cref{lem:G-real}, $G_q(1)$ is real when $d$ is odd and prime
to $q$, so that $c_q=G_q(1)$; and in \cref{thm:pnt-Rq} that $c_q$ is then the constant for which
$R_q(x)\to0$.

\begin{lemma}\label{lem:lambda-bounds}
For all $n\ge1$ one has $0\le\lambda_q(n)\le2\Lam(n)\le2\log n\le 2n$, and for every integer
$N\ge1$
\begin{equation}\label{eq:mertens-two}
  \sum_{1\le n\le N}\frac{\Lam(n)}{n}\le 2\log N.
\end{equation}
\end{lemma}
\lean{New.lambdaKResidueClass_nonneg, New.lambdaKResidueClass_le_two_mul_vonMangoldt, New.lambdaKResidueClass_le_two_mul, New.sum_vonMangoldt_div_le}

\begin{proof}
Since $\chiK(n)\in\{-1,0,1\}$, the factor $1-\chiK(n)$ lies in $[0,2]$, which gives the first two
inequalities; the others are $\Lam(n)\le\log n\le n$. For \eqref{eq:mertens-two} we use
$N/n\le 2\lfloor N/n\rfloor$ for $1\le n\le N$ and the identity
$\sum_{n\le N}\Lam(n)\lfloor N/n\rfloor=\log N!$, which follows from $\sum_{e\mid k}\Lam(e)=\log k$.
Hence
\[
  N\sum_{n\le N}\frac{\Lam(n)}{n}\le 2\sum_{n\le N}\Lam(n)\Bigl\lfloor\frac Nn\Bigr\rfloor
  =2\log N!\le 2N\log N.\qedhere
\]
\end{proof}

For $r\in\{0,1\}$ and $y>0$ put
\[
  A_r(y)=y^{-r}\sum_{1\le n\le y}\lambda_q(n)\,n^{r-1}.
\]
Then $R_q(x)=A_0(x)-A_1(x)-\log x/\totient(q)-c_q$. The sum defining $A_r(y)$ has at most $y$ terms,
each at most $2y^r$ by \cref{lem:lambda-bounds}, so
\begin{equation}\label{eq:Ar-bound}
  \abs{A_r(e^v)}\le 2e^v\qquad(v\in\R,\ r\in\{0,1\}).
\end{equation}
Since $v/\totient(q)\le v\le e^v$ for $v\ge0$, it follows that
\begin{equation}\label{eq:R-growth}
  \abs{R_q(e^v)}\le(\abs{c_q}+5)\,e^v\qquad(v\ge0).
\end{equation}
\lean{New.abs_lambdaKSum_exp_le, New.abs_primeRemainder_exp_le}

We shall often use the following form of the definition. For $0<z\le A$ with $A$ an integer,
\begin{equation}\label{eq:R-posPart}
  R_q(z)=\frac1A\sum_{1\le n\le A}\lambda_q(n)\Bigl(\frac An-\frac Az\Bigr)_{\!+}
  -\frac{\log z}{\totient(q)}-c_q,
\end{equation}
where $t_+=\max(t,0)$: the terms with $n>z$ vanish, and for $n\le z$ the positive part is the
number itself.
\lean{New.primeRemainder_eq_sum_posPart, New.primeRemainder_eq_sum}

\subsection{The Dirichlet series and the transform}\label{ss:dirichlet-series}

\begin{lemma}\label{lem:twist-not-principal}
Let $d$ be an odd prime not dividing $q$. For every character $\psi$ modulo $q$ the character
$\psi\chiK$ modulo $qd$ is not principal.
\end{lemma}
\lean{New.quadTwist_ne_one}

\begin{proof}
Let $a$ be a quadratic non-residue modulo $d$, and choose $n$ with $n\equiv1\pmod q$ and
$n\equiv a\pmod d$. Then $(\psi\chiK)(n)=\psi(1)\chiK(a)=-1$, while a principal character takes
only the values $0$ and $1$.
\end{proof}

\begin{lemma}\label{lem:dirichlet-series}
Let $d$ be an odd prime not dividing $q$. For $\re s>1$,
\[
  \sum_{n\ge1}\lambda_q(n)\,n^{-s}=\frac{s}{\totient(q)(s-1)}+G_q(s).
\]
\end{lemma}
\lean{New.LSeries_lambdaKResidueClass_eq_add_logDerivMean}

\begin{proof}
An integer $n\equiv1\pmod q$ is prime to $q$, and for $n$ prime to $q$ orthogonality gives
$\sum_{\psi\bmod q}\psi(n)=\totient(q)$ or $0$ according as $n\equiv1\pmod q$ or not. Hence
\[
  \lambda_q(n)=\frac{1}{\totient(q)}\sum_{\psi\bmod q}
  \bigl(\psi(n)\Lam(n)-(\psi\chiK)(n)\Lam(n)\bigr)\qquad(n\ge1).
\]
For a character $\chi$ and $\re s>1$ we have $\sum_n\chi(n)\Lam(n)n^{-s}=-L'(s,\chi)/L(s,\chi)$,
which is $-E_\chi'/E_\chi(s)$ if $\chi$ is not principal and $-E_\chi'/E_\chi(s)+1/(s-1)$ if it is.
Among the characters $\psi$ and $\psi\chiK$ only the principal character modulo $q$ is principal,
by \cref{lem:twist-not-principal}. Summing,
\[
  \sum_{n\ge1}\lambda_q(n)n^{-s}
  =\frac{1}{\totient(q)}\Bigl(\frac{1}{s-1}
   +\sum_{\psi}\Bigl(\frac{E_{\psi\chiK}'}{E_{\psi\chiK}}(s)-\frac{E_\psi'}{E_\psi}(s)\Bigr)\Bigr)
  =\frac{1}{\totient(q)}\Bigl(\frac{1}{s-1}+1\Bigr)+G_q(s),
\]
and $1/(s-1)+1=s/(s-1)$.
\end{proof}

\begin{lemma}\label{lem:transform}
Let $d$ be an odd prime not dividing $q$. For $\re s>2$,
\[
  \int_0^\infty R_q(e^v)\,e^{(1-s)v}\dd v=\frac{G_q(s)/s-c_q}{s-1}.
\]
\end{lemma}
\lean{New.LSeries_lambdaKResidueClass, New.integral_primeRemainder}

\begin{proof}
Write $D(s)$ for the Dirichlet series of \cref{lem:dirichlet-series}. Partial summation applied
to the coefficients $\lambda_q(n)n^{r-1}$ at the point $s+r-1$, followed by the substitution
$t=e^v$, gives
\[
  D(s)=(s+r-1)\int_0^\infty A_r(e^v)\,e^{(1-s)v}\dd v\qquad(r\in\{0,1\},\ \re s>2);
\]
the integrals converge absolutely by \eqref{eq:Ar-bound}, and the partial sums of the coefficients
are $O(y^{1+r})$, which is what partial summation needs on $\re(s+r-1)>1+r$. Since
$\int_0^\infty v^k e^{(1-s)v}\dd v=k!/(s-1)^{k+1}$, we obtain
\[
  \int_0^\infty R_q(e^v)e^{(1-s)v}\dd v
  =\frac{D(s)}{s-1}-\frac{D(s)}{s}-\frac{1}{\totient(q)(s-1)^2}-\frac{c_q}{s-1}.
\]
By \cref{lem:dirichlet-series}, $D(s)\bigl(\frac1{s-1}-\frac1s\bigr)=\frac{D(s)}{s(s-1)}
=\frac{1}{\totient(q)(s-1)^2}+\frac{G_q(s)}{s(s-1)}$, and the assertion follows.
\end{proof}

\begin{lemma}\label{lem:G-real}
Let $d$ be an odd prime not dividing $q$. Then $G_q$ is holomorphic on $\re s\ge1$, and $G_q(1)$
is real; thus $c_q=G_q(1)$.
\end{lemma}
\lean{New.analyticAt_logDerivMean_of_one_le_re, New.ofReal_re_logDerivMean_one}

\begin{proof}
The functions $E_\psi$ and $E_{\psi\chiK}$ have no zeros on $\re s\ge1$, so $G_q$ is holomorphic
there, and $F(s)=G_q(s)/s-c_q$ is holomorphic on a neighbourhood of $[1,\infty)$. For real $x>2$,
\cref{lem:transform} expresses $F(x)$ as $(x-1)$ times the integral of a real function, so $F$ is
real on $(2,\infty)$. The function $x\mapsto\im F(x)$ is real analytic on $[1,\infty)$ and vanishes
on $(2,\infty)$, hence on $[1,\infty)$. At $x=1$ this says $\im G_q(1)=0$.
\end{proof}

\subsection{Residues}\label{ss:residues}
For a function $f$ meromorphic at $\rho$ we write $\ord_\rho f$ for the order of vanishing of $f$
at $\rho$ when $f$ is holomorphic there; all orders below are of entire functions, hence
nonnegative.

\begin{lemma}\label{lem:residue-G}
For every $\rho\in\C$,
\[
  \lim_{z\to\rho}(z-\rho)\,G_q(z)=\frac{1}{\totient(q)}\sum_{\psi\bmod q}
  \bigl(\ord_\rho E_{\psi\chiK}-\ord_\rho E_\psi\bigr).
\]
Consequently, for every constant $\kappa$ and every $\rho\neq0,1$,
\[
  \lim_{z\to\rho}(z-\rho)\,\frac{G_q(z)/z-\kappa}{z-1}
  =\frac{1}{\totient(q)\,\rho(1-\rho)}\sum_{\psi\bmod q}
  \bigl(\ord_\rho E_{\psi}-\ord_\rho E_{\psi\chiK}\bigr).
\]
\end{lemma}
\lean{New.tendsto_sub_mul_logDerivMean, New.tendsto_logDerivMean_residue}

\begin{proof}
For an entire function $f\not\equiv0$, $(z-\rho)f'(z)/f(z)\to\ord_\rho f$ as $z\to\rho$. Summing over
$\psi$ gives the first limit; the term $-1/\totient(q)$ contributes nothing since $z-\rho\to0$. The
second limit is the first divided by $\rho(\rho-1)$, the constant $\kappa$ again contributing
nothing.
\end{proof}

The transform of $R_q$ thus continues to a meromorphic function whose poles in the right half-plane
sit at zeros of the $E_\psi$ and the $E_{\psi\chiK}$. We record exactly what will be used.

\begin{definition}\label{def:polar}
Let $E\colon\R\to\R$ and $r\colon\C\to\C$. We say that $E$ is \emph{polar with residues $r$} if
$E$ is measurable, there are a constant $C$ with $\abs{E(v)}\le Ce^v$ for $v\ge0$ and a meromorphic
function $\Phi$ on $\C$ with
\[
  \Phi(s)=\int_0^\infty E(v)\,e^{(1-s)v}\dd v\qquad(\re s>2),
\]
and $(z-\rho)\Phi(z)\to r(\rho)$ as $z\to\rho$, $z\neq\rho$, for every $\rho$ with $\re\rho>0$.
\end{definition}
\lean{New.IsPolar}

In particular $\Phi$ has at most simple poles in $\re s>0$, and $r(\rho)=0$ where $\Phi$ is
holomorphic. For $E(v)=R(e^v)$ the integral is $\int_1^\infty R(y)y^{-s}\dd y$.

\begin{proposition}\label{prop:polar}
Let $d\equiv7\pmod8$ be a prime not dividing $q$. Then $v\mapsto R_q(e^v)$ is polar with residues
\[
  r_q(s)=\frac{1}{\totient(q)\,s(1-s)}\sum_{\psi\bmod q}
  \bigl(\ord_s E_\psi-\ord_s E_{\psi\chiK}\bigr)\quad(s\neq0,1),\qquad r_q(1)=0.
\]
\end{proposition}
\lean{New.isPolar_primeRemainder}

\begin{proof}
Measurability is clear, and the growth bound is \eqref{eq:R-growth}. Put
$\Phi(s)=(G_q(s)/s-c_q)/(s-1)$, a meromorphic function on $\C$; by \cref{lem:transform} it is the
transform for $\re s>2$. At $\rho\ne1$ with $\re\rho>0$ the residue is given by
\cref{lem:residue-G}. At $\rho=1$ the numerator $F(s)=G_q(s)/s-c_q$ is holomorphic and vanishes, by
\cref{lem:G-real}; so $(z-1)\Phi(z)=F(z)\to0$.
\end{proof}

The sign of $r_q$ on the real axis is the key to the next section: for real $x\in(0,1)$ the factor
$x(1-x)$ is positive, and if no twist $E_{\psi\chiK}$ vanishes at $x$, then $r_q(x)\ge0$.

\section{Landau's lemma and the one-sided criterion}\label{sec:criterion}

A Laplace transform of a nonnegative measure cannot be continued analytically across its abscissa
of convergence. This is Landau's lemma \cite{Landau1905}; see also
\cite[Lemma~15.1]{MontgomeryVaughan2007} and \cite[Ch.~II, Thm.~5b]{Widder1941}. Applied to the
remainder $R_q$ of \cref{sec:transform} it shows that a bound $R_q(x)\le x^{\beta-1}$ from
\emph{one side only} excludes all poles of the transform to the right of $\beta$. In the special case
at hand the poles are the zeros of Dirichlet $L$-functions, provided that the twisted functions
$E_{\psi\chiK}$ have no zeros in a box; a prime $d$ with this property is found in
\cref{thm:choice-of-d}. The criterion is \cref{thm:one-sided-criterion}.

\subsection{Landau's lemma}\label{ss:landau}
Let $\mu$ be a measure on $\R$ and $X\colon\R\to(-\infty,0]$ a measurable function. Let
$I\subseteq\R$ be the set of real $\sigma$ for which $e^{\sigma X}$ is $\mu$-integrable. Since
$X\le0$, the set $I$ is an interval unbounded above. On $\{s:\re s\in\operatorname{int}I\}$ the
function $F(s)=\int e^{sX}\dd\mu$ is holomorphic, and its derivatives are
$F^{(k)}(s)=\int X^ke^{sX}\dd\mu$.

\begin{lemma}\label{lem:landau-taylor}
Let $z\in\operatorname{int}I$, let $g$ be holomorphic on a neighbourhood of $z$ and equal to $F$
near $z$, and let $\sigma\le z$ be real. If the Taylor series of $g$ at $z$ converges at $\sigma$,
then $\sigma\in I$.
\end{lemma}
\lean{New.mem_integrableExpSet_of_summable_taylor}

\begin{proof}
For each $y$,
\[
  e^{\sigma X(y)}=\sum_{k\ge0}\frac{\bigl((\sigma-z)X(y)\bigr)^k}{k!}\,e^{zX(y)},
\]
and every term is nonnegative, because $\sigma-z\le0$ and $X(y)\le0$. By monotone convergence,
\[
  \int e^{\sigma X}\dd\mu=\sum_{k\ge0}\frac{(\sigma-z)^k}{k!}\int X^ke^{zX}\dd\mu
  =\sum_{k\ge0}\frac{(\sigma-z)^k}{k!}\,g^{(k)}(z),
\]
which is finite by hypothesis.
\end{proof}

\begin{lemma}[Landau]\label{lem:landau}
Let $a\in\R$ with $(a,\infty)\subseteq\operatorname{int}I$. Suppose that a function $g$ holomorphic
at $a$ agrees with $F$ on a neighbourhood of every real $x>a$ close to $a$. Then there is $b<a$ with
$(b,\infty)\subseteq I$.
\end{lemma}
\lean{New.exists_Ioi_subset_integrableExpSet_of_analyticAt}

\begin{proof}
Let $g$ be holomorphic on the disc of radius $\varepsilon$ about $a$. Choose a real
$z\in(a,a+\varepsilon/2)$ near which $g=F$. The Taylor series of $g$ at $z$ converges on the disc of
radius $\varepsilon/2$ about $z$. For $\sigma\in(z-\varepsilon/2,a]$, \cref{lem:landau-taylor} gives
$\sigma\in I$; for $\sigma>a$ this holds by hypothesis. Hence $b=z-\varepsilon/2<a$ serves.
\end{proof}

\begin{lemma}\label{lem:landau-pole}
Let $a$ be as in \cref{lem:landau}. Let $\Psi$ be meromorphic at $a$, equal to $F$ on a punctured
neighbourhood of every real $x>a$, and suppose that $(z-a)\Psi(z)\to c$ as $z\to a$, with
$\re c\le0$. Then there is $b<a$ with $(b,\infty)\subseteq I$.
\end{lemma}
\lean{New.exists_Ioi_subset_integrableExpSet}

\begin{proof}
Near a real $x>a$ the functions $\Psi$ and $F$ are both holomorphic (for $x$ close to $a$) and agree
on a punctured neighbourhood, hence on a neighbourhood. For real $x>a$ we have $F(x)\ge0$, so
$(x-a)\Psi(x)\ge0$, and letting $x\downarrow a$ gives $c\ge0$. With $\re c\le0$ this forces $c=0$.
Then $(z-a)\Psi(z)$ extends holomorphically to $a$ with value $0$, and $\Psi$ itself extends to a
function $g$ holomorphic at $a$. \Cref{lem:landau} applies to $g$.
\end{proof}

\begin{lemma}\label{lem:density}
Let $E\colon\R\to\R$ be measurable with $\abs{E(v)}\le Ce^v$ for $v\ge0$, let $\beta>0$, and suppose
$E(v)\le e^{(\beta-1)v}$ for all large $v$. Then there are a constant $K$ and a measure $\mu$ on
$\R$ such that, with $X(v)=-\abs v$, every $s$ with $\re s>\beta+2$ satisfies $\re s\in I$ and
\[
  \int e^{sX}\dd\mu=\frac{K}{s-\beta}-\int_0^\infty E(v)\,e^{(1-s)v}\dd v.
\]
\end{lemma}
\lean{New.exists_mul_exp_le, New.exists_measure_laplace_eq}

\begin{proof}
Let $E(v)\le e^{(\beta-1)v}$ for $v\ge Y$. Then $E(v)e^v\le Ke^{\beta v}$ for all $v>0$, with
$K=\max(1,\abs Ce^{2Y})$: for $v\ge Y$ the bound is immediate, and for $0<v\le Y$ we have
$E(v)e^v\le\abs Ce^{2v}\le\abs Ce^{2Y}$. Let $\mu$ be the measure on $(0,\infty)$ with density
$Ke^{\beta v}-E(v)e^v\ge0$. For $\re s>\beta+2$ both $Ke^{(\beta-s)v}$ and $E(v)e^{(1-s)v}$ are
integrable on $(0,\infty)$, and $e^{sX(v)}\cdot(Ke^{\beta v}-E(v)e^v)=Ke^{(\beta-s)v}-E(v)e^{(1-s)v}$
for $v>0$. Integrating gives the identity, with $\int_0^\infty Ke^{(\beta-s)v}\dd v=K/(s-\beta)$.
\end{proof}

\begin{proposition}\label{prop:no-pole}
Let $E$ be polar with residues $r$ (\cref{def:polar}), let $\beta>0$, and suppose that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\re r(x)\ge0$ for every real $x>\beta$, and
\item $E(v)\le e^{(\beta-1)v}$ for all large $v$.
\end{enumerate}
Then $r(\rho)=0$ for every $\rho$ with $\re\rho>\beta$.
\end{proposition}
\lean{New.IsPolar.landau}

\begin{proof}
Let $C$ and $\Phi$ be as in \cref{def:polar}, and let $\mu$, $K$ be as in \cref{lem:density}, with
$X(v)=-\abs v$, $I$ the set of convergence and $F(s)=\int e^{sX}\dd\mu$. Put
$\Psi(s)=K/(s-\beta)-\Phi(s)$, a meromorphic function equal to $F$ for $\re s>\beta+2$. For
$\re\rho>\beta$,
\begin{equation}\label{eq:Psi-res}
  (z-\rho)\Psi(z)\to-r(\rho)\qquad(z\to\rho),
\end{equation}
since $K/(s-\beta)$ is holomorphic at $\rho$. The complement of $I$ is bounded above by $\beta+2$.
Let $a$ be the least upper bound of $\{\beta\}\cup(\R\smallsetminus I)$. Then
$(a,\infty)\subseteq\operatorname{int}I$, so $F$ is holomorphic on $\re s>a$, and by the identity
theorem $\Psi=F$ on a punctured neighbourhood of every point of $\re s>a$ (both are meromorphic on
the half-plane and agree far to the right).

If $a=\beta$, then for $\re\rho>\beta$ the function $\Psi$ agrees with the holomorphic function $F$
near $\rho$, so $(z-\rho)\Psi(z)\to0$, and \eqref{eq:Psi-res} gives $r(\rho)=0$.

Suppose $a>\beta$. By (i) and \eqref{eq:Psi-res} at $\rho=a$, the limit $c=-r(a)$ has
$\re c\le0$. \Cref{lem:landau-pole} gives $b<a$ with $(b,\infty)\subseteq I$. By the definition of
$a$ there is $\sigma\notin I$ with $\max(\beta,b)<\sigma\le a$; but $\sigma>b$ forces $\sigma\in I$.
This contradiction shows $a=\beta$.
\end{proof}

\subsection{The choice of the prime \texorpdfstring{$d$}{d}}\label{ss:choice-d}
The residues $r_q$ of \cref{prop:polar} have the right sign on the real axis only where the twisted
functions $E_{\psi\chiK}$ do not vanish. The following theorem provides a prime $d$ for which this
holds in any prescribed box. Its proof, a zero-density estimate for the quadratic twists of the
characters of a fixed modulus obtained from theta series and the P\'olya--Vinogradov inequality, is
given in \cref{ss:B-quadratic-twists}. Estimates of this kind are classical; see
Jutila~\cite{Jutila1975} and Heath-Brown~\cite{HeathBrown1995} for stronger forms obtained from mean
values of real character sums.

\begin{theorem}\label{thm:choice-of-d}
Let $N\ge1$, let $\beta>1/2$ and $H\ge0$, and let $a$ be an invertible residue class modulo $N$
such that every prime $d$ in the class satisfies $d\equiv7\pmod8$ and $d\nmid N$. Then there is a
prime $d\equiv a\pmod N$ such that $L(s,\xi\chi_d)\neq0$ for every character $\xi$ modulo $N$ and
every $s$ with $\re s\ge\beta$ and $\abs{\im s}\le H$, where $\chi_d=(\,\cdot\,/d)$.
\end{theorem}
\lean{New.exists_entireL_quadTwist_ne_zero}

By \cref{lem:twist-not-principal} the characters $\xi\chi_d$ are not principal, so
$E_{\xi\chi_d}=L(s,\xi\chi_d)$.

\subsection{The one-sided criterion}\label{ss:criterion}

\begin{theorem}\label{thm:one-sided-criterion}
Let $q_0$ be a positive multiple of $8$, let $d_0\equiv7\pmod8$ be an integer prime to $q_0$, and let
$\beta>1/2$. Suppose that for every prime $d\equiv d_0\pmod{q_0}$ the remainder $R_{q_0}$ formed
with $\chiK=(\,\cdot\,/d)$ satisfies
\[
  R_{q_0}(x)\le x^{\beta-1}\qquad\text{for all large } x.
\]
Then $L(\rho,\psi)\neq0$ for every Dirichlet character $\psi$ modulo $q_0$ and every $\rho\neq1$ with
$\re\rho>\beta$.
\end{theorem}
\lean{New.LFunction_ne_zero_of_primeRemainder_le}

\begin{proof}
Fix $\psi$ and $\rho$. Every prime $d\equiv d_0\pmod{q_0}$ satisfies $d\equiv d_0\equiv7\pmod 8$,
since $8\mid q_0$, and is prime to $q_0$. \Cref{thm:choice-of-d}, with $N=q_0$, $a=d_0$ and
$H=\abs{\im\rho}$, gives such a prime $d$ for which no $E_{\xi\chiK}$ with $\xi$ modulo $q_0$
vanishes in the box $\re s\ge\beta$, $\abs{\im s}\le\abs{\im\rho}$. For $s$ in the box with
$s\ne0,1$, the residue of \cref{prop:polar} is
\[
  r(s)=\frac{n(s)}{\totient(q_0)\,s(1-s)},\qquad n(s)=\sum_{\xi\bmod q_0}\ord_s E_\xi\ \ge0,
\]
because the orders of the twisted functions vanish there.

We check hypothesis (i) of \cref{prop:no-pole}. For real $x>\beta$ with $x<1$ the factor $x(1-x)$ is
positive and $r(x)\ge0$. For $x\ge1$ the functions $E_\xi$ do not vanish, so $n(x)=0$; at $x=1$ we
have $r(1)=0$ by definition. Hypothesis (ii) is the assumption, for $E(v)=R_{q_0}(e^v)$. Hence
$r(\rho)=0$, that is $n(\rho)=0$, as $\rho\ne0$ and $\rho\ne1$. In particular $E_\psi(\rho)\ne0$. Since
$\rho\ne1$, the function $E_\psi$ is $L(s,\psi)$ or $(s-1)L(s,\psi)$ at $\rho$, and in both cases
$L(\rho,\psi)\neq0$.
\end{proof}

\begin{remark}\label{rem:criterion-hypothesis}
The hypothesis concerns all primes $d$ of one class modulo $q_0$, and only an upper bound for
$R_{q_0}$. No information on real zeros is assumed: the role of the familiar hypothesis that there are no
real zeros to the right of $\beta$, in one-sided criteria of this kind (compare
\cite[\S\S15.1--15.2]{MontgomeryVaughan2007} and Suzuki~\cite{Suzuki2024}) is played here by the
choice of $d$. The weights $1-\chiK(n)$ make the twisted functions $E_{\psi\chiK}$ enter the
residues with the opposite sign, and \cref{thm:choice-of-d} removes their zeros from the box in
question; what remains on the real axis is a sum of orders of zeros, which is nonnegative.
\end{remark}

\section{The prime number theorem for the remainders}\label{sec:pnt}

The one-sided bound of \cref{sec:main} compares the remainder $R_{q_0}$ at a point $x$ with the
remainders $R_{q_0}$ and $R_1$ at a much larger point $x_1$. At $x_1$ the classical prime number
theorem in arithmetic progressions suffices: we need $\abs{R_q(y)}\le(\log y)^{-B}$ for every $B$.
This is a case of the Siegel--Walfisz theorem
\cite[Cor.~11.19]{MontgomeryVaughan2007}. We derive it here in the form needed, from the zero-free
region of a fixed Dirichlet $L$-function and a Tauberian theorem, both proved in
\cref{ss:B-zero-free,ss:B-tauberian}. Throughout, $d$ is a prime and $q\ge1$.

\subsection{Slow variation}\label{ss:slow-variation}
Let
\[
  \mathcal E_q(t)=\sum_{0\le n\le t}\lambda_q(n)-\frac{t}{\totient(q)}\qquad(t\ge0)
\]
be the error in the weighted count, with $\lambda_q(0)=0$.

\begin{lemma}\label{lem:count-error}
For $t\ge0$ one has $\abs{\mathcal E_q(t)}\le13t$, and for $y\ge1$
\begin{equation}\label{eq:R-integral}
  R_q(y)=\int_1^y\frac{\mathcal E_q(t)}{t^2}\dd t-c_q.
\end{equation}
\end{lemma}
\lean{New.sum_Icc_vonMangoldt_le_six_mul, New.abs_countError_le, New.primeRemainder_eq_integral_countError_sub}

\begin{proof}
Chebyshev's bound $\sum_{n\le t}\Lam(n)\le(\log4+4)t\le6t$ and $\lambda_q\le2\Lam$ give
$0\le\sum_{n\le t}\lambda_q(n)\le12t$, while $t/\totient(q)\le t$. For \eqref{eq:R-integral}, Abel
summation with the function $1/t$ gives
\[
  \sum_{n\le y}\frac{\lambda_q(n)}{n}=\frac1y\sum_{n\le y}\lambda_q(n)
  +\int_1^y\frac{1}{t^2}\sum_{n\le t}\lambda_q(n)\dd t,
\]
and $\int_1^y t\,(\totient(q)t^2)^{-1}\dd t=\log y/\totient(q)$. Comparing with the definition
\eqref{eq:Rq} gives the identity.
\end{proof}

\begin{corollary}\label{cor:slow-variation}
For $1\le y\le z$ one has $\abs{R_q(z)-R_q(y)}\le13(z-y)/y$. In the variable $v=\log y$:
$\abs{R_q(e^v)-R_q(e^u)}\le26(v-u)$ for $0\le u\le v\le u+1$. For $y\ge2$,
$R_q(y)-R_q(\lfloor y\rfloor)\le 26/y$.
\end{corollary}
\lean{New.abs_primeRemainder_sub_le, New.abs_primeRemainder_exp_sub_le, New.primeRemainder_sub_primeRemainder_floor_le}

\begin{proof}
By \eqref{eq:R-integral} the difference is $\int_y^z\mathcal E_q(t)t^{-2}\dd t$, and the integrand is
at most $13/t\le13/y$ in absolute value. For the second statement put $y=e^u$, $z=e^v$ and use
$e^{v-u}-1\le2(v-u)$ for $0\le v-u\le1$. For the third, $(y-\lfloor y\rfloor)/\lfloor y\rfloor
\le1/(y/2)$ when $y\ge2$.
\end{proof}

\subsection{The transform in a zero-free region}\label{ss:transform-zero-free}
We use the following form of the classical zero-free region, proved in \cref{ss:B-zero-free}.

\begin{theorem}\label{thm:zero-free}
Let $\chi$ be a Dirichlet character. For all sufficiently large $l$, the function $E_\chi$ does not
vanish on the region $\re s\ge1-l^{-25}$, $\abs s\le e^l$, and satisfies
$\abs{E_\chi'(s)/E_\chi(s)}\le2l^{25}$ there.
\end{theorem}
\lean{New.eventually_norm_logDeriv_entireL_le}

\begin{lemma}\label{lem:G-bound}
For all sufficiently large $l$, the function $G_q(s)/s$ is holomorphic and of absolute value at most
$l^{26}$ on the region $\re s\ge1-l^{-26}$, $\abs s\le e^l$.
\end{lemma}
\lean{New.analyticAt_logDerivMean, New.norm_logDerivMean_le, New.eventually_norm_logDerivMean_div_le}

\begin{proof}
There are finitely many characters $\psi$ and $\psi\chiK$, say $\nu$ characters $\psi$. By
\cref{thm:zero-free}, for large $l$ none of the functions $E_\psi$, $E_{\psi\chiK}$ vanishes on the
region $\re s\ge1-l^{-25}$, $\abs s\le e^l$, which contains the region of the lemma, and their
logarithmic derivatives are at most $2l^{25}$ there. Then $G_q$ is holomorphic there, with
$\abs{G_q(s)}\le\nu\cdot4l^{25}+1$. On the region $\re s\ge1/2$, so $\abs{G_q(s)/s}\le
(8\nu+2)l^{25}\le l^{26}$ once $l\ge8\nu+2$.
\end{proof}

\subsection{The Tauberian theorem and its consequence}\label{ss:tauberian-application}
The Tauberian theorem below is proved in \cref{ss:B-tauberian}. Its proof reads one Taylor
coefficient of the transform at a far point in two ways: as a mean of $R$ against a Gamma density
concentrated near a given point, and, by Cauchy's estimate on a disc that reaches across the line
$\re s=1$, as a small number. Compare \cite[\S6.2]{MontgomeryVaughan2007}, where a contour integral
is used instead.

\begin{theorem}\label{thm:tauberian}
Let $R\colon\R\to\R$ be measurable, with $\abs{R(v)-R(u)}\le L(v-u)$ for $0\le u\le v\le u+1$, and
let $F$ be a function such that
\[
  \int_0^\infty R(v)\,e^{(1-s)v}\dd v=\frac{F(s)-F(1)}{s-1}\qquad(\re s>2).
\]
Suppose that there is an integer $A\ge0$ such that for all large $l$ the function $F$ is holomorphic and of absolute
value at most $l^A$ on the region $\re s\ge1-l^{-A}$, $\abs s\le e^l$. Then for every integer $B\ge0$ one has
$\abs{R(u)}\le u^{-B}$ for all large $u$.
\end{theorem}
\lean{New.eventually_abs_le_inv_pow_of_transform}

\begin{theorem}\label{thm:pnt-Rq}
Let $d$ be an odd prime not dividing $q$. For every integer $B\ge0$,
\[
  \abs{R_q(y)}\le(\log y)^{-B}\qquad\text{for all large } y.
\]
In particular $R_q(y)\to0$ as $y\to\infty$.
\end{theorem}
\lean{New.eventually_abs_primeRemainder_le, New.tendsto_primeRemainder}

\begin{proof}
Apply \cref{thm:tauberian} to $R(v)=R_q(e^v)$ and $F(s)=G_q(s)/s$. The Lipschitz condition is
\cref{cor:slow-variation}. By \cref{lem:transform,lem:G-real},
$(F(s)-F(1))/(s-1)=(G_q(s)/s-c_q)/(s-1)$ is the transform for $\re s>2$. The bound on $F$, with
$A=26$, is \cref{lem:G-bound}. Hence $\abs{R_q(e^v)}\le v^{-B}$ for large $v$, which is the
assertion at $y=e^v$.
\end{proof}

\section{Heights and twisted lattices}\label{sec:lattices}

The lower bound of the argument is a size-versus-divisibility inequality for a Gram determinant, in
the tradition of transcendence methods and of slope inequalities in Arakelov geometry; see
Bost~\cite{Bost2001}, Laurent~\cite{Laurent1994}, Gaudron~\cite{Gaudron2008} and
\cite[Ch.~1]{BombieriGubler2006}. Its one unusual feature is that the integral structure at each
prime $\ell$ may be read through a different map, a \emph{twist} allowed at $\ell$, while the sizes at
the archimedean places are read through a single untwisted map. This section sets up the language
(heights of families indexed by $\ell$-adic places, colengths, twisted lattices) and proves the
inequality, \cref{thm:twist-for-each-prime}.

\subsection{Places of \texorpdfstring{$\C$}{C} and heights}\label{ss:heights}
For a prime $\ell$ let $\Qlbar$ be an algebraic closure of $\Q_\ell$, with its absolute value
extending $\abs{\ell}_\ell=\ell^{-1}$. Since $\C$ and $\Qlbar$ are algebraically closed fields of
characteristic zero of the same uncountable cardinality, field isomorphisms $\C\to\Qlbar$ exist.

\begin{definition}\label{def:prime-iso}
A \emph{prime place} is a pair $\iota=(\ell,\iota)$ of a prime $\ell$ and a field isomorphism
$\iota\colon\C\to\Qlbar$; we write $\iota\mid\ell$. For $z\in\C$ we put $\norm z_\iota=\abs{\iota(z)}_\ell$.
The \emph{conjugate} prime place is $\bar\iota\colon z\mapsto\iota(\bar z)$. The ring
$\OO_\iota=\{z\in\C:\norm z_\iota\le1\}$ is a valuation ring of $\C$.
\end{definition}
\lean{New.PrimePadicIso, New.PrimePadicIso.conj, New.PrimePadicIso.integers}

\begin{definition}\label{def:height}
Let $y=(y_\iota)$ be a family of complex numbers indexed by the prime places, and let $c\in\R$. We
say that $y$ has \emph{height at most $c$}, and write $h(y)\le c$, if there are $H\in\C^\times$, a
real number $\alpha$ and real numbers $h_\ell\ge0$, one for each prime $\ell$, such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\abs{\sigma(H)}\le e^{\alpha}$ for every field automorphism $\sigma$ of $\C$;
\item $\norm{Hy_\iota}_\iota\le\ell^{h_\ell}$ for every prime place $\iota\mid\ell$;
\item $\alpha+\sum_{\ell\in T}h_\ell\log\ell\le c$ for every finite set $T$ of primes.
\end{enumerate}
\end{definition}
\lean{New.HeightLe}

The multiplier $H$, and with it the archimedean bound, is the same for all $\iota$, while $y_\iota$
may depend on $\iota$; this is what allows each prime its own twist. Heights may be negative.

\begin{lemma}\label{lem:height-calculus}
Let $y,y'$ be families indexed by the prime places.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $h(y)\le c\le c'$ and $\norm{y'_\iota}_\iota\le\norm{y_\iota}_\iota$ for all $\iota$, then
$h(y')\le c'$.
\item If $h(y)\le c$ and $h(y')\le c'$, then $h(yy')\le c+c'$; hence $h(\prod_{i\in S}y^{(i)})\le
\sum_{i\in S}c_i$ for finitely many families with $h(y^{(i)})\le c_i$, and $h(y^n)\le nc$.
\item If $h(y)\le c\le c'$, $N_\iota$ are positive integers prime to the prime of $\iota$ and
$e_\iota\in\Q$, then the family $N_\iota^{e_\iota}y_\iota$ has height at most $c'$.
\item If there are $H\neq0$ and reals $\alpha$, $e_\ell$ of any sign with $\abs{\sigma H}\le e^\alpha$
for all $\sigma$, $\norm{Hy_\iota}_\iota\le e^{e_\ell}$ for all $\iota\mid\ell$ and
$\alpha+\sum_{\ell\in T}e_\ell\le c$ for all finite sets $T$ of primes, then $h(y)\le c$.
\item If $H\neq0$ and $\abs{\sigma H}\le e^c$ for all $\sigma$, then the constant family $H^{-1}$
has height at most $c$.
\end{enumerate}
\end{lemma}
\lean{New.HeightLe.mono, New.HeightLe.mul, New.HeightLe.prod, New.HeightLe.pow, New.HeightLe.rpow_mul, New.HeightLe.of_mul_le, New.HeightLe.of_le, New.HeightLe.inv_const}

\begin{proof}
(a) Keep $H,\alpha,h$. (b) Multiply the multipliers and add $\alpha$ and the $h_\ell$. (c) A
positive integral power $(N_\iota^{e_\iota})^{\mathrm{den}(e_\iota)}$ is an integral power of
$N_\iota$, a unit at $\ell$, so $\norm{N_\iota^{e_\iota}}_\iota=1$; apply (a). (d) Take
$h_\ell=(e_\ell)_+/\log\ell$; then $\sum_{\ell\in T}h_\ell\log\ell$ is the sum of the $e_\ell$
over the $\ell\in T$ with $e_\ell\ge0$, which is at most $c-\alpha$ by hypothesis. (e) Apply (d)
with $e_\ell=0$.
\end{proof}

\begin{proposition}[Product formula]\label{prop:height-nonneg}
If the constant family $1$ has height at most $c$, then $c\ge0$. Consequently, if $z\in\C^\times$,
the constant family $z$ has height at most $c$, and $\abs{\sigma(z)}\le e^{c'}$ for every
automorphism $\sigma$ of $\C$, then $-c\le c'$.
\end{proposition}
\lean{New.log_product_formula, New.HeightLe.nonneg_of_one, New.HeightLe.neg_le_of_norm_map_le}

\begin{proof}
Let $H,\alpha,h$ witness $h(1)\le c$. For every $\ell$ and every isomorphism $\iota\colon\C\to\Qlbar$
we have $\abs{\iota H}_\ell\le\ell^{h_\ell}$. Applied with $\ell=2$ this bound is uniform in $\iota$.
Hence $H$ is algebraic: otherwise, fixing $t\in\overline{\Q}_2$ transcendental over $\Q$, for each
$k$ the field isomorphism $\Q(H)\to\Q(2^{-k}t)$ with $H\mapsto2^{-k}t$ extends, by extending
transcendence bases and passing to algebraic closures, to an isomorphism $\iota\colon\C\to
\overline{\Q}_2$, and $\abs{\iota H}_2=2^k\abs t_2$ is unbounded in $k$. Let
$F=\Q(H)$, of degree $n$, and let $q=\Nm_{F/\Q}(H)\in\Q^\times$. Every embedding of $F$ into $\C$ or
into $\Qlbar$ extends to an automorphism of $\C$, respectively to an isomorphism $\C\to\Qlbar$, so
\[
  \log\abs q\le n\alpha,\qquad \log\abs q_\ell\le nh_\ell\log\ell\quad\text{for every prime }\ell,
\]
the norm being the product of the $n$ conjugates. By the product formula for $\Q$, taken over a finite
set $T$ of primes containing those that divide the numerator or the denominator of $q$,
\[
  0=\log\abs q+\sum_{\ell\in T}\log\abs q_\ell\le n\Bigl(\alpha+\sum_{\ell\in T}h_\ell\log\ell\Bigr)
  \le nc.
\]
For the second statement, \cref{lem:height-calculus}(e) gives $h(z^{-1})\le c'$, so
$h(1)=h(z^{-1}z)\le c'+c$ by part (b), and the first statement applies.
\end{proof}

\subsection{Colength}\label{ss:colength}
Let $\OO$ be a commutative ring and $V$ an $\OO$-module.

\begin{definition}\label{def:colength}
Let $M,N\subseteq V$ be submodules and $z\in\OO$. We say that \emph{the colength of $N$ in $M$
divides $z$} if for every finite family $\Phi_1,\dots,\Phi_n$ of elements of $M$ there is a matrix
$u\in M_n(\OO)$ with $\det u\mid z$ such that $\sum_k u_{ik}\Phi_k\in N$ for every $i$.
\end{definition}
\lean{New.ColengthDvd}

No inclusion $N\subseteq M$ is assumed. Over a valuation ring the condition says that $N\cap M$ has
colength at most $v(z)$ in $M$. The following properties follow directly from the definition.

\begin{lemma}\label{lem:colength}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $M\subseteq N$, the colength of $N$ in $M$ divides every $z$; if it divides $z$ and $z\mid z'$,
it divides $z'$.
\item If the colength of $N$ in $M$ divides $z$ and that of $P$ in $N$ divides $a$, then that of $P$
in $M$ divides $za$.
\item Let $f\colon U\to V$ be linear and $M',N'\subseteq U$ with $f(M')\subseteq M$ and
$\{x\in M':f(x)\in N\}\subseteq N'$. If the colength of $N$ in $M$ divides $z$, so does that of $N'$
in $M'$.
\item Let $f\colon V\to U$ be linear and $M',N'\subseteq U$ with $M'\subseteq f(M)+N'$ and
$f(N)\subseteq N'$. If the colength of $N$ in $M$ divides $z$, so does that of $N'$ in $M'$.
\end{enumerate}
\end{lemma}
\lean{New.ColengthDvd.of_le, New.ColengthDvd.of_dvd, New.ColengthDvd.trans, New.ColengthDvd.comap, New.ColengthDvd.map}

\begin{proof}
(a) If $M\subseteq N$, the identity matrix carries every family of $M$ into $N$, and its determinant $1$ divides every $z$. If $\det u\mid z$ and $z\mid z'$, then $\det u\mid z'$.

(b) Let $\Phi_1,\dots,\Phi_n\in M$, and let $u$ with $\det u\mid z$ carry them into $N$: $\Psi_i=\sum_ku_{ik}\Phi_k\in N$. Let $u'$ with $\det u'\mid a$ carry the family $\Psi$ into $P$. Then $u'u$ carries $\Phi$ into $P$, and $\det(u'u)=\det u'\det u$ divides $az$.

(c) Let $\Phi_1,\dots,\Phi_n\in M'$. Their images $f(\Phi_k)$ lie in $M$, so some $u$ with $\det u\mid z$ has $\sum_ku_{ik}f(\Phi_k)\in N$. By linearity this is $f(\sum_ku_{ik}\Phi_k)$, and $\sum_ku_{ik}\Phi_k\in M'$; by the hypothesis it lies in $N'$.

(d) Let $\Phi'_1,\dots,\Phi'_n\in M'$ and write $\Phi'_k=f(\Phi_k)+\Psi_k$ with $\Phi_k\in M$, $\Psi_k\in N'$. Some $u$ with $\det u\mid z$ has $\sum_ku_{ik}\Phi_k\in N$; then $\sum_ku_{ik}\Phi'_k=f(\sum_ku_{ik}\Phi_k)+\sum_ku_{ik}\Psi_k$ lies in $f(N)+N'\subseteq N'$.
\end{proof}

\subsection{Twisted lattices}\label{ss:twisted-lattices}
For a family $w_1,\dots,w_n$ of vectors of a complex inner product space we write
$\operatorname{Gram}(w)=\det(\langle w_i,w_k\rangle)_{i,k}$. All inner products are linear in the
second variable.

\begin{definition}\label{def:twisted-lattice}
Let $V$ be a complex vector space and $T$ a set with a distinguished element $1$, whose elements we
call \emph{twists}. A \emph{twisted lattice} $L$ on $V$ consists of
\begin{enumerate}[label=\textup{(\roman*)}]
\item for each $\xi\in T$ a complex inner product space $V_\xi$ and a linear map $\Theta_\xi\colon
V\to V_\xi$;
\item for each prime $\ell$ a subset of $T$, the twists \emph{allowed} at $\ell$;
\item for each $\xi\in T$ and each prime place $\iota$ an $\OO_\iota$-submodule
$\Lambda_{\xi,\iota}\subseteq V_\xi$, the vectors \emph{integral at $\iota$}, such that
$\norm{\langle\varphi,\varphi'\rangle}_\iota\le1$ whenever $\xi$ is allowed at the prime of $\iota$,
$\varphi\in\Lambda_{\xi,\bar\iota}$ and $\varphi'\in\Lambda_{\xi,\iota}$;
\item a finite set $C$, a linear map $\operatorname{coord}\colon V_1\to\C^C$ and a positive definite
rational matrix $\Gamma\in M_C(\Q)$ with $\langle\varphi,\varphi'\rangle
={}^t\overline{\operatorname{coord}(\varphi)}\,\Gamma\,\operatorname{coord}(\varphi')$ for
$\varphi,\varphi'\in V_1$.
\end{enumerate}
A vector $y\in V$ is \emph{integral at $\iota\mid\ell$} if $\Theta_\xi(y)\in\Lambda_{\xi,\iota}$ for
every twist $\xi$ allowed at $\ell$; these vectors form an $\OO_\iota$-submodule $V_\iota^{\rm int}$
of $V$.
\end{definition}
\lean{New.TwistedLattice, New.TwistedLattice.integralVectors}

For an automorphism $\sigma$ of $\C$ and $y\in V$ let $\sigma\Theta_1y\in\C^C$ be the coordinate
vector of $\Theta_1y$ with $\sigma$ applied to each entry, and
$\norm{\Theta_1y}_\sigma^2={}^t\overline{\sigma\Theta_1y}\,\Gamma\,\sigma\Theta_1y$. Since $\Gamma$ is
rational, these are the norms of the Galois conjugates of $\Theta_1y$ for the rational structure given
by the coordinates.

\begin{definition}\label{def:index-covolume}
Let $y=(y_i)_{i\in S}$ be a finite family in $V$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The family has \emph{index at most $\delta$} if there are reals $\delta_\ell\ge0$, one for each
prime, with $\sum_{\ell\in U}\delta_\ell\log\ell\le\delta$ for every finite set $U$ of primes, and for
every prime place $\iota\mid\ell$ a matrix $u\in M_S(\OO_\iota)$ with
$\norm{\det u}_\iota\ge\ell^{-\delta_\ell}$ and $\sum_ku_{ik}y_k\in V^{\rm int}_\iota$ for all $i$.
\item The family has \emph{covolume at most $c$} if for every automorphism $\sigma$ of $\C$,
\[
  \bigl\lvert\det\bigl({}^t\overline{\sigma\Theta_1y_i}\,\Gamma\,\sigma\Theta_1y_k\bigr)_{i,k}\bigr\rvert
  \le e^c.
\]
\item For $\xi\in T$, when $V$ is a finite-dimensional inner product space, the \emph{volume}
$Z(\xi)=\det(\Theta_\xi^*\Theta_\xi)$ is the Gram determinant of the images under $\Theta_\xi$ of an
orthonormal basis of $V$.
\end{enumerate}
\end{definition}
\lean{New.TwistedLattice.IndexLe, New.TwistedLattice.CovolumeLe, New.TwistedLattice.volume}

Note that the matrix $u$ in (i) is the same for all twists allowed at $\ell$: the index measures one
integral structure, read through all allowed twists at once, and the covolume refers to the trivial
twist alone. If $\Theta_\xi$ is injective then $Z(\xi)\neq0$, and for any basis $w$ of $V$
\begin{equation}\label{eq:gram-volume}
  \operatorname{Gram}(\Theta_\xi w)=Z(\xi)\operatorname{Gram}(w).
\end{equation}
\lean{New.TwistedLattice.volume_eq_det_adjoint_comp, New.TwistedLattice.volume_ne_zero}

\begin{lemma}\label{lem:index-calculus}
Let $L$ be a twisted lattice on $V$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $y$ has index at most $\delta$ and $y'$ has index at most $\delta'$, the union of the two
families has index at most $\delta+\delta'$.
\item Let $\Sigma$ be a finite set, and for $s\in \Sigma$ let $A_s\subseteq V$ be a set every finite family of
which has index at most $\delta$. A finite family each member of which lies in some $A_s$ has index
at most $\#\Sigma\cdot\delta$.
\item Let $\delta_\ell\ge0$ with $\sum_{\ell\in U}\delta_\ell\log\ell\le\delta$ for all finite $U$.
If for every prime place $\iota\mid\ell$ the family $y$ lies in an $\OO_\iota$-submodule $M$ such that
the colength of $V^{\rm int}_\iota$ in $M$ divides $\ell^j$ for some integer $j\le\delta_\ell$, then
$y$ has index at most $\delta$.
\end{enumerate}
\end{lemma}
\lean{New.TwistedLattice.IndexLe.sumElim, New.TwistedLattice.indexLe_card_mul, New.TwistedLattice.indexLe_of_colengthDvd}

\begin{proof}
(a) Add the numbers $\delta_\ell$ and put the two matrices in diagonal blocks. (b) Sort the family by
the first $s$ whose set contains the member and apply (a) $\#\Sigma-1$ times. (c) The colength condition
provides, at each $\iota\mid\ell$, a matrix $u$ over $\OO_\iota$ with $\det u\mid\ell^j$, carrying $y$
into $V^{\rm int}_\iota$; then $\norm{\det u}_\iota\ge\ell^{-j}\ge\ell^{-\delta_\ell}$.
\end{proof}

\begin{lemma}[Hadamard and Fischer]\label{lem:hadamard}
If $\norm{\Theta_1z_i}_\sigma^2\le e^h$ for $i=1,\dots,n$ and every automorphism $\sigma$, then
$z_1,\dots,z_n$ has covolume at most $nh$. If moreover $y$ has covolume at most $c$, then the union of
$y$ and $z$ has covolume at most $c+nh$.
\end{lemma}
\lean{New.TwistedLattice.covolumeLe_of_normSqAt_le, New.TwistedLattice.CovolumeLe.sumElim}

\begin{proof}
The matrices in \cref{def:index-covolume}(ii) are Gram matrices for the positive definite form
$\Gamma$. Hadamard's inequality bounds such a determinant by the product of the diagonal entries, and
Fischer's inequality bounds the determinant of a block matrix by the product of the determinants of
its diagonal blocks.
\end{proof}

\begin{lemma}\label{lem:gram-conjugates}
If $y$ has covolume at most $c$, then $\abs{\sigma\operatorname{Gram}(\Theta_1y)}\le e^c$ for every
automorphism $\sigma$ of $\C$.
\end{lemma}
\lean{New.TwistedLattice.map_inner_lift_one, New.TwistedLattice.CovolumeLe.norm_map_det_gram_le}

\begin{proof}
Let $\sigma'(z)=\overline{\sigma(\bar z)}$. As $\Gamma$ is rational,
$\sigma\langle\Theta_1v,\Theta_1w\rangle={}^t\overline{\sigma'\Theta_1v}\,\Gamma\,\sigma\Theta_1w$.
Hence $\sigma\operatorname{Gram}(\Theta_1y)$ is the determinant of a pairing between the families
$\sigma'\Theta_1y$ and $\sigma\Theta_1y$ under $\Gamma$. By the Cauchy--Schwarz inequality in the
exterior power, its square is at most the product of the Gram determinants of the two families, each
at most $e^c$.
\end{proof}

\begin{lemma}\label{lem:gram-valuation}
Let $\iota\mid\ell$ and let $\xi$ be allowed at $\ell$. Let $y_1,\dots,y_n$ have index at most
$\delta$, witnessed by $\delta_\ell$ and matrices $u$ at $\iota$ and $u'$ at $\bar\iota$. Let
$\gamma\in\C$ be such that $\gamma\,\Theta_\xi z_i$ is integral both at $\iota$ and at $\bar\iota$ for
$i=1,\dots,n'$. Then
\[
  \bigl\lVert\abs\gamma^{2n'}\operatorname{Gram}\bigl(\Theta_\xi(y,z)\bigr)\bigr\rVert_\iota
  \le\ell^{2\delta_\ell},
\]
where $(y,z)$ is the family $y_1,\dots,y_n,z_1,\dots,z_{n'}$.
\end{lemma}
\lean{New.TwistedLattice.norm_det_mul_det_gram_le_one, New.TwistedLattice.exists_matrix_elim_mem_lattice, New.TwistedLattice.norm_pow_mul_det_gram_le}

\begin{proof}
Let $v$ be the block diagonal matrix with blocks $u$ and $\gamma\cdot1_{n'}$, and $v'$ the one with
blocks $u'$ and $\gamma\cdot1_{n'}$. Then $v$ carries $\Theta_\xi(y,z)$ into $\Lambda_{\xi,\iota}$
and $v'$ carries it into $\Lambda_{\xi,\bar\iota}$. By \cref{def:twisted-lattice}(iii), the entries of
${}^t\bar v'\,\bigl(\langle\Theta_\xi w_i,\Theta_\xi w_k\rangle\bigr)\,v$ are integral at $\iota$, so
$\norm{\overline{\det v'}}_\iota\norm{\operatorname{Gram}}_\iota\norm{\det v}_\iota\le1$. Here
$\norm{\overline{\det v'}}_\iota=\norm{\det v'}_{\bar\iota}\ge\ell^{-\delta_\ell}\norm\gamma^{n'}_{\bar\iota}$
and $\norm{\det v}_\iota\ge\ell^{-\delta_\ell}\norm\gamma^{n'}_\iota$, while
$\norm{\abs\gamma^2}_\iota=\norm{\bar\gamma}_\iota\norm\gamma_\iota
=\norm\gamma_{\bar\iota}\norm\gamma_\iota$.
\end{proof}

\begin{corollary}\label{cor:height-gram}
Let $y_1,\dots,y_n$ have index at most $\delta$. For each prime place $\iota$ let $\xi_\iota$ be a
twist allowed at the prime of $\iota$ and $\gamma_\iota\in\C$ such that $\gamma_\iota\Theta_{\xi_\iota}
z_i$ is integral at $\iota$ and at $\bar\iota$ for all $i$. Then the family
$\abs{\gamma_\iota}^{2n'}\operatorname{Gram}(\Theta_{\xi_\iota}(y,z))$ has height at most $2\delta$.
\end{corollary}
\lean{New.TwistedLattice.heightLe_pow_mul_det_gram}

\begin{proof}
The matrices of the index at $\iota$ and at $\bar\iota$ both serve for the twist $\xi_\iota$, since
$\iota$ and $\bar\iota$ lie over the same prime and these matrices do not depend on the twist. Apply
\cref{lem:gram-valuation} and \cref{lem:height-calculus}(d) with $H=1$, $\alpha=0$ and
$e_\ell=2\delta_\ell\log\ell$.
\end{proof}

\subsection{A twist for each prime}\label{ss:twist-for-each-prime}

\begin{theorem}\label{thm:twist-for-each-prime}
Let $L$ be a twisted lattice on a finite-dimensional complex inner product space $V$, with all maps
$\Theta_\xi$ injective. Let $y_1,\dots,y_n,z_1,\dots,z_{n'}$ be a basis of $V$, and for each prime
place $\iota$ let $\xi_\iota$ be a twist allowed at the prime of $\iota$. Suppose that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $y$ has covolume at most $c$ and index at most $\delta$;
\item for each twist $\xi$ there is $\gamma(\xi)\neq0$ such that $\gamma(\xi)\Theta_\xi z_i$ is
integral at every prime place $\iota\mid\ell$ for which $\xi$ is allowed at $\ell$;
\item $\norm{\Theta_1z_i}_\sigma^2\le e^{b_{\rm short}}$ for all $i$ and all automorphisms $\sigma$
of $\C$;
\item the families $\abs{\gamma(\xi_\iota)}^{-2}$ and $Z(1)/Z(\xi_\iota)$ have heights at most
$b_{\rm den}$ and $b_{\rm vol}$ respectively.
\end{enumerate}
Then
\[
  c+2\delta+n'(b_{\rm short}+b_{\rm den})+b_{\rm vol}\ge0.
\]
\end{theorem}
\lean{New.TwistedLattice.covolume_add_index_nonneg}

\begin{proof}
Write $w=(y,z)$ and $\operatorname{Gram}(\xi)=\operatorname{Gram}(\Theta_\xi w)$. By
\eqref{eq:gram-volume}, for every $\iota$,
\[
  \operatorname{Gram}(1)=\abs{\gamma(\xi_\iota)}^{2n'}\operatorname{Gram}(\xi_\iota)\cdot
  \bigl(\abs{\gamma(\xi_\iota)}^{-2}\bigr)^{n'}\cdot\frac{Z(1)}{Z(\xi_\iota)}.
\]
By \cref{cor:height-gram}, (iv) and \cref{lem:height-calculus}(b), the constant family
$\operatorname{Gram}(1)$ has height at most $2\delta+n'b_{\rm den}+b_{\rm vol}$. It is nonzero, since
$\Theta_1$ is injective and $w$ is a basis. By (i), (iii) and \cref{lem:hadamard}, the family $w$ has
covolume at most $c+n'b_{\rm short}$, so $\abs{\sigma\operatorname{Gram}(1)}\le e^{c+n'b_{\rm short}}$
for every $\sigma$ by \cref{lem:gram-conjugates}. \Cref{prop:height-nonneg} gives
$-(2\delta+n'b_{\rm den}+b_{\rm vol})\le c+n'b_{\rm short}$.
\end{proof}

In the application (\cref{thm:C}) the space $V$ is the space of target forms, $\Theta_\xi$ is a chain
of $m$ theta lifts twisted by $\xi$, the family $y$ consists of the images of short integral source
forms, the $z_i$ are auxiliary forms completing it to a basis, and $\xi_\iota$ is a twist chosen for
each prime so that the height of $Z(1)/Z(\xi_\iota)$ is at most about $-\dimT\,\hmain$.

\section{The parameters and the data}\label{sec:data}

The argument works at one length $x$ of the prime sum at a time. For each large integer $x$ it
fixes a family of objects, the \emph{data}: three scales $x\le x_1\le b$, ranks, a CM field $E$,
two sets of infinite places of $E$ with weights, and three primes. This section defines them,
records their sizes and proves that they exist for every large $x$.

\subsection{The parameters}\label{ss:parameters}

\begin{definition}\label{def:parameters}
The \emph{parameters} are an integer $q_0$ divisible by $18480=2^4\cdot3\cdot5\cdot7\cdot11$ and a
prime $d$ with $d\equiv q_0/2-1\pmod{q_0}$. We put $K=\Q(\sqrt{-d})\subset\C$ and let
$\chiK=(\,\cdot\,/d)$.
\end{definition}
\lean{New.Parameters}

The congruence says that $q_0\mid2(d+1)$ and $q_0\nmid d+1$, that is, $d+1$ is an odd multiple of
$q_0/2$. The parameters are fixed throughout; constants that depend on them only are called
\emph{constants}. Since $16\mid q_0$, we have $8\mid d+1$, so $d\equiv7\pmod8$; in particular
$d\equiv3\pmod4$ and $\chiK$ is the character of $K$. Moreover $2(d+1)\ge q_0\ge18480$, so $d>64$.

For $s\ge1$ let $l_0(s)=3^{\lfloor\log_3s\rfloor+4}$, the least power of $3$ exceeding $27s$; then
$27s<l_0(s)\le81s$. Put
\[
  T(s)=3\,l_0(s)\,2^s,\qquad q_1=q_1(s)=q_0\,T(s),\qquad q_2=q_2(s)=(q_0d)^{s+6}.
\]
\lean{New.l₀, New.towerDeg, New.Parameters.q₁, New.Parameters.q₂}

\begin{lemma}\label{lem:split-primes}
Let $p$ be a prime dividing $q_1$. Then $p$ divides $(d+1)/4$ and $\chiK(p)=1$; that is, $p$ splits
in $K$. Consequently every prime $p$ with $\chiK(p)\neq1$ satisfies $p\ge13$. Moreover $q_1$ is prime
to $d$, and $q_1d\mid q_2$.
\end{lemma}
\lean{New.Parameters.dvd_d_add_one_div_four_of_dvd_q₁, New.Parameters.chiK_eq_one_of_dvd, New.Parameters.thirteen_le_of_chiK_ne_one, New.Parameters.coprime_q₁_d, New.Parameters.q₁_mul_d_dvd_q₂}

\begin{proof}
The primes dividing $T(s)$ are $2$ and $3$, which divide $q_0$, so the primes dividing $q_1$ are those
dividing $q_0$. Since $d+1$ is an odd multiple of $q_0/2$ and $8\mid q_0/2$, every prime dividing
$q_0$ divides $(d+1)/4$ (for $p=2$ because $16\mid q_0$). For $p=2$, $\chiK(2)=1$ since
$d\equiv7\pmod8$. For odd $p$, quadratic reciprocity and $d\equiv3\pmod4$ give
$\bigl(\frac pd\bigr)=\bigl(\frac{-d}{p}\bigr)$, and $-d\equiv1\pmod p$. The primes below $13$ divide
$18480$, hence $q_1$, and split. If $d\mid q_1$ then $\chiK(d)=1$, which is false.
\end{proof}

\subsection{The field \texorpdfstring{$E$}{E} and its infinite places}\label{ss:field-E}
Fix $s\ge1$. Let $E=K(\zeta)$, where $\zeta$ is a primitive root of unity of order $q_1$.

\begin{proposition}\label{prop:field-E}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The cyclotomic polynomial of order $q_1$ is irreducible over $K$; thus
$\Gal(E/K)\cong(\Z/q_1\Z)^\times$, $a\mapsto(\zeta\mapsto\zeta^a)$. The field $E$ embeds into
$\Q(\zeta_{q_1d})$, so it is abelian over $\Q$, and it is a CM field.
\item The infinite places of $E$ form a group $\Phi$ isomorphic to $\Gal(E/K)\cong(\Z/q_1\Z)^\times$:
fix an embedding $\iota_0\colon E\to\C$ over $K$; the place attached to $g\in\Gal(E/K)$ is that of
$\iota_0\circ g$. The embeddings $\Phi_v=\iota_0\circ g_v$, one for each place $v$, form a CM type.
For an integer $\nu$ prime to $q_1$ we write $\nu\in\Phi$ for the place of the class of $\nu$; thus the
automorphism attached to $\nu$ maps $\zeta$ to $\zeta^\nu$.
\item $E$ has $f=T(s)\totient(q_0)$ infinite places, and exactly $T(s)$ of them have class $1$ modulo
$q_0$.
\item Every root of unity of $E$ is a power of $\zeta$.
\item For $y\in E$, $\prod_{v\in\Phi}\Phi_v(y)=\Nm_{E/K}(y)$.
\end{enumerate}
\end{proposition}
\lean{New.Parameters.irreducible_cyclotomic, New.Parameters.toCycloField, New.Parameters.galOfPlace, New.Parameters.placeMulEquiv, New.Parameters.numInfPlaces_E, New.Parameters.card_placeClass_eq_one_eq_towerDeg, New.Parameters.exists_zeta_pow_eq, New.Parameters.prod_phi_eq_norm}

\begin{proof}
(a) Since $q_1$ is prime to $d$, the field $\Q(\zeta_d,\zeta_{q_1})$ has degree $\totient(d)\totient(q_1)$
over $\Q$, so the cyclotomic polynomial of order $q_1$ is irreducible over $\Q(\zeta_d)$, which
contains $K$ (by the Gauss sum $\sqrt{-d}=\sum_{a\bmod d}\chiK(a)\zeta_d^a$, as $d\equiv3\pmod4$).
Irreducibility over $K$ follows. The element $\zeta_{q_1d}^d$ is a primitive $q_1$-th root of unity
and $\zeta_{q_1d}^{q_1}$ a primitive $d$-th root of unity, which gives the embedding. A totally
imaginary quadratic extension of the totally real subfield of an abelian field is CM.
(b) is the transport of the group structure. (c) The number of places is
$[E:K]=\totient(q_1)$, and $\totient(q_1)=T(s)\totient(q_0)$ because every prime dividing $T(s)$
divides $q_0$; equivalently $\Phi_{q_1}(X)=\Phi_{q_0}(X^{T(s)})$ for the cyclotomic polynomials.
The reduction $(\Z/q_1)^\times\to(\Z/q_0)^\times$ is onto, with kernel of order $T(s)$.
(d) A root of unity $y\in E$ satisfies $y^{q_1d}=1$ through the embedding of (a). If $y^{q_1}\neq1$,
then $y^{q_1}$ has order $d$, and $E$ would contain $\Q(\zeta_d,\zeta_{q_1})$, of degree
$\totient(d)\totient(q_1)>2\totient(q_1)=[E:\Q]$ as $d>64$. (e) The norm is the product of the
conjugates $g(y)$, $g\in\Gal(E/K)$, and $\iota_0(g_v(y))=\Phi_v(y)$.
\end{proof}

We write $\Phi_a\subseteq\Phi$ for the set of places of class $1$ modulo $q_0$, the
\emph{$a$-places}; by (c), $\#\Phi_a=T(s)$ and $f=\#\Phi_a\cdot\totient(q_0)$. For $\nu\in\Z$ prime to
$q_1$ and $\tau\in\Phi$ we write $-\nu\tau$ for the product in $\Phi$ of the place $-\nu$ and
$\tau$; for $\nu$ not prime to $q_1$ we let $-\nu\tau=\tau$ (the convention plays no role, since such
$\nu$ will carry the weight zero).
\lean{New.Data.aPlaces, New.Parameters.placeOfInt, New.Data.card_aPlaces, New.Data.f_eq_card_aPlaces_mul}

Let $\gamma$ be Euler's constant, $\mathrm{rd}_E=\abs{\disc E}^{1/[E:\Q]}$ the root discriminant, and
\begin{equation}\label{eq:Omega}
  \Omega=\exp\Bigl(\gamma-\re\frac{L'}{L}(1,\chiK)\Bigr)\frac{2\pi}{\mathrm{rd}_E}.
\end{equation}
This number enters through the Chowla--Selberg formula for the periods of the CM elliptic curves
used in \cref{part:derivatives}; the constant $\gamma-\re\frac{L'}{L}(1,\chiK)$ is $-1-c_1$ by
\cref{sec:transform}, with $c_1=\re G_1(1)$ formed with this $d$.
\lean{New.Parameters.bigOmega, New.re_logDerivMean_one}

\subsection{Sparse sets of places}\label{ss:sparse}
The places of weight $b$ will be chosen so that no prime $\ell$ links three of them by powers of
$\ell$. For a prime $\ell$ write $q_1^{(\ell)}$ for the part of $q_1$ prime to $\ell$.

\begin{definition}\label{def:sparse}
A set $S\subseteq\Phi$ is \emph{sparse for the primes up to $L$} if there are no prime $\ell\le L$,
integers $0<i<j<l_0(s)$, signs $\epsilon,\epsilon'\in\{\pm1\}$ and places $\sigma,\tau,\rho\in S$
(not necessarily distinct) with
\[
  \tau/\sigma\equiv\epsilon\,\ell^i\quad\text{and}\quad\rho/\sigma\equiv\epsilon'\,\ell^j
  \pmod{q_1^{(\ell)}}.
\]
\end{definition}
\lean{New.Parameters.IsSparse}

\begin{lemma}[Behrend's sets]\label{lem:behrend}
Let $n,H,L\ge1$ and let $o$ be an integer with $(LH)^n\le o$. There is a set $S$ of at least
$H^n/(nH^2)$ integers in $[0,o)$ such that a congruence
$(\alpha+\alpha')e_2\equiv\alpha e_1+\alpha'e_3\pmod o$ with $e_1,e_2,e_3\in S$, integers
$\alpha,\alpha'>0$ and $\alpha+\alpha'\le L$ forces $e_1=e_2=e_3$.
\end{lemma}
\lean{New.exists_three_term_free, New.eq_of_add_mul_eq_of_sum_sq_eq}

\begin{proof}
The vectors of $\{0,\dots,H-1\}^n$ have squared lengths in $[0,nH^2)$, so some sphere
$\sum_lv_l^2=k$ contains at least $H^n/(nH^2)$ of them. Let $S$ be the set of integers whose digits in
base $LH$ form such a vector $v$: $e=\sum_lv_l(LH)^l$. These lie in $[0,o)$. In a congruence as in the
statement both sides, $(\alpha+\alpha')e_2$ and $\alpha e_1+\alpha'e_3$, have digits below $LH$ in
every position (their digit vectors are $(\alpha+\alpha')v$ and $\alpha u+\alpha'w$, with entries
$<LH$) and lie in $[0,o)$; so the congruence is an equality of digit vectors,
$(\alpha+\alpha')v=\alpha u+\alpha'w$. Then $v$ is a proper convex combination of $u$ and $w$, and
all three have the same length; strict convexity of the sphere, in the form
$\alpha\alpha'\abs{u-w}^2=(\alpha+\alpha')(\alpha\abs u^2+\alpha'\abs w^2)-\abs{\alpha u+\alpha'w}^2=0$,
gives $u=v=w$.
\end{proof}

\begin{proposition}\label{prop:sparse}
Let $n\ge1$ and $W\ge1$ with $W\le2^s\le W^n$, $(2l_0)^n\le W$ and $3l_0n2^n\le W^3$, where
$l_0=l_0(s)$, and let $L$ satisfy $2l_0(L+1)<2^s$. There is a set $S\subseteq\Phi$ of places of
class $-1$ modulo $q_0$ with $T(s)\le\#S\cdot W^6$ that is sparse for the primes up to $L$.
\end{proposition}
\lean{New.Parameters.exists_orderOf_placeClass_eq, New.Parameters.exists_large_isSparse, New.Parameters.exists_isSparse, New.two_pow_le_of_pow_eq_one, New.modEq_orderOf_of_div_pow_eq, New.Parameters.placeClass_sq_eq}

\begin{proof}
Write $q_0=2^vu$ with $u$ odd, so $v\ge4$. The integer $g=1+3l_0q_0=1+2^v(3l_0u)$ has order exactly
$2^s$ modulo $2^{s+v}$, which divides $q_1$. Choose $H=2^k$ with $H^n\le2^s/W<(2H)^n$; then $H\le W$
and $(2l_0H)^n\le2^s$. Let $S_0$ be a set as in \cref{lem:behrend} with $L=2l_0$ and $o=2^s$, the order
of $g$ modulo $2^{s+v}$, and let $S$ consist of the places $-g^e$, $e\in S_0$. These are distinct
modulo $2^{s+v}$, and of class $-1$ modulo $3l_0q_0$, hence modulo $q_0$. The count
$\#S\ge H^n/(nH^2)\ge2^s/(W\cdot2^nnW^2)$ gives $T(s)=3l_0 2^s\le\#S\cdot W^6$ by the hypotheses.

Suppose $\sigma=-g^{e_1}$, $\tau=-g^{e_2}$, $\rho=-g^{e_3}$ violate sparseness for $\ell,i,j$. If
$\ell=2$, then modulo $3^{\lfloor\log_3s\rfloor+5}=3l_0$, which divides $q_1^{(2)}$, all places of $S$
are $\equiv-1$, so $\tau/\sigma\equiv1$, and squaring $\tau/\sigma\equiv\pm2^i$ gives $4^i\equiv1$;
but $4=1+3$ has order $l_0>i$ modulo $3l_0$. If $\ell$ is odd, squaring the two congruences modulo
$2^{s+v}$, which divides $q_1^{(\ell)}$, gives
\[
  (g^{e_2-e_1})^{2j}\equiv\ell^{2ij}\equiv(g^{e_3-e_1})^{2i}\pmod{2^{s+v}},
\]
hence $(2a+2i)e_2\equiv2ae_1+2ie_3\pmod{2^s}$ with $a=j-i>0$, and $2a+2i=2j\le2l_0$. By
\cref{lem:behrend}, $e_1=e_2=e_3$, so $\tau=\sigma$ and $\ell^{2i}\equiv1\pmod{2^{s+1}}$. By the
lifting-the-exponent lemma at the prime $2$, if $\ell$ is odd and $\ell^o\equiv1\pmod{2^{s+1}}$ with
$o\ge1$, then $2^s$ divides $(\ell-1)o$ or $(\ell+1)o$, and hence $2^s\le(\ell+1)o$. With $o=2i$ this
gives $2^s\le(\ell+1)\,2i\le(L+1)\,2l_0$, against the hypothesis.
\end{proof}

\subsection{The data}\label{ss:data}

\begin{definition}\label{def:data}
The \emph{data} for the parameters consist of the following objects.
\begin{enumerate}[label=\textup{(D\arabic*)}]
\item \emph{Scales:} integers $x\le x_1\le b$ such that
\[
  (\log b)^{100}\le x,\quad x^{10^6}\le x_1,\quad x_1^{10^6}\le b,\quad(\log x_1)^6\le\log b,\quad
  \log\log b\ge10^{12}C_0,
\]
where $C_0$ is the constant of \cref{rem:constant-bound}; and $q_1x_1\mid b$.
\item \emph{Ranks:} a power $m=2^{e+1}$ of $2$ with $m\in[\sqrt x,2\sqrt x]$, a power $r$ of $3$ with
$r\in[x^5,3x^5]$, and the exponent $s=22(e+1)$, so that $2^s=m^{22}$; we require $s\le32\log x$. We
put $k=r+1-m$, $t=5r$, $n_j=k+j(t+1)$, $\Delta=2r^8$ (the \emph{gap}) and $a=xb$ (the \emph{long
order}).
\item \emph{Places and weights:} the field $E$ of \cref{ss:field-E} for this $s$, and a set
$\Phib\subseteq\Phi$ of places of class $-1$ modulo $q_0$, the \emph{$b$-places}, with
$T(s)\le\#\Phib\cdot\log b$, sparse for the primes up to $kt$. The \emph{weight} of $\tau\in\Phi$ is
$\kappa(\tau)=b$ if $\tau\in\Phib$ and $\kappa(\tau)=a/x_1$ otherwise. For $j\ge0$ the \emph{lift
weights} are $\kappa_j(\tau)=\kappa(\tau)+(j+\tfrac12)\Delta$.
\item \emph{Primes:} distinct primes $p_0,p_1\equiv1\pmod{q_2^2}$ in $[b^{10},b^{11}]$ with
$M=p_0p_1=\pi_M\bar\pi_M$ for some $\bar\pi_M\in\OO_K$; and a prime $N\equiv1\pmod{q_2^2}$, the
\emph{level}, with $N=\pi_N\bar\pi_N$ for some $\pi_N\in\OO_E$ and
\[
  \log N_-\le\log N\le\log N_-+\sqrt{\log b},\qquad
  N_-=\bar\kappa^{\,m}\Bigl(\frac{M\,\mathrm{rd}_E}{2\pi}\Bigr)^{m-1}b^{-15/2},
\]
where $\bar\kappa$ is the geometric mean of the weights $\kappa(\tau)$ over all $f$ places.
\end{enumerate}
\end{definition}
\lean{New.Data, New.Data.k, New.Data.t, New.Data.n, New.Data.gap, New.Data.a, New.Data.weight_eq, New.Data.liftWeight, New.Parameters.logLevelMin}

The scales in (D1) are recorded with their logarithms; the inequalities between them are the only
facts about the scales that the argument uses. The weight $a/x_1$ is an integer since $q_1x_1\mid b$.

\begin{remark}\label{rem:constant-bound}
The constant $C_0$ is the sum of $q_0$, $2d+6$, $\abs{\gamma-\re\frac{L'}{L}(1,\chiK)}$, the sum of
$\abs{\log\abs{\Phi_{q_0}'(w)}}$ over the complex roots $w$ of the cyclotomic polynomial
$\Phi_{q_0}$, and a bound for the conjugates of the integral vacuum of \cref{part:derivatives}. It bounds
every constant that the argument meets. In particular $C_0\ge\max(64,q_0,d,\totient(q_0))$.
\end{remark}
\lean{New.Parameters.constantBound, New.Data.le_constantBound}

\begin{proposition}[Sizes]\label{prop:sizes}
For data as in \cref{def:data}:
\begin{center}
\begin{tabular}{lll}
\toprule
quantity & size & order in $x$\\
\midrule
$s$, $l_0$ & $s\le32\log x$, $27s<l_0\le81s$ & $0$\\
$\log x_1$, $\log b$ & $(\log x_1)^6\le\log b$, $(\log b)^{100}\le x$ & $\le1/100$\\
$m$ & $x\le m^2\le4x$ & $1/2$\\
$k$, $r$, $t$ & $k\le r\le2k$, $t=5r$ & $5$\\
$2^s$, $f$, $q_1$ & $x^{11}\le m^{22}=2^s\le f\le q_1\le x^{12}$ & $11$\\
$\mathrm{rd}_E$, $\Omega^{-1}$ & $x^{10}\le\mathrm{rd}_E\le x^{12}$, $1\le\Omega^{-1}\le x^{13}$ & $\approx11$\\
$\Delta$ & $2r^8$ & $40$\\
weights & $a/x_1\le\kappa(\tau)\le b$; $x^{999}\le a/x_1\le b/x^{999}$ & \\
$M$ & $b^{20}\le M\le b^{22}$ & \\
$N$ & $m\log b\le\log N\le30m\log b$; $N\ge b^{101}$ & \\
\bottomrule
\end{tabular}
\end{center}
Moreover $\log h_E\le x^{30}$ for the class number $h_E$ of $E$; the ranks $m$, $k$ are even and
$r$, $t$ odd; $q_1d\mid N-1$ and $q_1d\mid p_i-1$.
\end{proposition}
\lean{New.Data.x_pow_le_x₁, New.Data.x₁_pow_le_b, New.Data.logX₁_pow_le_logB, New.Data.logB_pow_le_x, New.Data.m_sq_mem_Icc, New.Data.r_le_two_mul_k, New.Data.f_mem_Icc, New.Data.q₁_le, New.Data.log_classNumber_le, New.Data.a_div_x₁_mem_Icc, New.Data.levelPrime_mem_Ioo, New.Data.bigOmega_le_one, New.Data.log_M_div_bigOmega_mem_Icc, New.Data.log_N_mem_Icc, New.Data.N_modEq_one, New.Data.r_odd, New.Data.m_even}

\begin{proof}
We go through the table; throughout, constants are at most $C_0$, and $C_0$ is negligible against $\log\log b$ by (D1).

\emph{Exponents and scales.} $s\le32\log x$ is required in (D2), and $27s<l_0\le81s$ holds by the choice of $l_0$ as the least power of $3$ above $27s$. The inequalities between $x$, $x_1$ and $b$ are those of (D1).

\emph{Ranks.} $m\in[\sqrt x,2\sqrt x]$ gives $x\le m^2\le4x$. As $m\ge2$, $k=r+1-m\le r$; as $r\ge x^5\ge4\sqrt x\ge2m$, $2k=2r+2-2m\ge r$. The number $t=5r$ is a definition. The ranks are even or odd as stated: $m=2^{e+1}$ is even, $r$ is a power of $3$ and odd, $k=(r+1)-m$ is even and $t=5r$ is odd.

\emph{The field.} By (D2), $2^s=m^{22}$, and $m^{22}\ge(\sqrt x)^{22}=x^{11}$. By \cref{prop:field-E}(c), $f=T(s)\totient(q_0)\ge T(s)=3l_02^s\ge2^s$, and $f=\totient(q_1)\le q_1$. Finally $q_1=3q_0l_02^s\le3q_0\cdot81s\cdot2^{22}x^{11}\le x^{12}$, because $q_0\le C_0$ and $s\le32\log x$. The different of $E$ is generated by
$\delta_E$ with $\abs{\delta_E}_v=A_vT(s)\sqrt d$ at every infinite place, $\abs{\log A_v}\le C_0$ (\cref{rem:delta-size}), and $\mathrm{rd}_E^{\,f}=\prod_v\abs{\delta_E}_v$ (\cref{prop:delta-E}); hence $\abs{\log\mathrm{rd}_E-\log(T(s)\sqrt d)}\le C_0$, and $x^{11}\le T(s)\le x^{11.5}$ gives $x^{10}\le\mathrm{rd}_E\le x^{12}$. By \eqref{eq:Omega},
$\Omega^{-1}=\mathrm{rd}_E\exp(-\gamma+\re\tfrac{L'}L(1,\chiK))/(2\pi)$, and the exponent is at most $C_0$ in absolute value; so $1\le\Omega^{-1}\le x^{13}$.

\emph{Class number.} By Minkowski's bound and a count of the ideals of bounded norm, $h_E\le(2^n\abs{\disc E})^{n+1}$ with $n=[E:\Q]=2f$, and $\abs{\disc E}=\mathrm{rd}_E^{\,2f}$; with $f\le x^{12}$ and $\log\mathrm{rd}_E\le12\log x$ this gives $\log h_E\le(2f+1)\,2f(\log2+12\log x)\le x^{30}$.

\emph{Gap and weights.} $\Delta=2r^8$ is a definition, and $r^8\in[x^{40},3^8x^{40}]$. The weights are $b$ and $a/x_1=xb/x_1$; as $x\le x_1$, $a/x_1\le b$. In logarithms, $\log(a/x_1)=\log x+\log b-\log x_1\ge(1-10^{-6})\log b\ge999\log x$, and $\log b-999\log x-\log(a/x_1)=\log x_1-1000\log x\ge0$, as $x^{10^6}\le x_1$; so $x^{999}\le a/x_1\le b/x^{999}$.

\emph{Primes.} The primes $p_0$, $p_1$ lie in $[b^{10},b^{11}]$ by (D4), so $b^{20}\le M\le b^{22}$. Since $p_i\equiv1$ and $N\equiv1$ modulo $q_2^2$, and $q_1d\mid q_2$ (\cref{lem:split-primes}), $q_1d$ divides $p_i-1$ and $N-1$.

\emph{The level.} By definition $\log N_-=m\log\bar\kappa+(m-1)\log(M\mathrm{rd}_E/2\pi)-\tfrac{15}2\log b$. Here $\log\bar\kappa\in[0,\log b]$, as every weight lies in $[1,b]$; and $\log(M\mathrm{rd}_E/2\pi)\in[19\log b,23\log b]$ by the bounds for $M$ and $\mathrm{rd}_E$. Hence $\log N_-\ge19(m-1)\log b-\tfrac{15}2\log b\ge m\log b$ for $m\ge2$, and $\log N_-\le m\log b+23(m-1)\log b\le24m\log b$. By (D4),
$\log N\in[\log N_-,\log N_-+\sqrt{\log b}]$, and $\sqrt{\log b}\le6m\log b$; so $m\log b\le\log N\le30m\log b$. As $m\ge\sqrt x\ge101$, $N\ge b^{101}$.
\end{proof}

\begin{remark}[Comparison of sizes]\label{rem:magnitudes}
Every quantity $F$ attached to the data that occurs in an inequality below has bounds
$e^{l}\le F\le e^{l'}$ in which $l$ and $l'$ are linear combinations of $\log x$, $\log x_1$,
$\log b$, $\log\log b$, $\log\log x_1$ and $C_0$; the bounds of products are the sums of the bounds,
and those of sums are the maxima (plus $1$ for upper bounds). An inequality $F\le G$ is then proved by
checking that the upper exponent of $F$ is below the lower exponent of $G$, a linear inequality in
these six quantities that follows from (D1). In the Lean development this comparison is automatic;
in the text we state the resulting inequalities and leave the arithmetic to the reader, indicating
the exponents where they are not evident.
\end{remark}
\lean{New.Data.HasLogBound, New.Data.le_of_hasLogBound, New.Data.scale_inequalities}

\subsection{Existence of the data}\label{ss:existence}
The primes in (D4) come from short windows in which the logarithm of a prime $\equiv1$ modulo a
large modulus is guaranteed. The following theorem, a consequence of the Siegel--Walfisz theorem
\cite[Cor.~11.19]{MontgomeryVaughan2007}, is proved in \cref{ss:B-primes} from the zero-free region
by Newman's contour argument.

\begin{theorem}\label{thm:prime-windows}
Let $M_0$ be a positive multiple of $4$ and $A\ge1$. For all large $W$ the following holds: for every
$k>1$ with $M_0^k\le W^A$ and every $U\in[W,W^A]$ there is a prime $p\equiv1\pmod{M_0^k}$ with
$\log p\in[U,U+W]$.
\end{theorem}
\lean{New.exists_prime_modEq_one_log_mem}

\begin{lemma}\label{lem:prime-pair}
Let $W>0$ and $L$ with $(2h_K+2)W\le L$, where $h_K$ is the class number of $K$. Suppose that every
window $[U,U+W]$ with $10L\le U\le11L$ contains $\log p$ for a prime $p\equiv1\pmod{q_2^2}$. Then there
are distinct such primes $p_0,p_1$ in $[e^{10L},e^{11L}]$ and $\bar\pi_M\in\OO_K$ with
$\pi_M\bar\pi_M=p_0p_1$.
\end{lemma}
\lean{New.Parameters.exists_prime_pair_norm, New.exists_ne_isPrincipal_mul}

\begin{proof}
Take one prime $p_i$ from each of the $h_K+1$ disjoint windows starting at $10L+2iW$,
$0\le i\le h_K$. Each $p_i\equiv1\pmod{q_1d}$ splits in $K$ (by \cref{lem:split-primes}
$\chiK(p_i)=\chiK(1)=1$, as $\chiK$ has conductor $d$), say $p_i\OO_K=I_iJ_i$ with $J_i=\bar I_i$.
Among the $h_K+1$ classes of the $I_i$ two coincide, $[I_i]=[I_j]$ with $i\ne j$; then
$I_iJ_j=I_i\bar I_j$ is principal, since $[J_j]=[I_j]^{-1}$. A generator $\bar\pi_M$ has norm $p_ip_j$.
\end{proof}

\begin{lemma}\label{lem:level-prime}
Let $b=e^L$ with $L\ge7$ and $W^2\le L$; let $m\ge2$, let weights $\kappa(\tau)\in[1,b]$ be given, let
$M\in[b^{20},b^{22}]$, and let $q_1d\le b$. Suppose that every window $[U,U+W]$ with
$mL\le U\le24mL$ contains $\log N$ for a prime $N\equiv1\pmod{q_2^2}$. Then there are such a prime $N$
with $\log N_-\le\log N\le\log N_-+\sqrt L$ and $\pi_N\in\OO_E$ with $\pi_N\bar\pi_N=N$.
\end{lemma}
\lean{New.Parameters.logLevelMin_mem_Icc, New.Parameters.exists_prime_log_mem_Icc_mul_star_eq, New.Parameters.exists_mul_star_eq_prime}

\begin{proof}
By the proof of \cref{prop:sizes}, $\log N_-\in[mL,24mL]$, and $W\le\sqrt L$. A prime $N\equiv1
\pmod4$ is a sum of two squares $u^2+v^2$ by Fermat's theorem, and $E$ contains $i=\zeta^{q_1/4}$,
so $\pi_N=u+vi$ serves.
\end{proof}

\begin{theorem}[Existence of the data]\label{thm:data-exist}
Let $0<\ve<1/100$. For every sufficiently large integer $x$ there are data with this $x$, with
$x_1=\lfloor\exp(x^{\ve/6})\rfloor$, with $b$ the least multiple of $q_1x_1$ exceeding
$\exp(x^\ve)$, with $m$ the least power of $2$ with $m\ge\sqrt x$ and $r$ the least power of $3$ with
$r\ge x^5$. For them $x^{\ve/6}-1\le\log x_1$ and $x^\ve\le\log b\le x^\ve+1$.
\end{theorem}
\lean{New.Parameters.exists_eventually_isLargeScale, New.Parameters.IsLargeScale.exists_isAdmissibleData, New.Parameters.IsAdmissibleData.exists_hasFields, New.eventually_exists_data}

\begin{proof}
Put $y=\log x$ and $W=x^{\ve/6}$. Fix an integer $n\ge1$ with $99q_0d\le n\ve/6$; then
$q_2^2\le W^n$ whenever $s\le32y$. For large $x$ the following hold: $100(6\log W+1)\le y$;
$\log W\ge10^{12}C_0$; $W\ge2\cdot10^6y$; $W\ge2h_K+2$; $n+1\le W$; $(5184y)^n\le W$; and
$7776\,y\,n\,2^n\le W$. These are statements that a fixed power of $y$ is small against
$W=e^{\ve y/6}$.

\emph{Ranks.} Let $m=2^{e+1}$ and $r$ be the least powers of $2$ and $3$ with $m\ge\sqrt x$, $r\ge x^5$;
then $m\le2\sqrt x$, $r\le3x^5$, and $s=22(e+1)\le32y$. Hence $W\le\sqrt x\le m\le2^s\le W^n$.

\emph{Places.} Since $l_0\le81s\le2592y$, we have $(2l_0)^n\le W$, $3l_0n2^n\le W^3$ and
$2l_0(kt+1)<2^s=m^{22}$, as $kt\le15x^{10}$ and $m^{22}\ge x^{11}$. \Cref{prop:sparse} with $L=kt$
gives a sparse set $\Phib$ of places of class $-1$ with $T(s)\le\#\Phib\cdot W^6$.

\emph{Scales.} Let $x_1=\lfloor e^W\rfloor$ and $b$ the least multiple of $q_1x_1$ above
$\exp(W^6)$. Since $q_1\le W^n$, $\log b\in[W^6,W^6+1]$ and $\log\log b\in[6\log W,6\log W+1]$. Then
$\log b\ge W^6$ gives $T(s)\le\#\Phib\log b$; and the inequalities of (D1) reduce to those listed
above, for instance $(\log b)^{100}\le e^{100(6\log W+1)}\le x$ and $x^{10^6}\le x_1$ because
$10^6y\le W-1$.

\emph{Primes.} Let $L=\log b$. Then $W^2\le L$ and $24mL\le W^{n+7}$, and the windows
$[U,U+W]$ with $W\le U\le W^{n+7}$ contain logarithms of primes $\equiv1\pmod{(q_0d)^k}$ for every
$k>1$ with $(q_0d)^k\le W^{n+7}$, by \cref{thm:prime-windows} (with $M_0=q_0d$, a multiple of $4$, and
$A=n+7$), for large $x$. Since $q_2^2=(q_0d)^{2(s+6)}\le W^n$, \cref{lem:prime-pair} with
$(2h_K+2)W\le W^2\le L$ gives $p_0,p_1,\bar\pi_M$, and \cref{lem:level-prime} gives $N$ and $\pi_N$.
\end{proof}

\section{Prime sums, the three theorems and the main inequality}\label{sec:main}

This section states the three theorems on which the argument rests, Theorems~\ref{thm:A},
\ref{thm:B} and~\ref{thm:C}, derives from them the main inequality \cref{thm:main-inequality}, and
deduces the main theorems of the introduction. The three theorems are proved in
\cref{part:upper,part:spanning,part:lower,part:congruences}. We fix parameters as in
\cref{def:parameters} and data as in \cref{def:data}.

\subsection{Prime sums}\label{ss:prime-sums}
Let $\LamK=\lambda_1$ be the weight of \cref{def:lambda} for $q=1$, that is
$\LamK(n)=\Lam(n)(1-\chiK(n))$. For real $y$ and $\tau\in\Phi$ put
\begin{equation}\label{eq:sfin}
  \sfin(y,\tau)=\sum_{1\le\nu\le a}\LamK(\nu)\Bigl(\frac y\nu-\kappa(-\nu\tau)\Bigr)_{\!+},
\end{equation}
the \emph{prime sum} at the order $y$ and the place $\tau$, and for an integer $j\ge0$
\begin{equation}\label{eq:sinf}
  \sinf(j)=\log j!+j\log\frac{M}{\Omega},
\end{equation}
the \emph{size} charged to a derivative of order $j$. The \emph{direction amount} and the \emph{main
amount} are
\[
  \hdir=\sum_{\tau\in\Phi}\bigl(\sinf(\kappa(\tau))-\sfin(\kappa(\tau),\tau)\bigr),
  \qquad \hmain=mk\,\hdir.
\]
The \emph{expected value} of the prime sums is
$\smain=a\bigl(\log(a/\bar\kappa)+c_1\bigr)$, where $\log\bar\kappa$ is the mean of $\log\kappa(\tau)$
over all $f$ places and $c_1=\re G_1(1)$, and the \emph{total remainder} is
\[
  \rem=\sum_{\tau\in\Phia}\bigl(\sfin(a,\tau)-\smain\bigr).
\]
Finally, the \emph{unit of error} is $\errunit=fa\log^3b$.
\lean{New.Data.primeSum, New.Data.jetSize, New.Data.directionAmount, New.Data.mainAmount, New.Data.mainPrimeSum, New.Data.totalRemainder, New.Data.errorUnit}

The prime sum $\sfin(y,\tau)$ will measure a divisibility, guaranteed by \cref{part:derivatives},
of a derivative of order $y$ of a theta function at the place $\tau$; $\sinf$ is the archimedean
size of such a derivative. In the direction $\tau$ the difference $\sinf-\sfin$ is the cost of one
derivative that is not repaid by divisibility.

\begin{lemma}\label{lem:sum-over-a-places}
For each $n\ge1$,
\begin{multline*}
  \sum_{\tau\in\Phia}\LamK(n)\Bigl(\frac an-\kappa(-n\tau)\Bigr)_{\!+}
  =\#\Phia\,\LamK(n)\Bigl(\frac an-\frac a{x_1}\Bigr)_{\!+}\\
  +\#\Phib\,\lambda_{q_0}(n)\Bigl[\Bigl(\frac an-\frac ax\Bigr)_{\!+}-\Bigl(\frac an-\frac a{x_1}\Bigr)_{\!+}\Bigr].
\end{multline*}
\end{lemma}
\lean{New.Data.mem_aPlaces_iff_of_mul_mem_bPlaces, New.Data.card_filter_mem_bPlaces, New.Data.sum_aPlaces_lambdaKResidueClass_mul_posPart}

\begin{proof}
If $n$ is not prime to $q_1$, then $\LamK(n)=0$ unless $n$ is a power of a prime $p\mid q_1$; such
$p$ split in $K$ (\cref{lem:split-primes}), so $\LamK(n)=0$ in all cases, and both sides vanish.
Let $n$ be prime to $q_1$. Every $\tau$ gives the term with weight $a/x_1$, except those with
$-n\tau\in\Phib$, which have weight $b=a/x$. Since $\Phib$ consists of places of class $-1$ and
$\tau\in\Phia$ has class $1$ modulo $q_0$, the place $-n\tau$ has class $-n$, so $-n\tau\in\Phib$ is
possible only if $n\equiv1\pmod{q_0}$; and then $\tau\mapsto-n\tau$ maps $\Phia$ bijectively onto the
places of class $-1$, so exactly $\#\Phib$ places $\tau\in\Phia$ have $-n\tau\in\Phib$. For
$n\equiv1\pmod{q_0}$ we have $\LamK(n)=\lambda_{q_0}(n)$.
\end{proof}

\begin{proposition}\label{prop:total-remainder}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The sum of the prime sums over the $a$-places is
\begin{multline*}
  \sum_{\tau\in\Phia}\sfin(a,\tau)
  =a\bigl(\#\Phib(R_{q_0}(x)-R_{q_0}(x_1))+\#\Phia R_1(x_1)\bigr)\\
  +a\Bigl(\#\Phia(\log x_1+c_1)+\#\Phib\frac{\log x-\log x_1}{\totient(q_0)}\Bigr).
\end{multline*}
\item $\displaystyle\#\Phia\,\smain=a\Bigl(\#\Phia(\log x_1+c_1)+\#\Phib\frac{\log x-\log x_1}{\totient(q_0)}\Bigr)$.
\item $\rem=a\bigl(\#\Phib(R_{q_0}(x)-R_{q_0}(x_1))+\#\Phia R_1(x_1)\bigr)$.
\end{enumerate}
\end{proposition}
\lean{New.sum_lambdaKResidueClass_mul_posPart, New.Data.sum_aPlaces_primeSum, New.Data.sum_log_weight, New.Data.card_aPlaces_mul_mainPrimeSum, New.Data.totalRemainder_eq}

\begin{proof}
(a) Sum \cref{lem:sum-over-a-places} over $n\le a$ and apply \eqref{eq:R-posPart} with $A=a$: for
$0<z\le a$,
\[
  \sum_{n\le a}\lambda_q(n)\Bigl(\frac an-\frac az\Bigr)_{\!+}
  =a\Bigl(R_q(z)+\frac{\log z}{\totient(q)}+c_q\Bigr),
\]
with $q=1$, $z=x_1$ for the first term and $q=q_0$, $z=x,x_1$ for the bracket; the constants
$c_{q_0}$ cancel, and $\totient(1)=1$. (b) Since $\kappa=a/x$ on $\Phib$ and $a/x_1$ elsewhere,
$\sum_\tau\log\kappa(\tau)=f(\log a-\log x_1)-\#\Phib(\log x-\log x_1)$; hence
$\log a-\log\bar\kappa=\log x_1+\#\Phib(\log x-\log x_1)/f$, and $f=\#\Phia\totient(q_0)$. (c) is (a)
minus (b).
\end{proof}

\begin{lemma}\label{lem:prime-sum-bounds}
Let $0\le y\le a$ and $\tau\in\Phi$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Only the $n\le x_1$ contribute to $\sfin(y,\tau)$, and $0\le\sfin(y,\tau)\le4y\log x_1\le y\log b$.
\item For an integer $y\le a$, $20y\log b\le\sinf(y)\le25y\log b$.
\item $\kappa(\tau)\log b\le\sinf(\kappa(\tau))-\sfin(\kappa(\tau),\tau)\le25\kappa(\tau)\log b$.
\item $b\,\#\Phia\le\hdir\le25fb\log b$, and $\hmain\ge x^4fa$; in particular $\hmain\ge0$.
\end{enumerate}
\end{lemma}
\lean{New.Data.lambdaKResidueClass_mul_posPart_le_ite, New.Data.primeSum_le, New.Data.primeSum_mem_Icc, New.Data.jetSize_mem_Icc, New.Data.jetSize_sub_primeSum_mem_Icc, New.Data.directionAmount_mem_Icc, New.Data.le_mainAmount, New.Data.mainAmount_nonneg}

\begin{proof}
(a) Since $\kappa\ge a/x_1\ge y/x_1$, the term of $n>x_1$ vanishes, and each term is at most
$2y\Lam(n)/n$; by \eqref{eq:mertens-two} the sum is at most $4y\log x_1$, and $4\log x_1\le\log b$.
(b) $\log y!\le y\log y\le y\log a\le2y\log b$, and $20\log b\le\log(M/\Omega)\le23\log b$ by
\cref{prop:sizes}. (c) follows from (a) and (b). (d) Sum (c) over $\tau$. For the lower bound keep
only the $b$-places: they contribute at least $\#\Phib\cdot b\log b\ge b\,\#\Phia$, by (D3). For the
upper bound all weights are at most $b$. Finally
$\hmain=mk\,\hdir\ge mk\,b\,f/\totient(q_0)=mk\,af/(x\totient(q_0))$, and
$mk\ge\sqrt x\cdot x^5/2\ge2C_0x^5\ge2\totient(q_0)x^5$.
\end{proof}

\subsection{The three theorems}\label{ss:three-theorems}
The objects in the following statements are constructed in \cref{part:upper}; we describe them
briefly and give exact references there.

\begin{itemize}[leftmargin=1.5em]
\item The \emph{target} $\mathcal T$ is a finite-dimensional complex inner product space of
automorphic forms on a definite unitary group $\U(Y_0)$ over the totally real subfield of $E$; its
dimension is $\dimT\ge1$.
\item The \emph{twists} are certain anticyclotomic Hecke characters $\xi$ of $E$ (the $m$-fold
twists), with modulus of norm $\Nm Q(\xi)$; the trivial twist is $1$. For each twist, $\Theta_\xi$ is
a chain of $m$ theta lifts from $\mathcal T$ to forms on $\U(Y_m)$, twisted by $\xi$. With the
integral structures of algebraic modular forms and $\xi$ allowed at $\ell$ when $\ell\nmid\Nm
Q(\xi)$, this makes $\mathcal T$ a twisted lattice $L_{\mathcal T}$ in the sense of
\cref{def:twisted-lattice}.
\item The \emph{source} $\mathcal S$ is a space of ramified algebraic modular forms on a definite
unitary group $\U(X_0)$; $\mathcal S^{\rm int}\subseteq\mathcal S$ is the set of forms integral at
every prime place.
\item $\bar G=\prod_w\GL_r(\F_w)$ is a finite group, the product over the chosen places $w$ of $E$
above $p_0$ and $p_1$, acting on forms on $\U(Y_0)$; for $g\in\bar G$, the map $\mathfrak p_g\colon
\mathcal S\to\mathcal T$ is the translate by $g$ of a normalised, projected Poincar\'e map
$\mathfrak p$.
\end{itemize}

\begin{mainthm}[Short forms]\label{thm:A}
The following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The space $\mathcal S$ is spanned by the forms $\varphi\in\mathcal S^{\rm int}$ such that
\[
  \norm{\Theta_1\mathfrak p_g\varphi}_\sigma^2\le\exp\bigl(\hmain-m\,\rem+fa\log^4b\bigr)
\]
for all $g\in\bar G$ and all automorphisms $\sigma$ of $\C$.
\item For every finite set $\Sigma\subseteq\bar G$, every finite family of target forms each lying in
$\mathfrak p_g(\mathcal S^{\rm int})$ for some $g\in \Sigma$ has index at most
$\#\Sigma\cdot\dim\mathcal S\cdot2\errunit$ in $L_{\mathcal T}$.
\end{enumerate}
\end{mainthm}
\lean{New.Data.span_short_integralRamified_eq_top, New.Data.indexLe_normalizedPoincare}

\begin{mainthm}[Enough forms]\label{thm:B}
There is a set $\Sigma\subseteq\bar G$ with
\[
  \#\Sigma\cdot\dim\mathcal S\le5\,\dimT\log(1+2b^2)\quad\text{and}\quad
  \dim\sum_{g\in \Sigma}\mathfrak p_g(\mathcal S)\ge\Bigl(1-\frac4{b^2}\Bigr)\dimT.
\]
\end{mainthm}
\lean{New.Data.enough_forms}

\begin{mainthm}[Integral forms are long]\label{thm:C}
Let $y_1,\dots,y_n\in\mathcal T$ be linearly independent with $n\ge(1-4/b^2)\dimT$. If $y$ has index
at most $\delta$ and covolume at most $c$ in $L_{\mathcal T}$, then
\[
  c+2\delta\ge\dimT\bigl(\hmain-3fa\log^4b\bigr).
\]
\end{mainthm}
\lean{New.Data.integral_forms_long}

Theorem~\ref{thm:A}(a) is an upper bound for archimedean sizes in which the main amount appears with
the remainder subtracted; Theorem~\ref{thm:C} is a lower bound in which the main amount appears alone.
The divisibility that produces the term $-m\,\rem$ comes from \cref{part:derivatives}; the lower bound
rests on \cref{thm:twist-for-each-prime}.

\subsection{The main inequality}\label{ss:main-inequality}

\begin{theorem}[Main inequality]\label{thm:main-inequality}
$m\,\rem\le fa\log^5b$.
\end{theorem}
\lean{New.star_inequality}

\begin{proof}
By Theorem~\ref{thm:B} there is $\Sigma\subseteq\bar G$ with
$\#\Sigma\dim\mathcal S\le5\dimT\log(1+2b^2)$ whose images span at least $(1-4/b^2)\dimT$ dimensions. Put
\[
  \beta=\hmain-m\,\rem+\ell_0,\qquad\ell_0=fa\log^4b,
\]
and let $\mathcal S_{\rm short}$ be the set of $\varphi\in\mathcal S^{\rm int}$ with
$\norm{\Theta_1\mathfrak p_g\varphi}^2_\sigma\le e^\beta$ for all $g,\sigma$. By
Theorem~\ref{thm:A}(a) these span $\mathcal S$, so the sets $\mathfrak p_g(\mathcal S_{\rm short})$,
$g\in \Sigma$, span $\sum_{g\in \Sigma}\mathfrak p_g(\mathcal S)$. Choose among them a basis
$y_1,\dots,y_n$ of their span; thus $(1-4/b^2)\dimT\le n\le\dimT$.

\emph{Covolume.} Each $y_i$ has $\norm{\Theta_1y_i}^2_\sigma\le e^\beta$, so $y$ has covolume at most
$n\beta$ by \cref{lem:hadamard}.

\emph{Index.} By Theorem~\ref{thm:A}(b) and the bound for $\#\Sigma$, $y$ has index at most
$\#\Sigma\dim\mathcal S\cdot2\errunit\le\dimT\cdot\iota_0$ with $\iota_0=10\log(1+2b^2)\errunit$.

\emph{Comparison.} Theorem~\ref{thm:C} gives
\[
  \dimT(\hmain-3\ell_0)\le n\beta+2\dimT\iota_0.
\]
Since $\hmain+\ell_0\ge0$ (\cref{lem:prime-sum-bounds}(d)) and $n\le\dimT$, we have
$n(\hmain+\ell_0)\le\dimT(\hmain+\ell_0)$. Subtracting,
\[
  n\,m\,\rem\le\dimT\,(4\ell_0+2\iota_0).
\]
Since $4/b^2\le1/2$, $\dimT\le2n$; dividing by $n>0$,
$m\,\rem\le2(4\ell_0+2\iota_0)=8fa\log^4b+40\log(1+2b^2)fa\log^3b\le fa\log^5b$, as $\log b$ is
large.
\end{proof}

The main amount, of size at least $x^4fa$, cancels between the two bounds, and only the errors
remain; they are smaller than the main amount by a factor $x^4/\log^5b$. The table summarises the
errors per dimension of the target.
\begin{center}
\begin{tabular}{lll}
\toprule
source & where & amount\\
\midrule
size & Theorem~\ref{thm:A}(a) & $fa\log^4b$\\
index (counted twice) & Theorems~\ref{thm:A}(b), \ref{thm:B} & $20\log(1+2b^2)\cdot fa\log^3b$\\
covolume & Theorem~\ref{thm:C} & $3fa\log^4b$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The one-sided bound}\label{ss:one-sided-bound}

\begin{proposition}\label{prop:R-at-x}
$R_{q_0}(x)\le\totient(q_0)\log^6b/m+\abs{R_{q_0}(x_1)}+\log b\cdot\abs{R_1(x_1)}$.
\end{proposition}
\lean{New.Data.primeRemainder_le}

\begin{proof}
By \cref{prop:total-remainder}(c),
\[
  R_{q_0}(x)=\frac{\rem}{a\#\Phib}+R_{q_0}(x_1)-\frac{\#\Phia}{\#\Phib}R_1(x_1).
\]
By \cref{thm:main-inequality}, $\rem/(a\#\Phib)\le fa\log^5b/(ma\#\Phib)
=\totient(q_0)\log^5b\cdot\#\Phia/(m\#\Phib)$, and $\#\Phia=T(s)\le\#\Phib\log b$ by (D3).
\end{proof}

\begin{theorem}[One-sided bound]\label{thm:one-sided-bound}
Let $q_0$ be a positive multiple of $18480$, let $d\equiv q_0/2-1\pmod{q_0}$ be a prime, and let
$\ve>0$. Then $R_{q_0}(y)\le y^{-1/2+\ve}$ for all large real $y$, where $R_{q_0}$ is formed with
$\chiK=(\,\cdot\,/d)$.
\end{theorem}
\lean{New.eventually_exists_data_scales, New.eventually_abs_primeRemainder_exp_le, New.eventually_primeRemainder_natCast_le, New.eventually_primeRemainder_le_rpow}

\begin{proof}
It suffices to prove the bound with $7\delta$ in place of $\ve$ for $0<\delta<1/100$. Let $x$ be a large
integer and take the data of \cref{thm:data-exist} with $\ve=\delta$; then $\log b\le2x^\delta$,
$m\ge\sqrt x$ and $\log x_1\ge x^{\delta/6}-1\ge x^{\delta/12}$. By \cref{thm:pnt-Rq} with an integer
$B\ge24/\delta$, for large $x$ both $\abs{R_{q_0}(x_1)}$ and $\abs{R_1(x_1)}$ are at most
$(\log x_1)^{-B}\le x^{-2}$; the primes $d$ here are odd and prime to $q_0$. \Cref{prop:R-at-x} gives
\[
  R_{q_0}(x)\le\totient(q_0)\frac{(2x^\delta)^6}{\sqrt x}+x^{-2}+2x^\delta x^{-2}
  \le(64\totient(q_0)+3)\,x^{-1/2+6\delta}.
\]
For real $y\ge2$, \cref{cor:slow-variation} gives $R_{q_0}(y)\le R_{q_0}(\lfloor y\rfloor)+26/y$, and
$\lfloor y\rfloor^{-1/2+6\delta}\le2y^{-1/2+6\delta}$. Hence
$R_{q_0}(y)\le(128\totient(q_0)+32)\,y^{-1/2+6\delta}\le y^{-1/2+7\delta}$ for large $y$.
\end{proof}

\subsection{Proof of the main theorems}\label{ss:proof-main}

\begin{theorem}\label{thm:grh-half-plane}
For every integer $N\ge1$, every Dirichlet character $\chi$ modulo $N$ and every $s\in\C$ with
$\re s>1/2$, one has $L(s,\chi)\neq0$, unless $\chi$ is principal and $s=1$.
\end{theorem}
\lean{New.grh, New.dvd_two_mul_succ_and_not_dvd_succ}

\begin{proof}
For $s=1$ and $\chi$ not principal this is Dirichlet's theorem $L(1,\chi)\ne0$; more generally
$L(s,\chi)\neq0$ for $\re s\ge1$, $s\ne1$. Let $\rho\ne1$ with $\re\rho>1/2$, and choose $\beta$ with
$1/2<\beta<\re\rho$. Put $q_0=18480N$ and $d_0=9240N-1=q_0/2-1$; then $d_0\equiv7\pmod8$ is odd and
prime to $q_0=2(d_0+1)$. Every prime $d\equiv d_0\pmod{q_0}$ satisfies $d\equiv q_0/2-1\pmod{q_0}$,
so \cref{thm:one-sided-bound}, with $\ve=\beta-1/2$, gives $R_{q_0}(x)\le x^{\beta-1}$ for all large
$x$. By \cref{thm:one-sided-criterion}, $L(\rho,\psi)\ne0$ for every character $\psi$ modulo $q_0$; in
particular for the character $\psi$ modulo $q_0$ induced by $\chi$. Since
$L(s,\psi)=L(s,\chi)\prod_{p\mid q_0,\,p\nmid N}(1-\chi(p)p^{-s})$, also $L(\rho,\chi)\neq0$.
\end{proof}

\begin{theorem}\label{thm:zeros-on-line}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every zero $s$ of a Dirichlet $L$-function $L(s,\chi)$ with $0<\re s<1$ has $\re s=1/2$.
\item Every zero $s\neq1$ of the Riemann zeta function other than $-2,-4,-6,\dots$ has $\re s=1/2$.
\end{enumerate}
\end{theorem}
\lean{New.zeros_on_line, New.zeta_zeros_on_line, New.gammaFactor_eq_zero_or_LFunction_one_sub_eq_zero}

\begin{proof}
(a) Let $L(s,\chi)=0$ with $0<\re s<1$. By \cref{thm:grh-half-plane}, $\re s\le1/2$. The functional
equation, extended from primitive to all characters by comparing Euler factors, shows that $s$ is a
pole of the gamma factor of $\chi$ or that $L(1-s,\bar\chi)=0$; see \cref{ss:B-zero-symmetry}. The
gamma factor has no poles in $\re s>0$. Hence $L(1-s,\bar\chi)=0$, and \cref{thm:grh-half-plane} gives
$\re(1-s)\le1/2$.

(b) Let $\zeta(s)=0$ with $s\ne1$ and $s\notin\{-2,-4,\dots\}$. Then $s\ne0$, since $\zeta(0)=-1/2$,
and $s$ is not a pole of $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$. Hence $s$ is a zero of the completed
zeta function $\Lambda(s)=\Gamma_\R(s)\zeta(s)$, and so is $1-s$, by $\Lambda(1-s)=\Lambda(s)$; thus
$\zeta(1-s)=0$. Both $s$ and $1-s$ are zeros of the $L$-function of the character modulo $1$, so
\cref{thm:grh-half-plane} gives $\re s\le1/2$ and $\re(1-s)\le1/2$.
\end{proof}

\Cref{thm:grh-half-plane,thm:zeros-on-line} are \cref{thm:main-grh,thm:main-rh} of the
introduction.

\RPpart{part:derivatives}{Derivatives of theta functions}
\section{The field \texorpdfstring{$E$}{E} at a prime}\label{sec:field}

This section collects the arithmetic of the CM field $E=K(\zeta)$ of \cref{ss:field-E} that the
divisibility arguments of \cref{part:derivatives} use: a generator of the different, the
decomposition of primes, the Weil data of $E$ and the places chosen by the data. Throughout, $s\ge1$
is fixed, $\zeta\in E$ is the chosen primitive root of unity of order $q_1=q_1(s)$, and $P=\Phi_{q_1}$
denotes the cyclotomic polynomial of order $q_1$; the letter $\Phi$ alone denotes the group of
infinite places. We put
\[
  \beta=\frac{1+\sqrt{-d}}2\in\OO_K,\qquad \beta\bar\beta=\frac{d+1}4,\qquad \beta+\bar\beta=1,
\]
and we write $g_v\in\Gal(E/K)$ for the automorphism attached to the place $v\in\Phi$, so that
$\Phi_v=\Phi_1\circ g_v$. For a finite place $w$ of $E$ and $v\in\Phi$ we write $v\cdot w$ for the
place $g_v^{-1}(w)$, that is, $x\in v\cdot w$ if and only if $g_v(x)\in w$, and $\bar w$ for the
complex conjugate place. The residue field of $w$ has $q_w$ elements.

\subsection{The different}\label{ss:different}

\begin{proposition}\label{prop:different}
Let $z\in\OO_E$ be a primitive root of unity of order $q_1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $P'(z)$ divides $q_1$ in $\OO_E$.
\item $\OO_E=\OO_K[z]$, and the different of $E/K$ is the principal ideal $(P'(z))$.
\item $\OO_E=\Z[\beta,\zeta]$, and the different of $E/\Q$ is generated by $P'(\zeta)\sqrt{-d}$. It
contains $q_1d$.
\end{enumerate}
\end{proposition}
\lean{New.Parameters.eval_derivative_cyclotomic_dvd_q₁, New.Parameters.map_differentIdeal_adjoin_eq_span, New.Parameters.span_derivative_cyclotomic_dvd_differentIdeal, New.Parameters.differentIdeal_eq_span_and_adjoin_eq_top, New.Parameters.relDifferent_spec, New.Parameters.adjoin_betaKInE_zetaInt_eq_top, New.Parameters.map_differentIdeal_eq_span_sqrtNegDInE, New.Parameters.sqrtNegDInE_sq, New.Parameters.differentIdeal_eq_span_relDifferentGen_mul, New.Parameters.conductor_mem_differentIdeal}

\begin{proof}
(a) Write $X^{q_1}-1=P(X)Q(X)$ in $\Z[X]$. Differentiating at the root $z$ of $P$ gives
$q_1z^{q_1-1}=P'(z)Q(z)$, and multiplying by $z$ gives $q_1=P'(z)\,zQ(z)$.

(b) The ring of integers of the cyclotomic field $\Q(z)$ is $\Z[z]$, and $P$ is the minimal
polynomial of $z$; by the formula of Euler and Dedekind for monogenic orders, the different of
$\Q(z)/\Q$ is generated by $P'(z)$. The different is transitive in towers, so in $\OO_E$
\[
  \mathfrak D_{E/\Q(z)}\cdot(P'(z))=\mathfrak D_{E/\Q}=\mathfrak D_{E/K}\cdot\mathfrak D_{K/\Q}\OO_E
  =\mathfrak D_{E/K}\cdot(\sqrt{-d}).
\]
The ideal $(P'(z))$ divides $q_1$ by (a), and $q_1$ is prime to $d$, hence to $(\sqrt{-d})$; so
$(P'(z))$ divides $\mathfrak D_{E/K}$. On the other hand $z$ is integral over $\OO_K$ and generates
$E$ over $K$ with minimal polynomial $P$ (\cref{prop:field-E}(a)), so $\mathfrak D_{E/K}$ divides
$P'(z)\,\mathfrak f$, where $\mathfrak f$ is the conductor of $\OO_K[z]$ in $\OO_E$, and in particular
$\mathfrak D_{E/K}\mid(P'(z))$. Hence $\mathfrak D_{E/K}=(P'(z))$, and equality in the Euler--Dedekind
divisibility forces $\mathfrak f=\OO_E$, that is, $\OO_E=\OO_K[z]$.

(c) $\OO_K=\Z[\beta]$ as $d\equiv3\pmod4$, so $\OO_E=\OO_K[\zeta]=\Z[\beta,\zeta]$. The extension
of $\mathfrak D_{K/\Q}=(\sqrt{-d})$ to $\OO_E$ is generated by $\sqrt{-d}$, and transitivity gives
$\mathfrak D_{E/\Q}=(P'(\zeta)\sqrt{-d})$. Finally $P'(\zeta)\mid q_1$ and $\sqrt{-d}\mid d$.
\end{proof}

\begin{proposition}\label{prop:delta-E}
There is $c\in\OO_E$ with $c\bar c=1$ such that $cP'(\zeta)$ is fixed by complex conjugation. The
element
\[
  \delta_E=c\,P'(\zeta)\sqrt{-d}\in\OO_E
\]
generates the different of $E/\Q$, satisfies $\bar\delta_E=-\delta_E$, and
\[
  \prod_{v\in\Phi}\abs{\delta_E}_v=\mathrm{rd}_E^{\,f},\qquad
  \abs{\delta_E}_v=\abs{P'(\zeta)}_v\sqrt d\quad(v\in\Phi).
\]
\end{proposition}
\lean{New.Parameters.relDifferentGen, New.Parameters.relDifferentGen_eq_prod_sub, New.Parameters.exists_unit_mul_zetaInt_sub_real, New.Parameters.exists_unit_mul_relDifferentGen_real, New.Parameters.differentGenPhase, New.Parameters.deltaE, New.Parameters.star_deltaE, New.Parameters.differentIdeal_eq_span_deltaE, New.Parameters.prod_deltaE_eq_rootDiscr_pow, New.Parameters.norm_Φ_differentGenPhase, New.Parameters.infinitePlace_apply_deltaE}

\begin{proof}
Since $P=\prod_a(X-a)$ over the primitive roots of unity $a$ of order $q_1$, we have
$P'(\zeta)=\prod_{a\ne\zeta}(\zeta-a)$. As $q_1$ is even, every such $a$ is $\zeta^{2e+1}$ for some
$e\ge0$. Let $i=\zeta^{q_1/4}$, a square root of $-1$ (recall $4\mid q_1$), and
$u=i\,\bar\zeta^{\,e+1}$. Then $u\bar u=1$ and
\[
  u(\zeta-\zeta^{2e+1})=i\bigl(\zeta^{-e}-\zeta^{e}\bigr)
\]
is the product of the two purely imaginary elements $i$ and $\bar\zeta^{\,e}-\zeta^e$, so it is
real. The product $c$ of these units over $a\neq\zeta$ satisfies $c\bar c=1$, and $cP'(\zeta)$ is
real. Hence $\delta_E$ is real times $\sqrt{-d}$, and $\bar\delta_E=-\delta_E$. It generates the
different by \cref{prop:different}(c), since $c$ is a unit. As $c\bar c=1$, $\abs{c}_v=1$ at every
infinite place, and $\abs{\delta_E}_v=\abs{P'(\zeta)}_v\sqrt d$. Finally $E$ is totally imaginary of
degree $2f$, so $\abs{\Nm_{E/\Q}(\delta_E)}=\prod_v\abs{\delta_E}_v^2$, and the norm of the different
is $\abs{\disc E}=\mathrm{rd}_E^{\,2f}$.
\end{proof}

\begin{remark}\label{rem:delta-size}
At every $v\in\Phi$ one has $\abs{\delta_E}_v=A_v\,T(s)\sqrt d$ with $A_v>0$ and
$\abs{\log A_v}\le C_0$: indeed $P(X)=P_0(X^{T(s)})$ for the cyclotomic polynomial $P_0$ of order
$q_0$, so $P'(\zeta)=T(s)\zeta^{T(s)-1}P_0'(\xi)$ with $\xi=\zeta^{T(s)}$ a primitive root of order
$q_0$, and $\abs{\log\abs{P_0'(\xi)}}$ is one of the terms of $C_0$ in \cref{rem:constant-bound}.
Consequently $\abs{\log\abs{\delta_E}_v-\log\mathrm{rd}_E}\le2C_0$, and for data as in
\cref{def:data} both $\abs{\delta_E}_v$ and $\mathrm{rd}_E$ lie in $[x^{10},x^{12}]$.
\end{remark}
\lean{New.Parameters.exists_abs_log_le_and_apply_deltaE_eq, New.Parameters.abs_log_deltaE_sub_log_rootDiscr_le, New.Data.hasLogBound_deltaE, New.Data.rootDisc_mem_Icc, New.Data.hasLogBound_rootDisc}

\subsection{Decomposition of primes}\label{ss:decomposition}
For a prime $p\nmid q_1d$ the \emph{Frobenius element} at $p$ is the pair
\[
  \mathrm{Fr}_p=\bigl(\chiK(p)p,\ \chiK(p)\bigr)\in\Phi\times\{\pm1\},
\]
where the first entry is the place of the class of $\chiK(p)p$ modulo $q_1$. The group
$\Phi\times\{\pm1\}$ acts on $\OO_E$: $(v,1)$ acts by $g_v$ and $(v,-1)$ by $g_v$ composed with
complex conjugation.
\lean{New.Parameters.frobElem, New.Parameters.IsIdOrConjWithSign, New.Parameters.galOfPlaceInt}

\begin{lemma}\label{lem:frobenius-generators}
Let $p\nmid q_1d$ be prime, $\varphi\colon\OO_E\to R$ a ring homomorphism to a domain of
characteristic $p$, $n\ge0$, and $(c,e)$ either $(\mathrm{id},1)$ or (complex conjugation, $-1$).
For $v\in\Phi$ the following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\varphi(g_v x)=\varphi(cx)^{p^n}$ for all $x\in\OO_E$;
\item $(v,e)=\mathrm{Fr}_p^{\,n}$.
\end{enumerate}
\end{lemma}
\lean{New.Parameters.ringHom_ext_zetaInt_betaKInE, New.Parameters.forall_map_galOfPlaceInt_eq_pow_iff, New.Parameters.chiK_pow_eq_one_or_neg_one, New.Parameters.map_galOfPlaceInt_zetaInt_inj, New.Parameters.map_galOfPlaceInt_eq_pow_iff_eq_frobElem_pow, New.Parameters.ne_two_of_not_dvd_q₁}

\begin{proof}
Both sides of (i) are ring homomorphisms in $x$, and $\OO_E=\Z[\beta,\zeta]$, so (i) holds if and
only if it holds at $\zeta$ and at $\sqrt{-d}=2\beta-1$ ($p$ is odd, since $2\mid q_1$). At $\zeta$,
$g_v\zeta=\zeta^{a_v}$ with $a_v$ the class of $v$, and $c\zeta=\zeta^e$, so the condition is
$\varphi(\zeta)^{a_v}=\varphi(\zeta)^{ep^n}$. Since $p\nmid q_1$, $\varphi(\zeta)$ is a primitive root
of unity of order $q_1$ in $R$, and the condition says $a_v\equiv ep^n\pmod{q_1}$. At $\sqrt{-d}$, $g_v$
fixes $\sqrt{-d}$, $c\sqrt{-d}=e\sqrt{-d}$, and
$(\sqrt{-d})^{p}=(-d)^{(p-1)/2}\sqrt{-d}\equiv\bigl(\tfrac{-d}p\bigr)\sqrt{-d}=\chiK(p)\sqrt{-d}$ modulo
$p$, by Euler's criterion and quadratic reciprocity ($d\equiv3\pmod4$). Thus the condition is
$\chiK(p)^ne\,\varphi(\sqrt{-d})=\varphi(\sqrt{-d})$. Since $\varphi(\sqrt{-d})^2=-d\ne0$ in $R$ and
$1\neq-1$ in $R$, the condition reads $e=\chiK(p)^n$. The two conditions together say
$(v,e)=\bigl((\chiK(p)p)^n,\chiK(p)^n\bigr)=\mathrm{Fr}_p^{\,n}$.
\end{proof}

\begin{proposition}[Decomposition]\label{prop:decomposition}
Let $p\nmid q_1d$ be prime and $w$ a place of $E$ above $p$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $v\in\Phi$: $v\cdot w=w$ if and only if $(v,1)$ is a power of $\mathrm{Fr}_p$, and
$v\cdot w=\bar w$ if and only if $(v,-1)$ is a power of $\mathrm{Fr}_p$.
\item $q_w=p^{o}$, where $o$ is the order of $\mathrm{Fr}_p$; and $p$ is unramified at $w$.
\item Every place of $E$ above $p$ is $v\cdot w$ or $\overline{v\cdot w}$ for some $v\in\Phi$.
\end{enumerate}
\end{proposition}
\lean{New.Parameters.exists_mk_galOfPlaceInt_eq_pow_of_smul_eq, New.Parameters.smul_eq_iff_exists_frobElem_pow, New.Parameters.smul_eq_self_iff_exists_frobElem_pow, New.Parameters.smul_eq_star_iff_exists_frobElem_pow, New.Parameters.q_eq_pow_orderOf_frobElem, New.Parameters.natCast_notMem_sq, New.Parameters.intValuation_natCast_eq_exp_neg_one, New.Parameters.exists_gal_smul_mem_iff, New.Parameters.exists_smul_eq_or_star}

\begin{proof}
(a) Let $c$ be the identity or complex conjugation, with sign $e$, and let $\varphi$ be the reduction
modulo $w$. If $(v,e)=\mathrm{Fr}_p^n$, then by \cref{lem:frobenius-generators} $g_vx\equiv(cx)^{p^n}$
modulo $w$, so $g_vx\in w$ if and only if $cx\in w$; that is, $v\cdot w=c(w)$. Conversely, if
$v\cdot w=c(w)$, then $g_v\circ c^{-1}$ maps $w$ to itself and induces an automorphism of the residue
field $\OO_E/w$, which is a power $y\mapsto y^{p^n}$ of the Frobenius automorphism; so (i) of
\cref{lem:frobenius-generators} holds and $(v,e)=\mathrm{Fr}_p^n$.

(b) The residue degree is the least $n\ge1$ with $y^{p^n}=y$ for all $y\in\OO_E/w$, which by
\cref{lem:frobenius-generators} with $v=1$, $e=1$ is the least $n\ge1$ with $\mathrm{Fr}_p^n=1$. If
$p\in w^2$, then $w$ divides the different of $E/\Q$, which contains $q_1d$
(\cref{prop:different}(c)); then $p\mid q_1d$, which is excluded. Hence $\ord_w(p)=1$.

(c) $\Gal(E/\Q)$ acts transitively on the places above $p$, and every element of $\Gal(E/\Q)$ is some
$g_v$ or some $g_v$ followed by complex conjugation, since $\Gal(E/K)$ has index two and is normal.
\end{proof}

\begin{corollary}[Inert primes]\label{cor:inert}
Let $p$ be prime with $\chiK(p)=-1$ and $w$ a place above $p$. Then $p\nmid q_1d$,
$\mathrm{Fr}_p=(-p,-1)$, and:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $v\cdot w=w$ if and only if $v=(-p)^n$ with $n$ even, and $v\cdot w=\bar w$ if and only if
$v=(-p)^n$ with $n$ odd;
\item $q_w=p^{\operatorname{lcm}(o,2)}$, where $o$ is the order of $-p$ in $(\Z/q_1)^\times$;
\item for odd $n$ and every $y\in\OO_E$, $y^{p^n}\equiv g_{-p^n}(\bar y)\pmod{p\OO_E}$.
\end{enumerate}
\end{corollary}
\lean{New.Parameters.not_dvd_q₁_mul_d_of_inert, New.Parameters.smul_eq_self_iff_of_inert, New.Parameters.smul_eq_star_iff_of_inert, New.Parameters.q_eq_pow_lcm_of_inert, New.Parameters.natCast_dvd_pow_sub_galOfPlaceInt_star}

\begin{proof}
Primes dividing $q_1$ split in $K$ (\cref{lem:split-primes}) and $\chiK(d)=0$, so $p\nmid q_1d$, and
$\mathrm{Fr}_p^n=((-p)^n,(-1)^n)$. Then (a) and (b) are \cref{prop:decomposition}(a),(b): the order of
$\mathrm{Fr}_p$ is $\operatorname{lcm}(o,2)$. For (c) apply \cref{lem:frobenius-generators} to the
reduction modulo each place above $p$, with $v=-p^n$, $c$ complex conjugation and $e=-1=\chiK(p)^n$:
$g_{-p^n}(y)\equiv\bar y^{\,p^n}$ modulo every place above $p$, hence modulo $p$, which is
unramified and so the product of these places. Replacing $y$ by $\bar y$ gives (c).
\end{proof}

\begin{proposition}[Primes $\equiv1$ modulo $q_1d$]\label{prop:split-one}
Let $p\equiv1\pmod{q_1d}$ be prime and $w$ a place above $p$. Then $\chiK(p)=1$,
$\mathrm{Fr}_p=1$, $q_w=p$, $v\cdot w=w$ only for $v=1$, and $v\cdot w\ne\bar w$ for all $v$. If
$a\in\OO_E$ satisfies $a\bar a=pc$ with $c\in\N$ prime to $p$, then $w$ contains exactly one of $a$
and $\bar a$, with $\ord_w(a)=1$ if $a\in w$, and $v\mapsto$ (the one of $v\cdot w$,
$\overline{v\cdot w}$ that contains $a$) is a bijection from $\Phi$ onto the places above $p$ that
contain $a$.
\end{proposition}
\lean{New.Parameters.chiK_eq_one_of_modEq_one, New.Parameters.not_dvd_q₁_mul_d_of_modEq_one, New.Parameters.frobElem_eq_one, New.Parameters.smul_ne_star, New.Parameters.smul_eq_self_iff_eq_one, New.Parameters.q_eq_of_modEq_one, New.Parameters.star_mem_iff_notMem, New.Parameters.intValuation_eq_of_mul_star, New.Parameters.eq_of_smul_eq_or_smul_eq_star, New.Parameters.nonempty_infinitePlace_equiv_finPlace}

\begin{proof}
$\chiK(p)=\chiK(1)=1$ since $\chiK$ has conductor $d$, and $p\equiv1\pmod{q_1}$, so
$\mathrm{Fr}_p=(1,1)$. \Cref{prop:decomposition} gives the statements on $v\cdot w$ and $q_w=p$.
If $a$ and $\bar a$ both lay in $w$, then $pc\in w^2$; but $\ord_w(p)=1$ and $c$ is a unit at $w$.
If neither did, $pc\notin w$. Hence exactly one lies in $w$, and
$\ord_w(a)+\ord_w(\bar a)=\ord_w(pc)=1$. For the bijection: the map is defined, since exactly one of
$v\cdot w$ and its conjugate contains $a$ (apply the previous statement to the place $v\cdot w$).
It is injective, since $v\cdot w\in\{u\cdot w,\overline{u\cdot w}\}$ forces $u^{-1}v$ to fix $w$ or to
conjugate it, hence $u=v$. It is surjective by \cref{prop:decomposition}(c).
\end{proof}

An automorphism $\sigma$ of $\C$ over $K$ permutes the embeddings $\Phi_v$: $\sigma\circ\Phi_v=
\Phi_{\sigma\cdot v}$, where $\sigma\cdot v$ is the product in $\Phi$ of $v$ and the place of the
embedding $\sigma\circ\Phi_1$. We write $v\mapsto\sigma\cdot v$ for this permutation of $\Phi$.
\lean{New.Parameters.placePerm, New.Parameters.placePerm_apply, New.Parameters.apply_Phi_eq_Phi_placePerm}

\subsection{The Weil data of \texorpdfstring{$E$}{E}}\label{ss:weil-data-E}
The Weil representation of a hermitian space over $E$ (\cref{ss:weil-rep}) depends on \emph{Weil
data}: a purely imaginary $\jmath\in E^\times$, a finite idele $\alpha$ of $E$, and a unitary Hecke
character $\upsilon$ of $E$ (a \emph{splitting character}) whose restriction to $K$ is the quadratic
character attached to $E/K$ times the prescribed archimedean factors. We now fix them.

\begin{definition}\label{def:alpha}
The finite idele $\alpha$ of $E$ has component $P'(\zeta)^{-1}$ at the places $w$ with $\beta\in w$
and $1$ at all other places. The lattice $\mathfrak a_0=E\cap\alpha\widehat\OO_E$ is the set of
$y\in E$ with $\alpha^{-1}y$ integral at all finite places.
\end{definition}
\lean{New.Parameters.α, New.Parameters.alpha_apply, New.Parameters.inv_alpha_apply, New.diagonalAtPlaces, New.diagonalAtPlaces_apply}

\begin{lemma}\label{lem:alpha}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A place $w$ with $P'(\zeta)\in w$ contains $\beta$ or $\bar\beta$; and $\ord_w P'(\zeta)=
\ord_{\bar w}P'(\zeta)$.
\item $\alpha^{-1}$ and $q_1\alpha$ are integral; $\alpha\bar\alpha P'(\zeta)$ is a unit at every
finite place.
\item With $\jmath=-1/\sqrt{-d}$, the idele $\jmath\alpha\bar\alpha$ has order
$-\ord_w\mathfrak D_{E/\Q}$ at every $w$; that is, $\jmath\,\mathfrak a_0\bar{\mathfrak a}_0$ is the
inverse different of $E$. Moreover $\Phi_\tau(\jmath)=i/\sqrt d$ for every $\tau$, and
$(1-\jmath^{-1})/2=\beta$.
\item Every root of unity $y\in E$ is $\delta/\bar\delta$ for a unit $\delta\in\OO_E^\times$ with
$\prod_{v}\Phi_v(\delta)=1$.
\end{enumerate}
\end{lemma}
\lean{New.Parameters.valuation_map_relDifferentGen, New.Parameters.valuation_star_relDifferentGen, New.Parameters.betaKInE_mem_or_star_mem, New.Parameters.inv_alpha_mem, New.Parameters.v_alpha_apply, New.Parameters.v_star_alpha_apply, New.Parameters.v_alpha_mul_star_mul_relDifferentGen, New.Parameters.q₁_mul_alpha_mem, New.Parameters.v_neg_inv_sqrtNegDInE_mul_alpha_mul_star, New.Parameters.v_weilData_j_mul_alpha_mul_star, New.Parameters.weilData_j_eq, New.Parameters.phi_weilData_j, New.Parameters.traceOne_eq_betaKInE, New.Parameters.norm_zeta_pow_eq_one, New.Parameters.norm_zeta_sub_one_eq_one, New.Parameters.exists_unit_prod_phi_eq_one_and_mul_star_eq}

\begin{proof}
(a) $P'(\zeta)$ divides $q_1$, all of whose prime factors divide $\beta\bar\beta=(d+1)/4$; so a prime
$w$ containing $P'(\zeta)$ contains $\beta$ or $\bar\beta$. Any injective endomorphism of $\OO_E$
sends $\zeta$ to a primitive root of order $q_1$, so it sends $P'(\zeta)$ to another generator of
$\mathfrak D_{E/K}$ (\cref{prop:different}(b)); applied to complex conjugation this gives
$\ord_{\bar w}P'(\zeta)=\ord_wP'(\zeta)$.

(b) $\alpha^{-1}$ has components $P'(\zeta)$ or $1$, which are integral; and $q_1\alpha$ has
components $q_1/P'(\zeta)$ or $q_1$, integral by \cref{prop:different}(a). No place contains both
$\beta$ and $\bar\beta$, since $\beta+\bar\beta=1$. If $\beta\in w$, then $\alpha_w=P'(\zeta)^{-1}$
and $\bar\alpha_w=1$ (because $\bar\alpha_w$ is the conjugate of $\alpha_{\bar w}$ and $\beta\notin\bar
w$); if $\bar\beta\in w$, then $\alpha_w=1$ and $\bar\alpha_w$ has the order of $P'(\zeta)^{-1}$ at
$w$ by (a); otherwise $\alpha_w=\bar\alpha_w=1$ and $P'(\zeta)$ is a unit at $w$ by (a).

(c) By (b), $\jmath\alpha\bar\alpha$ has the order of $(P'(\zeta)\sqrt{-d})^{-1}$, which is the order of
$\mathfrak D_{E/\Q}^{-1}$ by \cref{prop:different}(c). The embedding $\Phi_\tau$ is over $K\subset\C$,
so $\Phi_\tau(\sqrt{-d})=i\sqrt d$ and $\Phi_\tau(\jmath)=-1/(i\sqrt d)=i/\sqrt d$; and
$(1-\jmath^{-1})/2=(1+\sqrt{-d})/2$.

(d) Let $q_1=4m$ and $i=\zeta^m$. The conjugates of $\zeta$ over $K$ are the $\zeta^a$ with $a$ a
unit modulo $q_1$, so $\Nm_{E/K}(\zeta^k)=\zeta^{k\sum_aa}=1$, because $a\mapsto-a$ pairs the units and
$\sum_aa\equiv0\pmod{q_1}$. Likewise $\Nm_{E/K}(\zeta-1)=\prod_a(\zeta^a-1)=P(1)$, as $\totient(q_1)$ is
even, and $P(1)=1$ because $q_1$, divisible by $2$ and by $3$, is not a prime power; so $\zeta-1$ is
a unit of norm one. Put $\eta=i(\zeta-1)$; then
\[
  \frac{\eta}{\bar\eta}=\frac{i(\zeta-1)}{-i(\zeta^{-1}-1)}=-\frac{\zeta-1}{-\zeta^{-1}(\zeta-1)}=\zeta .
\]
By \cref{prop:field-E}(d) every root of unity is $\zeta^k$, and $\delta=\eta^k$ serves; by
\cref{prop:field-E}(e) the product of the $\Phi_v(\delta)$ is $\Nm_{E/K}(\delta)=1$.
\end{proof}

\begin{proposition}\label{prop:weil-data-E}
The element $\jmath=-1/\sqrt{-d}$, the idele $\alpha$ of \cref{def:alpha} and a splitting character
$\upsilon$ are Weil data for $E$; such a character exists. We fix it.
\end{proposition}
\lean{New.Parameters.instWeilDataE}

\begin{proof}
The conditions on $\jmath$ and $\alpha$ are that $\jmath$ is purely imaginary and that
$\jmath\alpha\bar\alpha$ generates the inverse different locally at every finite place; both hold by
\cref{lem:alpha}(c). A splitting character exists as soon as every root of unity of $E$ has the form
$\delta/\bar\delta$ with $\delta$ a unit of norm one to $K$; this is the criterion of
\cref{thm:B-splitting-character}, and the hypothesis is \cref{lem:alpha}(d).
\end{proof}

\begin{definition}\label{def:vacuum-root}
Let $\chi_{\mathrm f}(x)=\upsilon(x)\abs x^{-1/2}$ for finite ideles $x$ (extended by $1$ at the
infinite places). The \emph{vacuum root} $s_0\in\C$ is the principal $f$-th root of
$\chi_{\mathrm f}(\alpha)^{-1}=\upsilon(\alpha)^{-1}\abs{\alpha}^{1/2}$.
\end{definition}
\lean{New.Parameters.vacuumRoot, New.Parameters.vacuumRoot_pow_numInfPlaces}

\begin{proposition}\label{prop:vacuum-root}
A positive power of $s_0$ lies in $K$, and for every automorphism $\sigma$ of $\C$ over $K$
\[
  \abs{\sigma(s_0)}^2=\frac{\mathrm{rd}_E}{\sqrt d}.
\]
\end{proposition}
\lean{New.Parameters.exists_chiFin_alpha_pow_mem, New.Parameters.exists_vacuumRoot_pow_mem, New.Parameters.ideleAbs_alpha_eq_prod, New.Parameters.norm_gal_vacuumRoot}

\begin{proof}
A positive power of $\chi_{\mathrm f}(\alpha)$ lies in $K$: $\upsilon$ has finite order on the unit
ideles, and a power of $\alpha$ is, up to such units, the idele of a principal ideal $(y)$, $y\in E$,
at which the value of $\upsilon$ is the archimedean factor, a norm from $E$ to $K$
(\cref{thm:B-splitting-character}). Hence $s_0^n\in K$ for some $n\ge1$, and $\abs{\sigma s_0}^n=
\abs{\sigma(s_0^n)}=\abs{s_0^n}$, so $\abs{\sigma s_0}=\abs{s_0}$. Next, $\abs{s_0}^{2f}=\abs\alpha$ as
$\upsilon$ is unitary. Since $\alpha\bar\alpha P'(\zeta)$ is a unit at every finite place
(\cref{lem:alpha}(b)) and $\abs{\bar\alpha}=\abs\alpha$, we have
$\abs\alpha^2\,\abs{P'(\zeta)}_{\mathrm f}=1$, and the product formula gives
$\abs{P'(\zeta)}_{\mathrm f}^{-1}=\prod_v\abs{P'(\zeta)}_v^2$. Hence
$\abs{s_0}^{2f}=\prod_v\abs{P'(\zeta)}_v=\prod_v\abs{\delta_E}_v/\sqrt d^{\,f}=(\mathrm{rd}_E/\sqrt d)^f$ by
\cref{prop:delta-E}.
\end{proof}

\subsection{The chosen places and characters of given weight}\label{ss:chosen}
For the rest of \cref{sec:field} the data of \cref{def:data} are fixed. Recall that $M=p_0p_1=\pi_M\bar\pi_M$
with $\bar\pi_M\in\OO_K$. The \emph{chosen places} are the finite places $w$ of $E$ with $\pi_M\in w$.
\lean{New.Data.piM, New.Data.IsChosen, New.Data.ChosenPlace, New.Data.piM_mul_star}

\begin{lemma}\label{lem:chosen}
Every chosen place lies above $p_0$ or $p_1$ and has norm $q_w=p_i$; there are finitely many. For
$i=0,1$, $\pi_M\bar\pi_M=p_i c_i$ with $c_i\in\N$ prime to $p_i$, so by \cref{prop:split-one} the
chosen places above $p_i$ are in bijection with $\Phi$.
\end{lemma}
\lean{New.Data.piMBar_ne_zero, New.Data.piM_ne_zero, New.Data.exists_piM_mul_star_eq_levelPrime_mul_coprime,New.Data.exists_levelPrime_mem_of_isChosen, New.Data.isChosen_iff, New.Data.q_eq_levelPrime, New.Data.finite_isChosen}

\begin{proof}
A chosen $w$ contains $\pi_M\bar\pi_M=p_0p_1$, hence $p_0$ or $p_1$. The primes $p_i$ are $\equiv1$
modulo $q_2^2$, hence modulo $q_1d$ (\cref{lem:split-primes}), so \cref{prop:split-one} applies with
$a=\pi_M$ and $c_i=p_{1-i}$.
\end{proof}

At a chosen place $w$ the residue field has $p_i$ elements and $q_2^2\mid p_i-1$, so it carries a
multiplicative character of order $q_2^2$; we fix one, $\omega_w^\flat$, and put
$\omega_w=(\omega^\flat_w)^{q_2}$, of order $q_2$. At the other places $\omega_w=1$. Since $q_1\mid
q_2$, $\omega_w(y)=1$ for every $y$ in the residue field with $y^{q_1}=1$.
\lean{New.Data.exists_mulChar_orderOf_eq_sq_of_isChosen, New.Data.chiMLocalRoot, New.Data.orderOf_chiMLocalRoot, New.Data.chiMLocal, New.Data.chiMLocal_of_isChosen, New.Data.orderOf_chiMLocal, New.Data.chiMLocal_eq_one_of_not_isChosen, New.Data.chiMLocal_apply_eq_one_of_pow_q₁_eq_one, New.Data.chiMLocal_zpow_mul_pow_eq_one}

Let $\U(1)(\Ad)$ be the group of ideles $u$ of $E$ with $u\bar u=1$. A continuous character $\mu$ of
$\U(1)(\Ad)$, trivial on $\U(1)(E)$, \emph{has weight $e\colon\Phi\to\Z$ and tame part
$\psi=(\psi_w)_w$} if almost all $\psi_w$ are trivial and
\[
  \mu(u)=\prod_{v\in\Phi}u_v^{\,e(v)}\prod_{w}\psi_w(u\bmod w)
\]
for every $u$ with integral finite part, where $u_v=\Phi_v(u)$. Let
$w_0(v)=\kappa_0(v)-\Delta/2=\kappa(v)+r^8$ be the lift weight $\kappa_0$ of \cref{def:data} shifted
by half the gap.
\lean{New.AutChar, New.AutChar.HasWeight}

\begin{proposition}\label{prop:characters-of-weight}
For all $a,n\in\N$ there is a character of $\U(1)(\Ad)$, trivial on $\U(1)(E)$, of weight
$-a\,w_0$ and tame part $(\omega_w^n)_w$. We fix such characters $\chi_0$ (for $a=1$, $n=0$) and
$\chi_M$ (for $a=0$, $n=1$).
\end{proposition}
\lean{New.Data.exists_zeta_pow_eq_of_isIntegral, New.Data.prod_phi_zeta_pow_pow_liftWeight_zero_eq_one, New.Data.exists_char_hasWeight, New.Data.chiZero, New.Data.chiM, New.Data.chiZero_hasWeight, New.Data.chiM_hasWeight, New.AutChar.exists_hasWeight_of_prod_eq_one}

\begin{proof}
By \cref{thm:B-characters-of-weight} such a character exists if the formula for $\mu(u)$ gives $1$
at every $\gamma\in\U(1)(E)$ that is integral. Such $\gamma$ is an algebraic integer all of whose
conjugates have absolute value $1$, hence a root of unity, hence $\gamma=\zeta^k$
(\cref{prop:field-E}(d)). At a finite place the residue of $\zeta^k$ is a $q_1$-th root of unity, so
$\omega_w(\zeta^k)=1$. At the infinite places,
$\prod_v\Phi_v(\zeta^k)^{w_0(v)}=1$: the weight $\kappa(v)$ is a multiple of $q_1$ (both $b$ and
$a/x_1$ are, since $q_1x_1\mid b$ and $a=xb$), so $w_0(v)\equiv r^8\pmod{q_1}$ for all $v$, and
$\prod_v\Phi_v(\zeta^k)^{r^8}=\Nm_{E/K}(\zeta^k)^{r^8}=1$.
\end{proof}

\begin{definition}\label{def:critical-pair}
A \emph{pair} for the data is an integer $z$ with $1\le z\le t$ together with a character $\nu$ of
$\U(1)(\Ad)$, trivial on $\U(1)(E)$, of weight $-c$ with $z\le c(v)\le4b$ for all $v\in\Phi$ and
tame part trivial off the chosen places.
\end{definition}
\lean{New.Data.CriticalPair, New.Data.CriticalPair.le_negWeight}

\begin{proposition}\label{prop:finite-pairs}
There are finitely many pairs.
\end{proposition}
\lean{New.Data.finite_criticalPair, New.AutChar.finite_setOf_hasWeight}

\begin{proof}
The weight $c$ and the integer $z$ range over finite sets; the tame part is a family of characters of
the residue fields at the finitely many chosen places; and for a given weight and tame part there are
finitely many characters, since two of them differ by a character of the compact group
$\U(1)(E)\backslash\U(1)(\Ad)$ that is trivial on the open subgroup of $u$ with $u_v=1$ for $v\in\Phi$
and $u_w\equiv1$ modulo $w$ for all $w$, a subgroup of finite index
(\cref{thm:B-characters-of-weight}).
\end{proof}

\section{The theta function of a CM curve at a non-split prime}\label{sec:one-curve}

The divisibility of the derivatives of theta functions of hermitian spaces over $E$ is reduced, in
\cref{sec:normal-form}, to the behaviour of one theta function of one elliptic curve with complex
multiplication by $\OO_K$, read in $\Cp$. This section treats that curve. Its main result,
\cref{thm:exponent}, writes $\theta(\varpi z)$, for a suitable $\varpi$ of positive valuation, as an
integral series times the exponential of a large multiple of an explicit series, the exponent.

\subsection{Conventions at a prime}\label{ss:conventions-prime}
Fix a prime $p$ and a ring homomorphism $\iota_p\colon\C\to\Cp$ (a \emph{$p$-adic place} of $\C$);
complex numbers are read in $\Cp$ through $\iota_p$, usually without notation. Let $v$ be the
valuation of $\Cp$ with $v(p)=1$, so that $\abs x=p^{-v(x)}$, let $\OO$ be its valuation ring and
$\mathfrak m$ the maximal ideal. A power series over $\Cp$ is \emph{integral} if its coefficients lie
in $\OO$, and \emph{integral in degree $n$} if its coefficients of total degree $n$ do. For a series
$G$ without constant term, $\exp G$ is the exponential series evaluated at $G$.

\begin{definition}\label{def:prime-notation}
For a prime $p$ put $q_p=p^2$ if $\chiK(p)=-1$ and $q_p=p$ otherwise, and $\pi_p=\sqrt{-d}$ if $p=d$,
$\pi_p=p$ otherwise. Let $v(\pi_p)$ be $1/2$ if $p=d$ and $1$ otherwise, and
\[
  \rho_p=\frac{v(\pi_p)}{q_p-1},\qquad \gamma_p=\frac1{p-1}-\rho_p .
\]
The set $I_p^\circ$ of \emph{partner exponents} is the set of odd integers $e\ge1$ if $\chiK(p)=-1$,
the set of all $e\ge0$ if $p=d$, and empty if $\chiK(p)=1$; $I_p=I_p^\circ\setminus\{0\}$. The prime
$p$ is \emph{non-split} if $\chiK(p)\ne1$.
\end{definition}
\lean{New.primeNorm, New.piPrime, New.piPrimeValuation, New.varpiValuation, New.gammaPrime, New.partnerExponents, New.positivePartnerExponents, New.piPrimeInt}

\begin{lemma}\label{lem:prime-notation}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\rho_p$ is $1/(p-1)$, $1/(p^2-1)$, $1/(2p-2)$ and $\gamma_p$ is $0$, $p/(p^2-1)$, $1/(2p-2)$ for
$p$ split, inert, ramified in $K$; in all cases $0\le\gamma_p\le1/(p-1)$ and
\[
  \gamma_p=v(\pi_p)\sum_{e\in I_p}p^{-e}.
\]
\item For non-split $p$: $p\ge13$, $\pi_p\bar\pi_p=q_p$, $\abs{\pi_p}=p^{-v(\pi_p)}=
\bigl(p^{-\rho_p}\bigr)^{q_p-1}$, $\pi_p\mid p$ in $\OO$, and $\abs{\pi_p}\le\abs n$ for $0<n<q_p$.
\end{enumerate}
\end{lemma}
\lean{New.varpiValuation_of_split, New.varpiValuation_of_inert, New.varpiValuation_self, New.gammaPrime_of_split, New.gammaPrime_of_inert, New.gammaPrime_self, New.gammaPrime_nonneg, New.gammaPrime_le_one_div, New.hasSum_gammaPrime, New.piPrime_mul_conj, New.norm_piPrime, New.norm_piPrime_eq_rpow_pow, New.piPrimeInt_dvd_natCast, New.norm_piPrime_le_norm_natCast, New.Parameters.thirteen_le_of_chiK_ne_one}

\begin{proof}
(a) If $p$ splits, $q_p=p$ and $v(\pi_p)=1$, so $\rho_p=1/(p-1)$, $\gamma_p=0$, and $I_p$ is empty. If $p$ is inert, $q_p=p^2$ and $v(\pi_p)=1$, so $\rho_p=1/(p^2-1)$ and $\gamma_p=1/(p-1)-1/(p^2-1)=p/(p^2-1)=\sum_{e\text{ odd}}p^{-e}$. If $p=d$, $q_p=p$ and $v(\pi_p)=1/2$, so $\rho_p=1/(2p-2)$ and $\gamma_p=1/(2p-2)=\frac12\sum_{e\ge1}p^{-e}$, the sum over $I_p$. In all cases $0\le\gamma_p\le1/(p-1)$.
 (b) $p\ge13$ is \cref{lem:split-primes}. If $p$ is inert, $\pi_p\bar\pi_p=p^2$; if $p=d$,
$\sqrt{-d}\cdot\overline{\sqrt{-d}}=d$. For $0<n<q_p$ we have $v(n)\le1$ if $q_p=p^2$ and $v(n)=0$ if
$q_p=p$, and $v(n)\le v(\pi_p)$ in both cases except when $p=d$ and $p\mid n$, which cannot happen for
$n<p$.
\end{proof}

\subsection{The curve and its functions}\label{ss:cm-curve}
A \emph{CM lattice} for $d$ is a lattice $\Lambda\subset\C$ stable under multiplication by $\OO_K$,
with a point $t$ of order two modulo $\Lambda$ such that neither $\beta t$ nor $\bar\beta t$ lies in
$\Lambda$, scaled so that $\wp''(t)=2$, together with a square root $a_1$ of $12\wp(t)$. Let $A$ be
the area of a fundamental parallelogram and $H(l,z)=\pi\bar lz/A$. The sigma function $\sigma$ of
$\Lambda$ is the odd theta function for $(H,\chi_\sigma)$ with $\sigma'(0)=1$, where
$\chi_\sigma(l)=1$ if $l/2\in\Lambda$ and $-1$ otherwise. The \emph{theta function} $\theta$ of the
lattice is the twisted translate of $\sigma$ by $t$, normalised by $\theta(0)=1$:
\[
  \theta(z)=\frac{\exp\bigl(-\pi(z\bar t+\abs t^2/2)/A\bigr)\sigma(z+t)}
  {\exp\bigl(-\pi\abs t^2/(2A)\bigr)\sigma(t)} .
\]
It is even, a theta function for $(H,\chi)$ for a multiplier $\chi$ of modulus one, and its zeros
are the points of $t+\Lambda$, all simple. Put
\[
  x(z)=\wp(z+t)-\wp(t),\qquad y(z)=\tfrac12\bigl(\wp'(z+t)-a_1x(z)\bigr),\qquad g=-\log\theta ,
\]
the last one as a power series at $0$ with $g(0)=0$. More generally, the \emph{twisted translate}
of a function $h$ by $u\in\C$ in degree $m$ is
\[
  (T^m_uh)(z)=\exp\bigl(-m\pi(z\bar u+\abs u^2/2)/A\bigr)h(z+u),
\]
and a \emph{section of degree $m$} is an entire function $h$ with $T^m_lh=\chi(l)^mh$ for $l\in\Lambda$.
\lean{New.CMLattice, New.CMLattice.θ, New.CMLattice.translatedX, New.CMLattice.translatedY, New.CMLattice.negLogTheta, New.CMLattice.twistedTranslate, New.CMLattice.sections, New.CMLattice.multiplier}

The following facts are classical; their proofs are recalled in \cref{ss:B-cm}.

\begin{theorem}[Background on the curve]\label{thm:cm-background}
Let $C$ be a CM lattice for $d$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:cm-weierstrass} The point $(x,y)$ lies on the cubic $y^2+a_1xy=x^3+x$; moreover
$x'=2y+a_1x$, $y'=1+3x^2-a_1y$, $x'^2=4x^3+a_1^2x^2+4x$ and $x''=6x^2+a_1^2x+2$. As power series,
$x=z^2+O(z^4)$, $y=z+O(z^2)$, and $g''=g''(0)+x$; in particular $g$ is even and $g(z)=g_2z^2+O(z^4)$.
\item\label{it:cm-sections} For $a\in\OO_K\setminus\{0\}$, $z\mapsto\theta(az)$ is a section of degree
$a\bar a$. The monomials $\theta^{r}\sigma^{2t'}G^{u}$ with $u\le1$ and $r+2t'+3u=m$ span the sections
of degree $m$, where $G$ is the entire function equal to $y\theta^3$ away from the poles of $y$. If
$\delta\in\OO_K\setminus\{0\}$ and $\delta u\in\Lambda$, then $z\mapsto(T^1_u\theta)(\bar\delta z)$ is
a section of degree $\delta\bar\delta$.
\end{enumerate}
Let now $p$ be a prime and $\OO[[y]]$ the ring of series $G(y)$ with $G\in\OO[[X]]$, where $y$ also
denotes the Taylor series of $y$ at $0$ read in $\Cp$.
\begin{enumerate}[label=\textup{(\roman*)},resume]
\item\label{it:cm-group-law} (Integral group law.) $x\in\OO[[y]]$, and $y(z_0+z_1)$ is an integral
series in $y(z_0)$ and $y(z_1)$.
\item\label{it:cm-isogeny} (Integrality along isogenies.) Let $(\delta,s)\in\Cp^2$ be a limit of pairs
$(\alpha,\alpha\bar\alpha)$ with $\alpha\in\OO_K$. Then $y(\delta z)\in\OO[[y]]$ and
$\exp\bigl(s\,g(z)-g(\delta z)\bigr)\in\OO[[y]]$. If $\zeta^{q_p-1}=1$, then $(\zeta,\zeta^{p+1})$ is
such a limit. Moreover $\sqrt{-d}\,g''(0)\in\OO$.
\item\label{it:cm-formal} (The formal parameter.) Let $T$ be the part of $y$ in the degrees $\equiv1$
modulo $q_p-1$. Then $T=z+\cdots$, $\OO[[y]]=\OO[[T]]$, and the coefficients of every element of
$\OO[[y]]$ in degrees below $q_p$ are integral. There are $\varpi\in\Cp$ with $\abs\varpi=p^{-\rho_p}$
and an integral series $Y$ with $T(\varpi z)=\varpi Y(z)$, $Y-Y^{q_p}\equiv z$ and
$Y\equiv\sum_{j\ge0}z^{q_p^j}$ modulo $\pi_p$. For every $\varpi'$ with $\abs{\varpi'}\le p^{-\rho_p}$
and every $G\in\OO[[y]]$, the series $G(\varpi'z)$ is integral.
\end{enumerate}
\end{theorem}
\lean{New.CMLattice.weierstrass_equation, New.CMLattice.deriv_translatedX_sq, New.CMLattice.deriv_translatedY_eq, New.CMLattice.derivative_taylorVia_translatedX_sq, New.CMLattice.derivative_derivative_taylorVia_translatedX, New.CMLattice.derivative_derivative_negLogTheta, New.CMLattice.coeff_two_taylorVia_translatedX, New.CMLattice.coeff_one_negLogTheta, New.CMLattice.comp_mul_mem_sections, New.CMLattice.twistedTranslate_comp_mem, New.CMLattice.sections_le_span_monomialSection, New.CMLattice.translatedY_add_mem_multiSeriesRing, New.CMLattice.rescale_translatedY_mem_of_mem_normPairClosure, New.CMLattice.expSubst_sub_rescale_mem, New.mem_normPairClosure_of_pow_eq_one, New.CMLattice.norm_sqrt_mul_coeff_two_negLogTheta_le_one, New.CMLattice.formalParam, New.CMLattice.isSeriesGenerator_formalParam, New.CMLattice.norm_coeff_le_one_of_lt, New.CMLattice.exists_scaled_formalParam, New.CMLattice.rescale_mem_range_seriesToCp, New.CMLattice.exists_rescale_piPrime_formalParam_eq}

\begin{proof}[Sources]
These are classical facts on the curve with complex multiplication by $\OO_K$ attached to $C$: the equation and the
expansions in \ref{it:cm-weierstrass} come from the Laurent series of the Weierstrass function \cite[Ch.~VI]{Silverman2009};
\ref{it:cm-sections} is the description of theta functions with complex multiplication as sections \cite{Shimura1976};
\ref{it:cm-group-law} is the integrality of the formal group law \cite[Ch.~IV]{Silverman2009}; and \ref{it:cm-isogeny},
\ref{it:cm-formal} come from the theory of complex multiplication \cite[Ch.~II]{Silverman1994} and of formal groups with
complex multiplication \cite{LubinTate1965}. All five are proved in the Lean development.
For non-split $p$ the curve has supersingular reduction at $p$ if $p$ is inert, and additive
reduction becoming supersingular over a ramified extension if $p=d$; \ref{it:cm-formal} is the
statement that multiplication by $\pi_p$ on the formal group is a Lubin--Tate endomorphism of height
two (inert $p$) or one (over the ramified extension), and $\varpi$ is a root of
$\varpi^{q_p-1}=-\pi_p/b_1$ for the unit $b_1$ in $T(\pi_pz)=\pi_pT+b_1T^{q_p}+\cdots$.
\end{proof}

\subsection{The Frobenius congruence}\label{ss:frobenius-congruence}

\begin{theorem}[Frobenius congruence]\label{thm:frobenius-congruence}
Let $p$ be non-split and $\pi=\pi_p$, $q=q_p$. There are $H,H'\in\OO[[y]]$ with
\[
  \theta(\pi z)=\theta(z)^q\,(1+\pi H),\qquad q\,g(z)-g(\pi z)=\pi H' .
\]
\end{theorem}
\lean{New.CMLattice.exists_rescale_theta_eq_pow_mul_aeval, New.CMLattice.norm_piPrime_mul_coeff_negLogTheta_le_one, New.CMLattice.norm_coeff_smul_negLogTheta_sub_rescale_le, New.CMLattice.exists_rescale_theta_eq_pow_mul_one_add_smul, New.CMLattice.exists_negLogTheta_frobenius_congruence, New.ne_two_of_chiK_ne_one, New.odd_primeNorm, New.norm_primeNorm, New.norm_piPrime_le_rpow, New.norm_piPrime_le_norm_mul_succ, New.norm_piPrime_le_norm_sqrt_neg}

\begin{proof}
\emph{Step 1: a polynomial in $x$.} By \cref{thm:cm-background}\ref{it:cm-sections},
$z\mapsto\theta(\pi z)$ is a section of degree $\pi\bar\pi=q$, as is $\theta^q$. Their quotient is
therefore an elliptic function for $\Lambda$; it is even, since $\theta$ is, and its poles lie at the
zeros $t+\Lambda$ of $\theta$, with order at most $q$. An even elliptic function whose only poles lie
on $t+\Lambda$ is a polynomial in $x(z)=\wp(z+t)-\wp(t)$, of degree at most half the order of the
pole. Indeed, let $h$ be such a function with a pole of order $2D'$ at $t$ (even, as $h$ is even about the point $t$ of order two: $h(t+u)=h(-t-u)=h(t-u)$ since $2t\in\Lambda$); as $x$ has a double pole at $t$ and no other pole modulo $\Lambda$, subtracting a multiple of $x^{D'}$ lowers the order of the pole, and an even elliptic function without poles is constant. As $q$ is odd ($p\ne2$ by \cref{lem:prime-notation}(b)), the order of the pole of $\theta(\pi z)/\theta(z)^q$ at $t$, an even number at most $q$, is at most $q-1$, and we get $\theta(\pi z)=\theta(z)^qR(x(z))$
with a polynomial $R$ over $\C$ of degree $D$, $2D<q$. The constant term of $R$ is $1$: at $z=0$, $x(0)=0$ and $\theta(0)=1$. Comparing logarithms,
\[
  R(x)=\exp\bigl(qg(z)-g(\pi z)\bigr).
\]
\emph{Step 2: the coefficients of $g$ below $q$.} Write $g=\sum_ng_nz^n$, so $g_0=g_1=0$. We claim
$\abs{\pi g_n}\le1$ for $n<q$. For $n=2$, $\abs{\sqrt{-d}\,g''(0)}\le1$ by
\cref{thm:cm-background}\ref{it:cm-isogeny}, $g''(0)=2g_2$ with $2$ a unit, and $\abs\pi\le
\abs{\sqrt{-d}}$. For $3\le n<q$, comparing coefficients in $g''=g''(0)+x$ gives
$n(n-1)g_n=x_{n-2}$, where $x_{n-2}$ is integral because $x\in\OO[[y]]$ and $n-2<q$
(\cref{thm:cm-background}\ref{it:cm-group-law},\ref{it:cm-formal}); and one of $n$, $n-1$ is prime
to $p$ while the other is below $q$, so $\abs{n(n-1)}\ge\abs\pi$ by \cref{lem:prime-notation}(b).
Next, for $2\le n<q$ the coefficient $(q-\pi^n)g_n$ of $qg(z)-g(\pi z)$ satisfies
$\abs{(q-\pi^n)g_n}\le\abs{\pi}^2\abs{\pi}^{-1}=\abs\pi$, since $v(q)=2v(\pi)$ and $v(\pi^n)\ge2v(\pi)$.

\emph{Step 3: the congruence for $\theta$.} Let $G=qg-g(\pi z)$. In degrees below $q$, $G$ has
coefficients in $\pi\OO$ and no terms of degree below two. Hence in degrees below $q$ the series
$\exp G=\sum_kG^k/k!$ involves only $k<q/2$, and $\pi^k/k!\in\pi\OO$ for $k\ge1$ because
$v(k!)\le(k-1)/(p-1)\le(k-1)v(\pi)$. Hence $R(x)-1$ has coefficients in $\pi\OO$ in degrees below $q$.
Write $R(X)-1=\sum_{j\le D}r_jX^j$. The coefficient of $z^{2j}$ in $R(x)-1$ is
$r_j+\sum_{i<j}r_i[z^{2j}]x^i$, because $x^i=z^{2i}+\cdots$; the numbers $[z^{2j}]x^i$ are integral
as $2j<q$. By induction on $j$ every $r_j$ lies in $\pi\OO$. Then
$H=\sum_j(r_j/\pi)x^j\in\OO[[y]]$, and $\theta(\pi z)=\theta^q(1+\pi H)$.

\emph{Step 4: the logarithm.} $qg(z)-g(\pi z)=\log(1+\pi H)=\sum_{k\ge1}(-1)^{k-1}\pi^kH^k/k$, and
$\pi^{k-1}/k\in\OO$ because $v(k)\le\log_pk\le(k-1)/2\le(k-1)v(\pi)$. The ring $\OO[[y]]=\OO[[T]]$ is
closed under such convergent sums, so $H'=\sum_k(-1)^{k-1}\pi^{k-1}H^k/k\in\OO[[y]]$.
\end{proof}

\begin{lemma}[The supersingular coefficient]\label{lem:supersingular}
Let $p$ be inert. The coefficient of $z^{p-1}$ in $x$ is a unit of $\OO$.
\end{lemma}
\lean{New.CMLattice.derivative_pow_mul_derivative_taylorVia_translatedX, New.CMLattice.norm_coeff_pow_taylorVia_translatedX_recursion_lt_one, New.CMLattice.coeff_two_mul_taylorVia_translatedX_pow, New.CMLattice.norm_coeff_pow_taylorVia_translatedX_lt_one, New.CMLattice.norm_coeff_taylorVia_translatedX_eq_one, New.lt_primeNorm_of_chiK_eq_neg_one}

\begin{proof}
Let $h_n=[z^{p-1}]x^n$; these are integral, since $x\in\OO[[y]]$ and $p-1<q_p=p^2$. From the
identities of \cref{thm:cm-background}\ref{it:cm-weierstrass},
\[
  (x^nx')'=(4n+6)x^{n+2}+(n+1)a_1^2x^{n+1}+(4n+2)x^n .
\]
The coefficient of $z^{p-1}$ in a derivative $F'$ is $p\,[z^p]F$, and $x^nx'$ is integral in degree
$p<q_p$; so $(4n+6)h_{n+2}+(n+1)a_1^2h_{n+1}+(4n+2)h_n\in\mathfrak m$ for all $n$. Write $p=2m+1$;
then $h_0=0$, and $h_m=[z^{2m}]x^m=1$ since $x=z^2+\cdots$. Suppose $h_1\in\mathfrak m$. For
$n+2\le m$ the number $4n+6=2(2n+3)$ is a unit, as $2n+3<p$; so by induction $h_n\in\mathfrak m$ for
all $n\le m$, contradicting $h_m=1$. Hence $h_1=[z^{p-1}]x$ is a unit.
\end{proof}

\subsection{The exponent}\label{ss:exponent}
Let $p$ be non-split, $q=q_p$, $\pi=\pi_p$, and let $i_0$ be the least positive integer
$\equiv p+1\pmod{q-1}$: $i_0=p+1$ if $p$ is inert and $i_0=2$ if $p=d$. In both cases $i_0<q-1$.
For $\varpi\in\Cp^\times$ put
\[
  c_\varpi=\frac{\varpi^{p+1}}p .
\]
Let $g^\flat$ be the part of $g$ in the degrees $\equiv p+1\pmod{q-1}$, and
$\Xi_1=-g^\flat(\varpi z)/c_\varpi$, the \emph{exponent}.
\lean{New.leastFlatDegree, New.leastFlatDegree_lt, New.add_one_modEq_leastFlatDegree, New.ramified_or_inert, New.CMLattice.negLogThetaPart, New.CMLattice.exponentSeries, New.CMLattice.smul_exponentSeries, New.CMLattice.constantCoeff_negLogThetaPart}

\begin{lemma}[Averaging]\label{lem:averaging}
$\exp(g^\flat-g)\in\OO[[y]]$. Consequently, if $\abs\varpi\le p^{-\rho_p}$, then
$\theta(\varpi z)=W\exp(c_\varpi\Xi_1)$ for an integral series $W$.
\end{lemma}
\lean{New.CMLattice.expSubst_negLogThetaPart_sub_mem, New.CMLattice.exists_rescale_theta_eq_mul_expSubst, New.CMLattice.expSubst_rescale_sub_mem_of_pow_eq_one}

\begin{proof}
Let $\zeta$ run over the $(q-1)$-th roots of unity in $\Cp$. By orthogonality,
$g^\flat(z)=\frac1{q-1}\sum_\zeta\zeta^{-(p+1)}g(\zeta z)$, so
\[
  \exp(g^\flat-g)^{q-1}=\prod_\zeta\exp\bigl(\zeta^{-(p+1)}g(\zeta z)-g(z)\bigr).
\]
In the variable $w=\zeta z$ a factor reads $\exp(s\,g(w)-g(\delta w))$ with $\delta=\zeta^{-1}$ and
$s=\delta^{p+1}$, which lies in $\OO[[y]]$ by \cref{thm:cm-background}\ref{it:cm-isogeny}, since
$\delta^{q-1}=1$; and the substitution $w=\zeta z$ preserves $\OO[[y]]$, because $y(\zeta z)\in
\OO[[y]]$ by the same item. Hence every factor lies in $\OO[[y]]$. The series
$F=\exp(g^\flat-g)$ has constant term $1$ and $F^{q-1}\in\OO[[y]]=\OO[[T]]$. Since $q-1$ is prime to
$p$, the binomial series $(1+X)^{1/(q-1)}=\sum_k\binom{1/(q-1)}kX^k$ has coefficients in $\Z_p$: the binomial coefficients $\binom ak$ are continuous in $a$ and integral for $a\in\N$, and $1/(q-1)$ is a $p$-adic integer, a limit of natural numbers. Write $F^{q-1}=1+h$ with $h\in\OO[[T]]$ without constant term; then $(1+h)^{1/(q-1)}$ is a convergent series in $\OO[[T]]$, and it equals $F$, because both have constant term $1$ and the same $(q-1)$-th power, and a series $1+u$ with $(1+u)^{q-1}=1$ and $u(0)=0$ has $u=0$ ($(q-1)u+\dots=0$ forces the lowest term of $u$ to vanish, as $q-1\ne0$). Hence $F$
lies in $\OO[[T]]$. For the second statement write $\theta=\exp(-g)=\exp(g^\flat-g)\exp(-g^\flat)$ and
substitute $\varpi z$: $\exp(g^\flat-g)(\varpi z)$ is integral by
\cref{thm:cm-background}\ref{it:cm-formal}, and $\exp(-g^\flat(\varpi z))=\exp(c_\varpi\Xi_1)$.
\end{proof}

\begin{lemma}[The functional equation]\label{lem:functional-equation}
Let $\abs\varpi=p^{-\rho_p}$ and let $Y$ be integral with $T(\varpi z)=\varpi Y$. There is
$\lambda\in\OO$ such that for all $n$
\[
  \Bigl(1-\frac{\pi^n}q\Bigr)[z^n]\Xi_1\equiv\lambda\,[z^n]Y^{i_0}\pmod{\pi\OO}.
\]
\end{lemma}
\lean{New.CMLattice.exists_congruencePart_eq_smul_formalParam_pow_add, New.exists_congruencePart_eq_smul_X_pow_add, New.CMLattice.exists_smul_negLogThetaPart_sub_rescale_eq, New.CMLattice.exists_smul_rescale_negLogThetaPart_sub_rescale_eq, New.CMLattice.exists_functional_equation_exponentSeries, New.norm_piPrime_mul_pow_leastFlatDegree_div}

\begin{proof}
By \cref{thm:frobenius-congruence}, $qg(z)-g(\pi z)=\pi G$ with $G\in\OO[[T]]$. Taking parts in the
degrees $\equiv p+1\equiv i_0\pmod{q-1}$ commutes with $z\mapsto\pi z$, which multiplies the
coefficient of degree $n$ by $\pi^n$. Write $G=\sum_kc_kT^k$ with $c_k\in\OO$; since $T$ has terms
only in degrees $\equiv1$, the power $T^k$ has terms only in degrees $\equiv k$, and the part of $G$ in
the degrees $\equiv i_0$ is $\sum_{k\equiv i_0}c_kT^k=\lambda'T^{i_0}+T^{i_0+q-1}H$ with
$\lambda'=c_{i_0}$ and $H\in\OO[[T]]$ (here $i_0<q-1$ is used). Thus
\[
  qg^\flat(z)-g^\flat(\pi z)=\pi\bigl(\lambda'T^{i_0}+T^{i_0+q-1}H\bigr).
\]
Substitute $\varpi z$ and use $T(\varpi z)=\varpi Y$: with $f(z)=g^\flat(\varpi z)$,
\[
  qf(z)-f(\pi z)=\pi\varpi^{i_0}\bigl(\lambda'Y^{i_0}+\varpi^{q-1}R\bigr),\qquad
  R=Y^{i_0+q-1}H(\varpi z)\ \text{integral}.
\]
Comparing coefficients of $z^n$ and dividing by $-qc_\varpi$ gives
\[
  \Bigl(1-\frac{\pi^n}q\Bigr)[z^n]\Xi_1=u\bigl(\lambda'[z^n]Y^{i_0}+\varpi^{q-1}[z^n]R\bigr),\qquad
  u=-\frac{\pi\varpi^{i_0}}{qc_\varpi}.
\]
Here $v(u)=v(\pi)+i_0\rho_p-v(q)-(p+1)\rho_p+1$. For inert $p$, $i_0=p+1$, $v(\pi)=1$ and $v(q)=2$, so $v(u)=1+0-2+1=0$; for $p=d$, $i_0=2$, $v(\pi)=\frac12$, $v(q)=1$ and $\rho_p=1/(2p-2)$, so $v(u)=\frac12+2\rho_p-1-(p+1)\rho_p+1=\frac12-(p-1)\rho_p=0$. Moreover $\abs{\varpi^{q-1}}=\abs\pi$ by
\cref{lem:prime-notation}(b). Hence $\lambda=u\lambda'$ serves.
\end{proof}

For a set $S$ of exponents put
\[
  \Pi_S(z)=\sum_{i\in S}z^{p^i}.
\]
Over a ring of characteristic $p$ the following identities hold, where the sums run over $j\ge0$:
\begin{align}
  \Pi_{\mathrm{odd}}\,\Pi_{\mathrm{even}}&=\sum_{e\text{ odd}}\sum_j\bigl(z^{p^e}z\bigr)^{p^j},
  \label{eq:odd-even}\\
  \Pi_{\N}^2-\tfrac12z^2&=\tfrac12z^2+\sum_{j\ge1}(zz)^{p^j}+2\sum_{e\ge1}\sum_j\bigl(z^{p^e}z\bigr)^{p^j}.
  \label{eq:all-square}
\end{align}
Indeed, the products $z^{p^a}z^{p^b}$ with $a$ odd and $b$ even are the terms $(z^{p^e}z)^{p^j}$
with $e=\abs{a-b}$ and $j=\min(a,b)$, and each pair $(e,j)$ with $e$ odd arises exactly once (from
$a=j+e$ if $j$ is even, from $b=j+e$ if $j$ is odd); and $\Pi_\N^2=\sum_iz^{2p^i}+2\sum_{i<i'}
z^{p^i+p^{i'}}$.
\lean{New.hasSum_primePowerSeries_odd_mul_even, New.hasSum_primePowerSeries_univ_sq_sub, New.coeff_primePowerSeries_odd_mul_even, New.coeff_primePowerSeries_univ_sq, New.map_reducePiPrime_eq_primePowerSeries, New.C_dvd_pow_sub_primePowerSeries_odd_mul_even, New.C_dvd_sq_sub_primePowerSeries_univ_sq}

\begin{theorem}[The exponent on one curve]\label{thm:exponent}
Let $C$ be a CM lattice for $d$ and $p$ a non-split prime. There are $\varpi\in\Cp$ with
$\abs\varpi=p^{-\rho_p}$, integral series $W$ and $\Xi$ with $\Xi(0)=0$, and numbers
$\lambda_{ej}\in\OO$ ($e\in I_p^\circ$, $j\ge0$) such that
\[
  \theta(\varpi z)=W\exp(c_\varpi\Xi),\qquad
  \Xi\equiv\sum_{e\in I_p^\circ}\sum_{j\ge0}\lambda_{ej}\bigl(z^{p^e}z\bigr)^{p^j}\pmod{\pi_p}.
\]
If $p$ is inert, the $\lambda_{e0}$ with $e$ odd are units.
\end{theorem}
\lean{New.CMLattice.exists_exponent_tsum, New.CMLattice.coeff_exponentSeries_eq_zero_of_lt, New.CMLattice.norm_coeff_exponentSeries_sub_le, New.CMLattice.exists_seriesToCp_eq_exponentSeries_of_inert, New.CMLattice.exists_seriesToCp_eq_exponentSeries_of_ramified, New.CMLattice.norm_coeff_exponentSeries_eq_one, New.CMLattice.exists_eq_exponentSeries_dvd_sub_tsum_of_inert, New.CMLattice.exists_exponentSeries_tsum_of_ramified, New.exists_seriesToCp_eq_and_C_dvd_sub, New.summable_smul_X_pow_mul_X_pow, New.norm_piPrime_pow_div_le, New.piPrime_sq_of_ramified}

\begin{proof}
Take $\varpi$ and $Y$ as in \cref{thm:cm-background}\ref{it:cm-formal}. By \cref{lem:averaging}
we have $\theta(\varpi z)=W\exp(c_\varpi\Xi_1)$ with $W$ integral, and $\Xi_1$ has no terms below degree
$i_0$, since its terms have degrees $\equiv i_0$ modulo $q-1>i_0$. Let $\lambda$ be as in
\cref{lem:functional-equation}. For $n>2$ we have $\abs{\pi^n/q}\le\abs\pi$, so the factor
$1-\pi^n/q$ is $\equiv1$; for $n<i_0$ both sides of the functional equation vanish (also
$[z^n]Y^{i_0}=0$, as $Y=z+\cdots$).

\emph{Inert $p$.} Then $i_0=p+1>2$, so every $n$ satisfies $n<i_0$ or $n>2$, and
$[z^n]\Xi_1\equiv\lambda[z^n]Y^{p+1}$ for all $n$. In particular $\Xi_1=\Xi$ is integral, and
$\Xi\equiv\lambda Y^{p+1}$. Since $Y\equiv\Pi_{\mathrm{even}}$ modulo $\pi=p$ (as $q=p^2$),
$Y^{p+1}=Y^pY\equiv\Pi_{\mathrm{odd}}\Pi_{\mathrm{even}}$, and \eqref{eq:odd-even} gives the
congruence with $\lambda_{ej}=\lambda$. The coefficient of $z^{p+1}$ in
$\Pi_{\mathrm{odd}}\Pi_{\mathrm{even}}$ is $1$ (the term $e=1$, $j=0$), so $\lambda\equiv[z^{p+1}]\Xi$.
Finally $[z^{p+1}]\Xi_1=-(p/\varpi^{p+1})\varpi^{p+1}g_{p+1}=-pg_{p+1}$, and comparing coefficients of
$z^{p-1}$ in $g''=g''(0)+x$ gives $[z^{p-1}]x=(p+1)p\,g_{p+1}$; as $p+1$ is a unit,
\cref{lem:supersingular} shows that $[z^{p+1}]\Xi$ is a unit, hence so is $\lambda$.

\emph{$p=d$.} Then $q=p$, $\pi^2=-p$, $i_0=2$. For $n\ne2$ we get $[z^n]\Xi_1\equiv\lambda[z^n]Y^2$ as
before. For $n=2$ the factor is $1-\pi^2/p=2$, so $2[z^2]\Xi_1\equiv\lambda c$ with $c=[z^2]Y^2$; since
$Y\equiv\Pi_\N$ we have $c\equiv1$, and hence $[z^2]\Xi_1\equiv\lambda(c-\frac12)$. Thus $\Xi_1=\Xi$ is
integral and $\Xi\equiv\lambda(Y^2-\frac12z^2)\equiv\lambda(\Pi_\N^2-\frac12z^2)$, and
\eqref{eq:all-square} gives the congruence with $\lambda_{00}=\lambda/2$, $\lambda_{0j}=\lambda$ for
$j\ge1$ and $\lambda_{ej}=2\lambda$ for $e\ge1$. The integrality of $\Xi$ in both cases uses that a
series congruent modulo $\pi$ to an integral one is integral: its coefficients differ from integral numbers by multiples of $\pi$, which are integral. In both cases $\Xi(0)=0$, as $\Xi_1$ has no terms below degree $i_0\ge2$.
\end{proof}

\begin{remark}\label{rem:exponent-size}
The factor $c_\varpi$ has valuation $(p+1)\rho_p-1<0$, and $c_\varpi\pi_p$ has valuation
$(p+1)\rho_p-1+v(\pi_p)=1/(p-1)$ in both cases. This is the threshold below which the exponential
series is integral: if $\abs{c\pi}\le p^{-1/(p-1)}$ and $G$ has coefficients in $\pi\OO$, then
$\exp(cG)$ is integral. \Cref{thm:exponent} therefore says that the obstruction to the integrality
of $\theta(\varpi z)$ is carried by the reduction of $\Xi$ modulo $\pi_p$, which is the explicit
series of couplings $z^{p^e}z$.
\end{remark}
\lean{New.Parameters.norm_pow_succ_div_mul_piPrimeInt, New.norm_coeff_expSubst_smul_le_one}

\section{Couplings, the normal form and the count}\label{sec:normal-form}

We pass from one curve to products of theta functions in many variables. The variables are indexed
by pairs $(\tau,i)$ of a place $\tau$ in a finite set $\Phi$ and a coordinate $i$ in a finite set; a
\emph{partner rule} assigns to each exponent $e\ge0$ and place $\tau$ a place $\mathrm{pr}_e\tau$.
In the application $\Phi$ is the group of infinite places of $E$ and $\mathrm{pr}_e\tau=-p^e\tau$.
The main result, \cref{thm:count}, bounds from below the valuation of the derivatives at $0$ of a
series in normal form along products of minors.

\subsection{Couplings and the normal form}\label{ss:couplings}
Let $c$ be a finite set and $z=(z_{\tau,i})_{(\tau,i)\in\Phi\times c}$. For $e\ge0$ the
\emph{coupling} is
\[
  \Gamma_e=\sum_{(\tau,i)}z_{\tau,i}^{\,p^e}\,z_{\mathrm{pr}_e\tau,i},
\]
and for a set $S$ of exponents and numbers $\lambda=(\lambda_{ej})$ in $\OO$
\[
  \Xi_{S,\lambda}=\sum_{e\in S}\sum_{j\ge0}\lambda_{ej}\,\Gamma_e^{\,p^j}.
\]
The sum converges coefficientwise, since $\Gamma_e^{p^j}$ is homogeneous of degree
$(p^e+1)p^j$. A series $F$ over $\Cp$ in the variables $z$ \emph{has the normal form}
$(S,\mathrm{pr},\varpi,\lambda)$ if
\[
  F(\varpi z)=W\exp\bigl(c_\varpi\,\Xi_{S,\lambda}\bigr)
\]
for an integral series $W$, where $c_\varpi=\varpi^{p+1}/p$.
\lean{New.coupling, New.couplingSum, New.HasNormalForm, New.hasSum_couplingSum, New.rescale_coupling, New.le_order_coupling, New.constantCoeff_couplingSum}

\begin{lemma}\label{lem:exp-integral}
Let $a\in\Cp$ and $\pi\in\OO$ with $\abs{a\pi}\le p^{-1/(p-1)}$, and let $G$ be an integral series
without constant term whose coefficients of degree at most $B$ are divisible by $\pi$. Then $\exp(aG)$
is integral in all degrees at most $B$.
\end{lemma}
\lean{New.norm_coeff_expSubst_smul_le_one}

\begin{proof}
In degrees at most $B$ the coefficients of $G^k$ are divisible by $\pi^k$, and only $k\le B$ occurs.
The coefficients of $a^kG^k/k!$ in these degrees have valuation at least
$k\,v(a\pi)-v(k!)\ge k/(p-1)-(k-1)/(p-1)>0$, by Legendre's formula $v(k!)=(k-s_p(k))/(p-1)$ with
$s_p(k)\ge1$ the sum of the $p$-adic digits.
\end{proof}

\begin{proposition}\label{prop:normal-form-rules}
Let $F$ have the normal form $(S,\mathrm{pr},\varpi,\lambda)$, and let $\pi\in\OO$ with
$\abs{c_\varpi\pi}\le p^{-1/(p-1)}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:nf-mod} \emph{(Reduction modulo $\pi$.)} If $F(\varpi z)=W\exp(c_\varpi\Xi)$ with $W$,
$\Xi$ integral, $\Xi(0)=0$ and $\Xi\equiv\Xi_{S,\lambda}\pmod\pi$, then $F$ has the normal form
$(S,\mathrm{pr},\varpi,\lambda)$.
\item\label{it:nf-scale} \emph{(Scaling.)} For $\alpha\in\OO$ the series $F(\alpha z)$ has the normal
form $(S,\mathrm{pr},\varpi,\lambda')$ with $\lambda'_{ej}=\alpha^{(p^e+1)p^j}\lambda_{ej}$. If
$\varpi\ne0$ and $\abs{\varpi'}=\abs\varpi$, then $F$ has a normal form
$(S,\mathrm{pr},\varpi',\lambda'')$ for some $\lambda''$.
\item\label{it:nf-subst} \emph{(Substitution.)} If $Z=(Z_x)$ are integral series without constant term
in other variables, then $F(\varpi Z)=W'\exp\bigl(c_\varpi\,\Xi_{S,\lambda}(Z)\bigr)$ with $W'$
integral.
\item\label{it:nf-integral} \emph{(Integrality.)} If moreover $\pi$ divides $\Gamma_e(Z)$ for all $e\in S$
with $p^e\le B$, then $F(\varpi Z)$ is integral in all degrees at most $B$.
\end{enumerate}
\end{proposition}
\lean{New.HasNormalForm.of_dvd_sub, New.HasNormalForm.rescale, New.rescale_couplingSum, New.HasNormalForm.exists_of_norm_eq, New.HasNormalForm.exists_subst_eq_mul_expSubst, New.subst_expSubst, New.subst_coupling, New.hasSum_subst_couplingSum, New.le_order_subst_coupling_pow, New.dvd_coeff_subst_couplingSum, New.HasNormalForm.norm_coeff_subst_le_one}

\begin{proof}
(a) We have
\[
  F(\varpi z)=W\exp(c_\varpi\Xi_{S,\lambda})\exp\bigl(c_\varpi(\Xi-\Xi_{S,\lambda})\bigr),
\]
and the last factor is integral by \cref{lem:exp-integral} applied in all degrees; we absorb it into
$W$. (b) The series $F(\alpha\varpi z)=W(\alpha z)\exp(c_\varpi\Xi_{S,\lambda}(\alpha z))$ has the
integral factor $W(\alpha z)$, and $\Gamma_e(\alpha z)=\alpha^{p^e+1}\Gamma_e(z)$. For the second statement write $\varpi'=u\varpi$
with $\abs u=1$; then $F(\varpi'z)=W(uz)\exp(c_{\varpi'}u^{-(p+1)}\Xi_{S,\lambda}(uz))$, which is the
normal form with $\lambda''_{ej}=u^{(p^e+1)p^j-(p+1)}\lambda_{ej}$.
(c) Substitute $Z$ into $F(\varpi z)=W\exp(c_\varpi\Xi_{S,\lambda})$; substitution of series without
constant term commutes with products, with convergent sums and with the exponential.
(d) The series $\Gamma_e(Z)^{p^j}$ has order at least $p^e+1$, so for $p^e>B$ it does not contribute
in degrees at most $B$; for the other $e\in S$ it is divisible by $\pi$. Hence $\Xi_{S,\lambda}(Z)$ has
coefficients divisible by $\pi$ in degrees at most $B$, and (c) and \cref{lem:exp-integral} give the
claim.
\end{proof}

For the sharpness of the count (\cref{sec:sharpness}) we also need the derivatives of
$\Xi_{S,\lambda}$ modulo $p$. For a variable $y=(\tau',i)$ let $\Pi_{e,y}=\sum z_x^{p^e}$, the sum over
the $x=(\tau,i)$ with $(\mathrm{pr}_e\tau,i)=y$.

\begin{lemma}\label{lem:derivative-coupling-sum}
If $0\notin S$, then $\partial\Xi_{S,\lambda}/\partial z_y\equiv\sum_{e\in S}\lambda_{e0}\Pi_{e,y}
\pmod p$. In particular, modulo $\mathfrak m$ the only monomials of $\partial\Xi_{S,\lambda}/\partial
z_y$ are the $z_x^{p^e}$ with $e\in S$ and $(\mathrm{pr}_e\tau,i)=y$, with coefficient
$\lambda_{e0}$.
\end{lemma}
\lean{New.partnerPowerSum, New.dvd_pderiv_pow_pow, New.dvd_pderiv_coupling_sub, New.coeff_partnerPowerSum_self, New.exists_single_of_coeff_partnerPowerSum_ne_zero, New.le_order_partnerPowerSum, New.summable_smul_partnerPowerSum, New.dvd_pderiv_couplingSum_sub, New.residue_coeff_pderiv_couplingSum_eq, New.residue_coeff_pderiv_couplingSum, New.exists_eq_single_of_residue_coeff_pderiv_ne_zero}

\begin{proof}
For $j\ge1$ the derivative of $G^{p^j}$ is $p^jG^{p^j-1}\partial G$, divisible by $p$. For $e\ge1$
the derivative of $z_x^{p^e}z_{x'}$ is $z_x^{p^e}$ in $z_{x'}$ and divisible by $p$ in $z_x$. Hence
$\partial\Gamma_e/\partial z_y\equiv\Pi_{e,y}$ for $e\ge1$, and only the terms $j=0$ count.
\end{proof}

\subsection{Resolutions of the identity and theta products}\label{ss:resolutions}
Let now $\Phi$ be the group of infinite places of $E=K(\zeta)$ (for the parameters and some $s$), and
let $n$ be a finite set. For $y\in E^n$ the linear form $y^\dagger z=\sum_{(\tau,i)}
\overline{\Phi_\tau(y_i)}\,z_{\tau,i}$ has coefficients $y^\dagger_{\tau,i}=\overline{\Phi_\tau(y_i)}$.
A family of vectors $u_j\in E^n$, $j\in J$, with multiplicities $m_j\in\N$ is a \emph{resolution of
the identity} if
\[
  z=\sum_jm_j\,(u_j^\dagger z)\,u_j\qquad\text{for all }z\in\C^{\Phi\times n},
\]
where $u_j$ is read as the vector $(\Phi_\tau(u_{j,i}))_{\tau,i}$. Equivalently
$\sum_jm_j\overline{(u_j^\dagger z')}(u_j^\dagger z)=\sum_x\overline{z'_x}z_x$ (Parseval). An element
$y\in E$ is \emph{integral above $p$} if it is integral at every place of $E$ above $p$; then
$y=a/N$ with $a\in\OO_E$ and $N\in\N$ prime to $p$, and $\abs{\sigma(y)}\le1$ for every embedding
$\sigma\colon E\to\Cp$.
\lean{New.dagger, New.daggerForms, New.IsResolution, New.IsResolution.sum_conj_mul, New.IsIntegralAbove, New.IsIntegralAbove.exists_mul_eq, New.IsIntegralAbove.norm_le_one, New.IsIntegralAbove.norm_conj_le_one, New.IsResolution.sum_smul_linearSeries}

Let $C$ be a CM lattice for $d$ and $\theta$, $y$ its functions (\cref{ss:cm-curve}). For linear forms
$\mu_j$ over $\Cp$ and multiplicities $m_j$ put
\[
  \Theta_{\mu,m}=\prod_j\theta(\mu_jz)^{m_j},
\]
and let $\OO[[y(\mu z)]]$ be the ring of series $G\bigl((y(\mu_jz))_j\bigr)$ with $G$ integral. If the
$\mu_j$ are integral, $\OO[[y(\mu z)]]$ is stable under partial derivatives, since by
\cref{thm:cm-background}\ref{it:cm-weierstrass} $\partial y(\mu_jz)/\partial z_x=\mu_{jx}(1+3x(\mu_jz)^2-
a_1y(\mu_jz))$ and $x\in\OO[[y]]$; and scaling $z\mapsto az$ maps $\Theta_{\mu,m}$ to $\Theta_{a\mu,m}$
and $\OO[[y(\mu z)]]$ to $\OO[[y(a\mu z)]]$.
\lean{New.CMLattice.thetaProd, New.CMLattice.multiSeriesRing, New.CMLattice.mem_multiSeriesRing_iff, New.CMLattice.rescale_thetaProd, New.CMLattice.rescale_mem_multiSeriesRing, New.CMLattice.pderiv_mem_multiSeriesRing, New.CMLattice.subst_mem_multiSeriesRing, New.map_rescale, New.CMLattice.pderiv_translatedY_subst_linearSeries, New.CMLattice.pderiv_translatedX_subst_linearSeries, New.Space.jetSeries_mul_eq_rescale}

For a prime $p\nmid q_1$, the \emph{partner} of $\tau\in\Phi$ at the exponent $e$ is
$\mathrm{pr}_e\tau=(-p^e)\,\tau$, the product of $\tau$ with the place of the class of $-p^e$ modulo
$q_1$.
\lean{New.Parameters.partner}

\begin{lemma}[Partners]\label{lem:partners}
Let $p$ be non-split, $e\in I_p^\circ$, $\tau\in\Phi$ and $\tau'=\mathrm{pr}_e\tau$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Phi_\tau(a)^{p^e}\equiv\overline{\Phi_{\tau'}(a)}\pmod{\pi_p}$ for $a\in\OO_E$, and
$\overline{\Phi_\tau(y)}^{\,p^e}\equiv\Phi_{\tau'}(y)\pmod{\pi_p}$ for $y\in E$ integral above $p$.
\item For $y\in E^n$ integral above $p$,
$(y^\dagger z)^{p^e}\equiv\sum_{(\tau,i)}\Phi_{\mathrm{pr}_e\tau}(y_i)\,z_{\tau,i}^{p^e}\pmod{\pi_p}$.
\item For a resolution of the identity $(u_j,m_j)$ by vectors integral above $p$,
\[
  \sum_jm_j\,(u_j^\dagger z)^{p^e}(u_j^\dagger z)\equiv\Gamma_e\pmod{\pi_p}.
\]
\end{enumerate}
\end{lemma}
\lean{New.piPrimeInt_dvd_iff, New.Parameters.norm_pow_sub_conj_partner_le, New.Parameters.norm_conj_pow_sub_partner_le, New.Parameters.dvd_pow_sub_sum_partner, New.Parameters.norm_daggerForms_le_one, New.Parameters.piPrimeInt_dvd_sum_linearSeries_sub_coupling}

\begin{proof}
(a) Let $\varphi\colon\OO_E\to\OO/\pi_p$ be the reduction of $\iota_p\circ\Phi_1$, a ring homomorphism to
a ring of characteristic $p$. Since $\Phi_v=\Phi_1\circ g_v$ and complex conjugation commutes with
$\Phi_{\tau'}$, the two sides of the first congruence are the ring homomorphisms
$\psi_1(a)=\varphi(g_\tau a)^{p^e}$ and $\psi_2(a)=\varphi(g_{\tau'}\bar a)$. As $\OO_E=\Z[\zeta,\beta]$
(\cref{prop:different}), it suffices to compare them at $\zeta$ and at $\sqrt{-d}$. At $\zeta$:
$\psi_1(\zeta)=\varphi(\zeta)^{a_\tau p^e}$ and $\psi_2(\zeta)=\varphi(\zeta)^{-a_{\tau'}}$, equal since
$a_{\tau'}\equiv-p^ea_\tau\pmod{q_1}$ (here $p\nmid q_1$). At $\sqrt{-d}$: $\psi_2(\sqrt{-d})=
-\varphi(\sqrt{-d})$. If $p$ is inert, $\varphi(\sqrt{-d})^p=\chiK(p)\varphi(\sqrt{-d})=-\varphi(\sqrt{-d})$
as in the proof of \cref{lem:frobenius-generators}, so $\psi_1(\sqrt{-d})=(-1)^e\varphi(\sqrt{-d})$,
which is $\psi_2(\sqrt{-d})$ since $e$ is odd. If $p=d$, then $\varphi(\sqrt{-d})=0$ as
$\pi_d=\sqrt{-d}$, and both sides vanish. For the second congruence apply the first to $\bar a$, where
$y=a/N$ with $N$ prime to $p$, and use $N^{p^e}\equiv N\pmod p$.
(b) Modulo $p$ the $p^e$-th power is additive; apply (a) to each coefficient.
(c) By (b) the left side is congruent to
$\sum_{(\tau,i)}z_{\tau,i}^{p^e}\sum_jm_j\Phi_{\mathrm{pr}_e\tau}(u_{j,i})(u_j^\dagger z)$, and the inner
sum is the coordinate $(\mathrm{pr}_e\tau,i)$ of $\sum_jm_j(u_j^\dagger z)u_j=z$.
\end{proof}

\begin{lemma}\label{lem:sum-of-exponents}
Let $\pi\mid p$ in $\OO$, let $\Xi$ be an integral series in one variable with
$\Xi\equiv\sum_{e\in S}\sum_j\lambda_{ej}(X^{p^e}X)^{p^j}\pmod\pi$, and let $L_i$ be integral series
without constant term, with multiplicities $m_i$, such that
$\sum_im_iL_i^{p^e}L_i\equiv\Gamma_e\pmod\pi$ for $e\in S$. Then
$\sum_im_i\Xi(L_i)\equiv\Xi_{S,\lambda}\pmod\pi$.
\end{lemma}
\lean{New.dvd_sum_subst_sub_couplingSum, New.expSubst_nsmul, New.rescale_subst_linearSeries_coe, New.seriesToCp_subst}

\begin{proof}
Substitution is continuous, so $\Xi(L_i)\equiv\sum_{e,j}\lambda_{ej}(L_i^{p^e}L_i)^{p^j}$. Modulo $p$,
and hence modulo $\pi$, $p^j$-th powers are additive and $m^{p^j}\equiv m$ for integers $m$, so
$\sum_im_i(L_i^{p^e}L_i)^{p^j}\equiv(\sum_im_iL_i^{p^e}L_i)^{p^j}\equiv\Gamma_e^{p^j}$.
\end{proof}

\begin{theorem}[Normal form of theta products]\label{thm:normal-form-theta}
Let $p$ be non-split and $C=\mathcal E_0$ the CM curve fixed in \cref{ss:vacuum-scale}. There are
$\varpi\in\Cp$ with $\abs\varpi=p^{-\rho_p}$ and $\lambda_{ej}\in\OO$, with $\lambda_{e0}$ a unit for
odd $e$ if $p$ is inert, such that the following holds. For every resolution of the identity
$(u_j,m_j)$ by vectors of $E^n$ integral above $p$ and every $H\in\OO[[y(u^\dagger z)]]$, the series
$\Theta_{u^\dagger,m}\,H$ has the normal form $(I_p^\circ,\mathrm{pr},\varpi,\lambda)$.
\end{theorem}
\lean{New.Parameters.exists_hasNormalForm, New.CMLattice.rescale_thetaProd_eq_mul_expSubst, New.CMLattice.rescale_mem_range_of_mem_multiSeriesRing, New.coeff_subst_linearSeries, New.rescale_subst_linearSeries}

\begin{proof}
Take $\varpi$, $W$, $\Xi$, $\lambda$ from \cref{thm:exponent}. The forms $\mu_j=u_j^\dagger$ are
integral by \cref{lem:partners}. Then
\[
  \Theta_{\mu,m}(\varpi z)=\prod_jW(\mu_jz)^{m_j}\cdot\exp\Bigl(c_\varpi\sum_jm_j\Xi(\mu_jz)\Bigr),
\]
and $H(\varpi z)$ is integral, because $y(\varpi w)=\varpi Y'(w)$ for an integral $Y'$ (write $y$ as an
integral series in $T$ and use $T(\varpi w)=\varpi Y(w)$). By \cref{lem:partners}(c) and
\cref{lem:sum-of-exponents} with $\pi=\pi_p$, $\sum_jm_j\Xi(\mu_jz)\equiv\Xi_{I_p^\circ,\lambda}$, and
\cref{prop:normal-form-rules}\ref{it:nf-mod} applies, since $\abs{c_\varpi\pi_p}=p^{-1/(p-1)}$
(\cref{rem:exponent-size}).
\end{proof}

\subsection{Products of minors and the predicted divisibility}\label{ss:minors}
Let $n$, $n'$ be finite sets of columns and rows, $N=\#n'$, and consider variables $z_{\tau,b,a}$,
the entries $(b,a)\in n'\times n$ of matrices $z_\tau$, one for each place $\tau$. A \emph{diagram}
at the place $\tau$ is given by the numbers $\kappa(\tau,h)$ of its columns of height $h$; a
\emph{filling} $i'$ puts a row $i'(\tau,h,j,b)\in n'$ into the box $b<h$ of the column $j$ of height
$h$ at $\tau$. For matrices $y_\tau$ with rows indexed by $n$ and columns by $\N$, the \emph{product of
minors} $P_{i',y}$ is the polynomial
\[
  P_{i',y}(z)=\prod_\tau\prod_{h<N}\prod_{j<\kappa(\tau,h)}
  \det\Bigl(\bigl(z_\tau y_\tau\bigr)_{i'(\tau,h,j,b),k}\Bigr)_{b,k<h},
\]
the product over the columns of height below $N$ of the minor of $z_\tau y_\tau$ on the rows of the
column and its first $h$ columns. It is homogeneous of degree $B=\sum_\tau\sum_{h<N}h\kappa(\tau,h)$,
the number of boxes in columns of height below $N$. For a polynomial $Q$ and a series $F$ we write
$Q(\partial)F(0)$ for the value at $0$ of $Q(\partial)F$, the \emph{jet} of $F$ along $Q$.
\lean{New.minorProd, New.boxes, New.jet, New.DirectionVar, New.card_directionVar_le}

Among the heights below $N$ let $a_\tau$ be the number of columns of height one at $\tau$, $a'_\tau$
the number of the other columns and $l_\tau$ the number of their boxes. The \emph{predicted
divisibility} at a non-split prime $p$ is
\begin{multline*}
  D_p(\kappa)=v(\pi_p)\sum_{e\in I_p}\sum_\tau\Bigl(\Bigl(\frac{a_\tau}{p^e}-a_{\tau'}-a'_{\tau'}\Bigr)_{\!+}
  +\Bigl(\frac{l_\tau}{p^e}-l_{\tau'}\Bigr)_{\!+}-\frac{a'_\tau}{p^e}\Bigr)\\
  -[p=d]\,\frac12\sum_\tau\bigl(\min(a_\tau,a_{\tau''}+a'_{\tau''})+a'_\tau+\min(l_\tau,l_{\tau''})\bigr),
\end{multline*}
where $\tau'=\mathrm{pr}_e\tau$ and $\tau''=\mathrm{pr}_0\tau$. For a set $\mathcal M$ of \emph{marked}
places let $\kappa^\circ$ be $\kappa$ without its columns of height one at the marked places, and for
places $\sigma$, $\sigma'$ and $e\ge0$ let the \emph{deduction term} be
\[
  \delta_e(\sigma,\sigma')=\min\Bigl(\frac{t_\sigma}{p^e},\,r_{\sigma'}+t_{\sigma'}\Bigr)+\frac{r_\sigma}{p^e}
  +\min\Bigl(\frac{B_\sigma}{p^e},\,B_{\sigma'}\Bigr),
\]
where $t_\sigma$ is the number of columns of height one at $\sigma$ ($0$ if $\sigma$ is marked),
$r_\sigma=a'_\sigma$ and $B_\sigma=l_\sigma$.
\lean{New.heightOneColumns, New.lowColumnCount, New.lowBoxCount, New.predictedDivisibility, New.eraseHeightOne, New.deductionTerm, New.deductionAt, New.deductionTerm_empty, New.deductionTerm_eraseHeightOne}

\begin{lemma}\label{lem:deduction-identity}
Without marked places,
$v(\pi_p)\sum_{e\in I_p^\circ}\sum_\tau\delta_e(\tau,\mathrm{pr}_e\tau)=\gamma_pB-D_p(\kappa)$, the
series converging. With marked places and for every $e_0$,
\[
  v(\pi_p)\sum_{e\in I_p^\circ,\,e\le e_0}\sum_\tau\delta_e(\tau,\mathrm{pr}_e\tau)
  \le\gamma_pB^\circ-D_p(\kappa^\circ),
\]
where $B^\circ$ is the number of boxes of $\kappa^\circ$ in columns of height below $N$.
\end{lemma}
\lean{New.boxes_eq_sum, New.deductionAt_nonneg, New.summable_deductionAt, New.mul_tsum_deductionAt, New.mul_sum_deductionTerm_le}

\begin{proof}
$B=\sum_\tau(a_\tau+l_\tau)$, so by \cref{lem:prime-notation}(a)
$\gamma_pB=v(\pi_p)\sum_{e\in I_p}p^{-e}\sum_\tau(a_\tau+l_\tau)$. For $e\in I_p$ and without marks,
$p^{-e}(a_\tau+l_\tau)-\delta_e(\tau,\tau')$ is the summand of $D_p$, by $u-\min(u,u')=(u-u')_+$; and
for $p=d$ the term $e=0$ of $v(\pi_p)\sum\delta_e$ is the subtracted half sum. The terms are
nonnegative and $O(p^{-e})$, which gives convergence and the identity. Marking the places of
$\mathcal M$ changes $\delta_e$ exactly as removing their columns of height one does, and truncating
at $e_0$ drops nonnegative terms.
\end{proof}

\subsection{Changing the directions}\label{ss:null-frames}
Two rows of matrices at the places $\tau$ and $\tau'=\mathrm{pr}_e\tau$ are paired by
$[\beta,\beta']_e=\sum_a\beta_a^{p^e}\beta'_a$. A pair of heights, $h$ at $\sigma$ and $h'$ at
$\sigma'$, is \emph{exempt} for $\mathcal M$ if $h=1$ and either $\sigma\in\mathcal M$, or $h'=1$ and
$\sigma'\in\mathcal M$.
\lean{New.IsExemptPair, New.PairingSide, New.CongruenceChoice}

\begin{lemma}[Elimination]\label{lem:elimination}
Let $A_i\in\OO^m$ ($i\in I$, $I$ finite) and $\alpha_i\in\OO$. There is $g\in M_m(\OO)$ with
$\det g\mid\prod_i\alpha_i$ such that $\alpha_i$ divides $(gA_i)_k$ for all $i$ and $k$.
\end{lemma}
\lean{New.exists_det_dvd_and_dvd_mulVec, New.exists_det_dvd_prod_and_dvd_mulVec}

\begin{proof}
For one form $A$ with values $a_k=A_k$: choose $k_0$ with $v(a_{k_0})$ least; subtracting multiples of
row $k_0$ from the other rows makes their values $0$, and multiplying row $k_0$ by $\alpha$ makes
it divisible by $\alpha$; the determinant of these row operations is $\alpha$. For several forms
compose such operations; later operations are integral row operations and keep the earlier
divisibilities, and the determinants multiply.
\end{proof}

\begin{proposition}[New directions]\label{prop:new-directions}
Let $\pi\mid p$ in $\OO$, $S$ a finite set of exponents, $\mathcal M$ a set of places, and
$y_\tau\in\OO^{n\times\N}$ directions at each place. There are matrices $g_{\tau,h}\in M_h(\OO)$, one
for each place and height, such that the new directions
$\beta_{\tau,h,k}=\sum_{k'<h}(g_{\tau,h})_{kk'}y_{\tau,\cdot,k'}$ satisfy:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\pi$ divides $[\beta_{\tau,h,k},\beta_{\mathrm{pr}_e\tau,h',k'}]_e$ for all $e\in S$, all
$\tau$ and all pairs of heights $(h,h')$ that are not exempt;
\item $\abs\pi^{\sum_{e\in S}\sum_\tau\delta_e(\tau,\mathrm{pr}_e\tau)}\le
\prod_\tau\prod_{h<N}\abs{\det g_{\tau,h}}^{\kappa(\tau,h)}$.
\end{enumerate}
\end{proposition}
\lean{New.dvd_sum_pow_mul_of_root_dvd, New.dotProduct_sum_mul, New.exists_congruenceChoice_cost_eq_and_covers, New.congruenceModulus, New.norm_rpow_sum_cost_eq_prod_congruenceModulus, New.newDirection, New.exists_newDirection_dvd}

\begin{proof}
Let $\varpi_e\in\OO$ be a $p^e$-th root of $\pi$. Four kinds of congruence can be imposed on the rows
of $g_{\tau,h}$, for a source $\sigma$ and its partner $\sigma'=\mathrm{pr}_e\sigma$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item\label{it:src-entries} at $\sigma$, all $h$ entries of each row $\equiv0\pmod{\varpi_e}$; then
$\beta\equiv0\pmod{\varpi_e}$ and $\beta^{p^e}\equiv0\pmod\pi$;
\item\label{it:src-pair} at $\sigma$, the linear form $\sum_a\varpi_e(y'_{a,0})\,\beta_a\equiv0
\pmod{\varpi_e}$, where $\varpi_e(\cdot)$ denotes a chosen $p^e$-th root and $y'_{\cdot,0}$ is the
direction $0$ at $\sigma'$; then $\pi\mid[\beta,y'_{\cdot,0}]_e$, because $p^e$-th powers are additive
modulo $p$;
\item\label{it:par-entries} at $\sigma'$, all entries of each row $\equiv0\pmod\pi$;
\item\label{it:par-pair} at $\sigma'$, the form $\sum_ay_{a,0}^{p^e}\beta'_a\equiv0\pmod\pi$, where
$y_{\cdot,0}$ is the direction $0$ at $\sigma$.
\end{enumerate}
A row of height one is a multiple of the direction $0$, so a pair of heights $(h,h')$ is
\emph{covered}, that is $\pi\mid[\beta,\beta']_e$ for all rows of these heights, if \ref{it:src-entries}
is imposed at height $h$, or \ref{it:par-entries} at height $h'$, or \ref{it:src-pair} at $h$ and
$h'=1$, or \ref{it:par-pair} at $h'$ and $h=1$. Each congruence modulo $\varpi_e$ costs $v(\pi)/p^e$
and each congruence modulo $\pi$ costs $v(\pi)$ in the determinant.

For fixed $(e,\sigma)$ impose: \ref{it:src-pair} at every height $h\ne1$; \ref{it:src-entries} at
$h=1$ if $\sigma\notin\mathcal M$ and $t_\sigma/p^e\le r_{\sigma'}+t_{\sigma'}$, and at $h\ne1$ if
$B_\sigma/p^e\le B_{\sigma'}$; \ref{it:par-pair} at $h'$ if $t_\sigma/p^e>r_{\sigma'}+t_{\sigma'}$ and,
for $h'=1$, $\sigma'\notin\mathcal M$; \ref{it:par-entries} at $h'\ne1$ if $B_\sigma/p^e>B_{\sigma'}$.
Counting the congruences over all columns of height below $N$, those at $\sigma$ weighted by
$1/p^e$, gives exactly $\delta_e(\sigma,\sigma')$: the first minimum chooses between the height-one
rows at $\sigma$ and the pairings at $\sigma'$, the term $r_\sigma/p^e$ pays for the pairings at
$\sigma$, and the second minimum chooses between the entries of the other rows at $\sigma$ and at
$\sigma'$. Every pair that is not exempt is covered: if $h=1$, then $\sigma\notin\mathcal M$, and
either \ref{it:src-entries} is imposed at height one or \ref{it:par-pair} is imposed at $h'$ (when
$h'=1$ the pair is not exempt only if $\sigma'\notin\mathcal M$); if $h\ne1$ and $h'=1$,
\ref{it:src-pair} covers it; if $h,h'\ne1$, the second minimum imposes \ref{it:src-entries} or
\ref{it:par-entries}.

All congruences are linear conditions on the rows of $g_{\tau,h}$ that depend on $y$ only. Collect, for
each $(\tau,h)$, those imposed from all $(e,\sigma)$ with $\tau=\sigma$ or $\tau=\mathrm{pr}_e\sigma$,
and apply \cref{lem:elimination}: $\abs{\det g_{\tau,h}}$ is at least the absolute value of the
product of the moduli. Taking the product over $(\tau,h)$, once for each of the $\kappa(\tau,h)$
columns, the absolute value of the product of all moduli is $\abs\pi$ raised to
$\sum_{e\in S}\sum_\sigma\delta_e(\sigma,\mathrm{pr}_e\sigma)$, which is (ii).
\end{proof}

\subsection{The count}\label{ss:count}
A family of \emph{charges} is a family of exponents $w(\tau,h,b)\ge0$ (place, height, row); it
\emph{covers the exempt pairs} for $\mathcal M$ if for all $e\in I_p^\circ$, $\tau$, $h$ and rows $b$,
whenever $(1,h)$ at $(\tau,\mathrm{pr}_e\tau)$ is exempt, $w(\tau,1,b)\ne0$ or
$w(\mathrm{pr}_e\tau,h,b)\ne0$. The \emph{charge} of a filling is
$\abs w_{i'}=\sum w(\tau,h,i'(\tau,h,j,b))$ over its boxes in columns of height below $N$.
\lean{New.IsChargeExponent, New.fillingCharge, New.fillingCharge_zero, New.fillingCharge_congr}

\begin{lemma}[Legendre's bound]\label{lem:legendre}
Let $G$ be a series in $r$ variables over $\Cp$ that is integral in degree $l$, and $Q$ a homogeneous
integral polynomial of degree $l$. Then $v\bigl(Q(\partial)G(0)\bigr)\ge l/(p-1)-r(1+\lfloor\log_pl
\rfloor)$.
\end{lemma}
\lean{New.norm_prod_factorial_le, New.norm_jet_le_of_isHomogeneous}

\begin{proof}
$Q(\partial)G(0)=\sum_{\abs d=l}Q_d\,d!\,G_d$ with $d!=\prod_xd_x!$. By Legendre's formula
$v(m!)=(m-s_p(m))/(p-1)\ge m/(p-1)-(1+\lfloor\log_pm\rfloor)$, since $m$ has at most
$1+\lfloor\log_pm\rfloor$ digits. Sum over the $r$ variables.
\end{proof}

\begin{lemma}[Chain rule]\label{lem:chain-rule}
Let $c_{\tau,h,b}$ be row factors and $g_{\tau,h}$ matrices, $\beta$ the new directions of
\cref{prop:new-directions}, and consider variables $s_{\tau,h,k,b}$ ($h<N$, $k<h$, $b\in n'$) and the
linear substitution
\[
  z_{\tau,b,a}=\sum_{h,k}c_{\tau,h,b}\,\beta_{\tau,h,k,a}\,s_{\tau,h,k,b}.
\]
Let $P_*(s)=\prod_{\text{columns}}\det(s_{\tau,h,k,i'(\tau,h,j,b)})_{b,k<h}$. Then for every series $F$
\[
  P_*(\partial_s)F(z(s))\big|_0=\prod_\tau\prod_{h<N}\prod_{j<\kappa(\tau,h)}
  \Bigl(\det g_{\tau,h}\prod_{b<h}c_{\tau,h,i'(\tau,h,j,b)}\Bigr)\cdot P_{i',y}(\partial_z)F(0).
\]
\end{lemma}
\lean{New.directionSubst, New.linSubst_directionSubst_X, New.columnDetProd, New.map_columnDetProd, New.isHomogeneous_det_directionVar, New.isHomogeneous_columnDetProd, New.jet_columnDetProd_subst, New.norm_jet_columnDetProd_subst}

\begin{proof}
For a linear substitution the derivative in $s_{\tau,h,k,b}$ acts as
\[
  \frac{\partial}{\partial s_{\tau,h,k,b}}=c_{\tau,h,b}\sum_a\beta_{\tau,h,k,a}\,
  \frac{\partial}{\partial z_{\tau,b,a}} .
\]
For one column with rows
$b\in R$, the matrix $\bigl(c\sum_a\beta_{k,a}\partial_{z_{b,a}}\bigr)_{b,k}$ is the matrix
$\bigl(\sum_ay_{a,k'}\partial_{z_{b,a}}\bigr)_{b,k'}$ multiplied on the right by $g^T$ and with its rows
scaled by the $c_{\tau,h,b}$. Taking determinants and the product over the columns gives the formula,
since the operators commute.
\end{proof}

\begin{theorem}[The count]\label{thm:count}
Let $p$ be non-split, $\abs\varpi=p^{-\rho_p}$, and let $F$ have the normal form
$(I_p^\circ,\mathrm{pr},\varpi,\lambda)$ in the variables $z_{\tau,b,a}$. Let $\mathcal M$ be a set of
places and $w$ charges that cover the exempt pairs for every $e\in I_p^\circ$ for which the heights
concerned occur in $\kappa$. Then for every filling $i'$ and integral directions $y$,
\[
  v\bigl(P_{i',y}(\partial)F(0)\bigr)+\abs w_{i'}\ \ge\ D_p(\kappa^\circ)+\gamma_p(B-B^\circ)
  -fN^3\bigl(1+\log_p\max(B,1)\bigr),
\]
where $f=\#\Phi$. In particular, without marked places and charges,
$v\bigl(P_{i',y}(\partial)F(0)\bigr)\ge D_p(\kappa)-fN^3(1+\log_p\max(B,1))$.
\end{theorem}
\lean{New.Parameters.norm_jet_minorProd_le_of_isChargeExponent, New.Parameters.norm_jet_minorProd_le_of_charges, New.Parameters.norm_jet_minorProd_le_of_hasNormalForm, New.dvd_subst_coupling, New.dvd_subst_coupling_directionSubst, New.dvd_subst_coupling_directionSubst_of_charges}

\begin{proof}
Charges at heights that do not occur may be changed to $1$ without changing $\abs w_{i'}$, so we may
assume that $w$ covers all exempt pairs. Let $\pi=\pi_p$, $S$ the set of $e\in I_p^\circ$ with
$e\le\log_pB$, and $D=\sum_{e\in S}\sum_\tau\delta_e(\tau,\mathrm{pr}_e\tau)$.

\emph{Step 1.} Take $g$ and $\beta$ from \cref{prop:new-directions}, and the substitution of
\cref{lem:chain-rule} with $c_{\tau,h,b}=p^{w(\tau,h,b)}$. Let $G(s)=F(\varpi z(s))$. By
\cref{lem:chain-rule}, with the factor $\varpi$ for each box,
\[
  \abs{P_*(\partial)G(0)}=\abs\varpi^Bp^{-\abs w_{i'}}\prod_{\tau,h}\abs{\det g_{\tau,h}}^{\kappa(\tau,h)}
  \abs{P_{i',y}(\partial)F(0)}.
\]
\emph{Step 2: $G$ is integral in degree $B$.} By \cref{prop:normal-form-rules}\ref{it:nf-integral} it
suffices that $\pi\mid\Gamma_e(z(s))$ for $e\in S$. Modulo $p$,
\[
  \Gamma_e(z(s))\equiv\sum_{o,o'}s_o^{p^e}s_{o'}\sum_xz_{x,o}^{p^e}z_{\mathrm{pr}x,o'},
\]
where $z_{x,o}$ is the coefficient of $s_o$ in $z_x$. Let $o=(\tau,h,k,b)$. The inner sum vanishes
unless $o'=(\mathrm{pr}_e\tau,h',k',b)$ for some $h'$, $k'$, and then it equals
\[
  c_{\tau,h,b}^{p^e}\,c_{\mathrm{pr}_e\tau,h',b}\,
  [\beta_{\tau,h,k},\beta_{\mathrm{pr}_e\tau,h',k'}]_e .
\] For
pairs that are not exempt the pairing is divisible by $\pi$; for exempt pairs one of the charges is a
positive power of $p$.

\emph{Step 3.} $P_*$ is homogeneous of degree $B$ in at most $fN^3$ variables, so
\cref{lem:legendre} gives $v(P_*(\partial)G(0))\ge B/(p-1)-fN^3(1+\lfloor\log_pB\rfloor)$. By
\cref{prop:new-directions}(ii), $v(\prod\det g^{\kappa})\le v(\pi)D$. Combining with Step 1,
\begin{align*}
  v\bigl(P_{i',y}(\partial)F(0)\bigr)+\abs w_{i'}&\ge\frac B{p-1}-\rho_pB-v(\pi)D-fN^3(1+\log_pB)\\
  &=\gamma_pB-v(\pi)D-fN^3(1+\log_pB).
\end{align*}
Finally \cref{lem:deduction-identity} with $e_0=\lfloor\log_pB\rfloor$ gives
$\gamma_pB-v(\pi)D\ge\gamma_pB-\gamma_pB^\circ+D_p(\kappa^\circ)$.
\end{proof}

\subsection{Entries of Schur matrices}\label{ss:schur-entries}
For each place $\tau$ the products of minors span the module of polynomials in an $n\times\N$ array
that are semi-invariant under upper triangular matrices acting on the columns, with the weight given
by $\kappa(\tau,\cdot)$; a basis is formed by the products of minors of chosen standard fillings
(\cref{ss:B-schur}). For a family $z=(z_\tau)$ of $n'\times n$ matrices, left substitution $f\mapsto
f(zy)$ maps the module for $n$ to that for $n'$, and its matrix in the chosen bases is the \emph{Schur
matrix} $\mathrm{Sch}_\kappa(z)$, with rows indexed by the standard fillings $i'$ for $n'$ and columns
by those $i$ for $n$. The diagram $\kappa$ \emph{fits the ranks} if $\#n\le\#n'$ and $\kappa$ has no
column of height strictly between $\#n$ and $\#n'$. For a series $F$ in the entries of $z$ we write
$\mathrm{Sch}_\kappa(F)_{i'i}$ for the jet of $F$ along the polynomial entry $(i',i)$ of
$\mathrm{Sch}_\kappa(z)$.
\lean{New.nabla, New.nablaBasis, New.WeylIndex, New.schur, New.schurJet, New.FitsRanks, New.detPow, New.schurDetExp}

\begin{proposition}\label{prop:schur-entry}
Let $\kappa$ fit the ranks. For every series $F$ over $\Cp$ in the entries of $z$ and standard
fillings $i'$, $i$ there are integral directions $y$ with
$\abs{\mathrm{Sch}_\kappa(F)_{i'i}}\le\abs{P_{i',y}(\partial)F(0)}$.
\end{proposition}
\lean{New.minorProd_eq_sum, New.exists_norm_le_norm_sum_mul_eval, New.exists_norm_schurJet_le_norm_jet_minorProd}

\begin{proof}
By the definition of the Schur matrix,
$P_{i',y}=\sum_i\bigl(b_i\cdot\Delta\bigr)(y)\,\mathrm{Sch}_\kappa(z)_{i'i}$, where $b_i$ is the basis
element of the filling $i$ and $\Delta$ is the product over $\tau$ of the determinant of the first
$\#n$ columns of $y_\tau$ raised to $\kappa(\tau,\#n)$ if $\#n<\#n'$, and $1$ otherwise. Hence
$P_{i',y}(\partial)F(0)=\sum_i\alpha_i\,(b_i\Delta)(y)$ with $\alpha_i=\mathrm{Sch}_\kappa(F)_{i'i}$.
The polynomials $b_i\Delta$ have integral coefficients and stay linearly independent over the residue
field, since the basis is defined over $\Z$. Dividing by an $\alpha_{i_0}$ of largest absolute value
and reducing, we get a nonzero polynomial over the residue field, which is algebraically closed and
hence infinite; at an integral point $y$ where the reduction does not vanish,
$\abs{\sum_i\alpha_i(b_i\Delta)(y)}=\abs{\alpha_{i_0}}\ge\abs{\alpha_{i}}$ for the given $i$.
\end{proof}

\section{The integral vacuum and standard data}\label{sec:vacuum}

The theta functions whose derivatives enter the argument are those of vectors of the adelic Weil
representation of hermitian spaces over $E$. This section fixes the scale at which their Taylor
series are taken, constructs an integral multiple $\theta^\circ$ of the vacuum, defines the
\emph{standard data} (integral combinations of translates of $\theta^\circ$), and proves that their
derivatives are integral (\cref{thm:jet-integrality}) and have the divisibility of
\cref{thm:count} at the non-split primes (\cref{thm:standard-divisibility}). We fix the parameters and
$s$, and write $E=E(s)$.

\subsection{The Weil representation}\label{ss:weil-rep}
We recall the objects of the adelic Weil representation in the form in which they are used; the
construction is reviewed in \cref{ss:B-weil}. Let $\Ad=\C^\Phi\times\Ad_{\mathrm f}$, one copy of $\C$
for each infinite place, so that $\Ad$ is the adele ring of $E$. A \emph{hermitian space with a
point} $V$ of rank $n$ over $E$ consists of a hermitian matrix $J\in\GL_n(E)$ and $x\in\GL_n(\Ad)$ such
that $x^*Jx$ is the diagonal matrix of signs $\ve\in\{\pm1\}^n$ at the infinite places and the identity
at the finite places. It is \emph{standard} if all signs are $+1$ and $J=x=1$.

\begin{enumerate}[label=\textup{(W\arabic*)}]
\item The Weil data of \cref{prop:weil-data-E} define a Heisenberg bicharacter on $\Ad^n$ and a
\emph{vacuum function}: a Gaussian at the infinite places times a function of modulus one on the
lattice $\alpha\widehat\OO_E^{\,n}$ (zero off it). The space $\mathcal S(V)$ of \emph{data} is the
corresponding reproducing model, a Banach space on which $\Ad^n$ acts by Heisenberg operators
$\varrho(x)$ and the adelic unitary group of $V$ acts by the Weil representation $\omega$; it carries
an inner product $\langle\cdot,\cdot\rangle$, and the vacuum $\mathrm{vac}\in\mathcal S(V)$ is a unit
vector.
\item A \emph{theta functional} is a bounded linear form on $\mathcal S(V)$ invariant under the
Heisenberg operators of rational vectors and normalised so that $\abs{\theta(\varrho(x)\mathrm{vac})}^2$
has mean $1$ over $\Ad^n$ modulo rational vectors. It exists and is unique up to a factor of
modulus one; we fix one, $\theta_V$, compatibly with orthogonal sums. For $f\in\mathcal S(V)$ and
$x\in\Ad^n$ we write $f(x)=\theta_V(\varrho(x)f)$, the \emph{theta function} of $f$. The inner
product $\langle f,f\rangle$ is the mean of $\abs{f(x)}^2$.
\item For a finite adelic vector $x$ let $\mathrm{fin}(x)$ be the adelic vector with finite part
$\alpha x$ and archimedean part $0$, and for $\gamma\in E^n$ let $\gamma^{\mathrm f}=\alpha^{-1}\gamma$;
thus $\mathrm{fin}(\gamma^{\mathrm f})$ is the finite part of the rational vector $\gamma$. The
\emph{finite Heisenberg operator} of $x$ is $\varrho(\mathrm{fin}(x))$ times a root of unity, the
value of a semicharacter of the lattice. The \emph{finite part} $\mathcal S(V)^{\mathrm f}$ is the
span of the images of the vacuum under the finite Heisenberg operators. The lattice
$\mathfrak a_0^n$ consists of the $\gamma\in E^n$ with $\gamma^{\mathrm f}$ integral.
\item For standard $V$ and $f\in\mathcal S(V)$, the function
$\vartheta_f(w)=f(w)\exp(\abs w^2/2)$ of $w\in\C^{\Phi\times n}$ (the archimedean coordinates of
$\Ad^n$ in Fock's normalisation) is entire if $f\in\mathcal S(V)^{\mathrm f}$. A function $F$ on
$\C^{\Phi\times n}$ is a \emph{theta function for a lattice $Y\subseteq E^n$} if it is entire and
fixed by the signed translations along the real images of the elements of $Y$. Translation of $f$ by
the finite image of $\gamma\in E^n$ acts on $\vartheta_f$ as the twisted translation by minus the real
image of $\gamma$, whose $(\tau,i)$-coordinate is $\sqrt{2\pi/\sqrt d}\;\Phi_\tau(\gamma_i)$.
\item The \emph{jet series} of $f$ at the scale $a\in\C$ is the series $J_a(f)$ in variables
$z_{\tau,i}$ whose coefficient of $z^k$ is $a^{\abs k}/k!$ times $\theta_V(v_{z^k}\otimes f)$, where
$v_{z^k}$ is the Fock vector of the monomial $z^k$ and $\otimes$ integrates the real Heisenberg
action. For a homogeneous polynomial $Q$ of degree $l$, $Q(\partial)J_a(f)(0)=a^l\,
\theta_V(v_Q\otimes f)$; and $J_{ab}(f)(z)=J_b(f)(az)$.
\item \emph{(Fourier inversion.)} Let $\delta\in\widehat\OO_E$ with $\delta\bar\delta=N\ne0$. If $V$ is
standard, every theta function for $\bar\delta\mathfrak a_0^n$ is $\vartheta_F$ for some
$F\in\mathcal S(V)^{\mathrm f}$; and if $\theta_V(F)=1$, a nonzero multiple of the vacuum is a sum of
$N^{f\cdot n}$ finite Heisenberg translates of one translate $\varrho(\mathrm{fin}(b))F$. If the values
of $\varphi\in\mathcal S(V)$ at the points $\mathrm{fin}(x)$ are integral at $p$, so are those of such
a multiple of the vacuum.
\end{enumerate}
\lean{New.WeilData, New.SplittingChar, New.chiFin, New.Space, New.𝒮, New.Space.ϱ, New.Space.ω, New.Space.vacElem, New.Space.dataInner, New.Space.IsThetaFunctional, New.Space.exists_isThetaFunctional, New.Space.θ, New.Space.theta_boxProd, New.finVec, New.finiteImage, New.Space.finHeisenbergOp, New.Space.finitePart, New.idealLattice, New.stdLattice, New.Space.IsStd, New.stdSpace, New.Space.entireTheta, New.IsThetaFunction, New.signedShift, New.realImage, New.entireTheta_translate_finiteImage, New.Space.jetSeries, New.Space.integrated, New.Fock.polyVector, New.Space.exists_entireTheta_eq_of_isThetaFunction, New.Space.fourier_inversion, New.Space.norm_mul_vacElem_le_one_of_eq_sum, New.Space.omega_rho}

\subsection{The scale}\label{ss:vacuum-scale}
Fix a nonzero $\Omega_0\in\C$ and a CM lattice $\mathcal E_0$ for $d$ whose lattice is $\Omega_0\OO_K$,
the \emph{CM curve}. By the formula of Chowla and Selberg (\cref{thm:B-chowla-selberg}) there is
$u\in\C^\times$, a unit at every $p$-adic place of $\C$, such that for every automorphism $\sigma$ of $\C$
over $K$ the conjugate lattice $\mathcal E_0^\sigma$ has area
\[
  \mathrm{area}(\mathcal E_0^\sigma)\,\abs{\sigma(u)}^2=\pi\,e^{c_K}\,\frac{2\pi}{\sqrt d},\qquad
  c_K=\gamma-\re\frac{L'}L(1,\chiK).
\]
Put
\[
  a_{\mathrm{ar}}=\sqrt{2\pi/\sqrt d},\qquad \varrho_0=\frac{s_0}u,\qquad
  \mathsf a=\frac{\varrho_0\,a_{\mathrm{ar}}}{\Omega_0},
\]
the \emph{area scale}, the \emph{period factor} and the \emph{jet scale}; $s_0$ is the vacuum root of
\cref{def:vacuum-root}.
\lean{New.Parameters.cmCurve, New.Parameters.cmPeriod, New.Parameters.latticeModule_cmCurve, New.Parameters.chowlaSelbergUnit, New.Parameters.norm_iota_chowlaSelbergUnit, New.Parameters.area_mul_norm_chowlaSelbergUnit_sq, New.Parameters.areaScale, New.Parameters.periodFactor, New.Parameters.jetScale, New.CMLattice.chowla_selberg, New.chowlaSelbergConst}

\begin{proposition}\label{prop:jet-scale}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\abs{\mathsf a}^2=\Omega^{-1}$, with $\Omega$ as in \eqref{eq:Omega}. More generally, if
$\mathrm{area}(\mathcal E_0^\sigma)=\abs{\Omega_\sigma}^2\sqrt d/2$, then
$\abs{\sigma(\varrho_0)a_{\mathrm{ar}}/\Omega_\sigma}^2=\Omega^{-1}$.
\item At a $p$-adic place $\iota_p$ and $\tau\in\Phi$, $\abs{\varrho_0}=\abs{s_0}$ equals the inverse
of the absolute value of $\alpha$ at the place of the embedding $y\mapsto\iota_p(\Phi_\tau(\bar y))$.
In particular $\abs{\varrho_0}=1$ if $p\nmid q_1$.
\item For $y\in\mathfrak a_0$, $\abs{\varrho_0\overline{\Phi_\tau(y)}}\le1$ at every $p$-adic place. More
generally, if $y\in E^n$ has $y^{\mathrm f}$ integral at the places above $p$, then the coefficients of
the linear form $\varrho_0\,y^\dagger$ are integral at $\iota_p$.
\end{enumerate}
\end{proposition}
\lean{New.Parameters.norm_jetScale_sq, New.Parameters.norm_gal_periodFactor_div_mul_areaScale_sq, New.Parameters.norm_iota_vacuumRoot, New.Parameters.span_vacuumRoot_eq, New.Parameters.norm_iota_periodFactor, New.Parameters.norm_iota_periodFactor_eq_one, New.Parameters.norm_periodFactor_mul_conj_le_one, New.Parameters.norm_periodFactor_mul_daggerForms_le_one, New.Parameters.adeleExtension_alpha, New.Parameters.exists_norm_adeleExtension_alpha_mul_eq_one, New.norm_adeleExtension_le_one_iff, New.CMLattice.area_eq_of_a₁_eq, New.Parameters.bigOmega_pos, New.Parameters.jetScale_ne_zero}

\begin{proof}
(a) The area of $\Omega_\sigma\OO_K$ is $\abs{\Omega_\sigma}^2\sqrt d/2$, since $\OO_K$ has covolume
$\sqrt d/2$. By \cref{prop:vacuum-root} and the Chowla--Selberg formula,
\[
  \Bigl|\frac{\sigma(\varrho_0)a_{\mathrm{ar}}}{\Omega_\sigma}\Bigr|^2
  =\frac{\mathrm{rd}_E}{\sqrt d}\cdot\frac{2\pi}{\sqrt d}\cdot\frac{\sqrt d/2}{\pi e^{c_K}2\pi/\sqrt d}
  =\frac{\mathrm{rd}_E}{2\pi e^{c_K}}=\Omega^{-1}.
\]
For $\sigma=1$ use $\Omega_1=\Omega_0$.
(b) Let $\varphi_\tau(y)=\iota_p(\Phi_\tau(\bar y))$. All conjugates of $P'(\zeta)$ over $K$ have the
same absolute value under $\iota_p$ (\cref{lem:alpha}(a)), so $\abs{\varphi_\tau(\alpha)}$ does not
depend on $\tau$. The number $\chi_{\mathrm f}(\alpha)$ is algebraic, and by the description of the
algebraic values of the splitting character (\cref{thm:B-splitting-character}(c)) its absolute value
at $\iota_p$ is $\prod_\tau\abs{\varphi_\tau(\alpha)}$. Hence $\abs{s_0}^f=\abs{\chi_{\mathrm f}(\alpha)}^{-1}=
\prod_\tau\abs{\varphi_\tau(\alpha)}^{-1}=\abs{\varphi_\tau(\alpha)}^{-f}$. As $u$ is a unit,
$\abs{\varrho_0}=\abs{s_0}$. If $p\nmid q_1$, then $\alpha$ is a unit above $p$.
(c) $\abs{\varphi_\tau(y)}=\abs{\varphi_\tau(\alpha^{-1}y)}\,\abs{\varphi_\tau(\alpha)}$, and
$\abs{\varphi_\tau(\alpha^{-1}y)}\le1$ when $\alpha^{-1}y$ is integral at the place of $\varphi_\tau$.
\end{proof}

\begin{lemma}\label{lem:jet-homogeneous}
For standard $V$, $f\in\mathcal S(V)^{\mathrm f}$ and $a\in\C$: the Taylor series at $0$ of
$t\mapsto\vartheta_f(a\,t\,v)$ is $J_a(f)$ restricted to the line spanned by $v$; $J_a(f)=0$ with
$a\ne0$ implies $f=0$; and if $\vartheta_f(cz)=\prod_iG_i(\mu_i\cdot z)$ for entire $G_i$ and linear
forms $\mu_i$, then $\theta_V(f)=\prod_iG_i(0)$ and $J_c(f)=\prod_iT_0(G_i)(\mu_iz)$, where $T_0$ is
the Taylor series at $0$.
\end{lemma}
\lean{New.Space.iteratedDeriv_integral_exp_mul_realVac, New.Space.taylor_line_eq_subst_jetSeries, New.Space.eq_zero_of_jetSeries_eq_zero, New.taylorAtZero_prod_comp_mul, New.mvPowerSeries_eq_of_forall_line, New.Space.entireTheta_zero, New.Space.theta_eq_prod_of_entireTheta_smul, New.Space.jetSeries_eq_prod_of_entireTheta_smul, New.Space.jetSeries_eq_prod, New.jet_rescale, New.Space.jet_jetSeries_of_isHomogeneous}

\begin{proof}
\emph{The line.} In Fock's model the theta function of $f$ is an integral of $f$ against the real Gaussian kernel. On the line through $av$ this gives
\[
  \vartheta_f(a\,t\,v)=\int\exp\bigl(t\,L(w)\bigr)\,g(w)\,dw
\]
for a conjugate-linear form $L$ on the archimedean coordinates and an integrable function $g$ built from $f$ and the Gaussian vacuum. Expand the exponential. The partial sums of $\sum_kt^kL(w)^kg(w)/k!$ are dominated by
\[
  \exp\bigl(\abs t\,\norm L\,\norm w\bigr)\,\abs{g(w)},
\]
which is integrable because $g$ decays like a Gaussian. By dominated convergence the integral is the power series $\sum_kt^k\int L(w)^kg(w)\,dw/k!$, so its $k$-th derivative at $0$ is $\int L(w)^kg(w)\,dw$. By (W5) this is $a^k\,\theta_V(v_{Q_k}\otimes f)$ for the polynomial $Q_k=(v\cdot z)^k$, that is, the jet of $J_a(f)$ along $Q_k$. Hence the Taylor series on the line is the restriction of $J_a(f)$ to the line.

\emph{Vanishing.} If $J_a(f)=0$ with $a\ne0$, then on every line through $0$ the entire function $\vartheta_f$ has Taylor series $0$, so it vanishes on the line, hence everywhere; and $f$ is determined by its theta function, hence by its values at the real points.

\emph{Products.} A power series is determined by its restrictions to the lines through $0$: the homogeneous component of degree $n$ evaluated at $v$ is the coefficient of $t^n$ of the restriction to the line of $v$, and a polynomial over $\C$ is determined by its values. If $\vartheta_f(cz)=\prod_iG_i(\mu_i\cdot z)$, then on the line spanned by $v$ both $J_c(f)$ and $\prod_iT_0(G_i)(\mu_iz)$ restrict to the Taylor series of $t\mapsto\prod_iG_i((\mu_i\cdot v)t)$, by the first part; so they agree. At $z=0$, $\theta_V(f)=\vartheta_f(0)=\prod_iG_i(0)$.
\end{proof}

\subsection{Tight frames}\label{ss:tight-frames}
\begin{definition}\label{def:tight-frame}
A \emph{tight frame of length $M$} is a finite family $w_i\in\mathfrak a_0$ with multiplicities
$m_i\in\N$ such that
\[
  \sum_im_i\,\Phi_\sigma(w_i)\overline{\Phi_\tau(w_i)}=M\,\delta_{\sigma\tau}\qquad(\sigma,\tau\in\Phi).
\]
A vector $y\in E$ has a \emph{unit linear form} at $p$ if $\abs{\iota_p(\varrho_0\overline{\Phi_\tau(y)})}
=1$ for all $\tau$.
\end{definition}
\lean{New.IsTightFrame, New.Parameters.HasUnitLinearForm}

\begin{lemma}\label{lem:a0}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mathfrak a_0$ is an $\OO_E$-module stable under $\Gal(E/K)$, with $\OO_E\subseteq\mathfrak a_0$
and $q_1\mathfrak a_0\subseteq\OO_E$; $y\in\mathfrak a_0$ if and only if $P'(\zeta)y$ is integral at the
places containing $\beta$ and $y$ is integral elsewhere.
\item For $x,y\in\mathfrak a_0$, $\sum_\tau\Phi_\tau(x)\overline{\Phi_\tau(y)}\in\OO_K$; in particular
$\sum_\tau\abs{\Phi_\tau(y)}^2\in\N$. If $zP'(\zeta)$ is integral, then $\Tr_{E/K}(z)\in\OO_K$.
\item For each embedding $\varphi\colon E\to\Cp$ there is $y$ with $\alpha y$ integral and
$\abs{\varphi(\alpha y)}=1$.
\end{enumerate}
\end{lemma}
\lean{New.finiteImage_add_mem, New.finiteImage_mul_mem, New.Parameters.finiteImage_mem_iff, New.Parameters.valuation_galOfPlace, New.Parameters.finiteImage_galOfPlace_mem, New.Parameters.finiteImage_coe_mem, New.Parameters.coe_trace_eq_sum, New.Parameters.finiteImage_id_eq_inv_alpha_mul, New.Parameters.exists_coe_eq_trace_of_isIntegral, New.Parameters.sum_mul_conj_mem_quadInt, New.Parameters.exists_natCast_eq_sum_norm_sq, New.QuadField.exists_algebraMap_eq_of_star_eq, New.exists_eq_intCast_of_mem_quadInt_of_conj_eq, New.sum_mul_conj_eq_ofReal_iff, New.Parameters.exists_norm_adeleExtension_alpha_mul_eq_one, New.Parameters.eq_of_phi_eq_of_isPrimitiveRoot, New.Parameters.phi_betaKInE}

\begin{proof}
(a) By \cref{def:alpha}, $y\in\mathfrak a_0$ means that $\alpha_w^{-1}y$ is integral at every finite $w$, where $\alpha_w^{-1}$ is $P'(\zeta)$ at the places containing $\beta$ and $1$ elsewhere; this is the stated criterion, and it is preserved by sums and by multiplication by $\OO_E$. As $\alpha^{-1}$ is integral (\cref{lem:alpha}(b)), $\OO_E\subseteq\mathfrak a_0$; as $q_1\alpha$ is integral, $q_1y=(q_1\alpha)(\alpha^{-1}y)$ is integral for $y\in\mathfrak a_0$. Stability under $g_v$: $g_v$ permutes the places containing $\beta$, because $\beta\in K$ is fixed by $g_v$, and it maps $P'(\zeta)$ to another generator of the different of $E/K$ (\cref{prop:different}(b)), so it preserves the order of $P'(\zeta)$ at these places.
(b) The trace maps the inverse different $(P'(\zeta))^{-1}$ of $E/K$ into $\OO_K$. For
$x,y\in\mathfrak a_0$, $x\bar yP'(\zeta)=(\alpha\bar\alpha P'(\zeta))(\alpha^{-1}x)\overline{(\alpha^{-1}y)}$
is integral by \cref{lem:alpha}(b), so $\Tr_{E/K}(x\bar y)=\sum_\tau\Phi_\tau(x)\overline{\Phi_\tau(y)}$ lies in
$\OO_K$. For $x=y$ it is real and nonnegative; a real element of $\OO_K$ is a rational integer, since
the real subfield of $K$ is $\Q$. For the last statement apply the first argument to $z$: if $zP'(\zeta)$ is integral, $z$ lies in the inverse different of $E/K$, which the trace maps into $\OO_K$. (c) Let $w$ be the place of $\varphi$. As $E$ is dense in the finite adeles, some $y\in E$ lies in the open set of the $x$ with $\alpha x\in1+\mathfrak m_w$ at $w$ and $\alpha x$ integral at all other places. Then $\alpha y$ is integral and is a unit at $w$, so $\abs{\varphi(\alpha y)}=1$.
\end{proof}

\begin{lemma}[Frames from roots of unity]\label{lem:frames-zeta}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The powers $\zeta^i$, $0\le i<q_1$, form a tight frame of length $q_1$; taken $k$ times each,
of length $kq_1$.
\item For $y\in\mathfrak a_0$ with $\nu=\sum_\tau\abs{\Phi_\tau(y)}^2$, the vectors $\zeta^ig(y)$,
$i<q_1$, $g\in\Gal(E/K)$, form a tight frame of length $q_1\nu$.
\item Disjoint unions of tight frames are tight frames whose lengths add. If $w$ is a tight frame of
length $M$ with multiplicities one, and disjoint pairs of members $(w_{j},w_{j'})$ are chosen whose
cross terms satisfy $\sum_{\text{pairs}}\bigl(\Phi_\sigma(w_j)\overline{\Phi_\tau(w_{j'})}+
\Phi_\sigma(w_{j'})\overline{\Phi_\tau(w_j)}\bigr)=t\,\delta_{\sigma\tau}$ with $t\in\Z$, then replacing
each pair by its sum gives a tight frame of length $M+t$.
\end{enumerate}
\end{lemma}
\lean{New.Parameters.isTightFrame_pow, New.Parameters.isTightFrame_zeta_pow, New.IsTightFrame.mul_left, New.Parameters.orbit, New.Parameters.isTightFrame_orbit, New.IsTightFrame.sumElim, New.IsTightFrame.join_family, New.IsTightFrame.replace_pairs}

\begin{proof}
(a) $\sum_i\Phi_\sigma(\zeta)^i\overline{\Phi_\tau(\zeta)}^i=\sum_i(\Phi_\sigma(\zeta)/\Phi_\tau(\zeta))^i$
is $q_1$ if $\Phi_\sigma(\zeta)=\Phi_\tau(\zeta)$, which happens only for $\sigma=\tau$, and $0$
otherwise. The members lie in $\OO_E\subseteq\mathfrak a_0$. (b) By (a) the sum over $i$ leaves
$q_1\delta_{\sigma\tau}\sum_g\abs{\Phi_\sigma(g y)}^2=q_1\nu\,\delta_{\sigma\tau}$, and $g(y)\in\mathfrak a_0$
by \cref{lem:a0}. (c) Expand $(w_j+w_{j'})(\cdots)$.
\end{proof}

Let $j_1=\lceil\log_2q_1\rceil$, and let $b_i$ ($i<\totient(q_1)$) be the coefficients of the monic
polynomial $P(X)/(X-\zeta)$ over $\OO_E$. Put
\[
  e_i=\bar\beta^{\,j_1}\,\frac{b_i}{P'(\zeta)}\qquad(0\le i<\totient(q_1)).
\]
\lean{New.Parameters.ceilLogQ₁, New.Parameters.cyclotomicQuotient, New.Parameters.dualVector, New.Parameters.X_sub_C_mul_cyclotomicQuotient, New.Parameters.natDegree_cyclotomicQuotient, New.Parameters.monic_cyclotomicQuotient}

\begin{lemma}\label{lem:dual-vectors}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Euler) $\Tr_{E/K}\bigl(\zeta^k b_i/P'(\zeta)\bigr)=\delta_{ik}$ for $i,k<\totient(q_1)$; hence
$\sum_i\Phi_\sigma(e_i)\overline{\Phi_\tau(\zeta^{-i})}=\bar\beta^{\,j_1}\delta_{\sigma\tau}$ and
$\sum_i\Phi_\sigma(\zeta^{-i})\overline{\Phi_\tau(e_i)}=\beta^{j_1}\delta_{\sigma\tau}$.
\item $q_1\mid((d+1)/4)^{j_1}$, and $e_i\in\mathfrak a_0$.
\item $t=\beta^{j_1}+\bar\beta^{j_1}$ is an integer prime to $q_1$.
\end{enumerate}
\end{lemma}
\lean{New.Parameters.trace_coeff_cyclotomicQuotient_div_mul_pow, New.Parameters.sum_dualVector_mul_conj, New.Parameters.sum_mul_conj_dualVector, New.Parameters.q₁_dvd_pow_ceilLogQ₁, New.Parameters.finiteImage_dualVector_mem, New.Parameters.isCoprime_of_pow_add_conj_pow_eq, New.Parameters.exists_pow_add_conj_pow_eq_intCast, New.Parameters.one_lt_q₁}

\begin{proof}
(a) Euler's formula for the dual basis of a monogenic extension: the basis $b_i/P'(\zeta)$ is dual
to $(\zeta^k)$ under the trace form. Writing the trace as $\sum_\sigma\Phi_\sigma$, the matrices
$(\Phi_\sigma(b_i/P'(\zeta)))_{i,\sigma}$ and $(\Phi_\sigma(\zeta^k))_{\sigma,k}$ are inverse to each other,
hence also in the other order: $\sum_i\Phi_\sigma(\zeta^i)\Phi_\tau(b_i/P'(\zeta))=\delta_{\sigma\tau}$.
Since $\overline{\Phi_\tau(\zeta^{-i})}=\Phi_\tau(\zeta^i)$ and $\Phi_\sigma$ is the identity on $K$, the
two sums follow. (b) Every prime $\ell$ dividing $q_1$ divides $(d+1)/4$ (\cref{lem:split-primes}) and
occurs in $q_1$ with exponent at most $\log_2q_1\le j_1$. At a place containing $\beta$,
$\alpha^{-1}e_i=\bar\beta^{j_1}b_i$ is integral. At a place $w$ not containing $\beta$ we have
$\ord_wP'(\zeta)\le\ord_w q_1\le j_1\ord_w(\beta\bar\beta)=j_1\ord_w\bar\beta$, so $e_i$ is integral at $w$.
(c) $t\in\Z$ as it is fixed by conjugation and lies in $\OO_K$. Let $\ell\mid q_1$ be prime; then
$\ell\mid\beta\bar\beta$ and $\ell\nmid\beta+\bar\beta=1$, so modulo a prime of $K$ above $\ell$ one of
$\beta,\bar\beta$ is $0$ and the other is $1$, and $t\equiv1$.
\end{proof}

\begin{proposition}[A frame of length prime to $q_1$]\label{prop:coprime-frame}
Let $\nu_i=\sum_\tau\abs{\Phi_\tau(e_i)}^2$ and $t=\beta^{j_1}+\bar\beta^{j_1}$. There is a tight frame with
multiplicities one of length
\[
  h=q_1\Bigl(1+\sum_i\nu_i\Bigr)+t,
\]
which is prime to $q_1$ and contains the vector $\zeta e_{\totient(q_1)-1}$. For every prime $p$, one of
$y=1$ and $y=\zeta e_{\totient(q_1)-1}$ has a unit linear form at $p$.
\end{proposition}
\lean{New.Parameters.isTightFrame_sumElim_inv_pow_orbit, New.Parameters.exists_isTightFrame_factor_eq_add, New.Parameters.dualResolutionFactor, New.Parameters.exists_isTightFrame_coprime, New.Parameters.norm_map_zeta_mul_dualVector, New.Parameters.exists_hasUnitLinearForm}

\begin{proof}
By \cref{lem:frames-zeta} the powers $\zeta^{-i}$ ($i<q_1$) together with the orbits of the $e_i$ form a
tight frame of length $q_1(1+\sum\nu_i)$. Pair $\zeta^{-i}$ with the member $e_i$ of the orbit of $e_i$
for $i<\totient(q_1)$; by \cref{lem:dual-vectors}(a) the cross terms add up to $t\,\delta_{\sigma\tau}$,
and \cref{lem:frames-zeta}(c) gives the frame of length $h\equiv t\pmod{q_1}$, prime to $q_1$ by
\cref{lem:dual-vectors}(c). The member $\zeta e_{\totient(q_1)-1}$ of the orbit of $e_{\totient(q_1)-1}$
belongs to no pair. For the unit linear form, let $\varphi_\tau(y)=\iota_p(\Phi_\tau(\bar y))$; whether
the place of $\varphi_\tau$ contains $\beta$ does not depend on $\tau$, since $\varphi_\tau(\beta)=
\iota_p(\bar\beta)$. If it does not, $\abs{\varrho_0}=1$ by \cref{prop:jet-scale}(b) and $y=1$ serves.
If it does, $\abs{\varrho_0}=\abs{\varphi_\tau(P'(\zeta))}$, and since $b_{\totient(q_1)-1}=1$ the vector
$y=\zeta\bar\beta^{j_1}/P'(\zeta)$ has $\abs{\varphi_\tau(y)}=\abs{\varphi_\tau(P'(\zeta))}^{-1}$, as
$\bar\beta$ is a unit at that place.
\end{proof}

\begin{lemma}\label{lem:frame-any-length}
Let $v$ be a tight frame with multiplicities one of length $h$ prime to $q_1$, and $R\ge0$. For every
$m\ge q_1h+R(q_1+h)$ the powers of $\zeta$ and the members of $v$ form, with suitable multiplicities all
at least $R$, a tight frame of length $m$.
\end{lemma}
\lean{New.Parameters.exists_isTightFrame_of_coprime}

\begin{proof}
Every integer $\ge q_1h$ is $aq_1+bh$ with $a,b\ge0$, since $q_1$ and $h$ are coprime. Write
$m-R(q_1+h)=aq_1+bh$ and take the powers of $\zeta$ with multiplicity $a+R$ and $v$ with multiplicity
$b+R$.
\end{proof}

\begin{theorem}[Frames for the data]\label{thm:frames-data}
For data as in \cref{def:data}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item there are $h$ prime to $q_1$ with $1\le h\le b$ and a tight frame $v$ of length $h$ with
multiplicities one such that, for every prime $p$, some $y$ among the powers of $\zeta$ and the members
of $v$ has a unit linear form at $p$;
\item there is a tight frame of length $M=p_0p_1$ with all multiplicities at least $6fb$ that contains,
for every prime $p$, a member with a unit linear form at $p$.
\end{enumerate}
\end{theorem}
\lean{New.Parameters.norm_coeff_cyclotomic_le, New.Parameters.norm_phi_coeff_cyclotomicQuotient_le, New.Parameters.norm_quadGen_le, New.Parameters.norm_phi_dualVector_le, New.Parameters.ceilLogQ₁_le, New.Data.one_le_norm_phi_relDifferentGen, New.Data.hasLogUpper_pow_ceilLogQ₁, New.Data.le_b_of_eq_dualResolutionFactor, New.Data.exists_short_isTightFrame_coprime, New.Data.exists_isTightFrame}

\begin{proof}
(a) Take the frame of \cref{prop:coprime-frame}. To bound $h$: the polynomial $P(X)=P_0(X^{T(s)})$ has
the coefficients of $P_0$, which are bounded by $2^{q_0}$; the coefficients of $P(X)/(X-\zeta)$ are
sums of at most $q_1$ of them times roots of unity; $\abs\beta\le d$; and $\abs{\Phi_\tau(P'(\zeta))}=
\abs{\delta_E}_\tau/\sqrt d\ge x^{10}/\sqrt d\ge1$ (\cref{rem:delta-size}). Hence
$\abs{\Phi_\tau(e_i)}\le d^{j_1}q_12^{q_0}$, $\nu_i\le f(d^{j_1}q_12^{q_0})^2$, and $\abs t\le2d^{j_1}$.
Since $j_1\le q_0+3s+10$ we have $d^{j_1}\le b^{1/100}$, and $h\le q_1(1+f^2(d^{j_1}q_12^{q_0})^2)
+2d^{j_1}\le b$ by the comparison of sizes (\cref{rem:magnitudes}).
(b) Apply \cref{lem:frame-any-length} with $R=\lceil6fb\rceil$ and $m=M\ge b^{20}$, which exceeds
$q_1h+R(q_1+h)$. The members of positive multiplicity include $1=\zeta^0$ and all members of $v$.
\end{proof}

\subsection{Products along tight frames}\label{ss:resolution-products}
Let $C$ be a CM lattice for $d$ with hermitian form $H_C(l,z)=\pi\bar lz/\mathrm{area}(C)$. For a
family $w_j\in E$ and $b\in\C$ consider the linear forms
\[
  A_{j,k}(z)=\frac b{a_{\mathrm{ar}}}\sum_\tau\overline{\Phi_\tau(w_j)}\,z_{\tau,k}\qquad(k\in n),
\]
and for $\gamma\in E^n$ the shifts $l_{j,k}(\gamma)=-b\sum_\tau\Phi_\tau(\gamma_k)\overline{\Phi_\tau(w_j)}$,
so that $A_{j,k}$ at the real image of $\gamma$ is $-l_{j,k}(\gamma)$. A vector $F\in\mathcal S(V)$ is
the \emph{resolution product} of entire functions $h_{j,k}$ of degrees $m_j$ along $w$ at the scale
$b$ if $F\in\mathcal S(V)^{\mathrm f}$ and for every $\gamma\in E^n$
\[
  \vartheta_{\varrho(\mathrm{fin}(\gamma^{\mathrm f}))F}(z)=\prod_{j,k}\bigl(T^{m_j}_{l_{j,k}(\gamma)}h_{j,k}\bigr)
  \bigl(A_{j,k}(z)\bigr).
\]
\lean{New.Parameters.resolutionShift, New.Parameters.resolutionFormCoeff, New.Parameters.resolutionLinearForm, New.Parameters.resolutionLinearForm_apply_eq_dotProduct, New.Parameters.resolutionLinearForm_realImage, New.Parameters.IsResolutionProduct}

By \cref{lem:jet-homogeneous}, the theta value and the jet series of each translate of a resolution
product are the corresponding products: $\theta_V(\varrho(\mathrm{fin}(\gamma^{\mathrm f}))F)=
\prod_{j,k}(T^{m_j}_{l_{j,k}(\gamma)}h_{j,k})(0)$, and its jet series at the scale $c$ is
$\prod_{j,k}T_0\bigl(T^{m_j}_{l_{j,k}(\gamma)}h_{j,k}\bigr)\bigl(\frac{bc}{a_{\mathrm{ar}}}w_j^\dagger z\bigr)$,
the form $w_j^\dagger$ acting on the coordinate $k$.
\lean{New.Parameters.IsResolutionProduct.theta_translate, New.Parameters.IsResolutionProduct.jetSeries_translate}

\begin{theorem}[Resolution products]\label{thm:resolution-product}
Let $V$ be standard, $\delta\in\OO_K$ with $\delta\bar\delta=N\ne0$, $w$ a tight frame of length $M$ with
multiplicities $m_j$, and exponents $x_{j,k}=(r,t',u)$ with $r+2t'+3u=m_j$. Let $C$ be a CM lattice
containing $a$ with $\mathrm{area}(C)=\abs a^2M\sqrt d/(2N)$. There is a vector $F$ that is the
resolution product of the monomial sections $\theta^r\sigma^{2t'}G^u$ of $C$ along $w$ at the scale
$a/\bar\delta$; its values at all points $\mathrm{fin}(x)$ are integral at every $p$-adic place; and
$\vartheta_F$ is a theta function for $\bar\delta\,\mathfrak a_0^n$.
\end{theorem}
\lean{New.Parameters.exists_isResolutionProduct_of_isTightFrame, New.Parameters.sum_pullForm_resolutionLinearForm_apply, New.Parameters.normalizedShift_prod_comp_of_mem_lattice, New.Parameters.mul_sum_mul_conj_mem_lattice, New.Parameters.cmPeriod_mem_cmCurve_lattice, New.Parameters.norm_map_selfDualAddChar, New.Parameters.IsResolutionProduct.norm_iota_apply_le_one}

\begin{proof}
\emph{Isometry.} For $u,v\in\C^{\Phi\times n}$,
$\sum_{j,k}m_jH_C(A_{j,k}u,A_{j,k}v)=\sum_xu_x^*v_x$: multiply the frame identity at $(\tau,\sigma)$ by
$\overline{u_{\tau,k}}v_{\sigma,k}$ and sum; the factor $\abs{a/\bar\delta}^2/a_{\mathrm{ar}}^2\cdot\pi/\mathrm{area}(C)
\cdot M$ is $1$ by the choice of the area. \emph{Periods.} For $\gamma\in\bar\delta\mathfrak a_0^n$,
$A_{j,k}$ maps the real image of $\gamma$ into $\Lambda_C$: indeed
$\frac a{\bar\delta}\sum_\tau\Phi_\tau(\gamma_k)\overline{\Phi_\tau(w_j)}\in a\OO_K\subseteq\Lambda_C$ by
\cref{lem:a0}(b). \emph{Invariance.} The product $S(z)=\prod_{j,k}h_{j,k}(A_{j,k}z)$ of sections of
degrees $m_j$ is therefore multiplied, under translation by such a period, by the product of the
multipliers $\chi_C(A_{j,k}\gamma)^{m_j}$ and the Gaussian factor of the pulled-back form, which by the
isometry is the standard one; the multipliers combine to the semicharacter, so $S$ is a theta function
for $\bar\delta\mathfrak a_0^n$. By Fourier inversion (W6), $S=\vartheta_F$ with
$F\in\mathcal S(V)^{\mathrm f}$, and translating $F$ by the finite image of $\gamma$ shifts the factor
$(j,k)$ by $l_{j,k}(\gamma)$ (W4). \emph{Integrality.} The value of $F$ at $\mathrm{fin}(x)$ is the
theta value of a translate by the finite image of a rational $\gamma$, hence the product of the values
at $0$ of twisted translates of monomial sections by torsion points of $C$
($L\gamma^{\mathrm f}$ is integral for some $L\ne0$, so $NL$ times the shift is a period); these torsion
values are integral at every $p$ (\cref{thm:B-torsion-values}).
\end{proof}

For the frame of the powers of $\zeta$, each taken $q_1$ times (length $q_1^2$), the vectors
$u_k=\zeta^k/q_1$ give the coordinates $\langle y\rangle_k=-\Tr_{E/K}(y\bar\zeta^k)/q_1\in K$. A
\emph{theta product} for a CM lattice $C$, a period $\Omega$ and a level $e\in\N_{>0}$ is a vector $F$ of
the finite part whose translates have theta values and jet series
\[
  \theta_V\bigl(\varrho(\mathrm{fin}(\gamma^{\mathrm f}))F\bigr)=\prod_{k<q_1}\prod_{i\in n}
  \bigl(T^1_{\Omega\langle\gamma_i\rangle_k}\theta\bigr)(0)^{q_1},
\]
the jet series being the corresponding product of Taylor series along the forms
$\frac{\Omega c}{q_1a_{\mathrm{ar}}}\sum_w\overline{\Phi_w(\zeta^k)}z_{w,i}$, whose values at finite points
are integral at every prime, and whose theta function is a theta function for $q_1e\,\mathfrak a_0^n$.
Then $\theta_V(F)=1$.
\lean{New.Parameters.zetaCoord, New.Parameters.zetaCoord_smul, New.Parameters.zetaCoordThetaTranslate, New.Parameters.zetaLinearSeries, New.Parameters.IsThetaProduct, New.Parameters.IsThetaProduct.theta_eq_one, New.Parameters.isResolution_resolutionVectors_zeta_pow}

\begin{corollary}\label{cor:theta-product}
If $V$ is standard, $C$ has area $\abs\Omega^2\sqrt d/2$ and $\Omega e\in\Lambda_C$, a theta product
exists; in particular for $\mathcal E_0$ with $\Omega=\Omega_0$ and $e=1$. For a theta product of level
one, a nonzero multiple of the vacuum is a sum of $(q_1^2)^{fn}$ finite Heisenberg translates of one
translate of $F$.
\end{corollary}
\lean{New.Parameters.exists_isThetaProduct, New.Parameters.exists_isThetaProduct_cmCurve, New.Parameters.IsThetaProduct.exists_smul_vacElem_eq_sum, New.Parameters.exists_smul_vac_eq_sum}

\begin{proof}
Apply \cref{thm:resolution-product} with $\delta=q_1e$, the frame of the powers of $\zeta$ each taken
$q_1$ times, and the monomial $\theta$ of degree one; the repeated frame vectors give the powers $q_1$.
The second statement is (W6) with $N=(q_1e)^2$.
\end{proof}

\subsection{The integral vacuum}\label{ss:integral-vacuum}

\begin{proposition}\label{prop:vacuum-scale}
There is a constant $C_{\mathrm{vac}}$ such that for every $s$ there is $c\ne0$ with the following
properties, for the standard space of rank one: the values $c\,\mathrm{vac}(\mathrm{fin}(x))$ are
integral at every $p$-adic place, and their conjugates over $K$ have absolute value at most
$\exp(C_{\mathrm{vac}}q_1^2)$.
\end{proposition}
\lean{New.Parameters.exists_norm_gal_torsion_value_le, New.Parameters.sq_q₁_pow_card_infinitePlace_le, New.Parameters.exists_mul_vacElem_integral_bounded, New.Parameters.vacuumBoundConst, New.Parameters.IsVacuumScale, New.Parameters.vacuumScale, New.Parameters.isVacuumScale_vacuumScale, New.Parameters.vacuumScale_ne_zero}

\begin{proof}
Let $F$ be the theta product of level one for $\mathcal E_0$ (\cref{cor:theta-product}) and $c$ the
scalar with $c\,\mathrm{vac}$ a sum of $(q_1^2)^f$ translates of $F$ times roots of unity. A value of
$c\,\mathrm{vac}$ at a finite point is a sum of $(q_1^2)^f\le e^{2q_1^2}$ values of $F$ times roots of
unity, and a value of $F$ is a product of $q_1^2$ torsion values $(T^1_{x\Omega_0}\theta)(0)$, $x\in K$.
These are integral at every $p$ (\cref{thm:resolution-product}), and their conjugates over $K$ are
bounded by a constant $M_0$ independent of $s$: by complex multiplication they are torsion values of
the finitely many conjugate lattices $\mathcal E_0^\sigma$, and these are bounded uniformly in the torsion
point (\cref{thm:B-torsion-values}). Take $C_{\mathrm{vac}}=2+\log^+M_0$.
\end{proof}

We fix such a scalar $c_{\mathrm{vac}}=c_{\mathrm{vac}}(s)$, the \emph{vacuum scale}, and define the
\emph{integral vacuum} of a space of rank $n$ as $\theta^\circ=c_{\mathrm{vac}}^{\,n}\,\mathrm{vac}$.

\begin{proposition}\label{prop:integral-vacuum}
Let $V$ be standard of rank $n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\theta^\circ(\mathrm{fin}(x))=\prod_{i\in n}c_{\mathrm{vac}}\mathrm{vac}_1(\mathrm{fin}(x_i))$, with
$\mathrm{vac}_1$ the vacuum of rank one; these values are integral at every $p$-adic place, and for
every automorphism $\sigma$ of $\C$, $\abs{\sigma(\theta^\circ(\mathrm{fin}(x)))}\le\exp(C_{\mathrm{vac}}q_1^2)^n$.
\item If $\abs{f(\mathrm{fin}(x))}\le M$ for all $x$, then $\abs{\langle f,f\rangle}\le M^2$.
\item $\theta^\circ(\mathrm{fin}(x))\ne0$ for some $x$.
\end{enumerate}
\end{proposition}
\lean{New.Parameters.intVacuum, New.Parameters.intVacuum_finVec_eq_prod, New.Parameters.norm_intVacuum_le_one, New.Parameters.norm_gal_intVacuum_le, New.Parameters.exists_algEquiv_norm_eq, New.Parameters.norm_ringEquiv_intVacuum_le, New.Parameters.norm_dataInner_self_le, New.Parameters.exists_intVacuum_ne_zero}

\begin{proof}
(a) The vacuum of an orthogonal sum is the product of the vacua, and $\theta_V$ is multiplicative on
orthogonal sums. Every automorphism $\sigma$ of $\C$ restricts on $K$ to the identity or to complex
conjugation, so $\sigma$ or $\sigma$ followed by complex conjugation is over $K$, with the same
absolute values. (b) $\langle f,f\rangle$ is the mean of $\abs{f}^2$; by continuity it suffices to bound $f$
at points whose archimedean part is rational, and translating by a rational vector changes $f$ by a
factor of modulus one and moves such a point to one with archimedean part zero. (c) Otherwise (b)
with $M=0$ gives $\langle\theta^\circ,\theta^\circ\rangle=0$, while $\mathrm{vac}$ is a unit vector.
\end{proof}

\begin{proposition}[Conjugates of jets]\label{prop:jet-conjugates}
There is a map $\sigma\mapsto B_\sigma$ from $\Gal(\C/K)$ to the finite adeles of $E$ such that every
standard space $V$ has a vector $F\in\mathcal S(V)^{\mathrm f}$ with $\theta_V(F)=1$ whose translates
$\varrho(\mathrm{fin}(x))F$ span $\mathcal S(V)^{\mathrm f}$, and for each $\sigma$ a vector
$F'_\sigma\in\mathcal S(V)^{\mathrm f}$ and a scale $t_\sigma$ with $\abs{t_\sigma}^2=\Omega^{-1}$ such that,
for all $x$, $\sigma$ maps the jets of $\varrho(\mathrm{fin}(x))F$ at the scale $\mathsf a$ to the jets of
$\varrho(\mathrm{fin}(B_\sigma x))F'_\sigma$ at the scale $t_\sigma$, with the places permuted by $\sigma$
(\cref{ss:decomposition}).
\end{proposition}
\lean{New.Parameters.exists_isJetConjugate_translates, New.Parameters.finitePart_le_span_translates, New.Parameters.map_zetaLinearSeries, New.Parameters.exists_rational_translate_eq, New.Parameters.IsThetaProduct.isJetConjugate_of_map_taylorAtZero_eq, New.Space.IsJetConjugate, New.Parameters.placePerm}

\begin{proof}
Take $F$ the theta product of level one for $\mathcal E_0$; its translates span the finite part by
\cref{cor:theta-product}. By the main theorem of complex multiplication
(\cref{thm:B-cm-reciprocity}), for each $\sigma$ there are a period $\Omega_\sigma$ of $\mathcal E_0^\sigma$
with a multiple $\Omega_\sigma e_\sigma$ in its lattice and a finite idele $\beta_\sigma$ of $K$ such that,
for $x'$ near $\beta_\sigma x$, $\sigma$ maps the Taylor series of $T^1_{x\Omega_0}\theta_{\mathcal E_0}$
to that of $T^1_{x'\Omega_\sigma}\theta_{\mathcal E_0^\sigma}$. Let $F'_\sigma$ be the theta product for
$\mathcal E_0^\sigma$, $\Omega_\sigma$, $e_\sigma$, and $B_\sigma$ the image of $\beta_\sigma$. Both sides of
the claimed identity are locally constant in $x$, so we may take $x$ the finite image of a rational
$\gamma$; choosing $x_0\in K$ close to $\beta_\sigma$, the translates by $B_\sigma\gamma^{\mathrm f}$ and by
$(x_0\gamma)^{\mathrm f}$ of $F'_\sigma$ agree, and the factors of the two products correspond by complex
multiplication. The linear forms correspond up to the permutation of the places, and the scale is
$t_\sigma=\sigma(\varrho_0)a_{\mathrm{ar}}/\Omega_\sigma$, of square absolute value $\Omega^{-1}$ by
\cref{prop:jet-scale}(a).
\end{proof}

\subsection{Standard data}\label{ss:standard-data}
Fix a prime $p$, a $p$-adic place $\iota_p$, and let $\OO_{\iota}\subset\C$ be the ring of complex numbers
that $\iota_p$ maps into $\OO$. For $\delta\in\OO_K$ let $\mathcal I_\delta$ be the group of finite adelic
vectors $x$ such that $\delta x$ is integral at all places of $E$ above $p$.

\begin{definition}\label{def:standard-data}
The \emph{standard data of level $\delta$ at $p$} on $V$ are the elements of the $\OO_\iota$-module
$\mathcal S_\delta(V)$ spanned by the finite Heisenberg translates of $\theta^\circ$ by the $x\in\mathcal I_\delta$.
\end{definition}
\lean{New.Parameters.integralAfter, New.Parameters.standardData, New.embValRing, New.Parameters.integralAfter.stdLattice_le}

\begin{proposition}[Stability]\label{prop:standard-stability}
$\mathcal S_\delta(V)$ is stable under multiplication by elements of $\OO_\iota$, under the finite
Heisenberg operators of the $x\in\mathcal I_\delta$, and under the Weil operators $\omega(1,g)$ of finite
unitary points $g$ that are integral at the places above $p$.
\end{proposition}
\lean{New.Parameters.smul_mem_standardData_of_norm_le_one, New.Parameters.finHeisenbergOp_intVacuum_mem_standardData, New.Parameters.finHeisenbergOp_mem_standardData, New.Parameters.mulVec_mem_integralAfter, New.Parameters.omega_finHeisenbergOp_intVacuum, New.Parameters.omega_mem_standardData, New.Gf, New.integralAbove}

\begin{proof}
The finite Heisenberg operators of $x$ and $y$ compose to that of $x+y$ up to a root of unity, and
$\mathcal I_\delta$ is a group. For $g$ integral above $p$, $\delta gx$ is $g$ applied to $\delta x$, so
$g$ preserves $\mathcal I_\delta$; and $\omega(1,g)$ maps the translate of $\theta^\circ$ by $x$ to
$(\Delta_{\mathrm f}(g^{-1}))^{-1}$ times the translate by $gx$ of the sum of the translates of
$\theta^\circ$ by $gy$, where $y$ runs over the integral vectors modulo those that $g$ keeps integral; the
factor is a unit at $\iota_p$ since $g^{-1}$ is also integral above $p$.
\end{proof}

\begin{theorem}[Standard data as theta products]\label{thm:standard-theta-products}
Let $V$ be standard, $\delta\in\OO_K\setminus\{0\}$, $N=\delta\bar\delta$, and $f\in\mathcal S_\delta(V)$.
There is a resolution of the identity $(u_j,m_j)$ by vectors of $E^n$ whose finite images
$u_j^{\mathrm f}$ are integral at the places above $p$, and $H\in\OO[[y(u^\dagger z)]]$ for the curve
$\mathcal E_0$, such that
\[
  \iota_p\Bigl(J_{\bar\delta a_{\mathrm{ar}}/\Omega_0}(f)\Bigr)=\Theta_{u^\dagger,m}^{\,N}\,H .
\]
\end{theorem}
\lean{New.resolutionVectors, New.dagger_resolutionVectors, New.IsTightFrame.isResolution, New.CMLattice.exists_prod_twistedTranslate_eq_thetaProd_mul, New.Parameters.ne_zero_of_prime_coprime, New.Parameters.mem_integralAfter_of_nsmul_mem, New.Parameters.finiteImage_resolutionVectors_mem, New.Parameters.exists_coprime_mul_mem_of_mem_integralAfter, New.Parameters.exists_rho_finiteImage_eq_and_coprime_mul_mem, New.Parameters.exists_coprime_isTightFrame_sq, New.Parameters.mul_neg_sum_mul_conj_mem_cmCurve_lattice, New.Parameters.intVacuum_eq_sum_smul_vacElem, New.Parameters.exists_finHeisenbergOp_rho_eq_smul, New.Parameters.IsVacuumExpansion, New.Parameters.exists_intVacuum_eq_sum_of_isThetaFunction, New.Parameters.exists_isVacuumExpansion, New.Parameters.thetaMultiples, New.Parameters.map_linearSeries_smul_dagger_resolutionVectors, New.Parameters.mem_thetaMultiples_of_jetSeries_eq_prod, New.Parameters.exists_jetSeries_map_eq_thetaProd_pow_mul}

\begin{proof}
\emph{A frame of square length prime to $p$.} If $p\nmid q_1$ take the powers of $\zeta$ (length $q_1$);
otherwise the frame of \cref{prop:coprime-frame}, of length $h$ prime to $q_1$, hence to $p$. Repeating
each member $b$ times, where $b$ is that length, gives a tight frame $w$ with multiplicities one of
length $b^2$, $p\nmid b$. For $k\ne0$ the vectors $w_j/(bk)$, placed in each coordinate of $E^n$, are a
resolution of the identity with multiplicities $k^2$.

\emph{Expansion of $\theta^\circ$.} By \cref{thm:resolution-product} with $\delta=b$ and the monomial
$\theta$, there is $F$ of the finite part with $\theta_V(F)=1$ whose theta function is a theta function
for $b\,\mathfrak a_0^n$ and whose translates are products of translates of $\theta_{\mathcal E_0}$ along
the frame. Fourier inversion gives points $y_j$ with $by_j$ integral and coefficients such that a power
$M$ of $b^2$ times $F$ is a combination of translates of the vacuum; applying $\theta_V$ and inserting
the expression of each multiple of the vacuum as a sum of translates of $F$, we obtain
$\theta^\circ=\sum_ja_j\varrho(\mathrm{fin}(y_j))F$ with $a_j\in\OO_\iota$, because the values of
$\theta^\circ$ are integral and $M$ is prime to $p$.

\emph{Translates.} Let $x\in\mathcal I_\delta$. A translate of $F$ by $x$ (or by $x+y_j$, which lies in
$\mathcal I_\delta$ as $b$ is prime to $p$) equals the translate by the finite image of a rational
$\gamma$ such that $m\delta\gamma\in\mathfrak a_0^n$ for some $m$ prime to $p$: approximate $x$ by $\gamma$
with $\gamma^{\mathrm f}-x$ in the standard lattice. Its jet series at $\bar\delta a_{\mathrm{ar}}/\Omega_0$ is
the product over the frame of the series of $T^1_{t}\theta$ along the forms $\bar\delta(w_j/b)^\dagger z$,
with shifts $t=-(\Omega_0/b)\sum_\tau\Phi_\tau(\gamma_i)\overline{\Phi_\tau(w_j)}$, which $kb\delta$ maps into
$\Lambda_{\mathcal E_0}$ for every multiple $k$ of $mb$, because $\mathfrak a_0$ is self-dual over $\OO_K$
(\cref{lem:a0}(b)).

\emph{One curve.} For $\delta'\in\OO_K$ with $\delta'\bar\delta'=N'$ and $\delta'y_i\in\Lambda$, the product
$\prod_i(T^1_{y_i}\theta)(\bar\delta'\mu_iz)$ read in $\Cp$ is $\prod_i\theta(\mu_iz)^{N'}$ times an element
of $\OO[[y(\mu z)]]$: by \cref{thm:cm-background}\ref{it:cm-sections}, $z\mapsto(T^1_{y}\theta)(\bar\delta'z)$ is
a section of degree $N'$, hence $\theta(z)^{N'}$ times an even elliptic function with poles only on
$t+\Lambda$, which is integral in $y$ by the integrality of torsion values and of the group law
(\cref{thm:B-torsion-values}). Applied with $\delta'=k\delta$ and rewriting the forms through
$w_j/(bk)$, the translate lies in the module of vectors whose jet series is
$\Theta_{u^\dagger,m}^N$ times an element of $\OO[[y(u^\dagger z)]]$, for the resolution $u_j=w_j/(bk)$,
whose finite images are integral above $p$ since $bk$ is prime to $p$ times a unit there. This module
is an $\OO_\iota$-module; taking $k$ a common multiple for the finitely many translates in an expression
of $f$ proves the claim.
\end{proof}

\subsection{Integrality and divisibility of the derivatives}\label{ss:jet-integrality}
For a CM lattice $C$ and linear forms $\mu_i$ over $\Cp$, let $\mathcal R_\mu$ be the ring generated by
$\OO[[y(\mu z)]]$, the series $\theta(\mu_iz)$ and the series $g'(\mu_iz)$, where $g=-\log\theta$.
\lean{New.CMLattice.jetRing, New.CMLattice.mem_jetRing_of_mem_multiSeriesRing, New.CMLattice.theta_mem_jetRing, New.CMLattice.derivative_negLogTheta_mem_jetRing, New.CMLattice.smul_mem_jetRing, New.CMLattice.thetaProd_mem_jetRing}

\begin{lemma}\label{lem:jet-ring}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $d\,g''\in\OO[[y]]$.
\item The constant terms of elements of $\mathcal R_\mu$ are integral. If $\mu_i=d\nu_i$ with $\nu_i$
integral, then $\mathcal R_\mu$ is stable under all partial derivatives.
\item If a subring of power series is stable under partial derivatives and its elements have integral
constant terms, then $Q(\partial)F(0)$ is integral for every element $F$ and every polynomial $Q$ with
integral coefficients.
\item Consequently, if $\mu=d\nu$ with $\nu$ integral and $H\in\OO[[y(\mu z)]]$, then
$Q(\partial)(\Theta_{\mu,m}^NH)(0)$ is integral for every integral polynomial $Q$.
\end{enumerate}
\end{lemma}
\lean{New.CMLattice.smul_derivative_derivative_negLogTheta_mem, New.CMLattice.norm_constantCoeff_le_of_mem_jetRing, New.CMLattice.pderiv_mem_jetRing, New.norm_jet_le_one_of_pderiv_mem, New.CMLattice.norm_jet_thetaProd_pow_mul_le_one}

\begin{proof}
(a) $g''=g''(0)+x$ with $x\in\OO[[y]]$, and $d\,g''(0)=-\sqrt{-d}\cdot\sqrt{-d}\,g''(0)$ is integral by
\cref{thm:cm-background}\ref{it:cm-isogeny}. (b) $y(0)=0$, $\theta(0)=1$, $g'(0)=0$. For the derivatives:
$\partial\theta(\mu_iz)=-\mu_{ix}\,g'(\mu_iz)\theta(\mu_iz)$, $\partial g'(\mu_iz)=\nu_{ix}\,(dg'')(\mu_iz)\in
\OO[[y(\mu z)]]$ by (a), and $\OO[[y(\mu z)]]$ is stable since $\mu$ is integral. (c) $Q(\partial)F(0)$ is
an integral combination of constant terms of derivatives of $F$. (d) is (b) and (c).
\end{proof}

\begin{theorem}[Integrality of the derivatives]\label{thm:jet-integrality}
Let $V$ be standard, $\delta\in\OO_K\setminus\{0\}$, $f\in\mathcal S_\delta(V)$ and $Q$ a polynomial in the
variables $z_{\tau,i}$ with coefficients in $\OO_\iota$. Then $Q(\partial)J_{\bar\delta d\mathsf a}(f)(0)$ is
integral at $\iota_p$. If $Q$ is homogeneous of degree $l$ and $c\in\C$, then
\[
  \abs{\iota_p\bigl(Q(\partial)J_{c\mathsf a}(f)(0)\bigr)}\le\Bigl|\iota_p\Bigl(\frac c{\bar\delta d}\Bigr)\Bigr|^l .
\]
\end{theorem}
\lean{New.Parameters.norm_jet_jetSeries_le_one, New.Parameters.norm_jet_jetSeries_le_pow}

\begin{proof}
By \cref{thm:standard-theta-products}, $J_{\bar\delta a_{\mathrm{ar}}/\Omega_0}(f)=\Theta_{u^\dagger,m}^NH$ in
$\Cp$. Since $\bar\delta d\mathsf a=d\varrho_0\cdot\bar\delta a_{\mathrm{ar}}/\Omega_0$, the series
$J_{\bar\delta d\mathsf a}(f)$ is this one with $z$ replaced by $d\varrho_0z$, which turns the forms
$u_j^\dagger$ into $d\nu_j$ with $\nu_j=\varrho_0u_j^\dagger$, integral by \cref{prop:jet-scale}(c). Apply
\cref{lem:jet-ring}(d). For the second statement, $J_{c\mathsf a}(f)(z)=J_{\bar\delta d\mathsf a}(f)
(\frac c{\bar\delta d}z)$, and a homogeneous jet of degree $l$ scales by the $l$-th power.
\end{proof}

\begin{theorem}[Normal form of standard data]\label{thm:standard-normal-form}
Let $p$ be non-split, $V$ standard, $f\in\mathcal S_1(V)$ and $c\in\OO_\iota$. Then
$\iota_p(J_{c\mathsf a}(f))$ has the normal form $(I_p^\circ,\mathrm{pr},\varpi,\lambda)$ for some $\varpi$
with $\abs\varpi=p^{-\rho_p}$ and some $\lambda$.
\end{theorem}
\lean{New.Parameters.isIntegralAbove_of_finiteImage_mem, New.Parameters.exists_hasNormalForm_jetSeries}

\begin{proof}
Non-split primes do not divide $q_1$, so $\alpha$ is a unit above $p$ and the vectors $u_j$ of
\cref{thm:standard-theta-products} (with $\delta=1$, $N=1$) are integral above $p$. Hence
$J_{a_{\mathrm{ar}}/\Omega_0}(f)=\Theta_{u^\dagger,m}H$ has the normal form by \cref{thm:normal-form-theta}.
Moreover $\abs{\varrho_0}=1$ (\cref{prop:jet-scale}(b)), so $c\varrho_0$ is integral and
\cref{prop:normal-form-rules}\ref{it:nf-scale} applies to $J_{c\mathsf a}(f)(z)=J_{a_{\mathrm{ar}}/\Omega_0}(f)
(c\varrho_0z)$.
\end{proof}

\begin{theorem}[Divisibility of standard data]\label{thm:standard-divisibility}
Let $p$ be non-split, $f$ standard data of level one at $p$ on the space $\Hom(V_n,V_{n'})$ of
$n'\times n$ matrices, for standard spaces $V_n$, $V_{n'}$, and $c\in\OO_\iota$; write $F=\iota_p(J_{c\mathsf a}(f))$,
a series in the entries $z_{\tau,b,a}$, and $N=\#n'$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every filling $i'$ and integral directions $y$,
$v\bigl(P_{i',y}(\partial)F(0)\bigr)\ge D_p(\kappa)-fN^3(1+\log_p\max(B,1))$.
\item If $\kappa$ fits the ranks, $\mathcal M$ is a set of places and the charges $w$ cover the exempt
pairs for $\mathcal M$ and every $e\in I_p^\circ$, then for all standard fillings $i'$, $i$,
\[
  v\bigl(\mathrm{Sch}_\kappa(F)_{i'i}\bigr)+\abs w_{i'}\ge D_p(\kappa^\circ)+\gamma_p(B-B^\circ)
  -fN^3\bigl(1+\log_p\max(B,1)\bigr).
\]
\end{enumerate}
\end{theorem}
\lean{New.Parameters.norm_jet_minorProd_jetSeries_le, New.Parameters.norm_schurJet_jetSeries_le_of_charges}

\begin{proof}
(a) By \cref{thm:standard-normal-form}, $F$ has the normal form $(I_p^\circ,\mathrm{pr},\varpi,\lambda)$ with $\abs\varpi=p^{-\rho_p}$ in the variables $z_{\tau,b,a}$; \cref{thm:count} without marked places and charges gives the bound. (b) By \cref{prop:schur-entry}, as $\kappa$ fits the ranks, there are integral directions $y$ with $\abs{\mathrm{Sch}_\kappa(F)_{i'i}}\le\abs{P_{i',y}(\partial)F(0)}$, that is, $v(\mathrm{Sch}_\kappa(F)_{i'i})\ge v(P_{i',y}(\partial)F(0))$. The filling $i'$ is the same, so the charge $\abs w_{i'}$ is the same, and \cref{thm:count} with the marked places $\mathcal M$ and the charges $w$ bounds the right side.
\end{proof}

\section{The divisibility is attained}\label{sec:sharpness}

The divisibility of \cref{thm:count} is an upper bound for the size of derivatives at $p$. The lower
bound of \cref{part:lower} needs the opposite: for degrees near the weights of the data some
derivative of some datum is no more divisible than predicted, simultaneously at all primes, up to a
controlled common factor. This section proves it (\cref{thm:sharpness}). The prediction at a prime
$p$ is the \emph{local prime sum}
\[
  s_p(y,\sigma)=v(\pi_p)\sum_{e\in I_p}\Bigl(\frac y{p^e}-\kappa(-p^e\sigma)\Bigr)_{\!+},\qquad
  S_p=\sum_{\sigma\in\Phi}s_p(\kappa(\sigma),\sigma),
\]
where $\kappa$ is the weight of \cref{def:data} and $-p^e\sigma=\mathrm{pr}_e\sigma$. The series
converges since $\kappa\ge0$. By \cref{lem:prime-notation} and $\LamK(p^e)=\log p\,(1-\chiK(p)^e)=
2\log p\cdot v(\pi_p)[e\in I_p]$, the prime sum of \cref{sec:main} is
$\sfin(y,\sigma)=2\sum_p\log p\;s_p(y,\sigma)$, the terms truncated at $p^e\le a$.
\lean{New.Data.localPrimeSum, New.Data.localPrimeSumTotal, New.Data.summable_posPart_sub_weight, New.one_sub_chiK_pow_div_two, New.hasSum_div_pow_positivePartnerExponents}

\subsection{One curve: the limit of divisibility}\label{ss:katz-limit}
For a CM lattice $C$ and $n\ge0$ let $c(n)$ be the largest absolute value of $G^{(n)}(0)=n!\,[z^n]G$
for $G\in\OO[[y]]$; the maximum exists and is attained by a power of $y$, since
$G^{(n)}(0)$ is an integral combination of the $(y^i)^{(n)}(0)$, $i\le n$.
\lean{New.CMLattice.maxDerivNorm, New.CMLattice.exists_isGreatest_norm_deriv, New.CMLattice.exists_norm_deriv_eq_maxDerivNorm, New.CMLattice.norm_deriv_le_maxDerivNorm, New.CMLattice.maxDerivNorm_nonneg, New.exists_monomial_max_norm_coeff}

\begin{proposition}[Katz's limit]\label{prop:katz-limit}
$c(0)=1$, $c(n)\le1$, and $c(m+n)\le c(m)c(n)$. If $n+1$ is a power of $q_p$, then
$c(n+1)\ge p^{-\gamma_pn}$. Consequently, for every $n$ there is $G\in\OO[[y]]$ with
$v\bigl(G^{(n)}(0)\bigr)\le\gamma_pn$.
\end{proposition}
\lean{New.CMLattice.norm_deriv_le_one, New.CMLattice.maxDerivNorm_le_one, New.CMLattice.maxDerivNorm_zero, New.CMLattice.exists_norm_coeff_le_norm_coeff_prod_pow, New.CMLattice.exists_norm_coeff_subst_add_le, New.CMLattice.maxDerivNorm_add_le, New.CMLattice.norm_eq_one_of_piPrimeInt_dvd_sub_one, New.CMLattice.norm_coeff_formalParam_of_eq_primeNorm_pow, New.CMLattice.pow_le_maxDerivNorm_of_eq_primeNorm_pow, New.pow_le_of_submultiplicative, New.rpow_pow_le_norm_factorial_succ, New.factorial_mul_coeff_subst_add, New.coeff_subst_mul_subst, New.CMLattice.katz_divisibility_limit}

\begin{proof}
\emph{The bounds $c(n)\le1$, $c(0)=1$.} By \cref{thm:cm-background}\ref{it:cm-weierstrass}, $dy/dz=1+3x^2-a_1y$ with $x\in\OO[[y]]$, so $\OO[[y]]$ is stable under $d/dz$. Hence $G^{(n)}\in\OO[[y]]$ for $G\in\OO[[y]]$, and $G^{(n)}(0)$, the constant term of an integral series in $y$ with $y(0)=0$, is integral: $c(n)\le1$. The series $G=1$ gives $c(0)=1$. The maximum exists: since $y$ has no constant term, $G^{(n)}(0)=n![z^n]G$ involves only the coefficients $G_i$ of $G=\sum_iG_iy^i$ with $i\le n$, so it is the integral combination $\sum_{i\le n}G_i\,(y^i)^{(n)}(0)$, and by the ultrametric inequality its absolute value is at most $\max_{i\le n}\abs{(y^i)^{(n)}(0)}$, which is attained by a power of $y$.

\emph{Submultiplicativity.} Let $G\in\OO[[y]]$. By the integrality of the group law (\cref{thm:cm-background}\ref{it:cm-group-law}), $y(z_0+z_1)$ is an integral series in $y(z_0)$ and $y(z_1)$, hence so is $G(z_0+z_1)=\sum_{a,b}h_{ab}\,y(z_0)^ay(z_1)^b$ with $h_{ab}\in\OO$. Expanding $G(z_0+z_1)=\sum_ng_n(z_0+z_1)^n$, the coefficient of $z_0^mz_1^n$ is $\binom{m+n}m g_{m+n}$, so
\[
  m!\,n!\,[z_0^mz_1^n]G(z_0+z_1)=(m+n)!\,g_{m+n}=G^{(m+n)}(0).
\]
On the other side the coefficient of $z_0^mz_1^n$ in $y(z_0)^ay(z_1)^b$ is $[z^m]y^a\cdot[z^n]y^b$, and only $a\le m$, $b\le n$ contribute. Multiplying by $m!\,n!$ and using the ultrametric inequality,
\[
  \abs{G^{(m+n)}(0)}\le\max_{a,b}\abs{(y^a)^{(m)}(0)}\,\abs{(y^b)^{(n)}(0)}\le c(m)\,c(n).
\]
Taking the maximum over $G$ gives $c(m+n)\le c(m)c(n)$.

\emph{Powers of $q_p$.} Let $n+1=q_p^j$. The formal parameter $T$ of \cref{thm:cm-background}\ref{it:cm-formal} lies in $\OO[[y]]$, and $T(\varpi z)=\varpi Y$ with $\abs\varpi=p^{-\rho_p}$ and $Y\equiv\sum_{i\ge0}z^{q_p^i}$ modulo $\pi_p$. Comparing coefficients of $z^{n+1}$, $\varpi^{n+1}[z^{n+1}]T=\varpi[z^{n+1}]Y$, and $[z^{n+1}]Y\equiv1$ modulo $\pi_p$ is a unit, because an integer of $\Cp$ that is $1$ modulo the non-unit $\pi_p$ has absolute value $1$. Hence $\abs{[z^{n+1}]T}=\abs\varpi^{-n}=p^{\rho_pn}$. Legendre's formula gives $v((n+1)!)=(n+1-s_p(n+1))/(p-1)\le n/(p-1)$, since the digit sum $s_p(n+1)$ is at least $1$. Therefore
\[
  c(n+1)\ge\abs{(n+1)!\,[z^{n+1}]T}\ge p^{-n/(p-1)}\,p^{\rho_pn}=p^{-\gamma_pn}.
\]

\emph{All $n$.} Put $b_0=p^{-\gamma_p}\in(0,1]$; then $b_0^{q}\le b_0^{q-1}\le c(q)$ whenever $q$ is a power of $q_p$. Fix $n\ge1$ and suppose $c(n)<b_0^n$. For $q$ a power of $q_p$ write $q=n\lfloor q/n\rfloor+r$ with $0\le r<n$; submultiplicativity and $c(r)\le1$ give $b_0^q\le c(q)\le c(n)^{\lfloor q/n\rfloor}$. If $c(n)=0$ this is impossible. Otherwise put $\epsilon=c(n)/b_0^n<1$; then $b_0^q\le\epsilon^{\lfloor q/n\rfloor}b_0^{n\lfloor q/n\rfloor}$, that is, $\epsilon^{-\lfloor q/n\rfloor}\le b_0^{-r}\le b_0^{-n}$, which fails for large $q$. Hence $c(n)\ge b_0^n$, and since the maximum is attained, some $G\in\OO[[y]]$ has $v(G^{(n)}(0))\le\gamma_pn$.
\end{proof}

\subsection{Least valuations on several copies}\label{ss:least-valuation}
Let $C$ be a CM lattice, $\mu_j$ linear forms in variables $z_x$ and $m_j$ multiplicities, and
$\Theta=\Theta_{\mu,m}$. For $n\ge1$, a degree $\nu$ (a multi-index in the $z_x$) and $r\in\R$ we write
$\mathrm{val}_n(\nu)\le r$ if there are $H_1,\dots,H_n\in\OO[[y(\mu z)]]$ and multi-indices
$\alpha_1+\dots+\alpha_n=\nu$ such that $\prod_cv\bigl([z^{\alpha_c}](H_c\Theta)\bigr)\le r$; that is,
some coefficient of degree $\nu$ in some product $\prod_c(H_c\Theta)(z_c)$ over $n$ copies of the
variables has valuation at most $r$, the degree adding up the copies.
\lean{New.CMLattice.LeastValLE, New.CMLattice.LeastValLE.mono, New.CMLattice.leastValLE_zero, New.CMLattice.constantCoeff_thetaProd, New.CMLattice.isLowestTerm_thetaProd}

\begin{lemma}\label{lem:least-valuation-rules}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mathrm{val}_n(0)\le0$; if $\mathrm{val}_n(\nu)\le r$ and $\mathrm{val}_{n'}(\nu')\le r'$, then
$\mathrm{val}_{n+n'}(\nu+\nu')\le r+r'$.
\item Let the $A_{c,k}$ be integral and $H_c\in\OO[[y(\mu z)]]$. If the coefficient of $z'^\gamma$ in
$\prod_c(H_c\Theta)\bigl(\sum_kA_{c,k}z'_k\bigr)$ has valuation at most $r$, then $\mathrm{val}_n(\nu)\le r$
for the degree $\nu$ obtained by adding up the copies in $\gamma$. In particular this holds for
$\prod_c(H_c\Theta)(\delta_cz)$ with integral $\delta_c$.
\item If $\mathrm{val}_n(\nu)\le r$, the $H_c$ may be taken to be monomials in the $y(\mu_jz)$ of degree at
most $\abs\nu$.
\end{enumerate}
\end{lemma}
\lean{New.CMLattice.LeastValLE.add, New.copySubst, New.copySubst_apply, New.pderiv_copySubst, New.map_copySubst, New.killCompl_copySubst, New.rescale_copySubst, New.mapDomain_fst_apply, New.prod_factorial_mapDomain_fst, New.prod_factorial_mul_coeff_copySubst, New.coeff_copySubst, New.norm_coeff_copySubst_le, New.CMLattice.leastValLE_of_copySubst, New.CMLattice.leastValLE_of_rescale, New.CMLattice.LeastValLE.exists_monomial, New.IsLowestTerm, New.IsLowestTerm.mul, New.IsLowestTerm.prod, New.IsLowestTerm.pow}

\begin{proof}
(a) With all $H_c=1$ and all $\alpha_c=0$, the product of the constant terms of the $H_c\Theta$ is $1$, of valuation $0$, since $\Theta(0)=\prod_j\theta(0)^{m_j}=1$. If $(H_c,\alpha_c)_{c<n}$ witnesses $\mathrm{val}_n(\nu)\le r$ and $(H'_c,\alpha'_c)_{c<n'}$ witnesses $\mathrm{val}_{n'}(\nu')\le r'$, the concatenated family of $n+n'$ copies has $\sum_c\alpha_c+\sum_c\alpha'_c=\nu+\nu'$ and product of valuations at most $r+r'$.

(b) \emph{One factor.} For a series $F$ and the substitution $z_x\mapsto\sum_kA_kz'_{x,k}$ of copies, the chain rule gives, for an exponent $\gamma$ in the copies with summed degree $\delta$ ($\delta_x=\sum_k\gamma_{x,k}$),
\[
  [z'^\gamma]F\Bigl(\sum_kA_kz'_k\Bigr)=A^\gamma\prod_x\frac{\delta_x!}{\prod_k\gamma_{x,k}!}\;[z^\delta]F ,
\]
with $A^\gamma=\prod_{x,k}A_k^{\gamma_{x,k}}$. The multinomial coefficients are integers and the $A_k$ are integral, so $\abs{[z'^\gamma]F(\sum_kA_kz'_k)}\le\abs{[z^\delta]F}$. \emph{The product.} The coefficient of $z'^\gamma$ in $\prod_c(H_c\Theta)(\sum_kA_{c,k}z'_k)$ is the sum, over the decompositions $\gamma=\sum_c\gamma_c$, of the products of the coefficients of $z'^{\gamma_c}$ in the factors. If it has valuation at most $r$, then by the ultrametric inequality some term has valuation at most $r$, and by the bound for one factor $\sum_cv([z^{\delta_c}](H_c\Theta))\le r$ for the summed degrees $\delta_c$ of the $\gamma_c$, with $\sum_c\delta_c=\nu$. This is $\mathrm{val}_n(\nu)\le r$. For $\prod_c(H_c\Theta)(\delta_cz)$ take one new copy $z'$ and $A_{c,0}=\delta_c$.

(c) Write $H_c=G_c(y(\mu z))$ with $G_c$ integral. As the $y(\mu_jz)$ have no constant term, a monomial of degree $\abs e$ in them has no terms of degree below $\abs e$, so only the monomials of degree at most $\abs{\alpha_c}$ contribute to $[z^{\alpha_c}](H_c\Theta)=\sum_eG_{c,e}[z^{\alpha_c}](y(\mu z)^e\Theta)$; by the ultrametric inequality one of these monomials, $y(\mu z)^e$ with $\abs e\le\abs{\alpha_c}\le\abs\nu$, has a coefficient at least as large. Replacing each $H_c$ by it does not increase the product of the valuations.
\end{proof}

\begin{proposition}[Six copies]\label{prop:six-copies}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are $\delta_0=1,\delta_1,\dots,\delta_5\in\Z_p$ with $\sum_c\delta_c^2=0$; for them
$\prod_c\Theta(\delta_cz)$ lies in $\OO[[y(\mu z)]]$, has constant term $1$ and is a unit of that
ring. If $\mu$ is integral and $\abs\varpi\le p^{-\rho_p}$, then $\prod_c\Theta(\delta_c\varpi z)$ is
integral with constant term $1$.
\item If some $\mu_{i_0}$ has unit coefficients, then $\mathrm{val}_6(\nu)\le\gamma_p\abs\nu-v(\nu!)$ for all
$\nu$, where $\nu!=\prod_x\nu_x!$.
\item If there are integral $a_{x,i}$ and a unit $s$ with $\sum_ia_{x,i}\mu_i=s\,z_x$ for all $x$, then
$\mathrm{val}_6(\nu)\le0$ for all $\nu$.
\end{enumerate}
\end{proposition}
\lean{New.padicInt_sum_four_squares, New.CMLattice.prod_rescale_theta_mem, New.CMLattice.scaledThetaProd, New.CMLattice.constantCoeff_scaledThetaProd, New.CMLattice.scaledThetaProd_eq_prod_subst, New.CMLattice.scaledThetaProd_mem, New.CMLattice.exists_scaledThetaProd_mul_eq_one, New.CMLattice.exists_scaledThetaProd_mem_mul_eq_one, New.CMLattice.leastValLE_of_unit_coefficients, New.CMLattice.leastValLE_zero_of_span, New.CMLattice.rescale_mem_range_seriesToCp_of_mem_multiSeriesRing, New.CMLattice.exists_prod_rescale_rescale_thetaProd_eq, New.CMLattice.exists_mul_eq_one_of_mem_multiSeriesRing}

\begin{proof}
(a) \emph{The scales.} The set of sums of four squares of $p$-adic integers is closed, being the image of the compact set $\Z_p^4$, and it contains the natural numbers by Lagrange's theorem, which are dense in $\Z_p$; so it is all of $\Z_p$, and $-1=\delta_1^2+\delta_2^2+\delta_3^2+\delta_4^2$. With $\delta_0=1$ and $\delta_5=0$, $\sum_c\delta_c^2=0$. \emph{The product in one variable.} Write $\theta=\exp(-g)$. For $\delta\in\Z_p$ the pair $(\delta,\delta^2)$ is a limit of pairs $(n,n^2)=(\alpha,\alpha\bar\alpha)$ with $\alpha=n\in\Z\subseteq\OO_K$, so $\exp(\delta^2g(z)-g(\delta z))\in\OO[[y]]$ by
\cref{thm:cm-background}\ref{it:cm-isogeny}. Hence
\[
  \prod_c\theta(\delta_cz)=\exp\Bigl(-\sum_cg(\delta_cz)\Bigr)=\prod_c\exp\bigl(\delta_c^2g(z)-g(\delta_cz)\bigr)\cdot\exp\Bigl(-\Bigl(\sum_c\delta_c^2\Bigr)g(z)\Bigr)
\]
lies in $\OO[[y]]$, the last factor being $1$; call it $u(z)$. Its constant term is $\prod_c\theta(0)=1$, so $u$ is a unit of $\OO[[y]]$: the inverse of $1+h$ with $h(0)=0$ is $\sum_k(-h)^k$, which converges in $\OO[[y]]$. \emph{Several forms.} Exchanging the products, $\prod_c\Theta(\delta_cz)=\prod_ju(\mu_jz)^{m_j}$, which lies in $\OO[[y(\mu z)]]$ with constant term $1$, and its inverse $\prod_ju^{-1}(\mu_jz)^{m_j}$ lies there too. For the last statement, an element of $\OO[[y(\mu z)]]$ with $\mu$ integral becomes integral after $z\mapsto\varpi z$ when $\abs\varpi\le p^{-\rho_p}$ (\cref{thm:cm-background}\ref{it:cm-formal}, applied to each $y(\mu_j\varpi z)=y(\varpi\mu_jz)$).

(b) Take $G\in\OO[[y]]$ with $v(G^{(\abs\nu)}(0))\le\gamma_p\abs\nu$ (\cref{prop:katz-limit}) and let $V$ be the inverse of $\prod_c\Theta(\delta_cz)$ in $\OO[[y(\mu z)]]$. Put $H_0=G(\mu_{i_0}z)V$ and $H_c=1$ for $c\ne0$; they lie in $\OO[[y(\mu z)]]$. Then
\[
  \prod_c(H_c\Theta)(\delta_cz)=G(\mu_{i_0}z)\,V(z)\prod_c\Theta(\delta_cz)=G(\mu_{i_0}z),
\]
using $\delta_0=1$. Its coefficient of $z^\nu$ is $\mu_{i_0}^\nu\,[w^{\abs\nu}]G\cdot\abs\nu!/\nu!=\mu_{i_0}^\nu G^{(\abs\nu)}(0)/\nu!$, by the multinomial expansion of $(\mu_{i_0}z)^{\abs\nu}$, and $\mu_{i_0}^\nu$ is a unit. Its valuation is at most $\gamma_p\abs\nu-v(\nu!)$, and \cref{lem:least-valuation-rules}(b) gives the claim.

(c) The series $G_x=\sum_ia_{x,i}y(\mu_iz)$ lies in $\OO[[y(\mu z)]]$, as the ring contains the integral constants. Since $y=z+O(z^2)$, its linear part is $\sum_ia_{x,i}\mu_iz=sz_x$, so $G_x$ has lowest term $sz_x$ for the total degree. Lowest terms multiply, and $\Theta$ has lowest term $1$; so $\prod_xG_x^{\nu_x}\Theta$ has lowest term $s^{\abs\nu}z^\nu$, and its coefficient of $z^\nu$ is the unit $s^{\abs\nu}$. This is $\mathrm{val}_1(\nu)\le0$, and \cref{lem:least-valuation-rules}(a) adds five copies in degree $0$.
\end{proof}

\subsection{Couplings}\label{ss:sharp-couplings}
Let $\Phi$ be a finite set with a partner rule $\mathrm{pr}$, one coordinate per place, $\Phi_0\subseteq
\Phi$ and $e\colon\Phi_0\to\N$. The family $(\Phi_0,e)$ is a \emph{coupling family} if every $e(\tau)$ is
odd and, for $\tau,\tau_1\in\Phi_0$ and odd $e'\le e(\tau)$, $\mathrm{pr}_{e'}\tau_1=\mathrm{pr}_{e(\tau)}\tau$
only if $\tau_1=\tau$ and $e'=e(\tau)$. For $j\colon\Phi_0\to\N$ let $\nu'$ be the degree of
$\prod_\tau z_\tau^{p^{e(\tau)}j(\tau)}$ and $\nu''$ that of $\prod_\tau z_{\tau^+}^{j(\tau)}$, where
$\tau^+=\mathrm{pr}_{e(\tau)}\tau$; thus $\abs{\nu''}=\abs j$ and $\nu'+\nu''$ is the degree of
$\prod_\tau(z_\tau^{p^{e(\tau)}}z_{\tau^+})^{j(\tau)}$.
\lean{New.IsCouplingFamily, New.powerDegree, New.partnerDegree, New.powerDegree_apply_of_mem, New.powerDegree_apply_of_notMem, New.partnerDegree_apply, New.degree_powerDegree, New.degree_partnerDegree}

\begin{lemma}\label{lem:kappa-derivatives}
Let $\kappa\in\Cp$ with $\abs\kappa>1$, and let $G=W\exp(\kappa\Xi)$ with $W$, $\Xi$ integral, $W$ a unit and
$\Xi(0)=0$. Then $\partial_xG=(\kappa\,\partial_x\Xi+B_x)G$ with $B_x$ integral, and for a finite family
of variables $t_i$, $i\in T$, and every integral $f$,
\[
  \Bigl(\prod_{i\in T}\partial_{t_i}\Bigr)(fG)=\kappa^{\#T}\,g\,G,
\]
with $g$ integral and $g\equiv f\prod_{i\in T}\partial_{t_i}\Xi\pmod{\mathfrak m}$.
\end{lemma}
\lean{New.exists_pderiv_mul_expSubst, New.exists_pderiv_mul_eq_smul, New.exists_jet_mul_prod_X}

\begin{proof}
\emph{One derivative.} By the chain rule for the exponential series,
\[
  \partial_x\bigl(W\exp(\kappa\Xi)\bigr)=(\kappa\,\partial_x\Xi+\partial_xW/W)\,W\exp(\kappa\Xi),
\]
and $B_x=\partial_xW/W$ is integral because $W$ is an integral unit. For integral $f$,
\[
  \partial_x(fG)=(\partial_xf+f\kappa\,\partial_x\Xi+fB_x)G=\kappa\bigl(f\,\partial_x\Xi+\kappa^{-1}(\partial_xf+fB_x)\bigr)G ,
\]
and as $\abs\kappa>1$, $\kappa^{-1}$ lies in $\mathfrak m$; so $\partial_x(fG)=\kappa g_1G$ with $g_1=f\,\partial_x\Xi+\kappa^{-1}(\partial_xf+fB_x)$ integral and $g_1\equiv f\,\partial_x\Xi$ modulo $\mathfrak m$.

\emph{Iteration.} Induct on $\#T$. If $(\prod_{i\in T'}\partial_{t_i})(fG)=\kappa^{\#T'}g'G$ with $g'$ integral and $g'\equiv f\prod_{i\in T'}\partial_{t_i}\Xi$, apply the first step to $g'G$ and a further variable $t_{i_1}$: $\partial_{t_{i_1}}(g'G)=\kappa g''G$ with $g''\equiv g'\partial_{t_{i_1}}\Xi\equiv f\prod_{i\in T'\cup\{i_1\}}\partial_{t_i}\Xi$.
\end{proof}

\begin{proposition}[Least valuations along couplings]\label{prop:couplings}
Let $p>2$ be inert, $\mu$ integral, and let $\Theta$ have the normal form $(I_p^\circ,\mathrm{pr},\varpi,\lambda)$
with $\abs\varpi=p^{-\rho_p}$ and $\lambda_{e0}$ a unit for odd $e$. For a coupling family $(\Phi_0,e)$ and
$j$ as above, with $\nu=\nu'+\nu''$,
\[
  \mathrm{val}_6(\nu)\le-\abs j,\qquad v(\nu'!\,\nu''!)+\mathrm{val}_6(\nu)\le\gamma_p\abs\nu-\abs j .
\]
\end{proposition}
\lean{New.IsCouplingFamily.isLowestTerm_pderiv_couplingSum, New.isLowestTerm_zero_one, New.IsCouplingFamily.norm_coeff_powerDegree, New.couplingSubst, New.norm_couplingSubst_le_one, New.pderiv_prod_copySubst_couplingSubst, New.coeff_prod_copySubst_rescale, New.monomial_mul_prod_X_partner, New.exists_jet_prod_copySubst_couplingSubst, New.pairExponent, New.mapDomain_fst_pairExponent, New.prod_factorial_pairExponent, New.IsCouplingFamily.norm_coeff_pairExponent, New.CMLattice.varpiValuation_mul_add_one_of_inert, New.CMLattice.norm_pow_div_of_inert, New.CMLattice.one_lt_norm_pow_div_of_inert, New.CMLattice.isUnit_of_rescale_thetaProd_eq, New.CMLattice.leastValLE_partnerDegree_of_isCouplingFamily, New.CMLattice.leastValLE_six_of_isCouplingFamily}

\begin{proof}
\emph{Setting.} Let $F(z)=\Theta(\varpi z)=W\exp(\kappa\Xi)$ with $\kappa=c_\varpi=\varpi^{p+1}/p$ and $\Xi=\Xi_{I_p^\circ,\lambda}$. For inert $p$, $\rho_p=1/(p^2-1)$, so $v(\kappa)=(p+1)\rho_p-1=1/(p-1)-1<0$ as $p>2$, and $\abs\kappa>1$. The series $W$ is a unit because its constant term is $\Theta(0)=1$. Take $\delta_c$ as in \cref{prop:six-copies}(a); then $U=\prod_cF(\delta_cz)$ is integral with constant term $1$.

\emph{The product of copies.} In two copies $z'$, $z''$ of the variables put
\[
  G(z',z'')=F(z'+z'')\prod_{c\ne0}F(\delta_cz'),
\]
the substitution $z_0=z'+z''$, $z_c=\delta_cz'$ ($c\ne0$) into six copies; as $\delta_0=1$, $G(z',0)=U(z')$. Only the first factor involves $z''$, so $\partial_{z''_x}G=(\kappa\,\partial_x\Xi+B_x)(z'+z'')\,G$ with $B_x$ integral.

\emph{Step 1: the derivatives in $z''$.} Differentiate $G$ $j(\tau)$ times in $z''_{\tau^+}$ for each $\tau\in\Phi_0$; by \cref{lem:kappa-derivatives} the result is $\kappa^{\abs j}gG$ with $g$ integral and $g\equiv\prod_\tau(\partial_{\tau^+}\Xi)^{j(\tau)}(z'+z'')$ modulo $\mathfrak m$.

\emph{Step 2: $z''=0$.} At $z''=0$ the result is $\kappa^{\abs j}g(z',0)U(z')$ with $g(z',0)\equiv\prod_\tau(\partial_{\tau^+}\Xi)^{j(\tau)}(z')$.

\emph{Step 3: the lowest term.} By \cref{lem:derivative-coupling-sum} ($0\notin I_p^\circ$), modulo $\mathfrak m$ the derivative $\partial_{\tau^+}\Xi$ consists of the monomials $\lambda_{a0}z_{\tau_1}^{p^a}$ with $a\in I_p^\circ$ and $\mathrm{pr}_a\tau_1=\tau^+$. Put $z_{\tau_1}=0$ for $\tau_1\notin\Phi_0$. A remaining monomial of degree at most $p^{e(\tau)}$ has $\tau_1\in\Phi_0$ and odd $a\le e(\tau)$ with $\mathrm{pr}_a\tau_1=\tau^+$, so $\tau_1=\tau$ and $a=e(\tau)$ by the coupling condition. Hence, in total degrees up to $p^{e(\tau)}$, $\partial_{\tau^+}\Xi$ agrees with $\lambda_{e(\tau)0}z_\tau^{p^{e(\tau)}}$ modulo $\mathfrak m$, and its lowest term is this monomial. Lowest terms multiply, and $U$ has lowest term $1$; so the coefficient of $z'^{\nu'}$ in $g(z',0)U(z')$, after the substitution $z_{\tau_1}=0$ (which does not change the coefficient of a monomial in the variables of $\Phi_0$), is $\prod_\tau\lambda_{e(\tau)0}^{j(\tau)}$ modulo $\mathfrak m$, a unit.

\emph{Step 4: coefficients.} The derivative $\prod_\tau\partial_{z''_{\tau^+}}^{j(\tau)}$ at $z''=0$ turns the coefficient of $z'^{\nu'}z''^{\nu''}$ into $\nu''!$ times it. Hence $\abs{[z'^{\nu'}z''^{\nu''}]G}=\abs\kappa^{\abs j}/\abs{\nu''!}$. Since $G(z',z'')=\tilde G(\varpi z',\varpi z'')$ for $\tilde G=\Theta(z'+z'')\prod_{c\ne0}\Theta(\delta_cz')$, the coefficient of $z'^{\nu'}z''^{\nu''}$ in $\tilde G$ is $\varpi^{-\abs\nu}$ times that in $G$, so its valuation $V$ satisfies $V+v(\nu''!)=\abs jv(\kappa)-\rho_p\abs\nu=\abs j(\frac1{p-1}-1)-\rho_p\abs\nu$. The substitution has integral coefficients, so \cref{lem:least-valuation-rules}(b) gives
\[
  v(\nu''!)+\mathrm{val}_6(\nu)\le\abs j\Bigl(\frac1{p-1}-1\Bigr)-\rho_p\abs\nu .
\]

\emph{Conclusion.} As $\abs\nu=\sum_\tau j(\tau)(p^{e(\tau)}+1)\ge\abs j(p+1)$ and $\rho_p(p+1)=1/(p-1)$, the right side is at most $-\abs j$, and $v(\nu''!)\ge0$ gives $\mathrm{val}_6(\nu)\le-\abs j$. For the second bound add $v(\nu'!)\le\abs{\nu'}/(p-1)=(\abs\nu-\abs j)/(p-1)$ (Legendre): the sum is at most $\abs\nu/(p-1)-\abs j-\rho_p\abs\nu=\gamma_p\abs\nu-\abs j$.
\end{proof}

\subsection{Near pairs and losses}\label{ss:near-pairs}
From now on we fix data as in \cref{def:data}, and $l_0=l_0(s)$. A \emph{near pair} at a prime $p$ is a
pair $(\tau,e)$ with $e\in I_p$, $2e<l_0$, and both $\tau$ and $\mathrm{pr}_e\tau$ $b$-places. Let
$n_\sharp=\lceil6b/k\rceil$ and, for $l\in\N$, let $B(l)=(l^-+1)\cdots(l^-+n_\sharp)$ with
$l^-=(l-n_\sharp)_+$, the \emph{loss product}. Finally, for $\tau\in\Phi$ let
$R_\tau=\sum_{e\in I_p}\min\bigl(\kappa(\tau)/p^e,\kappa(\mathrm{pr}_e\tau)\bigr)$.
\lean{New.Data.IsNearPair, New.Data.lossFactorCount, New.Data.lossProduct, New.Data.lossProduct_ne_zero, New.Data.partnerMinTerm, New.Data.partnerMinSum, New.Data.partnerMinTerm_nonneg, New.Data.partnerMinSum_nonneg, New.Data.partnerMinTerm_le_div}

\begin{lemma}\label{lem:near-pairs}
Let $p\le k$ be non-split.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $0<i<j<l_0$ the places $\sigma$, $(-p)^i\sigma$, $(-p)^j\sigma$ are not all $b$-places.
\item Near pairs exist only for inert $p$, with odd exponent; $\mathrm{pr}_e\tau=(-p)^e\tau$ for them.
\item Two near pairs with the same start, or with the same end, coincide; and the end of a near pair is
not the start of a near pair.
\end{enumerate}
\end{lemma}
\lean{New.Data.ne_d_of_placeClass_eq, New.Data.notMem_bPlaces_of_two_partners, New.Data.IsNearPair.ne_d, New.Data.IsNearPair.inert_and_odd, New.Data.IsNearPair.inert, New.Data.IsNearPair.odd, New.Data.IsNearPair.pos, New.Data.IsNearPair.partner_eq, New.Data.IsNearPair.pow_mul_mem, New.Data.IsNearPair.exponent_unique, New.Data.IsNearPair.eq_and_eq_of_partner_eq, New.Data.IsNearPair.end_ne_start}

\begin{proof}
(a) The places form the group $(\Z/q_1)^\times$, and $(-p)^i\sigma/\sigma$ is the class of $(-p)^i=\epsilon\,p^i$ with $\epsilon=(-1)^i$. If $\sigma$, $(-p)^i\sigma$, $(-p)^j\sigma$ were all $b$-places, then with $\tau=(-p)^i\sigma$, $\rho=(-p)^j\sigma$ we would have $\tau/\sigma\equiv\pm p^i$ and $\rho/\sigma\equiv\pm p^j$ modulo $q_1$, hence modulo its divisor $q_1^{(p)}$, with $0<i<j<l_0$ and the prime $p\le k\le kt$; this is excluded by the sparseness of $\Phib$ for the primes up to $kt$ (\cref{def:sparse}, (D3)).

(b) All $b$-places have class $-1$ modulo $q_0$. For $p=d$ the place $\mathrm{pr}_e\tau=-d^e\tau$ has the class of $\tau$ times $-d^e$, and $-d^e\not\equiv1$ modulo $q_0$: as $d$ is odd and $q_0$ divides $2(d+1)$ but not $d+1$, $d^2\equiv1$ modulo $q_0$, so the powers of $d$ are $1$ and $d$, and neither is $\equiv-1$ (for $1$ because $q_0>2$, for $d$ because $q_0\nmid d+1$); so $\tau$ and $-d^e\tau$ do not have the same class, and there is no near pair for $p=d$. For split $p$, $I_p$ is empty. Hence a near pair needs $p$ inert, and then $I_p$ consists of the odd $e$, for which $-p^e=(-p)^e$.

(c) \emph{Same start.} If $(\tau,e)$ and $(\tau,e')$ are near pairs with $e<e'$, then $\tau$, $(-p)^e\tau$ and $(-p)^{e'}\tau$ are $b$-places with $0<e<e'<l_0$, against (a). \emph{Same end.} If $(\tau,e)$ and $(\tau',e')$ have the same end and $e<e'$, then $(-p)^e\tau=(-p)^{e'}\tau'$, so $\tau=(-p)^{e'-e}\tau'$; the $b$-places $\tau'$, $(-p)^{e'-e}\tau'$ and $(-p)^{e'}\tau'$ contradict (a), as $0<e'-e<e'<l_0$. If $e=e'$, then $\tau=\tau'$. \emph{End and start.} If $(-p)^e\tau=\tau'$ with $(\tau',e')$ a near pair, then $\tau$, $(-p)^e\tau$ and $(-p)^{e+e'}\tau$ are $b$-places with $0<e<e+e'<l_0$, as $2e,2e'<l_0$; this is excluded.
\end{proof}

\begin{lemma}[Losses]\label{lem:losses}
Let $v=v_p$ on $\N$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $v(n_\sharp!)\le v(B(l))$ and $v(l!)\le v((l^-)!)+v(B(l))$; $n_\sharp\ge x^{42}$.
\item For $p\ge3$ and $n\le2b$, $n/(p-1)-(\log b+2)\le v(n!)\le n/(p-1)$; hence a multinomial coefficient
with $n_1+n_2+n_3\le2b$ has valuation at most $3(\log b+2)$.
\item $\gamma_p\sum_\tau\kappa(\tau)-S_p=v(\pi_p)\sum_\tau R_\tau$.
\item If near pairs at $\tau$ occur only for one exponent $e_0$, and $\kappa(\tau)/p^{e_0}\le c+1$ when one
occurs, then $R_\tau\le c+1+l_0a/x_1+2b/(kp)$.
\item For $p\le k$: $3(\log b+2)+x^{42}+1+l_0a/x_1+2b/(kp)\le v(B(l))$.
\end{enumerate}
\end{lemma}
\lean{New.padicValNat_mono_of_dvd, New.padicValNat_factorial_eq_div_add, New.div_sub_one_le_padicValNat_factorial, New.Data.padicValNat_factorial_lossFactorCount_le, New.Data.padicValNat_factorial_le_add_lossProduct, New.Data.x_pow_le_lossFactorCount, New.Data.padicValNat_factorial_mem_Icc_of_le, New.Data.padicValNat_factorial_add_add_le, New.Data.lossFactorCount_div_sub_one_le, New.Data.mul_sum_weight_sub_localPrimeSumTotal, New.Data.weight_of_notMem, New.Data.weight_of_mem, New.Data.b_le_weight, New.Data.partnerMinTerm_add_le, New.Data.summable_partnerMinTerm, New.Data.tsum_partnerMinTerm_add_le, New.Data.partnerMinTerm_le_of_not_isNearPair, New.Data.partnerMinSum_le, New.Data.error_le_padicValNat_lossProduct}

\begin{proof}
(a) A product of $n_\sharp$ consecutive integers is divisible by $n_\sharp!$, so $v(n_\sharp!)\le v(B(l))$. For the second claim, $l\le l^-+n_\sharp$, so $l!$ divides $(l^-+n_\sharp)!=(l^-)!\,B(l)$. Finally $n_\sharp\ge6b/k\ge x^{42}$, since $k\le3x^5$ and $b\ge x$ to a large power.

(b) By Legendre's formula $v(n!)=(n-s_p(n))/(p-1)$ with $s_p(n)$ the sum of the base-$p$ digits of $n$. This gives $v(n!)\le n/(p-1)$. As $n$ has at most $\log_pn+1$ digits, each at most $p-1$, $s_p(n)\le(p-1)(\log_pn+1)$, so $v(n!)\ge n/(p-1)-\log_pn-1\ge n/(p-1)-(\log b+2)$ for $n\le2b$ and $p\ge3$ (then $\log_pn\le\log(2b)\le\log b+1$). For a multinomial coefficient with $n=n_1+n_2+n_3\le2b$, $v(n!/(n_1!n_2!n_3!))\le n/(p-1)-\sum_i(n_i/(p-1)-(\log b+2))=3(\log b+2)$.

(c) At each place, $\gamma_p\kappa(\tau)=v(\pi_p)\sum_{e\in I_p}\kappa(\tau)/p^e$ by \cref{lem:prime-notation}(a), and $s_p(\kappa(\tau),\tau)=v(\pi_p)\sum_{e\in I_p}(\kappa(\tau)/p^e-\kappa(\tau'))_+$ with $\tau'=\mathrm{pr}_e\tau$. Since $y-(y-z)_+=\min(y,z)$ for real $y$, $z$, the difference is $v(\pi_p)R_\tau$; sum over $\tau$. All series converge absolutely, the terms being at most $b/p^e$.

(d) Split $R_\tau$ by the exponent. \emph{The near pair}, if it occurs (with $e=e_0$): its term is at most $\kappa(\tau)/p^{e_0}\le c+1$. \emph{Other terms with $2e<l_0$}: if $(\tau,e)$ is not a near pair, then $\tau$ or $\mathrm{pr}_e\tau$ is not a $b$-place and has weight $a/x_1$, so $\min(\kappa(\tau)/p^e,\kappa(\mathrm{pr}_e\tau))\le a/x_1$; there are fewer than $l_0$ such $e$. \emph{Terms with $2e\ge l_0$}: the term with exponent $e+n$ is at most $\kappa(\tau)/p^{e+n}\le b/(p^n2^e)$, so the terms with $e\ge n=\lceil l_0/2\rceil$ add up to at most $2b/p^n$. Since $p^{n-1}\ge2^{l_0/2-1}\ge2^{13s}=m^{286}\ge k$, this is at most $2b/(kp)$.

(e) By (a), $v(B(l))\ge v(n_\sharp!)\ge n_\sharp/p-1\ge6b/(kp)-1$, the first term of Legendre's formula. On the left, $3(\log b+2)+x^{42}+1\le a/x_1$ and $l_0a/x_1\le81\cdot32\log x\cdot b/x^{999}$, both at most $b/(2kp)$ because $kp\le k^2\le9x^{10}$; so the left side is at most $3b/(kp)\le6b/(kp)-1$.
\end{proof}

\subsection{Twelve copies}\label{ss:twelve-copies}
Let $w$ be a tight frame of length $M$ with multiplicities $c_i$ (\cref{thm:frames-data}(b)), and let
$\mu_i=\varrho_0\,w_i^\dagger$ be its linear forms, read in $\Cp$; with $\pi_M$ the conjugate of $\bar\pi_M$,
the vectors $u_i=w_i/\bar\pi_M$ form a resolution of the identity with multiplicities $c_i$, and
$\mu_i=\mathfrak s\,u_i^\dagger$ with $\mathfrak s=\varrho_0\pi_M$. A degree $l$ (one variable per place) is
\emph{near the weights} if $\kappa(\tau)\le l_\tau\le\kappa(\tau)+x^{42}$ for all $\tau$; then $l_\tau\le2b$.
All least valuations below refer to $\Theta=\Theta_{\mu,c}$ for the CM curve $\mathcal E_0$.
\lean{New.Parameters.resolutionForms, New.Data.resolutionVectors, New.Data.taylorScale, New.Data.piMBar_mul_conj, New.Data.coe_piMBar_ne_zero, New.Data.norm_conj_piMBar_mul_jetScale_sq, New.Data.phi_resolutionVectors, New.Data.isResolution_resolutionVectors, New.Data.resolutionForms_eq_smul, New.Data.IsNearWeights, New.Data.le_two_mul_b, New.CMLattice.thetaProd_smul, New.Data.norm_resolutionForms_le_one}

\begin{lemma}\label{lem:frame-at-nonsplit}
Let $p$ be non-split. Then $p\nmid q_1M$, the $u_i$ are integral above $p$, and $\mathfrak s$ is a unit at
$p$. If $p$ is inert, $\mathrm{val}_6(\nu)\le0$ for all $\nu$, and $\Theta$ has the normal form
$(I_p^\circ,\mathrm{pr},\varpi,\lambda)$ with $\abs\varpi=p^{-\rho_p}$ and the $\lambda_{e0}$ units. The
coefficients of the $\mu_i$ are integral at every prime. Moreover $\abs{\pi_M\mathsf a}^2=M/\Omega$.
\end{lemma}
\lean{New.isIntegralAbove_of_isIntegral_mul, New.Data.not_dvd_q₁_mul_M, New.Data.isIntegralAbove_resolutionVectors, New.Data.norm_taylorScale_eq_one_of_not_dvd, New.Data.norm_taylorScale, New.Data.leastValLE_six_zero_of_inert, New.Data.exists_hasNormalForm_resolutionForms}

\begin{proof}
\emph{Coprimality.} Non-split primes do not divide $q_1$ (\cref{lem:split-primes}), and they differ from $p_0$, $p_1$, which are $\equiv1$ modulo $q_1d$ and therefore split (\cref{prop:split-one}); so $p\nmid q_1M$. \emph{The vectors.} $q_1Mu_i=(q_1w_i)\pi_M$, and $q_1w_i\in\OO_E$ because $q_1\mathfrak a_0\subseteq\OO_E$ (\cref{lem:a0}(a)); as $q_1M$ is prime to $p$, $u_i$ is integral at every place above $p$. \emph{The scale.} $\pi_M$ and $\bar\pi_M$ are integers with product $M$, a unit at $p$, so both are units above $p$; and $\abs{\varrho_0}=1$ at $p\nmid q_1$ (\cref{prop:jet-scale}(b)). Hence $\mathfrak s=\varrho_0\pi_M$ is a unit.

\emph{Inert $p$: all degrees.} The resolution identity reads $z_\tau=\sum_ic_i\Phi_\tau(u_i)\,u_i^\dagger z$, so $\sum_ic_i\Phi_\tau(u_i)\,\mu_iz=\mathfrak s\,z_\tau$ with the integral coefficients $c_i\Phi_\tau(u_i)$ and the unit $\mathfrak s$; \cref{prop:six-copies}(c) gives $\mathrm{val}_6(\nu)\le0$. \emph{Normal form.} By \cref{thm:normal-form-theta}, $\Theta_{u^\dagger,c}$ has the normal form $(I_p^\circ,\mathrm{pr},\varpi,\lambda)$ with $\abs\varpi=p^{-\rho_p}$ and the $\lambda_{e0}$ units; $\Theta=\Theta_{\mu,c}$ is $\Theta_{u^\dagger,c}(\mathfrak sz)$, and by \cref{prop:normal-form-rules}\ref{it:nf-scale} it has the normal form with $\lambda'_{ej}=\mathfrak s^{(p^e+1)p^j}\lambda_{ej}$, again units for $j=0$. \emph{Integrality.} The coefficients of $\mu_i=\varrho_0w_i^\dagger$ are integral by \cref{prop:jet-scale}(c), since $w_i\in\mathfrak a_0$. \emph{The scale.} $\abs{\pi_M\mathsf a}^2=\abs{\pi_M}^2\abs{\mathsf a}^2=M\,\Omega^{-1}$ by \cref{prop:jet-scale}(a).
\end{proof}

\begin{theorem}[Twelve copies]\label{thm:twelve-copies}
Let some $\mu_{i_0}$ have unit coefficients at $p$ and let $l$ be near the weights. Then
\[
  v(l!)+\mathrm{val}_{12}(l)\le S_p+2\sum_\tau v(B(l_\tau)).
\]
\end{theorem}
\lean{New.Data.leastValLE_twelve_of_split, New.Data.div_le_lossFactorCount, New.Data.posPart_le_localPrimeSum, New.Data.padicValNat_factorial_sub_min_le, New.Data.leastValLE_twelve_of_lt, New.chiK_eq_neg_one_of_ne, New.Data.sum_padicValNat_factorial_le_add, New.Data.gammaPrime_mul_degree_sub_le_localPrimeSumTotal_add, New.Data.isCouplingFamily_of_isNearPair, New.Data.powerDegree_add_partnerDegree_le_of_isNearPair, New.Data.partner_bijective, New.Data.powerDegree_add_partnerDegree_le_of_k_lt, New.Data.leastValLE_six_of_isNearPair, New.Data.leastValLE_twelve_localPrimeSumTotal_of_le, New.Data.leastValLE_twelve}

\begin{proof}
Write $l!=\prod_\tau l_\tau!$ and $\abs l=\sum_\tau l_\tau$. Every $l_\tau$ lies in $[\kappa(\tau),\kappa(\tau)+x^{42}]$ and is at most $2b$. Every non-split $p$ is $d$ or inert, and $d\le k$; so the following three cases cover all primes.

\emph{Split $p$.} Then $I_p=\emptyset$, $S_p=0$ and $\gamma_p=0$. \Cref{prop:six-copies}(b) gives $\mathrm{val}_6(l)\le-v(l!)$, and six more copies in degree $0$ (\cref{lem:least-valuation-rules}(a)) give $v(l!)+\mathrm{val}_{12}(l)\le0$.

\emph{Inert $p>k$.} \emph{The coupling family.} Take $\Phi_0=\Phi$ and $e\equiv1$. The map $\tau\mapsto-p\tau$ is a bijection of $\Phi$, so a partner $t=-p\tau$ has the unique preimage $\tau$, and the only odd $e'\le1$ is $1$: this is a coupling family. Put
\[
  i(\tau)=\Bigl\lfloor\frac{(l_\tau-n_\sharp)_+}p\Bigr\rfloor,\qquad j(\tau)=\min\bigl(i(\tau),l_{-p\tau}\bigr).
\]
As $l_\tau\le2b$ and $p>k$, $i(\tau)\le2b/k\le n_\sharp$. \emph{Degrees.} At a place $t=-p\tau$ the degree of $\nu'$ is $pj(t)\le pi(t)\le(l_t-n_\sharp)_+$ and that of $\nu''$ is $j(\tau)\le\min(n_\sharp,l_t)$; since $(l_t-n_\sharp)_++\min(n_\sharp,l_t)=l_t$, we have $\nu'+\nu''\le l$. Write $l=\nu'+\nu''+\eta$. \emph{Least valuation.} By \cref{prop:couplings}, $\mathrm{val}_6(\nu'+\nu'')\le-\abs j$, and $\mathrm{val}_6(\eta)\le0$ by \cref{lem:frame-at-nonsplit}; so $\mathrm{val}_{12}(l)\le-\abs j$ by \cref{lem:least-valuation-rules}(a). \emph{One place.} Let $l^-=(l_\tau-n_\sharp)_+$, so $i=i(\tau)=\lfloor l^-/p\rfloor$. By \cref{lem:losses}(a) and Legendre's recursion $v(m!)=\lfloor m/p\rfloor+v(\lfloor m/p\rfloor!)$,
\[
  v(l_\tau!)\le v((l^-)!)+v(B(l_\tau))=i+v(i!)+v(B(l_\tau))\le i+2v(B(l_\tau)),
\]
as $i\le n_\sharp$ gives $v(i!)\le v(n_\sharp!)\le v(B(l_\tau))$. Moreover $i\le\kappa(\tau)/p$, because $l_\tau-n_\sharp\le\kappa(\tau)+x^{42}-n_\sharp\le\kappa(\tau)$, and $l_{-p\tau}\ge\kappa(-p\tau)$; hence $i-j(\tau)=(i-l_{-p\tau})_+\le(\kappa(\tau)/p-\kappa(-p\tau))_+$, the term $e=1$ of $s_p(\kappa(\tau),\tau)$, which is at most $s_p(\kappa(\tau),\tau)$ as all terms are nonnegative and $v(\pi_p)=1$. Hence $v(l_\tau!)-j(\tau)\le s_p(\kappa(\tau),\tau)+2v(B(l_\tau))$, and summing over $\tau$, $v(l!)-\abs j\le S_p+2\sum_\tau v(B(l_\tau))$.

\emph{Non-split $p\le k$} (so $p\ge13$). \emph{The coupling family.} Let $\Phi_0$ be the set of starts of near pairs and $e(\tau)$ their exponent, unique by \cref{lem:near-pairs}(c), and odd by (b). If $\tau_1\in\Phi_0$ and odd $e'\le e(\tau)$ satisfy $\mathrm{pr}_{e'}\tau_1=\mathrm{pr}_{e(\tau)}\tau$, then $(\tau_1,e')$ is a near pair (its exponent is odd and at most $e(\tau)<l_0/2$, its start is a $b$-place, and its end is the end of $(\tau,e(\tau))$), with the same end; by \cref{lem:near-pairs}(c), $\tau_1=\tau$ and $e'=e(\tau)$. Hence $(\Phi_0,e)$ is a coupling family. Put $j(\tau)=\lfloor l_\tau/p^{e(\tau)}\rfloor$. \emph{Degrees.} At a start $\tau$ the degree of $\nu'$ is $p^{e(\tau)}j(\tau)\le l_\tau$, and that of $\nu''$ is $0$, since no end is a start. At an end $t$ of $(\tau,e(\tau))$, the degree of $\nu''$ is $j(\tau)\le2b/p\le b=\kappa(t)\le l_t$ ($t$ is a $b$-place), and that of $\nu'$ is $0$. Hence $\nu'+\nu''\le l$; write $l=\nu'+\nu''+\eta$. \emph{Least valuation.} By \cref{prop:couplings} and \cref{prop:six-copies}(b) for $\eta$,
\[
  \mathrm{val}_{12}(l)\le\gamma_p\abs l-\abs j-v(\nu'!)-v(\nu''!)-v(\eta!) .
\]
\emph{Factorials.} At each place $l_\tau=\nu'_\tau+\nu''_\tau+\eta_\tau\le2b$, so by \cref{lem:losses}(b) $v(l!)\le v(\nu'!)+v(\nu''!)+v(\eta!)+3f(\log b+2)$, and $v(l!)+\mathrm{val}_{12}(l)\le\gamma_p\abs l-\abs j+3f(\log b+2)$. \emph{Comparison with $S_p$.} As $\gamma_p\le1$, $\gamma_p\abs l\le\gamma_p\sum_\tau\kappa(\tau)+fx^{42}$, and by \cref{lem:losses}(c), $\gamma_p\sum_\tau\kappa(\tau)=S_p+v(\pi_p)\sum_\tau R_\tau$. Apply \cref{lem:losses}(d) at each $\tau$ with $c=j(\tau)$ for a start (where $\kappa(\tau)/p^{e(\tau)}\le l_\tau/p^{e(\tau)}<j(\tau)+1$) and $c=0$ at the other places (where no near pair starts): $R_\tau\le j(\tau)+1+l_0a/x_1+2b/(kp)$, with $j(\tau)=0$ off $\Phi_0$. As $v(\pi_p)\le1$,
\begin{align*}
  \gamma_p\abs l-\abs j+3f(\log b+2)&\le S_p+\sum_\tau\Bigl(3(\log b+2)+x^{42}+1+\frac{l_0a}{x_1}+\frac{2b}{kp}\Bigr)\\
  &\le S_p+\sum_\tau v(B(l_\tau))
\end{align*}
by \cref{lem:losses}(e), which is at most the claim.
\end{proof}

\subsection{Sharpness}\label{ss:bound-attained}
Let $V_{12}=\Hom(V_1,V_{12})$ be the standard space of $12\times1$ matrices over $E$, with variables
$z_{\tau,b}$ ($b<12$) at the place $\tau$, and let $\mathcal T(F)=J_{\pi_M\mathsf a}(F)$ for
$F\in\mathcal S(V_{12})$. For the modulus $\mathfrak m=(\pi_M)$ and a class $y_0$ of $12\times1$ matrices over
$\OO_E/\mathfrak m$, the \emph{indicator datum} $\mathbf 1_{y_0}$ is the vector whose component at infinity is
the Gaussian, whose component at the places dividing $\mathfrak m$ is the indicator of $y_0$, and which agrees
with the vacuum at the other finite places.
\lean{New.copyEmbedding, New.copyEmbedding_apply, New.copyExponent, New.copyExponent_apply, New.coeff_prod_rename_copyEmbedding, New.Data.map_subst_linearSeries_copy, New.Data.norm_natCast_prod_eq_rpow_neg_sum, New.Data.twelveSpace, New.Data.twelveTaylor, New.Data.indicatorDatum}

\begin{proposition}[Reduction to the curve]\label{prop:reduction-curve}
Let $c_i\ge3\abs l$ for all $i$, and $\mathrm{val}_{12}(l)\le r$ at $p$. Then for some class $y_0$ some
coefficient of degree $l$ of $c_{\mathrm{vac}}^{12}\,\mathcal T(\mathbf 1_{y_0})$ has valuation at most
$r+v(M^{12f}c^\circ)$, where $c^\circ$ is a value of $\theta^\circ$ at a point $\mathrm{fin}(y)$.
\end{proposition}
\lean{New.Data.exists_integral_isThetaFunction_twelveTaylor_eq, New.Data.exists_norm_le_norm_indicatorDatum, New.Data.exists_le_norm_coeff_indicatorDatum}

\begin{proof}
\emph{Twelve series.} By \cref{lem:least-valuation-rules}(c) there are twelve series of the form $H_b\Theta$ with $H_b=\prod_iy(\mu_iz)^{e_{b,i}}$, $\abs{e_b}\le\abs l$, and exponents $\alpha_b$ with $\sum_b\alpha_b=l$, such that $\sum_bv([z^{\alpha_b}](H_b\Theta))\le r$. \emph{Monomial sections.} For each $b$ and $i$, $y^{e_{b,i}}\theta^{c_i}=(y\theta^3)^{e_{b,i}}\theta^{c_i-3e_{b,i}}$ away from the poles of $y$, a monomial section of degree $c_i$ since $3e_{b,i}\le3\abs l\le c_i$ (\cref{thm:cm-background}\ref{it:cm-sections}). \emph{A vector.} By \cref{thm:resolution-product}, for the frame $w$, $\delta=\pi_M$ and the scale $\mathsf a\pi_M$, applied in each of the twelve coordinates, there is $F\in\mathcal S(V_{12})$ whose rescaled Taylor series $\iota_p\mathcal T(F)$ is the product over the twelve copies $b$ of the series $H_b\Theta$ in the variables of copy $b$, whose values at the points $\mathrm{fin}(x)$ are integral at $\iota_p$, and whose theta function is a theta function for $\pi_M\mathfrak a_0^{12}$. The coefficient of $\mathcal T(F)$ at the exponent $\gamma$ with parts $\alpha_b$ in the copies is $\prod_b[z^{\alpha_b}](H_b\Theta)$, of valuation at most $r$; its total degree at $\tau$ is $l_\tau$.

\emph{Fourier inversion.} By (W6) with $\delta=\pi_M$, $N=M$, $M^{12f}F=\sum_ic_i\varrho(\mathrm{fin}(u_i))\mathrm{vac}$, a finite sum with $\bar\pi_Mu_i\in\mathfrak a_0^{12}$ (one translate class for each of the $M^{12f}$ residues), and the values of the $c_i\varrho(\mathrm{fin}(u_i))\mathrm{vac}$ are integral at $\iota_p$ with those of $F$. Each translate $\varrho(\mathrm{fin}(u_i))\mathrm{vac}$ is a sum of indicator data $\mathbf1_{y_0}$ times roots of unity: at the places dividing $\mathfrak m$ the vacuum translated by $u_i$ is a combination of the indicators of the classes modulo $\mathfrak m$ that its translates cover, with coefficients of modulus one, and at the other places it is the vacuum. \emph{The linear form.} Apply the linear form $L$ that takes the coefficient at $\gamma$ of $\mathcal T$. Evaluating at a point $\mathrm{fin}(y)$ where the vacuum does not vanish, $c_i\,\mathrm{vac}(\mathrm{fin}(y))$ is a value of $c_i\varrho(\mathrm{fin}(u_i))\mathrm{vac}$ up to a root of unity, hence integral; by the ultrametric inequality some $i$ and some class $y_0$ satisfy
\[
  \abs{M^{12f}\,L(F)\;\mathrm{vac}(\mathrm{fin}(y))}\le\abs{L(\mathbf1_{y_0})}.
\]
Multiplying by $c_{\mathrm{vac}}^{12}$ turns $\mathrm{vac}(\mathrm{fin}(y))$ into the value $c^\circ$ of $\theta^\circ$, and gives $v(c_{\mathrm{vac}}^{12}L(\mathbf1_{y_0}))\le r+v(M^{12f}c^\circ)$.
\end{proof}

\begin{theorem}[The divisibility is attained]\label{thm:sharpness}
Let $l\colon\Phi\to\N$ with $\kappa(\tau)\le l_\tau\le\kappa(\tau)+x^{42}$. There is $t\in\C^\times$ with
$\abs{\sigma(t)}\le\exp(fmb/k)$ for every automorphism $\sigma$ of $\C$ such that, for every prime $p$ and
$p$-adic place, some exponent $\gamma$ with $\sum_b\gamma_{\tau,b}=l_\tau$ and some class $y_0$ modulo
$(\pi_M)$ satisfy
\[
  v\Bigl(\frac{c_{\mathrm{vac}}^{12}}t\prod_\tau l_\tau!\;[z^\gamma]\mathcal T(\mathbf 1_{y_0})\Bigr)\le S_p .
\]
\end{theorem}
\lean{New.Data.norm_map_mul_intVacuum_le, New.Data.exists_rpow_neg_localPrimeSumTotal_le_norm_coeff}

\begin{proof}
\emph{The number $t$.} Let $c^\circ\ne0$ be a value of $\theta^\circ$ at a point $\mathrm{fin}(y)$ (\cref{prop:integral-vacuum}(c)), and put
\[
  t=M^{12f}\,c^\circ\prod_\tau B(l_\tau)^2 ,
\]
which is not zero as no $B(l_\tau)$ vanishes. \emph{The frame.} Take the tight frame of \cref{thm:frames-data}(b): its multiplicities are at least $6fb\ge3\abs l$, because $\abs l\le2fb$, and at every prime some member has a unit linear form, so some $\mu_{i_0}=\varrho_0w_{i_0}^\dagger$ has unit coefficients at $p$. \emph{The valuation.} By \cref{thm:twelve-copies}, $\mathrm{val}_{12}(l)\le r$ with $r=S_p+2\sum_\tau v(B(l_\tau))-v(l!)$. By \cref{prop:reduction-curve} some coefficient of degree $l$ of $c_{\mathrm{vac}}^{12}\mathcal T(\mathbf1_{y_0})$ has valuation at most $r+v(M^{12f}c^\circ)=S_p+v(t)-v(l!)$. Multiplying by $\prod_\tau l_\tau!$ and dividing by $t$ gives the inequality.

\enlargethispage{2\baselineskip}\emph{The conjugates.} $\abs{\sigma(c^\circ)}\le\exp(12C_{\mathrm{vac}}q_1^2)$ by \cref{prop:integral-vacuum}(a), $M^{12f}\le b^{264f}$, and $B(l_\tau)\le(l_\tau+n_\sharp)^{n_\sharp}\le(3b)^{n_\sharp}$, an integer. Hence
\[
  \log\abs{\sigma(t)}\le12C_{\mathrm{vac}}q_1^2+264f\log b+2fn_\sharp\log(3b),
\]
and with $n_\sharp\le6b/k+1$, $q_1\le x^{12}$, $f\ge x^{11}$ and $m\ge\sqrt x$ large against $\log b$, this is at most $fmb/k$ (\cref{prop:sizes}).
\end{proof}

\RPpart{part:upper}{The upper bound: a composite lift}
\section{Spaces, weights and forms}\label{sec:spaces}

This section fixes the hermitian spaces, the weights and the spaces of forms of the upper bound. All
spaces are over the CM field $E=E(s)$ of the data, and all are definite except the spaces $Y_j$
($j<m$) and $W_j$, which carry signs at the infinite places. Parameters are doubled throughout, so
that they are integers; for a rank $n$ the \emph{block} $[n]$ is the vector
$((n-1)/2,(n-3)/2,\dots,(1-n)/2)$, whose doubled entries are $n-1-2p$, $p<n$. We fix data as in
\cref{def:data}; recall $k=r+1-m$, $t=5r$, the gap $\Delta=2r^8$, the lift weights
$\kappa_j=\kappa+(j+\frac12)\Delta$ and $a=xb$. The number $m$ is even and $k$ is even, $r$ and $t$
are odd (\cref{prop:sizes}). Put $\varrho=m/2-1$; note $\Delta/2=r^8$; and let $\Phia$ be the set of
$a$-places.

\subsection{Ranks, weights and the diagrams of the lifts}\label{ss:ranks-weights}
For $j\ge0$ let $n_j=k+j(t+1)$; each $n_j$ is even. For an infinite place $\tau$ and $h\ge1$, the
\emph{column count} $c_\tau(h)$ is
\[
  c_\tau(h)=\begin{cases}
    a_\tau&h=1,\\
    \kappa_1(\tau)-n_1/2&h=k,\\
    \Delta-(t+1)&h>k,\ h\equiv k\pmod{t+1},
  \end{cases}
  \qquad a_\tau=\begin{cases}a&\tau\in\Phia,\\0&\text{otherwise,}\end{cases}
\]
and $c_\tau(h)=0$ for all other $h$. The \emph{weight} on $X_j$ (a definite space of rank $n_j$) is the
highest weight $\mu(X_j)_\tau$ with $c_\tau(h)$ columns of height $h$ for $h<n_j$ and last entry
$e_j(\tau)=0$ for $j=0$ and $e_j(\tau)=n_{j-1}/2-\kappa_j(\tau)$ for $j\ge1$: its entry $p<n_j$ is
$e_j(\tau)+\sum_{p<h<n_j}c_\tau(h)$.
\lean{New.Data.n, New.Data.columnCount, New.Data.lastEntry, New.Data.firstRowExcess, New.twiceBlockEntry, New.sum_twiceBlockEntry, New.Data.n_zero, New.Data.n_succ, New.Data.k_le_n, New.Data.n_pos, New.Data.n_even, New.Data.liftWeight_add, New.Data.liftWeight_succ, New.Data.halfGap_le_liftWeight, New.Data.columnCount_le, New.Data.columnCount_one, New.Data.one_lt_k}

\begin{proposition}[The weights of the $X_j$]\label{prop:weights-X}
Let $\lambda^X_\tau$ be the sequence whose first $k$ doubled entries are $[k]+(2a_\tau,0,\dots,0)$,
followed for $i=1,2,\dots$ by the doubled block $-2\kappa_i(\tau)+[t+1]$. Then the first $n_j$ entries
are twice the Harish-Chandra parameter of $\mu(X_j)$, and:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the diagram $\mu^+_{j+1}=\mu(X_j)+\kappa_{j+1}-n_{j+1}/2$ of lift $j+1$ has exactly $c_\tau(h)$
columns of each height $h<n_{j+1}$; $\mu(X_{j+1})=(\mu^+_{j+1},0,\dots,0)+n_j/2-\kappa_{j+1}$;
$\mu^+_1=(a_\tau,0,\dots,0)+\kappa_1-n_1/2$ in its first $k$ rows, and
$\mu^+_{j+2}=\mu^+_{j+1}+\Delta-t-1$ in the rows $p<n_{j+1}$;
\item no column has a height strictly between $1$ and $k$, or strictly between $n_j$ and $n_{j+1}$;
$c_\tau(k)=\kappa_1-n_1/2\ge0$ and $c_\tau(n_{j+1})=\Delta-t-1\ge0$;
\item for $j<m$, row $p$ of $\mu^+_{j+1}$ is at most $a_\tau+\kappa_{j+1}$ for $p=0$, at most
$\kappa_{j+1}$ for $0<p<k$, and at most $m\Delta$ otherwise;
\item $e_j(\tau)=n_{j+1}/2-\kappa_{j+1}(\tau)+c_\tau(n_j)$.
\end{enumerate}
\end{proposition}
\lean{New.Data.paramX, New.Data.paramX_block, New.Data.weightX, New.Data.two_mul_weightX, New.Data.liftDiagram, New.Data.weightX_succ, New.Data.liftDiagram_zero, New.Data.liftDiagram_succ, New.Data.cast_columnCount_k, New.Data.cast_columnCount_n_succ, New.Data.columnCount_eq_zero_of_lt_k, New.Data.not_dvd_sub_k, New.Data.columnCount_eq_zero_of_mem_Ioo, New.Data.cast_sum_columnCount_Ioo_k, New.Data.sum_columnCount_Ioo_succ, New.Data.liftDiagram_eq_sum_columnCount, New.Data.liftDiagram_le, New.Data.weightX_eq, New.Data.lastEntry_eq, New.Data.cast_diagramWeight_columnCount}

\begin{proof}
\emph{Parities.} By \cref{prop:sizes} $k$ is even and $t$ odd, so $n_j=k+j(t+1)$ is even; as $\Delta$ is even, each $\kappa_j=\kappa+(j+\frac12)\Delta$ is an integer. The doubled block $[n_j]$ has the odd entries $n_j-1-2p$. The entries of $\lambda^X_\tau$ are odd as well: $k-1-2p$ (plus $2a_\tau$ at $p=0$) on $[k]$, and $-2\kappa_i+t-2b$ on the $i$-th block. Hence
$\mu(X_j)_p=\frac12(\lambda^X_p-(n_j-1-2p))$ is an integer: the division by $2$ is exact.

\emph{Columns and the last entry.} The number of columns of height $p+1$ of a weight is $\mu_p-\mu_{p+1}=\frac12(\lambda_p-\lambda_{p+1})-1$, as consecutive entries of $[n_j]$ differ by $2$. Inside $[k]$ and inside a block the doubled entries differ by $2$, except $\lambda_0-\lambda_1=2+2a_\tau$; this gives $a_\tau$ columns of height $1$ and none of the other
heights below $k$ or strictly between two ranks. Across the end of $[k]$, $\lambda_{k-1}-\lambda_k=(1-k)-(-2\kappa_1+t)$, which gives $\kappa_1-\frac{k+t+1}2=\kappa_1-n_1/2$ columns of height $k$. Across the end of the $i$-th block, $i\ge1$, $\lambda_{n_i-1}-\lambda_{n_i}=(-2\kappa_i-t)-(-2\kappa_{i+1}+t)=2\Delta-2t$, which gives $\Delta-t-1$ columns of height $n_i$. The
last entry is $\frac12(\lambda_{n_j-1}-(1-n_j))$: it is $0$ for $j=0$, and for $j\ge1$, with $\lambda_{n_j-1}=-2\kappa_j-t$, it is $\frac12(n_j-t-1)-\kappa_j=n_{j-1}/2-\kappa_j$. Hence $\mu(X_j)_p=e_j(\tau)+\sum_{p<h<n_j}c_\tau(h)$, and the first $n_j$ entries of $\lambda^X$ are twice the Harish-Chandra parameter of
$\mu(X_j)$.

(b) The heights with $c_\tau(h)\ne0$ are $1$, $k$ and the $n_i$ with $i\ge1$: for $n_j<h<n_{j+1}$, $h-k=j(t+1)+s$ with $0<s<t+1$, which $t+1$ does not divide. Further $c_\tau(k)=\kappa_1-n_1/2\ge0$ because $n_1=k+t+1\le\Delta/2\le\kappa_1$, and $\Delta-t-1\ge0$ because $\Delta=2r^8\ge t+1$.

(d) For $j=0$, $e_0=0=n_1/2-\kappa_1+c_\tau(k)$. For $j\ge1$, $n_{j+1}/2-\kappa_{j+1}+c_\tau(n_j)=\frac12n_{j+1}-\kappa_j-\Delta+\Delta-t-1=\frac12(n_{j+1}-2t-2)-\kappa_j=n_{j-1}/2-\kappa_j=e_j$.

(a) For $p<n_j$, row $p$ of $\mu^+_{j+1}$ is $e_j+\kappa_{j+1}-n_{j+1}/2+\sum_{p<h<n_j}c_\tau(h)$, which by (d) is $\sum_{p<h\le n_j}c_\tau(h)=\sum_{p<h<n_{j+1}}c_\tau(h)$, by (b); the rows from $n_j$ on vanish. Hence the diagram has exactly $c_\tau(h)$ columns of each height $h<n_{j+1}$. The formula for $\mu(X_{j+1})$ is the
same computation with the last entry $e_{j+1}=n_j/2-\kappa_{j+1}$. The first $k$ rows of $\mu^+_1$ are $a_\tau[p=0]+c_\tau(k)=a_\tau[p=0]+\kappa_1-n_1/2$, and in the rows $p<n_{j+1}$ the diagrams of consecutive lifts differ by the columns of height $n_{j+1}$, which are $\Delta-t-1$ in number.

(c) By (a), row $p$ of $\mu^+_{j+1}$ is $a_\tau[p=0]+c_\tau(k)[p<k]+\sum_{1\le i\le j,\,n_i>p}(\Delta-t-1)$. As $c_\tau(k)\le\kappa_1$ and $\kappa_{j+1}=\kappa_1+j\Delta$, row $0$ is at most $a_\tau+\kappa_{j+1}$ and the rows $0<p<k$ at most $\kappa_{j+1}$; for $p\ge k$ only the heights $n_i$ count, and the row is at most $j\Delta\le m\Delta$ since
$j<m$.
\end{proof}

The weight on the last space $Y_m$, a definite space of rank $n_m-1$, is obtained by branching. Let
$c^Y_\tau(h)$ be the number of columns of height $h$ of $\mu(X_m)$ that keep their height, namely
$\Delta/2-(t+1)/2$ if $h\ge k$ and $h\equiv k\pmod{t+1}$ and $0$ otherwise, plus the columns of height
$h+1$ that lose a box. The \emph{doubled parameter of $Y_m$} is the sequence with first $k-1$ entries
$[k-1]$, followed for $i=1,2,\dots$ by $-2\kappa_{i-1/2}=\Delta-2\kappa_i$ and the doubled block
$-2\kappa_i+[t]$; its first $k-1+i$ entries before the blocks are those of the \emph{target parameter}
$\varsigma_\tau=(k/2-1,\dots,1-k/2;\ -\kappa_{1/2},-\kappa_{3/2},\dots)$ (\cref{ss:target}).
\lean{New.Data.keptColumns, New.Data.columnsY, New.Data.sortedParamY, New.Data.sortedParamY_n_sub_one, New.Data.sortedParamY_block, New.Data.weightY, New.Data.two_mul_weightY, New.Data.two_mul_targetParameter_of_lt, New.Data.targetParameter_k_sub_one_add, New.Data.targetParameter, New.Data.reducedHalfGap}

\begin{proposition}[Branching from $X_m$ to $Y_m$]\label{prop:weight-Y}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mu(Y_m)_p=\mu(X_m)_{p+1}+c^{\rm kept}(p+1)$, where $c^{\rm kept}(h)\le c_\tau(h)$; hence the
weights interlace. No column of height $<k$ or of height $n_m-1$ keeps its height, and
$\mu(Y_m)$ has the last entry $e_m$ and $c^Y_\tau(h)$ columns of height $h$.
\item $c^{\rm kept}(h)\le\Delta/2$; for $h>k$ at most $\Delta/2$ columns lose a box; and
$c^Y_\tau(h)\le\Delta$ for $h\ge k$.
\item The \emph{branching exponent} $n_\tau=\abs{\mu(X_m)_\tau}-\abs{\mu(Y_m)_\tau}$ equals
$a_\tau-m\Delta/2$, and it is the number of columns of $\mu(X_m)$ that lose a box plus $e_m(\tau)$.
Hence $\sum_\tau n_\tau=\#\Phia\cdot a-fm\Delta/2$.
\end{enumerate}
\end{proposition}
\lean{New.Data.sortedParamY_sub_paramX, New.Data.twiceBlockEntry_n_sub_one, New.Data.weightY_eq_weightX_add, New.Data.keptColumns_le_columnCount, New.Data.keptColumns_eq_zero_of_lt_k, New.Data.keptColumns_n_sub_one, New.Data.sum_columnsY_add_keptColumns, New.Data.weightY_eq, New.Data.keptColumns_le_halfGap, New.Data.columnCount_sub_keptColumns_le_halfGap, New.Data.columnsY_le, New.Data.branchExponent, New.Data.sum_paramX, New.Data.sum_sortedParamY, New.Data.branchExponent_eq, New.Data.branchExponent_eq_sum_columns, New.Data.sum_branchExponent}

\begin{proof}
\emph{The two parameters.} Write $\lambda$ for $\lambda^X$ and $\lambda'$ for the doubled parameter of $Y_m$: $\lambda'_p=k-2-2p$ for $p<k-1$, $\lambda'_{n_j-1}=\Delta-2\kappa_{j+1}$ (the entry $k-1+j$ of $2\varsigma$), and $\lambda'_{n_j+b}=-2\kappa_{j+1}+t-1-2b$ for $b<t$. We show $\lambda'_p-\lambda_{p+1}-1=2c^{\rm kept}(p+1)$. If $p+1<k$, then
$\lambda'_p-\lambda_{p+1}=(k-2-2p)-(k-3-2p)=1$ and $c^{\rm kept}(p+1)=0$. If $p+1=n_j$, then $\lambda'_p-\lambda_{n_j}=\Delta-2\kappa_{j+1}+2\kappa_{j+1}-t=\Delta-t$, and $\Delta-t-1=2(\Delta/2-(t+1)/2)=2c^{\rm kept}(n_j)$. Otherwise $p=n_j+b$ with $b<t$ and $p+1$ inside the block, and both entries are
consecutive entries $-2\kappa_{j+1}+t-1-2b$ and $-2\kappa_{j+1}+t-2(b+1)$, of difference $1$, while $c^{\rm kept}(p+1)=0$.

(a) The entries of $[n_m-1]$ are those of $[n_m]$ from the second on, raised by $1$ (doubled): $n_m-2-2p=(n_m-1-2(p+1))+1$. Hence
\begin{align*}2\mu(Y_m)_p&=\lambda'_p-(n_m-2-2p)\\&=\lambda_{p+1}+1+2c^{\rm kept}(p+1)-(n_m-1-2(p+1))-1\\&=2\mu(X_m)_{p+1}+2c^{\rm kept}(p+1),\end{align*}
the division being exact because all entries of $\lambda'$ and of $[n_m-1]$ are even. The kept columns are at most the columns: for $h\ge k$ with $h\equiv k$, $c_\tau(h)$ is $\kappa_1-n_1/2$ or $\Delta-t-1$, both at least $\Delta/2-(t+1)/2$ (as $\kappa_1\ge\frac32\Delta$ and $n_1\le\Delta/2$). Hence
$\mu(X_m)_{p+1}\le\mu(Y_m)_p\le\mu(X_m)_{p+1}+c_\tau(p+1)=\mu(X_m)_p$: the weights interlace. No column of height $h<k$ keeps its height, and $n_m-1\equiv k-1$ modulo $t+1$, so $c^{\rm kept}(n_m-1)=0$ and the last entries agree. Finally $\mu(Y_m)_{h-1}-\mu(Y_m)_h=c^{\rm kept}(h)+c_\tau(h+1)-c^{\rm kept}(h+1)$, which is the
number $c^Y_\tau(h)$.

(b) $c^{\rm kept}(h)\le\Delta/2$ by definition; for $h>k$ the columns that lose a box are $c_\tau(h)-c^{\rm kept}(h)$, which is $\Delta-t-1-(\Delta/2-(t+1)/2)=\Delta/2-(t+1)/2\le\Delta/2$ at $h=n_i$ and $0$ otherwise; so $c^Y_\tau(h)\le\Delta/2+\Delta/2=\Delta$ for $h\ge k$.

(c) The blocks have sum $0$, so $2\abs{\mu(X_m)}=\sum_{p<n_m}\lambda_p=2a_\tau-2(t+1)\sum_{i\le m}\kappa_i$ and $2\abs{\mu(Y_m)}=\sum_{p<n_m-1}\lambda'_p=\sum_{i\le m}(\Delta-2\kappa_i-2t\kappa_i)=m\Delta-2(t+1)\sum_{i\le m}\kappa_i$. The difference is $2(a_\tau-m\Delta/2)$. Pairing entry $p$ of $\mu(Y_m)$ with entry $p+1$ of
$\mu(X_m)$ by (a), $n_\tau=\mu(X_m)_0-\sum_{1\le h<n_m}c^{\rm kept}(h)=e_m+\sum_{0<h<n_m}(c_\tau(h)-c^{\rm kept}(h))$, the number of columns that lose a box plus $e_m$. Summing over the $f$ infinite places, of which $\#\Phia$ are $a$-places, gives the last claim.
\end{proof}

\subsection{Centre systems and the insertion of a block}\label{ss:centres}
All parameters of the chains are built in one way, at one infinite place. A \emph{centre system}
consists of a finite set $C$ of centres, each with an integer value $c$, a length $l_c$ and a kind
(\emph{up} or \emph{down}), and a finite set of doubled \emph{stem} entries. For $B\subseteq C$ let
$\lambda^+_B$ be the stem together with the blocks $c+[l_c]$, $c\in B$; its rank is $n_B$. The sign of a
doubled entry $y$ of $\lambda^+_B$ is $(-1)$ to the number of centres outside $B$ that \emph{count} for
$y$: down centres with $c>y/2$ and up centres with $c<y/2$. The parameter $\lambda_B$ is $\lambda^+_B$
lowered by $\frac12$ if the stem and $B$ both have odd size, and not lowered otherwise. A vector $l$ on a
space with signs $s$ \emph{lists $2\lambda_B$ with common sign $\sigma$} if the space has rank $n_B$, the
raised entries $l+2\cdot$(lowering) are the entries of $\lambda^+_B$, and $s(x)=\sigma$ times the sign of
the entry of $x$. The system is \emph{separated by $h$} if all lengths have the parity of the stem size,
the stem entries have the parity making $\lambda$ half-integral or integral as required, and every
centre $c$ is at distance at least $(h+l_c)/2$ from the stem and from the blocks of the other centres.
\lean{New.CentreSystem, New.CentreSystem.block, New.CentreSystem.entries, New.CentreSystem.rank, New.CentreSystem.lowering, New.CentreSystem.CountsFor, New.CentreSystem.sign, New.CentreSystem.IsSeparated, New.CentreSystem.IsParam, New.CentreSystem.IsSeparated.subset, New.CentreSystem.entries_insert, New.CentreSystem.rank_insert, New.centredBlock}

A doubled parameter $l$ on a space with signs $s$ has \emph{gap} $h$ if its entries are distinct, have
the parity of the rank minus one, and differ by at least $h$ at coordinates of opposite sign. Two
parameters $l$, $l'$ on spaces of ranks $n<n'$ satisfy the \emph{block rule} for weights $\gamma$,
$\gamma'$ if both have gap $500(n+n')^3$, after shifting $\lambda$ by $n'/2-\gamma'$ and $\lambda'$ by
$n/2-\gamma$ the longer is the shorter together with a block centred at $0$, and the coordinates of a
common shifted entry have equal signs if the entry is positive and opposite signs if it is negative.
These are the conditions under which theta lifts between discrete series of the two groups are
nonzero and computable (\cref{ss:B-discrete-series}).
\lean{New.HCParam.HasGap, New.IsBlockRule, New.ParamsCorrespond}

\begin{proposition}[Inserting a block]\label{prop:insert-block}
Let the system be separated by $h$, $B\subseteq C$, $c\in C\setminus B$, $B'=B\cup\{c\}$, and let $l$, $l'$
list $2\lambda_B$, $2\lambda_{B'}$ with the same common sign on spaces of ranks $n$, $n'$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $l$ has gap $h$.
\item Raising $l$ by $n'\bmod2$ and $l'$ by $n\bmod2$, the entries of $l'$ are those of $l$ together with
the block $c+[n'-n]$; at coordinates with equal raised entry the signs differ exactly when $c$ counts
for the entry.
\item If $h\ge500(n+n')^3$ and $c$ is down, then $l$, $l'$ satisfy the block rule for
$\gamma=c+\lfloor n/2\rfloor$, $\gamma'=c+\lfloor n'/2\rfloor$; if $c$ is up, then $-l$, $-l'$ satisfy it for
$\gamma=-c+\lceil n/2\rceil$, $\gamma'=-c+\lceil n'/2\rceil$.
\end{enumerate}
\end{proposition}
\lean{New.CentreSystem.sign_eq_ite_sign_insert, New.CentreSystem.IsSeparated.add_length_le_abs_sub_two_mul_centre, New.CentreSystem.IsSeparated.disjoint_entries_block, New.CentreSystem.IsSeparated.card_entries, New.CentreSystem.IsSeparated.odd_add_card_of_mem_entries, New.CentreSystem.IsSeparated.rank_mod_two, New.CentreSystem.IsParam.add_lowering_mem, New.CentreSystem.IsParam.neg_signs, New.CentreSystem.IsParam.exists_not_countsFor_iff_of_sign_ne, New.CentreSystem.IsParam.hasGap, New.CentreSystem.IsSeparated.lowering_eq_rank_emod_two, New.CentreSystem.IsParam.card_le_card_insert, New.CentreSystem.IsParam.image_eq_union_and_sign_ne_iff, New.CentreSystem.IsParam.isBlockRule_insert_of_down, New.CentreSystem.IsParam.isBlockRule_neg_insert_of_up}

\begin{proof}
\emph{Parities and ranks.} All lengths $l_c$ have the parity of the stem size $s$; the doubled stem entries are odd if $s$ is even and even if $s$ is odd, and so are the doubled entries $2c+l_c-1-2b$ of the blocks. Hence every doubled entry of $\lambda^+_B$ has the parity of $s-1$, and $n_B\equiv s(1+\#B)$ modulo $2$. If $s$ is even, $n_B$ is
even and the entries are odd, as a parameter on a space of rank $n_B$ requires; if $s$ is odd, the entries are even and $n_B\equiv1+\#B$, so a lowering by $1$ (doubled) is needed exactly when $\#B$ is odd. This is the definition of $\lambda_B$; and the lowering of $B$ is $s\#B\equiv n_{B'}$ modulo $2$, that of $B'$ is $s(\#B+1)\equiv n_B$
modulo $2$.

(a) By separation each centre $c\notin B$ is at distance at least $(h+l_c)/2$ from every entry of $\lambda^+_B$, and the blocks of the centres in $B$ are disjoint from each other and from the stem; so the entries are distinct and their number is $n_B$, and the lowering does not change differences. If two coordinates have opposite
signs, the numbers of centres outside $B$ that count for their entries $y$, $y'$ have different parities, so some centre $c\notin B$ counts for exactly one of them. For a down centre this means $y/2<c\le y'/2$ or the reverse, for an up centre the same; in both cases $c$ lies between $y/2$ and $y'/2$, and as both are at distance at least
$(h+l_c)/2\ge h/2$ from it, $\abs{y/2-y'/2}\ge h$.

(b) By the parities above, raising $l$ by $n'\bmod2$ undoes the lowering of $B$, and raising $l'$ by $n\bmod2$ that of $B'$; so the raised entries are those of $\lambda^+_B$ and of $\lambda^+_{B'}=\lambda^+_B\cup(c+[l_c])$, with $l_c=n_{B'}-n_B=n'-n$. The set of centres outside $B'$ is that outside $B$ without $c$, so the sign of
an entry in $B'$ is its sign in $B$ times $-1$ exactly when $c$ counts for it. With the common sign $\sigma$ on both spaces, the coordinates of a common raised entry have different signs exactly when $c$ counts for the entry.

(c) Both parameters have gap $h\ge500(n+n')^3$ by (a). Let $c$ be down and $\gamma=c+\lfloor n/2\rfloor$, $\gamma'=c+\lfloor n'/2\rfloor$. Shifting $\lambda$ by $n'/2-\gamma'=(n'\bmod2)/2-c$ and $\lambda'$ by $n/2-\gamma=(n\bmod2)/2-c$ turns the entries into the raised entries of (b), halved and lowered by $c$; so the longer
shifted parameter is the shorter one together with the block $[n'-n]$ centred at $0$. A common shifted entry $y/2-c$ is positive exactly if $y/2>c$, that is, exactly if the down centre $c$ does not count for $y$, and then the two signs agree by (b); it is negative exactly if $c$ counts, and then they differ. This is the block
rule. If $c$ is up and $\gamma=-c+\lceil n/2\rceil$, $\gamma'=-c+\lceil n'/2\rceil$, shifting $-\lambda$ by $n'/2-\gamma'=c-(n'\bmod2)/2$ and $-\lambda'$ by $c-(n\bmod2)/2$ gives the negatives $-(y/2-c)$ of the halved raised entries lowered by $c$, so again the longer is the shorter together with a block centred at $0$; a common entry $-(y/2-c)$ is positive exactly if $y/2<c$, that is, exactly if the up centre $c$ does not count for $y$, and the signs on the two spaces, which are not changed, agree; it is negative exactly if $c$ counts, and then they differ.
\end{proof}

\subsection{The grids}\label{ss:grids}
Two grids of spaces are needed: $Y^i_j$ and $\tilde Y^j_i$, $0\le i,j\le m$, treated together by a flag
$z\in\{0,1\}$. The node $(i,j)$ of grid $z$ has a base block of $r+z$ indices, $i$ blocks of length $t+z$
and $j$ blocks of length $t-z$. With an \emph{offset} $o$ (the grids have $o=0$, the
\emph{triangles} have $i=0$), the base index numbered $n$ has the sign
$(-1)^{o+e+\min(e-o,j)}$ with $e=(n+1-k)_+$, and the added blocks have sign $+1$. The doubled
parameter at $\tau$ is: on the base, $2\varsigma_\tau(n)+z$; on the $l$-th block of the first kind the
doubled block of length $t+z$ centred at $\kappa_{l}(\tau)$; on the $l$-th block of the second kind the
doubled block of length $t-z$ centred at $-\kappa_{o+l}(\tau)$; all lowered by $1$ in grid $Y$ if $i+j$
is odd. In grid $\tilde Y$ the node $(i,j)$ is the space $\tilde Y^j_i$ with the negative of this
parameter. The spaces $Y_j$ of the target chain are the nodes $(0,j)$ of grid $Y$.
\lean{New.Data.GridIndex, New.Data.gridIndex_false, New.Data.gridIndex_true, New.Data.gridNumber, New.Data.gridBlockEquiv, New.Data.entrySign, New.Data.entrySign_eq_neg_one_pow, New.Data.entrySign_eq_ite, New.Data.gridSigns, New.Data.gridParam, New.Data.gridParam_false, New.Data.gridParam_true, New.Data.neg_gridParam_true, New.Data.signsY, New.Data.paramY, New.Data.gridWeight, New.Data.gridHarmonic, New.BlockIndex, New.BlockIndex.firstBlock, New.BlockIndex.nonempty_equiv_sum, New.BlockIndex.equivSum, New.BlockIndex.equivSum_zero_apply, New.BlockIndex.card}

\begin{proposition}[Parameters of the grids]\label{prop:grids}
Let $i,j\le m$ and $\tau\in\Phi$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The node $(i,j)$ has rank $r+z+i(t+z)+j(t-z)\le2n_m$ and $\lfloor(m-j+z)/2\rfloor$ negative signs
(offset $0$); all its signs are $+1$ for $j\ge m$. At $(j,j)$, the space $\tilde Y$ is $Y$ plus one vector of
sign $(-1)^j$.
\item The centres $\pm\kappa_{l+1}(\tau)$, $l<m$ (up of length $t+z$, down of length $t-z$), with the stem
$\{2\varsigma_\tau(n)+z\}$, form a centre system separated by $\Delta-t-2\ge500(2n_m+2n_m)^3$; the
doubled parameter of each node of a grid or triangle lists $2\lambda_B$ for the set $B$ of its blocks,
with common sign $(-1)^o$. In particular it has gap $\Delta$, its entries are bounded by $\lceil20b\rceil$
in absolute value, and the target parameter is strictly decreasing with $2\varsigma_\tau(n)\le k$.
\item Each step $(i,j)\to(i+1,j)$ or $(i,j)\to(i,j+1)$ inserts one block, so the parameters at its two
ends correspond (block rule) for the weights $\lfloor N/2\rfloor-\kappa_{l+1}(\tau)$ or
$\lceil N/2\rceil-\kappa_{l+1}(\tau)$ of the nodes of rank $N$; and at the node $(m,m)$ the
parameters of $\tilde Y$ and $Y$ interlace.
\end{enumerate}
\end{proposition}
\lean{New.Data.card_gridIndex, New.Data.negCount_gridSigns_eq_sum, New.Data.negCount_gridSigns, New.Data.gridSigns_true_zero, New.Data.exists_equiv_diagonal_signs, New.Data.gridDiagEquiv, New.Data.sumElim_gridSigns_comp_gridDiagEquiv_symm, New.Data.card_gridIndex_mod_two, New.Data.liftWeight_add_gap_le, New.Data.gridSigns_eq_one, New.Data.sum_ite_lt_sub_two_mul, New.Data.sum_ite_lt_add_two_mul, New.Data.max_min_succ_sub_max_min_mem_Icc, New.Data.targetParameter_sub_one_add, New.Data.sum_ite_targetParameter_sub_sum_ite_mem_Icc, New.Data.gridParam_interlace, New.Data.abs_gridParam_le, New.Data.card_gridIndex_le, New.Data.targetParameter_strictAnti, New.Data.two_mul_targetParameter_le, New.Data.gap_le_liftWeight_succ, New.Data.liftWeight_succ_add_gap_le, New.Data.halfGap_le_targetParameter_add_liftWeight, New.Data.targetParameter_add_liftWeight_le_neg_halfGap, New.Data.targetParameter_add_liftWeight_gap, New.Data.gridCentres, New.Data.gridBlocks, New.Data.gridBlocks_succ_left, New.Data.gridBlocks_succ_right, New.Data.gridBlocks_succ_right_eq_insert_first, New.Data.card_stem_gridCentres, New.Data.gridBlocks_subset, New.Data.isSeparated_gridCentres, New.Data.entrySign_eq_mul_sign, New.Data.gridParam_add_lowering, New.Data.gap_le_abs_targetParameter_sub, New.Data.three_mul_halfGap_le_abs_targetParameter_add_liftWeight, New.Data.gridParam_injective, New.Data.even_gridParam_add_card_sub_one, New.Data.two_mul_gap_le_abs_gridParam_sub, New.Data.hasGap_gridParam, New.Data.gridSigns_eq_mul_sign, New.Data.isParam_gridParam, New.Data.mul_card_gridIndex_add_pow_three_le, New.Data.paramsCorrespond_grid_succ_left, New.Data.gridWeight_not, New.Data.paramsCorrespond_grid_succ_right, New.Data.paramsCorrespond_grid, New.Data.paramsCorrespond_neg_gridParam_insert_first, New.Data.paramsCorrespond_leftPair}

\begin{proof}
Write $w_l=\kappa_l(\tau)$; consecutive weights differ by $\Delta$, $w_1\ge\frac32\Delta$, and $k+t+1\le\Delta/2$. The target parameter is $\varsigma_p=k/2-1-p$ for $p<k-1$ and $\varsigma_{k-1+a}=\Delta/2-w_{a+1}$ for $a\ge0$; it is strictly decreasing, its entries are integers with $2\varsigma_p\le k$, and an entry $p$ lies at least $\Delta/2$ above the centre $-w_j$
if $p<k+j-1$ and at least $\Delta/2$ below it otherwise (for $p=k-1+a$ with $a\ge j$, $\varsigma_p+w_j=\Delta/2-w_{a+1}+w_j\le-\Delta/2$). Entries with different values of $(p+1-k)_+$ differ by at least $\Delta$.

(a) The rank is a count of indices: $r$ (resp.\ $r+1$) base indices, $i$ blocks of length $t$ (resp.\ $t+1$) and $j$ of length $t$ (resp.\ $t-1$); and $r+1+2mt\le2(k+m(t+1))$ as $r+1=k+m$. The added blocks have sign $+1$. On the base, with offset $0$, the sign of the index numbered $n$ is $(-1)^{a+\min(a,j)}$ for $a=(n+1-k)_+$, which is $+1$
for $a\le j$ and $(-1)^{a-j}$ for $a>j$; as $n$ runs over the base, $a$ takes the value $0$ for $n<k$ and each of $1,\dots,m-1+z$ once. Hence the negative signs are those with $a=j+1,j+3,\dots\le m-1+z$, of number $\lfloor(m-j+z)/2\rfloor$, and none for $j\ge m$. At $(j,j)$ the ranks are $r+2jt$ and $r+2jt+1$ and the
numbers of negative signs differ by $1$ exactly when $m-j$ is odd, that is, as $m$ is even, when $j$ is odd: $\tilde Y$ is $Y$ plus one vector of sign $(-1)^j$.

(b) \emph{Separation.} The lengths $t\pm z$ have the parity of the stem size $r+z$, as $t$ and $r$ are odd; the stem entries $2\varsigma+z$ have the parity of $z$, opposite to that of $r+z$. The up centre $w_{l+1}$ is at doubled distance at least $2w_1-(k+1)\ge2\Delta$ from every stem entry; the down centre $-w_{l+1}$ at least
$2\cdot\Delta/2-1=\Delta-1$, by the position of the entries; and two centres are at least $\Delta$ apart, so a block, whose doubled entries lie within $t$ of twice its centre, is at doubled distance at least $2\Delta-t$ from twice another centre. All these are at least $(\Delta-t-2)+(t+1)$, which is the separation
$\Delta-t-2$ with the length $l_c\le t+1$. And $\Delta-t-2\ge500(4n_m)^3$ by \cref{prop:sizes}, as $\Delta=2r^8$ and $n_m\le k+m(t+1)\le40r^2$; this bounds $500(N+N')^3$ for two nodes of rank at most $2n_m$.

\emph{The parameter lists $2\lambda_B$.} Undoing the lowering ($1$ in grid $Y$ for odd $i+j$, which is the case of odd stem size and odd number of blocks), the base entry numbered $n$ is $2\varsigma_n+z$, the entries of an up block are $2w_{l+1}+(t+z)-1-2b$ and those of a down block $-2w_{o+l+1}+(t-z)-1-2b$: this is $\lambda^+_B$ for the set $B$ of
the up centres $l<i$ and the down centres $o\le l<o+j$. For the signs, count the centres outside $B$ that count for an entry $y$. No up centre outside $B$ counts for a base entry (they all lie above it) or for an up block entry (those outside $B$ lie above). A down centre $-w_{l+1}$ counts for a base entry $2\varsigma_n+z$ exactly when
$\varsigma_n<-w_{l+1}$, that is, when $l<a=(n+1-k)_+$; so the number is $\#([0,a)\setminus[o,o+j))$, and $\#([0,a)\setminus[o,o+j))+\min((a-o)_+,j)=a$ gives the base sign $(-1)^{o+a+\min((a-o)_+,j)}=(-1)^o\cdot$(the sign of $y$). For an entry of the down block of $-w_{o+l+1}$, the down centres outside $B$ that count are those $l'<o$,
$o$ in number, so its sign in the system is $(-1)^o$, and the space has $+1$ there; for an up block both are $+1$ with $o=0$. Hence the parameter lists $2\lambda_B$ with common sign $(-1)^o$ (grids $o=0$, triangles $i=0$).

\emph{Gap $\Delta$.} The added blocks have sign $+1$, so of two coordinates of opposite signs one is a base index $x$ of sign $-1$, with $a=(n+1-k)_+>j$. If the other is a base index, its value of $a$ differs, so the entries differ by at least $\Delta$. If it is in an up block, the entries are at least $w_1$ apart. If it is in the down block of
$-w_{o+l+1}$, both neighbours of this centre among the target entries have the sign $+1$, so $\varsigma_n$ is at least $3\Delta/2$ from it, and the block lies within $(t+1)/2$ of it: the distance is at least $\Delta$. In doubled terms the entries at opposite signs differ by at least $2\Delta$, and the parameter has gap $\Delta$.
Every entry is at most $2w_m+t+1\le10w_{2m}$ in absolute value, and $w_{2m}\le2b$ by \cref{prop:sizes}; this gives $\lceil20b\rceil$.

(c) The step $(i,j)\to(i+1,j)$ adds the up centre $w_{i+1}$ and the step $(i,j)\to(i,j+1)$ the down centre $-w_{o+j+1}$, so \cref{prop:insert-block}(c) applies with the separation of (b): for the down centre with the weights $-w_{l+1}+\lfloor N/2\rfloor$, for the up centre with the weights $-w_{l+1}+\lceil N/2\rceil$ on the negated
parameters; in grid $\tilde Y$ the ranks are even and the two roundings agree.

\emph{Interlacing at $(m,m)$.} The doubled entries of $Y^m_m$ are the base $k-2,k-4,\dots,2-k$ and $\Delta-2w_l$ ($1\le l\le m$), and the blocks $2w_l+[t]$ and $-2w_l+[t]$; those of $\tilde Y^m_m$ (the negative of the parameter of grid $\tilde Y$) are $k-3,k-5,\dots,1-k$ and $2w_l-\Delta-1$ ($1\le l\le m+1$), and the blocks
$2w_l+[t-1]$ and $-2w_l+[t+1]$. In decreasing order they alternate, beginning and ending with $\tilde Y$: from the top, $2w_{l+1}-\Delta-1=2w_l+\Delta-1$ (from $\tilde Y$) precedes the interlaced blocks $2w_l+[t]$, $2w_l+[t-1]$, which begin and end with $Y$, for $l=m,\dots,1$; then $2w_1-\Delta-1$, then the alternating base entries
$k-2>k-3>\dots>2-k>1-k$; then for $l=1,\dots,m$ the entry $\Delta-2w_l$ of $Y$, far below the preceding entries and at distance $\Delta$ above the block around $-2w_l$, followed by the interlaced blocks $-2w_l+[t+1]$, $-2w_l+[t]$, which begin and end with $\tilde Y$. The blocks do not meet the other entries, as $t+1<\Delta$. Hence the number of
entries above any $x$ is, on $\tilde Y$, that on $Y$ or one more: the two parameters interlace.
\end{proof}

\subsection{Labels, the finite group \texorpdfstring{$\bar G$}{G} and good forms}\label{ss:target}
For a finite field $\mathbb k$ a \emph{label} of degree $r$ is a monic squarefree polynomial $c\in\mathbb
k[X]$ of degree $r$ with $c(0)\ne0$; it is \emph{primitive} if it is irreducible with a root of order
$\abs{\mathbb k}^r-1$, and \emph{allowed} for $M$ if it has no root $x\in\mathbb k$ with $x^M=1$. A tuple of
labels over finite fields $\mathbb k_w$ is \emph{good} for $M$ if every member is allowed and some member
is primitive. Labels index the irreducible representations of $\GL_r(\mathbb k)$ that occur in the
Deligne--Lusztig decomposition through Green's characters; for each label $c$ there is a central
idempotent $e_c$ of $\C[\GL_r(\mathbb k)]$ (\cref{ss:B-green}).
\lean{New.IsLabel, New.IsPrimitivePolynomial, New.IsPrimitivePolynomial.two_le_card_pow, New.IsPrimitivePolynomial.scaleRoots, New.IsPrimitivePolynomial.pow_geom_sum_eq_prod_aroots, New.IsPrimitivePolynomial.isPrimitiveRoot_prod_aroots, New.IsPrimitivePolynomial.isPrimitiveRoot_prod_aroots_and_exists_pow_eq, New.IsAllowedPolynomial, New.IsAllowedPolynomial.isLabel, New.IsAllowedPolynomial.not_isRoot, New.goodTuples, New.mem_goodTuples, New.tupleIdem, New.piTensorElem}

\begin{lemma}\label{lem:primitive-label}
Let $c$ be primitive of degree $r$ over $\mathbb k$, $q=\abs{\mathbb k}$. The product of the roots of $c$ is
$\xi^{1+q+\dots+q^{r-1}}$ for every root $\xi$, and has order $q-1$. If $M^2\mid q-1$ and $a^M=1$, then the
polynomial with roots multiplied by $a$ is primitive.
\end{lemma}
\lean{New.IsPrimitivePolynomial.scaleRoots}

\begin{proof}
The roots are the conjugates $\xi^{q^i}$, so their product is the norm $\nu=\xi^{S}$ with
$S=(q^r-1)/(q-1)=1+q+\dots+q^{r-1}$, a generator of $\mathbb k^\times$ since $\xi$ generates $\mathbb
F_{q^r}^\times$. For the scaling, the roots of the scaled polynomial are the $a\xi^{q^i}=(a\xi)^{q^i}$, the
conjugates of $a\xi$; so it suffices that $a\xi$ has order $q^r-1$. Let $d$ be this order. Then
$\xi^d=a^{-d}\in\mathbb k^\times$, so $S\mid d$; write $d=Sd'$ with $d'\mid q-1$. Then
$(\nu a^{S})^{d'}=\xi^{d}a^{d}=1$. Since $\mathbb k^\times$ is cyclic and $a^M=1$, we have
$a^S=\nu^{u(q-1)/M}$ for some $u$, and $\nu a^S=\nu^{1+u(q-1)/M}$. Every prime $\ell\mid q-1$ divides
$(q-1)/M$: this is clear if $\ell\nmid M$, and if $\ell\mid M$ it follows from $v_\ell(q-1)\ge2v_\ell(M)$.
Hence $1+u(q-1)/M$ is prime to $q-1$, $\nu a^S$ generates $\mathbb k^\times$, and $q-1\mid d'$. Hence
$d=q^r-1$.
\end{proof}

The basis of the definite space $X_j$ is indexed by $n_j-1$ indices and one more, the \emph{last} index.
The space $Y_0$ has rank $r$; its basis is indexed by $e_1,\dots,e_\varrho$, the $k$ indices of $X_0$, a
\emph{middle} vector $z$, and $e^*_1,\dots,e^*_\varrho$, and we number it once and for all by
$\{0,\dots,r-1\}$. The basis of $Y_j$ is that of $Y_0$ followed by $j$ blocks of $t$ indices.
\lean{New.Data.ϱ, New.Data.InitIndex, New.Data.X, New.Data.shape, New.Data.RowIndex, New.Data.Y, New.Data.card_rowIndex, New.Data.basisNumber, New.Data.paramW, New.Data.signsW, New.Data.chosenPlace, New.Shape.besselIndexEquiv, New.Data.m_eq_two_mul_varrho_add_two}

Let $\bar G=\prod_w\GL_r(\F_w)$, the product over the chosen places $w$ above $p_0$ and $p_1$
(\cref{ss:chosen}). Let $e_0\in\C[\bar G]$ be the sum of the idempotents
$\bigotimes_we_{c_w}$ over the families $(c_w)$ such that, for $i=0,1$, the labels at the places above
$p_i$ form a good tuple for $q_2$ of degree $r$.
\lean{New.Data.chosenGL, New.Data.goodTupleFamilies, New.Data.mem_goodTupleFamilies, New.Data.e₀}

\begin{proposition}\label{prop:e0}
$e_0$ is a central self-adjoint idempotent. If $\chi$ is a character of $\F_w$ with $\chi^{q_2}=1$ and $l\ne0$,
then $e_0$ kills every pure tensor that has, at the place $w$, the \emph{hyperplane sum}
$\sum\chi(\det h)^{-1}h$ over the invertible $h=1+ul^{\mathsf T}$.
\end{proposition}
\lean{New.Data.isCentralProj_e₀, New.Data.hyperplaneSum_mul_e₀, New.hyperplaneSum, New.isCentralProj_sum_tupleIdem}

\begin{proof}
The label idempotents $e_c$ of $\C[\GL_r(\F_w)]$ are central, self-adjoint and orthogonal for distinct labels (\cref{ss:B-green}). Their tensor products $\bigotimes_we_{c_w}$ over the families $(c_w)$ are central self-adjoint idempotents of $\C[\bar G]$, orthogonal for distinct families, so their sum $e_0$ over the good families is a
central self-adjoint idempotent. For the second claim, let $x$ be a pure tensor whose factor at $w$ is the hyperplane sum $H=\sum_h\chi(\det h)^{-1}h$ over the invertible $h=1+ul^{\mathsf T}$. By centrality, $xe_0$ is the sum over the good families of $\bigotimes_vx_ve_{c_v}$, and it suffices that $He_c=0$ for every allowed label $c$ at
$w$. The elements $h$ are the transvections and dilations fixing the hyperplane $\ker l$ pointwise, so $H$ lies in the span of the representations induced from the stabiliser of $\ker l$ with the character $\chi\circ\det$ on its Levi factor; in the Deligne--Lusztig decomposition these have labels with the root
$x_\chi$ that corresponds to $\chi$ under the identification of characters of $\F_w^\times$ with units of $\F_w$, and $x_\chi^{q_2}=1$ because $\chi^{q_2}=1$. An allowed label has no such root, so $e_c$ kills them (\cref{ss:B-green}).
\end{proof}

\subsection{The spaces \texorpdfstring{$Y_j$}{Yj} and \texorpdfstring{$W_j$}{Wj}, and the target}\label{ss:spaces-Y}
For a tame character $\vartheta$ (a character of $\U(1)(\Ad)$ of weight $0$ whose tame part is supported on
a finite set $Q$ of places of norm prime to $MN$, disjoint from its conjugate), the \emph{level places}
are the chosen places and the places of $Q$. Put $\mathfrak a=\mathfrak a_0/\pi_M$, generated by the idele
$\alpha/\bar\beta_M$, where $\beta_M$ generates $(\bar\pi_M)$ and is $1$ off the chosen places, and let
$\pi_N\in\OO_E$ with $\pi_N\bar\pi_N=N$ (\cref{def:data}); the places dividing $\pi_N$ are split of
degree one above $N$, one in each conjugate pair, and there are $f$ of them.
\lean{New.Data.TameChar, New.Data.levelPlaces, New.Data.normQ_mem_and_notMem_of_mem_Q, New.Data.twistModulus, New.Data.nonempty_modulus_places, New.Data.chosenIdele, New.Data.valued_chosenIdele, New.Data.chosenIdele_apply_of_not_isChosen, New.Data.ideleA, New.Data.piNIdele, New.Data.isSplitSquarefree_piNIdele, New.Data.latticeScale, New.Data.piN_ne_zero, New.Data.piNPlaces, New.Data.mem_piNPlaces, New.Data.star_mem_piNPlaces_iff, New.Data.isSplitLevel_piNPlaces, New.Data.card_piNPlaces}

\begin{definition}\label{def:spaces-Y}
For $j<m$, $Y_j$ is the hermitian space (it exists by \cref{lem:spaces-Y}) of rank $r+jt$ with Gram matrix the identity on the indices of
$X_j$ and antidiagonal on a string of $2\varrho+1-j$ further vectors, with entries $1$ except $-N$ at the
middle vector if there is one; its lattice is spanned at the finite places by the graded basis built from
$\mathfrak a$, $\pi_N$ and $(\mathfrak a/\bar{\mathfrak a})^{\lceil(m-j)/2\rceil}$, up to an integral change of
basis that is trivial at the chosen places. For $j\ge m$, $Y_j$ is the standard definite space. The space
$W_j$ is the diagonal space of rank $r$ whose $i$-th sign is $-1$ when the number of $i$ is at least
$k+j-1$.
\end{definition}
\lean{New.Data.indexEquivY, New.Data.exists_space_isStd_of_le_and_gram_eq_of_lt, New.Data.spaceY, New.Data.isStd_spaceY_of_le, New.Data.spaceY_gram_eq, New.Data.exists_spaceY_xFin_eq, New.Data.isStd_spaceY_last, New.Data.spaceW, New.gradedGram, New.gradedLatticeBasis}

\begin{lemma}[The spaces $Y_j$ exist]\label{lem:spaces-Y}
For $j<m$ there is a hermitian space with the signs of $Y_j$ whose Gram matrix is the graded Gram matrix of \cref{def:spaces-Y} and whose lattice basis is the graded basis times an integral change of basis that reduces to $1$ at every chosen place; for $j\ge m$ the standard definite space serves.
\end{lemma}

\begin{proof}
At an infinite place the graded Gram matrix is the identity on the $n_j$ indices of $X_j$ and an antidiagonal hermitian form on a string of $2\varrho+1-j$ vectors, whose number of negative signs is half the length of the string, rounded up (the antidiagonal pairs are hyperbolic, and the middle entry $-N$ is negative); this is the number of
minus signs of $Y_j$, so at each infinite place there is a frame for the Gram matrix with the required signs. At the finite places the lattice with the graded basis is unimodular, as the scalings by $\mathfrak a$, $\pi_N$ and $(\mathfrak a/\bar{\mathfrak a})^{\lceil(m-j)/2\rceil}$ are matched by their conjugates on the hyperbolic pairs and $N=\pi_N\bar\pi_N$ at the
middle vector; a unimodular hermitian lattice over the integers of a local field split over the base has an orthonormal basis $Ll$ with $l$ integral. The chosen places are split, so there the integral unitary group is $\GL_r$ of the local integers, which maps onto $\GL_r$ of the residue field; correcting $l$ by the integral finite unitary element that lifts the inverse reductions of $l$ at the chosen places and is $1$ elsewhere gives a change of basis that reduces to $1$
at the chosen places.
\end{proof}

The \emph{type} of forms on $Y_j$ (or $W_j$) is the product over the infinite places of the discrete
series with doubled parameter $2\varsigma_\tau$ on the coordinates of $Y_0$ (resp.\ the parameter of the
node $(0,j)$), with the signs of the space. Forms of \emph{principal level} are those fixed by the integral
points that reduce to $1$ at all chosen places.

\begin{definition}[Target]\label{def:target}
For a space $V$ of rank $r$ with signs $s$ for which $2\varsigma$ has gap $\Delta$, let $\mathcal A(V)$ be the space
of forms on $\U(V)$ of type $2\varsigma$ and principal level. The group $\bar G$ acts on $\mathcal A(V)$ through
integral lifts. The \emph{good forms} are $e_0\mathcal A(V)$, and the \emph{target} is $\mathcal T=e_0\mathcal
A(Y_0)$, of dimension $\dimT$.
\end{definition}
\lean{New.Data.principalForms, New.Data.principalRep, New.Data.goodForms, New.Data.targetForms, New.Data.targetDim, New.Data.hasGap_signsY_paramW, New.Data.hasGap_paramW, New.Data.isCuspKernel_typeKernel_paramW}

\begin{proposition}\label{prop:target-finite}
For the signs of $Y_0$ and of each $W_j$, the doubled target parameter has gap $\Delta$ at every infinite
place; the product of the discrete series kernels is a cusp kernel of order $\Delta/2$, and the space of
forms of principal level is finite-dimensional.
\end{proposition}

\begin{proof}
For $W_j$ the sign of the index numbered $p$ is $-1$ exactly when $p\ge k+j-1$; by the position of the target entries (proof of \cref{prop:grids}) the entries of sign $+1$ lie at least $\Delta/2$ above the centre $-\kappa_j$ and those of sign $-1$ at least $\Delta/2$ below it, so entries at indices of opposite sign differ by at least $\Delta$; the
entries are distinct integers of the right parity. For $Y_0$ the signs are those of the node $(0,0)$ of grid $Y$, and the gap is \cref{prop:grids}(b). A product of discrete series kernels whose parameters have gap $500r^3+\Delta/2$ is a cusp kernel of order $\Delta/2$ (\cref{ss:B-discrete-series}), and $500r^3\le\Delta/2=r^8$; so gap $\Delta$
suffices. Forms of fixed level and of a type whose kernel is a cusp kernel form a finite-dimensional space (\cref{ss:B-discrete-series}).
\end{proof}

\subsection{Descent pairs}\label{ss:descent-pairs}
A \emph{descent pair} consists of level places $M$, $Q$, a hermitian space $W$ of rank $r_W$ with signs,
an embedding of its basis indices into those of the definite standard space $V=I_n$ of rank $n>r_W$, a
numbering of the basis vectors of $W$, column counts $k^+(\tau,i)$, $k^-(\tau,i)$, and a character $\mu$ of
$\U(1)(\Ad)$ with weight and tame part, trivial off $M\cup Q$. Its forms on $V$ have the highest weight with
$k^+(\tau,i)+k^-(\tau,n-i)$ columns of height $i$ and the determinant power $-\sum_ik^-(\tau,i)$, and level
the integral points fixing the embedded basis vectors modulo $M$ and preserving the span of the others
modulo $Q$, with the character $\prod_{w\in Q}\psi_w^{-1}(\det g_{00})$. The \emph{block datum} $\Psi_{\rm bl}$
is the function of matrices modulo $MQ$ that is $\prod_{w\in Q}\psi_w(\det X_w|_{\rm incl})$ if $X_w$ is
the inclusion matrix at every $w\in M$, and $0$ otherwise; $\Psi_{\rm bl}\otimes\mathrm{vac}$ is a finite
datum on $\Hom(W,V)$. The \emph{normalised descent} of a form $\Xi$ on $V$ is the function
$g\mapsto\sum_h\overline{\theta(\omega(g,h)(v_{P_{\bar\xi}}\otimes\Psi_{\rm bl}\otimes\mathrm{vac}))}$ on
$\U(W)(\Ad)$, the class sum over the level of $V$ applied to $\Xi(h)$, where $P_\xi$ is the Fock polynomial of a
weight vector $\xi$.
\lean{New.DescentPair, New.DescentPair.levelGroup, New.DescentPair.residueBlockDatum, New.DescentPair.columnCount, New.DescentPair.detExp, New.DescentPair.residueLevelChar, New.DescentPair.residueLevelChar_apply, New.DescentPair.residueLevelChar_firstBlockHom_conj, New.DescentPair.levelChar, New.DescentPair.FormV, New.DescentPair.chosenGLRep, New.DescentPair.formAction, New.DescentPair.tensorPoly, New.DescentPair.tensorPoly_vecMulVec, New.DescentPair.fockPoly, New.DescentPair.charW, New.DescentPair.charV, New.DescentPair.pairThetaKernel, New.DescentPair.blockDatum, New.DescentPair.fockDatum, New.DescentPair.conjKernel, New.DescentPair.normalizedDescent, New.DescentPair.heckePolyOnForms, New.DescentPair.heckePolyOnForms_eq_smul, New.DescentPair.rankDiff, New.DescentPair.liftHeckeRoot, New.DescentPair.HasLiftHeckePolynomial, New.LevelPlaces.ChosenGL, New.firstBlockHom, New.firstBlockHom_apply_inl, New.firstBlockHom_apply_inr, New.descentResidueLevel, New.mem_descentResidueLevel_iff, New.firstBlockHom_conj_apply_inr, New.firstBlockHom_conj_mem_descentResidueLevel}

\begin{proposition}[Descent pairs]\label{prop:descent-pairs}
Let $O$ be a descent pair and $l$ a doubled parameter on $W$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Psi_{\rm bl}\otimes\mathrm{vac}$ is the sum over $A\in\prod_{w\in Q}\GL(\F_w)$ of the translates, by
lifts of $A^{-1}$, of $\Psi^1\otimes\mathrm{vac}$, where $\Psi^1$ is the indicator of the matrices that are
the inclusion at $M$ and whose embedded rows are the identity at $Q$. Integral points $(k,k')$ whose
reductions are related by $k'=\mathrm{diag}(k,1)j$ at $M$ and $k'=j$ at $Q$, with $j$ in the residue level,
multiply it by $(\prod_M\psi_w(\det k))^{-1}$ times the level character of $j$.
\item If $l$ \emph{fits} $O$ (the parameters $l$ on $W$ and $l'$ on $V$ satisfy the block rule for the
weights $r_-$ and $\lfloor n/2\rfloor+$the weight of $\mu$, the numbering lists the vectors of each sign by
decreasing $\pm l$, and $k^\pm(\tau,i)=0$ for $i$ above the number of signs $\pm$), then the Fock polynomial of
the highest vector of $l'$ is the product over $\tau$ of products of leading minors (staircases), each a joint
harmonic for the dual pair, and the corresponding Fock vector is an edge between the types $l$ and $l'$.
\item The normalised descent of $\Xi$ is $\dim\cdot[K_0:\mathrm{level}]$ times the conjugate of the lift from $V$
to $W$, by the datum of the highest vector, of the conjugate of $\Xi$.
\end{enumerate}
\end{proposition}
\lean{New.LevelPlaces.TwistGL, New.LevelPlaces.twistResidue, New.LevelPlaces.twistResidue_inl, New.LevelPlaces.twistResidue_inr, New.LevelPlaces.twistResidueLift, New.LevelPlaces.reduceFamily_twistResidueLift, New.LevelPlaces.reduceAt_twistResidueLift_inl, New.LevelPlaces.reduceAt_twistResidueLift_inr, New.DescentPair.identityBlockIndicator, New.DescentPair.charV_detFin_eq_prod, New.DescentPair.residueBlockDatum_eq_sum, New.DescentPair.blockDatum_eq_sum_modDatum, New.DescentPair.residueBlockDatum_inv_mul_mul, New.DescentPair.omega_blockDatum_eq_smul, New.DescentPair.paramV, New.DescentPair.isHCParam_paramV, New.DescentPair.FitsParams, New.fockRowSubst, New.realPairWeil_one_polyVector, New.fockRowSubst_fockLetters, New.realPairWeil_fockLetters, New.DescentPair.fockRowSubst_tensorPoly, New.DescentPair.realPairWeil_fockPoly, New.DescentPair.productOfMinors, New.DescentPair.decreasingPosition_paramV, New.DescentPair.fockPoly_highestVector, New.DescentPair.FitsParams.isJointHighest_productOfMinors, New.DescentPair.FitsParams.lowestKType_eq_staircaseWeight, New.DescentPair.FitsParams.isJointHarmonic_productOfMinors, New.DescentPair.FitsParams.exists_isJointHarmonic, New.DescentPair.FitsParams.isEdge, New.DescentPair.omega_fockDatum_star, New.DescentPair.conjKernel_equivariant, New.DescentPair.normalizedDescent_eq_smul_star_lift_swap, New.LevelPlaces.ker_reductionGL_eq, New.LevelPlaces.card_levelModulus_residueRing, New.LevelPlaces.card_GL_levelModulus}

\begin{proof}
(a) For a family $X$ of residue matrices that is the inclusion at $M$, $\prod_Q\psi_w(\det X_w|_{\rm incl})$ is the sum over the families $A$ of invertible matrices at $Q$ of $\prod_Q\psi_w(\det A_w)$ times the indicator that the embedded rows of $X$ are $A$; and the indicator for $A$ is the indicator for the identity moved by a lift of
$A^{-1}$, which reduces to $1$ at $M$ and to $A^{-1}$ at $Q$. The scalar by which the Weil action of the lift multiplies the finite datum is the inverse of the character of $\det$ of the lift, which is $\prod_Q\psi_w(\det A_w)$; this gives the sum. For the action of the level, the finite Weil action of an integral point $(k,k')$ is the
substitution $X\mapsto k'^{-1}Xk$ of the reductions times the values of the characters at the determinants. At $M$ the element $j$ fixes the inclusion matrix and $\mathrm{diag}(k,1)\,\mathrm{incl}=\mathrm{incl}\,k$, so the support is preserved; at $Q$ the embedded rows of $j^{-1}Xk$ are the corner of $j^{-1}$ times those of $X$
times $k$. The characters at $Q$ cancel against those of the substitution, and the character of $\U(W)$ is trivial on integral points; what remains is $(\prod_M\psi_w(\det k))^{-1}$ times the level character of $j$.

(b) The highest vector of the weight with $k^\pm$ columns goes, under the Fock polynomial map, to the product over $\tau$ of the products of the leading $p\times p$ minors of the Fock variables, with the rows ordered by decreasing $\pm l'$ and the columns of each sign by the numbering, to the powers $k^+(\tau,p)$ and $k^-(\tau,p)$: an
evaluation vector gives a product of powers of minors, and the Cartan embedding of the mixed weight into the tensor product of the two Weyl modules sends the highest vector to a tensor of two evaluation vectors. Such a staircase is highest for the rows, of the lowest $K$-type of $l'$, and for the columns, of the staircase weight;
it is harmonic on both sides, as its minors are. When $l$ fits $O$, the block rule produces a joint harmonic for the two lowest $K$-types (\cref{ss:B-discrete-series}), which spans the polynomials with these properties, so the lowest $K$-type of $-l$ is the staircase weight and the staircase is a joint harmonic. A joint harmonic
between the two discrete series types is a half edge in both directions, that is, an edge.

(c) The normalised descent is, at $g$, the class sum over the level of $V$ of the conjugate kernel applied to $\Xi(h)$. By the equivariance of the conjugate kernel under rational points and the level (the real points act on the Fock vector through the conjugate Weyl representation, and the level multiplies the block datum by the
level character), the function $h\mapsto$ (kernel at $(g,h)$ applied to $\Xi(h)$) is invariant under the level, so the class sum is $[K_0:\mathrm{level}]$ times the integral over the finite points. Expanding $\Xi(h)$ in a basis of the Weyl module and using the invariance under the real points of $\U(V)$, the sum of the data
$v_{P_{\bar\xi}}\otimes\xi$ over the basis collapses to $\dim$ times the datum of the highest vector; the result is the conjugate of the lift from $V$ to $W$ of the conjugate form by that datum.
\end{proof}

For $1\le j\le m$ the $j$-th \emph{descent pair} $(W_j,V_j)$ has $W=W_j$, $V=I_{r+t}$, the character
$\mu^0_j\vartheta^j$ of weight $-\kappa_j$, the numbering of \cref{ss:target} (reversed on the minus signs), and
the column counts $k^+(\tau,i)=(\varsigma(i-1)-\max(\varsigma(i),\frac{t-1}2-\kappa_j)-1)_+$ and
$k^-(\tau,i)=(\min(\varsigma(r-i-1),-\kappa_j-\frac{t-1}2)-\varsigma(r-i)-1)_+$.
\lean{New.Data.descentPair, New.Data.chainChar, New.Data.liftChar, New.Data.liftTamePart, New.Data.hasWeight_liftChar}

\begin{proposition}\label{prop:descent-pair-fits}
For $1\le j\le m$, $W_j$ has $m-j$ minus signs, the doubled parameter of forms on $V_j$ at $\tau$ is, after the
shift by $2(m-j+\kappa_j-\lfloor r/2\rfloor)-1$, the sequence $2\varsigma_p$ ($p<k+j-1$), the doubled block of length
$t$ centred at $-\kappa_j$, and $2\varsigma_{p-t}$; it lists $2\lambda_{\{-\kappa_j\}}$ for the centre system with
stem $\{2\varsigma\}$ and the single down centre $-\kappa_j$; and the target parameter fits the $j$-th descent pair.
\end{proposition}
\lean{New.Data.card_Y_le, New.Data.isHCParam_paramY, New.Data.card_rowIndex_sum_fin, New.Data.card_filter_basisNumber, New.Data.paramW_lt_iff, New.Data.negCount_signsW, New.Data.sum_Ioo_posRank_columnCount_descentPair, New.Data.hcParameter_descentPair, New.Data.descentCentres, New.Data.descentCentres_centre, New.Data.sign_descentCentres, New.Data.isParam_paramW, New.Data.hcParameter_descentPair_sub, New.Data.isParam_paramV, New.Data.paramsCorrespond_descentPair, New.Data.fitsParams_descentPair, New.Data.posRank}

\begin{proof}
Write $a=k+j-1$ (the number of plus signs of $W_j$), $w=\kappa_j(\tau)$ and $\varsigma=\varsigma_\tau$. \emph{Signs.} The index numbered $p$ has sign $-1$ exactly when $p\ge a$, so there are $r-a=m-j$ minus signs.

\emph{The parameter on $V_j$.} The doubled Harish-Chandra parameter of a weight of rank $N=r+t$ has the steps $\lambda_p-\lambda_{p+1}=2+2\,\mathrm{cols}(p+1)$, where $\mathrm{cols}(i)=k^+(\tau,i)+k^-(\tau,N-i)$. As $\varsigma_q+w\ge\Delta/2$ for $q<a$, $\varsigma_q+w\le-\Delta/2$ for $q\ge a$, and $t/2<\Delta/2$, the maxima, minima and positive parts in
the column counts are decided: $k^+(\tau,i)=\varsigma_{i-1}-\varsigma_i-1$ for $i<a$, $k^+(\tau,a)=\varsigma_{a-1}+w-\frac{t-1}2-1$, and $k^+(\tau,i)=0$ for $i>a$; and $k^-(\tau,N-i)$ is $0$ for $a\le i<a+t$, $-w-\frac{t-1}2-\varsigma_a-1$ for $i=a+t$, and $\varsigma_{i-1-t}-\varsigma_{i-t}-1$ for $i>a+t$. Hence the steps of the parameter
are those of the list $L=(\varsigma_0+w,\dots,\varsigma_{a-1}+w,\frac{t-1}2,\frac{t-3}2,\dots,-\frac{t-1}2,\varsigma_a+w,\dots,\varsigma_{r-1}+w)$, doubled: inside the string the steps are $2$, which is no column. The level is fixed by the determinant power $-\sum_ik^-(\tau,i)$: the columns above height $a$, which all come from $k^-$, cancel it,
and the entry $p$ of the parameter is $r-2a+2L_p$. Lowering by $2u-1$ with $u=m-j+w-\lfloor r/2\rfloor$, and using $r-2a=2(m-j)-r$, the entries become $2\varsigma_p$ for $p<a$, the doubled block $-2w+t-1-2(p-a)$ of length $t$ centred at $-w$ for $a\le p<a+t$, and $2\varsigma_{p-t}$ for $p\ge a+t$.

\emph{Centre systems.} Take the stem $\{2\varsigma_p\}$ and the single down centre $-w$ of length $t$. Without the block, the sign of an entry is $-1$ exactly when the centre counts for it, that is, when $\varsigma_p<-w$, i.e.\ $p\ge a$: this is the sign of $W_j$. With the block every sign is $+1$, as on the definite $V_j$. Hence $2\varsigma$
on $W_j$ lists $2\lambda_\emptyset$, and the parameter on $V_j$ lowered by $2u$, whose entries raised by the lowering $1$ are those of the stem and the block, lists $2\lambda_{\{-w\}}$, both with common sign $1$; the separation is that of \cref{prop:grids}(b). \Cref{prop:insert-block}(c) gives the block rule for the down centre $-w$, with the weights $-w+\lfloor r/2\rfloor$ and $-w+\lfloor(r+t)/2\rfloor$; raising the first
weight by $u$ undoes the shift and gives the weights $m-j$, the number of minus signs, and $\lfloor(r+t)/2\rfloor-\kappa_j$.

\emph{Fitting.} The numbering lists the plus vectors by decreasing $\varsigma$ and the minus vectors by increasing $\varsigma$, that is by decreasing $\pm\varsigma$; and $k^+(\tau,i)=0$ for $i>a$, the number of plus signs, and $k^-(\tau,i)=0$ for $i>r-a$, the number of minus signs, by the formulas above.
\end{proof}

\section{Chains of lifts, the composite lift and the Poincar\'e map}\label{sec:chains}

This section defines the two maps whose comparison is the seesaw identity: the \emph{lower chain}
$\iota_\mu$, a chain of $m$ theta lifts from the target forms on $Y_0$ to forms on $Y_m$, and the
\emph{composite lift} $B_\vartheta$, a combination of chains of theta lifts $X_0\to X_1\to\dots\to X_m$ of source
forms, restricted to $Y_m$; and the Poincar\'e map $\mathcal P$ from source forms to forms on $Y_0$. The
theta kernels used here are those of \cref{ss:B-weil}; for definite spaces they are reviewed in
\cref{sec:kernels}.

\subsection{Chains of theta lifts}\label{ss:chain-lifts}
Let $n_0,n_1,\dots$ be finite index sets, $K_j$ open compact subgroups of the finite adelic unitary groups
$\U_{n_j}(\Ad_{\mathrm f})$ of the standard definite spaces, and for each $j$ a \emph{theta kernel} $k_j$ from
algebraic forms of stage $j$ (weight with $\kappa(\tau,h)$ columns and determinant power $e_j(\tau)$, level
$K_j$) to algebraic forms of stage $j+1$: a space $S_j$ of data, an action $\omega$ of
$\U_{n_j}(\Ad_{\mathrm f})\times\U_{n_{j+1}}(\Ad_{\mathrm f})$ on $S_j$, and a linear map $\mathrm{jet}$ sending a
datum to a linear map between the Weyl modules, such that the lift
\[
  (k_j(\Phi)\varphi)(g')=\sum_{g}\mathrm{jet}\bigl(\omega(g,g')\Phi\bigr)\,\varphi(g),
\]
the sum over the double cosets of the level, is an algebraic form of stage $j+1$. The \emph{chain} with data
$\Phi_0,\Phi_1,\dots$ is $\mathrm{chain}_j=k_{j-1}(\Phi_{j-1})\circ\dots\circ k_0(\Phi_0)$; it extends to a linear
map on the tensor product $S_{j-1}\otimes\dots\otimes S_0$.
\lean{New.Kernel, New.Kernel.lift, New.chain, New.TensorChain, New.TensorChain.lift, New.TensorChain.map, New.doubleLiftChain, New.twoKernelAction, New.kernelProduct, New.kernelProduct_succ, New.classPoints, New.classPoints_of_le, New.sum_classPoints_succ}

\begin{proposition}[Chains]\label{prop:chains}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{(Equivariance.)} Moving each factor $j$ of a tensor of data by $\omega(a_j,a_{j+1})$ and the form by
$a_0$ moves the chain by $a_m$. If $\omega(z_i,z_{i+1})=1$ for all $i$ and $\omega(1,z_{j+1})$ fixes the tensor
on factor $j$, then the chain does not see the translation of the form by $z_0$.
\item \emph{(Linearity.)} The value at $g$ of the chain of a form is a linear function of the pure tensor of the
data.
\item \emph{(Plain sums.)} Let $\sum_xL_x\otimes\Phi_x$ be \emph{jointly invariant}: unchanged when $a_j\in K_j$
($j<m$, $a_m=1$) move each $\Phi_{x,j}$ by $\omega(a_j,a_{j+1})$. If the levels $K_j$, $j<m$, are \emph{free}
(the stabilisers of the cosets $gK_j$ in the rational unitary group are trivial), then for a form $\varphi$ of
level $K_0$
\[
  \sum_xL_x\bigl(\mathrm{chain}(\Phi_x)\varphi(g_m)\bigr)
  =\sum_{c}\sum_xL_x\bigl(\mathrm{jet}(\Phi_{x,m-1})\circ\dots\circ\mathrm{jet}(\Phi_{x,0})\,\varphi\bigr),
\]
the outer sum over tuples of double cosets, each factor moved by the representatives (the \emph{kernel
product}). Consequently any property of vectors preserved by every kernel and satisfied by the values of
$\varphi$ holds termwise, and a multiplicative size bound on each kernel bounds the kernel product by the product
of the bounds.
\end{enumerate}
\end{proposition}
\lean{New.TensorChain.lift_kernelLift_map_omega, New.TensorChain.lift_algFormRep_of_map_eq, New.chain_equivariant, New.exists_linearMap_chain_eq_apply_pure, New.IsJointlyInvariant, New.IsJointlyInvariant.sum_chain_eq_sum_kernelProduct, New.kernelProduct_induction, New.apply_kernelProduct_le_prod_mul, New.IsJointlyInvariant.sum_chain_mem_nsmul}

\begin{proof}
(a) Each lift is equivariant: $k(\omega(a,a')\Phi)(a\varphi)=a'\,k(\Phi)\varphi$, because $\omega$ is a representation, the double coset sum is invariant under translation and $\mathrm{jet}$ intertwines. For a tensor of length $0$ (a scalar) the claim is the translation of $\varphi$; for a longer tensor both sides are linear in the tensor, and on a
pure tensor $s\otimes r$ the claim follows from the claim for $r$ and the equivariance of the last lift. For the second claim, $\omega(1,z_{j+1})$ on factor $j$ is, as all $\omega(z_i,z_{i+1})$ are trivial, the joint action of the tuple that is $z_i^{-1}$ up to stage $j$ and $1$ after it; by the first claim this moves the chain by $1$ at the
end and the form by $z_0^{-1}$.

(b) The value at $g$ of the chain is obtained by applying the lifts one after the other; each lift is linear in its datum, so the value is the image of the pure tensor $\Phi_{j-1}\otimes\dots\otimes\Phi_0$ under the linear map that the chain defines on the tensor product, followed by evaluation at $g$.

(c) Induct on the length of the chain, integrating one variable at a time. The last lift is the integral over $\U(\Ad_{\mathrm f})$ of the integrand
\[a\mapsto\sum_xL_x\bigl(\mathrm{jet}(\omega(a,g_m)\Phi_{x,m-1})\,\mathrm{chain}_{m-1}(\Phi_x)\varphi(a)\bigr),\]
which is left invariant under the rational points and, by joint invariance for an element
$b\in K_{m-1}$ placed in slot $m-1$ alone, right invariant under $K_{m-1}$. As the level is free, each double coset $\Gamma aK_{m-1}$ has volume $1$ for the counting normalisation, so the integral is the sum over $\Gamma\backslash\U(\Ad_{\mathrm f})/K_{m-1}$ of the values at the representatives, and each value is a shorter chain whose last
kernel has been absorbed into the coefficients $L_x$. The induction gives the sum over tuples of double cosets of the kernel products, factor $j$ being $\mathrm{jet}$ of $\Phi_{x,j}$ moved by the pair of representatives. If a property of vectors holds for the values of $\varphi$ and is preserved by every kernel, it holds for every kernel
product, by induction on the number of factors; and if each kernel multiplies a size by at most $r_j$, the kernel product has size at most $\prod_jr_j$ times the size of the values of $\varphi$.
\end{proof}

\begin{proposition}[Free levels]\label{prop:free-levels}
For an index set of rank at most $2n_m$ and $K\subseteq K_0$ reducing to $1$ at the chosen places (\emph{the
chosen level}), all stabilisers $\Gamma\cap gKg^{-1}$ are trivial; the same holds in rank at most $4n_m$ if
$K$ reduces to $1$ at the chosen places above one of $p_0,p_1$. For every integral level in rank at most
$2n_m$, the stabilisers have order dividing $\#\prod_w\GL_{rt}(\F_w)$, whose logarithm is at most $x^{32}$.
\end{proposition}
\lean{New.Data.nonempty_infinitePlace_equiv_chosenPlace, New.Data.chosenEquiv, New.Data.card_chosenPlace, New.Data.v_N_eq_exp_neg_one, New.Data.piN_mul_star_eq_N_mul_one, New.Data.intValuation_piN, New.Data.intValuation_piM, New.Data.chosenGroupOrder, New.Data.prod_q_chosenPlace, New.Data.card_GL_resField_eq_card_GL_zmod, New.Data.card_pi_GL_chosenPlace, New.Data.chosenLevel, New.Data.isChosen_star_iff, New.Data.card_GL_dvd_chosenGroupOrder, New.Data.isConjApart_chosenPlace, New.Data.range_chosenPlace, New.Data.principalLevel_le_chosenLevel, New.Data.classAut_eq_bot_of_le_levelOf_chosenPlace, New.Data.classAut_eq_bot_of_le_chosenLevel, New.Data.card_classAut_dvd_chosenGroupOrder, New.Data.IsChosen.not_star, New.Data.chiMLocal_zpow_ne_one_iff_isChosen, New.Data.log_chosenGroupOrder_le, New.classAut}

\begin{lemma}[Minkowski for definite unitary groups]\label{lem:minkowski-unitary}
Let $E$ be a CM field with at least two infinite places, $V$ the standard definite hermitian space of rank $n$, and $w_1,\dots,w_s$ distinct finite places with $\prod_i\Nm w_i>(2n)^{[E:\Q]}$. If $K$ is a subgroup of the integral finite adelic unitary group whose elements reduce to $1$ modulo every $w_i$, then for every $g$ the stabiliser
$\Gamma\cap gKg^{-1}$ of the coset $gK$ in the rational unitary group is trivial.
\end{lemma}
\lean{New.Variety.classAut_eq_bot, New.Variety.eq_one_of_reduceAt_eq_one}

\begin{proof}
Let $\gamma\in\Gamma\cap gKg^{-1}$. Then $g^{-1}\gamma g\equiv1$ modulo the kernel $J$ of the reduction at all $w_i$, and $J$ meets $\OO_E$ in $\prod_iw_i$; hence the number $\tr(\gamma-1)=\tr(g^{-1}\gamma g-1)$, an integer of $E$ ($\gamma$ is integral, lying in a compact open subgroup), lies in $\prod_iw_i$. At each infinite place $v$ the image of $\gamma$ is
unitary for the positive definite form, so its entries have modulus at most $1$ and $\abs{v(\tr(\gamma-1))}\le2n$. If $\tr(\gamma-1)\ne0$, its norm would be at least $\prod_i\Nm w_i$ and at most $(2n)^{[E:\Q]}$, a contradiction. Hence $\tr\gamma=n$, and $\tr\bigl((\gamma-1)^{\mathsf H}(\gamma-1)\bigr)=2n-2\re\tr\gamma=0$ at any infinite place: $\gamma=1$.
\end{proof}

\begin{proof}[Proof of \cref{prop:free-levels}]
The chosen places above $p_i$ are $f$ in number, each of norm $p_i$, and $[E:\Q]=2f$; so \cref{lem:minkowski-unitary} applies to an index set of rank $n\le4n_m$ as soon as $p_i>(2n)^2$, which holds because $p_i\ge b^{10}$ and $n_m\le40r^2$ (\cref{prop:sizes}). Levels reducing to $1$ at all chosen places reduce to $1$ at those above
$p_0$. For an integral level $K$ and rank at most $2n_m$, conjugate by $g^{-1}$ into $K\subseteq K_0$ and reduce at the chosen places: the kernel of the reduction on $\Gamma\cap gKg^{-1}$ lies in the stabiliser for the chosen level, which is trivial, so the stabiliser embeds into $\prod_w\GL_n(\F_w)$; as $n\le\mathrm r\mathrm t$, the embedding
$h\mapsto\mathrm{diag}(h,1)$ shows that its order divides $\prod_w\#\GL_{\mathrm r\mathrm t}(\F_w)$, the chosen group order. A group $\GL_l$ over a field with $q$ elements has at most $q^{l^2}$ elements, so the logarithm of the chosen group order is at most $f(\mathrm r\mathrm t)^2\log M\le x^{32}$ by \cref{prop:sizes}.
\end{proof}

\subsection{Lift laws modulo the level}\label{ss:lift-laws}
Let $P$ consist of one place of each conjugate pair above the level $N$; these places are split of degree
one, and $N$ is a uniformiser at each (\cref{lem:chosen}). At $P$ we work in bases adapted to a marked lattice:
a lattice $L$ with a vector $\varepsilon\in L/NL$ nonzero at every place, written as the last basis vector. The
\emph{mirabolic} group is the stabiliser of $(L,\varepsilon)$, and $D=\mathrm{diag}(1,\dots,1,N^{-1})$ takes $L$ to
$L^+=L+\OO\varepsilon/N$. For matrices $T$ at $P$ define
\begin{itemize}[leftmargin=1.5em]
\item the \emph{direct datum} $\mathbf1[T\text{ integral},\ T\varepsilon\equiv\varepsilon']$;
\item the \emph{mirror datum} $\mathbf1[T\text{ integral}]\,\psi_N(T_{\rm corner})$, with $\psi_N(c)=\psi(-c/N)$;
\item the \emph{glued datum} of a pair $(T,R)$: $\psi_N$ of the corner entry of $RT$ on integral pairs;
\item the operator $\mathrm{Up}=\pi(D)\sum_y\psi_N(y_{\rm last})\pi(k_y)$, the sum over the vectors $y$ modulo $N$
with unit last entry and $k_y$ an integral matrix with last row and last column $y$.
\end{itemize}
A vector is \emph{ramified} if at each $w\in P$ it is $\psi-x\psi$ for an integral unit scalar $x$ that is $1$
modulo $N$ off $w$. A lift $L(\Psi)\colon\pi\to\pi'$, linear in the datum $\Psi$, obeys the \emph{lift law} with
factor $\gamma$ if integral invertible matrices move freely between the datum and the two representations,
and $\pi'(D)L(\text{last-row datum})=\gamma\,L(\text{direct datum})\pi(D)$.
\lean{New.IsSplitLevel, New.residueOverN, New.residueOverN_apply, New.idem_mul_residueOverN, New.IsSplitLevel.diagN, New.IsSplitLevel.residueEquiv, New.IsSplitLevel.reduction, New.IsSplitLevel.reduction_eq_iff, New.IsSplitLevel.reduction_surjective, New.IsSplitLevel.inclGL, New.IsSplitLevel.reductionGL, New.IsSplitLevel.liftGL, New.IsSplitLevel.reductionGL_liftGL, New.IsSplitLevel.diagNInv, New.IsSplitLevel.psiN, New.IsSplitLevel.lastBasisVector, New.IsSplitLevel.exists_GL_last_col_and_row, New.IsSplitLevel.lastRowColGL, New.IsSplitLevel.lastRowColGL_col_and_row, New.IsSplitLevel.lastRowColGL_smul_lastBasisVector, New.IsSplitLevel.lastBasisVector_vecMul_lastRowColGL, New.IsSplitLevel.upOperator, New.IsSplitLevel.mirabolic, New.IsSplitLevel.mem_mirabolic, New.IsSplitLevel.ramified, New.IsSplitLevel.liftFn, New.IsSplitLevel.liftFn_comp_mul, New.IsSplitLevel.liftFn_inclGL, New.IsSplitLevel.lastRowDatum, New.IsSplitLevel.lastColDatum, New.IsSplitLevel.charDatum, New.IsSplitLevel.directDatum, New.IsSplitLevel.mirrorDatum, New.IsSplitLevel.gluedDatum, New.IsSplitLevel.gluedDatum_eq_sum, New.IsSplitLevel.primitiveVectors, New.IsSplitLevel.LiftLaw}

\begin{theorem}[All lifts become direct]\label{thm:lift-laws}
Let the lifts obey the lift law and let $\varphi$ be ramified.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Integral matrices and the mirabolic group fix the direct and the mirror data; $\mathrm{Up}$ preserves the
mirabolic invariants, commutes with every endomorphism commuting with the representation, and preserves
ramified vectors.
\item A lift by a datum that is invariant under the unit scalars supported at one place annihilates $\varphi$;
in particular the mirror lift may be restricted to unit corner entries.
\item $\pi'(D)L(\text{mirror})\varphi=\mathrm{Up}\,L(\text{direct})\varphi=\gamma\,L(\text{direct})\mathrm{Up}\,\varphi$.
\item The glued double lift $\sum_yL'(\psi_N\langle\cdot,y\rangle)L(\mathbf1[\text{last column }y])\varphi$ is the
number of primitive vectors times $L'(\text{mirror})L(\text{direct})\varphi$; moved by $D$ it is a scalar times
two direct lifts of $\mathrm{Up}\,\varphi$.
\item For a chain, the composite of $p$ glued double lifts takes $\varphi$ to
\[
  \prod_{i<p}\Bigl(d_i\cdot\#\{\text{primitive vectors}\}\cdot\prod_{l<2i+2}\gamma_l\Bigr)
\]
times the composite of $2p$ direct lifts of $\mathrm{Up}^p\varphi$.
\end{enumerate}
\end{theorem}
\lean{New.IsSplitLevel.reduction_eq_zero_iff, New.IsSplitLevel.reduction_eq_one_iff, New.IsSplitLevel.reduction_comp_eq_lastBasisVector_iff, New.IsSplitLevel.liftFn_indicator_apply, New.IsSplitLevel.lastRowDatum_apply, New.IsSplitLevel.directDatum_apply, New.IsSplitLevel.lastRowDatum_conj_diagNInv, New.IsSplitLevel.exists_inclGL_eq, New.IsSplitLevel.directDatum_ne_zero_of_mem_mirabolic, New.IsSplitLevel.exists_inclGL_eq_conj_diagNInv, New.IsSplitLevel.directDatum_mul_mul_of_mem_mirabolic, New.IsSplitLevel.mirrorDatum_mul_mul_of_mem_mirabolic, New.IsSplitLevel.mirabolic_fix_upOperator, New.IsSplitLevel.commute_upOperator, New.IsSplitLevel.scalar_commute_upOperator, New.IsSplitLevel.map_mem_ramified, New.IsSplitLevel.upOperator_mem_ramified, New.IsSplitLevel.upOperator_pow_mem_ramified, New.IsSplitLevel.liftFn_comp_eq_sum_smul, New.IsSplitLevel.exists_GL_smul_lastBasisVector, New.IsSplitLevel.LiftLaw.mem_ramified, New.IsSplitLevel.LiftLaw.apply_liftFn_eq_zero_of_smul_invariant, New.IsSplitLevel.LiftLaw.apply_liftFn_indicator_eq_zero, New.IsSplitLevel.LiftLaw.inclGL_lastColDatum, New.IsSplitLevel.LiftLaw.charDatum_inclGL, New.IsSplitLevel.LiftLaw.mirrorDatum_eq_unitCorner, New.IsSplitLevel.LiftLaw.mirror_eq_upOperator_direct, New.IsSplitLevel.LiftLaw.mirror_eq_direct_upOperator, New.IsSplitLevel.LiftLaw.upOperator_direct, New.IsSplitLevel.LiftLaw.sum_charDatum_lastColDatum, New.IsSplitLevel.LiftLaw.glued_eq_direct_direct_upOperator, New.IsSplitLevel.compUpTo_direct_mem_ramified, New.IsSplitLevel.upOperator_compUpTo_direct, New.IsSplitLevel.gluedLift, New.IsSplitLevel.compUpTo_gluedLift_eq_smul}

\begin{proof}
\emph{Valuations.} An integer at $P$ reduces to $0$ (resp.\ $1$) modulo $N$ exactly when $N$ divides it (resp.\ it minus $1$) at every place, and an integral vector is the last basis vector modulo $N$ exactly when $N$ divides its other entries and its last entry minus $1$. Hence the direct datum is the indicator of the integral $T$ whose last column is $\equiv\varepsilon$, and the
last-row datum that of the integral $T$ whose last row is $\equiv\varepsilon^{\mathsf T}$. Conjugation by $D$ multiplies the last row off the corner by $N$ and the last column off the corner by $N^{-1}$; hence $D^{-1}TD$ is integral with last row $\equiv\varepsilon^{\mathsf T}$ exactly if $T$ is integral with last column $\equiv\varepsilon$.

(a) If the lift by $\mathbf1[\cdot]$ of a function of matrices modulo $N$ is nonzero at $g$ and $g^{-1}$, then $g$ is integral invertible. For $g$, $h$ mirabolic, i.e.\ integral invertible with last column $\equiv\varepsilon$, the matrix $h^{-1}Tg$ is integral with last column $\equiv\varepsilon$ exactly when $T$ is; so the direct datum is invariant under
$T\mapsto h^{-1}Tg$. For the mirror datum read in the bases of $L$ and $L'^+$, $D^{-1}h^{-1}D$ is integral and fixes the last coordinate form modulo $N$, so the corner entry modulo $N$ is unchanged. For $g$ mirabolic, $k=D^{-1}gD$ is integral with last row $\equiv\varepsilon^{\mathsf T}$; both $k\,k_y$ and $k_{ky}$ have last column $ky$
modulo $N$, so they differ by a mirabolic element, and $g$ permutes the terms of the sum defining $\mathrm{Up}$ by $y\mapsto ky$, with $\psi_N$ of the last entry unchanged; so $\mathrm{Up}$ preserves the mirabolic invariants. An endomorphism commuting with all matrices commutes with every term; integral unit scalars commute with $\mathrm{Up}$,
and a map commuting with them preserves ramified vectors, since $\varphi=\psi-x\psi$ goes to $T\psi-xT\psi$.

(b) Let the datum be invariant under the unit scalars that are $1$ away from $w$, and $\varphi=\psi-x\psi$ with such an $x$. By the lift law the scalar $x$ moves through the datum, so the lifts of $\psi$ and $x\psi$ agree and the lift of $\varphi$ vanishes. If $r$ maps matrices modulo $N$ to vectors and commutes with scalars, and $y$ vanishes at $w$, the
datum $\mathbf1[r(T)=y]$ is invariant under these scalars. The mirror datum is $\psi_N$ of the corner entry $t$; sorting by $t$ modulo $N$, the terms with $t$ vanishing at some place die, so it may be restricted to unit corner entries.

(c) Sort the mirror datum, moved by $D$, by the last column $y$ of $T$ modulo $N$ (a datum is a sum over the values of a function with finitely many values of the indicators of its fibres). The terms whose $y$ vanishes at some place die by (b). For the others, $y$ has unit last entry (by (b), restricting to unit corner entries), and the term is the translate by
$k_y$, an integral invertible matrix with last column and last row $y$ modulo $N$, of the direct lift, times $\psi_N(y_{\rm last})$: this is $\mathrm{Up}\,L(\text{direct})\varphi$. Sorting instead by the last row $y$, the term is the lift by the last-row datum after $k_y$, and the lift law, which moves $D$ from the target to the source at the cost $\gamma$
and turns the last-row datum into the direct datum, gives $\gamma\,L(\text{direct})\mathrm{Up}\,\varphi$.

(d) The glued datum is $\sum_y\mathbf1[\text{last column of }T\equiv y]\cdot\psi_N(\langle r(R),y\rangle)$. A term whose $y$ vanishes at some place dies by (b). The integral invertible matrices act transitively on the primitive vectors (each is the image of $\varepsilon$ under an invertible matrix modulo $N$, assembled place by place), and an integral $k$
moves the term of $y$ to that of $ky$ by cancelling between the two lifts (it moves through the first datum by $\mathbf1[\text{last column }ky]$ and through the second by $\psi_N\langle\cdot,k^{-1}\cdot\rangle$); so all primitive terms equal that of $\varepsilon$, which is $L'(\text{mirror})L(\text{direct})\varphi$. Moved by $D$, (c) replaces the mirror lift by a direct lift
after $\mathrm{Up}$ at the cost $\gamma'$, and (c) again moves $\mathrm{Up}$ through the first direct lift at the cost $\gamma$.

(e) Induct on $p$. The composite of direct lifts preserves ramified vectors, and $\mathrm{Up}$ moves through a composite of $j$ direct lifts at the cost $\prod_{l<j}\gamma_l$ by (c). The last glued double lift is, by (d), $d_p$ times the number of primitive vectors times $\gamma_{2p+1}\gamma_{2p}$ times two direct lifts after $\mathrm{Up}$; moving
this $\mathrm{Up}$ through the earlier $2p$ direct lifts to the source costs $\prod_{l<2p}\gamma_l$, and the product of these factors is the stated scalar.
\end{proof}

\subsection{Source forms, chain data and the composite lift}\label{ss:composite-lift}
The level of stage $j$ is the subgroup of the chosen level of $\U(X_j)$ whose elements have last row
$\equiv(0,\dots,0,1)$ modulo $\pi_N$; it contains the principal congruence subgroup of level $\pi_M\pi_N$ and is free
in stage $0$. The \emph{source forms} $\mathcal S$ are the algebraic forms on $X_0$ of weight $(c_\tau,e_0)$ and this
level; $\mathcal F(X_j)$ denotes the smooth algebraic forms on $X_j$ of weight $(c_\tau,e_j)$. A \emph{ramified} source
form is one whose translates by $z_v^k$, $0\le k<N-1$, sum to $0$ for each place $v\mid\pi_N$, where $z_v$ is a fixed
scaling at $v$: an integral norm-one idele, $1$ off $v$ and $\bar v$, of order $N-1$ modulo $v$.
\lean{New.Data.levelX, New.Data.principalLevel_le_levelX, New.Data.isLevel_levelX, New.Data.lastIndexEquiv, New.Data.card_X, New.Data.card_Y_m, New.Data.classAut_levelX_zero_eq_bot, New.Data.SourceForm, New.Data.FormX, New.Data.ramifiedSourceForms, New.Data.scalingGenerator, New.Data.IsScalingAt}

\begin{proposition}[Branching map]\label{prop:branching}
There is an integral matrix $\mathrm{br}$ from the Weyl module of $\mu(X_m)$ to that of $\mu(Y_m)$ which, over every
field of characteristic zero, intertwines $\mathrm{diag}(g,z)$ with $g$ up to the character
$\prod_\tau z_\tau^{n_\tau}$ (\cref{prop:weight-Y}(c)), spans the equivariant maps for $\mathrm{diag}(g,1)$ over $\C$,
and has squared operator norm at most $\exp(x^{70})$.
\end{proposition}
\lean{New.Data.IsBranchingMap, New.Data.exists_sum_columnsY_le_and_pow_le_exp, New.Data.exists_isBranchingMap, New.Data.branching, New.Data.isBranchingMap_branching, New.exists_branching_matrix}

\begin{proof}
Apply \cref{thm:B-branching} at each infinite place to $\kappa=c_\tau$, the columns of $\mu(X_m)$, with $\kappa'=c^{\rm kept}$, $\gamma=c_\tau-c^{\rm kept}$ and $\kappa_0=c^Y_\tau$ (\cref{prop:weight-Y}(a)); the determinant exponents are both $e_m$, as no column of height $n_m-1$ keeps its height, and all columns of height below $k$ lose a box, so $q=k$.
The character of $\mathrm{diag}(g,z)$ has the exponent $\abs\gamma_\tau+e_m(\tau)=n_\tau$ by \cref{prop:weight-Y}(c). The boxes of $\kappa_0$ in the columns of heights $k\le h<n_m-1$, summed over $\tau$, number at most $l=fn_m^2\Delta$, since there are at most $\Delta$ columns of each such height (\cref{prop:weight-Y}(b)) and at most
$n_m$ heights of at most $n_m$ boxes each. The squared norm is at most $((l^l)^3)^2$, and $\log$ of this is at most $6l\log l\le x^{70}$ by \cref{prop:sizes}.
\end{proof}

The \emph{restriction} from $X_m$ to $Y_m$ restricts a form to the points $\mathrm{diag}(h,1)$, applies $\mathrm{br}$, and
multiplies by $\prod_\tau\Phi_\tau(\bar\pi_N)^{-n_\tau}$. The kernel of lift $j+1$, from $X_j$ to $X_{j+1}$, is the
theta kernel of the pair of standard definite spaces with the characters given by the twists of
$\mu_{j+1}^0\vartheta^{j+1}$ by the ranks, and with derivatives scaled by $\pi_M\mathsf a$; its weight is a lift weight
because no column has height strictly between $n_j$ and $n_{j+1}$ (\cref{prop:weights-X}).
\lean{New.Data.borderU, New.Data.restrictToY, New.Data.isLiftWeight_columnCount, New.Data.homX, New.Data.liftKernel, New.Data.Translations, New.Data.translateDatum, New.Data.chainCombination, New.Data.restrictedChain, New.IsLiftWeight}

For a tuple $x=(x_j)$ of finite adelic matrices, the $j$-th translated datum is the integral vacuum of
$\Hom(X_j,X_{j+1})$ translated by the finite Heisenberg operator of $x_j$. For a double lift $X_{2i}\to
X_{2i+1}\to X_{2i+2}$ the \emph{gluing} replaces $v_{2i}\otimes v_{2i+1}$ by the sum over $y$ modulo $N$ of the
translates of $v_{2i}$ by the last column $-y/N$ at the places $w\mid\pi_N$ and of $v_{2i+1}$ by the last row
$-\bar y/N$ at their conjugates.
\lean{New.Seesaw.poleColumn, New.Seesaw.poleRow, New.Seesaw.poleColumn_apply_eq_zero, New.Seesaw.poleRow_apply_eq_zero, New.Seesaw.doubleLiftGluing, New.Data.gluedDoubleLiftDatum, New.Space.vacuumProjFinPart}

\begin{definition}[Chain data]\label{def:chain-datum}
Let $\vartheta$ be a twist with modulus $Q$ and $q=\prod_{w\in Q}\Nm w$. A \emph{chain datum} for $\vartheta$ is a finitely
supported function $\Psi$ on tuples of translations such that: the translations in its support vanish at the
places prime to $Mq$ and, multiplied by $\pi_M$, become integral at the places prime to $q$; its values are
integral away from $q$; if $Q=\emptyset$, then $\sum_x\abs{\sigma\Psi(x)}\le M^{3fmn_m^2}$ for every automorphism
$\sigma$; and the glued tensor $\sum_x\Psi(x)\bigotimes_j\mathrm{Glue}(\text{translated data})$ is jointly invariant
under the levels of $X_0,\dots,X_{m-1}$. The \emph{composite lift} $B_\vartheta=B_{\vartheta,\Psi}$ is the chain of double
lifts with the glued tensor as data, followed by the restriction to $Y_m$. A \emph{weak chain datum} has the same
conditions without gluing, with denominators allowed above $N$ and size $\exp(x^{60})$.
\end{definition}
\lean{New.Data.admissibleTranslations, New.Data.ChainTensor, New.Data.ChainTensor.IsInvariant, New.Data.gluedVacuum, New.Data.plainTensor, New.Data.gluedTensor, New.Data.supportedTranslations, New.Data.IsChainDatum, New.Data.IsChainDatum.mem_admissibleTranslations, New.Data.restrictToYOfEq, New.Data.restrictToYOfEq_apply, New.Data.chainOfTensor, New.Data.compositeLift, New.Data.IsWeakChainDatum, New.Seesaw.IsAdmissibleCoeffs}

\begin{proposition}[The glued datum]\label{prop:glued-datum}
Let $P$, $S$ each contain one place of every conjugate pair above $N$. In the Schr\"odinger model at $P$, the
gluing of vacuum-averaged data is the sum over $z$ modulo $N$ of the data $\mathbf1[\text{last column of
}T\,\mathrm{diag}(1,\dots,N)_S\equiv z]\otimes\psi_N\langle r(\mathrm{diag}(1,\dots,N)_{P\setminus S}R),z\rangle$; the sum of
translates equals the glued datum, with no constant. The Weil action of elements supported above $N$ with
components $g$, $k$ at $P$ moves a Schr\"odinger datum $\Psi$ to $T\mapsto\Psi(k^{-1}Tg)$ times a quotient of
determinant characters, which are trivial on integral matrices if the characters are unramified at $P$.
\end{proposition}
\lean{New.scalarFin_atPlace, New.Seesaw.pairWeilFinite_scalarFin, New.IsSplitLevel.detCharAt, New.IsSplitLevel.schrodingerOpAt, New.IsSplitLevel.embedGL, New.IsSplitLevel.atPlaces_embedGL, New.IsSplitLevel.atPlace_embedGL_diagN, New.IsSplitLevel.embedGL_mem_supportedOn, New.IsSplitLevel.isConjDisjoint, New.IsSplitLevel.natCast_level_mem, New.IsSplitLevel.mem_integralAbove_of_inclGL_eq, New.IsSplitLevel.reduction_eq_iff_idem_mul_mem, New.IsSplitLevel.exists_embedGL_scalar_eq_scalarFin, New.IsSplitLevel.liftFn_eq_residueDatum, New.IsSplitLevel.isSchwartzBruhat_liftFn, New.IsSplitLevel.isSchwartzBruhat_liftFn_mul, New.IsSplitLevel.pairWeilFinite_schrodingerOpAt, New.IsSplitLevel.detCharAt_inclGL, New.IsSplitLevel.norm_detCharAt_diagN_anti, New.IsSplitLevel.diagN_eq_sdiff_mul, New.IsSplitLevel.exists_sub_residueOverN_mem_iff, New.IsSplitLevel.star_residueOverN_mul_self, New.IsSplitLevel.idem_add_star_eq, New.IsSplitLevel.exists_sub_mem_and_sub_star_mem_iff, New.IsSplitLevel.sum_translate_eq_gluedDatum, New.IsSplitLevel.doubleLiftGluing_eq_sum_schrodingerOpAt}

\begin{proof}
\emph{Integrality at $P$.} Let $p_S$ be $N$ at the places of $S$ and $1$ elsewhere. An adele $z$ is integral at $P$ if $\mathbf1_Pz$ is integral; if $Nz$ is integral at $P$, then $z-y/N$ is integral at $P$ for exactly one class $y$ modulo $N$ (the residue of $Nz$), and for none otherwise. Combining a place of $P$ with the conjugate place: if $tp_S$ and
$(N+1-p_S)s$ are integral at $P$, then $t-y/N$ and $s-\bar y/N$ are both integral at $P$ for exactly one class $y$, and otherwise for none, because integrality of an adele and of its conjugate at $P$ is integrality at all places above $N$, and $(y/N)^*(y/N)=0$.

\emph{The sum of translates.} A translate of the indicator of the integral matrices by the last column $-y/N$ at $S$ is the indicator of the matrices integral up to the pole $y/N$ in the last column; the translate of the second datum by the conjugate last row contributes, by the Heisenberg cocycle, $\psi_0$ of the pairing with $y/N$
(\cref{ss:B-weil}). For a pair $(T,R)$ let $t$ be the last column of $T$ and $r$ the last row of $R$; by the previous paragraph at most one class $y$ makes $t-y/N$ and $r-\bar y/N$ integral at $P$, after the multiplications by $\mathrm{diag}(1,\dots,N)_S$ and $\mathrm{diag}(1,\dots,N)_{P\setminus S}$, and its term is $\psi_0(-r\cdot t)$, because
$(t-y/N)\cdot(r-\bar y/N)-(r\cdot t-c/N)$ is integral at $P$ for the residue $c$ of the corner. Hence the sum is $\psi_N$ of the corner of $R'T'$ on the integral pairs and zero elsewhere: the glued datum, with no constant. Averaging over the Heisenberg operators of the integral vectors supported above $N$ gives the projection to the
vacua, which is the same for $P$ and $S$; this gives the stated sum over $z$ in any model.

\emph{Weil action.} Read the elements supported above $N$ through their components at $P$; the Weil action of an element supported at $P$ on a Schr\"odinger datum is the substitution $T\mapsto k^{-1}Tg$ times the values of the determinant characters $x\mapsto\chi(\det x)\abs{\det x}^{-l/2}$ (\cref{ss:B-weil}); if the characters are
unramified at $P$, these are trivial on integral invertible matrices, whose determinants are units.
\end{proof}

\begin{proposition}[Characters above the level]\label{prop:characters-N}
For a twist $\vartheta$ and $j\ge1$, the character $\mu^0_j\vartheta^j$ twisted by the rank is unramified at every place above
$N$, and its base change through the rank twist is $x\mapsto\mu(x/\bar x)$. Each lift commutes with the scalings at the
places $w\mid\pi_N$, and if $\omega(1,z_w)$ fixes the data of one lift in a chain, the chain annihilates the ramified
source forms; likewise for chains of double lifts.
\end{proposition}
\lean{New.Data.charUnramifiedAt_rankTwist_of_N_mem, New.Data.spaceChar_rankTwist, New.Data.liftKernel_omega_scaling, New.Data.liftKernel_lift_scaling, New.Data.liftKernel_lift_sub_scaling, New.Data.liftKernel_lift_sub_scaling_eq_zero, New.Data.tensorChainLift_sub_scaling_eq_zero, New.Data.tensorChainLift_eq_zero_of_ramified, New.Data.doubleLiftChain_eq_zero_of_ramified}

\begin{proof}
The tame part of the character of a lift is supported on the chosen places and on $Q$, and a place above $N$ is neither chosen nor in $Q$, nor is its conjugate; the rank twists multiply by powers of the splitting character $\upsilon$, unramified above $N$; so the base change of the twisted character is trivial on the local units above $N$. As the rank
$\#X_j$ is even, the rank twist followed by the space character in rank $\#X_j$ is $x\mapsto\nu(x/\bar x)$. A scaling $z$ at $w\mid\pi_N$ is a scalar of norm one; the pair $(z,z)$ fixes every linear map $X_j\to X_{j+1}$ and acts by the quotient of the characters at $\det z$, which is $1$, so $\omega(z,z)=1$ and each lift commutes with
$z$ by \cref{prop:chains}(a); hence the lift of $\psi-z\psi$ is $\chi-z\chi$ for the lift $\chi$ of $\psi$. If $\omega(1,z)$ fixes a datum $\Phi$, it translates the lift by $z$ and fixes it, so the lift of $\psi-z\psi$ vanishes. For a chain, $\omega(1,z)$ on factor $j$ inserts $z$ after lift $j$, and it can be moved to the source; so the chain
sends $\psi-z\psi$ to $0$. A ramified source form is a sum of such differences for $z=z_w$, as $\sum_kz_w^k\varphi=0$; for chains of double lifts regroup the data into single factors.
\end{proof}

\subsection{The lower chain}\label{ss:lower-chain}
For $j<m$ the lift from $Y_j$ to $Y_{j+1}$ is the theta lift with the datum $\varphi_{\rm harm}\otimes\Upsilon_{j+1}$: at
infinity the product over $\tau$ of the joint harmonics of the parameters of $Y_j$ and $Y_{j+1}$
(\cref{prop:grids}(c)), and at the finite places the indicator of the inclusion matrix modulo the level places and
the vacuum elsewhere; it is multiplied by the index in $K_0$ of the level. The \emph{lower chain}
$\iota_\mu=\iota_{\vartheta}$ is the composite of the $m$ lifts from forms of principal level on $Y_0$ to forms on $Y_m$,
read as algebraic forms of weight $\mu(Y_m)$.
\lean{New.blockNumber, New.blockNumber_eq_zero_iff, New.Data.FormY, New.Data.harmonicY, New.Data.datumY, New.Data.paramsCorrespond_paramY, New.Data.isArrow_datumY, New.Data.isArrow_thetaKernelY_datumY, New.Data.isArrow_swap_thetaKernelY_datumY, New.Data.liftY, New.Data.inclY, New.Data.liftTamePart_eq_of_mem_Q, New.Data.levelY, New.Data.levelY_le_chosenLevel, New.Data.LevelReductionsY, New.Data.pointDatumY, New.Data.thetaKernelY, New.Data.chainTamePart, New.Data.thetaKernelY_omega_pointDatumY_eq_smul, New.Data.lowerChainUpTo, New.Data.lowerChain}

\begin{proposition}[The lower chain]\label{prop:lower-chain}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Each datum $\varphi_{\rm harm}\otimes\Upsilon_{j+1}$ is an \emph{arrow} in both directions: its lifts take forms of the type
of $Y_j$ to forms of the type of $Y_{j+1}$, and conversely for the conjugate types.
\item If $k\in K_0$ on $Y_m$ has block upper triangular reductions at the level places with first block $s\in\bar G$ at the
chosen places, then $k\,\iota_\mu(y)=c\,\iota_\mu(sy)$, where $c$ is the product over the level places and $l<m$ of the
tame characters of lift $l+1$ at the determinant of the diagonal block $l+1$.
\item Hence $\iota_\mu$ takes values in the forms of level $J_m$ (the elements of $K_0$ that are $1$ at the chosen places and
block upper triangular at $Q$) with the character $k\mapsto\prod_w\prod_{l<m}\psi_{l,w}(\det k_w^{(l+1)})$; and
$\iota_\mu(sy)$ is the translate of $\iota_\mu(y)$ by an element of $K_0$ reducing to $\mathrm{diag}(s,1)$ at the chosen
places and to $1$ at $Q$.
\end{enumerate}
\end{proposition}
\lean{New.Data.lastResidueLevel, New.Data.mem_lastResidueLevel, New.Data.eq_one_of_mem_lastResidueLevel, New.Data.mem_parabolic_of_mem_lastResidueLevel, New.Data.lastLevel, New.Data.det_toSquareBlock_toBlocks₁₁, New.Data.det_eq_det_toBlocks₁₁_mul, New.Data.formRep_liftY, New.Data.formRep_lowerChainUpTo_eq_lowerChainUpTo_smul, New.Data.algFormRep_lowerChain, New.Data.lastLevelChar, New.Data.lowerChain_mem_levelSpace, New.Data.lowerChainAtLevel, New.Data.firstBlockLift, New.Data.lowerChain_principalRep}

\begin{proof}
(a) By \cref{prop:grids}(c), with the node $(0,j)$ of grid $Y$ as $Y_j$, the parameters of $Y_j$ and $Y_{j+1}$ correspond for the weights of the characters of lift $j+1$; so the joint harmonic is a nonzero vector of the two lowest $K$-types, harmonic on both sides, that is, an edge (\cref{ss:B-discrete-series}), and an edge tensored with a finite datum
is an arrow in both directions, the second for the swapped Weil representation.

(b) Let $(k,k')$ be integral points of $\U(Y_{j+1})$, $\U(Y_j)$ whose reductions $g$, $g'$ at the level places satisfy $g\iota=\iota g'$, $\iota$ the inclusion matrix. They fix the inclusion matrix modulo the product of the level places, so the Weil action multiplies the finite datum $\Upsilon_{j+1}$ by the quotient of the tame characters of the lift at
the determinants, the tame parts being trivial off the level places; hence the translate by $k$ of the lift of $z$ is the lift of the translate of $z$ by $k'$, times $\prod_w\psi(\det g_w)/\psi(\det g'_w)$. Induct on $j$: for $k$ block upper triangular with first block $s$ at the chosen places, the upper left block $A$ of $g$ has the
diagonal blocks of $g$ except the last, and the lower left block vanishes, so $g\iota=\iota A$; the new factor is the tame character of lift $j$ at the determinant of the last diagonal block, as the determinant of a block triangular matrix is that of its upper left corner times that of its last diagonal block. On $Y_0$ the element reduces to $s$
and acts as the chosen lift of $s$. Passing from forms to algebraic forms commutes with translation.

(c) For $k$ in $J_m$ the reduction is $1$ at the chosen places and block triangular at $Q$; (b) with $s=1$ gives the character $\prod_w\prod_{l<m}\psi_{l,w}(\det k_w^{(l+1)})$. For $s\in\bar G$ apply (b) to the chosen element reducing to $\mathrm{diag}(s,1)$ at the chosen places and to $1$ at $Q$: an entry below the diagonal blocks lies in a row
outside block $0$, so all diagonal blocks after the first are $1$ and all character values are $1$.
\end{proof}

\subsection{The Poincar\'e map}\label{ss:poincare}
The space $Y_0$ carries a grading whose Bessel subgroup $R_0=U\rtimes\U(X_0)$ is the stabiliser of the flag
$\langle e_1\rangle\subset\dots\subset\langle e_1,\dots,e_\varrho\rangle$ together with the generic character $\psi_U$ of its
unipotent radical (\cref{ss:B-bessel}). For a source form $\varphi$ and a linear form $t$ on its values, the function
$\mathcal W_\varphi(uh)=\psi_U(u)\,t(\rho(h_\infty^{-1})\varphi(h_{\mathrm f}))$ on $R_0(\Ad)$ is continuous, left invariant under
$R_0(E^+)$ and $\psi_U$-equivariant; for forms $y$ on $Y_0$ the \emph{Bessel period}
$\int_{[R_0]}\mathcal W_\varphi(r)\overline{y(rg)}\,dr$ converges.
\lean{New.Data.gradingY, New.Grading.besselGroup, New.Grading.besselMeasure, New.Grading.sourceFn, New.Grading.IsEquivariant, New.Grading.IsEquivariant.integrable_mul, New.Data.isEquivariant_sourceFn, New.Data.besselPeriod, New.Data.besselPeriod_apply}

\begin{definition}[Poincar\'e map]\label{def:poincare}
For an archimedean point $g$ of $\U(Y_0)$ and a linear form $t$, $\mathcal P=\mathcal P_{g,t}\colon\mathcal S\to\mathcal A(Y_0)$ is the
map such that $\langle y,\mathcal P\varphi\rangle$ is the Bessel period of $\varphi$ against $y$, for all $y\in\mathcal A(Y_0)$.
\end{definition}
\lean{New.Data.poincareAt, New.rieszMap, New.inner_rieszMap, New.bijective_flip_innerₛₗ}

\begin{proposition}\label{prop:poincare}
$\mathcal P$ exists and is linear in $\varphi$ and in $t$. For a form $z$ of level $J$ and conjugate type,
\[
  [J_M:J\cap J_M]\int_{[\U(Y_0)]}z\cdot\mathcal P\varphi=\sum_{\gamma\in J_M/(J\cap J_M)}\int_{[R_0]}\mathcal W_\varphi(r)\,z(rg\gamma)\,dr .
\]
\end{proposition}
\lean{New.Data.inner_poincareAt, New.Data.poincareAt_smul, New.Data.integral_mul_poincareAt, New.Space.Form.levelTrace, New.Space.Form.levelTrace_apply, New.Space.Form.hasLevel_levelTrace, New.Space.Form.integral_levelTrace_mul, New.Space.Form.add_apply, New.Space.Form.smul_apply}

\begin{proof}
On a finite-dimensional inner product space every conjugate linear form is $y\mapsto\langle y,z\rangle$ for a unique $z$ (Riesz). The space $\mathcal A(Y_0)$ is finite-dimensional (\cref{prop:target-finite}), and for fixed $\varphi$ the Bessel period is conjugate linear in $y$; it converges because $r\mapsto\mathcal W_\varphi(r)\overline{y(rg)}$ is continuous on the
compact quotient $[R_0]$ and invariant under the rational points. Hence there is a unique $\mathcal P\varphi$, linear in $\varphi$; scaling $t$ scales $\mathcal W_\varphi$ and hence $\mathcal P\varphi$, so a change of Haar measure is absorbed in $t$. For the formula, let $z$ be of level $J$ and let $\mathrm{tr}\,z=\sum_{\gamma}z(\cdot\gamma)$ over representatives of
$J_M/(J\cap J_M)$; it has level $J_M$, as left multiplication by an element of $J_M$ permutes the cosets, and its integral against a form of level $J_M$ is $[J_M:J\cap J_M]$ times that of $z$, by the invariance of the integral under right translation. Its conjugate lies in $\mathcal A(Y_0)$; the definition of $\mathcal P$, applied to it,
gives the formula.
\end{proof}

\section{Theta kernels between definite spaces}\label{sec:kernels}

For standard definite spaces $I_n$, $I_{n'}$ over $E$ with $n<n'$ and a \emph{lift weight} $(\kappa,e)$ (no
column of height strictly between $n$ and $n'$, and $e(\tau)=e_b(\tau)+\kappa(\tau,n)$), the \emph{theta kernel}
of scale $c$ attaches to a finite datum $f$ on $\Hom(I_n,I_{n'})$ the \emph{jet matrix}
$\mathrm{Sch}_\kappa(J_c(f))$: the matrix of jets of the Taylor series of the theta function of $f$ at scale $c$
along the entries of the Schur matrix (\cref{ss:schur-entries}). The pair of finite adelic groups acts on data by the
Weil representation twisted by characters $a$, $b$ of $\U(1)(\Ad)$, and the kernel lifts algebraic forms of weight
$(\kappa,e)$ on $\U(I_n)$ to forms of weight $(\kappa,e_a)$ on $\U(I_{n'})$ (\cref{ss:chain-lifts}). This section
proves the three facts on single kernels that the composite lift needs: their Galois conjugates, archimedean bounds
for their sizes, and $p$-adic bounds for their gauges.
\lean{New.IsLiftWeight, New.thetaKernel, New.schurCoeffPoly, New.Kernel.lift_equivariant, New.dotProduct_schurJet_mulVec, New.realPairWeil_schurCoeffPoly, New.theta_pairWeil_schurCoeffPoly}

\subsection{Galois conjugation of jets}\label{ss:jet-conjugation}

The theorem rests on a Galois law for maps that scale the finite translations, a form of the Galois action on theta functions with complex multiplication \cite{Shimura1976}; it is stated here with its proof. A $\sigma$-semilinear map $L$ on $\mathcal S(V)$ \emph{scales finite translations by $b$} if it preserves the finite part, $L\varrho(\mathrm{fin}(x))=\varrho(\mathrm{fin}(bx))L$ there, and $\sigma(\psi(z))=\psi(b\bar bz)$ for the additive character
$\psi$ of the finite adeles for which $\hat\OO$ is self-dual. Let $\Delta(g)$ be the multiplier of the Weil representation at a finite point $g$.

\begin{lemma}[The Galois law of the Weil representation]\label{lem:galois-law}
Let $L$ scale finite translations by $b$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $b\bar b$ is a unit at every finite place, and for a set $R$ of places disjoint from its conjugate, $b=ua$ with $u$ of norm one and $a$ a unit of $\hat\OO$ equal to $1$ on $R$; $\omega(1,u)^{-1}L$ scales finite translations by $a$.
\item For the splitting character $\upsilon$, the number $\sigma(\Delta(g))/\Delta(g)$ has modulus $1$ and square $\upsilon(\det g)/\sigma(\upsilon(\det g))$.
\item If $b$ is a unit of $\hat\OO$, then $L\,\mathrm{vac}=c\,\mathrm{vac}$ for some $c$, and on the finite part $L\omega(g)=(\sigma(\Delta(g))/\Delta(g))\,\omega(g)L$.
\item In general $L\,\mathrm{vac}=c\,\omega(1,u)\mathrm{vac}$ and $L(\Psi\otimes\mathrm{vac})=c\,\omega(1,u)((\sigma\circ\Psi)\otimes\mathrm{vac})$ for every $\Psi$ Schwartz--Bruhat above $R$.
\end{enumerate}
\end{lemma}
\lean{New.Space.ScalesTranslations.exists_eq_unitary_mul_unit, New.Space.ScalesTranslations.exists_map_schrodingerOp, New.Space.ScalesTranslations.exists_map_vacElem_of_unit, New.Space.ScalesTranslations.isUnit, New.Space.ScalesTranslations.map_finHeisenbergOp, New.Space.ScalesTranslations.map_mem, New.Space.ScalesTranslations.map_omega, New.Space.ScalesTranslations.map_omega_of_unit, New.Space.ScalesTranslations.map_rho, New.Space.ScalesTranslations.map_schrodingerOp_of_map_vacElem, New.Space.ScalesTranslations.map_selfDualAddChar, New.Space.ScalesTranslations.omega_inv_comp, New.Space.finsum_finHeisenbergOp_unit_smul, New.exists_unitary_mul_unit, New.map_finMultiplier_div_norm_sq, New.map_finMultiplier_mul_conj, New.map_schrodingerAct_boxIndicator, New.multiplierRatio, New.multiplierRatio_sq, New.scalarFin_mulVec, New.v_eq_one_of_map_selfDualAddChar}

\begin{proof}
(a) As $\hat\OO$ is self-dual under $\psi$, $tz$ is integral exactly when $z$ is, if $\sigma(\psi(z))=\psi(tz)$ for all $z$; testing with $1$ and with the inverse of a uniformiser shows that $t=b\bar b$ is a unit at every finite place. A unit $x$ of $\hat\OO$ has the norm of $b$, and it can be changed into a unit $a$ with the same norm that is $1$ on $R$:
replace $x$ by $1$ at $R$, by $x\bar x$ at $\bar R$ and keep it elsewhere, which keeps the norm. Then $u=b/a$ has norm one. Since $\omega(1,u)$ is the scalar $u$, which is central, $\omega(1,u)^{-1}\varrho(\mathrm{fin}(bx))=\varrho(\mathrm{fin}(ax))\omega(1,u)^{-1}$.

(b) $\Delta(g)\overline{\Delta(g)}=\abs{\Delta(g)}^2$ is a lattice index, a natural number, which $\sigma$ fixes; and $\overline{\Delta(g)}/\Delta(g)=\upsilon(\det g)$. Hence $(\sigma\Delta/\Delta)^2=\upsilon(\det g)/\sigma\upsilon(\det g)$, a quotient of two numbers of modulus $1$.

(c) The translations by the lattice fix the vacuum, and $L$ turns them into translations by $a$ times lattice vectors, which are again lattice vectors since $a$ is a unit; so $L\,\mathrm{vac}$ is fixed by the lattice translations, and in the finite part such vectors are multiples of the vacuum. For $\omega(g)$, expand $\omega(g)\mathrm{vac}$ as
$\Delta(g)/\abs{\Delta(g)}^2$ times the sum of the translates of the vacuum by $gq$, $q$ over the cosets of $\Lambda\cap g^{-1}\Lambda$ in $\Lambda$; a unit $a$ of $\hat\OO$ permutes these cosets, so $L$ multiplies the sum by $c$, and $\sigma$ multiplies the constant by $\sigma\Delta/\Delta$. Both sides turn the translation by $x$ into that by $agx$, and the
translates of the vacuum span the finite part.

(d) By (a) apply (c) to $\omega(1,u)^{-1}L$, which scales by $a$. A Schwartz--Bruhat function above $R$ is a combination of translates of the box function (the indicator of the vectors integral at $R$), which name the translates of the vacuum; since $a=1$ on $R$, the vectors $y$ and $ay$ agree above $R$ and only the
character sees the change, so $\sigma$ takes the translate by $y$ of the box function to its translate by $ay$. Hence $\omega(1,u)^{-1}L(\Psi\otimes\mathrm{vac})=c\,(\sigma\circ\Psi)\otimes\mathrm{vac}$.
\end{proof}

\begin{theorem}[Conjugation of jets]\label{thm:jet-conjugation}
Let $V$ be a standard space over $E$ and $\sigma$ an automorphism of $\C$ over $K$. There are a scale $t$ with
$\abs t^2=\Omega^{-1}$, a finite adele $b$ and a $\sigma$-semilinear map $L$ on $\mathcal S(V)$ which preserves the finite
part, turns finite translation by $x$ into translation by $bx$, satisfies $\sigma(\psi(z))=\psi(b\bar bz)$ for the
additive character, and maps the jets of $f$ at scale $\mathsf a$ to the $\sigma$-conjugates, with the places permuted by
$\sigma$, of the jets of $Lf$ at scale $t$. Moreover:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $L$ is injective on the finite part, and $\sigma(f(\mathrm{fin}(x)))=(Lf)(\mathrm{fin}(bx))$;
\item there are $c\ne0$ and a norm-one adele $u$ with $L\,\mathrm{vac}=c\,\omega(u)\mathrm{vac}$ and
$L(\Psi\otimes\mathrm{vac})=c\,\omega(u)((\sigma\circ\Psi)\otimes\mathrm{vac})$ for all Schwartz--Bruhat $\Psi$ supported above a set
of places disjoint from its conjugate;
\item every value of $L\varrho(\mathrm{fin}(x))\omega(1,g)\theta^\circ$ has absolute value at most $\exp(C_0(q_1n+1)^2)$.
\end{enumerate}
\end{theorem}
\lean{New.Parameters.IsJetConjugation, New.Space.ScalesTranslations, New.Space.map_selfDualAddChar_of_isJetConjugate, New.Parameters.exists_isJetConjugation, New.Parameters.norm_multiplierRatio, New.Parameters.IsJetConjugation.eq_zero_of_map_eq_zero, New.Parameters.IsJetConjugation.map_apply_finVec, New.Parameters.IsJetConjugation.exists_map_schrodingerOp, New.Parameters.IsJetConjugation.norm_map_intVacuum_le}

\begin{proof}
\emph{Construction.} By \cref{prop:jet-conjugates} there are a vector $F$ whose finite translates span the finite part, a scale $t_\sigma$ with $\abs{t_\sigma}^2=\Omega^{-1}$, an adele $B_\sigma$ and a vector $F'_\sigma$ such that $\sigma$ maps the jets of $\varrho(\mathrm{fin}(x))F$ at scale $\mathsf a$ to those of $\varrho(\mathrm{fin}(B_\sigma x))F'_\sigma$ at scale
$t_\sigma$, the places permuted by $\sigma$. Define $L$ on the finite part by
\[
  L\Bigl(\sum_xc_x\varrho(\mathrm{fin}(x))F\Bigr)=\sum_x\sigma(c_x)\varrho(\mathrm{fin}(B_\sigma x))F'_\sigma ;
\]
it is well defined, because a vector of the finite part is determined by its jets (\cref{lem:jet-homogeneous}) and $t_\sigma\ne0$; it is $\sigma$-semilinear and the jets of $Lf$ are the conjugates of those of $f$. The laws for translations hold on the translates of $F$, hence on their span. \emph{The additive character.} In rank one, take
$N\ne0$ such that translation by $N$ fixes $F$ and translation by $NB_\sigma$ fixes $F'_\sigma$, and write $z=Nx$. By the Heisenberg relation the translate by $2x+N$ is $\psi$ of a multiple of $z$ times the translate by $2x$ moved by $N$; comparing the jets of the two sides, which do not vanish, before and after $\sigma$ gives
$\sigma(\psi(z))=\psi(B_\sigma\bar B_\sigma z)$.

(a) If $Lf=0$, the conjugates of the jets of $f$ vanish, so its jets vanish and $f=0$. The value of the theta function of $f$ at $\mathrm{fin}(x)$ is the constant term of the jets of $\varrho(\mathrm{fin}(x))f$, and $L\varrho(\mathrm{fin}(x))f=\varrho(\mathrm{fin}(bx))Lf$; so $\sigma$ takes it to the value of $Lf$ at $\mathrm{fin}(bx)$.

(b) $L$ scales finite translations by $b$, so \cref{lem:galois-law}(d) gives $c$ and $u$; $c\ne0$, because $L$ is injective on the finite part by (a) and the vacuum is a unit vector.

(c) $L$ applied to the integral vacuum is $a$ times a unit vacuum, by (b); so $\abs a^2$ is the squared norm of the image, which its values at finite points bound, and the value of $L\varrho(\mathrm{fin}(x))\omega(1,g)\theta^\circ$ is a value of a translate of a unit vacuum moved by $\omega$, times $a$. The values of a unit vacuum moved by
$\omega(g)$ are bounded by $\exp((2d+6)(q_1n+1)^2)$: the squared modulus of a value is a theta series of matrix coefficients of the vacuum, which are Gaussians supported on a lattice of rational vectors; at a lattice point $\gamma$ the vacuum has modulus at most $\exp(-\pi\norm\gamma^2/\sqrt d)$, the squared lengths are integers (they
are traces of values of the hermitian form, which lie in the inverse different of $E/K$), and distinct points are at distance at least $1$. A packing bound in real dimension $2nf\le2nq_1$ estimates the series, completing the square $tD\le\pi t^2/a+aD^2$ and $\sqrt d(\delta+1)^2+3\delta\le2(2d+6)(M+1)^2$ for $\delta\le2M$. With the
bound for the vacuum scale (\cref{prop:vacuum-scale}) this gives the constant $C_0$.
\end{proof}
\lean{New.Parameters.norm_vacuumFn_vecAtPoint_le, New.Parameters.exists_intCast_eq_norm_archCoords_sq, New.Parameters.one_le_norm_archCoords_sub, New.exp_neg_pi_div_mul_sq_le, New.sqrt_mul_sq_add_le_of_le, New.Parameters.norm_omega_vac_le}

\subsection{Archimedean size}\label{ss:kernel-size}
A polynomial $Q$ in variables $z_i$ has \emph{conjugate growth} $(T,L,w,A)$ at $\sigma$ if
$\abs{\sigma Q(z)}\le A\exp(w+LR)$ whenever $\sum_i\abs{\sigma z_i}^2\le T(2L+2)R$. A finite datum $f$ is a \emph{vacuum
combination of size $B$} if $f=\sum_xr_x\,\varrho(\mathrm{fin}(x))\theta^\circ$ with $\sum_x\abs{\sigma r_x}\le B$ for every $\sigma$.
\lean{New.HasConjugateGrowth, New.Parameters.IsVacuumCombination, New.Parameters.isVacuumCombination_of_isAdmissibleCombination, New.Parameters.isVacuumCombination_finHeisenbergOp, New.Parameters.jetSizeBound, New.Parameters.jetSizeBound_eq}

\begin{theorem}[Size of jets]\label{thm:jet-size}
Let $f$ be a vacuum combination of size $B$ on $\Hom(I_n,\mkern-2mu I_{n'})$, moved by finite points $g$, $h$ under the twisted
Weil representation, and let $Q$ have conjugate growth $(T,L,w,A)$ at $\sigma$ with $\abs{\sigma c}^2/\Omega\le T$. Then
\[
  \abs{\sigma\bigl(Q(\partial)J_{c\mathsf a}(\omega(g,h)f)(0)\bigr)}\le B\,A\,e^{w}\exp\bigl(C_0(q_1nn'+1)^2\bigr)(2L+2)^{fnn'} .
\]
For a lift weight $\kappa$ and every $L\ge1$, the jet matrix multiplies the Gram norm of the conjugate of a vector by at most
the same factor with $w=\frac12\sum(l/L+\log l!+l\log(\abs{\sigma c}^2/\Omega))$, the sum over the lengths $l$ of the first $n$
rows of the diagram.
\end{theorem}
\lean{New.integral_exp_neg_inv_mul_normalizedVolume, New.norm_integral_normalizedVolume_le, New.norm_realVac, New.Parameters.jet_jetSeries_mul, New.Parameters.map_jet_eq_integral, New.Parameters.norm_jet_translate_le, New.Parameters.norm_map_pairChar, New.Parameters.norm_jet_le_of_isVacuumCombination, New.FitsRanks.sum_diagramWeight_eq_boxes, New.sqrt_prod_pow_le_exp, New.schurGrowthExponent, New.Parameters.hasConjugateGrowth_schurCoeffPoly, New.Parameters.sqrt_weylNormSq_schurJet_le_of_isVacuumCombination}

\begin{proof}
\emph{One translate.} Write $f$ as a combination of translates $\varrho(\mathrm{fin}(x))\omega(g)\theta^\circ$ of the integral vacuum, with coefficients of total conjugate size at most $B$; the twist by the characters contributes the values $a(\det h)b(\det g)^{-1}$, whose conjugates over $K$ have modulus $1$, and $\sigma$ may be replaced by an
automorphism over $K$ that gives the same norms. A factor $c$ in the scale moves into the polynomial: the jet along $Q$ at scale $c\mathsf a$ is the jet along $Q(cz)$ at scale $\mathsf a$. By \cref{thm:jet-conjugation} the conjugate of the jet of a translate $F$ is the Gaussian integral
\[
  \int Q^\sigma(t\bar y)\,F'(y)\,e^{-\abs y^2/2}\,d\mu(y)
\]
of the conjugate polynomial at $t\bar y$ against $F'=L(F)$, with $\mu$ Lebesgue measure divided by $\pi$ in each complex coordinate, so that $e^{-\abs y^2}$ has integral $1$. By \cref{thm:jet-conjugation}(c), $\abs{F'}\le\exp(C_0(q_1nn'+1)^2)$. With $R=\abs y^2/(2L+2)$ the hypothesis $\abs{\sigma c}^2/\Omega\le T$ gives
$\sum\abs{t\bar y\,\sigma c}^2\le T(2L+2)R$, so $\abs{Q^\sigma(t\bar y)}\le Ae^{w+LR}$, and $e^{LR}e^{-\abs y^2/2}=e^{-R}=e^{-\abs y^2/(2L+2)}$. A Gaussian $e^{-\abs y^2/a}$ has integral $a^{\#\text{coordinates}}$ for $\mu$, and there are $fnn'$ complex coordinates; this gives $(2L+2)^{fnn'}$. Summing over the translates
gives the first bound.

\emph{Schur matrices.} By duality it suffices to bound $\sigma(y^{\mathsf T}\mathrm{Sch}_\kappa(z)\xi)$ for covectors $y$ whose conjugates have dual Gram norm at most $1$. The Schur matrix of $\sigma z$ has squared norm at most $\prod\rho^l$, the product over the first $n$ rows of the diagram at every place of a power $\rho^l$, $l$ the row length,
with $\sum\rho\le\sum_i\abs{\sigma z_i}^2$; the row lengths add up to the number of boxes, as no column has height strictly between $n$ and $n'$. If $\sum\rho\le e^u(2L+2)R$, then $\sqrt{\prod\rho^l}\le\exp(w+LR)$ with $2w=\sum(l/L+\log l!+lu)$: with $v=u+1/L$, $\rho^l\le l!\,e^{lv}e^{\rho e^{-v}}$, and
$\sum\rho e^{-v}\le e^{-1/L}(2L+2)R\le2LR$ as $e^{1/L}\ge1+1/L$. With $u=\log(\abs{\sigma c}^2/\Omega)$ this is the growth condition, and the first part gives the bound for the matrix.
\end{proof}

\begin{proposition}[Normalised kernels]\label{prop:mod-kernel}
For index sets of size at most $\Delta$ and degrees $D\le M$ there is $c\ne0$ such that, for every datum built from a
function $\Psi$ on matrices modulo a modulus $\mathfrak m\ni qM^2$ with values integral away from $q$ and a homogeneous
polynomial $Q$ of degree $D$: $c$ times the kernel is integral at every $p\nmid q$ at points integral above $p$ when $Q$ is
$p$-integral; and its $\sigma$-conjugates are at most $\exp(x_1)AB$, where $A$ bounds the conjugates of $\Psi$ and $B$ bounds $\sigma Q$
on the polydisc of radius $M^4$. Moving the points by rational elements substitutes the variables of $Q$ on both sides.
\end{proposition}
\lean{New.Rows.modKernelStdSpace_embFin_mul, New.Rows.blockSumOne_mem_integralAbove, New.Rows.stdEmbFin_blockSumOne, New.Rows.blockSumOne_mul_mem_integralAbove, New.Rows.modKernelScale, New.Rows.modKernelScale_ne_zero, New.Rows.jet_jetSeries_pairWeil_vacuumDatum, New.Rows.norm_modKernelScale_mul_modKernelStdSpace_le_one, New.Rows.norm_map_eval_le_of_isHomogeneous, New.Rows.norm_map_sq_div_bigOmega_mul_le, New.Rows.hasConjugateGrowth_of_isHomogeneous, New.Rows.M_pow_mul_card_mul_exp_le, New.Rows.norm_modKernelScale_mul_modKernelStdSpace_le, New.Rows.IsModKernelScale, New.Rows.exists_ne_zero_isModKernelScale, New.modKernelStdSpace, New.Rows.twoSidedSubst}

\begin{proof}
\emph{Rational points.} The kernel is invariant under the rational points; translating $g$, $h$ by rational $\gamma$, $\gamma'$ leaves the real point, which lies in the maximal compact subgroups because the spaces are definite, and acts on the Fock vector by the substitution $x_\tau\mapsto(\Phi_\tau\gamma'^{-1})^{\mathsf T}x_\tau(\Phi_\tau\gamma)^{\mathsf T}$ and by
the scalars $\prod_\tau\Phi_\tau(\det\gamma')^{-e(\tau)}\Phi_\tau(\det\gamma)^{e'(\tau)}$.

\emph{Integrality.} Let $c$ be the product of a power of $M$ that clears the denominators of the datum (\cref{prop:mod-datum}), a power of the vacuum scale and the factor $\mathsf a^{-D}$; it depends only on the ranks, the data and $D$, and $c\ne0$. The normalised kernel is a jet along $Q$ of the Taylor series of $\omega(g,h)$ applied to the
datum, which is standard of level $\delta$ at $p$ once its denominator is cleared; the action of points integral above $p$ keeps it standard (\cref{prop:standard-stability}), and the scale of its series is $\bar\delta d\mathsf a$, so \cref{thm:jet-integrality} gives integrality when $Q$ is $p$-integral.

\emph{Size.} For $Q$ homogeneous of degree $D$, a bound $B$ for $\abs{\sigma Q}$ on the polydisc of radius $M^4$ gives the bound $Bt^D$ on the polydisc of radius $tM^4$. With $T=\abs{\sigma(M^2d)}^2/\Omega$ one has $T(2D+2)\le(M^4)^2$, as $\Omega^{-1}\le x^{13}$ and $D\le M$; so $\sum\abs{\sigma z_i}^2\le T(2D+2)R$ puts $\sigma z$ in the polydisc of
radius $e^RM^4$, and $Q$ has conjugate growth $(T,D,0,B)$. \Cref{thm:jet-size}, applied to the datum, a vacuum combination of size $A$ times the number of matrices modulo $\mathfrak m$ (\cref{prop:mod-datum}), bounds the conjugates; the three factors (the cleared denominator, the number of matrices over $\OO_E/\mathfrak m$, and the
exponential of \cref{thm:jet-size}) are at most $\exp(x_1)$ by \cref{prop:sizes}, as the ranks are at most $\Delta$ and $D\le M$.
\end{proof}

\subsection{\texorpdfstring{$p$}{p}-adic gauges}\label{ss:gauges}
For a prime $p$ and a $p$-adic place, the \emph{gauge} of a vector $\xi$ of a Weyl module of weight $(\kappa,e)$ at a finite point
$g$ is the sup norm of $\rho(g^{-1})(\iota_p\circ\xi)$, where $g^{-1}$ acts through the embeddings $y\mapsto\iota_p\Phi_\tau(\bar y)$
extended to finite adeles. A datum $\Phi$ \emph{raises gauges by at most $c$} (from base points $o$, $o'$) if for all $g$, $h$, $\xi$
the gauge at $ho'$ of $\mathrm{jet}(\omega(g,h)\Phi)\xi$ is at most $\max(c,0)$ times the gauge at $go$ of $\xi$; these data form an
additive monoid, because the gauge is ultrametric.
\lean{New.weylGauge, New.weylGauge_add_le_max, New.Kernel.raises, New.Kernel.smul_mem_raises, New.Kernel.omega_mem_raises_iff, New.diagonalWeight, New.diagonalWeight_nonneg, New.diagonalWeight_one, New.integralAbove}

\begin{theorem}[Gauges of one lift]\label{thm:one-lift-gauge}
Let $\Phi$ be standard of level $\delta\ne0$ at $p$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Standard data are preserved by the Weil action of points integral above $p$.
\item If $D_u$ is diagonal at the places above $p$ with entries $u_\tau$, $x$, $y$ are integral above $p$, and the weighted entries
$\prod_\tau\abs{\det u_\tau}^{e_a(\tau)}\prod\abs{u_{\tau,b}}\cdot\abs{\mathrm{Sch}_\kappa(J_c(f))_{i'i}}$ of the jet matrices of all standard
data are at most $B$, then $\omega(1,xD_uy)\Phi$ raises gauges by at most $B$; the same holds with the jets along products of minors.
\item $\Phi$ raises gauges by at most $(\abs c/\abs{\bar\delta d})^{L}$ for the kernel of scale $c\mathsf a$, $L$ the number of boxes.
\item If $p$ is non-split, $\delta=1$ and $c$ is integral, $\Phi$ raises gauges by at most $p^{-(D_p(\kappa)-fN^3(1+\log_p\max(L,1)))}$.
\item If $A\cdot f$ is standard of level $N$ for an integer $A$ and $A(Nd)^L$ divides $M$, then $Mf$ does not increase gauges.
\end{enumerate}
\end{theorem}
\lean{New.Parameters.pairWeil_mem_standardData, New.Parameters.omega_mem_raises_of_schurJet_le, New.Parameters.omega_mem_raises_of_jet_minorProd_le, New.Parameters.mem_raises_of_standardData, New.Parameters.mem_raises_predictedDivisibility, New.Parameters.smul_mem_raises_of_dvd}

\begin{proof}
(a) The Weil action of a pair of points integral above $p$ is $\omega$ at a finite point integral above $p$ times values of the characters, which are $p$-adic units; it maps the translates of the integral vacuum by vectors that $\delta$ makes integral above $p$ to multiples of such translates (\cref{prop:standard-stability}). The kernel is linear
in the datum, and a scalar $z$ scales the gauge by $\norm{\iota_pz}$; translating the datum by $(g_0,h_0)$ amounts to translating the base points, as $(g,h)\mapsto(gg_0,hh_0)$ is a bijection.

(b) Gauges do not change under rational points acting on both the point and the vector, nor under points integral above $p$ acting on the right. By weak approximation choose rational $\gamma$, $\varepsilon$ such that $\gamma g$, $\varepsilon g'xD_u$ and $D_u\varepsilon g'xD_u\,D_u^{-1}$ are integral above $p$; this moves the two gauges to the points $D_u^{-1}$ and
$1$, where the claim is an entrywise bound: at the embedding $\iota_p\Phi_\tau\bar{(\cdot)}$, $D_u$ acts by the diagonal matrix $u_\tau$, so the operator from the gauge at $1$ to the gauge at $D_u^{-1}$ is the jet matrix with its rows scaled by the diagonal weights. Each entry of the jet matrix is bounded by the jet along a product of minors with the
same rows (\cref{prop:schur-entry}), which gives the second form.

(c) With $x=D_u=y=1$, the entries of the Schur matrix are homogeneous polynomials with integral coefficients, and \cref{thm:jet-integrality} bounds the jets of standard data of level $\delta$ by $(\abs c/\abs{\bar\delta d})^L$.

(d) With $x=D_u=y=1$, jets along products of minors of standard data of level $1$ at a non-split $p$ have the predicted divisibility (\cref{thm:standard-divisibility}).

(e) Write $M=A(Nd)^Lq$ with $q$ an integer. As $Af$ is standard of level $N$, (c) shows that it raises gauges by at most $(\abs c/\abs{Nd})^L$, which $(Nd)^L$ cancels; with $\abs c\le1$ there remains $\norm{\iota_pq}\le1$.
\end{proof}

\begin{proposition}[Data from functions modulo an ideal]\label{prop:mod-datum}
Let $\mathfrak m$ be a modulus with $qN\in\mathfrak m$ and $\Psi$ a function on matrices modulo $\mathfrak m$ with values integral away from
$q$. Then for every prime $l\nmid q$, $N^{2fnn'}c_{\rm vac}^{nn'}$ times the datum that is $\Psi$ at the places dividing $\mathfrak m$ and the vacuum
elsewhere is standard of level $N$ at $l$. If $\abs{\sigma\Psi}\le A$ for all $\sigma$, this datum is a vacuum combination of size $A$ times
the number of matrices modulo $\mathfrak m$; the indicator of one matrix gives a combination of size $1$.
\end{proposition}
\lean{New.Parameters.absNorm_span_natCast_eq_pow_numInfPlaces, New.Modulus.card_residueRing_le, New.Parameters.smul_schrodingerOp_mem_standardData, New.Parameters.vacuumScale_pow_smul_vacuumDatum, New.Parameters.smul_vacuumDatum_mem_standardData, New.Parameters.isAdmissibleCombination_vacuumDatum_of_sum_le, New.Parameters.isAdmissibleCombination_vacuumDatum, New.Parameters.isVacuumCombination_vacuumDatum, New.Parameters.isAdmissibleCombination_vacuumDatum_indicator, New.vacuumDatum}

\begin{proof}
\emph{Sizes.} The ideal of $\OO_E$ generated by an integer $k$ has norm $k^{2f}$, so if $k\in\mathfrak m$ the residue ring has at most $k^{2f}$ elements; for the matrices of size $n'\times n$ there are at most $k^{2fnn'}$ of them.

\emph{Standardness.} By Fourier inversion modulo $\mathfrak m$ (\cref{ss:B-weil}, (W6)), the datum that is $\Psi$ at the places dividing $\mathfrak m$ and the vacuum elsewhere, applied to the integral vacuum, is a combination of translates of the integral vacuum by vectors $y$ that $N$ makes integral at the places not dividing $q$, with
the denominator the norm of $N$ to the power $nn'$, that is $N^{2fnn'}$; the coefficients are values of $\Psi$, integral at every $l\nmid q$. A place above $l$ does not divide $q$, so these translates are standard data of level $N$ at $l$. The factor $c_{\rm vac}^{nn'}$ turns the vacuum into the integral vacuum.

\emph{Size.} With $q=0$ no integrality is asked, and Fourier inversion writes the datum as a combination of translates of the integral vacuum whose coefficients, for each $\sigma$, have total absolute value at most $\sum_x\abs{\sigma\Psi(x)}$, which is at most $A$ times the number of matrices modulo $\mathfrak m$; enlarging the set of
translations does not change this. For the indicator of one matrix $y_0$ only the vector of the entries of $y_0$ contributes, with a coefficient of absolute value $1$.
\end{proof}

\section{The seesaw identity}\label{sec:seesaw}

This section proves that the lower chain of the Poincar\'e series of a ramified source form is a fixed
nonzero multiple of a composite lift of the form itself (\cref{thm:seesaw}). The mechanism is Kudla's seesaw
\cite{Kudla1984}: one pairs $\iota_\vartheta(\mathcal P\varphi)$ with a form on $Y_m$, moves the $m$ lifts to
the other side as theta descents, and unfolds the Bessel period of $\varphi$ against them one lift at a time
(\cref{ss:B-unfolding}). Each unfolding step introduces an \emph{outer variable}, a point of $\U(Y_j)(\Ad)$;
its archimedean part is integrated once and for all, and its finite part runs over a finite set of classes,
the \emph{cut}, with weights. Two consecutive unfolding steps combine into one double lift between the
definite parts $X_{2i}\to X_{2i+1}\to X_{2i+2}$, and the finite part of the datum of a double lift, once
evaluated, is a combination of the glued data of \cref{ss:composite-lift}. Three points need control, and
each has a subsection: the support of the unfolded functions (\cref{ss:support}), which makes the cuts
finite with multiplicities dividing powers of the norm $q$ of the modulus of $\vartheta$; the evaluation of
the vacuum along a double lift (\cref{ss:neighbour}), which produces the gluing above $N$; and the
denominators and sizes of all coefficients (\cref{ss:admissible}), which are those of a chain datum.

Throughout, $\vartheta$ is a tame character with modulus $Q$, $q=\prod_{w\in Q}\Nm w$, and $\mathfrak q$ is a
finite idele generating the ideal $\prod_{w\in Q}w$ (the generator of $\pi_MQ$ divided by that of $\pi_M$). The
levels $J_j=J_\vartheta(Y_j)$ are the elements of the lattice stabiliser $J^\circ_j$ of $Y_j$ that reduce to $1$ at
the level places, and $J_M\subseteq J^\circ_0$ is the chosen level of $Y_0$.
\lean{New.Data.twistIdele, New.Data.valued_twistIdele, New.Data.notMem_Q_of_mem_piNPlaces, New.Data.chosenLevel_inf_trivialOn_le, New.Data.lt_m_of_le}

\subsection{Graded spaces and their lattices}\label{ss:graded}
A \emph{grading} of a hermitian space $V$ with a point is a splitting of its basis into a part $X$, on which the
Gram matrix is the identity, and a \emph{string} $b_0,\dots,b_{s-1}$ orthogonal to $X$, with $\langle b_i,b_{s-1-i}\rangle=1$
for $2i\ne s-1$ and $\langle b_i,b_i\rangle=-N$ for the middle vector when $s$ is odd. The \emph{grade} is $0$ on $X$ and
$s-1-2i$ on $b_i$; a matrix \emph{raises grades} if its entry $(p,p')$ vanishes unless the grade of $p$ exceeds
that of $p'$. The \emph{unipotent group} of the grading consists of the points whose matrix minus $1$ raises
grades, and the \emph{Bessel group} $R_V=U_V\rtimes\U(X)$ is generated by it and by the embedded unitary group of
$X$; it is the group of \cref{ss:B-bessel}, and taking the $X$-block is a homomorphism onto $\U(X)$ with kernel
$U_V$. For a grading $Y'$ of $V'$ with a string of length $s-1$, the \emph{shift} $\mathrm{sh}\colon V\to V'$ kills $X$
and sends $b_i$ to a fixed multiple of $b'_i$ (to $0$ for $i=s-1$); it lowers grades by one, and $\mathrm{sh}^\dagger\mathrm{sh}$
and $\mathrm{sh}\,\mathrm{sh}^\dagger$ are the shifts of $V$ and $V'$ when the constants of the two gradings agree.
\lean{New.Grading, New.Grading.stringMap, New.Grading.besselGroup, New.Grading.unipotent, New.Grading.inclX, New.Grading.stringMap_eq_zero_of_gradeOf_ne, New.Grading.stringProj_stringMapFin, New.Grading.stringMapFin_stringProj, New.Seesaw.inclX_mul_stringMap_mul_inclX_inv, New.Seesaw.formAdjoint_fromRows}

For finite ideles $a$, $\pi$ and a norm-one adele $u$, the \emph{graded lattice basis} is obtained from the basis
of $V$ as follows. If $s$ is odd, multiply the string vectors by $u$ and replace the last vector $e_0$ of
$X\oplus\langle e_0\rangle$ by $e_0/\bar\pi+uz/(\pi\bar\pi)$, $z$ the middle vector; if $s$ is even, multiply the first half of the
string by $u/a$ and the second half by $u\bar a$. The point of $V$ \emph{spans the graded lattice} if its frame and
this basis span the same $\hat\OO_E$-lattice $\Lambda$. For a finite point $x$ write $\Lambda_x=x\Lambda$, $\Lambda^+_x$ for its
projection to $X^\perp$ and $\Lambda^-_x=\Lambda_x\cap X^\perp$, and drop the index when $x=1$. A lattice is \emph{graded} if it
contains the part in each grade of each of its vectors.
\lean{New.gradedLatticeBasis, New.Grading.SpansLattice, New.Seesaw.gluedGram, New.Seesaw.map_gluedGram, New.Seesaw.gluedGram_mul_eq_one, New.Seesaw.map_gradedGram, New.Seesaw.isHermitian_map_gradedGram_natCast, New.Seesaw.eq_rev_iff_of_odd, New.Seesaw.ne_rev_of_not_odd, New.eq_rev_iff, New.eq_of_eq_rev, New.odd_of_eq_rev, New.lineIdele, New.powerIdele, New.powerIdele_eq_mul, New.powerIdele_mul_zpow, New.lineIdele_divStar_pow, New.toUnits_divStar_pow}

\begin{proposition}[The graded lattice]\label{prop:graded-lattice}
Let $N=\pi\bar\pi$, with $\pi$ a uniformiser at the places of a set $P$ containing no conjugate pair and a unit
elsewhere.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The Gram matrix of the graded lattice basis is hermitian and invertible over every subring; over $\C$ the
form is congruent to a diagonal of signs, $\lfloor(s+1)/2\rfloor$ of them negative.
\item If the point spans the graded lattice, $\Lambda$ is graded, and $\Lambda^-$, $\Lambda^+$ are sums of lines on the string
vectors whose generators differ only by $N^{-1}$ at the middle vector. A vector of $\Lambda^+$ outside $\Lambda^-$ exists
only for odd $s$, and it generates $\Lambda^+$ over $\Lambda^-$ at some place above $N$.
\item If the constants of $Y$ and $Y'$ have the valuations of $a\bar a$ and $u=(a/\bar a)^{\lfloor(s+2)/2\rfloor}$, the shift
maps $\Lambda^+$ onto $a\Lambda'^-$.
\item If an integral $h\in\U(X\oplus\langle e_0\rangle)$ has last row $\equiv(0,\dots,0,1)$ modulo $\pi$, its image in $\U(V)$
stabilises $\Lambda$; if moreover $h\equiv1$ modulo a place $w$, the image is $\equiv1$ modulo $w$.
\end{enumerate}
\end{proposition}
\lean{New.Seesaw.isUnimodular_gradedLatticeBasis_gram, New.Seesaw.gram_gradedLatticeBasis_eq_gluedGram, New.Seesaw.exists_conjTranspose_mul_gradedGram_mul_eq_signMatrix, New.Seesaw.gram_stringFrame_eq_signMatrix, New.Seesaw.conjTranspose_stringFrame_one_mul_self, New.Seesaw.stringFrame, New.Seesaw.stringSign, New.Grading.SpansLattice.isGraded, New.Grading.SpansLattice.mem_lattice_iff, New.Grading.SpansLattice.mem_latticeMinus_iff, New.Grading.SpansLattice.mem_latticePlus_iff, New.Grading.SpansLattice.stringSum_mem_latticeMinus_iff, New.Grading.SpansLattice.stringSum_mem_latticePlus_iff, New.Grading.lineIdele_inv_mul_stringSum_mem_iff, New.Grading.SpansLattice.exists_gradedLatticeBasis_mulVec_eq, New.gradedLatticeBasis_mulVec_apply_inl, New.gradedLatticeBasis_mulVec_apply_inr, New.Grading.SpansLattice.map_stringMapFin_latticePlus, New.Grading.SpansLattice.odd_of_notMem_latticeMinus, New.Grading.SpansLattice.exists_pole_of_notMem_latticeMinus, New.Grading.SpansLattice.odd_and_exists_place_of_notMem_latticeMinus, New.Grading.SpansLattice.exists_place_generates_of_notMem_latticeMinus, New.Seesaw.IsSplitSquarefree.v_algebraMap, New.Seesaw.IsSplitSquarefree.algebraMap_mem_Ô, New.Seesaw.IsSplitSquarefree.star_notMem, New.Seesaw.IsSplitSquarefree.v_apply, New.Seesaw.IsSplitSquarefree.algebraMap_eq_mul_star, New.Grading.inclXFin_mem_stdLevel, New.Grading.exists_inclXFin_sub_one_eq, New.Grading.inclXFin_mem_levelOf, New.mem_levelOf_bot}

\begin{proof}
(a) In the graded basis the block of $X$ is the identity. A string vector $b_i$ pairs only with $b_{s-1-i}$; for odd $s$ both are multiplied by $u$, and $\langle ub_i,ub_{s-1-i}\rangle=u\bar u=1$, while for even $s$ one of them is multiplied by $u/a$ and the other by $u\bar a$, and the factors $a^{-1}$ and $\bar a$ of partners cancel, so the pairing is again $1$. For odd $s$ put $v=e_0/\bar\pi+uz/N$. Then
\[
  \langle v,v\rangle=\frac1{\pi\bar\pi}+u\bar u\,\frac{-N}{N^2}=0,\qquad\langle v,uz\rangle=u\bar u\,\frac{-N}{N}=-1,\qquad\langle uz,uz\rangle=-N ,
\]
and $v$ is orthogonal to $X$ and to the other string vectors. Hence the Gram matrix of the graded basis is that of the glued form: the identity on $X$, the antidiagonal $1$ on the string with $-N$ in the middle, and for odd $s$ the block $\begin{psmallmatrix}0&-1\\-1&-N\end{psmallmatrix}$ on $(v,uz)$. Its inverse is the
glued form with the parameters $N$ and $0$ exchanged, whose entries lie in every subring containing $N$; hence the Gram matrix is hermitian and invertible over every subring. Over $\C$, the complex frame whose columns are $(\sigma_bb_b+b_{s-1-b})/\sqrt2$, with $\sigma_b=-1$ for the first $\lfloor(s+1)/2\rfloor$ indices and $+1$ for the others, and $b_m/\sqrt N$ for
the middle index $m$, has the Gram matrix $\mathrm{diag}(\sigma)$: away from the middle, the columns $b$ and $s-1-b$ span a hyperbolic plane, are orthogonal because their signs are opposite, and have norms $\pm1$, and the middle column has norm $-N/N=-1$. With the identity on $X$ this gives the signature.

(b) Every vector of the graded basis is homogeneous: the vectors of $X$ and $e_0$ have grade $0$, the string vectors their own grades, and for odd $s$ the vector $v$ combines $e_0$ with the middle vector $z$, both of grade $0$. Hence the part in each grade of a lattice vector is again a lattice vector, and $\Lambda$ is graded. A vector of $\Lambda$ lies in $X^\perp$ exactly
when its coordinates on $X\oplus\langle e_0\rangle$ vanish; as $v$ is the only basis vector with a component on $e_0$, its coefficient must vanish, and the vector is an $\hat\OO$-combination of the scaled string vectors. Hence $\Lambda^-$ is the sum of the lines $\hat\OO\ell_ib_i$, with $\ell_i$ the scale of $b_i$ in the graded basis. The projection to
$X^\perp$ kills the vectors of $X$ and sends $v$ to $uz/N$, so $\Lambda^+$ is the same sum with the line of the middle vector replaced by $\hat\OO uz/N$, i.e.\ its generator multiplied by $N^{-1}$. Let $y\in\Lambda^+\setminus\Lambda^-$. Its coordinates agree with those of an element of $\Lambda^-$ except at the middle vector, so $s$ is odd, and its middle
coordinate divided by $u$ lies in $N^{-1}\hat\OO$ but not in $\hat\OO$. Since $N=\pi\bar\pi$ with $\pi$ a uniformiser on $P$, $\bar\pi$ a uniformiser on $\bar P$ and $P\cap\bar P=\emptyset$, $N$ has valuation $1$ at the places of $P\cup\bar P$ and $0$ elsewhere; hence the middle coordinate of $y$ has a simple pole at some place $w$ above $N$. Every
$y'\in\Lambda^+$ has at most a simple pole there, so $y'-cy$ has none at $w$ for the quotient $c\in\hat\OO_w$ of the two middle coordinates: $y$ generates $\Lambda^+$ over $\Lambda^-$ at $w$.

(c) Let $\mathfrak e^i$ be the string vector $b_i$ times the element of $E$ (a power of the constant of the grading) for which the shift sends $\mathfrak e^i$ to the corresponding vector $\mathfrak e'^i$ of $Y'$ when $i<s-1$, and kills $\mathfrak e^{s-1}$. As the constant has the valuations of $a\bar a$ and
$u=(a/\bar a)^{\lfloor(s+2)/2\rfloor}$, the scale $\ell_i$ of the graded basis is $a^{s-i}\bar a^{-1-i}$ times a power of $a\bar a$, and the powers of $a\bar a$ cancel place by place. Writing $\mathfrak l_i$ for the ideal of $a^{s-i}\bar a^{-1-i}$, one finds: $\sum_it_i\mathfrak e^i\in\Lambda^-$ if and only if $t_i\in\mathfrak l_i$ in grade at least $0$ and
$t_i\in N^{-1}\mathfrak l_i$ in negative grade; and $\sum_it_i\mathfrak e^i\in\Lambda^+$ if and only if $t_i\in\mathfrak l_i$ in positive grade and $t_i\in N^{-1}\mathfrak l_i$ in grade at most $0$. For $Y'$, with $s-1$ in place of $s$, the ideals are $\mathfrak l'_i=(a^{s-1-i}\bar a^{-1-i})$, so $a\mathfrak l'_i=\mathfrak l_i$; the grade of $\mathfrak e'^i$ in $Y'$ is
$s-2-2i$, which is at least $0$ exactly when the grade $s-1-2i$ of $\mathfrak e^i$ in $Y$ is positive. Hence, for every $i<s-1$, the condition on $t_i$ for $\Lambda^+$ is the condition for $a\Lambda'^-$, and the shift, which forgets the coordinate $t_{s-1}$, maps $\Lambda^+$ onto $a\Lambda'^-$.

(d) In rational coordinates the image of $h$ acts as $h$ on $X\oplus\langle e_0\rangle$ and as $1$ on the string, so its matrix in the frame of the graded basis is $1+R^{\mathsf H}MR$, with $R$ the integral rows of the frame at $X\oplus\langle e_0\rangle$ and $M=h-1$ for even $s$; for odd $s$, because the graded basis replaces $e_0$ by $e_0/\bar\pi+uz/N$,
$M$ is $h-1$ with its last row divided by $\pi$ and its last column divided by $\bar\pi$. The integral matrices whose last row is $\equiv(0,\dots,0,1)$ modulo $\pi$ form a group, so $h^{-1}=h^{\mathsf H}$ has the same property, and its last row read in $h$ says that the last column of $h$ is $\equiv e_0$ modulo $\bar\pi$. Hence the last row of $h-1$ is divisible by
$\pi$ and its last column by $\bar\pi$; the corner is divisible by both, and at every place one of $\pi$, $\bar\pi$ is a unit, so the corner divided by $\pi\bar\pi$ is integral. Hence $M$ is integral, the image of $h$ is integral with integral inverse, and it stabilises $\Lambda$. If moreover $h\equiv1$ modulo $w$, for the places $w$ used here, which with their conjugates lie outside $P$, then $\pi$ and $\bar\pi$ are
units at $w$, $M\equiv0$ modulo $w$, and each entry of $R^{\mathsf H}MR$ is a sum of products of an entry of $M$ with two integral elements, hence $\equiv0$ modulo $w$.
\end{proof}

\begin{proposition}[The lattices of the spaces $Y_k$]\label{prop:lattice-Y}
For $k<m$ the grading of $Y_k$ carries the constant $-(\jmath M\delta_E)^{-1}$, whose valuations are those of $a\bar a$ with
$a=\alpha/\bar\beta_M$; and the point of $Y_k$ spans the graded lattice of $a$, $\pi_N$ and
$u=(a/\bar a)^{\lceil(m-k)/2\rceil}$. The idele generating $(\bar\pi_M)$ has the valuations of $\bar\pi_M$, and
$\Nm(\bar\pi_M)=M^f$.
\end{proposition}
\lean{New.Data.spansLattice_gradingY, New.Data.v_gradingY_genericConst_eq_ideleA_mul_star, New.Data.v_alpha_mul_star_eq_ideleA_norm_mul_M, New.Data.v_chosenIdele, New.Data.absNorm_piM, New.Data.gradingY, New.Data.lastGrading, New.Data.latticeScale_two_mul}

\begin{proof}
The chosen idele generates the ideal of $\bar\pi_M$ and is $1$ away from the chosen places, so it has the valuations of $\bar\pi_M$; and $\bar\pi_M$ is an integer of $K$ of norm $M$, viewed in $E$, so the ideal it generates in $E$ has norm $M^{[E:K]}=M^f$. The self-duality of $\hat\OO_E$ under $(z,u)\mapsto\psi_f(\jmath\alpha\bar\alpha zu)$ says that the order of $\jmath\alpha\bar\alpha$ at
every place is minus that of the different, which $\delta_E$ generates; so $\jmath\alpha\bar\alpha\delta_E$ is a unit at every finite place. Since $a=\alpha/\bar\beta_M$ and $\beta_M\bar\beta_M$ has the valuations of $M$, $\alpha\bar\alpha$ has the valuations of $a\bar aM$, and therefore $\jmath M\delta_Ea\bar a$ is a unit at every finite place: the constant $-(\jmath M\delta_E)^{-1}$
has the valuations of $a\bar a$. The frame of $Y_k$ was chosen (\cref{def:spaces-Y}) to be the graded basis for $a$, $\pi_N$ and $u=(a/\bar a)^{\lceil(m-k)/2\rceil}$ up to $\GL(\hat\OO)$, which is the assertion that the point spans the graded lattice; note that $u$ gains one factor $a/\bar a$ from $k=2i+2$ to $k=2i$.
\end{proof}

\subsection{Unfolding a pair of lifts}\label{ss:unfold-pair}
For data $f$ on $\Hom(V,V')$ the \emph{constant term} $C_{\mathrm{sh}}(f)(g,h)$ is the mean, over the adelic maps
$V\to V'$ of positive degree modulo the rational ones, of the theta function of the Weil translate of $f$ by $(g,h)$,
Heisenberg translated by $\mathrm{sh}$. One unfolding step (\cref{prop:B-unfolding}) writes the period of a
$\psi_U$-equivariant function $W$ on $R_V$ against a theta descent as the integral over $R_{V'}(E^+)\backslash\U(V')(\Ad)$ of
the form against
\[
  \mathcal W'(h)=\int_{[R_V]}W(r)\,C_{\mathrm{sh}}(f)(r,h)\,dr ,
\]
and $\gamma\mapsto\mathcal W'(\gamma h)$ is again $\psi_U$-equivariant.
\lean{New.Grading.constTerm, New.Grading.constTermAtStringMap, New.Grading.unfoldStep, New.Seesaw.constTermAtStringMap_unipotent_mul_left, New.Seesaw.constTermAtStringMap_unipotent_mul_right, New.Seesaw.mul_constTermAtStringMap_unipotent_mul}

A \emph{pair of edges} $Y\to Y'\to Y''$ consists of gradings of $V$, $V'$, $V''$ with strings of lengths $s$, $s-1$
and $s-2$ (or $0$ if $s=1$), and an identification of the part of grade zero of $V^-\oplus V''$, where $V^-$ is $V$ with
the form negated, with $X^-\oplus X''$ plus $p$ hyperbolic planes. It gives a splitting of $\Hom(V',V^-\oplus V'')$ down to
$\Hom(X',X^-\oplus X'')$ and an embedding of $\U(X_0)$ into $\U(X'')$. The \emph{middle} pairs have one plane, the
\emph{last} pair none. The \emph{join} of data $f$, $f'$ on the two edges is the datum $f\star f'$ on
$\Hom(V',V^-\oplus V'')$ whose theta value is $z\ne0$ times the product of those of $f$ and $f'$.
\lean{New.Seesaw.DoubleLiftData, New.Seesaw.HasConsecutiveStrings.c_eq, New.Seesaw.HasConsecutiveStrings.length_last, New.Seesaw.HasConsecutiveStrings.odd_length, New.Seesaw.HasConsecutiveStrings.length_middle, New.Seesaw.DoubleLiftData.toHasConsecutiveStrings, New.Seesaw.GradeZeroPart, New.Seesaw.GradeZeroPart.splitting, New.Seesaw.GradeZeroPart.hom, New.Seesaw.GradeZeroPart.index, New.Seesaw.GradeZeroPart.incl, New.Seesaw.GradeZeroPart.gram_incl, New.Seesaw.GradeZeroPart.incl_eq_zero, New.Seesaw.GradeZeroPart.mem_range_index, New.Seesaw.GradeZeroPart.grade_add_eq_zero, New.Seesaw.GradeZeroPart.J_eq_zero_of_add_ne_zero, New.Seesaw.GradeZeroPart.proj_pos_mul_J, New.Seesaw.GradeZeroPart.inv_J_apply_eq_zero_of_pos, New.Seesaw.GradeZeroPart.card_pos_eq_card_neg, New.Seesaw.DoubleLiftData.homZeroPart, New.Seesaw.DoubleLiftData.splitting, New.Seesaw.DoubleLiftData.zeroPart, New.Seesaw.DoubleLiftData.embX, New.Seesaw.DoubleLiftData.det_embX, New.Seesaw.DoubleLiftData.intertwines, New.Seesaw.DoubleLiftData.gradeOne, New.Seesaw.DoubleLiftData.even_length_middle, New.Seesaw.DoubleLiftData.even_gradeOf, New.Seesaw.DoubleLiftData.even_card_add, New.Seesaw.middleDoubleLift, New.Seesaw.lastDoubleLift, New.Seesaw.stackedStringMap, New.Seesaw.stackedStringMapFin, New.Seesaw.DoubleLiftData.stackedStringMap_apply}

\begin{theorem}[Two unfolding steps are one double lift]\label{thm:two-steps}
Let $Y\to Y'\to Y''$ be a pair of edges with definite parts $X$, $X'$, $X''\supseteq X_0$. There is $z\in\C$ such that for
all characters $a$, $b$ of $\U(1)(\Ad)$, data $f$, $f'$ on the two edges, points $k\in\U(X_0)(\Ad)$ and continuous,
rationally invariant, $\psi_U$-equivariant $W$ on $R_V$,
\begin{multline*}
  \int_{[R_V]}\int_{[R_{V'}]}W(g)\,C_{\mathrm{sh}}(f)(g,r)\,C_{\mathrm{sh}'}(f')(r,k)\,dr\,dg\\
  =\int_{[\U(X)]}W(g)\,z\int_{[\U(X')]}\theta\Bigl(\omega_{a,b}(g,r,k)\,Z\bigl(\varrho(\mathrm{sh}^*,\mathrm{sh}')(f\star f')\bigr)\Bigr)\,dr\,dg,
\end{multline*}
where $\varrho(\mathrm{sh}^*,\mathrm{sh}')$ is the Heisenberg translation by the stacked map $V'\to V^-\oplus V''$, $Z$ is the zero
term along the splitting, and $\omega_{a,b}$ is the joint Weil action of $\U(X)\times\U(X')\times\U(X'')$. The zero term
intertwines the joint Weil actions of the graded and the definite spaces with no further scalar.
\end{theorem}
\lean{New.Seesaw.DoubleLiftData.exists_integral_constTermAtStringMap_mul_eq, New.Seesaw.DoubleLiftData.constTerm_mul_constTerm_eq_inv_mul_zeroTerm, New.Seesaw.DoubleLiftData.zeroTerm_stackedStringMap_planes, New.Seesaw.DoubleLiftData.exists_add_eq_homAtPoint_stackedStringMap, New.Seesaw.formAdjoint_stackedStringMap_mul_stackedStringMap, New.Seesaw.DoubleLiftData.zeroTerm_splitting_tripleWeil, New.Seesaw.GradeZeroPart.zeroTerm_hom_omega, New.Seesaw.integrable_algFormCoeff_mul_theta_tripleWeil, New.Seesaw.arrowProduct_integrated_polyVector}

\begin{proof}
\emph{The product of two constant terms.} The constant term of $f$ at $w$ is the mean of $\theta(\varrho(w+a)f)$ over the maps $a\colon V\to V'$ of positive degree, adelic modulo rational, and similarly for $f'$ at $w'$ with $a'\colon V'\to V''$. A map $V'\to V^-\oplus V''$ of positive degree for the grading of $V^-\oplus V''$ is a pair
$(a^*,a')$ with $a$, $a'$ of positive degree, so the mean over such maps is the iterated mean over $a$ and $a'$; and the theta value of the join is $z$ times the product of the theta values. Hence the product of the two constant terms is $z^{-1}$ times the value at $0$ of the zero term, along the splitting that removes the maps of nonzero degree, of
the join of the two Heisenberg translates.

\emph{The stacked map.} Write $T=\mathrm{sh}\colon V\to V'$ and $T'=\mathrm{sh}'\colon V'\to V''$ and $S=(T^*,T')$. Its adjoint for $V^-\oplus V''$ is $(-T,T'^*)$, so $S^\dagger S=-TT^*+T'^*T'$; both products depend only on the grading of $V'$ and the common constant, and they agree, so $S^\dagger S=0$: $S$ is isotropic, and translations by $S$ and by
any multiple of $S$ compose without a phase.

\emph{The unipotent variables.} Let $n$ be a unipotent point of $\U(V')$. In rational coordinates $S(n-1)$ is the sum of a map of positive degree and a map of degree zero that sends $X'$ into an isotropic half of the hyperbolic planes of grade zero; the matrix of the latter is the constant of the grading times the block of $n-1$ with rows the basis
vectors of grade one and columns $X'$. The zero term ignores translations by maps of positive degree, and translating by the stacked map and then by $S(n-1)$ is translating by $Sn$; so $z^{-1}$ times the zero term of the translate by $S$ of the join, evaluated at the map of degree zero just described, is the product of the constant terms of $f$ at
$n^{-1}T$ and of $f'$ at $T'n$. A unipotent element of $R_V$ in the first argument of the constant term moves into the map on the right, and one of $R_{V'}$ in the second argument moves into it on the left; this is what the last sentence says.

\emph{The integrals.} Write $g=u\,\iota_X(g_0)$ and $r=u'\iota_{X'}(r_0)$ with unipotent $u$, $u'$ and integrate first over the unipotent groups, whose quotients by the rational points have volume $1$. Over $[U_V]$ the integrand is invariant: $W$ transforms by $\psi_U$, and the product of the constant term with the characters of the pair transforms by
$\psi_U^{-1}$, because the string of $V$ has odd length and the constants of the two gradings agree. Over $[U_{V'}]$, by the previous paragraph, the integrand is the zero term evaluated at the degree-zero map attached to $u'$; as $u'$ runs over $[U_{V'}]$, these maps run over the adelic maps into the isotropic half of the planes modulo the rational ones,
with a fixed constant Jacobian, so the mean over $[U_{V'}]$ turns the zero term along the maps of nonzero degree into the zero term $Z$ along the splitting that removes also the hyperbolic planes. Collecting the constants of the two unfoldings and $z^{-1}$ into one constant $z$ gives the formula, with the remaining action of $(g_0,r_0,k)$ on
the translated datum.

\emph{No further scalar.} The zero term is taken in two stages: first to the part of grade zero of $\Hom(V',V^-\oplus V'')$, which is $\Hom(X',Z_0)$ with $Z_0$ the grade-zero part of $V^-\oplus V''$, and then off the hyperbolic planes of $Z_0$. At each stage the law of the zero term along a splitting
(\cref{ss:B-siegel-weil}) carries the Weil operator of the Levi component to that of the smaller space, times a power of the splitting character $\upsilon$ at the determinant. The characters of the pair are the determinant characters $a$, $b$, twisted by powers of $\upsilon$ depending on the ranks; on the graded spaces the twists of the target characters are
$\upsilon^{\pm1}$ according to the parities of the ranks, on the definite spaces they are trivial, and in the product of the two target characters $\upsilon$ cancels against the powers produced by the two stages, because the length of the string of $V'$ and the sum of the ranks of $V$ and $V''$ are even. Hence the zero term carries the joint Weil
operator of $(\iota g_0,\iota r_0,\iota k)$ to that of $(g_0,r_0,k)$ with no scalar.
\end{proof}

The \emph{finite evaluation} of a pair of edges is the linear map on joined finite data which translates by the finite
part of the stacked map, takes the finite part $Z_f$ of the zero term along the splitting, and splits the result into a
tensor of finite data for $\Hom(X,X')$ and $\Hom(X',X'')$ (a left inverse of the join). For the pair
$Y_{2i}\to Y_{2i+1}\to Y_{2i+2}$ it is the evaluation of the middle pair for $i<\varrho$ and of the last pair for
$i=\varrho$. The finite part $Z_f$ is not zero at the vacuum, obeys the law of the zero term for finite points of the
parabolic subgroup, and is equivariant for the finite joint Weil action.
\lean{New.Seesaw.DoubleLiftData.finEval, New.Seesaw.DoubleLiftData.arrowTensor_finEval, New.Seesaw.DoubleLiftData.finEval_arrowProduct_equivariant, New.Seesaw.zeroTermFin, New.Seesaw.zeroTermFin_eq, New.Seesaw.exists_zeroTermFin_ne_zero, New.Seesaw.zeroTermFin_omega, New.Seesaw.zeroTermFin_mem_finitePart, New.Seesaw.zeroTermFin_vacElem_ne_zero, New.Seesaw.exists_zeroTerm_rho_integrated_eq, New.Space.Splitting.iFin, New.Space.Splitting.isotropicBasisFin, New.Space.Splitting.conjTranspose_isotropicBasisFin, New.Data.doubleLiftEvalY, New.Data.doubleLiftEvalY_inclXFin}

These properties of $Z_f$ are proved as follows. The finite part is $f\mapsto Z(v\otimes f)$ for the Fock vacuum $v$ moved by the real part of a point adapted to the splitting, and the law of $Z$ for the parabolic subgroup restricts to finite points, which do not move $v$. At the image $\omega(1,g_f)\mathrm{vac}$ the zero
term is that of $\omega(g)\mathrm{vac}$, a nonzero multiple of the vacuum; so $Z_f$ does not vanish on the finite part, and since the finite translates of the vacuum span the finite part and $Z_f$ commutes with them up to a root of unity, it does not vanish at the vacuum. For the equivariance, the images
$\iota_X$, $\iota_{X'}$, $\iota_{X''}$ fix the shifts (they act on $X$, $X'$, $X''$, which the shifts kill or avoid), so the joint action passes the translation by the stacked map, and by the last part of the proof of \cref{thm:two-steps} it passes the zero term with no scalar; it then splits over the two factors of the join.

\subsection{The unfolded functions}\label{ss:unfolded}
Fix a source form $\varphi$, a linear form $t$ on its values and an archimedean point $g$ of $\U(Y_0)$. The
\emph{outer variables} are points $g_j=(\xi_j,y_j)$ of $\U(Y_j)(\Ad)$, $\xi_j$ archimedean and $y_j$ finite. The datum of
lift $j+1$ moved by $g_j$ is $\omega(g_j,1)(\varphi_{\rm harm}\otimes\Upsilon_{j+1})$, and the \emph{unfolded functions} are
defined by
$\mathcal W_0=\mathcal W_\varphi$ on $R_0$ and
\[
  \mathcal W_{k+1}(h)=\int_{[R_k]}\mathcal W_k(r g_k)\,C_{\mathrm{sh}}\bigl(\omega(g_k,1)(\varphi_{\rm harm}\otimes\Upsilon_{k+1})\bigr)(r,h)\,dr
\]
for $k\le2\varrho+1$, where $\mathcal W_k(rg_k)$ is read as $\mathcal W_0(r)$ for $k=0$. Each $\mathcal W_{k+1}$ is continuous, left
invariant under $R_{k+1}(E^+)$, and $\gamma\mapsto\mathcal W_{k+1}(\gamma g_{k+1})$ is $\psi_U$-equivariant on $R_{k+1}$. The
\emph{translated data} of lift $k+1$ are the finite data $\omega_f(y_k,y_{k+1})\Upsilon_{k+1}$, and the \emph{evaluated datum}
$\phi_i(y)$ of the pair $i$ is the finite evaluation of the two translated data of lifts $2i+1$, $2i+2$.
\lean{New.Data.movedDatum, New.Data.twistedPairWeil_movedDatum, New.Data.constTermAtStringMap_movedDatum, New.Data.unfoldStageOn, New.Data.unfoldStage, New.Data.unfoldStageOn_succ, New.Data.unfoldStageOn_update, New.Data.unfoldStage_update, New.Data.isEquivariant_unfoldStageOn, New.Data.continuous_unfoldStage, New.Data.fixesLeft_ratBessel_unfoldStage, New.Data.integral_unfoldStageOn, New.Data.translatedPointDatumY, New.Data.evaluatedDatum, New.Data.evaluatedDatum_out, New.Data.liftWeilFin_pointDatumY, New.Data.liftWeilFin_translatedPointDatumY, New.Data.map_evaluatedDatum_of_conj_mem, New.Data.inclXFin_mem_chosenLevel}

Each of these properties is the conclusion of \cref{prop:B-unfolding} at the step $k+1$, applied to the function $\gamma\mapsto\mathcal W_k(\gamma g_k)$, which is $\psi_U$-equivariant by the previous step; the constants of the gradings of all $Y_k$ are the same number $-(\jmath M\delta_E)^{-1}$, as the proposition requires.
By construction $\mathcal W_{k+1}$ depends only on the outer variables $g_j$ with $j\le k$.

\begin{theorem}[The unfolded functions are upper chains]\label{thm:unfolded-upper}
Let $\Theta_i(y)$ be the composite of the first $i$ double lifts $X_0\to\dots\to X_{2i}$ with kernels of \cref{ss:composite-lift}
and finite data $\phi_0(y),\dots,\phi_{i-1}(y)$. For every $i$ with $2i\le2\varrho+1$ and all archimedean $\xi$ there is a linear
form $l$, independent of $\vartheta$, $\varphi$ and $y$, such that $\mathcal W_{2i}$ restricted to $R_{2i}$ is the Bessel function
$\mathcal W$ of $\Theta_i(y)\varphi$ at $l$; and for $2i<2\varrho+1$ and every archimedean $x$ there is $l$ with
\[
  \mathcal W_{2i+2}\bigl(\iota_X(g)\,(x,y_{2i+2})\bigr)=l\bigl((\Theta_{i+1}(y)\varphi)(\iota g)\bigr)\qquad(g\in\U(X_{2i+2})(\Ad)).
\]
\end{theorem}
\lean{New.Data.exists_unfoldStageOn_even_eq_sourceFn, New.Data.exists_unfoldStage_eq_algFormCoeff, New.Data.exists_unfoldStage_eq_algFormCoeff_of_sourceFn, New.Data.exists_zeroTerm_eq_integrated, New.Seesaw.integral_theta_tripleWeil_eq_lift_comp}

\begin{proof}
Induction on $i$. For $i=0$ the function on $R_0$ is $\mathcal W_\varphi$, the Bessel function of $\varphi=\Theta_0(y)\varphi$ at $t$. Suppose that the function that $2i$ steps leave on $R_{2i}$ is the Bessel function of $\psi=\Theta_i(y)\varphi$ at a linear form $l$, that is, the $\psi_U$-equivariant function equal to the
coefficient $l(\psi(g))$ on $\iota\U(X_{2i})(\Ad)$.

\emph{Two steps.} Steps $2i+1$ and $2i+2$ are the left side of \cref{thm:two-steps} for the pair $Y_{2i}\to Y_{2i+1}\to Y_{2i+2}$, with $W$ this function, $f$ and $f'$ the data of lifts $2i+1$ and $2i+2$ moved by the outer variables, and the third point $(x,y_{2i+2})$. By the theorem they equal $z$ times a
double theta integral over $[\U(X_{2i})]\times[\U(X_{2i+1})]$ of the datum $Z(\varrho(\mathrm{sh}^*,\mathrm{sh}')(f\star f'))$ moved by the joint Weil action.

\emph{The datum is a pure tensor.} Each of the operations (moving by the outer variables, the join, the translation by the stacked map and the zero term) acts separately on the real and on the finite factor of a pure tensor, and on the real factor the characters act through their weights, which do not depend on $\vartheta$. Hence the datum is
$v\otimes\phi_i(y)$, carried to $\Hom(X_{2i+1},X_{2i}^-\oplus X_{2i+2})$ by the join, with a Fock vector $v$ that depends on the archimedean outer variables and on $x$ but not on $\vartheta$, $\varphi$ or $y$; the finite factor is the finite evaluation of the two translated data, by definition the evaluated datum $\phi_i(y)$.

\emph{Double lifts.} It remains to see that, for every Fock vector $u$ and linear form $l$, there is $l''$ such that the double integral of $\theta$ of $u\otimes\Phi$ moved by $(g_0,r,k)$ against the coefficient $l(\psi(g_0))$ is the coefficient at $l''$ of the composite of the two lifts with finite data $\Phi$ applied to $\psi$. For $u=PQ$ a
product of a polynomial on $\Hom(X_{2i},X_{2i+1})$ and one on $\Hom(X_{2i+1},X_{2i+2})$ (the variables of $P$ transposed into the block of $X_{2i}$), the datum $PQ\otimes\Phi$ is the join of $P\otimes\Phi_1$ and $Q\otimes\Phi_2$ for $\Phi=\Phi_1\otimes\Phi_2$, and its kernel is $z$ times the product of the two theta kernels; so the double integral is
an iterated theta lift between definite spaces, which \cref{sec:kernels} computes as a class sum of jets, and $l''$ exists. Sums of such products are the Fock polynomials; these are dense in the Fock space, the integral is continuous in $u$, and the families given by linear forms $l''$ make up a finite-dimensional, hence closed, space; so the
claim holds for every $u$, and with $u=v$ it gives the second display. As $\mathcal W_{2i+2}$ is $\psi_U$-equivariant on $R_{2i+2}$, it is determined by its values on $\iota\U(X_{2i+2})(\Ad)$, and the first statement for $i+1$ follows with $l''$ in place of $l$.
\end{proof}

\subsection{The support of the unfolded functions}\label{ss:support}
A finite point $x$ of $\U(Y_j)$ \emph{has the lattice bounds} for $(\mathfrak q,k)$ if $\bar{\mathfrak q}^k\Lambda^-\subseteq\Lambda^-_x$ and
$\mathfrak q^k\Lambda^-_x\subseteq\Lambda^-$. It has \emph{bounded orbit} if some point $rx$, $r\in R_j(\Ad_{\mathrm f})$, has a graded
lattice and the bounds. The lattice of $x$ \emph{splits} along $X$ at a place $w$ if there $\Lambda^+_x\subseteq\Lambda^-_x$.
\lean{New.Grading.HasLatticeBounds, New.Grading.HasBoundedOrbit, New.Grading.LatticeSplitsAt, New.Grading.LatticeSplitsAt.conj, New.Grading.LatticeSplitsAt.idem_smul_sub_stringProj_mem}

\begin{lemma}[The shift at a nonzero constant term]\label{lem:frequency}
Let the constant term at $\mathrm{sh}$ of the Weil translate by $(x,x')$ of a datum fixed by the Heisenberg translations
by $b\,\hat\OO^{\iota'\times\iota}$ be nonzero. Then some matrix $T$ with $T\Lambda_{x}\subseteq\Lambda_{x'}$ agrees with $(\bar b/\alpha)\,\mathrm{sh}$ up to
a matrix that does not lower grades; and if $r$, $r'$ are finite points of the Bessel groups for which $\Lambda_{rx}$, $\Lambda_{r'x'}$
are graded, then $(\bar b/\alpha)\,\mathrm{sh}\,\Lambda^+_{rx}\subseteq\Lambda'^-_{r'x'}$.
\end{lemma}
\lean{New.Grading.exists_mapsTo_lattice_hasDegreeGe_sub_smul_stringMap, New.Grading.smul_map_stringMapFin_latticePlus_le, New.Grading.IsGraded.mulVec_mem_of_homogeneous, New.Grading.zeroTermFin_finHeisenbergOp_stringMap_ne_zero, New.Grading.xFin_mulVec_finCoord_homAtPoint_sub, New.Grading.hasDegreeGe_zero_mul_mul_sub, New.Grading.hasDegreeGe_zero_ratCoordMatrixFin}

\begin{proof}
\emph{The finite zero term.} The constant term at $\mathrm{sh}$ of the translate of $t\otimes f$ by $(x,x')$ is the theta value of the zero term, along the splitting $D$ that removes the maps of positive degree, of the translate by $\mathrm{sh}$ (\cref{ss:B-unfolding}); each operation acts separately on the real and finite factors, and the characters contribute
a scalar. Hence if the constant term does not vanish, the finite zero term $Z_f$ does not vanish at $\varrho(\mathrm{sh}_f)\omega_f(x,x')f$.

\emph{The support of $Z_f$.} Let $k$ be the finite isotropic frame of $D$ and $k^\perp$ the kernel of $k^{\mathsf H}$. Suppose $g$ is fixed by the Heisenberg operators of $\mathcal M\hat\OO^n$, with $\mathcal M\mathcal M'^{\mathsf H}=1$, and $Z_f(\varrho(y)g)\ne0$. Rescale $k$ by a $t$ so that $\mathcal M'^{\mathsf H}kt$ is integral with an integral left inverse $L$. A
vector $\zeta$ of the isotropic subspace is a period of $Z_f$, and if it is also a period of $g$, then the commutator of the translations by $\zeta$ and by $y$, the scalar $\psi(\langle\zeta,y\rangle)$, fixes the nonzero vector $Z_f(\varrho(y)g)$, hence equals $1$. For $\xi$ integral, $\zeta=kt\,\xi$ is such a vector: it is
$\mathcal M(\mathcal M'^{\mathsf H}kt\,\xi)$ with $\mathcal M'^{\mathsf H}kt\,\xi$ integral. Hence $\psi(\langle\xi,(kt)^{\mathsf H}y\rangle)=1$ for all integral $\xi$, and $v=(kt)^{\mathsf H}y$ is integral, since the standard lattice is its own dual. With $l=L^{\mathsf H}v$ one has $(kt)^{\mathsf H}\mathcal M'l=v$, so $y-\mathcal M'l\in k^\perp$.

\emph{The matrix $T$.} Apply this to $g=\omega_f(x,x')f$, which is fixed by the translations by $b\,\omega_f(x,x')\hat\OO^{\iota'\times\iota}$, so that $\mathcal M'$ is $\bar b^{-1}$ times the action of $(x,x')$; and $k^\perp$ consists of the maps of degree at least $0$. Hence the finite coordinates of $\mathrm{sh}$, that is $\mathrm{sh}_f/\alpha$, are
$\bar b^{-1}$ times the image under $(x,x')$ of an integral matrix $l$, up to a map of degree at least $0$. In rational coordinates the image of $l$ is $T=x'lx^{-1}$, which maps $\Lambda_x$ into $\Lambda_{x'}$, and $T-(\bar b/\alpha)\mathrm{sh}$ does not lower grades.

\emph{Graded points.} For $r$, $r'$ in the finite Bessel groups, $r'Tr$ maps $\Lambda_{rx}$ into $\Lambda_{r'x'}$; the matrices of $r$ and $r'$ in rational coordinates do not lower grades (they fix the string vectors of grade $\ge0$ up to vectors of higher grade), degrees add under multiplication, and $\mathrm{sh}$ is homogeneous of degree $-1$, so
$r'Tr-(\bar b/\alpha)\mathrm{sh}$ again does not lower grades. Its part of degree $-1$ is therefore $(\bar b/\alpha)\mathrm{sh}$. If $\Lambda_{rx}$ and $\Lambda_{r'x'}$ are graded, the part of degree $-1$ of a map between them maps the first into the second, being the sum over the grades $d$ of the parts from grade $d$ to grade $d-1$, each of which
maps the graded pieces correctly. Finally $\mathrm{sh}$ kills $X$, so $\mathrm{sh}\,y=\mathrm{sh}\,y^+$ for the projection $y^+$ of $y$ to $X^\perp$, and $\mathrm{sh}$ has image in $X'^\perp$. Hence $(\bar b/\alpha)\mathrm{sh}\,\Lambda^+_{rx}=(\bar b/\alpha)\mathrm{sh}\,\Lambda_{rx}\subseteq\Lambda_{r'x'}\cap X'^\perp=\Lambda'^-_{r'x'}$.
\end{proof}

\begin{proposition}[The sandwich]\label{prop:sandwich}
Let $Y$, $Y'$ be gradings with strings of lengths $s$, $s-1$ whose points span graded lattices, with $\mathrm{sh}\Lambda^+=a\Lambda'^-$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\mathfrak q^k\Lambda^-_x\subseteq\Lambda^-$ and $(\bar{\mathfrak q}/a)\,\mathrm{sh}\,\Lambda^+_x\subseteq\Lambda'^-_{x'}$, then $\bar{\mathfrak q}^{k+1}\Lambda'^-\subseteq\Lambda'^-_{x'}$.
\item Let $\mathfrak q$ be a unit above $N$. If $\bar{\mathfrak q}^k\Lambda^-\subseteq\Lambda^-_x$, then either $x$ has the lattice bounds for
$(\mathfrak q,k)$, or $s$ is odd and the lattice of $x$ splits at some place dividing $\pi_N$.
\item If the lattice of $x$ splits at $w$, the integral scalars of $X$ supported at $w$ and $\bar w$ preserve $\Lambda_x$.
\item If every point $rx$ with graded lattice has the bounds, $x$ has bounded orbit; if some $rx$ is integral, $x$ has
bounded orbit for $k=0$.
\end{enumerate}
\end{proposition}
\lean{New.Grading.smul_latticeMinus_le_of_map_latticePlus, New.Grading.SpansLattice.hasLatticeBounds_or_latticeSplitsAt, New.Grading.latticeSplitsAt_of_generates, New.Grading.LatticeSplitsAt.conj_scalarFin_mem, New.Grading.inclXFin_scalarFin_mulVec, New.Grading.inclXFin_scalarFin_map_evalAt, New.Grading.HasBoundedOrbit.of_forall, New.Grading.SpansLattice.hasBoundedOrbit_zero, New.Grading.exists_isGraded}

\begin{proof}
\emph{Duality.} The lattice $\Lambda_x$ is self-dual and $X^\perp$ is nondegenerate, so the dual of $\Lambda^-_x=\Lambda_x\cap X^\perp$ in $X^\perp$ is the projection $\Lambda^+_x$, and conversely. The dual of $cL$ is $\bar c^{-1}L^\vee$, and duality reverses inclusions. Hence an inclusion $\mathfrak q^k\Lambda^-_x\subseteq\Lambda^-$ is equivalent to
$\bar{\mathfrak q}^k\Lambda^+\subseteq\Lambda^+_x$, and $\bar{\mathfrak q}^k\Lambda^-\subseteq\Lambda^-_x$ is equivalent to $\mathfrak q^k\Lambda^+_x\subseteq\Lambda^+$.

(a) By duality $\bar{\mathfrak q}^k\Lambda^+\subseteq\Lambda^+_x$. Apply $(\bar{\mathfrak q}/a)\mathrm{sh}$ and use $\mathrm{sh}\Lambda^+=a\Lambda'^-$:
\[
  \bar{\mathfrak q}^{k+1}\Lambda'^-=(\bar{\mathfrak q}/a)\,\mathrm{sh}\,\bar{\mathfrak q}^k\Lambda^+\subseteq(\bar{\mathfrak q}/a)\,\mathrm{sh}\,\Lambda^+_x\subseteq\Lambda'^-_{x'} .
\]

(b) By duality $\mathfrak q^k\Lambda^+_x\subseteq\Lambda^+$, hence $\mathfrak q^k\Lambda^-_x\subseteq\mathfrak q^k\Lambda^+_x\subseteq\Lambda^+$. If $\mathfrak q^k\Lambda^-_x\subseteq\Lambda^-$, the bounds hold. Otherwise take $y\in\Lambda^-_x$ with $\mathfrak q^ky\in\Lambda^+\setminus\Lambda^-$. By \cref{prop:graded-lattice}(b), $s$ is odd and $\mathfrak q^ky$ generates
$\Lambda^+$ over $\Lambda^-$ at a place $w$ above $N$. There $\mathfrak q$ and $\bar{\mathfrak q}$ are units, so the two inclusions read $\Lambda^-\subseteq\Lambda^-_x$ and $\Lambda^+_x\subseteq\Lambda^+$ at $w$, and
\[
  \Lambda^+_x\subseteq\Lambda^+=\Lambda^-+\hat\OO_w\,\mathfrak q^ky\subseteq\Lambda^-_x\qquad\text{at }w ,
\]
because $y\in\Lambda^-_x$: the lattice of $x$ splits at $w$. Since $\Lambda_x$ is self-dual, splitting at $w$ is equivalent to splitting at $\bar w$, so the place may be taken in $P$; and it divides $\pi_N$.

(c) The point of $\U(X^\perp\oplus X)$ that scales $X$ by $z$ sends $y$ to $y+(z-1)(y-y^+)$, with $y^+$ the projection to $X^\perp$. If the lattice splits at $w$, then for $y\in\Lambda_x$ the component at $w$ of $y^+$ lies in $\Lambda^-_x\subseteq\Lambda_x$, hence so does that of $y-y^+$; the same holds at $\bar w$, as splitting at $w$ implies splitting at $\bar w$. For $z$
integral, of norm one and equal to $1$ off $w$ and $\bar w$, the vector $(z-1)(y-y^+)$ is supported at $w$, $\bar w$ and is there an integral multiple of a lattice vector; so the scaling maps $\Lambda_x$ into itself, and so does its inverse, the scaling by $\bar z$. In other words, its conjugate by $x$ is integral and trivial off $w$ and
$\bar w$.

(d) Every orbit of the finite Bessel group contains a point whose lattice is graded, by the Iwasawa decomposition for the flag of the grades (\cref{ss:B-unfolding}); if all such points have the bounds, one of them has both properties, which is the definition of a bounded orbit. If $rx$ is integral, its lattice is $\Lambda$, which is graded by
\cref{prop:graded-lattice}(b) and has the bounds for $k=0$.
\end{proof}

\begin{theorem}[Support of the unfolded functions]\label{thm:support}
Let $\varphi$ be ramified and $y_0\in J_M$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the lattice of $x$ splits along $X_{2j+2}$ at a place $w\mid\pi_N$, or if $x^{-1}z_wx\in J_{2j+2}$ for the scaling $z_w$
of \cref{ss:composite-lift} acting on $X_{2j+2}$, then $\mathcal W_{2j+2}(\gamma(a,x))=0$ for all $\gamma\in R_{2j+2}(\Ad)$ and
archimedean $a$.
\item If $\mathcal W_j(a,x)\ne0$ for some $j=k+1\le2\varrho+1$ and $r'\in R_j(\Ad_{\mathrm f})$ makes $\Lambda_{r'x}$ graded, then $r'x$ has the
lattice bounds for $(\mathfrak q,j)$. In particular $x$ has bounded orbit.
\end{enumerate}
\end{theorem}
\lean{New.Data.unfoldStage_eq_zero_of_latticeSplitsAt, New.Data.unfoldStage_eq_zero_of_scalingGenerator, New.Data.hasLatticeBounds_of_unfoldStage_ne_zero, New.Data.finHeisenbergOp_generator_smul_pointDatumY, New.Data.map_stringMapFin_latticePlus_gradingY}

\begin{proof}
(a) \emph{The scaling case.} Put $x$ in the last outer variable: by \cref{thm:unfolded-upper}, with $y_{2j+2}=x$, the value $\mathcal W_{2j+2}(\gamma(a,x))$ is a coefficient of $(\Theta_{j+1}(y)\varphi)(g)$ for a point $g$. The image $Z$ of the scalar $z_w$ on $X_{2j+2}$ lies in the Bessel group, and
$x^{-1}Zx\in J_{2j+2}$ means that $(1,Z)$ fixes the translated datum of lift $2j+2$, since the level fixes the datum $\Upsilon_{2j+2}$ and the tame characters are trivial on it. The finite evaluation carries $\omega(1,Z)$ on the data of the $Y_k$ to $\omega(1,z_w)$ on the second factor of $\phi_j(y)$
(\cref{ss:unfold-pair}), so $\omega(1,z_w)$ on the last factor fixes the tensor of the chain $\Theta_{j+1}(y)$. By the argument of \cref{prop:characters-N}, the chain then sends $\psi-z_w\psi$ to $0$ for every $\psi$, and since $\varphi$ is ramified, $\varphi$ is a sum of such differences; so the value vanishes.

\emph{The splitting case.} If the lattice of $x$ splits at $w\mid\pi_N$, \cref{prop:sandwich}(c) shows that $x^{-1}z_wx$ is integral and trivial off $w$ and $\bar w$. The places $w$, $\bar w$ lie above $N$, so they are neither chosen places nor places of $Q$ (all places above $N$ are split and lie in $P\cup\bar P$, which $Q$ avoids); so
$x^{-1}z_wx$ reduces to $1$ at all level places and lies in $J_{2j+2}$, and the first case applies.

(b) Induction on $k$, for all points and all graded translates. Suppose $\mathcal W_{k+1}(a,x)\ne0$. By the definition of $\mathcal W_{k+1}$ as an integral over $[R_k]$, some $r\in R_k$ gives a nonzero integrand: the function of the previous stage is nonzero at $rg_k$ and the constant term of the moved datum of lift $k+1$ is nonzero at
$(rg_k,(a,x))$. Let $r_0$ in the finite Bessel group make the lattice of $r_0ry_k$ graded. For $k=0$ take $r_0=r^{-1}$: the point $y_0\in J_M$ is integral, so its lattice is $\Lambda$, which is graded and has the bounds for $0$ (\cref{prop:sandwich}(d)); for $k>0$ the function of the previous stage at $rg_k$ is a value of $\mathcal W_k$,
so the induction hypothesis gives the bounds for $(\mathfrak q,k)$ at $r_0ry_k$.

\emph{Frequency.} Let $b=\mathfrak q c$, with $c$ the chosen idele, generate the modulus of the twist, the product of the chosen places and the places of $Q$. The datum of lift $k+1$ is fixed by the Heisenberg translations by $b\hat\OO$: $\Upsilon_{k+1}$ is the vacuum away from the level places and the indicator of the inclusion matrix modulo the
modulus there, a combination of translates $\varrho(t)\mathrm{vac}$ with $\bar bt$ integral, and the translations by $b\hat\OO$ commute with these and fix the vacuum. With $a=\alpha/\bar c$ one has $\bar b/\alpha=\bar{\mathfrak q}/a$. Hence \cref{lem:frequency} gives $(\bar{\mathfrak q}/a)\,\mathrm{sh}\,\Lambda^+_{r_0ry_k}\subseteq\Lambda'^-_{r'x}$.

\emph{Sandwich.} By \cref{prop:lattice-Y} and \cref{prop:graded-lattice}(c), $\mathrm{sh}\Lambda^+=a\Lambda'^-$. With the upper bound $\mathfrak q^k\Lambda^-_{r_0ry_k}\subseteq\Lambda^-$, \cref{prop:sandwich}(a) gives the lower bound $\bar{\mathfrak q}^{k+1}\Lambda'^-\subseteq\Lambda'^-_{r'x}$. The idele $\mathfrak q$ is a unit above $N$, since no place of
$Q$ lies above $N$; so \cref{prop:sandwich}(b) gives the upper bound unless the string of $Y_{k+1}$ has odd length, i.e.\ $k+1$ is even, and the lattice of $r'x$ splits at a place dividing $\pi_N$. In that case (a) gives $\mathcal W_{k+1}(\gamma(a,r'x))=0$ for all $\gamma\in R_{k+1}(\Ad)$, and with $\gamma=(1,r'^{-1})$ this contradicts $\mathcal W_{k+1}(a,x)\ne0$.
Hence $r'x$ has the bounds for $(\mathfrak q,k+1)$. As every graded point of the orbit of $x$ has the bounds, $x$ has bounded orbit by \cref{prop:sandwich}(d).
\end{proof}

\subsection{Cuts}\label{ss:cuts}
Let $S$, $A\supseteq J$ be subgroups of a locally compact group $H$, and $T$ a finite set of cosets of $J$. The \emph{cover
multiplicity} of $t\in H/J$ is the number of classes $r\in S/(S\cap A)$ with $r^{-1}t\in T$ (zero if there are infinitely
many). A \emph{cut} for stage $j>0$ is a finite set $\Omega_j$ of classes of $\U(Y_j)(\Ad_{\mathrm f})$ modulo $J_j$ which is stable
under $R_j(\Ad_{\mathrm f})\cap J^\circ_j$, whose points are integral at the places prime to $q$, on which the multiplicity
$m_j$ (for $S=R_j(\Ad_{\mathrm f})$, $A=J^\circ_j$) divides a power of $q$, and on which $m_j\ne0$ at every point of bounded orbit for
$(\mathfrak q,j)$. Put $\Omega_0=J_M/J_0$ with $m_0=1$.
\lean{New.Seesaw.coverMultiplicity, New.Seesaw.coverMultiplicity_smul, New.Seesaw.coverMultiplicity_eq_index_stabilizer, New.Data.IsStageCut, New.Data.IsStageCut.integral, New.Data.IsStageCut.mem_iff_smul_mem, New.Data.IsStageCut.multiplicity_dvd_pow, New.Data.IsStageCut.ne_zero_of_hasBoundedOrbit, New.Data.cutPoints, New.Data.cutMultiplicity, New.Data.isStageCut_cutPoints, New.Data.mk_mem_cutPoints_zero}

\begin{proposition}[Integrals as weighted coset sums]\label{prop:coset-sum}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $J\le A\le B$ be levels of $\U(V)(\Ad_{\mathrm f})$, $D$ compact with $D\subseteq B$ and, for each $x\in D$, $(xux^{-1})^{q^n}\in A$
for all $u\in J$ and some $n$; and let $W$ be a property such that each $x$ with $W(x)$ has $rx\in D$ for some $r\in S$. Then
there is a finite $T$, stable under $S\cap A$, with points in $B$, on which and at every point with $W$ the
multiplicity divides a power of $q$.
\item For a grading of $V$ and a level $A$ there is $\kappa$ such that: for every level $J$, cut $T$ stable under
$R_V(\Ad_{\mathrm f})\cap A$, and continuous, rationally invariant, integrable $f$ on $R_V(E^+)\backslash\U(V)(\Ad)$ with $m\ne0$ on its
support and $\int_{[R_V]}f(rt)\,dr=[J^\circ:J]\,a(t_\infty)b(t_f)$ for $t_f\in T$,
\[
  \int_{R_V(E^+)\backslash\U(V)(\Ad)}f=\kappa\sum_{t\in T}m(t)^{-1}\,b(t).
\]
\end{enumerate}
In particular cuts exist for every stage.
\end{proposition}
\lean{New.Seesaw.exists_finset_coverMultiplicity_dvd_pow, New.Grading.exists_integral_eq_sum_over_cut, New.Seesaw.exists_index_stabilizer_dvd_pow, New.Seesaw.exists_index_dvd_pow_of_pow_mem, New.Seesaw.integral_quotMeasure_eq_integral_withDensity, New.Seesaw.lintegral_indicator_inv_coverMultiplicity, New.Seesaw.integral_withDensity_mul_eq_mul, New.Seesaw.measure_union_cosets, New.Seesaw.lintegral_besselGroup_cutoff_mul, New.Seesaw.integral_indicator_smul_quotient, New.Data.exists_isStageCut, New.Data.exists_conj_pow_mem_stdLevel, New.Grading.exists_finite_representatives}

\begin{proof}
(a) \emph{Multiplicities as indices.} Let $C$ be a set of representatives, one in each $S$-orbit, of the cosets $xJ$ whose $S$-orbit meets $DJ/J$, and let $T$ be the union of the orbits of $C$ under $S\cap A$. The multiplicity is constant on $S$-orbits: left translation by $p^{-1}$ carries the classes counted at $pt$ to those counted at $t$. At
$t=xJ\in C$, the classes $r(S\cap A)$ with $r^{-1}t\in T$ are those with $r^{-1}t$ in the $(S\cap A)$-orbit of $t$, i.e.\ the orbit of the trivial class under the stabiliser $Z=S\cap xJx^{-1}$ of $t$; so the multiplicity is the index $[Z:Z\cap A]$. This index is finite, because $Z$ lies in the compact group $xAx^{-1}$ and $A$ is
open.

\emph{The index divides a power of $q$.} Every element of $Z$ is $xux^{-1}$ with $u\in J$, and by hypothesis $(xux^{-1})^{q^n}\in A$; so the $q^n$-th power of every element of $Z$ lies in $Z\cap A$. Let $N$ be the normal core of $Z\cap A$ in $Z$, a subgroup of finite index. In the finite group $Z/N$ every element has order dividing $q^n$, so
by Cauchy's theorem every prime dividing its order divides $q$, and its order, hence $[Z:Z\cap A]$, divides a power of $q$.

\emph{The cut.} $T$ is stable under $S\cap A$ by construction. It is finite, because it lies in the image of the compact set $AD$ in $H/J$ and $J$ is open; and its points lie in $B$, because $D\subseteq B$ and $A\subseteq B$. At a point of $T$ the multiplicity is that at a point of $C$, and if $W(x)$, then $rx\in D$ for some $r\in S$, so the
$S$-orbit of $xJ$ contains a point of $C$ and the multiplicity is again that at a point of $C$. In both cases it divides a power of $q$.

(b) \emph{A weight.} Let $\eta$ be the Haar measure on $S=R_V(\Ad_{\mathrm f})$ that gives $S\cap A$ the mass $1$. The function $\psi=\sum_{t\in T}m(t)^{-1}\mathbf1_{tJ}$ on $\U(V)(\Ad_{\mathrm f})$ satisfies
\[
  \int_S\psi(u^{-1}t)\,d\eta(u)=\begin{cases}1,&m(t)\ne0,\\0,&m(t)=0,\end{cases}
\]
because the multiplicity is constant on the orbit of $t$ and the integrand is the constant $m(t)^{-1}$ on the $m(t)$ classes of $S$ modulo $S\cap A$ that it counts and $0$ elsewhere. Let $\beta$ be a cutoff for the archimedean Bessel group, of integral one over each of its orbits, and $\alpha$ its archimedean part; then $w(g)=\alpha(g_\infty)\psi(g_f)$
has integral $1$ over each orbit of $R_V(\Ad)$ on which $m\ne0$, and $0$ over the others.

\emph{Unfolding.} The map $(t,r)\mapsto rt$ carries the measure $w(t)\,dt\times dr$ to the measure of $R_V(E^+)\backslash\U(V)(\Ad)$ on the set where $m\ne0$; as $f$ vanishes off that set,
\begin{align*}
  \int_{R_V(E^+)\backslash\U(V)(\Ad)}f&=\int_{\U(V)(\Ad)}w(t)\int_{[R_V]}f(rt)\,dr\,dt\\
  &=[J^\circ:J]\int_{\U(V)(\Ad)}\alpha(t_\infty)a(t_\infty)\,\psi(t_f)b(t_f)\,dt ,
\end{align*}
the second equality by the period hypothesis, as $\psi(t_f)=0$ unless $t_f\in T$. The integral of a product weight against a product function is the product of the two integrals. The finite one is $\sum_{t\in T}m(t)^{-1}b(t)\,\mathrm{vol}(J)$, and $\mathrm{vol}(J)=[J^\circ:J]^{-1}$ since $J^\circ$ has volume $1$; so the index cancels, and
$\kappa=\int\alpha a$ depends only on $a$, the grading and the level $A$ through $\eta$.

\emph{Existence of cuts.} Let $\mathfrak q$ be as in \cref{ss:support}. By the finiteness of the lattices with the bounds (\cref{ss:B-unfolding}) there is a finite set $C$ of points supported on $Q\cup\bar Q$ such that $R_j(\Ad_{\mathrm f})\,x\,J^\circ_j$ meets $C$ for every $x$ with bounded orbit for $(\mathfrak q,j)$. Apply (a) with $J=J_j$, $A=J^\circ_j$, $B$ the
group of points integral at the places prime to $q$, $D=CJ^\circ_j$, which is compact and contained in $B$, and $W$ the bounded orbit property. The power condition holds: for $x\in D$ and $u\in J_j$, at a place outside $Q\cup\bar Q$ the point $x$ is integral and $xux^{-1}$ is integral; at a place $w\in Q$, $u\equiv1$ modulo $w$, conjugation by $x$
keeps the elements close enough to $1$ integral, and high powers of elements $\equiv1$ are close to $1$ by lifting the exponent, so $(xux^{-1})^{q^n}$ is integral for some $n$. The set $T$ of (a) is then a cut: it is stable, its points are integral at the places prime to $q$, its multiplicities divide powers of $q$, and at a point of bounded
orbit the multiplicity divides a power of $q$, hence is not $0$.
\end{proof}

For a function $S$ of tuples of classes, the \emph{cut sum} is
\[
  \Sigma_kS=\sum_{c_0\in\Omega_0}\cdots\sum_{c_{k-1}\in\Omega_{k-1}}\ \prod_{j<k}m_j(c_j)^{-1}\,S(c_0,\dots,c_{k-1},1,1,\dots).
\]
It commutes with linear maps, and if $b\in\U(X_j)(\Ad_{\mathrm f})$ lies in the
level of $X_j$ its image in the Bessel group permutes $\Omega_j$ and preserves the multiplicities. If $Q=\emptyset$, each
$\Omega_k$ has at most $M^{fn_m^2}$ elements.
\lean{New.Data.cutSumAt, New.Data.cutSum, New.Data.map_cutSum, New.Data.cutSumAt_smul, New.Data.cutSum_comp_smul, New.Data.smul_mem_cutPoints_iff, New.Data.cutMultiplicity_smul, New.Data.inclXFin_gradingY_mem_besselFin, New.Data.card_le_residueMatrixCount, New.Data.mem_localLevel_of_mem_cutPoints, New.Data.exists_cutMultiplicity_dvd, New.Data.residueMatrixCount}

These properties are immediate. The cut sum is a finite sum with scalar coefficients. An element $b$ of the level of $X_j$ maps into $J_M\subseteq J^\circ_j$ (its reduction at the chosen places is $1$, and above $N$ the congruence on the last row holds, \cref{prop:graded-lattice}(d)) and into the Bessel group; for $j>0$ the cut is stable under
$R_j(\Ad_{\mathrm f})\cap J^\circ_j$ and the multiplicity is constant on $R_j(\Ad_{\mathrm f})$-orbits, and for $j=0$ left translation by an element of $J_M$ permutes $J_M/J_0$. If $Q=\emptyset$, the points over $\Omega_k$ are integral everywhere, and the principal level of $\pi_M$ lies in $J_k$; so $\Omega_k$ injects into the integral points
modulo $\pi_M$, a subgroup of the $n_k\times n_k$ matrices over $\OO_E/\pi_M$, which has $\Nm(\pi_M)^{n_k^2}=M^{fn_k^2}\le M^{fn_m^2}$ elements.

\subsection{The neighbour lattice}\label{ss:neighbour}
Let $P$ consist of one place of each conjugate pair above $N$, let $X$, $X'$, $X''$ be definite with last vectors $e$, $e''$
of $X\oplus\langle e\rangle$ and $X''\oplus\langle e''\rangle$, and let $\eta$ be the unit of norm $-1$. For residues $y$ modulo $N$ at $P$ the
\emph{neighbour translation} $n(y)$ is the matrix in $\Hom(X',X^-\oplus X'')$ with row $\eta\bar y/N$ at $e$, row $-\bar y/N$ at $e''$, and
zero elsewhere; it is supported at the places of $\bar P$. Scaling the rows of the standard lattice by factors $\kappa$ that
are $1$ or a norm-one adele $\delta$, trivial above $N$, and applying an explicit unitary gives the \emph{neighbour lattice}
$L'$. Away from $N$ it is the standard lattice with scaled rows; above $N$ it is a neighbour of the standard lattice, and the
translations $n(y)$ represent it modulo its integral points. A \emph{coset representative} is $n(y)+t$, with $t$ a
representative of a class of the elements of $L'$ that vanish above $N$.
\lean{New.Seesaw.PairIndex, New.Seesaw.PairIndex.lastSource, New.Seesaw.PairIndex.lastTarget, New.Seesaw.selfOrConj, New.Seesaw.vanishingAbove, New.Seesaw.mem_vanishingAbove, New.Seesaw.mulVec_mem_vanishingAbove, New.Seesaw.sub_idem_smul_mem_vanishingAbove, New.Seesaw.neighbourTranslation, New.Seesaw.neighbourLattice, New.Seesaw.latticeUnitary, New.Seesaw.coe_latticeUnitary, New.Seesaw.latticeUnitary_smul, New.Seesaw.latticeUnitary_smul_of_mem_vanishingAbove, New.Seesaw.neighbourUnitary, New.Seesaw.coe_neighbourUnitary, New.Seesaw.scalingUnitary, New.Seesaw.kroneckerOne, New.Seesaw.coe_kroneckerOne, New.Seesaw.kroneckerOne_smul, New.Seesaw.kroneckerOne_scalingUnitary_smul, New.Seesaw.neighbourMatrix, New.Seesaw.neighbourMatrix_apply, New.Seesaw.neighbourMatrix_apply_of_notMem, New.Seesaw.neighbourMatrix_mulVec, New.Seesaw.commute_neighbourMatrix_diagonal, New.Seesaw.neighbourAxis, New.Seesaw.neighbourAxis_mem, New.Seesaw.star_neighbourAxis_dotProduct, New.Seesaw.star_neighbourAxis_dotProduct_self, New.Seesaw.neighbourCoeff, New.Seesaw.neighbourCoeff_apply_of_notMem, New.Seesaw.mul_neighbourCoeff, New.Seesaw.neighbourCoeff_sub_lastSource, New.Seesaw.idem_conjClosure_mul_neighbourCoeff, New.Seesaw.star_normNegOne_mul_neighbourCoeff_sub_lastTarget, New.Seesaw.neighbourScale, New.Seesaw.neighbourScale_apply_of_notMem, New.Seesaw.star_mul_neighbourScale_mem, New.Seesaw.star_one_add_neighbourScale_mul, New.Seesaw.conjTranspose_mul_one_add_smul_vecMulVec, New.Seesaw.normNegOne_mem, New.Seesaw.IsScalingAtM.star_idem_mul_apply, New.Seesaw.IsScalingAtM.idem_mul, New.Seesaw.IsScalingAtM.apply_eq_one, New.Seesaw.IsScalingAtM.star_idem_mul, New.Seesaw.IsScalingAtM.star_mul_mem, New.Seesaw.IsScalingAtM.apply_mul_star_eq_one, New.Seesaw.IsScalingAtM.v_eq_one, New.Seesaw.IsScalingAtM.mul_star_self_eq_one, New.Seesaw.IsScalingAtM.eq_one_or_eq, New.Seesaw.IsScalingAtM.selfOrConj_mul_mem, New.Seesaw.IsScalingAtM.idem_mul_apply, New.Seesaw.IsSplitSquarefree.one_sub_idem_mul_inv_mem, New.Seesaw.IsSplitSquarefree.isConjDisjoint, New.Seesaw.IsSplitSquarefree.natCast_eq_mul_star, New.Seesaw.IsSplitSquarefree.mem_integralAdeles, New.Seesaw.IsSplitSquarefree.star_mem_integralAdeles, New.Seesaw.star_idem_mul_self, New.Seesaw.star_mul_star_inv, New.Seesaw.star_idem_mul_star_residueOverN, New.Seesaw.exists_class_star_idem_mul_mem_iff}

\begin{proposition}[Neighbour cosets]\label{prop:neighbour-cosets}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The neighbour translations lie in $L'$, and every element of $L'$ is, modulo the integral lattice, $n(y)+t$ with unique
$y$ and $t$ vanishing above $N$; the elements of $L'$ vanishing above $N$ are the rows scaled by $\kappa$, and the number
$K$ of their classes divides a power of the norm of the denominator $\beta$ of $\kappa$.
\item A vector $(c,x)$ solving the gluing congruences (a \emph{neighbour vector}) has its entries at $e$, $e''$ congruent to the
coefficient $c$ modulo $\pi$, and the column of the neighbour matrix is such a vector.
\end{enumerate}
\end{proposition}
\lean{New.Seesaw.neighbourTranslation_mem_neighbourLattice, New.Seesaw.neighbourCosetRep, New.Seesaw.neighbourCosetRep_mem_neighbourLattice, New.Seesaw.existsUnique_sub_neighbourCosetRep_mem, New.Seesaw.existsUnique_add_neighbourTranslation_mem, New.Seesaw.exists_add_neighbourTranslation_mem_iff, New.Seesaw.mem_neighbourLattice_iff_of_mem_vanishingAbove, New.Seesaw.idem_mul_neighbour_add_translation_mem, New.Seesaw.star_idem_mul_neighbour_add_translation, New.Seesaw.idem_conjClosure_smul_neighbourTranslation, New.Seesaw.star_idem_smul_neighbourTranslation, New.Seesaw.awayLattice, New.Seesaw.AwayLatticeQuotient, New.Seesaw.awayLattice_le_weightedTranslations, New.Seesaw.card_awayLatticeQuotient_dvd, New.Seesaw.mem_weightedTranslations, New.Seesaw.conjTranspose_mulVec_mem_weightedTranslations, New.Seesaw.star_mem_weightedTranslations, New.Seesaw.IsNeighbourVector, New.Seesaw.IsNeighbourVector.mem_of_ne, New.Seesaw.IsNeighbourVector.star_mul_mem, New.Seesaw.IsNeighbourVector.mul_coeff, New.Seesaw.IsNeighbourVector.sub_target_mem, New.Seesaw.IsNeighbourVector.sub_source_mem, New.Seesaw.isNeighbourVector_col_neighbourMatrix}

\begin{proof}
\emph{The unitary.} Let $j$ be the adele that is $1$ on $P$ and $0$ elsewhere, $\eta$ a unit of $\hat\OO_E$ with $\bar\eta\eta=-1$, and $\rho=e+\bar\eta\bar je''$: it is $e+\bar\eta e''$ at the places of $\bar P$ and $e$ elsewhere. Since $j\bar j=0$, $\langle\rho,\rho\rangle=1$, and $\langle\rho,x\rangle=x_e+\eta jx_{e''}$. Let $A$ be the adele with $1+A=\pi$ on
$P$, $\bar\pi^{-1}$ on $\bar P$ and $1$ elsewhere; then $1+A$ has norm one, and $\bar\pi A$ is integral. The matrix $\gamma=1+A\rho\rho^*$ sends $x$ to $x+A\langle\rho,x\rangle\rho$; it multiplies $\rho$ by $1+A$ and fixes $\rho^\perp$, and as $\rho\rho^*$ is a hermitian idempotent, $\gamma^{\mathsf H}\gamma=1+\bigl((1+\bar A)(1+A)-1\bigr)\rho\rho^*=1$.
The neighbour lattice is the image of the standard lattice under $(\gamma\kappa)\otimes1$, which acts on each column; away from $P\cup\bar P$, $\gamma=1$, and above $N$ the factors $\kappa$ are $1$, so $\gamma$ commutes with the scaling.

\emph{Above $N$.} At a place of $P$, $\gamma$ is integral ($A=\pi-1$ and $\rho=e$) and $n(y)=0$. At a place of $\bar P$, $A=\bar\pi^{-1}-1$, $\langle\rho,x\rangle=x_e$, and $n(y)=(\eta\bar y/N)\rho$ because $\bar\eta\eta=-1$; so each column of $\gamma x+n(y)$ is
\[
  x+\rho\,\bigl(\bar\pi^{-1}x_e+\eta\bar y/N-x_e\bigr).
\]
Its entries off $e$, $e''$ are those of $x$; its entry at $e$ is $\bar\pi^{-1}(x_e+\eta\bar y/\pi)$, and its entry at $e''$ is $x_{e''}-\bar\eta x_e$ plus $\bar\eta$ times the entry at $e$. At a place of $\bar P$, $\pi$ is a unit and $\bar\pi$ a uniformiser, so this column is integral exactly when $x$ is integral and $x_e\equiv-\eta\bar y/\pi$ modulo $\bar\pi$; if
$x$ is integral there, exactly one residue $y$ modulo $N$ at the conjugate place of $P$ satisfies this, and if not, none does. Hence: (i) every $n(y)$ lies in $L'$, since with $x=-\gamma^{-1}n(y)$ the column $\gamma x+n(y)=0$ is integral, so $x$ is integral at $\bar P$, and $n(y)$, being supported at $\bar P$, is the image of the part of $-x$ at
$\bar P$; and (ii) for every element $\gamma x_0$ of $L'$ ($x_0$ integral, $\kappa=1$ above $N$) there is exactly one $y$ for which $\gamma x_0+n(y)$ is integral at the places above $N$.

\emph{Away from $N$.} A matrix that vanishes above $N$ lies in $L'$ exactly when $\kappa^{-1}x=\bar\kappa x$ is integral, i.e.\ these are the rows scaled by $\kappa$; such a matrix is $\kappa$ times an integral matrix, so its rows times $\beta$ in the first block and $\bar\beta$ in the second are integral. Reducing the conjugate of $\bar\kappa x$ modulo $\beta$
defines an injective homomorphism from these elements modulo the integral ones into the matrices over $\hat\OO/\beta$: if the reduction is $0$, then $x$ is $\bar\beta\kappa$ times an integral matrix, hence integral. Hence $K$ divides the number of such matrices, a power of $\Nm(\beta)$.

\emph{Coset representatives.} Let $z\in L'$. Its part above $N$ decides $y$ by (ii), and $z+n(y)$ is integral above $N$; its part away from $N$ is an element of $L'$ vanishing above $N$, whose class modulo the integral matrices decides $t$. Hence $z\equiv n(-y)+t$ with unique $(y,t)$; and $n(y)+t\in L'$ for all $y$ and $t$ by (i).

(b) Let $x$ be the column of $\gamma$ at an index $m$ and $c$ its coefficient: $A\pi^{-1}\bar j$ for $m=e$, $A\pi^{-1}\eta j$ for $m=e''$ and $0$ otherwise. The coefficient is supported above $N$, where $\delta=1$, so $\delta c=c$. The entries of $x$ off $e$, $e''$ are those of the identity; all of $\bar\pi x$ is integral as $\bar\pi A$ is. A direct computation
gives $c-\pi^{-1}x_e=-\varpi$ for $m=e$ and $0$ otherwise, and $\bar\eta c-\pi^{-1}x_{e''}=-\varpi$ for $m=e''$ and $0$ otherwise, with $\varpi=j+(1-j)\pi^{-1}$, which is integral because $\pi$ is a unit off $P$. These are the gluing congruences: the entries at $e$ and $e''$, divided by $\pi$, are congruent to $c$ and $\bar\eta c$.
\end{proof}

\begin{theorem}[Finite evaluation of the vacuum]\label{thm:finite-evaluation}
Let $Y\to Y'\to Y''$ be a pair of edges with $N=\pi\bar\pi$ split and squarefree, let the point of $Y'$ span its graded
lattice, let every neighbour vector lift to the lattice of $V^-\oplus V''$, and let the denominators match through $\kappa$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The image in $I^\perp/I$ of $L\cap I^\perp$, for the standard lattice $L$ of $\Hom(V',V^-\oplus V'')$ and the isotropic subspace
$I$ of the splitting, is the neighbour lattice; and $Z_f(\mathrm{vac})=c\sum_{(y,t)}\varrho(n(y)+t)\,\mathrm{vac}$ with $c\ne0$.
\item There is $C$ such that, for $n$ prime to $N$ and translations $x$ with denominators $\beta$ on $V^-$ and $\bar\beta$ on $V''$ away from
$n$, the finite evaluation of $\varrho(x)\mathrm{vac}$ is a finite combination of $C\cdot\mathrm{Glue}(\varrho(t_1)\mathrm{vac}\otimes\varrho(t_2)\mathrm{vac})$ with
$\bar\beta t_1$, $\bar\beta t_2$ integral away from $n$, whose coefficients have a denominator away from $n$ depending only on $\beta$
and the index sets, and absolute sum at most $1$ under every automorphism of $\C$.
\item The hypotheses hold for the middle and the last pairs of the chain $Y_0\to\dots\to Y_m$, with $\kappa$ the last scaling
and $\beta=\bar\pi_M$.
\end{enumerate}
\end{theorem}
\lean{New.Seesaw.DoubleLiftData.zeroTermLattice_splitting_eq, New.Seesaw.DoubleLiftData.exists_zeroTermFin_splitting_vacElem_eq_sum, New.Seesaw.isAdmissibleEval_finEval, New.Seesaw.DoubleLiftData.exists_finEval_finHeisenbergOp_vacElem, New.Seesaw.DoubleLiftData.LiftsNeighbours, New.Seesaw.DoubleLiftData.MatchesDenominators, New.Seesaw.DoubleLiftData.latticeLift, New.Seesaw.DoubleLiftData.isIntMatrix_latticeLift, New.Seesaw.DoubleLiftData.latticeLift_eq_latticeUnitary_add_isotropic, New.Seesaw.DoubleLiftData.conjTranspose_latticeLift_mulVec_stackedStringMapFin, New.Seesaw.DoubleLiftData.conjTranspose_latticeLift_mulVec_mem, New.Seesaw.DoubleLiftData.latticeUnitary_mulVec_conjTranspose_latticeLift_mulVec, New.Seesaw.DoubleLiftData.liftVector, New.Seesaw.DoubleLiftData.neighbourLift, New.Seesaw.DoubleLiftData.planeCoeff, New.Seesaw.DoubleLiftData.isotropicCoeff, New.Seesaw.DoubleLiftData.evalAt_liftVector_eq_zero, New.Seesaw.DoubleLiftData.evalAt_neighbourLift_eq_zero, New.Seesaw.DoubleLiftData.conjTranspose_iFin_mulVec_mem, New.Grading.gradeZeroRows, New.Grading.isIntMatrix_gradeZeroRows, New.Grading.conjTranspose_gradeZeroRows, New.Seesaw.inv_xFin_mulVec_mem_of_spansLattice, New.Seesaw.flipScale, New.Seesaw.coe_flipScale, New.Seesaw.inv_xFin_flipSum, New.Seesaw.inv_xFin_flipSum_mulVec_mem_iff, New.Seesaw.lastScaling, New.Seesaw.liftsNeighbours_middleDoubleLift, New.Seesaw.matchesDenominators_middleDoubleLift, New.Seesaw.liftsNeighbours_lastDoubleLift, New.Seesaw.matchesDenominators_lastDoubleLift, New.Seesaw.zeroTermLattice, New.Seesaw.mem_zeroTermLattice_iff, New.Seesaw.mem_zeroTermLattice_iff_selfDualAddChar, New.Seesaw.mem_map_stdLattice_iff_selfDualAddChar, New.Seesaw.map_stdLattice_le_zeroTermLattice, New.Seesaw.zeroTermLattice_eq_map_of_le, New.Seesaw.exists_zeroTermLattice_eq_map, New.Seesaw.relIndex_map_stdLattice_ne_zero, New.Seesaw.relIndex_zeroTermLattice_ne_zero, New.Seesaw.exists_zeroTermFin_vacElem_eq_sum, New.Seesaw.exists_zeroTermFin_finHeisenbergOp_eq_smul, New.Seesaw.exists_zeroTermFin_finHeisenbergOp_add, New.Seesaw.exists_finHeisenbergOp_add_vacElem, New.Seesaw.finHeisenbergOp_zeroTermFin_vacElem, New.Seesaw.zeroTermFin_finHeisenbergOp_finFrameVector, New.Seesaw.exists_sub_orthogonal_of_zeroTermFin_ne_zero, New.Seesaw.exists_eq_add_of_zeroTermFin_ne_zero, New.Seesaw.finFrameVector_zero, New.Seesaw.conjTranspose_isotropicBasisFin_iFin_mulVec_finFrameVector, New.Seesaw.exists_eq_iFin_add_isotropicBasisFin_of_mulVec_eq_zero, New.Seesaw.conjTranspose_mulVec_iFin_add_isotropicBasisFin, New.Seesaw.exists_isIntMatrix_iFin_mul_add_isotropicBasisFin_mul, New.Seesaw.exists_omega_vacElem_eq_sum, New.Seesaw.ratCoordMatrix_sum, New.Seesaw.gluedTranslate, New.Seesaw.stdPairSpace, New.Seesaw.IsAdmissibleEval, New.Seesaw.isAdmissibleCombination_finHeisenbergOp_sum_neighbourCosetRep, New.Seesaw.exists_sum_finHeisenbergOp_neighbourTranslation_eq, New.Seesaw.finHeisenbergOp_comm_neighbourTranslation, New.Seesaw.finHeisenbergOp_neighbourTranslation_add, New.Seesaw.star_neighbourTranslation_dotProduct_eq_zero, New.Seesaw.arrowTensor_doubleLiftGluing, New.Seesaw.arrowTensor_tmul, New.Seesaw.finHeisenbergOp_vacElem_eq_smul_arrowTensor, New.Seesaw.exists_finHeisenbergOp_vacElem_eq_of_coprime, New.Seesaw.v_selfOrConj_eq_one, New.Seesaw.semichar_eq_one_of_smul_eq}

\begin{proof}
(a) \emph{The zero term of the vacuum.} Let $L$ be the standard lattice of $\Hom(V',V^-\oplus V'')$, $I$ the isotropic subspace of the splitting, with finite frame $k$, and $i$ the finite embedding of $\Hom(X',X^-\oplus X'')$. The lattice $L^\circ$ of the zero term is the set of $w$ with $iw+kb\in L$ for some $b$, the image of
$L\cap I^\perp$ in $I^\perp/I$. There are a finite unitary point $g$ and a matrix $c$ with $ig+kc$ integral (take a point adapted to the splitting); for such $g$ and $x$ integral, $(ig+kc)x$ is a lattice vector of class $gx$, and a vector $w$ lies in $L^\circ$ if and only if $g^{-1}w$ is integral. Hence $L^\circ$ is the image of the standard lattice under a
unitary point, hence self-dual. The finite zero term of the vacuum is fixed by the translations by $L^\circ$ and is not zero, so it is a nonzero multiple of $\omega(g)\mathrm{vac}$, that is, of the sum of the translates of the vacuum by representatives of $L^\circ$ modulo its integral points.

\emph{Identification with the neighbour lattice.} Let $B$ be the matrix of $x\mapsto A_\nu xR$, where the columns of $A_\nu$ are the lifts to $V^-\oplus V''$ of the columns of the neighbour matrix with their coefficients, and $R$ consists of the rows of the point of $V'$ at $X'\oplus\langle e'\rangle$. The columns of $A_\nu$ lie in the lattice by the
hypothesis on neighbour vectors and \cref{prop:neighbour-cosets}(b), and $R$ is integral because the string of $Y'$ has even length, so that the graded basis is the identity on $X'\oplus\langle e'\rangle$; hence $B$ is integral. $B^{\mathsf H}$ first restricts a map to $X'\oplus\langle e'\rangle$, where the stacked map vanishes, so $B^{\mathsf H}$
kills the stacked map. In the part of grade zero a lifted column is the column of $\kappa\gamma$ plus an isotropic vector of the planes, so $Bx=i(\gamma\kappa x)+k(\cdot)$: $Bx$ lies in $L\cap I^\perp$ with class $(\gamma\kappa\otimes1)x$. Hence the neighbour lattice is contained in $L^\circ$. Both are images of the standard lattice under unitary
points, so both are self-dual, and a self-dual lattice contained in another one equals it ($L_1\subseteq L_2$ gives $L_2=L_2^\vee\subseteq L_1^\vee=L_1$). Hence $L^\circ$ is the neighbour lattice, and by \cref{prop:neighbour-cosets}(a) its representatives modulo integral points are the $n(y)+t$.

(b) \emph{Reduction away from $N$.} The places above $N$ do not divide $n$, and $\beta$ is a unit there, so $x$ is integral above $N$; its part $l$ above $N$ is a lattice vector, and $\varrho(x)\mathrm{vac}$ is a root of unity times $\varrho(x-l)\mathrm{vac}$. Hence we may assume that $x$ vanishes above $N$.

\emph{One translate.} The evaluation translates by the stacked map $\tau$ and then takes the finite zero term. The translations by $\tau$ and $x$ compose to the translation by $\tau+x$ up to a root of unity. If $Z_f(\varrho(\tau+x)\mathrm{vac})\ne0$, then $\tau+x=iw+kb+l$ with $l$ integral, and $Z_f(\varrho(\tau+x)\mathrm{vac})$ is a root of unity times
$\varrho(w)Z_f(\mathrm{vac})$; the class $w$ differs from $gB^{\mathsf H}(\tau+x)$ by an element of $L^\circ$, so one may take $w=gB^{\mathsf H}(\tau+x)=gB^{\mathsf H}x$, as $B^{\mathsf H}\tau=0$. Here $g=(\gamma\kappa)\otimes1$, and since the isotropic part of the lift is supported above $N$, where $x$ vanishes, $gB^{\mathsf H}x=i^{\mathsf H}x$
is the orthogonal projection of $x$. The projection keeps the denominators: $B^{\mathsf H}$ maps a vector with row denominators $\beta$, $\bar\beta$ away from $n$ to one with denominators $\beta\kappa$, $\bar\beta\kappa$, because the denominators match through $\kappa$ (an entry of $B$ joining indices with different valuations of the denominators
vanishes at the conjugate place), and $g$ multiplies back by $\kappa$. Hence the evaluation of $\varrho(x)\mathrm{vac}$ is $0$ or a root of unity times the left inverse of the join applied to $c\,\varrho(x')\sum_{(y,t)}\varrho(n(y)+t)\mathrm{vac}$, with $x'=i^{\mathsf H}x$ vanishing above $N$ and of row denominators $\beta$, $\bar\beta$ away
from $n$.

\emph{The sum over the neighbour lattice.} The translation $n(y)$ is supported at $\bar P$ and is orthogonal to every vector vanishing above $N$, so it commutes with the translations by such vectors, and the translation by $n(y)+v$ is the product of the two translations. For each class $t$, $\varrho(x')\varrho(t)\mathrm{vac}$ is a root of unity times
$\varrho(x'+t)\mathrm{vac}$, and the translate of the vacuum by a matrix $z$ is a root of unity times the join of $\varrho(t_1)\mathrm{vac}\otimes\varrho(t_2)\mathrm{vac}$, with $t_1$ the unit $\eta$ times the adjoint of the first block of $z$ and $t_2$ its second block; as the first block of $x'+t$ has denominator $\beta$ and the second $\bar\beta$ away
from $n$, $\bar\beta t_1$ and $\bar\beta t_2$ are integral away from $n$. Under the join, $\sum_y\varrho(n(y))$ is the gluing operator of \cref{prop:glued-datum}: the adjoint times $\eta$ turns the row $\eta\bar y/N$ into the last column $-y/N$ of the first edge, and the row $-\bar y/N$ is the last row of the second. Hence the evaluation is $c$ times a
root of unity times $\sum_t\zeta_t\,\mathrm{Glue}(\varrho(t_1)\mathrm{vac}\otimes\varrho(t_2)\mathrm{vac})$, a sum of $K$ terms with roots of unity $\zeta_t$. Writing it as $\sum_t(\zeta_t/K)\cdot K\,\mathrm{Glue}(\cdots)$ and $C=cK$, the coefficients have absolute sum $1$ under every automorphism, and their denominator divides the number of integral
matrices modulo $\beta$ of the shape of $\Hom(X',X^-\oplus X'')$, because $K$ does; this depends only on $\beta$ and the index sets.

(c) \emph{Middle pairs.} The lift of a neighbour vector $(c,x)$ has the component $sx$ on $X\oplus\langle e\rangle$, with $s$ the idele by which negating the form scales the point, the component $x$ on $X''\oplus\langle e''\rangle$, and the coefficient $suc$ at the isotropic vector $z+z''$ formed by the middle vectors. A vector of $V$ with component
$x$ on $X\oplus\langle e\rangle$, coordinate $u(\pi^{-1}x_e+c')$ at the middle vector and $0$ at the other string vectors lies in the graded lattice as soon as $c'$, $\bar\pi x_e$ and the other entries of $x$ are integral, because its coordinates in the graded basis are $x$ off $e$, $\bar\pi x_e$ at $v$ and $c'$ at the middle vector. The
congruence $x_e/\pi\equiv c$ makes $c'=c-\pi^{-1}x_e$ integral. On $V''$ the same test applies with $u''$ and $\bar\eta c$, because $su_{2i}=\bar\eta\delta u_{2i+2}$: the scale of $Y_{2i}$ is that of $Y_{2i+2}$ times $a/\bar a$ (\cref{prop:lattice-Y}), and $s\,a/\bar a=\bar\eta\,c/\bar c=\bar\eta\delta$ for the chosen idele
$c$, the factors $\alpha$, $\bar\alpha$ cancelling. The inclusion of $X^-\oplus X''$ keeps each index in its block, so the denominators match with $\kappa=1$.

\emph{The last pair.} Here no plane is removed, and $e''$ is $z/p$ for the string vector $z$ of $V$, with $N=p\bar p$. The lift of $(c,x)$ has the component $sx$ on $X\oplus\langle e\rangle$, $x$ on $X''$ and $\delta x_{e''}/p$ at $z$; in the membership test the terms in $c$ cancel because $\bar\eta\eta=-1$, and the remaining entries are integral by
the congruences. The only index that changes its block is $e''$, whose denominator $\bar\beta$ is scaled by $\delta$ in the last scaling, and $\bar\beta\delta$ has the valuations of $\beta$ since $\delta=c/\bar c$ for an idele $c$ with the valuations of $\beta$. Finally $\delta$ has norm one and is $1$ above $N$, where $\beta$ is a unit, and the
factors $1$, $\delta$ have the required denominators, so these are scalings.
\end{proof}

\subsection{Admissible combinations}\label{ss:admissible}
For a family of vectors $v(x)$ indexed by a set $\mathcal X$, a vector $z$ is an \emph{admissible combination} with data
$(A,n,d,p,B)$ if $z=\sum_{x\in A}r(x)v(x)$ with $r$ finitely supported in $A$, $d\,r(x)$ integral away from $n$ for all $x$, and,
if the proposition $p$ holds, $\sum_x\abs{\sigma r(x)}\le B$ for every automorphism $\sigma$ of $\C$. The \emph{translations}
with denominator $d$ away from $q$ are the finite adelic vectors $x$ with $dx$ integral at the places prime to $q$.
\lean{New.Seesaw.IsAdmissibleCombination, New.Seesaw.integralAway, New.Seesaw.div_mem_integralAway, New.Seesaw.IsAdmissibleCoeffs, New.Seesaw.IsAdmissibleCoeffs.support_subset, New.Seesaw.IsAdmissibleCoeffs.sum_norm_le, New.Seesaw.IsAdmissibleCoeffs.integral, New.Seesaw.translations, New.Seesaw.weightedTranslations, New.Seesaw.star_idem_smul_mem_translations, New.Seesaw.mulVec_mem_translations, New.Seesaw.mem_translations_of_mem_stdLattice, New.Seesaw.localLevel_le_integralAbove_of_coprime}

\begin{proposition}[Rules for admissible combinations]\label{prop:admissible-rules}
Admissible combinations obey the following rules.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Substitution.} Let $z$ be an admissible combination of the vectors $v(x)$ with data $(A,n,d,p,B)$, and let each
$v(x)$, $x\in A$, be one of the vectors $v'(x')$ with data $(A',n,d',p,B')$. Then $z$ is an admissible combination of the
$v'(x')$ with data $(A',n,dd',p,BB')$. Scalars integral away from $n$, of
absolute value at most $1$ under all $\sigma$ when $p$ holds, linear and bilinear maps, pure tensors and finite sums obey
the corresponding rules; a root of unity may be absorbed, and a nonzero scalar may be normalised away.
\item \emph{Moved vacua.} Let $g$ be a finite unitary point with multiplier $c\,C$ and $A$ contain all $g(x+z)$, $z$ integral. If
$d\,c/\abs{\Delta_f(g)}^2$ is integral away from $q$ and $\abs{\sigma c}\le1$ when $p$ holds, then $\omega(1,g)\varrho(x)\mathrm{vac}$ is an
admissible combination of the $C\varrho(y)\mathrm{vac}$, $y\in A$, with $(A,q,d,p,1)$. In particular this holds for $g$ integral away from $q$.
\item \emph{Functions modulo an ideal.} The datum of a function modulo $\mathfrak m$ (\cref{prop:mod-datum}) is an admissible
combination of translates of the vacuum, with denominator the number of residue matrices.
\end{enumerate}
\end{proposition}
\lean{New.Seesaw.IsAdmissibleCombination.bind, New.Seesaw.IsAdmissibleCombination.bind_one, New.Seesaw.IsAdmissibleCombination.of_sum, New.Seesaw.IsAdmissibleCombination.smul_single, New.Seesaw.IsAdmissibleCombination.single, New.Seesaw.IsAdmissibleCombination.map, New.Seesaw.IsAdmissibleCombination.smul, New.Seesaw.IsAdmissibleCombination.smul_of_eq_zero_or_isOfFinOrder, New.Seesaw.IsAdmissibleCombination.of_eq_isOfFinOrder_smul, New.Seesaw.IsAdmissibleCombination.map_bilinear, New.Seesaw.IsAdmissibleCombination.smul_mem, New.Seesaw.IsAdmissibleCombination.normUnit_smul, New.Seesaw.IsAdmissibleCombination.pure, New.Seesaw.isAdmissibleCombination_weil_vacElem, New.Seesaw.isAdmissibleCombination_weil_of_mem_localLevel, New.Parameters.norm_finMultiplier_eq_one, New.AutChar.HasWeight.norm_apply_detFin_eq_one, New.Seesaw.card_residueRing_pi_dvd, New.Seesaw.isAdmissibleCombination_schrodingerOp_of_reduction, New.Seesaw.isAdmissibleCombination_schrodingerOp, New.Seesaw.exists_arrowProduct_eq_smul_finHeisenbergOp}

\begin{proof}
(a) Write $z=\sum_xr(x)v(x)$ and $v(x)=\sum_{x'}r'_x(x')v'(x')$. Then
\[
  z=\sum_{x'}\Bigl(\sum_xr(x)r'_x(x')\Bigr)v'(x'),
\]
a finite sum over $A'$. The ring of complex numbers integral away from $n$ (those whose images under all homomorphisms $\C\to\C_l$, $l\nmid n$, are integral) contains $dr(x)$ and $d'r'_x(x')$, hence
$dd'\sum_xr(x)r'_x(x')$. If $p$ holds, $\sum_{x'}\abs{\sigma\sum_xr(x)r'_x(x')}\le\sum_x\abs{\sigma r(x)}\sum_{x'}\abs{\sigma r'_x(x')}\le BB'$. A linear map sends $\sum r(x)v(x)$ to $\sum r(x)L(v(x))$ with the same coefficients. A scalar $c$ as stated multiplies the coefficients by $c$, and a single term $cv(x)$ is a combination of size $\abs{\sigma c}$. For a
bilinear map, expand $z$ in the first variable and $z'$ in the second: the data are $(A\times A',dd',BB')$; pure tensors follow by induction on the number of factors, the empty tensor being $1$. A root of unity $\zeta$ is integral and $\abs{\sigma\zeta}=1$. If $d\ne0$ and $z$ is a combination of the $Cv(x)$ with data $(A,n,d,p,B)$, then
$(d/(aC))\,az=\sum_xdr(x)v(x)$ has denominator $1$ and size $dB$, which is the normalisation (and $0$ if $aC=0$).

(b) Let $\Lambda=\hat\OO^n$ and $H=\Lambda\cap g^{-1}\Lambda$, of index $\abs{\Delta_f(g)}^2$ in $\Lambda$. The Weil operator of $g$ sends the vacuum to $\Delta_f(g)\abs{\Delta_f(g)}^{-2}\sum_{z\in\Lambda/H}\varrho(gz)\mathrm{vac}$ (\cref{lem:galois-law}), and $\omega(1,g)\varrho(x)=\varrho(gx)\omega(1,g)$; the translations by $gx$ and
$gz$ compose to the translation by $g(x+z)$ up to a root of unity $\zeta_z$, a value of the standard character on a rational multiple. Hence
\[
  \omega(1,g)\varrho(x)\mathrm{vac}=\sum_{z\in\Lambda/H}\zeta_z\,\frac c{\abs{\Delta_f(g)}^2}\,C\varrho(g(x+z))\mathrm{vac},
\]
with $\abs{\Delta_f(g)}^2$ terms; $d$ times each coefficient is integral away from $q$ by hypothesis, and as $\abs{\Delta_f(g)}^2$ is a natural number, the absolute sum of the $\sigma$-conjugates is $\abs{\sigma c}\le1$ when $p$ holds. If $g$ is integral at the places prime to $q$, take $C=1$, $c=\Delta_f(g)$:
$\Delta_f(g)=\upsilon(\det u)\abs{\det u}^{-1/2}$ for a matrix $u$ with $u\hat\OO^n=\hat\OO^n\cap g^{-1}\hat\OO^n$, and above a prime $l\nmid q$ the point $g$ and its inverse are integral, so $u$ may be taken $1$ there and $\det u$ is a unit above $l$; hence $\Delta_f(g)$ and its conjugates are units away from $q$, and
$c/\abs{\Delta_f(g)}^2=1/\overline{\Delta_f(g)}$ is integral away from $q$. If $q=1$, then $g$ is integral everywhere and $\Delta_f(g)=1$.

(c) Expand the function $\Psi$ modulo $\mathfrak m$ in indicators of points. The datum of the indicator of $y_0$ is the mean, over the vectors modulo $\mathfrak m$, of roots of unity times the translates of the integral vacuum by the vectors $\bar g^{-1}$ times integral vectors, supported at the places of $\mathfrak m$ (finite Fourier inversion, \cref{ss:B-weil},
(W6)). Hence the coefficients are $\Psi(y_0)$ times roots of unity divided by the number of vectors modulo $\mathfrak m$, whose absolute sums are at most $\sum\abs{\sigma\Psi}$, and multiplied by that number they are integral away from $q$.
\end{proof}

\begin{theorem}[The evaluated data are glued vacua]\label{thm:good-datum}
There is $C$ such that for every tame character $\vartheta$ and all points $y_k$ of $\U(Y_k)(\Ad_{\mathrm f})$ integral at the places prime
to $q$, the pure tensor $\phi_0(y)\otimes\dots\otimes\phi_\varrho(y)$ is an admissible combination of the vectors $C\,\mathrm{Glue}(x)$, where
$x$ runs over the tuples of translations with denominator $\bar\pi_M$ away from $q$ (the admissible translations), with
denominator $(M^{fn_m^2})^{2m}$ away from $q$ and, if $Q=\emptyset$, size $1$.
\end{theorem}
\lean{New.Data.exists_isAdmissibleCombination_gluedVacuum, New.Data.exists_isAdmissibleCombination_evaluatedDatum, New.Data.isAdmissibleCombination_pointDatumY, New.Data.isAdmissibleCombination_translatedPointDatumY, New.Data.isAdmissibleCombination_arrowProduct_translatedPointDatumY, New.Data.isAdmissibleEval_doubleLiftEvalY, New.Data.absNorm_pow_mul_card_dvd_residueMatrixCount_pow, New.Data.piM_mul_normQ_mem_ideal, New.Data.chosenRatio, New.Data.chosenRatio_mul_star, New.Data.chosenRatio_apply_of_N_mem, New.Data.v_piM_eq_one_of_N_mem, New.Data.v_star_piM_mul_chosenRatio, New.Data.flipScale_mul_divStar_ideleA, New.Data.isScalingAtM_of_eq_one_or_eq, New.Data.isScalingAtM_one, New.Data.isScalingAtM_lastScaling}

\begin{proof}
\emph{The data.} Let $\mathfrak m$ be the modulus of the twist, the product of the chosen places and the places of $Q$; it divides $\pi_Mq$. The datum $\Upsilon_{k+1}$ is the Schr\"odinger datum of the indicator of the class of the inclusion matrix modulo $\mathfrak m$, applied to the vacuum; by
\cref{prop:admissible-rules}(c), with the factor $\pi_M$ in the role of $g$, it is a combination of translates $\varrho(t)\mathrm{vac}$ with $\bar\pi_Mt$ integral away from $q$, whose coefficients times the number of matrices modulo $\pi_M$ are integral away from $q$, and whose size is $1$ (the indicator of one class has $\sum\abs{\sigma\Psi}=1$),
whatever the proposition $p$.

\emph{Moving.} The pair $(y_k,y_{k+1})$ acts on $\Hom(Y_k,Y_{k+1})$ as a scalar $c$ times the Weil operator of one finite point $g$, integral away from $q$ as the $y$ are. The scalar is a quotient of values of the characters of the lift at the determinants of $y_{k+1}$ and $y_k$; these characters have a weight, so at a finite point
integral above $l\nmid q$ their values are $l$-adic units, and if $Q=\emptyset$ the points are integral everywhere and the values are products of values of the tame parts, roots of unity, of absolute value $1$ under every automorphism. Expanding the datum in translates and moving each by $g$ (\cref{prop:admissible-rules}(b)), the translated datum
is an admissible combination of translates of the vacuum with the same denominators and, if $Q=\emptyset$, size $1$.

\emph{The join.} The join is bilinear, and the join of $\varrho(t_1)\mathrm{vac}$ and $\varrho(t_2)\mathrm{vac}$ is a root of unity times $\varrho(z)\mathrm{vac}$, where the first block of $z$ is minus the unit of norm $-1$ times the adjoint of $t_1$ and the second block is $t_2$; if $\bar\pi_Mt_1$ and $\bar\pi_Mt_2$ are integral away from $q$, the rows of $z$
have denominator $\pi_M$ on the block of $Y_{2i}$ and $\bar\pi_M$ on that of $Y_{2i+2}$. Hence by the bilinear rule the join of the two translated data of the pair $i$ is a combination of translates $\varrho(z)\mathrm{vac}$ with these denominators, whose denominator is the product of the numbers of matrices modulo $\pi_M$ of the two shapes, and of
size $1$ if $Q=\emptyset$.

\emph{The evaluation.} No place of $Q$ lies above $N$, so $q$ is prime to $N$, and \cref{thm:finite-evaluation}(b),(c) applies with $n=q$ and $\beta=\bar\pi_M$: each translate of the joined vacuum goes to a combination of the vectors $C\,\mathrm{Glue}(t_1,t_2)$ with $\bar\beta t_1$, $\bar\beta t_2$ integral away from $q$, with denominator the number of
integral matrices modulo $\beta$ of the shape of $\Hom(X_{2i+1},X_{2i}^-\oplus X_{2i+2})$ and size $1$. By substitution, $\phi_i(y)$ is a combination of the $C\,\mathrm{Glue}(t_1,t_2)$ whose denominator is the product of the three numbers of residue matrices; all three are powers of $\Nm(\pi_M)=M^f$, with exponents the numbers of entries, which add up to at
most $4n_m^2$ (the third shape has at most $2n_m^2$ entries, as all ranks are at most $n_m$), so the product divides $(M^{fn_m^2})^4$.

\emph{The tensor.} By the rule for pure tensors, $\phi_0(y)\otimes\dots\otimes\phi_\varrho(y)$ is a combination of the tensors of glued translates with denominator $(M^{fn_m^2})^{4(\varrho+1)}=(M^{fn_m^2})^{2m}$ and, if $Q=\emptyset$, size $1$. The tensor of the glued translates of the vacua is a fixed constant (a product of the factors relating the integral vacuum
of each edge to its vacuum) times $\mathrm{Glue}(x)$ for the tuple $x$ of translations, which gives the constant $C$ of the statement.
\end{proof}

\subsection{The seesaw identity}\label{ss:seesaw-proof}
For $j<m$ and a conjugate form $z$ on $Y_{j+1}$, the \emph{descent} of $z$ is $[J^\circ_j:J_j]$ times the theta integral
$g\mapsto\int_{[\U(Y_{j+1})]}\theta(\omega(g,h)(\varphi_{\rm harm}\otimes\Upsilon_{j+1}))\,z(h)\,dh$; it has level $J_j$, because the datum is fixed by
$J_j$, and lift and descent are transposes: $\int z\cdot L_j f=\int(\text{descent }z)\cdot f$. Conjugate forms on $Y_{j+1}$, $j<m$, are
rapidly decreasing. At the top, restriction to $Y_m$ is read in automorphic forms.
\lean{New.Data.ConjFormY, New.Data.transposedLiftY, New.Data.transposedLiftY_apply, New.Data.integral_mul_liftY, New.Data.twistedPairWeil_datumY_of_mem_levelY, New.Data.hasLevel_transposedLiftY, New.Data.isRapid_conjFormY, New.Data.restrictToFormY, New.Data.lowerChain_eq_of_lowerChainUpTo_eq, New.Data.unfoldedPeriod, New.Data.integrable_unfoldStage_mul}

\begin{proposition}[The outer integrals]\label{prop:outer-integrals}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $k\le2\varrho+1$, a grading of $Y_{k+1}$ and a conjugate form $z$ on $Y_{k+1}$, the period
$\Xi_{k+1}=\int_{R_{k+1}(E^+)\backslash\U(Y_{k+1})(\Ad)}\mathcal W_{k+1}z$ converges, and
$\int_{[R_k]}\mathcal W_k(rg_k)\,(\text{descent }z)(rg_k)\,dr=[J^\circ_k:J_k]\,\Xi_{k+1}$.
\item $\int_{[\U(Y_1)]}z\cdot L_0(\mathcal P\varphi)=[J^\circ_0:J_M]\sum_{c\in\Omega_0}\Xi_1(g,c)$.
\item For every function $a$ of the archimedean outer variables there is $c$ such that, whenever $\Xi_{k+1}=a(\xi)S(y)$ for all $y$ with
$y_0\in J_M$ and $y_m=1$, with $S$ a function of the classes of $y$ and $\varphi$ ramified,
\[
  \int_{[\U(Y_{k+1})]}z\cdot L_k\circ\dots\circ L_0(\mathcal P\varphi)=c\,\Sigma_{k+1}S .
\]
\item For a linear form $t$ on the values of forms on $X_m$ there is $C$ such that, if $F(\iota k)=t(\psi(\mathrm{diag}(k,1)))$ on $\U(Y_m)$ for a form
$\psi$ on $X_m$, then $\int_{[\U(Y_m)]}F\bar x=C\langle x,\mathrm{res}\,\psi\rangle$ for every form $x$ on $Y_m$.
\end{enumerate}
\end{proposition}
\lean{New.Data.integral_unfoldStageOn_mul_transposedLiftY, New.Data.integral_mul_liftY_poincareAt, New.Data.sum_quotient_chosenLevel_eq_sum_cutPoints, New.Data.exists_integral_mul_lowerChainUpTo_eq_cutSum, New.Data.exists_integral_eq_mul_inner_restrictToFormY}

\begin{proof}
(a) The descent of $z$ is $[J^\circ_k:J_k]$ times the theta integral of $z$ against the datum of lift $k+1$, because this datum is an arrow for the swapped kernel. Conjugate forms on $Y_{k+1}$ are rapidly decreasing; this does not depend on the twist, and is read off from the trivial twist, whose forms are rapidly decreasing on the source. Hence the second
identity of \cref{prop:B-unfolding}, applied with $W$ the function of stage $k$ at $rg_k$, the datum of lift $k+1$ moved by $g_k$ and $y=z$, gives
\[
  \int_{[R_k]}\mathcal W_k(rg_k)\,(\text{descent }z)(rg_k)\,dr=[J^\circ_k:J_k]\int_{R_{k+1}(E^+)\backslash\U(Y_{k+1})(\Ad)}\mathcal W_{k+1}(h)\,z(h)\,dh ,
\]
both sides converging absolutely; the function $\mathcal W'$ of that proposition is $\mathcal W_{k+1}$, since moving the datum by $g_k$ is the same as evaluating the constant term at $rg_k$.

(b) Lift and descent are transposes, so the left side is $\int_{[\U(Y_0)]}z'\cdot\mathcal P\varphi$ with $z'$ the descent of $z$, a form of level $J_0\subseteq J_M$. By \cref{prop:poincare},
\[
  [J_M:J_0]\int_{[\U(Y_0)]}z'\cdot\mathcal P\varphi=\sum_{\gamma\in J_M/J_0}\int_{[R_0]}\mathcal W_\varphi(r)\,z'(rg\gamma)\,dr ,
\]
and by (a) each term is $[J^\circ_0:J_0]\,\Xi_1(g,\gamma)$; the period depends only on the class of $\gamma$ modulo $J_0$, as $z'$ has level $J_0$. The classes of $J_M/J_0$ are the classes of $\Omega_0$. Since $[J^\circ_0:J_0]/[J_M:J_0]=[J^\circ_0:J_M]$, the claim follows.

(c) Induction on $k$, for all functions $a$ and $S$. For $k=0$, (b) and the hypothesis give $[J^\circ_0:J_M]\,a(\xi)\sum_{c\in\Omega_0}S(c)$, and the multiplicities on $\Omega_0$ are $1$. For the step from $k$ to $k+1$, write the pairing of $z$ with $L_{k+1}\circ\dots\circ L_0(\mathcal P\varphi)$ as the pairing of the descent $z'$ of $z$ with
$L_k\circ\dots\circ L_0(\mathcal P\varphi)$. To apply the induction hypothesis to $z'$, compute the period $\Xi'_{k+1}=\int\mathcal W_{k+1}z'$ by \cref{prop:coset-sum}(b) for the cut $\Omega_{k+1}$ and $f=\mathcal W_{k+1}z'$. The function $f$ is continuous, invariant under the rational points of the Bessel group and integrable by (a); it is supported on
points of bounded orbit by \cref{thm:support}(b), where $m_{k+1}\ne0$; and by (a), with $t$ as the outer variable of index $k+1$, its period over $R_{k+1}$ at $t$ is $[J^\circ_{k+1}:J_{k+1}]$ times $\Xi_{k+2}$ at $(\xi,t_\infty;y,t_f)$, which by hypothesis is $a(\xi,t_\infty)S(y,t_f)$. Therefore
\[
  \Xi'_{k+1}=a'(\xi)\sum_{t\in\Omega_{k+1}}m_{k+1}(t)^{-1}S(y,t),
\]
with $a'(\xi)=\kappa$ the constant of \cref{prop:coset-sum}(b) for the function $t_\infty\mapsto a(\xi,t_\infty)$, which does not depend on $\vartheta$, $\varphi$ or $z$. The induction hypothesis for $z'$, $a'$ and the weighted sum of $S$ over $\Omega_{k+1}$ gives the claim for $k+1$, with the cut sum $\Sigma_{k+2}S$.

(d) The space $Y_m$ is definite and its grading has an empty string, so its Bessel group is all of $\U(Y_m)$ and $F(\iota k)=t(\psi(\mathrm{diag}(k,1)))$ at every point. The space of forms on $Y_m$ is finite-dimensional, the quotient $[\U(Y_m)]$ is a finite union of quotients of the compact real group, and $\bar x$ is the pairing of the algebraic form of $x$ with the
translates of a highest weight vector. Hence the integral is the mean over the finitely many finite classes of an integral over the compact real group of a product of matrix coefficients, which by Schur orthogonality is the pairing divided by the dimension. The map $v\mapsto(k\mapsto t(\psi(\mathrm{diag}(k,1))))$ is equivariant for the block group, so it is a
multiple of the branching map by \cref{thm:B-branching}(c), and the restriction is the branching map divided by a fixed constant. Hence $\int_{[\U(Y_m)]}F\bar x=C\langle x,\mathrm{res}\,\psi\rangle$ with $C$ depending only on $t$.
\end{proof}

The \emph{evaluated tensor} at a tuple $c$ of classes is $\phi_0(y)\otimes\dots\otimes\phi_\varrho(y)$ for representatives $y$ of $c$, and the
\emph{seesaw datum} is the cut sum $\phi_\vartheta=\Sigma_m(\text{evaluated tensor})$, a tensor of finite data for the chain
$X_0\to\dots\to X_m$.
\lean{New.Data.evaluatedTensor, New.Data.evaluatedTensor_mk, New.Data.seesawDatum}

\begin{proposition}\label{prop:seesaw-datum}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\phi_\vartheta$ is jointly invariant under the levels of $X_0,\dots,X_{m-1}$.
\item There is $c_0$ such that $\iota_\vartheta(\mathcal P\varphi)=c_0\,\mathrm{res}\bigl(\mathrm{chain}(\phi_\vartheta)\varphi\bigr)$ for every twist and every ramified
$\varphi$.
\item There is $C$ such that for every $\vartheta$, $\phi_\vartheta$ is an admissible combination of the $C\,\mathrm{Glue}(x)$ over the admissible
translations, with denominator $(M^{fn_m^2})^{2m}$ away from $q$ and, if $Q=\emptyset$, size $(M^{fn_m^2})^{2\varrho+2}$.
\end{enumerate}
\end{proposition}
\lean{New.Data.isInvariant_seesawDatum, New.Data.exists_lowerChainUpTo_poincareAt_eq, New.Data.exists_isAdmissibleCombination_seesawDatum, New.Data.isAdmissibleCombination_cutSumAt, New.Data.isAdmissibleCombination_cutSum}

\begin{proof}
(a) Let $b$ be a tuple with $b_j$ in the level of $X_j$ for $j<m$ and $b_m=1$, and let $h_j$ be the image of $b_j$ in $\U(Y_j)(\Ad_{\mathrm f})$. By \cref{ss:cuts} the translation by $h_j$ permutes $\Omega_j$ and keeps the multiplicities, so the cut sum of the evaluated tensor at the translated classes $hc$ equals the cut sum at $c$. With
representatives $h_jy_j$ the translated data of lift $j+1$ are moved by $\omega(h_j,h_{j+1})$, and the finite evaluation carries $\omega(\iota b_{2i},\iota b_{2i+1},\iota b_{2i+2})$ on the joined data to the joint action of $(b_{2i},b_{2i+1},b_{2i+2})$ on the two factors of $\phi_i$ (\cref{ss:unfold-pair}). Hence the evaluated tensor at $hc$ is
the joint action of $b$ on the evaluated tensor at $c$, and $\phi_\vartheta$ is fixed by the joint action of $b$.

(b) Pair both sides with a form $x$ on $Y_m$. By \cref{thm:unfolded-upper} for $i=\varrho$, with $y_m=1$, the function $\mathcal W_m$ at $\iota(g)$ is $l(\xi)$ of $(\Theta_{\varrho+1}(y)\varphi)(\iota g)$, where $\Theta_{\varrho+1}(y)\varphi=\mathrm{chain}(\phi(y))\varphi$ for the evaluated tensor $\phi(y)$; by
\cref{prop:outer-integrals}(d) its period against $\bar x$ is $C(l(\xi))\,\langle x,\mathrm{res}\,\mathrm{chain}(\phi(y))\varphi\rangle$, and this depends on $y$ only through its classes, as the evaluated data do not change when each $y_k$ is replaced by a representative of its class. Hence the hypothesis of \cref{prop:outer-integrals}(c) holds with $k+1=m$,
$a(\xi)=C(l(\xi))$ and $S(y)=\langle x,\mathrm{res}\,\mathrm{chain}(\phi(y))\varphi\rangle$, and
\[
  \int_{[\U(Y_m)]}\bar x\cdot\iota_\vartheta(\mathcal P\varphi)=c\,\Sigma_mS=c\,\bigl\langle x,\mathrm{res}\,\mathrm{chain}(\phi_\vartheta)\varphi\bigr\rangle ,
\]
because the cut sum commutes with the linear map $\phi\mapsto\langle x,\mathrm{res}\,\mathrm{chain}(\phi)\varphi\rangle$ (\cref{prop:chains}(b)). The constant $c$ does not depend on $\vartheta$, $\varphi$ or $x$. As the inner product on forms on $Y_m$ is nondegenerate and $x$ is arbitrary, the two forms agree up to the constant $c_0$.

(c) By \cref{thm:good-datum}, the value of the evaluated tensor at a tuple of points integral away from $q$, in particular at representatives of cut classes, is an admissible combination of the $C\,\mathrm{Glue}(x)$ with denominator $(M^{fn_m^2})^{2m}$ and, if $Q=\emptyset$, size $1$. The cut sum is an admissible combination of these values: its
coefficients are products of the weights $m_j(c_j)^{-1}$, and since $m_j$ divides a power of $q$, $1/m_j$ is integral away from $q$, so the denominator is $1$. If $Q=\emptyset$, then $q=1$, the multiplicities are $1$, and each of the $m$ cuts $\Omega_0,\dots,\Omega_{m-1}$ has at most $M^{fn_m^2}$ elements (\cref{ss:cuts}); the cut sum
therefore has size at most $(M^{fn_m^2})^m$, and $m=2\varrho+2$. Substitution multiplies the denominators and the sizes.
\end{proof}

\begin{theorem}[Seesaw identity]\label{thm:seesaw}
Let $t$ be a linear form on the values of forms on $X_0$ and $g$ an archimedean point of $\U(Y_0)$. There is $c\ne0$ such that
every twist $\vartheta$ has a chain datum $\Psi$ with
\[
  \iota_\vartheta(\mathcal P_{g,t}\varphi)=c\,B_{\vartheta,\Psi}(\varphi)\qquad\text{for every ramified source form }\varphi .
\]
\end{theorem}
\lean{New.Data.seesaw_identity}

\begin{proof}
Let $c_0$ and $C$ be as in \cref{prop:seesaw-datum}, $B=M^{fn_m^2}$, and let $u=B^{2m}/(c_0C)$ if $c_0C\ne0$ and $u=1$ otherwise. Write
$\phi_\vartheta=\sum_xr(x)\,C\,\mathrm{Glue}(x)$ as in \cref{prop:seesaw-datum}(c), with $B^{2m}r(x)$ integral away from $q$. If $c_0C\ne0$, then
\[
  u\,c_0\phi_\vartheta=\sum_xB^{2m}r(x)\,\mathrm{Glue}(x)
\]
is an admissible combination of the $\mathrm{Glue}(x)$ with denominator $1$ away from $q$ and, if $Q=\emptyset$, size $B^{2m}B^{2\varrho+2}=M^{3fmn_m^2}$, since $m=2\varrho+2$; if $c_0C=0$, then $u\,c_0\phi_\vartheta=0$, which is the combination with all coefficients $0$. Each admissible translation may be replaced by one supported at the places
dividing $Mq$ with the same glued vacuum: at the other places the translation is integral, as $\bar\pi_M$ is a unit there and the translation is integral away from $q$, and the vacuum is fixed by the integral translations. Collecting the coefficients of equal translations gives a finitely supported function $\Psi$ on tuples of translations. It is
a chain datum (\cref{def:chain-datum}): its support consists of admissible translations supported at the level, its values are integral away from $q$ and bounded by $M^{3fmn_m^2}$ in total if $Q=\emptyset$, and its glued tensor $u\,c_0\phi_\vartheta$ is jointly invariant by \cref{prop:seesaw-datum}(a). By \cref{prop:seesaw-datum}(b) and the
linearity of the chain in its tensor, $u\,\iota_\vartheta(\mathcal P\varphi)=\mathrm{res}(\mathrm{chain}(u\,c_0\phi_\vartheta)\varphi)=B_{\vartheta,\Psi}(\varphi)$, so the theorem holds with $c=u^{-1}$, which is not zero and does not depend on $\vartheta$.
\end{proof}

\section{Divisibility of the composite lift}\label{sec:divisibility}

The seesaw identity turns the integrality of the target forms $\mathfrak p_g\varphi$ into $p$-adic bounds for the
composite lifts $B_\vartheta\varphi$. This section proves those bounds (\cref{thm:divisibility}): for every prime $p$
the composite lift of every chain datum is divisible by $p^{g_p-\epsilon_p}$, with the \emph{gain} $g_p$ asked by the
prime sums and an error $\epsilon_p$, on a submodule of the integral ramified source forms whose colength is at most
$\epsilon_p\dim\mathcal S$; and $\sum_p\epsilon_p\log p\le\errunit$. Four kinds of primes behave differently. A
split prime, or a prime $p\ge x_1$, asks for nothing, and the composite lift is integral. A non-split prime $p<x_1$
asks for the local part of the prime sums, which the derivatives of theta functions provide
(\cref{part:derivatives}) up to the \emph{collisions}, pairs of $a$-places linked by $-p^e$. If $p$ is not
\emph{exceptional} these cost little; if it is, scaled Hecke operators at the primes above $p$ are applied to the
source once per lift, and the theorem on elementary divisors (\cref{sec:elementary-divisors}) bounds the colength of
their image. At the level prime $N$ the lifts lose a bounded number of powers of $N$, after the operator
$\mathrm{Up}$ of \cref{ss:lift-laws} has been applied $m/2$ times.

Throughout, $p$ is a prime and $\iota=\iota_p\colon\C\to\C_p$ an embedding; $\OO_\iota$ is the ring of complex numbers
that $\iota$ maps to $p$-adic integers. The \emph{gauge} of a form $\varphi$ is the supremum over $g$ of the gauges of
$\varphi(g)$ at $g$ (\cref{ss:gauges}); $\varphi$ has \emph{valuation at least} $v$ if its gauge is at most $p^{-v}$, and is
\emph{integral} if its gauge is at most $1$. A submodule $S$ of an $\OO_\iota$-module $L$ has \emph{colength dividing}
$z$ if every finite family in $L$ is carried into $S$ by a square matrix over $\OO_\iota$ whose determinant divides
$z$. An endomorphism $Y$ of $L$ is \emph{onto modulo $p^j$ up to colength $c$} if $Y L\subseteq L$ and $YL+p^jL$ has
colength dividing $p^l$ in $L$ for some integer $l\le c$.
\lean{New.GaugeLe, New.ColengthDvd, New.IsOntoUpToColength, New.Data.integralSourceForms, New.GaugeLe.rpow_mono, New.GaugeLe.add, New.GaugeLe.smul, New.GaugeLe.zpow_neg_smul}

\subsection{Gains and losses}\label{ss:gains}
Recall from \cref{sec:data} the $a$-places $\Phia$ (the places of class $1$ modulo $q_0$), the weight $\kappa$, the
partner exponents $I_p$ and the valuation $v(\pi_p)$ of a non-split prime (\cref{ss:count}), and write $u(\nu)\tau$
for the product of $\tau$ with the place named by an integer $\nu$. For a prime $p$, a real $y$ and a place $\sigma$, the
\emph{local prime sum} and the \emph{gain} are
\begin{align*}
  s_p(y,\sigma)&=v(\pi_p)\sum_{e\in I_p}\Bigl(\frac y{p^e}-\kappa\bigl(u(-p^e)\sigma\bigr)\Bigr)_{\!+},\\
  g_p&=m\Bigl(\sum_{\tau\in\Phia}s_p(a,\tau)+k\sum_{\sigma\in\Phi}s_p(\kappa(\sigma),\sigma)\Bigr).
\end{align*}
A prime is \emph{small non-split} if $p<x_1$ and $\chi_K(p)\ne1$. For such $p$ the \emph{loss} is
$\lambda_p=fa(\log b)^2/p$, multiplied by $m$ if $p\equiv\pm1\pmod m$. Let $\mathfrak r_p$ be the least integer with
$m\le p^{\mathfrak r_p}$ and $o_0(p)$ the order of $-p$ in $(\Z/q_0)^\times$. A small non-split $p$ is \emph{exceptional} if
$\chi_K(p)=-1$, $p\not\equiv\pm1\pmod m$, and $o_0(p)$ is odd and at most $\mathfrak r_p$. A \emph{collision} outside a set $S$ of
places is a pair $(\tau,e)$ with $e\in I_p$ such that $\tau$ and $u(-p^e)\tau$ are $a$-places outside $S$; the \emph{collision
sum} $\mathrm{col}_p(S)$ is the sum of $a/p^e$ over the collisions outside $S$. The \emph{allowed loss} is
$\epsilon_p=2\lambda_p$ for small non-split $p$, $\epsilon_N=2mfb$, and $\epsilon_p=0$ otherwise. Finally put
$j_p=\lceil2mfa/p\rceil$ and $\nu_p=\mathfrak r_pf(n_m+\mathfrak r_p)$.
\lean{New.Data.localPrimeSum, New.Data.localPrimeSumTotal, New.Data.gain, New.Data.IsSmallNonsplit, New.Data.IsPlusMinusOneModLifts, New.Data.loss, New.Data.ceilLogLifts, New.Data.transferExponent, New.Data.collisionExponent, New.Data.o₀, New.Data.IsExceptional, New.Data.IsCollision, New.Data.collisionSum, New.Data.allowedLoss, New.Data.allowedLoss_nonneg, New.Data.smallNonsplitPrimes, New.Data.mem_smallNonsplitPrimes_iff_isSmallNonsplit, New.Data.chiK_eq_one_or_le_of_notMem_smallNonsplitPrimes}

\begin{proposition}[Gains add up to the prime sums]\label{prop:gains}
Let $p$ be a prime.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $s_p(y,\sigma)=\sum_{e\ge1}\frac{1-\chi_K(p^e)}2\bigl(y/p^e-\kappa(u(-p^e)\sigma)\bigr)_+$, and $s_p(y,\sigma)=0$ for $p\ge x_1$ and $y\le a$.
Hence $g_p=0$ if $p$ splits in $K$ or $p\ge x_1$.
\item For $y\le a$ and every $U\ge x_1$, $\sfin(y,\sigma)=\sum_{p<U}2s_p(y,\sigma)\log p$; consequently
\[
  2\sum_{p\ \text{small non-split}}g_p\log p=m\sum_{\tau\in\Phia}\sfin(a,\tau)+mk\sum_{\sigma\in\Phi}\sfin(\kappa(\sigma),\sigma).
\]
\item For every finite set $U$ of integers, $\sum_{p\in U}\epsilon_p\log p\le\errunit$.
\item $\lambda_p\ge fa(\log b)^2/p$, and if $p$ is small non-split and not exceptional, $m\,\mathrm{col}_p(\emptyset)\le\lambda_p$.
\end{enumerate}
\end{proposition}
\lean{New.Data.localPrimeSum_eq_tsum, New.Data.posPart_div_sub_weight_eq_zero, New.Data.localPrimeSum_eq_zero, New.Data.gain_eq_zero, New.Data.primeSum_eq_sum_localPrimeSum, New.Data.localPrimeSumTotal_nonneg, New.Data.sum_localPrimeSumTotal_mul_log_le, New.Data.two_mul_sum_gain_mul_log, New.Data.sum_allowedLoss_mul_log_le, New.Data.exists_mul_sub_one_eq_or_mul_add_one_eq, New.Data.le_loss, New.Data.mul_collisionSum_le_loss, New.Data.collisionSum_le, New.Data.IsCollision.ne_and_odd_and_dvd, New.Data.placeOfInt_mul_mem_aPlaces_iff}

\begin{proof}
(a) If $p$ is inert, $I_p$ is the set of odd $e$, $v(\pi_p)=1$, and $(1-\chi_K(p^e))/2$ is $1$ for odd and $0$ for even $e$. If $p=d$, $I_p$ is the set of all $e\ge1$, and $v(\pi_p)=1/2=(1-\chi_K(d^e))/2$. If $p$ splits, $I_p$ is empty and $\chi_K(p^e)=1$ for all $e$, so both sides vanish. Every weight is at least $a/x_1$; so for $p\ge x_1$ and $y\le a$,
$y/p^e\le a/x_1\le\kappa(u(-p^e)\sigma)$, and every term vanishes. As $g_p$ is built from $s_p(a,\cdot)$ and $s_p(\kappa(\sigma),\cdot)$ with $\kappa(\sigma)\le a$, it vanishes for split $p$ and for $p\ge x_1$.

(b) The terms of $\sfin(y,\sigma)$ are indexed by the integers $\nu<x_1$ with $\LamK(\nu)\ne0$, which are prime powers $\nu=p^e$, with $\LamK(p^e)=(1-\chi_K(p^e))\log p$. Grouping them by $p$ and using (a) gives $\sfin(y,\sigma)=\sum_p2s_p(y,\sigma)\log p$, the primes $p\ge x_1$ contributing $0$; so the sum may be taken over $p<U$ for every $U\ge x_1$. Summing over
$\tau\in\Phia$ with $y=a$ and over all $\sigma$ with $y=\kappa(\sigma)$ and the factor $k$, and multiplying by $m$, gives the identity, since $g_p=0$ unless $p$ is small non-split.

(c) Put $T=4fa(\log b)^2\log x_1$. Each term $\epsilon_p\log p$ is at most $T/c$ for an integer $1\le c\le x_1$ attached to $p$, and each $c$ is attached to at most four numbers, namely $N$, $mc-1$, $c$ and $mc+1$. For the level, $c=1$: $2mfb\log N\le T$ by the sizes of \cref{prop:sizes}. For a small non-split $p\not\equiv\pm1\pmod m$, take $c=p$:
$2\lambda_p\log p=2fa(\log b)^2\log p/p\le T/p$, as $\log p\le\log x_1$. For $p\equiv\pm1\pmod m$, write $p=mc\pm1$ with $1\le c\le p$; then $m\le2p/c$, and $2\lambda_p\log p=2mfa(\log b)^2\log p/p\le4fa(\log b)^2\log x_1/c=T/c$. For all other $p$, $\epsilon_p=0$. Hence
\[
  \sum_{p\in U}\epsilon_p\log p\le4T\sum_{1\le c\le x_1}\frac1c\le4T(1+\log x_1)\le fa(\log b)^3=\errunit ,
\]
the last inequality because $\log x_1$ is small against $\log b$ (\cref{prop:sizes}).

(d) The first claim holds because the factor $m$, when present, is at least $1$. A collision $(\tau,e)$ has $p\ne d$: for $p=d$ the place $u(-d^e)\tau$ is not an $a$-place when $\tau$ is, because $-1$ and $d$ have classes of opposite type modulo $q_0$. Hence $e$ is odd, and for odd $e$ the place $u(-p^e)\tau$ is an $a$-place exactly when $o_0(p)\mid e$, as
$u(-p^e)$ preserves the class $1$ modulo $q_0$ exactly then. If every collision has $e\ge o$, then at each of the $f$ places the collision sum is at most a geometric series with first term $a/p^o$ and ratio at most $1/2$, so $\mathrm{col}_p(\emptyset)\le2fa/p^o$. If $p\equiv\pm1\pmod m$, take $o=1$: $m\,\mathrm{col}_p(\emptyset)\le2mfa/p\le\lambda_p$, because $(\log b)^2\ge2$
and $\lambda_p$ carries the factor $m$. Otherwise, as $p$ is not exceptional, either $\chi_K(p)=0$, so that $p=d$ and there are no collisions, or $o_0(p)$ is even, so that no odd $e$ is divisible by it and there are again no collisions, or $o_0(p)>\mathfrak r_p$, so that every collision has $e\ge\mathfrak r_p+1$. In the last case $\mathrm{col}_p(\emptyset)\le2fa/p^{\mathfrak r_p+1}\le2fa/(mp)$,
since $p^{\mathfrak r_p}\ge m$, and $m\,\mathrm{col}_p(\emptyset)\le2fa/p\le\lambda_p$.
\end{proof}

\subsection{Chains as plain sums}\label{ss:chains-plain}
For a weak chain datum $\Psi$ (\cref{def:chain-datum}) the \emph{restricted chain} $R_{\vartheta,\Psi}$ is the combination, with
coefficients $\Psi(x)$, of the chains of the $m$ single lifts $X_0\to\dots\to X_m$ with data the translated vacua of $x$, followed by
the restriction to $Y_m$.
\lean{New.Data.restrictedChain, New.Data.chainCombination, New.Data.translateDatum}

\begin{proposition}[Expanding the gluing]\label{prop:expand-gluing}
Let $\Psi$ be a chain datum for a twist $\vartheta$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The glued tensor of $\Psi$ is $\sum_x\sum_y\Psi(x)\bigotimes_j\varrho(x_j+c_j(y))\mathrm{vac}_j$, where $y$ runs over the gluing classes
(a residue modulo $N$ for each double lift, middle index and place above $\pi_N$), at most $N^{fmn_m/2}$ of them, and the tuples
$c(y)$ vanish off the places above $N$.
\item Hence there is a weak chain datum $\Psi'$ with $B_{\vartheta,\Psi}=R_{\vartheta,\Psi'}$ on all source forms.
\item The projection on the vacuum above $N$ takes the glued tensor to the plain tensor; so the plain tensor of $\Psi$ is jointly
invariant and $\Psi$ itself is a weak chain datum.
\end{enumerate}
\end{proposition}
\lean{New.Data.IsChainDatum.gluedTensor_eq_sum_translates, New.Data.IsChainDatum.exists_isWeakChainDatum_compositeLift_eq, New.Data.IsChainDatum.isInvariant_plainTensor, New.Data.IsChainDatum.isWeakChainDatum, New.Data.GluingClasses, New.Data.gluingTuple, New.Data.gluingTuple_two_mul, New.Data.gluingTuple_two_mul_add_one, New.Data.gluingTuple_mem_supportedTranslations, New.Data.card_gluingClasses_le, New.Data.ungluedVacuum, New.Data.plainTensor_eq_sum_ungluedVacuum, New.Data.gluedVacuum_eq_sum_translates, New.Data.add_mem_admissibleTranslations_mul_N, New.Data.isAdmissibleCombination_sum_ungluedVacuum, New.Data.isJointlyInvariant_of_plainTensor, New.Data.TameChar.normQ_notMem_of_N_mem, New.Data.TameChar.M_mul_normQ_notMem_of_N_mem, New.Data.vacuumProjFinPart_translateDatum, New.Data.eq_zero_of_poleColumn_mem_integralBox, New.Data.vacuumProjFinPart_gluedDoubleLiftDatum, New.Data.heisenbergFinPart_translateDatum_of_disjoint, New.Data.gluedDoubleLiftDatum_translateDatum}

\begin{proof}
(a) The translations of the support vanish at the places prime to $Mq$, hence above $N$, because no place above $N$ divides $M$ or $q$. The gluing of the double lift $i$ is the sum over the vectors $y$ on $X_{2i+1}$, with a residue modulo $N$ at each place $w\mid\pi_N$, of the translates of $\Phi_{2i}\otimes\Phi_{2i+1}$ by the matrix with last column $-y/N$ and by its conjugate last row
(\cref{ss:composite-lift}). For a translated vacuum $\varrho(x_j)\mathrm{vac}_j$ with $x_j$ vanishing above $N$, translating further by a matrix supported above $N$ gives the translate by the sum, with no phase, because the Heisenberg cocycle of two vectors with disjoint supports is $1$. Expanding each of the $m/2$ gluings and the tensor product of the sums gives
the formula, with $c(y)$ the tuple that has the last column $-y_i/N$ in the factor $2i$, the conjugate last row in the factor $2i+1$, and $0$ elsewhere. Each double lift has at most $N^{fn_m}$ classes (a residue modulo $N$ at each of the $f$ places dividing $\pi_N$ for each of at most $n_m$ indices), so there are at most $N^{fmn_m/2}$ classes in all.

(b) Collect the terms of (a): $\Psi'(z)=\sum_{x+c(y)=z}\Psi(x)$. Its support consists of tuples $x+c(y)$, which are admissible for $qN$, because $c(y)$ vanishes at the places not above $N$; its values are sums of values of $\Psi$, hence integral away from $q$, and if $Q=\emptyset$, its absolute sum is at most $N^{fmn_m/2}$ times that of $\Psi$, which is at most
$\exp(x^{60})$ by \cref{prop:sizes}. The plain tensor of $\Psi'$ is the glued tensor of $\Psi$, which is jointly invariant, so $\Psi'$ is a weak chain datum, and $B_{\vartheta,\Psi}=R_{\vartheta,\Psi'}$ because the two chains have the same tensor of data.

(c) The projection on the vacuum above $N$ is the mean of the Heisenberg translations by the integral vectors supported above $N$. It fixes $\varrho(x_j)\mathrm{vac}_j$ when $x_j$ is integral above $N$, since these translations then commute with $\varrho(x_j)$ up to the cocycle, which is $1$, and fix the vacuum. It kills a translate by a matrix with a pole above
$N$: if the column $-y/N$ is integral at the places above $N$, then $y=0$. Hence in the expansion (a) only the term $y=0$ survives, and the projection takes the glued tensor to the plain tensor. The levels are integral above $N$, so their actions commute with the projection; hence the plain tensor is jointly invariant, and $\Psi$ is a weak chain datum.
\end{proof}

\begin{proposition}[Gauges of chains]\label{prop:chain-gauge}
Let $\Psi$ be a weak chain datum for $\vartheta$, with $p\nmid\Nm Q(\vartheta)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the tensor $\sum_x\Psi(x)\bigotimes_j\Phi_{x,j}$ is jointly invariant, the value at $g_m$ of its chain on a source form $\varphi$ is the sum,
over tuples of classes of the levels and over $x$, of $\Psi(x)$ times the kernel product (\cref{prop:chains}(c)).
\item Let $t_j$ be operators on the data commuting with the actions of the levels, and $d_j$ base points. If each
$t_j(\varrho(x_j)\mathrm{vac}_j)$ raises gauges from $d_j$ to $d_{j+1}$ by at most $p^{r_j}$ and $\varphi$ has gauge at most $1$ at $d_0$, the chain with
data $t_j(\varrho(x_j)\mathrm{vac}_j)$ has gauge at most $p^{\sum_jr_j}$ at $d_m$.
\item For $p\ne N$ restriction to $Y_m$ does not increase gauges; for every $\sigma$ it multiplies squared norms by at most
$\exp(x^{70})N^{-\sum_\tau n_\tau}$.
\item For $p\ne N$ the translated vacua of the support are standard data of level $\bar\pi_M$ at $p$ (of every level if $p\nmid M$).
\end{enumerate}
\end{proposition}
\lean{New.Data.chainCombination_eq_sum, New.Data.gaugeLe_chainCombination, New.Data.IsWeakChainDatum.gaugeLe_chain, New.Data.GaugeLe.restrictToY, New.Data.GaugeLe.restrictToY_of_diag, New.Data.weylNormSq_restrictToY_le, New.Data.IsWeakChainDatum.translateDatum_mem_standardData, New.Data.natCast_notMem_and_star_notMem_piNPlaces_of_ne, New.Data.mem_integralAfter_of_mem_admissibleTranslations, New.Data.projOn_translateDatum, New.Data.exists_supported_translateDatum_eq, New.Data.norm_star_piMBar_le_one, New.Data.weylGauge_le_one_iff_mem_span}

\begin{proof}
(a) The levels of the stages $j<m$ are free, so by \cref{prop:chains}(c) the value of the chain at $g_m$ is the sum over tuples of double cosets of the kernel products applied to the value of $\varphi$ at the first point; the chain is linear in the tensor, which gives the sum over $x$ with the coefficients $\Psi(x)$.

(b) The changed data $t_j(\varrho(x_j)\mathrm{vac}_j)$ form again a jointly invariant tensor, because the $t_j$ commute with the actions of the levels: apply the invariance of the original tensor to the image under $\bigotimes_jt_j$. Hence (a) applies to the changed chain. In each kernel product the factors raise gauges from $d_j$ to $d_{j+1}$ by at most $p^{r_j}$, and the
value of $\varphi$ has gauge at most $1$ at $d_0$; so the product has gauge at most $p^{\sum_jr_j}$ at $d_m$. The coefficients $\Psi(x)$ are integral at $p$, as $p\nmid\Nm Q(\vartheta)$, and the gauge is ultrametric, so the whole sum obeys the same bound.

(c) The restriction is $\prod_\tau\Phi_\tau(\bar\pi_N)^{-n_\tau}$ times the branching map applied to the values at $\mathrm{diag}(h,1)$. The branching map has integral entries (\cref{thm:B-branching}), so it does not increase gauges, and it intertwines the action of $\mathrm{diag}(g,1)$ with that of $g$; for $p\ne N$ the number $\iota\Phi_\tau(\bar\pi_N)$ is a $p$-adic unit,
because $\pi_N\bar\pi_N=N$. Hence a bound on the gauges of a form at every point gives the same bound for its restriction. For the norms, $\abs{\sigma\Phi_\tau(\bar\pi_N)}^2=N$ for every $\sigma$, so the scalar has squared modulus $N^{-\sum_\tau n_\tau}$, and the branching matrix, which commutes with $\sigma$ as its entries are integers, multiplies squared Gram norms by at
most $\exp(x^{70})$ (\cref{prop:branching}).

(d) The support condition of a weak chain datum says that $\bar\pi_Mx_j$ is integral at the places prime to $qN$; for $p\ne N$ with $p\nmid q$ the places above $p$ are among them. Hence $\varrho(x_j)\mathrm{vac}_j$ is a translate of the integral vacuum by a vector that $\bar\pi_M$ makes integral above $p$, a standard datum of level $\bar\pi_M$. If $p\nmid M$, then
$\bar\pi_M$ is a unit above $p$, so $x_j$ is integral there and the datum is standard of every level.
\end{proof}

\subsection{The divisibility bound of one lift}\label{ss:one-lift-divisibility}
For $j<m$ and a set $S$ of places, the \emph{divisibility bound} $\beta_p(j,S)$ is the predicted divisibility $D_p$ of the diagrams
of stage $j$ (read at heights below $n_{j+1}$) with the columns of height one at the places of $S$ removed, plus $\gamma_p$ for each
removed box, minus $fn_{j+1}^3(1+\log_p\max(B,1))$, $B$ the number of boxes before the removal. Let $c_j(\tau)$ and $l_j(\tau)$ be the
numbers of columns of height below $n_{j+1}$ and different from $1$ at $\tau$, and of boxes in them.
\lean{New.Data.divisibilityBound, New.Data.lowColumns, New.Data.lowBoxes, New.Data.longRow, New.Data.partnerTerm, New.Data.summable_partnerTerm, New.Data.heightOneColumns_eraseHeightOne, New.Data.lowColumnCount_eraseHeightOne, New.Data.lowBoxCount_eraseHeightOne}

\begin{theorem}[Only collisions lose]\label{thm:only-collisions}
Let $p$ be small non-split and $j<m$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A standard datum of level one at $p$ raises gauges by at most $p^{-\beta_p(j,\emptyset)}$ under the kernel of lift $j+1$.
\item For every set $S$ of places,
\[
  \beta_p(j,S)\ \ge\ \frac{g_p}m-\mathrm{col}_p(S)+v(\pi_p)\,\#(\Phia\cap S)\frac a{x_1}-\frac{fa(\log b)^2}{mp}.
\]
\end{enumerate}
\end{theorem}
\lean{New.Data.le_divisibilityBound, New.Data.mem_raises_neg_divisibilityBound, New.Data.localPrimeSum_add_le_mul_tsum_partnerTerm_add, New.Data.sub_le_predictedDivisibility, New.Data.gammaPrime_mul_lowColumns_le, New.Data.posPart_sub_weight_le_posPart_longRow, New.Data.mul_posPart_weight_le, New.Data.min_longRow_add_lowColumns_add_min_lowBoxes_le, New.Data.boxes_eq_aPlaces_add_low, New.Data.boxes_sub_boxes_eraseHeightOne, New.Data.one_add_logb_boxes_le, New.Data.lowColumns_le, New.Data.lowBoxes_le, New.Data.mul_weight_le_lowBoxes, New.Data.lowColumns_lowBoxes_bounds, New.Data.k_mem_range_n_succ}

\begin{proof}
(a) The datum is standard of level one at $p$, and the weight of lift $j+1$ has the diagrams of stage $j$ read at heights below $n_{j+1}$; \cref{thm:one-lift-gauge}(d) gives the bound $p^{-D_p+fn_{j+1}^3(1+\log_p\max(B,1))}=p^{-\beta_p(j,\emptyset)}$.

(b) Put $u=a/(pm)$, $v=v(\pi_p)\in(0,1]$, $L=\ell_S$ the long row ($a$ at the $a$-places outside $S$, $0$ elsewhere), $c=c_j$ and $l=l_j$. By the definition of $D_p$ (\cref{thm:count}), the predicted divisibility of the reduced diagrams is $v\sum_\tau\sum_{e\in I_p}t_e(\tau)$, less a correction of at most $2u$ per place when $p=d$, where
\[
  t_e(\tau)=\Bigl(\frac{L(\tau)}{p^e}-L(\tau')-c(\tau')\Bigr)_{\!+}+\Bigl(\frac{l(\tau)}{p^e}-l(\tau')\Bigr)_{\!+}-\frac{c(\tau)}{p^e},
  \qquad\tau'=u(-p^e)\tau .
\]
Two facts on the diagrams are used: $c(\sigma)\le\kappa(\sigma)+x^{60}$ (there are about $\kappa(\sigma)$ columns of height $k$ and at most the gap of every other height, \cref{prop:weights-X}(a), (b)), and $k\kappa(\sigma)\le l(\sigma)\le k\kappa(\sigma)+x^{60}$.

\emph{One place.} Fix $\tau$; its share in $g_p/m$ is $\mathbf1_{\Phia}(\tau)s_p(a,\tau)+ks_p(\kappa(\tau),\tau)$, and both are $v$ times series over $e\in I_p$. Compare term by term. For $e$ with $p^e\ge x_1$ the terms of the share vanish by \cref{prop:gains}(a), and $t_e(\tau)\ge-c(\tau)/p^e$. For $p^e<x_1$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item For an $a$-place $\tau$, $(a/p^e-\kappa(\tau'))_+\le(L(\tau)/p^e-L(\tau')-c(\tau'))_++x^{60}$, plus $a/p^e$ if $\tau\in S$ or $(\tau,e)$ is a collision. Indeed, if $\tau\notin S$ and $\tau'$ is not an $a$-place outside $S$, then $L(\tau)=a$, $L(\tau')=0$ and $c(\tau')\le\kappa(\tau')+x^{60}$; if $\tau'$ is an $a$-place outside $S$, the pair is a collision and $a/p^e$
bounds the left side; and if $\tau\in S$, again $a/p^e$ bounds it. For $\tau\in S$ and $e=1$ the bound holds even with $a/x_1$ added to the left side, because $\kappa(\tau')\ge a/x_1$ and $p<x_1$.
\item $k(\kappa(\tau)/p^e-\kappa(\tau'))_+\le(l(\tau)/p^e-l(\tau'))_++x^{60}$, by the bounds for $l$.
\end{enumerate}
Summing over $e$, the terms $-c(\tau)/p^e$ give $-c(\tau)\gamma_p/v$, and $\gamma_pc(\tau)\le u$ because $c(\tau)$ is small against $a/m$; the terms $a/p^e$ for $\tau\in S$ give $\gamma_pa/v$; the errors $x^{60}$ occur for at most $\lceil\log_px_1\rceil$ exponents, and $2v\lceil\log_px_1\rceil x^{60}\le u$. Hence
\begin{align*}
  &\mathbf1_{\Phia}(\tau)s_p(a,\tau)+ks_p(\kappa(\tau),\tau)+v\,\mathbf1_{\Phia\cap S}(\tau)\frac a{x_1}\\
  &\qquad\le v\sum_et_e(\tau)+\gamma_pa\,\mathbf1_{\Phia\cap S}(\tau)+\sum_{e\colon(\tau,e)\text{ collision}}\frac a{p^e}+2u ,
\end{align*}
where a collision costs at most $v\le1$ times its term.

\emph{All places.} Summing over $\tau$ gives $g_p/m+v\,\#(\Phia\cap S)\,a/x_1\le v\sum_{\tau,e}t_e(\tau)+\gamma_pa\,\#(\Phia\cap S)+\mathrm{col}_p(S)+2fu$. The removed boxes are the $a$ boxes at each $a$-place of $S$, so $\beta_p(j,S)$ contains $\gamma_pa\,\#(\Phia\cap S)$; its predicted divisibility is at least $v\sum t_e-2fu$, and its
logarithmic term is at most $fu$, because $1+\log_p\max(B,1)\le(\log b)^2$ and $n_{j+1}^3(\log b)^2\le u$ by \cref{prop:sizes}. Therefore
\[
  \beta_p(j,S)\ge\frac{g_p}m-\mathrm{col}_p(S)+v\,\#(\Phia\cap S)\frac a{x_1}-5fu ,
\]
and $5fu\le fa(\log b)^2/(mp)$ because $(\log b)^2\ge5$.
\end{proof}

\begin{proposition}[Non-split primes that are not exceptional]\label{prop:nonexceptional}
Let $\Psi$ be a weak chain datum for $\vartheta$ with $p\nmid\Nm Q(\vartheta)$, and $v$ an integral source form.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $p\ne N$ and $p\ne d$, then $R_{\vartheta,\Psi}v$ is integral.
\item If $p$ is small non-split, $R_{\vartheta,\Psi}v$ has valuation at least $g_p-\lambda_p-m\,\mathrm{col}_p(\emptyset)$, and
$R_{\vartheta,\Psi}(p^{j_p}v)$ has valuation at least $g_p-\lambda_p$.
\end{enumerate}
\end{proposition}
\lean{New.Data.IsWeakChainDatum.gaugeLe_restrictedChain_of_mem_raises, New.Data.IsWeakChainDatum.gaugeLe_restrictedChain_one, New.Data.IsWeakChainDatum.gaugeLe_restrictedChain_collisionSum, New.Data.IsWeakChainDatum.gaugeLe_pow_collisionExponent_smul}

\begin{proof}
(a) By \cref{prop:chain-gauge}(d) the data are standard of level $\bar\pi_M$ at $p$, and the kernels have the scale $\pi_M\mathsf a$. By \cref{thm:one-lift-gauge}(c), each lift raises gauges by at most $\bigl(\abs{\iota\pi_M}/\abs{\iota(\pi_Md)}\bigr)^L=\abs{\iota d}^{-L}$, which is $1$ since $p\ne d$. With all $r_j=0$, \cref{prop:chain-gauge}(b) bounds the chain by $1$ at the base point $1$,
and \cref{prop:chain-gauge}(c) passes the bound to the restriction.

(b) The chosen primes $p_0$, $p_1$ split in $K$, so a small non-split $p$ does not divide $M$, and by \cref{prop:chain-gauge}(d) the data are standard of level one. By \cref{thm:only-collisions}(a) lift $j+1$ raises valuations by $\beta_p(j,\emptyset)$, and by \cref{thm:only-collisions}(b) with $S=\emptyset$,
\[
  \sum_{j<m}\beta_p(j,\emptyset)\ge g_p-m\,\mathrm{col}_p(\emptyset)-\frac{fa(\log b)^2}p\ge g_p-\lambda_p-m\,\mathrm{col}_p(\emptyset),
\]
using \cref{prop:gains}(d) for the last step. \Cref{prop:chain-gauge}(b),(c) give the first claim. For the second, every collision has $e\ge1$, so $\mathrm{col}_p(\emptyset)\le2fa/p$ by the geometric bound in the proof of \cref{prop:gains}(d); hence $m\,\mathrm{col}_p(\emptyset)\le j_p$, and the factor $p^{j_p}$ pays for it.
\end{proof}

\subsection{Exceptional primes: marks and Hecke operators}\label{ss:marks}
Let $p<x_1$ be exceptional. Each infinite place $\tau$ induces through $\iota$ a prime $w_\tau$ of $E$ above $p$. A \emph{marked set} is a
finite set $\Lambda$ of primes, disjoint from its conjugate, each induced by an $a$-place; a \emph{full mark} contains $w_\tau$ or $\bar w_\tau$
for every $a$-place $\tau$. For $\mathfrak l\in\Lambda$ put $A_{\mathfrak l}=a\cdot\#\{\tau\in\Phia:w_\tau=\mathfrak l\}$ and let $T_{\mathfrak l}$ be the Hecke
operator at $\mathfrak l$ of the double coset of $\mathrm{diag}(\varpi1_{\mathfrak r_p},1)$; the \emph{scaled Hecke operator} is
$Y_{\mathfrak l}=p^{A_{\mathfrak l}}T_{\mathfrak l}$ on $\mathcal S$, and $Y_\Lambda=\prod_{\mathfrak l\in\Lambda}Y_{\mathfrak l}$.
\lean{New.Data.inducedPlace, New.Data.IsMarked, New.Data.IsFullMark, New.Data.placesInducing, New.Data.placesInducingConj, New.Data.heckeScalingExponent, New.Data.sum_heckeScalingExponent, New.Data.IsMarked.scaledHeckeOperator, New.Data.IsMarked.maxCompactAt_le_levelX}

\begin{lemma}[Orbits at exceptional primes]\label{lem:exceptional-orbits}
Let $p<x_1$ be exceptional and $o$ the order of $u(-p)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $o_0(p)$ is odd, $o_0(p)\le\mathfrak r_p$, $m\mid o$, every prime $w$ above $p$ has norm $p^o$ and $\bar w\ne w$, and for odd $e$ the place
$u(-p^e)\tau$ induces $\bar w_\tau$.
\item A full mark exists. A marked set has at most $f$ elements, and its primes do not divide $MN$.
\item For an $a$-place $\tau$, the $a$-places that induce $w_\tau$ or $\bar w_\tau$ form one orbit under $u(-p^{o_0(p)})$, which alternates between $w_\tau$
and $\bar w_\tau$.
\item For a full mark, no collision lies outside the places inducing $\Lambda$; and for $j<m$
\[
  \#\Lambda\,\nu_p+\mathfrak r_p\sum_{\sigma\ \text{inducing}\ \Lambda}c_j(\sigma)\le\frac{\lambda_p}m+\#(\Phia\cap\{\text{places inducing }\Lambda\})\frac a{x_1}.
\]
\end{enumerate}
\end{lemma}
\lean{New.Data.HasExceptionalOrbits, New.Data.IsExceptional.hasExceptionalOrbits, New.Data.IsExceptional.chiK_eq_neg_one, New.Data.IsExceptional.odd_o₀, New.Data.ceilLogLifts_le_towerExp, New.Data.ceilLogLifts_le_l₀, New.Data.two_pow_dvd_right_of_dvd_mul, New.Data.IsExceptional.m_dvd_orderOf, New.Data.IsExceptional.q_eq_pow_orderOf, New.Data.IsExceptional.star_ne, New.Data.IsSmallNonsplit.not_dvd_M_mul_N, New.Data.p_mem_inducedPlace, New.Data.inducedPlace_mul, New.Data.inducedPlace_neg_pow_mul_of_odd, New.Data.exists_isFullMark, New.Data.inducedPlace_eq_or_star_iff, New.Data.IsMarked.card_le, New.Data.IsMarked.not_dvd_M_mul_N, New.Data.IsMarked.inducedPlace_placeOfInt_neg_mul, New.Data.IsMarked.neg_pow_mul_mem_placesInducing_iff, New.Data.IsMarked.neg_pow_mul_mem_placesInducingConj_iff, New.Data.IsMarked.notMem_bPlaces, New.Data.IsMarked.cast_weight_eq, New.Data.IsMarked.sum_inducedPlace_eq_sum_star, New.Data.IsMarked.sum_placesInducing_eq_sum_placesInducingConj, New.Data.IsMarked.sum_inducedPlace_sub_star_eq_zero, New.Data.IsMarked.natCast_mem_asIdeal, New.Data.IsMarked.valuation_natCast_eq_exp_neg_one, New.Data.IsMarked.isSplit, New.Data.exists_orbit_of_mem_aPlaces, New.Data.IsFullMark.collisionSum_placesInducing_eq_zero, New.Data.IsMarked.card_mul_transferExponent_add_sum_lowColumns_le}

\begin{proof}
(a) That $o_0(p)$ is odd and at most $\mathfrak r_p$ is the definition. The number $m$ is a power of $2$ with $m^{22}=2^s$, $s$ the tower exponent, and $\mathfrak r_p\le s$ since $m\le2^s$. The group of places is $(\Z/q_1)^\times$ with $2^{s+1}\mid q_1$, so $(-p)^o\equiv1$ modulo $2^{s+1}$ for the order $o$ of $u(-p)$, and lifting the exponent gives
$2^s\mid(p\pm1)o$ for one of the signs. As $m\nmid p\pm1$, the $2$-adic valuation of $p\pm1$ is less than that of $m$, which is less than $s/2$; hence $m\mid o$. By \cref{prop:decomposition} the primes above the inert prime $p$ are permuted by the group of places, $u(-p)$ acting as the Frobenius composed with complex conjugation; so $w_{u(-p^e)\tau}$ is $\bar w_\tau$
for odd $e$ and $w_\tau$ for even $e$, and the residue field of $w$ has $p^o$ elements. If $\bar w=w$, then the identity would be an odd power of $u(-p)$, so $o$ would be odd; but $m\mid o$ and $m$ is even.

(b) Fix a linear order on the primes above $p$, and let $\Lambda$ consist of the primes induced by $a$-places that are smaller than their conjugates. It is disjoint from its conjugate, and since $\bar w_\tau\ne w_\tau$, for every $a$-place $\tau$ one of $w_\tau$, $\bar w_\tau$ lies in $\Lambda$; the conjugate is also induced by an $a$-place, namely $u(-p^{o_0})\tau$, which is an $a$-place
because $o_0$ is odd and $u(-p^{o_0})$ preserves the class $1$ modulo $q_0$. A marked set has at most $f$ elements, each being induced by one of the $f$ places, and its primes lie above $p<x_1$, while the prime factors of $MN$ are at least $x_1$.

(c) Two places induce the same prime or conjugate primes exactly when they differ by a power of $u(-p)$: even powers fix a prime above $p$ and odd powers conjugate it. The place $u(-p)^i\tau$ is an $a$-place exactly when $o_0\mid i$. Hence the $a$-places inducing $w_\tau$ or $\bar w_\tau$ are the $u(-p)^{o_0i}\tau=u(-p^{o_0})^i\tau$, one orbit, and since $o_0$ is odd the
induced primes alternate between $w_\tau$ and $\bar w_\tau$.

(d) Let $(\tau,e)$ be a collision outside the places inducing $\Lambda$. Then $\tau$ is an $a$-place inducing no prime of $\Lambda$, so it induces the conjugate of one, as $\Lambda$ is full; $e$ is odd, so $u(-p^e)\tau$ induces a prime of $\Lambda$, against the assumption. For the inequality, a place $\sigma$ inducing a prime of $\Lambda$ is not a $b$-place: it lies on the orbit of an
$a$-place under $u(-p)$, and $(-p)^i\equiv-1$ modulo $q_0$ would give $1\equiv-1$ after raising to the odd power $o_0$. Hence $\kappa(\sigma)=a/x_1$ and $c_j(\sigma)\le a/x_1+x^{60}$. If $p\le m$, then $\mathfrak r_pc_j(\sigma)\le a/(pm)$ by \cref{prop:sizes}. If $p>m$, then $\mathfrak r_p=1$, hence $o_0=1$, and every place on the orbit of an $a$-place under $u(-p)$ is an
$a$-place; so $\sigma$ is an $a$-place and $\mathfrak r_pc_j(\sigma)\le a/x_1+a/(pm)$. Summing over the at most $f$ places $\sigma$ and adding $\#\Lambda\nu_p\le f\nu_p$,
\[
  \#\Lambda\nu_p+\mathfrak r_p\sum_\sigma c_j(\sigma)\le f\nu_p+\frac{fa}{pm}+\#(\Phia\cap\{\text{places inducing }\Lambda\})\frac a{x_1},
\]
and $f\nu_p+fa/(pm)\le fa(\log b)^2/(mp)\le\lambda_p/m$, because $f^2\mathfrak r_p(n_m+\mathfrak r_p)p$ is small against $fa(\log b)^2/m$ (\cref{prop:sizes}).
\end{proof}

\begin{theorem}[Hecke operators pass through the lifts]\label{thm:hecke-transfer}
Let $\Psi$ be a weak chain datum for a twist $\vartheta$ with $p\nmid\Nm Q(\vartheta)$, $\Lambda$ a marked set, $\mathfrak l\in\Lambda$ of norm $z^2$, and
$\Theta$ the lift from $X_e$ to $X_{e+1}$ with a datum of the support.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The datum is fixed by the maximal compact subgroup at $\mathfrak l$, so $\Theta$ maps forms spherical at $\mathfrak l$ to such forms; and
for $i\le n_e$, $z^{(t+1)i}\Nm\mathfrak l^{\binom i2}\,\Theta\circ T_{\mathfrak l,i}$ is a combination of the $T_{\mathfrak l,i'}\circ\Theta$, $i'\le i$, with
$p$-integral coefficients independent of the datum.
\item For $i\le\mathfrak r_p$ the same holds with the factor $p^{f\mathfrak r_pt}$, and for the chain $C_e$ of the first $e$ lifts,
$p^{ef\mathfrak r_pt}C_e\circ T_{\mathfrak l,\mathfrak r_p}$ is a combination of the $T_{\mathfrak l,i}\circ C_e$, $i\le\mathfrak r_p$.
\item There are numbers $c_i$, $p$-integral if $e<m$, with $\sum_{i\le\mathfrak r_p}c_iT_{\mathfrak l,i}\circ C_{e+1}=p^{\nu_p}C_{e+1}\circ T_{\mathfrak l,\mathfrak r_p}$.
\end{enumerate}
\end{theorem}
\lean{New.Data.IsWeakChainDatum.exists_sum_heckeSplit_lift_eq_smul, New.Data.IsWeakChainDatum.exists_sum_heckeSplit_lift_eq_pow_smul, New.Data.IsWeakChainDatum.exists_sum_heckeSplit_chain_eq_pow_smul, New.Data.IsWeakChainDatum.exists_hecke_transfer, New.Data.IsWeakChainDatum.exists_heckePolyOp_lift, New.Data.heckePolyOp_mul_apply, New.Data.pow_mul_pow_choose_two_dvd, New.Data.mul_le_transferExponent, New.Data.IsWeakChainDatum.liftKernel_omega_translateDatum_of_mem_maxCompactAt, New.Data.IsWeakChainDatum.projOn_translateDatum_eq_self, New.Data.IsMarked.notMem_asIdeal, New.Data.IsMarked.charUnramifiedAt_rankTwist, New.Data.IsMarked.norm_baseChange_atUniformizer, New.Data.IsMarked.exists_q_eq_sq, New.Data.liftTargetRep, New.Data.liftKernel_omega_heckeSplit, New.Data.liftKernel_lift_heckeSplit}

\begin{proof}
(a) \emph{Sphericity.} A prime $\mathfrak l$ of $\Lambda$ lies above $p$, so it contains none of $\Nm Q(\vartheta)$, $\pi_M$, $\bar\pi_M$ and $N$; the translations of the support are integral at $\mathfrak l$ and $\bar{\mathfrak l}$, which are neither chosen places nor places of $Q$, so the datum is the vacuum at $\mathfrak l$. The tame parts of the characters are trivial at $\mathfrak l$ and
$\bar{\mathfrak l}$, so the base changes of the characters are unramified there, and an element of the maximal compact subgroup at $\mathfrak l$ acts on the vacuum by a character of its determinant that is $1$. Hence the datum is fixed by this subgroup, and $\Theta$ maps forms spherical at $\mathfrak l$ to such forms. The prime $\mathfrak l$ is split, so the local unitary
groups are general linear groups, and its norm is $p^o$ with $o$ even, so $\Nm\mathfrak l=z^2$ with $z=p^{o/2}$.

\emph{Hecke polynomials.} Let $H(U)=\sum_i(-U)^i\Nm\mathfrak l^{\binom i2}T_{\mathfrak l,i}$ and $H'(U)$ the same for the target. The value of the base change of the character of the lift at a uniformiser at $\mathfrak l$ is a $p$-adic unit: its norm is $p$ to the sum of $-\kappa_j(\tau)$ over the places $\tau$ inducing $\mathfrak l$ and of $\kappa_j(\tau)$ over those inducing
$\bar{\mathfrak l}$, and this sum is $0$, because multiplication by $u(-p)$ carries the places inducing $\mathfrak l$ onto those inducing $\bar{\mathfrak l}$ and preserves the lift weights there. On the vacuum the Hecke operators of the two groups count subspaces of the kernels of an integral matrix and of its transpose modulo $\mathfrak l$, and the $q$-binomial theorem
gives the unramified correspondence (\cref{ss:B-hecke-transfer}) in the form
\[
  H'(U)\,\Theta\varphi=R(U)\,\Theta\bigl(H(z^{t+1}U)\varphi\bigr)
\]
for spherical $\varphi$, with a polynomial $R$, $R(0)=1$, whose coefficients are $p$-integral and do not depend on the datum; the ranks are even, so both characters are the base change of the character of the lift.

\emph{Comparing coefficients.} Divide by $R$ in power series; $R^{-1}$ has $p$-integral coefficients since $R(0)=1$. The coefficient of $U^i$ on the right is $(-z^{t+1})^i\Nm\mathfrak l^{\binom i2}\,\Theta T_{\mathfrak l,i}\varphi$, and on the left it is $\sum_{i'\le i}b_{ii'}(-1)^{i'}\Nm\mathfrak l^{\binom{i'}2}T'_{\mathfrak l,i'}\Theta\varphi$, where $b_{ii'}$ is the
coefficient of degree $i$ of $R^{-1}U^{i'}$. Only $i'\le i$ contribute, and the coefficients are $p$-integral and independent of the datum; this is (a).

(b) With $z=p^h$ and $2h\le f$, the factor of (a) is $z^{(t+1)i}\Nm\mathfrak l^{\binom i2}=p^{hi(t+i)}$, and for $i\le\mathfrak r_p\le t$ (\cref{prop:sizes}) the exponent $hi(t+i)\le\frac f2\mathfrak r_p\cdot2t=f\mathfrak r_pt$; multiplying the identity of (a) by $p^{f\mathfrak r_pt-hi(t+i)}$ gives the factor $p^{f\mathfrak r_pt}$. For the chain, induct on $e$: apply the next lift $\Theta$ to the
identity for $e$ lifts, multiply by $p^{f\mathfrak r_pt}$, and move each $T_{\mathfrak l,i}$, $i\le\mathfrak r_p$, through $\Theta$ by the identity for one lift; the chain of $e+1$ lifts is $\Theta$ after the chain of $e$ lifts.

(c) For $e+1\le m$ the exponent satisfies $(e+1)f\mathfrak r_pt\le mf\mathfrak r_pt\le\mathfrak r_pf(n_m+\mathfrak r_p)=\nu_p$, as $mt\le n_m$. Multiplying the identity of (b) for $e+1$ lifts by $p^{\nu_p-(e+1)f\mathfrak r_pt}$, an integral power of $p$ when $e<m$, gives the numbers $c_i$.
\end{proof}

\begin{theorem}[Valuation on the image of the Hecke operators]\label{thm:marked-valuation}
Let $\Psi$, $\vartheta$, $p$ be as in \cref{thm:hecke-transfer}, $p$ exceptional, and $\Lambda$ marked.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\phi$ be a standard datum of level one, and let $g$ lie, at each $\mathfrak l\in\Lambda$, in the double coset of $\mathrm{diag}(\varpi1_i,1)$ for some $i\le\mathfrak r_p$.
Then the kernel of $\omega(1,g)\phi$ raises gauges by at most $p^{\sum_{\mathfrak l\in\Lambda}A_{\mathfrak l}+\ell(\Lambda,j)}$, where the \emph{lift loss} is
\[
  \ell(\Lambda,j)=\mathfrak r_p\sum_{\sigma\ \text{inducing}\ \Lambda}c_j(\sigma)-\beta_p(j,S_\Lambda),
\]
$S_\Lambda$ denoting the set of places inducing a prime of $\Lambda$.
\item For an integral source form $v$, $R_{\vartheta,\Psi}(Y_\Lambda^mv)$ has gauge at most $p^{\sum_{j<m}(\#\Lambda\nu_p+\ell(\Lambda,j))}$.
\item If $\Lambda$ is a full mark, $R_{\vartheta,\Psi}(Y_\Lambda^mv)$ has valuation at least $g_p-2\lambda_p$; and for a chain datum, $B_{\vartheta,\Psi}\varphi$ has valuation at
least $g_p-2\lambda_p$ for every $\varphi\in Y_\Lambda^m\mathcal S^{\rm int}+p^{j_p}\mathcal S^{\rm int}$.
\end{enumerate}
\end{theorem}
\lean{New.Data.liftLoss, New.Data.IsMarked.ω_ofSplitPlaces_mem_raises, New.Data.IsMarked.ω_heckeSplit_mem_raises, New.Data.IsWeakChainDatum.exists_lift_eq_chain_scaledHeckeOperator, New.Data.IsWeakChainDatum.gaugeLe_scaledHeckeOperator_pow, New.Data.IsWeakChainDatum.gaugeLe_restrictedChain_of_isFullMark, New.Data.IsChainDatum.gaugeLe_compositeLift_of_isFullMark, New.Data.markedIndices, New.Data.neighborExponent, New.Data.neighborCharge, New.Data.neighborDiagonal, New.Data.sum_card_boxes_le, New.Data.IsMarked.neighborCharge_ne_zero_or_partner, New.Data.IsMarked.exists_eq_mul_neighborDiagonal_mul, New.Data.IsMarked.map_ofSplitPlaces_neighborDiagonal, New.Data.IsMarked.sum_neighborExponent_mul_lastEntry_eq_zero, New.Data.IsMarked.sum_neighborExponent_add_neighborCharge_le}

\begin{proof}
(a) \emph{Neighbours.} At each $\mathfrak l\in\Lambda$ the component of $g$ lies in the double coset of $\mathrm{diag}(\varpi1_i,1)$ with $i\le\mathfrak r_p$, and $p$ is a uniformiser at $\mathfrak l$; so up to integral invertible factors on both sides, $g$ is the diagonal element $\delta$ with entry $p$ at a set $J_{\mathfrak l}$ of at most $\mathfrak r_p$ indices at $\mathfrak l$, entry
$p^{-1}$ at the same indices at $\bar{\mathfrak l}$, and $1$ elsewhere. The integral factors keep the datum standard of level one, so by \cref{thm:one-lift-gauge}(b) it suffices to bound the jets of $\phi$ along the Schur matrices, weighted by the entries of $\delta$ read at the places. Read at $\tau$, through the component at the conjugate of the prime induced by
$\tau$, $\delta$ is diagonal with entries $p^{-\epsilon(\tau,b)}$, where the exponent $\epsilon$ is $1$ on the marked indices at the places inducing a prime of $\Lambda$, $-1$ on those at the places inducing its conjugate, and $0$ elsewhere.

\emph{Charges.} Charge a box of index $b$ in a column of height $h$ at $\tau$ if $\tau$ induces a prime of $\Lambda$, $h=1$ and $b$ is not marked, or if $\tau$ induces the conjugate of a prime of $\Lambda$ and $b$ is marked. These charges cover the exempt pairs for the set $S_\Lambda$: if $\tau$ induces a prime of $\Lambda$, or if $h=1$ and the partner $u(-p^e)\tau$ does, then the
partner induces the conjugate prime and has the same marked indices, so the index is charged at one of the two places. By \cref{thm:standard-divisibility}(b), the jets have valuation at least $\beta_p(j,S_\Lambda)$ minus the charges.

\emph{Counting.} At a place inducing a prime of $\Lambda$ a box of the long row costs $1$, whether its index is marked or it is charged, and a low column costs at most $\mathfrak r_p$; at a place inducing the conjugate, the entries $p^{-1}$ of the marked indices pay for their charges. Hence the exponents $\epsilon$ plus the charges, summed over the boxes of a filling, are at most
$\sum_{\mathfrak l\in\Lambda}A_{\mathfrak l}+\mathfrak r_p\sum_{\sigma\text{ inducing }\Lambda}c_j(\sigma)$. The determinant characters contribute nothing, because the weights on $X_{j+1}$ balance a prime of $\Lambda$ against its conjugate. This gives the bound $p^{\sum A_{\mathfrak l}+\ell(\Lambda,j)}$.

(b) \emph{Moving one operator.} For a list of distinct primes of $\Lambda$, induction on the list gives a linear map $t$ on the data of lift $j+1$ with: $t$ commutes with the actions of $\U(X_j)$ and of the maximal compact subgroup of $\U(X_{j+1})$ at the datum; the lift by $t(\varrho(x_j)\mathrm{vac}_j)$ of $C_j(y)$ is $C_{j+1}$ of $\prod_{\mathfrak l}Y_{\mathfrak l}\,y$; and for $j<m$
and $g$ trivial at the primes of the list and in a double coset of some $\mathrm{diag}(\varpi1_i,1)$, $i\le\mathfrak r_p$, at the other primes of $\Lambda$, the kernel of $\omega(1,g)t(\varrho(x_j)\mathrm{vac}_j)$ raises gauges by at most $p^{\beta}$ with
\[
  \beta=\sum_{\mathfrak l\text{ in the list}}(\nu_p-A_{\mathfrak l})+\sum_{\mathfrak l\in\Lambda}A_{\mathfrak l}+\ell(\Lambda,j).
\]
The step adds a prime $\mathfrak l$: by \cref{thm:hecke-transfer}(c), $C_{j+1}\circ Y_{\mathfrak l}=p^{A_{\mathfrak l}-\nu_p}\sum_ic_iT_{\mathfrak l,i}\circ C_{j+1}$, and the lift commutes with the Hecke operators of the target acting on the datum through the target group; so $t$ for the longer list is $t$ for the list followed by $p^{A_{\mathfrak l}-\nu_p}\sum_ic_i$ times the Hecke
operators $T_{\mathfrak l,i}$ acting on the datum. A Hecke operator is a sum of translates by elements of its double coset, so by (a) the new datum, moved by $g$, raises gauges by at most $p^{\nu_p-A_{\mathfrak l}}$ times the old bound, the $c_i$ being integral. With the full list $\Lambda$, $\beta=\#\Lambda\nu_p+\ell(\Lambda,j)$.

\emph{All lifts.} Move one of the $m$ copies of $Y_\Lambda$ into the datum of each lift: $R_{\vartheta,\Psi}(Y_\Lambda^mv)$ is the restricted chain with the data $t(\varrho(x_j)\mathrm{vac}_j)$ applied to $v$. The maps $t$ commute with the levels, so \cref{prop:chain-gauge}(b),(c) gives the bound.

(c) By \cref{lem:exceptional-orbits}(d) there is no collision outside $S_\Lambda$, so \cref{thm:only-collisions}(b) gives $\beta_p(j,S_\Lambda)\ge g_p/m+\#(\Phia\cap S_\Lambda)a/x_1-fa(\log b)^2/(mp)$, as $v(\pi_p)=1$ for the inert prime $p$. With the inequality of \cref{lem:exceptional-orbits}(d),
\begin{align*}
  \#\Lambda\nu_p+\ell(\Lambda,j)&\le\frac{\lambda_p}m+\#(\Phia\cap S_\Lambda)\frac a{x_1}-\beta_p(j,S_\Lambda)\\
  &\le-\frac{g_p}m+\frac{\lambda_p}m+\frac{fa(\log b)^2}{mp}\le-\frac{g_p}m+\frac{2\lambda_p}m ,
\end{align*}
and summing over $j<m$ in (b) gives the valuation $g_p-2\lambda_p$. For a chain datum, expand the gluing (\cref{prop:expand-gluing}(b)) into a weak chain datum $\Psi'$ with $B_{\vartheta,\Psi}=R_{\vartheta,\Psi'}$; for $\varphi=Y_\Lambda^mv+p^{j_p}v'$ with integral $v$, $v'$, the first part is bounded by what precedes, and the second has valuation at least
$g_p-\lambda_p$ by \cref{prop:nonexceptional}(b).
\end{proof}

\begin{theorem}[Colength of the scaled Hecke operators]\label{thm:marked-colength}
Let $p<x_1$ be exceptional, $\Lambda$ marked and $\mathfrak l\in\Lambda$. For every $j_0$, $Y_{\mathfrak l}$ is onto modulo $p^{j_0}$ on $\mathcal S^{\rm int}$ up to
colength $(12A_{\mathfrak l}/(mp)+j_0/(m^2f))\dim\mathcal S$. Consequently $Y_\Lambda^m$ is onto modulo $p^{j_p}$ up to colength $\lambda_p\dim\mathcal S$.
\end{theorem}
\lean{New.Data.IsMarked.isOntoUpToColength_scaledHeckeOperator, New.Data.IsMarked.isOntoUpToColength_prod_scaledHeckeOperator_pow, New.Data.IsMarked.mul_sum_heckeScalingExponent_le_loss, New.Data.IsMarked.exists_frobeniusCycle, New.Columns.isOntoUpToColength_scaledHeckeOperator_of_frobeniusCycle, New.Data.isLargeDegree_of_le_card, New.Data.three_mul_divisorConstant_le, New.Data.embeddingToward, New.Data.placeOfEmb_embeddingToward, New.Data.embeddingToward_mem_embValRing, New.Data.letterEmbedding, New.Data.coe_letterEmbedding, New.Data.not_isUnit_natCast_embValRing, New.Data.dvd_letterEmbedding_sub_pow, New.Data.IsExceptional.card_residueField}

\begin{proof}
\emph{The cycle.} By \cref{lem:exceptional-orbits}(c) the $a$-places inducing $\mathfrak l$ or $\bar{\mathfrak l}$ form one orbit $t_0,\dots,t_{N'-1}$ under $u(-p^{o_0})$, with $N'$ the order of $u(-p^{o_0})$, alternately inducing $\mathfrak l$ and $\bar{\mathfrak l}$. Let $\iota_i$ be the embedding $\Phi_{t_i}$, composed with conjugation when $t_i$ induces $\bar{\mathfrak l}$, so that
every $\iota_i$ induces $\mathfrak l$; restricted to the valuation ring of $\mathfrak l$ it takes values in the $p$-integral numbers. For $x$ in this ring, $\iota_{i+1}(x)\equiv\iota_i(x)^{P}$ modulo $p$ with $P=p^{o_0}$: on the integers of $E$ the automorphism named by $-p^{o_0}$ is congruent to the conjugate of the $p^{o_0}$-th power, and exactly one of
$t_i$, $t_{i+1}$ induces $\mathfrak l$, so exactly one embedding is conjugated. Hence the $\iota_i$ form a Frobenius cycle (\cref{def:frobenius-cycle}) for $P$, the even letters being those inducing $\mathfrak l$; the residue field has $p^o=P^{N'}$ elements, as $o=o_0N'$.

\emph{The operator.} By \cref{prop:hecke-edges}, $Y_{\mathfrak l}$ is the edge Hecke operator of \cref{sec:elementary-divisors} on the integral source forms, with $k$ variables, degree $a$, blocks $\mathfrak r_p$ and $k-\mathfrak r_p$, and $A_{\mathfrak l}=a\cdot\#\{\text{even letters}\}$.

\emph{The size conditions.} \Cref{thm:elementary-divisors} needs $0<\mathfrak r_p$, $2\mathfrak r_p\le k$, $0<\theta\le1$, $a^4\le q$ and $(N'k\log q/\theta)^5P^{3\mathfrak r_p}\le a$ for $q=P^{N'}$ and $\theta=1/(m^2f)$. Here $13\le p<x_1$ (a non-split prime is at least $13$), $0<o_0\le\mathfrak r_p$, $N'\le f$ and $m\le o_0N'$ because $m\mid o$; hence $q=p^o\ge13^m$, and
$P^{\mathfrak r_p}\le p^{\mathfrak r_p^2}$ with $\mathfrak r_p\le s$. These are inequalities between the parameters of the data, which hold by \cref{prop:sizes}.

\emph{The colength.} The theorem gives the colength $(3c_{\rm div}+\theta j_0)\dim\mathcal S$ with $c_{\rm div}=N'a(P^{-2\mathfrak r_p}+\mathfrak r_p^2/(kP))$. Each term of the bracket is at most $1/(mp)$: $P^{2\mathfrak r_p}\ge p^{\mathfrak r_p}\cdot p\ge mp$, and $\mathfrak r_p^2/(kP)\le1/(mp)$ because $k\ge x^5\mathfrak r_p^2$ and $P\ge p$, $k$ being
large against $m$. With $N'=2\ell$ letters, of which $\ell$ are even, $3c_{\rm div}\le6\cdot2\ell a/(mp)=12A_{\mathfrak l}/(mp)$.

\emph{The product.} Colengths of a composite of operators that are onto modulo $p^{j_p}$ add, and $Y_\Lambda^m$ is a product of $m\#\Lambda$ factors $Y_{\mathfrak l}$. Since $\sum_{\mathfrak l}A_{\mathfrak l}\le af$ (each $a$-place induces one prime), $\#\Lambda\le f$ and $j_p\le2mfa/p+1$,
\[
  m\sum_{\mathfrak l\in\Lambda}\Bigl(\frac{12A_{\mathfrak l}}{mp}+\frac{j_p}{m^2f}\Bigr)\le\frac{12af}p+\frac{j_p}m\le\frac{14af}p+\frac1m\le\lambda_p .
\]
\end{proof}

\subsection{Hecke operators as edge operators}\label{ss:hecke-edges}
Let $\mathfrak l$ be split, $\varpi$ a uniformiser, the level maximal at $\mathfrak l$ and free. An \emph{edge} into a class $x$ is a pair $(x,b)$ with $b$ a coset of
the parahoric subgroup with blocks $r$, $k-r$; its \emph{origin} is the class of the representative of $x$ moved at $\mathfrak l$ by $\beta d$, with
$\beta$ a representative of $b$ and $d=\mathrm{diag}(\varpi,\dots,\varpi,1,\dots,1)$. Fixing representatives gives, for each edge, the class of its
origin, a basis change $g$ in $\GL_k(\OO_{\mathfrak l})$ and a rational part.
\lean{New.Columns.HeckeEdges, New.Columns.ClassEdges, New.Columns.nonempty_heckeEdges, New.Columns.valuationRingAt, New.Columns.localGL, New.Columns.localGL_mem_localIntGL_iff, New.Columns.atPlace_embFin, New.Columns.latticeGL, New.Columns.latticeGL_apply, New.Columns.localGL_mem_localIntGL_iff_mem_range, New.Columns.localGL_latticeGL_mem_localIntGL, New.Columns.blockScaling, New.Columns.coe_blockScaling, New.Columns.coe_blockScaling_inv, New.Columns.blockScaling_mem_basicDoubleCoset, New.Columns.mem_parahoric_twoBlock_iff, New.Columns.conj_blockScaling_mem_localIntGL_iff, New.Columns.conj_mem_localIntGL_of_transposeGL_mem_parahoric, New.Columns.edgeStep, New.Columns.natCast_mem_of_valuation_eq, New.Columns.edgeStep_mem_basicDoubleCoset, New.Columns.edgeStep_inv_mul_mem_localIntGL_iff, New.Columns.exists_edgeStep_eq, New.Columns.atPlace_mem_localIntGL_of_isLevel, New.Columns.HeckeEdges.embFin_rationalPart, New.Columns.HeckeEdges.rationalPart_eq, New.Columns.HeckeEdges.localGL_rationalPart_mem_localIntGL}

\begin{proposition}[Hecke operators are edge operators]\label{prop:hecke-edges}
\begin{enumerate}[label=\textup{(\alph*)}]
\item An edge is determined by the class of its origin and by the parahoric coset of the transpose of its basis change.
\item $(T_{\mathfrak l,r}\varphi)(x)=\sum_b\rho(\text{rational part of }(x,b))\,\varphi(\text{origin of }(x,b))$.
\item At an $a$-place inducing $\mathfrak l$ or $\bar{\mathfrak l}$, a basis change acts on the Weyl module through the letter matrices and powers of $p$; the
Weyl module splits as the monomials of degree $a$ in the $k$ variables at these places tensored with a module on which the edges act integrally;
and the integral source forms are the families of integral vectors indexed by the classes.
\end{enumerate}
Hence, for a Frobenius cycle matching the places above $\mathfrak l$, $Y_{\mathfrak l}$ is an edge Hecke operator on the integral source forms, and the
bound of \cref{thm:elementary-divisors} holds for it.
\end{proposition}
\lean{New.Columns.HeckeEdges.eq_of_origin_eq_of_mem_parahoric, New.Columns.HeckeEdges.heckeSplit_apply_rep, New.Columns.smul_transpose_map_eq_letterMatrix, New.Columns.kroneckerPi_symPowMatrix_eq_letterRep, New.Columns.exists_schur_eq_symPowMatrix, New.Columns.exists_weylIndex_equiv, New.Columns.exists_schur_eq_map, New.Columns.weightRep_column_apply, New.Columns.sourceFormOfValues, New.Columns.sourceFormOfValues_apply_rep, New.Columns.range_sourceFormOfValues}

\begin{proof}
(a) Let two edges have origins of the same class and parahoric cosets of the transposes of their basis changes that agree. The quotient $\eta$ of their rational parts is a rational point that takes the representative of one terminus to that of the other modulo the level; so the termini are the same class, and $\eta$ fixes a coset of the level, hence $\eta=1$ by
freeness. Then $\beta d g^{-1}=\beta'dg'^{-1}$, and the cosets agree, because $d\,g^{-1}g'\,d^{-1}$ is integral at $\mathfrak l$ when $g^{\mathsf T}g'^{-\mathsf T}$ is parahoric (conjugation by $d$ divides one off-diagonal block by $\varpi$, multiplies the other by $\varpi$ and fixes the diagonal blocks).

(b) The Hecke operator is the operator of the indicator of the double coset $K\,\mathrm{diag}(\varpi1_r,1)K$ at $\mathfrak l$. By weak approximation above $p$, every coset in it is the coset of $g_{\mathfrak l}^{-1}\beta d$ for some $\beta\in\GL_k(\OO_{\mathfrak l})$, where $g$ is the representative of the class; two such elements give the same coset exactly when $\beta^{-1}\beta'$ is parahoric for
the blocks $r$, $k-r$. Hence the cosets are indexed by the parahoric cosets $b$, the value of $T_{\mathfrak l,r}\varphi$ at the representative of $x$ is the sum over $b$ of $\varphi$ at the origin of $(x,b)$, and writing the origin as the rational part times the representative of its class times an element of the level gives the formula.

(c) At a place $s$ of the cycle the embedding is $\iota_s$ for even $s$ and $\iota_s\circ\mathrm{conj}$ for odd $s$. For a rational part $\gamma$ with $\gamma^{-1}=g\,d^{-1}\beta$, applying $\iota_s\circ\mathrm{conj}$ to the entries of $\gamma$, transposing and multiplying by $p$ for even $s$ gives the letter matrix of $g$, times the diagonal matrix with $p$ at the deep variables, times the letter matrix of $\beta$.
At an $a$-place the weight is one row of length $a$, so the Weyl module there is the $a$-th symmetric power of the standard representation, on which these matrices act by their symmetric powers; and symmetric powers and tensor products are multiplicative. The Weyl module is the tensor product of these factors at the places of the cycle with a factor for the other
places, on which the Schur matrices of rational parts, integral at the conjugates of the primes induced by the $a$-places there, are invertible over the $p$-integral numbers (\cref{ss:B-schur}). Finally, evaluation at representatives of the classes that are integral above $p$ identifies the integral source forms with the families of integral vectors indexed by
the classes.

\emph{Conclusion.} At the representative of a class both $Y_{\mathfrak l}$ and the edge Hecke operator are sums over the edges into the class; in each coordinate, the term of an edge in $Y_{\mathfrak l}$ is $p^{A_{\mathfrak l}}$ times the matrix of the rational part on the Weyl module, and by (c) this is the term of the edge Hecke operator, the factor $p^{A_{\mathfrak l}}$ being the factors
$p$ of the even letters in the $a$-th symmetric powers. Hence the bound of \cref{thm:elementary-divisors} holds for $Y_{\mathfrak l}$.
\end{proof}

\subsection{The level prime}\label{ss:level-prime}
Let $\Sigma_N$ be the set of conjugates of the primes above $N$ induced by $\iota$; it contains one place of each conjugate pair above $N$, and
these are split of degree one (\cref{lem:chosen}). At $\Sigma_N$ let $\delta_j$ be $\mathrm{diag}(1,\dots,1,N)$ at the places dividing $\pi_N$ and $1$ at
the others, so that $\delta_j$ takes the standard lattice to $L_j$, the integral vectors whose last coordinate is divisible by $\pi_N$, and let
$\delta^\vee_j$ take it to the dual lattice. The representation of $\GL(\OO_{\Sigma_N})$ on forms on $X_j$ is right translation after conjugation
by $\delta_j$; with it, $\mathrm{Up}$ is the operator of \cref{ss:lift-laws}. Let $\mathcal A'$ be the module of forms $\varphi$ on $X_0$ such that
$\mathrm{Up}^{\varrho+1}\varphi$ is a source form integral for $L_0$ at $\Sigma_N$.
\lean{New.Data.nonInducedPlaces, New.Data.star_inducedPlace_mem_nonInducedPlaces, New.Data.natCast_mem_of_mem_nonInducedPlaces, New.Data.isSplitLevel_nonInducedPlaces, New.Data.diagPoint, New.Data.diagPointN, New.Data.dualPointN, New.Data.conjEmbedGL, New.Data.formRepAtN, New.Data.map_adeleExtension_diagPoint, New.Data.upIntegralForms, New.Data.conjEmbedGL_mem_supportedOn}

\begin{proposition}[Set-up at the level]\label{prop:setup-N}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The direct datum is nonzero at a matrix $T$ over $\OO_{\Sigma_N}$ exactly if $T$ is integral with last column $\equiv$ that of $1$ modulo each place;
for $k\in\U(X_j)(\Ad_{\mathrm f})$ the matrix $\delta_j^{-1}k\delta_j$ has this property exactly if $k$ is integral at $\Sigma_N$ and the last rows of $k$ and $k^{-1}$
satisfy the congruences of the level at the places dividing $\pi_N$ and their conjugates.
\item $\delta_j^{-1}\,\mathrm{level}_j\,\delta_j$ lies in the mirabolic group at $\Sigma_N$, and conversely a point supported above $N$ with this property lies in the
level; the mirabolic group read in a basis of $L_j$ lies in the level.
\item Ramified source forms are ramified vectors of this representation, and $\mathrm{Up}$ preserves the source forms.
\end{enumerate}
\end{proposition}
\lean{New.Data.directDatum_ne_zero_iff, New.Data.directDatum_conj_ne_zero_iff, New.Data.atPlaces_conj_mem_mirabolic, New.Data.mem_levelX_of_mem_mirabolic, New.Data.conjEmbedGL_mem_levelX, New.Data.mem_ramified_of_mem_ramifiedSourceForms, New.Data.upOperator_mem_sourceForm}

\begin{proof}
(a) A function of matrices modulo $N$ read on integral matrices: the direct datum is the indicator of the integral $T$ whose last column is that of $1$ modulo each place of $\Sigma_N$. Conjugation by $\delta_j$ multiplies the last column by $t$ and divides the last row by $t$, where $t=N$ at the places dividing $\pi_N$ and $t=1$ at the others. At a place $w$ of
$\Sigma_N$ dividing $\pi_N$, $\delta_j^{-1}k\delta_j$ is integral with last column $\equiv e$ exactly if $k$ is integral there and its last row is that of $1$ modulo $w$ (the corner entry is covered by the congruence on the last column); at a place $w$ of $\Sigma_N$ whose conjugate divides $\pi_N$, $\delta_j=1$ there, and the condition on the last column of $k$ at $w$ is the
condition on the last row of $k^{-1}$ at $\bar w$, because the last row of $k^{-1}$ at $\bar w$ is the conjugate of the last column of $k$ at $w$ for a unitary $k$.

(b) An element of the level of $X_j$ is integral and has last row $\equiv(0,\dots,0,1)$ modulo $\pi_N$, and so does its inverse; by (a), $\delta_j^{-1}k\delta_j$ lies in the mirabolic group at $\Sigma_N$, the integral invertible matrices with last column $\equiv e$ modulo $N$. Conversely, a point supported above $N$ whose conjugate by $\delta_j$ is mirabolic at $\Sigma_N$
satisfies the congruences of the level by (a), and it is integral and $1$ at the other places, so it lies in the level; this applies in particular to the mirabolic group read in a basis of $L_j$.

(c) Let $\varphi$ be a ramified source form. At each $w\mid\pi_N$ its mean over the powers of $z_w$ vanishes, so $\varphi=\psi-z_w\psi$ with $\psi$ a combination of the translates of $\varphi$ by powers of $z_w$. One of each pair $w$, $\bar w$ above $N$ divides $\pi_N$, and $z_w$ is an integral unit scalar at that place, $1$ at the others; a scalar is unchanged by the
passage to a basis of $L_0$. Hence $\varphi$ is a ramified vector for the representation at $\Sigma_N$. For $\mathrm{Up}$, write an element $k$ of the level of $X_0$ as its part above $N$, with matrix $a$ in a basis of $L_0$, times a part $k'$ away from $N$; both lie in the level by (b). $\mathrm{Up}$ commutes with $k'$, which fixes $\varphi$, and it preserves the vectors fixed
by the mirabolic group (\cref{thm:lift-laws}(a)), to which $a$ belongs. Hence $\mathrm{Up}\,\varphi$ is again fixed by the level.
\end{proof}

\begin{theorem}[The level prime]\label{thm:level-prime}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is $e\le mfb\dim\mathcal S$ such that $\mathcal S^{\rm int}\cap\mathcal A'$ has colength dividing $N^e$ in $\mathcal S^{\rm int}$.
\item For every chain datum $\Psi$ of a twist $\vartheta$ and every ramified $\varphi\in\mathcal A'$, $B_{\vartheta,\Psi}\varphi$ has gauge at most $N^{2mfb}$ at $N$.
\end{enumerate}
\end{theorem}
\lean{New.Data.exists_colengthDvd_upIntegralForms_pow, New.Data.gaugeLe_compositeLift_at_N, New.colengthDvd_span_pow_monomials, New.mul_sum_monomials_apply, New.Data.sumDegreeOf, New.Data.sumDegreeOf_eq, New.Data.mul_sumDegreeOf_le, New.Data.integralFormsAt_one_le, New.Data.exists_mul_dualPointN_mem_integralAbove, New.Data.colengthDvd_integralFormsAt_diagPointN, New.Data.upOperator_mem_integralFormsAt, New.Data.colengthDvd_comap_upOperator_pow, New.Data.norm_detCharAt_diagN_le, New.Data.exists_mem_inducedPlace_one_le_norm, New.Data.projOn_translateDatum_mem_standardData, New.Data.schrodingerOpAt_directDatum_mem_raises, New.Data.liftCharAtN, New.Data.lift_schrodingerOpAt_comp, New.Data.schrodingerOpAtN, New.Data.liftAtN, New.Data.liftAtN_apply, New.Data.upCommutationFactor, New.Data.liftLaw_liftAtN, New.Data.gluedFactor, New.Data.norm_gluedFactor_le, New.Data.liftInPairs_gluedDoubleLiftDatum, New.Data.doubleLiftChain_gluedDoubleLiftDatum_eq_smul_chain, New.Data.omega_schrodingerOpAtN_directDatum, New.Data.schrodingerOpAtN_directDatum_mem_raises}

\begin{proof}
(a) \emph{Three modules.} Let $\mathcal A_\iota$, $\mathcal A^L$, $\mathcal A^\vee$ be the source forms with values integral for the standard lattice, for $L_0$ and for $L_0^\vee$ at $\Sigma_N$. Then $\mathcal A_\iota\subseteq\mathcal A^\vee$, because $(\delta_0^\vee)^{-1}$ acts at each place by an integral matrix and the weight is polynomial; and
$\mathrm{Up}$, which preserves the source forms (\cref{prop:setup-N}(c)), a sum of right translates with roots of unity as coefficients, maps $\mathcal A^L$ into $\mathcal A^\vee$, because each translate moves $\delta_0$ to $\delta_0^\vee$ up to an element integral above $N$.

\emph{Colength of $\mathcal A^L$ in $\mathcal A^\vee$.} Every class has a representative $\gamma c$ with $\gamma c\delta_0^\vee$ integral above $N$ and $\gamma c\delta_0$ equal to $\mathrm{diag}(1,\dots,1,N)$ at $\Sigma_N$ times an element integral above $N$. Evaluate at such representatives: a form of $\mathcal A^\vee$ lies in $\mathcal A^L$ exactly if each coordinate of each
value is divisible by $N$ to its degree in the last variable, because $\mathrm{diag}(1,\dots,1,N)^{-1}$ acts on a basis vector by $N$ to minus that degree. The diagonal matrix of these powers of $N$ shows that $\mathcal A^L$ has colength dividing $N^l$ in $\mathcal A^\vee$, with $l$ the degree in the last variable summed over the pairs of a class and a basis
vector of the values.

\emph{Iteration.} By induction on $i$, the preimage of $\mathcal A^L$ under $\mathrm{Up}^i$ has colength dividing $N^{l(i+1)}$ in $\mathcal A_\iota$: the colength $l$ is paid once for the passage from $\mathcal A_\iota\subseteq\mathcal A^\vee$ to $\mathcal A^L$, and once for each factor $\mathrm{Up}$, since the preimage of $\mathcal A^L$ under $\mathrm{Up}^i$ lies in that of
$\mathcal A^\vee$ under $\mathrm{Up}^{i+1}$, in which the preimage of $\mathcal A^L$ under $\mathrm{Up}^{i+1}$ has colength dividing $N^l$. With $i=\varrho+1$ this is the colength of $\mathcal S^{\rm int}\cap\mathcal A'$.

\emph{The degree.} The summed degree is the same for all $k$ variables of $X_0$: up to the class number it is the exponent of $2$ in the determinant of the action of $\mathrm{diag}(1,\dots,2,\dots,1)$, and a transposition moves the entry $2$ from one variable to another. At each place a basis vector has total degree at most $a$, so $kl\le\dim\mathcal S\cdot fa$
(in the model case, the mean degree in one of $k$ variables of the monomials of degree $a$ is $a/k$). Hence $l(\varrho+2)\le fa(m/2+1)\dim\mathcal S/k\le mfb\dim\mathcal S$, because $a=xb$ and $(m/2+1)x\le km$.

(b) \emph{All lifts become direct.} Ramified source forms are ramified vectors at $\Sigma_N$ (\cref{prop:setup-N}(c)). By the lift laws at $\Sigma_N$ (\cref{thm:lift-laws}), for each lift the direct datum, in bases of $L_j$ and $L_{j+1}$, obeys the two rules, with factor $\gamma_j$ the ratio of the values of the character of the lift at $\mathrm{diag}(1,\dots,1,N)$ on $X_j$ and on $X_{j+1}$; the characters are unramified above $N$, hence trivial on
integral matrices. Moving the two matrices $\mathrm{diag}(1,\dots,1,N)$ out of the glued datum of the double lift $i$ costs one character value each, and the points $\delta_{2i+1}$ cancel between the two lifts; each of the $f$ places of $\Sigma_N$ contributes one value, of $N$-adic absolute value at most $N^{2b}$, because the lift weights are at most $2b$. By
\cref{thm:lift-laws}(e), the chain of glued double lifts of a ramified source form $\varphi$ is therefore $c$ times the chain of the $m$ direct lifts of $\mathrm{Up}^{\varrho+1}\varphi$. Only these character values can have negative valuation: the factors $\gamma_j$ have $N$-adic absolute value at most $1$, as the value of the character at $\mathrm{diag}(1,\dots,1,N)$ decreases with the rank, and the numbers of primitive vectors are integers. Hence $\abs{\iota c}\le(N^{2fb})^{m/2}=N^{mfb}$.

\emph{Each direct lift loses at most $fb$.} The direct datum on a translate of the integral vacuum, in bases of $L_j$, $L_{j+1}$, is the translate by $(\delta_j,\delta_{j+1})$ of the direct datum in the standard bases, so it suffices to bound the latter from the base point $1$ to $1$. By Fourier expansion modulo $N$, $N^{2fn_{j+1}n_j}$ times this datum is an integral combination
of translates of the integral vacuum whose poles above $N$ are simple and lie at the induced places. There is an integer $\delta$ of $K$ in all the induced primes above $N$ with $\abs{\iota(\bar\delta d)}\ge1$: the induced primes lie above one prime of $K$, whose residue field has $N$ elements, so the generator of the integers of $K$ is congruent there to an integer $c$; take for $\delta$ the generator minus $c$, which is not divisible by the conjugate prime, while $N\nmid d$. These poles are then cleared by $\delta$, so the multiple is a standard datum of level $\delta$, which by \cref{thm:one-lift-gauge}(c) loses at most a power of $\abs{\iota(\bar\delta d)}^{-1}\le1$. The exponent $2fn_{j+1}n_j$ is at most $2fn_m^2\le fb$.

\emph{Conclusion.} The form $\mathrm{Up}^{\varrho+1}\varphi$ has gauge at most $1$ at $\delta_0$, so by \cref{prop:chain-gauge}(b) the chain of the $m$ direct lifts has gauge at most $N^{mfb}$ at $\delta_m$, and with $c$ the composite lift has gauge at most $N^{2mfb}$ at $\delta_m$. A bound at $\delta_m$ gives the same bound for the restriction at $1$, because the change of
lattice at the last coordinate cancels the normalising factor $\prod_\tau\Phi_\tau(\bar\pi_N)^{-n_\tau}$ of the restriction.
\end{proof}

\subsection{The divisibility theorem}\label{ss:divisibility-theorem}

\begin{theorem}[Divisibility of the composite lift]\label{thm:divisibility}
There are numbers $\epsilon_p\ge0$, zero for $p\ne N$ that split in $K$ or satisfy $p\ge x_1$, with $\sum_{p\in U}\epsilon_p\log p\le\errunit$ for every
finite $U$, such that for every prime $p$ and embedding $\iota\colon\C\to\C_p$ the integral ramified source forms have an $\OO_\iota$-submodule $S_p$ of
colength dividing $p^l$, $l\le\epsilon_p\dim\mathcal S$, on which every composite lift $B_{\vartheta,\Psi}$, for a twist $\vartheta$ with $p\nmid\Nm Q(\vartheta)$
and a chain datum $\Psi$, has valuation at least $g_p-\epsilon_p$.
\end{theorem}
\lean{New.Data.exists_err_gaugeLe_compositeLift, New.Data.exists_colengthDvd_gaugeLe_compositeLift, New.Data.divisibilityError, New.Data.divisibilityError_nonneg, New.Data.divisibilityError_eq_zero, New.Data.sum_divisibilityError_mul_log_le, New.Data.exists_colengthDvd_gaugeLe_divisibilityError}

\begin{proof}
Take $\epsilon_p$ the allowed loss; it is nonnegative, zero for $p\ne N$ that split or satisfy $p\ge x_1$, and \cref{prop:gains}(c) bounds the sums. Four cases exhaust the primes.

\emph{$p\ne N$, split or $p\ge x_1$.} Then $p\ne d$, because $d<x_1$ and $\chi_K(d)=0$, and $g_p=0$ by \cref{prop:gains}(a). Take $S_p=\mathcal S^{\rm int}$. By \cref{prop:expand-gluing}(b), $B_{\vartheta,\Psi}=R_{\vartheta,\Psi'}$ for a weak chain datum $\Psi'$, and \cref{prop:nonexceptional}(a) shows that it maps integral forms to integral forms.

\emph{$p<x_1$ non-split, not exceptional.} Take $S_p=\mathcal S^{\rm int}$. By \cref{prop:nonexceptional}(b) for $\Psi'$, the valuation is at least $g_p-\lambda_p-m\,\mathrm{col}_p(\emptyset)$, and $m\,\mathrm{col}_p(\emptyset)\le\lambda_p$ by \cref{prop:gains}(d); so it is at least $g_p-2\lambda_p=g_p-\epsilon_p$.

\emph{$p<x_1$ exceptional.} A full mark $\Lambda$ exists (\cref{lem:exceptional-orbits}(b)). Take $S_p=Y_\Lambda^m\mathcal S^{\rm int}+p^{j_p}\mathcal S^{\rm int}$; its colength divides $p^l$ with $l\le\lambda_p\dim\mathcal S\le\epsilon_p\dim\mathcal S$ (\cref{thm:marked-colength}), and the valuation on it is at least $g_p-2\lambda_p$
(\cref{thm:marked-valuation}(c)).

\emph{$p=N$.} Since $x_1\le N$, $g_N=0$. Take $S_N=\mathcal S^{\rm int}\cap\mathcal A'$, of colength dividing $N^e$ with $e\le mfb\dim\mathcal S\le\epsilon_N\dim\mathcal S$; by \cref{thm:level-prime}(b) the valuation on its ramified members is at least $-2mfb=g_N-\epsilon_N$.

Finally intersect each $S_p$ with the ramified forms; the intersection has colength in the integral ramified forms at most that of $S_p$ in the integral forms.
\end{proof}

\section{Size of the composite lift and the proof of Theorem~A}\label{sec:size}

This section bounds the archimedean size of the composite lift for the trivial twist (\cref{thm:composite-size}), shows that
short forms span the ramified source forms (\cref{prop:short-span}), and combines both with the seesaw identity
(\cref{thm:seesaw}) and the divisibility theorem (\cref{thm:divisibility}) to prove Theorem~\ref{thm:A}. In the size bound
the archimedean sizes of the jets and the gains appear with the same prime sums, which cancel in the exponent; and the
restriction to $Y_m$ saves $a\log N$ at each $a$-place, which pays for the excess of the $m$ lifts over the main amount.

For a form $\varphi$ on a definite group and $\sigma\in\operatorname{Aut}\C$, $\norm\varphi_\sigma^2$ is the sum over the classes $c$ of the squared Gram norms of
$\sigma(\varphi(g_c))$, divided by the orders of the stabilisers; at a free level the stabilisers are trivial.
\lean{New.LevelPlaces.LevelForm.normSqAt, New.LevelPlaces.LevelForm.integralForms, New.weylNormSq, New.weylGram}

\subsection{Short forms}\label{ss:short-forms}
A form $\varphi$ is \emph{$B$-short} if each value $\varphi(g)$ is integral for Weyl's lattice at $g$ at every $p$-adic embedding, and every conjugate
of $\varphi(g)$ under $\operatorname{Aut}\C$ has squared norm at most $B$.
\lean{New.IsShort, New.IsShort.sub_translate, New.Data.isShort_ramifyingOp}

\begin{proposition}[Short forms span]\label{prop:short-span}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $K$ be a free level, $N\ne0$ an integer in the different of $E$, and $M\ge nf+\#\{\text{boxes in columns of height}<n\}$. If
$B\ge(6N(fn)^2)^{6M}$, the forms of level $K$ are spanned by the $B$-short ones.
\item The class number of the standard lattice in rank $n$ is at most $(1+2c^3)^{4fn^2}$, $c=6N(fn)^2$; at a level containing the
principal level of $G$ in rank at most $2n_m$ there are at most $\exp(x^{29}(1+\log G))$ classes, and at most $\exp(x^{30})$ at a level
containing that of $\pi_M\pi_N$ in rank at most $n_m$.
\item The ramified source forms are the image of $\prod_{w\mid\pi_N}(1-z_w)$; they have dimension at least $(1-f/(N-1))\dim\mathcal S\ge(1-b^{-8})\dim\mathcal S$,
and are spanned by the $e^{\errunit}$-short ones.
\end{enumerate}
\end{proposition}
\lean{New.span_isShort_eq_top, New.isShort_deltaForm, New.norm_weylEval_le_one_of_integral, New.weylRep_mul_weylRep_zero, New.norm_weylRep_mulVec_det_smul_weylEval_le_one, New.weylNormSq_det_smul_weylRep_mulVec_weylEval_le, New.Space.card_stdClasses_le, New.Space.stdClasses_eq_of_gram_eq, New.Space.norm_map_mul_apply_le, New.Space.norm_gram_apply_le_cube, New.Space.isIntegral_conjTranspose_mul_apply, New.Data.card_stdClasses_le_exp_mul_log, New.Data.card_stdClasses_le_exp, New.Data.ramifiedSourceForms_eq_range, New.Data.ramifyingOp, New.Data.ramifyingOp_empty, New.Data.ramifyingOp_cons, New.Data.finrank_ker_ramifyingOp_le, New.finrank_ker_mul_le, New.Data.finrank_ker_one_sub_scalingGenerator_le, New.Data.le_finrank_ramifiedSourceForms, New.Data.f_div_N_sub_one_le, New.Data.span_isShort_eq_top, New.Data.span_isShort_ramifiedSourceForms_eq_top, New.algFormCentralRep, New.coe_algFormCentralRep_apply, New.sum_pow_apply_eq_zero_iff_exists_eq_sub, New.iInf_ker_sum_pow_eq_range, New.relIndex_mul_finrank_levelSpace, New.span_setOf_mem_eq_top_of_eq_range, New.Data.centralRep, New.Data.coe_centralRep_apply, New.Data.algFormCentralRep_scalingGenerator_pow, New.Data.centralRep_scalingGenerator_pow_eq_one, New.Data.sum_scalingGenerator_pow_eq_zero_iff_exists_eq_sub, New.Data.exists_eq_sub_scalingGenerator, New.Data.N_sub_one_le_relIndex_levelX, New.Data.coe_mem_levelSpace_sup_zpowers, New.Data.cast_N_sub_one_ne_zero, New.Data.sum_height_mul_columnCount_le, New.Data.exists_isScalingAt_valuation_pow_iff, New.Data.isScalingAt_scalingGenerator, New.Data.valuation_scalingGenerator_pow_sub_one_lt_one_iff, New.Data.scalarFin_mem_maxCompactAt_of_isScalingAt, New.Data.scalarFin_scalingGenerator_mem_maxCompactAt, New.Data.scalarFin_scalingGenerator_mem_chosenLevel, New.Data.scalarFin_scalingGenerator_pow_mem_levelX_iff, New.Data.not_isChosen_of_N_mem, New.Data.mem_levelX, New.Data.inf_supportedOn_le_chosenLevel}

\begin{proof}
(a) \emph{Delta forms.} At a free level $K$ a form is the sum of its \emph{delta forms}, one for each class $c$: the delta form at a representative $x$ made from a vector $v$ is supported on $\Gamma xK$, and its value at $y$ is $\gamma^{-1}v$ for the unique rational $\gamma$ with $x^{-1}\gamma y\in K$. If the coordinates of $x^{-1}\iota(v)$ have absolute value at most $1$ for every
$p$-adic embedding $\iota$ and every conjugate of $v$ has squared norm at most $B$, the delta form is $B$-short, because its values are the moved vectors $\gamma^{-1}v$ and the gauge and the norms are invariant under rational points. Hence it suffices to find, for each class $c$, a spanning set of vectors with these two properties.

\emph{Short bases.} A lattice of rank $n$ over $\OO_E$ with a unimodular hermitian form has a \emph{short basis}: a basis $Y$ such that the entries of all conjugates of $Y$ are at most $C=6N(fn)^2$, by Minkowski's theorem and the integrality of the Gram matrix ($N$ in the different makes the dual lattice contain $N^{-1}$ times the lattice).
Let $Y_c$ be a short basis of the lattice of $c$, so that $c^{-1}Y_c$ is integral, and similarly short bases for the powers of $c$ that absorb the determinant part of the weight.

\emph{The vectors.} Let $A$ be the action of $Y_c$ in the weight, times the determinants of these short bases, and consider $A\,\mathrm{ev}(y)$ for arrays $y$ of roots of unity, $\mathrm{ev}(y)$ being the evaluation vector (\cref{ss:B-schur}). They are integral at every embedding: $c^{-1}$ moves the vector to the action of the integral matrix $c^{-1}Y_c$ applied to the values at $y$ of the products
of minors, which are polynomials with integral coefficients, times determinants of integral matrices; and the entries of $y$ have absolute value $1$ in every normed field. They are $B$-short: with $R=C$, the Schur matrix of a family $z$ multiplies squared norms by at most $\prod\rho^{\lambda}$ with $\sum\rho$ at most the sum of the squared entries, each at most $(nR)^2$, the exponents
adding up to the number of boxes; and $\abs{\det Y}\le(n^2R)^n\le(R^3)^n$; so the squared norm is at most $R^{6M}\le B$. Evaluation vectors at roots of unity span the Weyl module and $A$ is invertible, so these vectors span.

(b) \emph{The class number.} To a class $g$ attach a short basis $Y$ of its lattice, its Gram matrix $G=Y^{\mathsf H}Y$, and a rational matrix $X$ congruent to $(g^{-1}Y)^{-1}$ modulo $\hat\OO$ with entries at most $(2f)^2N$. Both $G$ and $GX$ have integral entries, because $Y^{\mathsf H}Z=(gY)^{\mathsf H}(gZ)$ for unitary $g$; their conjugates are at most
$C^3$. The pair $(G,GX)$ determines the class: if two classes give the same pair, then $\gamma=YY'^{-1}$ is a rational isometry, since the Gram matrices agree, and $g=\gamma g'k$ with $k=A'A^{-1}$, $A=g^{-1}Y$, $A'=g'^{-1}Y'$, which is integral as the sum of the integral matrices $A'A^{-1}-A'X$ and $A'X'$. The number of algebraic integers of
$E$ with all conjugates at most $C^3$ is at most $(1+2C^3)^{2f}$, and there are $2n^2$ entries; this gives $(1+2C^3)^{4fn^2}$. A level containing a principal level of $G$ has index at most $\#\GL_n(\OO/G)\le G^{2fn^2}$ in the integral points, and every class of the integral points splits into at most that many classes; with \cref{prop:sizes} this gives
the two bounds.

(c) \emph{Ramified forms as an image.} The scaling $z_w$ acts on source forms with $z_w^{N-1}=1$: its component at $w$ reduces to a generator of the units of the residue field, which has $N$ elements, and its power $z_w^i$ lies in the level exactly when $N-1\mid i$. For an operator $T$ with $T^r=1$, the translates $T^i\varphi$, $0\le i<r$, have sum $0$ exactly when $\varphi=\psi-T\psi$: the operator
$r-\sum_iT^i$ is $r$ on such $\varphi$, and $1-T$ divides it. Computing in the commutative group algebra of the $z_w$, the intersection of the kernels of the sums $\sum_iz_w^i$ is the image of $\prod_w(1-z_w)$.

\emph{Dimension.} The kernel of $1-z_w$ consists of the forms fixed by the level $K$ generated by the level of $X_0$ and $z_w$; both levels are free, so the dimensions are in the ratio $[K:\mathrm{level}]$, which is at least $N-1$ since some power $z_w^i$ with $0<i\le[K:\mathrm{level}]$ lies in the level. Hence this kernel has dimension at most $\dim\mathcal S/(N-1)$, and the kernel of a product of
endomorphisms has dimension at most the sum of the dimensions of the kernels; with the $f$ primes $w\mid\pi_N$ this gives $(1-f/(N-1))\dim\mathcal S$, and $f/(N-1)\le b^{-8}$ since $f\le b$ and $N\ge b^9+1$.

\emph{Short forms.} Apply (a) to the free level of $X_0$ (\cref{prop:free-levels}), of rank $k$, with the integer $q_1d$ of the different, and $B=e^{\errunit}/4^f$; the condition $B\ge C^{6M}$ holds by \cref{prop:sizes}. If $\varphi$ is $B$-short and $k$ is integral, then $\varphi$ minus its right translate by $k$ is $4B$-short, as
$\abs{u-v}^2\le2\abs u^2+2\abs v^2$ and integrality is preserved; so $\prod_w(1-z_w)$, a product of $f$ such factors, takes $B$-short forms to $e^{\errunit}$-short forms. As the short forms span $\mathcal S$, their images span the image of the product, which is the space of ramified forms.
\end{proof}

\subsection{Archimedean size}\label{ss:archimedean-size}
For $j<m$ and a place $\tau$, row $i$ of the diagram of lift $j+1$ has \emph{main length} $c_\tau(1)$ for $i=0$, $\kappa(\tau)$ for $0<i<k$ and $0$
otherwise, and \emph{slack} $b+\lfloor a/\lfloor x_1\rfloor\rfloor+r^{16}$ for $i=0$ and $r^{16}$ otherwise. Put
$\mathrm{rs}_j=\sum_\tau\sum_{i<n_j}\sinf(\ell_{\tau,i})$ over the row lengths $\ell_{\tau,i}$ of the diagram of lift $j+1$, and
$\mathrm{cs}=m\bigl(\#\Phia\,\sinf(a)+k\sum_\tau\sinf(\kappa(\tau))\bigr)$.
\lean{New.Data.rowMainLength, New.Data.rowSlack, New.Data.rowSizeSum, New.Data.chainSize, New.Data.diagramWeight_le_rowMainLength_add_rowSlack, New.Data.rowMainLength_add_rowSlack_le, New.Data.jetSize_zero, New.Data.sum_range_jetSize_add_eq, New.Data.jetSize_le_add, New.Data.norm_map_star_piMBar_sq}

\begin{lemma}[One kernel]\label{lem:one-kernel-size}
For $j<m$, a translation $t$, finite points $g$, $g'$ and $\sigma\in\operatorname{Aut}\C$, the jet matrix of $\omega(g,g')\varrho(t_j)\mathrm{vac}_j$ for the
trivial twist multiplies the norm of the $\sigma$-conjugate of a vector by at most $\exp(x^{50}+\mathrm{rs}_j/2)$; and
$\sum_{j<m}\mathrm{rs}_j\le\mathrm{cs}+\errunit/2$.
\end{lemma}
\lean{New.Data.sqrt_weylNormSq_jetMap_le, New.Data.sum_rowSizeSum_le}

\begin{proof}
\emph{One kernel.} Apply \cref{thm:jet-size} to the translated vacuum, a vacuum combination of size $1$, with the scale $\pi_M\mathsf a$ and the growth rate $L=a+1$. The conjugate of $\bar\pi_M$ that scales the jets has squared absolute value $M$, so $\abs{\sigma c}^2/\Omega=M/\Omega$, and the term $w$ of the growth condition is
\[
  w=\tfrac12\sum\bigl(\ell/L+\log\ell!+\ell\log(M/\Omega)\bigr)=\tfrac12\mathrm{rs}_j+\tfrac12\sum\ell/L ,
\]
the sum over the row lengths $\ell$ of the first $n_j$ rows at all places. Every row has length at most $2a$, because both its main length and its slack are at most $a$, so $\sum\ell/L\le2fn_j$. The remaining factors, $\exp(C_0(q_1n_jn_{j+1}+1)^2)$ and $(2L+2)^{fn_jn_{j+1}}$, are at most $e^{x^{50}}$ by \cref{prop:sizes}, which gives the first claim.

\emph{The sum.} Each row length is at most its main length plus its slack, and for a slack $e$,
\[
  \sinf(\ell+e)\le\sinf(\ell)+e\bigl(\log(\ell+e+1)+\log(M/\Omega)\bigr)\le\sinf(\ell)+25e\log b ,
\]
since $\ell+e\le2a$ and $\log(2a+1)+\log(M/\Omega)\le25\log b$ (\cref{prop:sizes}). The main lengths give, at each place, $\sinf(c_\tau(1))$ for the first row and $\sinf(\kappa(\tau))$ for each of the next $k-1$ rows, and $\sinf(0)=0$ for the others; as $\sinf\ge0$ one may count $k$ rows of main length $\kappa(\tau)$. Here $c_\tau(1)=a$ at the $a$-places and $0$
elsewhere, so the main lengths of the $m$ lifts add up to at most $\mathrm{cs}$. The slacks add up, per lift and place, to $b+\lfloor a/\lfloor x_1\rfloor\rfloor+n_jr^{16}$, which is $O(b)$; with the factor $25\log b$, over the $mf$ pairs of a lift and a place, and with $mb\le a$, the total is at most $\errunit/2$.
\end{proof}

\begin{proposition}[The level pays for the excess]\label{prop:level-pays}
With $s_{\rm main}$ the main prime sum of \cref{sec:main}, the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sinf(a)-s_{\rm main}\le a\bigl(\frac1f\sum_\tau\log\kappa(\tau)+\log\frac{M\,\mathrm{rd}_E}{2\pi}\bigr)+1+\frac12\log a$, and
$m(\sinf(a)-s_{\rm main})-a\log N\le32a\log b$.
\item $\hmain-m\,\rem+2\sum_pg_p\log p=m\#\Phia\,s_{\rm main}+mk\sum_\tau\sinf(\kappa(\tau))$, the sum over the small non-split primes.
\item $\mathrm{cs}-\#\Phia\,a\log N\le\hmain-m\,\rem+2\sum_pg_p\log p+32fa\log b$.
\end{enumerate}
\end{proposition}
\lean{New.Data.jetSize_sub_mainPrimeSum_le, New.Data.mul_jetSize_sub_mainPrimeSum_sub_le, New.Data.card_aPlaces_mul_excess_le, New.Data.mainAmount_sub_add_two_mul_sum_gain, New.Data.chainSize_sub_le, New.Data.two_mul_sum_gain_mul_log}

\begin{proof}
(a) By Stirling's formula, $\log a!\le a\log a-a+1+\frac12\log a$, the logarithm of the Stirling sequence being decreasing. By \eqref{eq:Omega} and \cref{sec:data}, $\log\Omega=-1-c_1+\log(2\pi/\mathrm{rd}_E)$ with $c_1=\re G_1(1)=\re\frac{L'}{L}(1,\chi_K)-\gamma-1$, so
$\log(M/\Omega)=\log M+\log\mathrm{rd}_E-\log2\pi+1+c_1$. With $s_{\rm main}=a(\log(a/\bar\kappa)+c_1)$ and $\log\bar\kappa=\frac1f\sum_\tau\log\kappa(\tau)$,
\[
  \sinf(a)-s_{\rm main}\le a\log a-a+1+\tfrac12\log a+a\Bigl(\log\frac{M\,\mathrm{rd}_E}{2\pi}+1+c_1\Bigr)-a\log a+a\log\bar\kappa-ac_1 ,
\]
in which $a\log a$ and $c_1$ cancel; this is the first inequality. The second is the choice of the level: $N\ge N_-=\bar\kappa^m(M\mathrm{rd}_E/2\pi)^{m-1}b^{-15/2}$ (\cref{def:data}), so $a\log N\ge am\log\bar\kappa+a(m-1)\log(M\mathrm{rd}_E/2\pi)-\frac{15}2a\log b$, and the terms $ma(\log\bar\kappa+\log(M\mathrm{rd}_E/2\pi))$ cancel; what remains is at most
$a\log(M\mathrm{rd}_E/2\pi)+\frac{15}2a\log b+m(1+\frac12\log a)\le32a\log b$ by \cref{prop:sizes}.

(b) The gain is zero at split primes, so the sum in \cref{prop:gains}(b) may run over all primes below $x_1$, and each prime sum is the sum of its local terms over the same primes. Substitute the definitions $\hmain=mk\sum_\tau(\sinf(\kappa(\tau))-\sfin(\kappa(\tau),\tau))$ and $\rem=\sum_{\tau\in\Phia}(\sfin(a,\tau)-s_{\rm main})$:
\begin{align*}
  &\hmain-m\,\rem+m\sum_{\tau\in\Phia}\sfin(a,\tau)+mk\sum_\tau\sfin(\kappa(\tau),\tau)\\
  &\qquad=mk\sum_\tau\sinf(\kappa(\tau))+m\#\Phia\,s_{\rm main},
\end{align*}
and the left side is $\hmain-m\,\rem+2\sum_pg_p\log p$.

(c) Multiplying (a) by $\#\Phia\le f$ gives $\#\Phia(m(\sinf(a)-s_{\rm main})-a\log N)\le32fa\log b$. Adding $m\#\Phia\,s_{\rm main}+mk\sum_\tau\sinf(\kappa(\tau))$ to both sides and using (b) gives $\mathrm{cs}-\#\Phia\,a\log N\le\hmain-m\,\rem+2\sum_pg_p\log p+32fa\log b$.
\end{proof}

\begin{theorem}[Size of the composite lift]\label{thm:composite-size}
Let $\Psi$ be a chain datum for the trivial twist and $\sigma\in\operatorname{Aut}\C$. If the values of $\sigma\varphi$ have squared norm at most $e^B$, then those of the
$\sigma$-conjugate of $B_{1,\Psi}\varphi$ have squared norm at most $\exp(B+\beta)$, with
\[
  \beta=\hmain-m\,\rem+2\sum_{p\ \text{small non-split}}g_p\log p+\errunit .
\]
The same holds for $R_{1,\Psi'}$ for every weak chain datum $\Psi'$.
\end{theorem}
\lean{New.Data.weylNormSq_compositeLift_le, New.Data.weylNormSq_restrictedChain_le}

\begin{proof}
By \cref{prop:expand-gluing}(b), $B_{1,\Psi}=R_{1,\Psi'}$ for a weak chain datum $\Psi'$, so it suffices to treat $R_{1,\Psi'}$. By \cref{prop:chain-gauge}(a) a value of the chain at $\mathrm{diag}(h,1)$ is a sum, over tuples of classes and over $t$, of $\Psi'(t)$ times products of $m$ kernels applied to values of $\varphi$. By \cref{lem:one-kernel-size} each product multiplies the norm of
the conjugates by at most $\exp(mx^{50}+\frac12\sum_j\mathrm{rs}_j)$, and by its second part $\frac12\sum_j\mathrm{rs}_j\le\frac12\mathrm{cs}+\frac14\errunit$. The levels of the stages contain the principal level of $\pi_M\pi_N$, so there are at most $\exp(x^{30})$ classes at each stage and $\exp(mx^{30})$ tuples of classes (\cref{prop:short-span}(b)); and
$\sum_t\abs{\sigma\Psi'(t)}\le\exp(x^{60})$, by the size condition of a weak chain datum for the trivial twist. Hence the norm of a value of the conjugate chain is at most $e^{B/2}\exp(mx^{50}+mx^{30}+x^{60}+\frac12\mathrm{cs}+\frac14\errunit)$. Squaring, and restricting to $Y_m$ by \cref{prop:chain-gauge}(c), the squared norm is multiplied by at most
\[
  \exp\Bigl(2mx^{50}+2mx^{30}+2x^{60}+x^{70}+\mathrm{cs}+\tfrac12\errunit-\textstyle\sum_\tau n_\tau\log N\Bigr).
\]
The branching exponent $\sum_\tau n_\tau$ is $\#\Phia\,a$, since the restriction removes the long row at each $a$-place (\cref{prop:weight-Y}(c)). By \cref{prop:level-pays}(c),
\[
  \mathrm{cs}-\#\Phia\,a\log N\le\hmain-m\,\rem+2\sum_pg_p\log p+32fa\log b ,
\]
and $2mx^{50}+2mx^{30}+2x^{60}+x^{70}+32fa\log b\le\frac12\errunit$ by \cref{prop:sizes}; so the exponent is at most $\beta$.
\end{proof}

\subsection{The good projection}\label{ss:good-projection}
For a form $z$ of principal level on $Y_0$ and $s\in\bar G$, the \emph{good part} of $sz$ is $\#\bar G\,e_0sz$, a target form.

\begin{proposition}\label{prop:good-projection}
Let $z$ be a form of principal level on $Y_0$, $s\in\bar G$ and $\vartheta$ a tame character.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $g$, with $\ell(ts)$ the lift of $\mathrm{diag}(ts,1)$ of \cref{prop:lower-chain}(c),
\[
  \iota_\vartheta(\#\bar G\,e_0sz)(g)=\sum_{t\in\bar G}\#\bar G\,e_0(t)\,\iota_\vartheta(z)\bigl(g\,\ell(ts)\bigr).
\]
\item If $c\,\iota_\vartheta z$ is integral at an embedding, so is $c\,\iota_\vartheta(\#\bar G\,e_0sz)$.
\item If the values of $\sigma\iota_1z$ have squared norm at most $e^B$, then $\norm{\iota_1(\#\bar G\,e_0sz)}_\sigma^2\le\exp(x^{99}+B)$.
\end{enumerate}
\end{proposition}
\lean{New.Data.lowerChain_goodProjTranslate_apply, New.Data.goodProjTranslate_mem_integralForms, New.Data.normSqAt_goodProjTranslate_le, New.Data.coe_lowerChainAtLevel_apply, New.Data.goodProjTranslate}

\begin{proof}
(a) The action of $e_0$ is a sum over $\bar G$, and by \cref{prop:lower-chain}(c) the lift turns the action of $ts$ on forms of principal level into right translation by $\ell(ts)$; the formula follows by linearity.

(b) The numbers $\#\bar G\,e_0(t)$ are algebraic integers: $\#\bar G\,e_0$ is a sum of the $\dim\pi\cdot\bar\chi_\pi$ over a set of irreducible representations $\pi$ of $\bar G$, and character values are sums of roots of unity. By (a) the value of $c\,\iota_\vartheta(\#\bar G\,e_0sz)$ at $g$ is a combination, with these coefficients, of values of $c\,\iota_\vartheta z$ at
the right translates $g\,\ell(ts)$, which are integral above $\ell$; the gauge at $g$ of the value at $g\,\ell(ts)$ is that at $g\,\ell(ts)$, because $\ell(ts)$ is integral, and the gauge is ultrametric.

(c) The coefficients of $\sigma e_0$ have absolute value at most $1$, because $\#\bar G\,\sigma e_0$ is the character of a representation of dimension at most $\#\bar G$. Hence each value of $\sigma\iota_1(\#\bar G\,e_0sz)$ is a sum of $\#\bar G$ terms of norm at most $\#\bar G\,e^{B/2}$, and its squared norm is at most $\#\bar G^4e^B$. The level contains the principal level of
$\pi_M\pi_N$, so there are at most $\exp(x^{30})$ classes; and $\log\#\bar G\le x^{32}$ (\cref{prop:free-levels}). As $x^{30}+4x^{32}<x^{99}$, the class sum is at most $\exp(x^{99}+B)$.
\end{proof}

\subsection{The target lattice}\label{ss:target-lattice}
The target $\mathcal T$ is a twisted lattice (\cref{def:twisted-lattice}): its twists are the $m$-fold twists $\vartheta$ (twists whose tame part
$\psi$ has $\psi_w^n\ne1$ for $w\in Q$ and $1\le n\le m$), the map at $\vartheta$ is $\Theta_\vartheta=\iota_\vartheta$ with values in the forms on $Y_m$ of the level and
character of \cref{prop:lower-chain}(c), $\vartheta$ is allowed at $\ell$ if $\ell\nmid\Nm Q(\vartheta)$, the integral vectors at $\iota$ are the forms integral at
$\iota$, and the coordinates of $\Theta_1y$ are the values at representatives of the classes in the standard basis of the Weyl module.
\lean{New.Data.targetLattice, New.Data.MFoldTwist, New.Data.Θ, New.Data.levelOf_lastResidueLevel_le_chosenLevel, New.Data.classAut_lastResidueLevel_eq_bot, New.Data.mem_integralVectors_targetLattice, New.Data.normSqAt_targetLattice, New.Data.volume_targetLattice, New.Data.injective_lift_targetLattice}

\begin{proposition}\label{prop:target-lattice}
This defines a twisted lattice: the levels of the forms on $Y_m$ are free, and the inner product of two forms integral at $\bar\iota$ and $\iota$ is
integral at $\iota$. A target form is integral at $\iota\mid\ell$ exactly if $\Theta_\vartheta y$ is integral at $\iota$ for all $\vartheta$ with $\ell\nmid\Nm Q(\vartheta)$; the
norms $\norm{\Theta_1y}_\sigma$ of the lattice are those of the forms; the volume at $\vartheta$ is $\det(\Theta_\vartheta^*\Theta_\vartheta)$; and each $\Theta_\vartheta$ is
injective on $\mathcal T$.
\end{proposition}

\begin{proof}
\emph{Free levels.} For a tame character $\vartheta$ the level of the forms on $Y_m$ consists of the integral points that reduce to $1$ at the chosen places and to block upper triangular matrices at the places of $Q$; it lies in the chosen level, hence is free (\cref{prop:free-levels}): $\Gamma\cap gKg^{-1}$ is trivial for every $g$.

\emph{Inner products.} At a free level the inner product is the sum over the classes of the Gram pairings of the values. Weyl's lattice is self-dual up to the integral Gram matrix, so the pairing of a vector integral at $\bar\iota$ (the place of $\iota$ composed with complex conjugation) with a vector integral at $\iota$ is integral at $\iota$.

\emph{The remaining statements.} Integrality of a target form at $\iota$ is defined through its lifts $\Theta_\vartheta y$ for the allowed $\vartheta$, which is the stated criterion. The coordinates of $\Theta_1y$ are the values at representatives $g_c$ of the classes; the norm of the lattice is the sum over $c$ of the squared Gram norms of $\sigma(\Theta_1y(g_c))$, and $\norm{\Theta_1y}^2_\sigma$
is the same sum with the term at $c$ divided by $\#(\Gamma\cap g_cKg_c^{-1})$, which is $1$. The volume at $\vartheta$ is $\det(\Theta_\vartheta^*\Theta_\vartheta)$ by definition. Injectivity of $\Theta_\vartheta$ follows from the formula for the norms of the chain proved in \cref{part:lower}, which writes $\norm{\Theta_\vartheta y}^2$ as a product of nonzero constants times $\norm
y^2$.
\end{proof}

\subsection{Proof of Theorem~A}\label{ss:proof-theorem-A}
Let $\epsilon_\ell$ be the errors of \cref{thm:divisibility} and $g'_\ell=\lfloor g_\ell-\epsilon_\ell\rfloor$; it vanishes unless $\ell$ is small non-split or $\ell=N$.
Put $c_B=\prod_\ell\ell^{-g'_\ell}$, the product over the small non-split primes and $N$, a positive rational number. Let $c_{\rm ss}$ be the constant of the
seesaw identity for the linear form and the archimedean point fixed in \cref{ss:poincare}, and define
\[
  \mathfrak p_s\varphi=c_B\,\#\bar G\,e_0\,s\,c_{\rm ss}^{-1}\mathcal P\varphi\qquad(s\in\bar G,\ \varphi\in\mathcal S^{\rm ram}).
\]
Then $\mathfrak p_s=s\,\mathfrak p_1$, and its image is $\#\bar G\,e_0s\mathcal P(\mathcal S^{\rm ram})$. Let $\mathcal S^{\rm int}$ denote the ramified source forms integral at every
prime place.
\lean{New.Data.gainExponent, New.Data.invGainFactor, New.Data.prime_of_mem_smallNonsplitPrimes_union, New.Data.invGainFactor_pos, New.Data.sum_log_smallNonsplitPrimes_union_le, New.Data.log_invGainFactor_le, New.Data.norm_invGainFactor, New.Data.seesawConst, New.Data.scaledInclusion, New.Data.projectedPoincare, New.Data.normalizedPoincare, New.Data.coe_normalizedPoincare, New.Data.integralRamified, New.Data.exists_lowerChain_poincare_eq, New.Data.normSqAt_normalizedPoincare, New.Data.range_normalizedPoincare, New.Data.besselForm, New.Data.besselPoint, New.Data.poincare, New.Data.goodPoincare}

\begin{lemma}\label{lem:c-B}
$\log c_B\le-\sum_\ell g_\ell\log\ell+\errunit+b$, the sum over the small non-split primes; $\abs{c_B}_\ell=\abs{\ell^{-g'_\ell}}_\ell$; and $\sum_\ell\log\ell\le b$
over the small non-split primes and $N$.
\end{lemma}

\begin{proof}
\emph{The bound.} By definition $g'_\ell=\lfloor g_\ell-\epsilon_\ell\rfloor\ge g_\ell-\epsilon_\ell-1$, so $\log c_B=-\sum_\ell g'_\ell\log\ell\le\sum_\ell(-g_\ell+\epsilon_\ell+1)\log\ell$, the sum over the small non-split primes and $N$. Here $g_N=0$, because $N\ge x_1$; the errors give at most $\errunit$ by \cref{thm:divisibility}; and the rounding gives at most
$\sum_\ell\log\ell$.

\emph{The sum of the logarithms.} By Chebyshev's bound, $\sum_{\ell<x_1}\log\ell\le2x_1$, and $2x_1+\log N\le b$ by \cref{prop:sizes}.

\emph{The absolute values.} $c_B$ is a product of powers of the distinct primes $\ell$ of the index set, so $\abs{c_B}_\ell=\abs{\ell^{-g'_\ell}}_\ell$, the other factors being $\ell$-adic units.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:A}}(a)]
By \cref{prop:short-span}(c) it suffices to show that every $e^{\errunit}$-short ramified form $\varphi$ lies in $\mathcal S^{\rm int}$ and satisfies the bound. Integrality
is part of being short. By \cref{thm:seesaw}, with $z=c_{\rm ss}^{-1}\mathcal P\varphi$, there is a chain datum $\Psi$ for the trivial twist with $\iota_1z=B_{1,\Psi}\varphi$. By
\cref{thm:composite-size} the values of $\sigma\iota_1z$ have squared norm at most $\exp(\errunit+\beta)$; by \cref{prop:good-projection}(c) the target form
$\#\bar G\,e_0sz$ has $\norm{\Theta_1(\cdot)}^2_\sigma\le\exp(x^{99}+\errunit+\beta)$; and multiplying by $c_B$ adds $2\log c_B$. By \cref{lem:c-B} the gains cancel:
\[
  \norm{\Theta_1\mathfrak p_s\varphi}^2_\sigma\le\exp\bigl(\hmain-m\,\rem+x^{99}+4\errunit+2b\bigr)\le\exp\bigl(\hmain-m\,\rem+fa\log^4b\bigr),
\]
since $x^{99}+4fa\log^3b+2b\le fa\log^4b$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:A}}(b)]
Fix $s$ and a prime place $\iota\mid\ell$. Let $S_\ell$ be the module of \cref{thm:divisibility}, of colength dividing $\ell^l$ in $\mathcal S^{\rm int}$ with $l\le\epsilon_\ell\dim\mathcal S$.
For $\varphi\in S_\ell$ and a twist $\vartheta$ with $\ell\nmid\Nm Q(\vartheta)$, $B_{\vartheta,\Psi}\varphi$ has valuation at least $g_\ell-\epsilon_\ell\ge g'_\ell$, so
$c_B\iota_\vartheta z=c_BB_{\vartheta,\Psi}\varphi$ is integral at $\iota$, because $v_\iota(c_B)=-g'_\ell$. By \cref{prop:good-projection}(b) so is
$c_B\iota_\vartheta(\#\bar G\,e_0sz)=\Theta_\vartheta\mathfrak p_s\varphi$, and $\mathfrak p_s\varphi$ is an integral vector of the target lattice at $\iota$ (\cref{prop:target-lattice}). Hence a family
in $\mathfrak p_s(\mathcal S^{\rm int})$ becomes integral at $\iota$ after a matrix of determinant dividing $\ell^l$, $l\le\epsilon_\ell\dim\mathcal S\le2\epsilon_\ell\dim\mathcal S^{\rm ram}$ (\cref{lem:index-calculus}(c); as
$\dim\mathcal S\le2\dim\mathcal S^{\rm ram}$ by \cref{prop:short-span}(c)). With $\delta_\ell=2\epsilon_\ell\dim\mathcal S^{\rm ram}$, $\sum_\ell\delta_\ell\log\ell\le2\errunit\dim\mathcal S^{\rm ram}$. For a set $\Sigma$
of translates, a family whose members lie in $\mathfrak p_s(\mathcal S^{\rm int})$ for various $s\in \Sigma$ splits into $\#\Sigma$ subfamilies, and the indices add (\cref{lem:index-calculus}(a), (b)), which gives
$\#\Sigma\cdot\dim\mathcal S^{\rm ram}\cdot2\errunit$.
\end{proof}
\lean{New.Data.span_short_integralRamified_eq_top, New.Data.finrank_sourceForm_le_two_mul, New.Data.normalizedPoincare_mem_integralVectors, New.Data.indexLe_of_mem_image_normalizedPoincare, New.Data.indexLe_normalizedPoincare}

Theorem~\ref{thm:A} is stated in \cref{ss:three-theorems} with $\mathcal S$ for the ramified source forms; the proofs above use exactly that space.

\section{Elementary divisors of edge Hecke operators}\label{sec:elementary-divisors}

This section proves the theorem on elementary divisors used at the exceptional primes (\cref{thm:marked-colength}). A Hecke operator
of an edge type, acting on functions on lattices with values in forms of large degree twisted by a cycle of Frobenius powers, is shown to
be onto modulo $p^m$ up to a colength whose mean exponent per coordinate is at most $3c_{\rm div}+\theta m$, with $c_{\rm div}$ small
(\cref{thm:elementary-divisors}). The proof factors the operator through functions on edges, $M\subseteq M_{\rm all}\subseteq M_{\rm edge}\to\mathcal N\subseteq M^\circ$, and
bounds three things: the colength of the integral functions on lattices among the functions on edges that depend only on the origin
(\emph{depth}, \cref{ss:depth}); the image of the adding map, through a near inverse that satisfies congruences at each edge
(\emph{averaging}, \cref{ss:averaging}); and the number of further generators these congruences leave room for (\emph{defect count},
\cref{ss:defect-count}), which rests on a root lemma of Stepanov type and on the volume of the cone of Pieri's inequalities.

\subsection{Frobenius cycles}\label{ss:frobenius-cycles}

\begin{definition}[Frobenius cycle]\label{def:frobenius-cycle}
Let $W$ be a local ring with finite residue field and $R$ a ring. A \emph{Frobenius cycle} with $N$ letters consists of a prime $p$, an
exponent $o$ with $P=p^o\ge5$, ring maps $\iota_s\colon W\to R$ for the \emph{letters} $s\in\Z/N$, each marked \emph{even} or \emph{odd} with
neighbouring letters of opposite parity, and an element $w\in R$ with $w^2=p$, such that $\iota_{s+1}(x)\equiv\iota_s(x)^P\pmod p$ for all $x$ and
the residue field of $W$ has $q=P^N$ elements.
\end{definition}
\lean{New.FrobeniusCycle, New.FrobeniusCycle.P, New.FrobeniusCycle.q, New.FrobeniusCycle.map, New.FrobeniusCycle.one_lt_P, New.FrobeniusCycle.one_lt_q, New.FrobeniusCycle.frobenius_pow_congr, New.FrobeniusCycle.sqrtPrime_ne_zero, New.FrobeniusCycle.finite_residueField, New.FrobeniusCycle.five_mul_P_pow_le_q, New.FrobeniusCycle.five_le_q, New.FrobeniusCycle.card_isEven_add_self, New.FrobeniusCycle.two_le_card_letters, New.FrobeniusCycle.p_dvd_embedding_of_mem_maximalIdeal}

The variables are $x_{b,s}$ with $b<k$ and $s\in\Z/N$, and a \emph{form} of degree $n$ is a polynomial homogeneous of degree $n$ in each letter;
its coefficients are indexed by the \emph{exponents}, $N$-tuples of monomials of degree $n$ in $k$ variables. An element $g\in\GL_k(W)$ acts on
the letter $s$ through the \emph{letter matrix} $g_s=\iota_s(g)$ for even $s$ and $\iota_s({}^tg^{-1})$ for odd $s$, by the linear substitution
$x_{c,s}\mapsto\sum_b(g_s)_{bc}x_{b,s}$; on coefficient vectors this is the Kronecker product $\rho(g)$ of the $n$-th symmetric powers of the $g_s$.
For $0<r\le k/2$ a variable $x_{b,s}$ is \emph{deep} if $s$ is even and $b\ge r$ or $s$ is odd and $b<r$; the \emph{depth} of an exponent is its
degree in the deep variables. For indices $a\ne a'$, a letter $i$ and $u_s=x_{a',s}$, $\bar u_s=x_{a,s}$ for even $s$ (reversed for odd $s$), the
\emph{defect} of an exponent $\beta$ at $i$ along the root $(a,a')$ is
\[
  \mathrm{def}_i(\beta)=\beta(u_i)+\sum_{s\in\Z/N}\frac{P^{(s-i)\bmod N}}{q-1}\bigl(\beta(u_s)-\beta(\bar u_s)\bigr),
\]
a linear form in $\beta$; for $\beta$ of degree at most $d$ in each letter, $\abs{\mathrm{def}_i(\beta)}\le2d$.
\lean{New.Exponents, New.twoBlock, New.defectThreshold, New.three_mul_le_defectThreshold, New.FrobeniusCycle.letterMatrix, New.FrobeniusCycle.polyAction, New.FrobeniusCycle.letterRep, New.FrobeniusCycle.deepIndicator, New.FrobeniusCycle.depth, New.FrobeniusCycle.rootVar, New.FrobeniusCycle.defectWeight, New.FrobeniusCycle.translatesIn, New.FrobeniusCycle.defectConditions, New.FrobeniusCycle.deepForms, New.FrobeniusCycle.polyAction_X, New.FrobeniusCycle.diagonal_pow_depth, New.FrobeniusCycle.polyAction_polyOfCoeffs, New.FrobeniusCycle.letterRep_map, New.FrobeniusCycle.one_add_val_sub_one_sub, New.FrobeniusCycle.defectWeight_sub_mem_Icc, New.FrobeniusCycle.sum_P_pow_le, New.FrobeniusCycle.abs_weight_defectWeight_le, New.FrobeniusCycle.p_dvd_letterMatrix_of_mem_parahoric_of_isEven, New.FrobeniusCycle.p_dvd_letterMatrix_of_mem_parahoric_of_not_isEven, New.FrobeniusCycle.p_dvd_letterMatrix_of_mem_parahoric}

\subsection{Edges and halfway lattices}\label{ss:edges}
An \emph{edge} is a pair of $W$-lattices $L'\subseteq L$ of rank $k$ with $\varpi L\subseteq L'$ and $\dim L/L'=r$; $L'$ is its \emph{origin}. In a basis of $L'$ adapted to the
edge, the stabiliser of the edge is the parahoric subgroup with blocks $r$, $k-r$. The forms integral for $L'+wL$, times $w^{-nN/2}$, have the
basis of the \emph{normalised monomials} $w^{-\mathrm{depth}\,\beta}z^\beta$; this module is the \emph{halfway lattice} of the edge. Let
$\mathcal M_{\rm all}$ be the forms that lie in the halfway lattices of all edges from a given lattice, in the normalised coefficients of one edge.
The lattices $H\supseteq H^\circ$ spanned by the monomials and by the divided powers $(n!^N/\beta!)z^\beta$ are stable under $\GL_k(W)$, and
$n!^N/\beta!=\prod_s\binom{n}{\beta_s}$ has $p$-adic valuation at most $c_0=k^2\log_pq$ when $n<q$.
\lean{New.monomialLattice, New.dividedPowerLattice, New.dividedPowerLattice_le_monomialLattice, New.dividedPowerCoeff, New.dividedPowerCoeff_eq_prod_multinomial, New.symPowMatrix_mul_multinomial, New.FrobeniusCycle.polyAction_map_monomial, New.FrobeniusCycle.polyAction_mem_monomialLattice, New.FrobeniusCycle.polyAction_mem_dividedPowerLattice, New.FrobeniusCycle.depthScaling, New.FrobeniusCycle.depthScaling_mulVec_apply, New.FrobeniusCycle.depthScaling_eq_kroneckerPi, New.FrobeniusCycle.exists_depthScaling_mul_letterRep_eq, New.FrobeniusCycle.letterMatrix_eq_zero_of_mem_levi, New.FrobeniusCycle.commute_depthScaling_letterRep, New.FrobeniusCycle.allEdgesForms, New.FrobeniusCycle.depthScaling_mulVec_mem_allEdgesForms, New.FrobeniusCycle.multinomialExponent, New.FrobeniusCycle.mem_translatesIn_iff, New.FrobeniusCycle.residue_mem_translatesIn, New.ParahoricCosets, New.exists_mul_inv_eq_mul_diagonal, New.card_le_mul_finrank_of_dual_rows, New.prod_dvd_pow_sum_card, New.pow_sub_dvd_of_pow_dvd_pow_mul, New.parahoric, New.levi}

\begin{proposition}[Edges]\label{prop:edges}
Let $R=O$ be a domain of characteristic zero.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The stabiliser of an edge preserves its halfway lattice: for $u$ parahoric, $\Delta\rho(u)=A\Delta$ with $A$ integral, $\Delta$ the diagonal of the
$w^{\mathrm{depth}\,\beta}$.
\item If $p$ is not a unit and $n<q$, there are weights $b$, $b'$ with $\mathrm{diag}(b)\rho({}^tg)={}^t\rho(g)\mathrm{diag}(b)$ for all $g$ and $b_\beta b'_\beta=p^{Nc_0}$:
an \emph{edge pairing}, which pairs the halfway lattices of an edge and of the dual edge.
\item Let $a<r$, $v\in\mathcal M_{\rm all}$ and $g$ block diagonal. If $\mathrm{def}_i(\beta)\ge3j$ along $(a,r)$, then $w^j$ divides the coefficient of $\rho(g)v$ at $\beta$;
and if $\mathrm{def}_i(\beta)>3kc$, then $w^c$ divides the pairing of $v$ with $\rho(g)e_\beta$. In particular $\mathcal M_{\rm all}$ satisfies the \emph{defect conditions}:
its block diagonal translates have no term of defect above $9kc$ modulo $w^c$.
\item Suppose every edge from every origin occurs among the edges $e$, with origin $\mathrm{src}(e)$ and basis change $g_e$, and all depths are at most $x$.
The functions on edges that depend only on the origin form a direct summand, the image of a matrix $Q$ with a left inverse; and the restriction
of integral functions on origins is $Qd$ with $\det d\mid w^{l}$, $l=\#X\sum_{1\le\delta\le x}\dim\mathcal D_\delta$, where $\mathcal D_\delta$ is the space over the
residue field of forms all of whose translates have depth at least $\delta$.
\end{enumerate}
\end{proposition}
\lean{New.FrobeniusCycle.IsEdgePairing, New.FrobeniusCycle.IsEdgePairing.dotProduct_letterRep_mulVec, New.FrobeniusCycle.IsEdgePairing.pairing_mul_eq_pow_mul_dotProduct, New.FrobeniusCycle.exists_isEdgePairing, New.FrobeniusCycle.edgeRestriction, New.FrobeniusCycle.originFunctions, New.FrobeniusCycle.edgeRestriction_mulVec_apply, New.FrobeniusCycle.transpose_edgeRestriction_mulVec, New.FrobeniusCycle.dvd_depthScaling_mulVec_of_dvd_edgeRestriction, New.FrobeniusCycle.apply_mem_allEdgesForms, New.FrobeniusCycle.dvd_of_forall_dvd_mul_inv_apply, New.FrobeniusCycle.exists_originFunctions_factorization_det_dvd, New.FrobeniusCycle.mulVec_mulVec_eq_self_of_mem_originFunctions, New.FrobeniusCycle.pow_add_dvd_of_le_defect, New.FrobeniusCycle.pow_dvd_letterRep_mulVec_of_mem_allEdgesForms, New.FrobeniusCycle.allEdgesForms_le_defectConditions, New.FrobeniusCycle.IsEdgePairing.pow_dvd_pairing_letterRep}

\begin{proof}
(a) For a letter $s$ let $\Delta_s$ be the diagonal matrix with $w$ at the deep variables of $s$ and $1$ at the others; then $\Delta$ is the Kronecker product over the letters of the $n$-th symmetric powers of the $\Delta_s$. For $u$ parahoric, the entries of the letter matrix $u_s$ in a shallow row and a deep column are divisible by $p$: for even $s$ they come from the entries of $u$ in the positions
$(i,j)$ with $i<r\le j$, which lie in the maximal ideal and are sent into $(p)$ by $\iota_s$, and for odd $s$ from the corresponding entries of $u^{-1}$, which is parahoric too. Hence $\Delta_su_s\Delta_s^{-1}=A_s$ is integral: its entry $(i,j)$ is $w^{d_i-d_j}(u_s)_{ij}$ with $d$ the depth indicator, and only $d_i=0$, $d_j=1$ gives a negative power, at an entry divisible by $p=w^2$. Taking symmetric powers
and Kronecker products, $\Delta\rho(u)=A\Delta$ with $A=\bigotimes_s\mathrm{Sym}^n(A_s)$ integral.

(b) Over a domain of characteristic zero the $n$-th symmetric powers of a matrix and of its transpose are transposes of each other up to the multinomial coefficients: $\langle z^\alpha,z^\alpha\rangle=\alpha!$ defines a pairing for which the substitutions by $g$ and ${}^tg$ are adjoint. In one letter take $b_0(\gamma)=p^{k\log_pq}/\binom n\gamma$, which is integral because a multinomial coefficient
of degree $n<q$ has $p$-adic valuation at most $k\log_pq$; multiply by a fixed power of $p$ to raise the exponent to $c_0=k^2\log_pq$, and take the product over the letters. Then $\mathrm{diag}(b)\rho({}^tg)={}^t\rho(g)\mathrm{diag}(b)$, and $b'_\beta=p^{Nc_0}/b_\beta$ is integral.

(c) \emph{A consequence of the root lemma.} The depth weights rise by $1$ from $\bar u_s$ to $u_s$ in each letter, and the defect weights of $u_s$ and $\bar u_s$ differ by an amount in $[0,\frac32]$ (as $5P^{(s-i)\bmod N}\le q$); so the weights $\mathrm{depth}-\frac13\mathrm{def}_i$ rise by amounts in $[\frac12,1]$. If in all translates of a polynomial by the $\mathrm{SL}_2(W)$ in the rows and columns $a$, $r$ every term has $w$-adic order
plus depth at least $v_0$, then every term of the polynomial itself has order plus depth at least $v_0+\frac13\mathrm{def}_i$: otherwise take, among all terms of all translates, one of least order plus weight for the weights $\mathrm{depth}-\frac13\mathrm{def}_i$; by \cref{thm:root-lemma} its defect is at most $0$, so its order plus depth is below $v_0$, against the hypothesis.

\emph{Application.} Write $v=w^{-m}\Delta h$ with $w^m$ dividing the normalised coefficients $w^{\mathrm{depth}\,\beta}(\rho(\gamma)h)_\beta$ for all $\gamma\in\GL_k(W)$. For $g$ block diagonal, $\rho(g)$ commutes with $\Delta$, and the $\mathrm{SL}_2(W)$ of the root is contained in $\GL_k(W)$; so the consequence above, applied to $\rho(g)h$, gives that $w^{m+j}$ divides $w^{\mathrm{depth}\,\beta}(\rho(g)h)_\beta$ when $\mathrm{def}_i(\beta)\ge3j$,
that is, $w^j$ divides the coefficient of $\rho(g)v$ at $\beta$. For the pairing, $\langle v,\rho(g)e_\beta\rangle=b_\beta(\rho({}^tg)v)_\beta$ by (b), and ${}^tg$ is again block diagonal; a defect above $3kc\ge3c$ gives the factor $w^c$. With $j=c$ and the threshold $9kc\ge3c$ the defect conditions follow.

(d) \emph{The direct summand.} Let $J$ be the matrix of the restriction $\phi\mapsto(e\mapsto\Delta\rho(g_e)\phi(\mathrm{src}(e)))$. By elementary divisors over the valuation domain (a Hermite form followed by a Smith form) there are an invertible $P$, a matrix $Q$ with a left inverse $R$ and scalars $t_i$ with $JP^{-1}=Q\,\mathrm{diag}(t)$. A function on edges that depends only on the origin has a multiple $w^m\psi$ in the image of $J$, hence in the image of $Q$,
and $QR$ fixes it; so these functions are the image of $Q$, a direct summand, and $J=Qd$ with $d=\mathrm{diag}(t)P$.

\emph{The determinant.} Since every edge from every origin occurs, every $\gamma\in\GL_k(W)$ is $ug_e$ with $u$ parahoric and $\mathrm{src}(e)$ the given origin; so by (a), if $t_i$ divides all coefficients of the restriction of the column $i$ of $P^{-1}$, it divides those of $\Delta\rho(\gamma)$ applied to its value at every origin. With $\gamma=1$ and all depths at most $x$, $t_i$ divides $w^x$ times a column
of an invertible matrix, hence divides $w^x$. If $t_i$ does not divide $w^\delta$, then $w^{\delta+1}$ divides $w^{\mathrm{depth}\,\beta}(\rho(\gamma)P^{-1}e_i)_\beta$ for all $\gamma$ and $\beta$, so the reductions of the values of this column lie in $\mathcal D_{\delta+1}$. The columns of $P^{-1}$ are independent modulo the maximal ideal, so there are at most $\#X\dim\mathcal D_{\delta+1}$ such $i$. As
$\det d$ is $\prod_it_i$ up to a unit, and each $t_i$ divides $w^{x}$, the product divides $w^l$ with $l$ the number of pairs $(i,\delta)$, $\delta<x$, with $t_i\nmid w^\delta$, which is at most $\#X\sum_{1\le\delta\le x}\dim\mathcal D_\delta$.
\end{proof}

\subsection{Frobenius factors}\label{ss:frobenius-factors}
The twists $\iota_s(g)$ are not algebraic in $g$, but modulo $p$ they are entrywise $P$-th powers of one another. Take one generic $k\times k$ matrix for
each letter (a \emph{copy}) and let the copy $s-d$, $0\le d\le\ell$, act on the letter $s$ through its entrywise $P^d$-th power, or through the cofactor
matrix of this power if $s$ is odd, the last factor $d=\ell$ acting on the deep variables only; this is the \emph{substitution operator}. A term of an
entry of a product of matrices belongs to a path of indices, and the \emph{weight} of a monomial in the copies is the sum of the scaled index
weights along the path.
\lean{New.FrobeniusCycle.frobGenericMatrix, New.FrobeniusCycle.parityCofactor, New.FrobeniusCycle.substitutionLetterMatrix, New.FrobeniusCycle.substitutionOperator, New.FrobeniusCycle.letterConj, New.rootVector, New.FrobeniusCycle.indexWeight, New.FrobeniusCycle.copyWeight, New.FrobeniusCycle.scaledIndexWeight, New.FrobeniusCycle.entryWeight, New.mul_adjugate_conj_mul, New.FrobeniusCycle.letterMatrix_mul_parityCofactor_letterConj_mul, New.FrobeniusCycle.parityCofactor_map, New.FrobeniusCycle.letterMatrix_inv_apply_eq_zero, New.FrobeniusCycle.substitutionLetterMatrix_map, New.FrobeniusCycle.substitutionOperator_map_eq_conj, New.FrobeniusCycle.substitutionOperator_frobeniusCycle_map, New.FrobeniusCycle.substitutionOperator_one, New.adjugate_transpose_mem, New.symPowMatrix_mem, New.reverse_prod_map_range_mem, New.FrobeniusCycle.parityCofactor_mem, New.FrobeniusCycle.substitutionOperator_mem, New.FrobeniusCycle.abs_indexWeight_le, New.FrobeniusCycle.mul_defectWeight_eq_indexWeight_mul, New.mem_gaussFiltration_adicFiltration_iff, New.le_weight_of_mem_gaussFiltration_zero, New.FrobeniusCycle.X_mem_gaussFiltration, New.FrobeniusCycle.p_dvd_letterConj_pow_sub, New.FrobeniusCycle.conjFrobGenericMatrix, New.FrobeniusCycle.conjFrobGenericMatrix_one, New.FrobeniusCycle.letterConj_mem_gaussFiltration, New.FrobeniusCycle.conjFrobGenericMatrix_mem_gaussFiltration, New.FrobeniusCycle.weight_entryWeight, New.FrobeniusCycle.abs_scaledIndexWeight_le, New.FrobeniusCycle.abs_entryWeight_le, New.FrobeniusCycle.abs_scaledIndexWeight_sub_scaledIndexWeight_sub_entryWeight_le, New.FrobeniusCycle.substitutionOperator_conj_mem_gaussFiltration, New.FrobeniusCycle.abs_defect_sub_mul_le_one, New.FrobeniusCycle.degree_le_of_coeff_substitutionOperator}

\begin{lemma}[Weight and defect]\label{lem:weight-defect}
Let $r=a+1$, $\ell\le N$ and $Nnk(\ell+2)\le P^\ell$, and take an entry in row $\beta$ of the substitution operator at the generic factors after a change of
frame by a block diagonal $h$. If the coefficient of a monomial in it is not divisible by $w^c$, its weight at the copy $i$ is within $3kc$ of the defect
of $\beta$ at the letter $i+\ell$.
\end{lemma}
\lean{New.FrobeniusCycle.abs_defect_sub_copyWeight_le}

\begin{proof}
\emph{Levels.} Use the Gauss filtration for the $w$-adic order, shifted by real weights of the variables: a polynomial has level $t$ if its coefficient at each monomial $\mu$ is divisible by $w^{\lceil t-\mathrm{weight}\,\mu\rceil}$. Levels add under products, a cofactor in row $b$ of a matrix whose row $b$ has level $x_b-v$ (with $\sum x_b=0$, $v\ge0$) has level $-x_b-kv$, and the $n$-th symmetric power of a matrix whose row $b$ has level $y_b$ has
the row $\beta$ of level $\sum_b\beta_by_b$.

\emph{Potentials.} Give the entry $(b,c)$ of the copy $j$ the weight $\epsilon$ times its entry weight: $\rho_b/P^\ell$ if $j=i$, and $P^{(j-i)\bmod N}(\rho_b-\rho_c)/(qP^\ell)$ otherwise, with $\rho=e_{a'}-e_a$ and $\abs\epsilon\le\frac12$. The entry $(b,c)$ of the $P^d$-th power of the copy $s-d$ then has a weight that differs by at most $1/P^\ell$ from the difference of the scaled index weights of $b$ at the exponent $d+1+m'$ and of $c$
at the exponent $d+m$, with $s-d=i+m$, $m<N$; so the potentials telescope along the product of at most $\ell+1$ factors. The change of frame by the block diagonal $h$ does not change the levels: conjugation by $\iota(h)$ preserves each level, and the $P^d$-th power of the conjugate by $\iota_{s-d}(h)^{-1}$, conjugated back by $\iota_s(h)$, agrees modulo $p$ with the entrywise power, because $\iota_{s-d}^{P^d}\equiv\iota_s$ modulo $p$;
the difference, a multiple of $p=w^2$, is absorbed since all weights are at least $-1$. Hence row $\beta$ of the operator has level $\sum_{b,s}\beta_{b,s}x_{b,s}-Nnk(\ell+2)/(2P^\ell)$, where $x_{b,s}$ is $\pm$ the final potential, with $+$ for even and $-$ for odd $s$ (the cofactor changes the sign and multiplies the loss by at most $k$).

\emph{The defect.} For $j=i+\ell$, $(1-1/q)$ times the defect weight of $(b,s)$ is $\pm\rho_bP^{d+m}/(qP^\ell)$, the scaled index weight of the final potential, with $d=\ell+1$ or $\ell$ according to whether $(b,s)$ is deep: one of $(a,s)$, $(a',s)$ is deep and the other is not, which gives the two exponents of the defect weight. Hence row $\beta$ has level $t=\epsilon(1-1/q)\mathrm{def}_{i+\ell}(\beta)-L$ with
$L=Nnk(\ell+2)/(2P^\ell)\le\frac12$.

\emph{Conclusion.} Let $D$ be the weight of the monomial and $E=(1-1/q)\mathrm{def}_{i+\ell}(\beta)$. For $\epsilon=\pm\frac12$ the coefficient is divisible by $w^{\lceil\epsilon(E-D)-L\rceil}$; as it is not divisible by $w^c$, $\epsilon(E-D)-L\le c$, so $\abs{E-D}\le2c+1$. Since $2n\le q$, $\abs{\mathrm{def}-E}=\abs{\mathrm{def}}/q\le1$. Hence the weight is within $2c+2\le3kc$ of the defect, as $k\ge2$ and $c\ge1$.
\end{proof}

\subsection{The root lemma}\label{ss:root-lemma}

\begin{lemma}[Stepanov's count]\label{lem:stepanov-count}
Let $W$ be local with $q$ residue classes and $\iota\colon W\to R$ a ring map. If a nonzero polynomial $\Phi\in R[X]$ satisfies $X^E\mid\Phi(X+\iota x)$ for every
$x\in W$, then $Eq\le\deg\Phi$.
\end{lemma}
\lean{New.stepanov_count}

\begin{proof}
Lift the residue classes to elements $\iota(x_1),\dots,\iota(x_q)$ of $R$; for $x\ne y$ the difference $\iota(x)-\iota(y)$ is the image of a unit of $W$, hence a unit, so the polynomials $(X-\iota x)^E$ are pairwise coprime. Each divides $\Phi$, so their product, monic of degree $Eq$, divides $\Phi\ne0$, and $Eq\le\deg\Phi$ \cite{Stepanov1969,Bombieri1974}.
\end{proof}

\begin{theorem}[Root lemma]\label{thm:root-lemma}
Let $a\ne a'$, $i$ a letter, and let weights $c$ of the variables rise from $\bar u_s$ to $u_s$ by amounts in $[\frac12,1]$. Suppose that in all translates of $f$
by the $\mathrm{SL}_2(W)$ in the rows and columns $a$, $a'$ every term has $w$-adic order plus weight at least $l+c\cdot\alpha$, and that $w^{l+1}$ does not divide
the coefficient of $x^\alpha$ in $f$. Then $\mathrm{def}_i(\alpha)\le0$. Over a field of characteristic $p$, a term of least height among the terms of all
translates, for heights rising by $1$, has defect at most $0$.
\end{theorem}
\lean{New.FrobeniusCycle.defect_nonpos_of_extreme_term, New.FrobeniusCycle.weight_defectWeight_nonpos_of_least, New.FrobeniusCycle.weight_sub_defectWeight_div_three, New.FrobeniusCycle.mem_gaussFiltration_sub_defect_div_three, New.FrobeniusCycle.totalDegree_polyAction_le, New.IsRealFiltration, New.adicFiltration, New.gaussFiltration, New.mem_gaussFiltration_iff, New.mem_adicFiltration_iff, New.mem_adicFiltration_of_nonpos, New.monomial_mem_gaussFiltration, New.C_mem_gaussFiltration, New.algHom_sub_mem_of_mem_gaussFiltration, New.rootSL, New.rootSL_le_levi, New.FrobeniusCycle.RootAt, New.FrobeniusCycle.iteratedGaussFiltration, New.FrobeniusCycle.frobeniusError, New.shiftCoeff}

\begin{proof}
\emph{Notation.} Write $X_s=\bar u_s$, $Y_s=u_s$, $P_s=P^{(s-i)\bmod N}$, and let $\nu$ be the weight of $\alpha$ for the weights $q$ at $Y_i$ and $P_s$ at $Y_s$ ($s\ne i$), and $q\nu'$ its weight for the weights $qP_s$ at $X_s$; all other variables have weight $0$. Then $\mathrm{def}_i(\alpha)=(\nu-\nu')/(q-1)$, so it suffices to show $\nu q\le q\nu'$.

\emph{The auxiliary polynomial.} With a new variable $t$, substitute $Y_i\mapsto X_i$, $X_s\mapsto t^{qP_s}X_s-\epsilon_st^{P_s}Y_s$ and $Y_s\mapsto Y_s-\epsilon_sX_s$ for $s\ne i$, with $\epsilon_s=\pm1$ according to the parity of $s$ relative to $i$, and let $\Phi(t)$ be the coefficient, modulo $w^{l+1}$, of the monomial obtained from $x^\alpha$ by writing $X_i$ for $Y_i$. In the main part of the substitution the coefficient of
$t^{q\nu'}$ in $\Phi$ is the coefficient of $x^\alpha$ in $f$, which is not divisible by $w^{l+1}$: an exponent is determined by its image under $Y_i\mapsto X_i$ together with its weight for the weights $qP_s$. Filter the polynomials over $R[t]$ by giving $w$ the weight $1$, $t$ the weight $-\rho$ with $\rho=(c(Y_i)-c(X_i))/q>0$, $X_s$ the weight $c(X_s)+qP_s\rho$ and the other variables their weights $c$. As
$5P_s\le q$ and the increments lie in $[\frac12,1]$, the cross terms change the image of $f$ only in a level higher by $\frac1{20}$, and the hypothesis on the terms of $f$ puts the image at level $l$ plus the weight of $x^\alpha$. Hence $\Phi\ne0$ has degree at most $q\nu'$: this is the expansion at infinity.

\emph{The finite points.} For $r\in W$ let $\gamma_r$ be the element of the root $\mathrm{SL}_2(W)$ that is $\begin{psmallmatrix}0&1\\-1&\pm r\end{psmallmatrix}$ in the rows and columns $a$, $a'$; it is a transposition times a transvection times a diagonal sign. It sends $X_s$ to $Y_s$ and $Y_s$ to $X_s+\epsilon_s\iota_s(r)Y_s$ up to signs. Acting by $\gamma_r$, substituting as above and replacing $t$ by $t+\iota_i(r)$
gives, up to signs, the substitution applied to the variables with $X_s$ and $Y_s$ exchanged, plus the Frobenius errors $(t+\iota_i(r))^{P^n}-t^{P^n}-\iota_{i+n}(r)$, which are multiples of $p$ (as $\iota_{i+n}\equiv\iota_i^{P^n}$ modulo $p$) and so gain $2$ in the filtration. Applying the hypothesis to the translate of $f$ by $\gamma_r^{-1}$, in the filtration in which $t$ weighs $\rho$ and a variable $z$ weighs
$c(z)$ minus its zero order times $\rho$, the shifted polynomial $\Phi(t+\iota_i(r))$ has its coefficients of $t^j$ divisible by $w^{l+1}$ for $j<\nu$: it vanishes to order at least $\nu$ at $t=\iota_i(r)$.

\emph{Stepanov.} By \cref{lem:stepanov-count} with $E=\nu$, $\nu q\le\deg\Phi\le q\nu'$, so $\mathrm{def}_i(\alpha)\le0$. For the second statement, over a field of characteristic $p$, take $w=0$, so that orders are $0$ or infinite, and the weights the heights, which rise by $1$; a term of least height among the terms of all translates satisfies the hypothesis with $l$ its height minus its weight.
\end{proof}

\subsection{The cone of Pieri's inequalities}\label{ss:pieri}
Vectors $\nu$ are real functions of $(b,s)$. The \emph{step map} sends $\nu$ to the signed gaps between consecutive letters, twisted by permutations, and
the \emph{Pieri cone} is cut out by the inequalities $\mathrm{def}_i\le0$ along all simple roots $(b,b+1)$ at all letters, one half of the interlacing
inequalities between $\nu$ and $P$ times its shift. The \emph{slab} of degrees $D$ consists of the $\beta\ge0$ whose degree in each letter $s$ lies in
$[D_s-1,D_s]$.
\lean{New.permStep, New.degreeSlab, New.pieriCone, New.positiveStepSet, New.detOneSubPerm, New.FrobeniusCycle.defectCone, New.FrobeniusCycle.permStep_mem_defectCone_iff, New.FrobeniusCycle.convex_defectCone_inter_degreeSlab, New.isBounded_degreeSlab, New.isBounded_inter_degreeSlab}

\begin{proposition}[Volume of the cone]\label{prop:pieri-volume}
For every slab, $\prod_{l<k}\frac{q^{l+1}-1}{q-1}\cdot\vol(\text{Pieri cone}\cap\text{slab})=\vol(\text{slab})$; that is, the cone fills the inverse of the number of
complete flags over $\F_q$ of each slab.
\end{proposition}
\lean{New.FrobeniusCycle.prod_mul_volume_defectCone_inter_degreeSlab, New.prod_mul_volume_real_inter_degreeSlab, New.volume_real_inter_degreeSlab_eq_signed_sum, New.det_interlacing_indicator, New.det_one_sub_comp_comm, New.det_permStep_ne_zero, New.exists_det_permStep_eq, New.volume_positiveStepSet, New.sum_sign_indicator_pos_eq_indicator_pieriCone, New.sum_indicator_positiveStepSet, New.sum_comp_prod_ofFn, New.volume_real_degreeSlab_one_pos, New.volume_real_pieriCone_inter_degreeSlab_one}

\begin{proof}
\emph{Interlacing as a determinant.} For weakly decreasing $x$, $y\in\R^k$, the matrix with entry $1$ at $(b,c)$ if $y_c<x_b$ and $0$ otherwise has determinant $1$ if $x_0>y_0\ge x_1>y_1\ge\dots$ and $0$ otherwise, by induction on $k$: as every $x_{b+1}\le y_0$, interlacing is $y_0<x_0$ together with interlacing of the tails. Hence the indicator of the cone, read on the decreasing rearrangement $\nu'$ of each block of $\nu$, is the
signed sum over families $\sigma$ of permutations of the indicators that all steps $\pm(P\nu(b,s+1)-\nu(\sigma_sb,s))$ are positive.

\emph{Volumes.} For $P>1$ the step map with permutations $\sigma$ is invertible (in its kernel $P\nu$ would only rearrange the entries of $\nu$), and up to a constant independent of $\sigma$ its determinant is $\det(1-\bar\sigma/q)$, $\bar\sigma=\sigma_0\cdots\sigma_{N-1}$, by factoring it as a signed shift, a triangular map and a permutation of blocks that moves all twists to the last step and using $\det(1-BA)=\det(1-AB)$. The set of $\nu$ whose
image under the step map with permutations lies in the slab and has positive entries has volume $\vol(\text{slab})/\abs{\det}$, the walls being null. Integrating the pointwise identity over $\nu$ shows that the cone fills the share
\[
  c=\frac{\abs{\det(1-1/q)}}{k!}\sum_\tau\frac{\mathrm{sign}\,\tau}{\abs{\det(1-\tau/q)}}
\]
of every slab, the sum over the permutations of $\{0,\dots,k-1\}$, after summing over the families with a given product, each product occurring $k!^{N-1}$ times.

\emph{One letter.} The share depends only on $k$ and $q$, so it may be computed for one letter with the sign $+$ and $q$ in place of $P$. There the cone $\{q\beta_{b+1}\le\beta_b\}$ meets the simplex $\{\beta\ge0,\ \sum\beta_b\le1\}$ in an orthant for the coordinates $\beta_b-q\beta_{b+1}$; rescaling these coordinates by suitable factors gives a triangular map that keeps the degree $\sum_b\beta_b$, and its determinant is
$\prod_{l<k}(q-1)/(q^{l+1}-1)$. This is the share. The comparison with the Horn problem is in \cite{Forrester2021}.
\end{proof}

\subsection{Counting forms of bounded defect}\label{ss:defect-count}

\begin{theorem}[Few forms have bounded defect]\label{thm:defect-count}
Let $K$ be a field of characteristic $p$, $a'=a+1$, $t\ge2(k+1)$, $\theta\le1$ and $8Nkt\,P^{2a'}\le\theta n$. Let $\mathcal C$ be the space of forms whose translates by
the Levi subgroup with blocks $a'$, $k-a'$ have no term of defect above $3t$ along $(a,a')$ at any letter. Then
\[
  [\GL_k(W):\text{parahoric}]\cdot\dim\mathcal C\le(1+\theta)\cdot\#\{\text{exponents}\}.
\]
\end{theorem}
\lean{New.FrobeniusCycle.index_mul_finrank_defectConditions_le, New.FrobeniusCycle.exists_finrank_defectConditions_le_volume, New.FrobeniusCycle.exists_coeff_ne_zero_weight_defectWeight_nonpos, New.FrobeniusCycle.index_mul_relIndex_le, New.index_borel_le, New.FrobeniusCycle.embedding_pow_q_pow, New.FrobeniusCycle.polyAction_commute_expand, New.FrobeniusCycle.sum_eq_of_coeff_polyAction_monomial, New.residueExponent, New.residueExponent_mod, New.sum_residueExponent_mem_Icc, New.powerPacking, New.expand_polyOfCoeffs, New.powerPacking_apply, New.coeff_powerPacking, New.FrobeniusCycle.polyAction_powerPacking, New.FrobeniusCycle.exists_eq_add_of_coeff_polyAction_powerPacking, New.FrobeniusCycle.sum_mem_Icc_of_coeff_polyAction_powerPacking, New.FrobeniusCycle.weight_defectWeight_le_of_coeff_polyAction_powerPacking, New.FrobeniusCycle.polyAction_X_sub_mem_gaussFiltration, New.FrobeniusCycle.coeff_polyAction_of_mem_parahoric, New.FrobeniusCycle.defectWeight_dotProduct_permStep, New.FrobeniusCycle.exists_mem_defectCone_sum_le, New.FrobeniusCycle.smul_add_mem_defectCone_inter_degreeSlab, New.FrobeniusCycle.div_mem_defectCone_inter_degreeSlab, New.FrobeniusCycle.finrank_defectConditions_mul_pow_le, New.volume_sum_mem_Icc_le, New.volume_degreeSlab_le, New.pow_div_factorial_le_card_monomials, New.FrobeniusCycle.permStep_mem_defectCone_iff, New.FrobeniusCycle.prod_mul_volume_defectCone_inter_degreeSlab}

\begin{proof}
\emph{Power packing.} Let $m$ be a power of $q$. In characteristic $p$, $\iota_s(x)^m=\iota_s(x)$ on the values of the twists, so the action of $\GL_k(W)$ commutes with the substitution $x\mapsto x^m$. For each class $u$ of exponents modulo $m$ let $\gamma_u$ be the exponent in the class $u$ whose degree in each letter lies in $[mk,mk+m]$ (add a multiple of $m$ at the index $a$ in each letter). Given forms $F_u\in\mathcal C$, one for each
class, the packed polynomial $\sum_uF_u(x^m)x^{\gamma_u}$ determines them: its coefficient at $m\beta+\gamma_u$ is that of $F_u$ at $\beta$. Its translate by $g$ is $\sum_u(\rho(g)F_u)(x^m)\,(g\cdot x^{\gamma_u})$, so every exponent of a translate is $m\delta+\epsilon$ with $\delta$ an exponent of some $\rho(g)F_u$ and $\epsilon$ of degree in $[mk,mk+m]$ in each letter. For $g$ in the Levi subgroup, the defect of such an exponent along $(a,a')$ is at most
$m(3t+2(k+1))\le4tm$, since $\delta$ has defect at most $3t$ and the defect of $\epsilon$ is at most twice its degree.

\emph{Least height.} Give the variable $(b,s)$ the height $b$ for even $s$ and $-b$ for odd $s$. In characteristic $p$, a matrix that is lower triangular modulo the maximal ideal sends each variable to a multiple of itself plus variables of greater height, so it multiplies the coefficient of a term of least height by a product of diagonal entries. Hence a term of least height among all terms of all translates of a nonzero packed polynomial by the
Levi subgroup occurs in the translate by a representative of a coset of the lower Iwahori subgroup in the Levi subgroup (a flag), and by \cref{thm:root-lemma} (second form) its exponent $\alpha$ has defect at most $0$ along the simple roots inside the blocks.

\emph{The shift.} Let $\mu=(P^{2a},\dots,P^2,1,0,\dots,0)$, and let $\nu$ be $\mu$ at even and $P\mu$ at odd letters; then the step image $\sigma$ of $\nu$ is $(P^2-1)\mu$ at even and $0$ at odd letters, an integral vector $\ge0$ of degree at most $P^{2a'}-1$ whose defect is at most $-1$ along $(a,a')$ and at most $0$ along the other simple roots (the defect of a step image is computed by telescoping over the letters). Hence $\alpha/m+4t\sigma$
lies in the Pieri cone, in the slab of degrees $D_s=n+k+1+\deg_s(4t\sigma)\in[1,n+4tP^{2a'}]$.

\emph{The count.} Packing $m^{kN}$ elements of $\mathcal C$ and listing the coefficients of the translates by the flag representatives at the exponents $\alpha$ with $\alpha/m+4t\sigma$ in the cone and slab gives an injective linear map. Hence $m^{kN}\dim\mathcal C$ is at most the number of flags of the Levi subgroup times the number of points of $m^{-1}\Z^{kN}$ in the cone cut by the slab; dividing by
$m^{kN}$ and letting $m$ grow, the point count tends to the volume of this bounded convex set. By \cref{prop:pieri-volume} the volume is the volume of the slab divided by the number $\prod_{l<k}(q^{l+1}-1)/(q-1)$ of complete flags, and the parahoric index times the number of flags of the Levi subgroup is at most that number. The degrees satisfy $D_s\le n+4tP^{2a'}$, as $4t\ge k+1$, so the slab has volume at most $((n+4tP^{2a'})^{k-1}/(k-1)!)^N$, and there are at least
$(n^{k-1}/(k-1)!)^N$ exponents; the ratio is at most $(1+4tP^{2a'}/n)^{(k-1)N}\le e^{\theta/2}\le1+\theta$ because $8NktP^{2a'}\le\theta n$ and $\theta\le1$.
\end{proof}

\subsection{Few forms are deep}\label{ss:depth}

\begin{lemma}[Zeros against cost]\label{lem:zeros-cost}
Let $K$ be a field, give the variable $u$ of a polynomial ring over $K$ the cost $1/\kappa_u$ for integers $\kappa_u>0$, and let $z_t$ be at least $\prod_u\kappa_u$ distinct points at which each $X_u^{\kappa_u}$ agrees with a polynomial $g_u$ whose monomials cost less than $1$. Then every $f\ne0$ that vanishes to order $d$ at all these points has a monomial of cost at least $d$.
\end{lemma}
\lean{New.exists_le_weight_of_mem_vanishingIdeal_pow, New.monomial_mul_bind₁_mem_of_weight_le, New.bind₁_monomial_mem_vanishingIdeal_pow, New.coeff_translate_eq_zero_of_mem_vanishingIdeal_pow, New.exists_forall_coeff_translate_eq, New.mem_of_forall_monomial_mem, New.wellFounded_lt_of_monotone_finsupp}

\begin{proof}
Put $\psi_u=X_u^{\kappa_u}-g_u$, which vanishes at all the points, and $b_{\alpha,\gamma}=X^\alpha\psi^\gamma$. \emph{Division.} If $\mathrm{cost}(\alpha)+\abs\gamma\le R$, then $b_{\alpha,\gamma}$ is a combination of the $b_{\beta,\gamma'}$ with $\beta<\kappa$ entrywise and $\mathrm{cost}(\beta)+\abs{\gamma'}\le R$: by induction on the cost, if $\alpha_u\ge\kappa_u$ write $X^\alpha=X^{\alpha-\kappa_ue_u}(\psi_u+g_u)$; the first term raises $\abs\gamma$ by $1$ and lowers the
cost by $1$, and the second replaces $X_u^{\kappa_u}$ by monomials of cost below $1$. \emph{Jets.} Let $J$ send a polynomial to its jets of order below $d$ at the points, the coefficients of degree below $d$ after translating each point to $0$. As the points are distinct, $J$ is onto, and $b_{\alpha,\gamma}$ with $\abs\gamma\ge d$ lies in its kernel. By division every polynomial lies in the span of the $b_{\beta,\gamma}$ with $\beta<\kappa$,
$\abs\gamma<d$, plus the kernel of $J$; so the images under $J$ of these products span the space of jets, whose dimension is the number of points times the number of $\gamma$ with $\abs\gamma<d$, at least their number. Hence they are linearly independent. \emph{Conclusion.} If all monomials of $f$ cost less than $d$, division keeps $f$ in the span of these products, as costs are nonnegative; and $J(f)=0$, so $f=0$.
\end{proof}

\begin{theorem}[Depth]\label{thm:depth}
Over a field of characteristic $p$, with $0<2r\le k$, for every $M$
\[
  \sum_{1\le\delta\le M}\dim\mathcal D_\delta\le c_{\rm div}\cdot\#\{\text{exponents}\},\qquad c_{\rm div}=Nn\bigl(P^{-2r}+r^2/(kP)\bigr).
\]
\end{theorem}
\lean{New.FrobeniusCycle.sum_finrank_deepForms_le, New.FrobeniusCycle.exists_le_weight_of_mem_deepForms, New.FrobeniusCycle.divisorConstant, New.FrobeniusCycle.divisorConstant_map, New.mul_sum_exponentOf, New.finrank_le_card_of_forall_exists_ne_zero, New.FrobeniusCycle.sum_deepIndicator_div_le, New.FrobeniusCycle.deepIndicator_eq_zero_or_eq_one, New.FrobeniusCycle.sum_deepIndicator, New.FrobeniusCycle.exists_div_two_eq_and_isEven_sub, New.FrobeniusCycle.residue_eq_of_embedding_eq, New.FrobeniusCycle.deepOrder, New.FrobeniusCycle.prod_deepOrder_le, New.FrobeniusCycle.letterRep_mulVec_eq_zero_of_mem_deepForms, New.FrobeniusCycle.map_polyOfCoeffs_mem_pow_of_mem_deepForms, New.FrobeniusCycle.specializeShallow, New.FrobeniusCycle.specializeShallow_injective, New.FrobeniusCycle.specializeShallow_polyOfCoeffs_ne_zero, New.FrobeniusCycle.exists_eq_of_mem_support_specializeShallow, New.det_X_pow_ne_zero, New.FrobeniusCycle.entryRow, New.FrobeniusCycle.entryCol, New.FrobeniusCycle.entryCoeff, New.FrobeniusCycle.lowPowerForms, New.FrobeniusCycle.single_mem_lowPowerForms_of_ne_zero, New.FrobeniusCycle.single_zero_mem_lowPowerForms, New.FrobeniusCycle.mem_lowPowerForms, New.FrobeniusCycle.entryFormValue, New.FrobeniusCycle.entryFormValue_pow, New.FrobeniusCycle.exists_specializeShallow_polyAction_X_eq_sub, New.exists_eval_eq_dotProduct_of_mem_span, New.FrobeniusCycle.exists_eval_entryFormValue_eq_dotProduct, New.FrobeniusCycle.exists_eval_entryFormValue_eq_pow_deepOrder, New.FrobeniusCycle.entryFormValue_injective, New.FrobeniusCycle.specializeShallow_polyOfCoeffs_mem_vanishingIdeal_pow}

\begin{proof}
Write $k=2r+m'$. A variable $(b,s)$ is \emph{deep} if $s$ is even and $b\ge r$, or $s$ is odd and $b<r$; even and odd letters alternate, so each index is deep in $N/2$ letters. By definition $F\in\mathcal D_\delta$ when every translate of $F$
has only monomials of degree at least $\delta$ in the deep variables.

\emph{Specialisation.} Let $L$ be a field containing the polynomials over $K$ in all variables. The map that keeps the deep variables and reads the constants and the shallow variables in $L$ is injective on polynomials, so a nonzero $F$ stays
nonzero as a polynomial $f$ in the deep variables over $L$, and each monomial of $f$ is the deep part of a monomial of $F$.

\emph{Many zeros.} The \emph{positions} are the pairs $t=(a,l)$ with $a<r$ and $l\le m'$, placed in the row $a$ and the column $c_t=a+r$ if $l=0$ and $c_t=k-l\ge2r$ otherwise. For residues $y=(y_t)$ let $A$ be the matrix with lifts of the $y_t$ at the positions
and $0$ elsewhere. Its nonzero entries lie in rows $<r$ and columns $\ge r$, so $A^2=0$ and $(1+A)^{-1}=1-A$. The translate of an even variable $X_{(b,s)}$ by $(1+A)^{-1}$ is $X_{(b,s)}-\sum_c\iota_s(A_{cb})X_{(c,s)}$, with $c<r$ in the sum, and that of an
odd variable is $X_{(b,s)}+\sum_c\iota_s(A_{bc})X_{(c,s)}$, with $c\ge r$; in both cases a deep variable $X_v$ becomes $X_v-z_v(y)$, where $z_v(y)$ is a linear form in the twists $\iota_s$ of the lifts whose coefficients are shallow variables (up to sign).
Let $G$ be the translate of $F$ by $1+A$; then $F$ is the translate of $G$ by $(1+A)^{-1}$, and the specialisation sends every deep variable of this translate into the ideal of the point $z(y)$. As $G$ has only monomials of deep degree at least $\delta$, the
specialised $F$ lies in the $\delta$-th power of this ideal: $f$ vanishes to order at least $\delta$ at $z(y)$. Distinct residues give distinct points, because each $\iota_i$ of a lift is the value at $z(y)$ of a polynomial (next paragraph), and the residue of an
element is determined by its image under $\iota_i$.

\emph{Small leading powers.} Give the deep variable $v=(b,s)$ the degree $\kappa_v=P^{2r}$ if $b\ge2r$ and $\kappa_v=P$ if $b<2r$. In characteristic $p$, raising to a power $P^j$ is additive and $\iota_s(w)^{P^j}=\iota_{s+j}(w)$, so $z_v^{P^j}$ is a linear form in
the $\iota_{s+j}$ of the lifts, with the $P^j$-th powers of the coefficients of $z_v$. Fix a letter $i$ and consider the coefficient vectors of the $z_v^{P^j}$ with $s+j=i$ and $P^j<\kappa_v$; they span all vectors indexed by the positions. Indeed, at a position $(b,l)$
with $l\ne0$ the deep variables $(k-l,s)$ with $s$ even have $\kappa=P^{2r}$, and $z_{(k-l,s)}=\sum_{a<r}\iota_s(y_{(a,l)})X_{(a,s)}$; the $r$ shifts $j<2r$ with $i-j$ even give an $r\times r$ system with matrix $(X_{(a,i-j)}^{P^j})_{j,a}$, whose determinant
is a signed sum of distinct monomials, as the exponents $P^j$ are distinct, hence nonzero over $L$. At a position $(b,0)$ take $j=0$ and a deep variable of the letter $i$ whose form involves $y_{(b,0)}$; its other entries lie at positions with $l\ne0$, already in the
span. Hence every linear form in the $\iota_i(y_t)$ is the value at $z(y)$ of a polynomial, independent of $y$, whose monomials are products of powers $z_v^e$ with $e<\kappa_v$; with the variable $v$ of cost $1/\kappa_v$ these monomials cost less than $1$.
In particular $z_v^{\kappa_v}$, a linear form in the $\iota_{s+J}$ of the lifts for $\kappa_v=P^J$, agrees at every point with such a polynomial. The product of the $\kappa_v$ is $(P^{2r})^{m'N/2}P^{2r\cdot N/2}=q^{rm'}q^r$, the number $q^{r(m'+1)}$ of families of residues at the
positions. By \cref{lem:zeros-cost}, $f$ has a monomial of cost at least $\delta$; for $F$ this is a monomial of weight at least $\delta$ for the costs $P^{-2r}$ of the deep variables with $b\ge2r$, $P^{-1}$ of the other deep variables and $0$ of the
shallow ones.

\emph{Counting.} If every nonzero member of a space of functions is nonzero somewhere on a set $S$, the dimension is at most $\#S$, since the restriction to $S$ is injective. With $S$ the exponents of weight at least $\delta$,
$\dim\mathcal D_\delta\le\#\{\beta:\mathrm{weight}(\beta)\ge\delta\}$. An exponent is counted for at most $\mathrm{weight}(\beta)$ values $\delta\ge1$, so $\sum_{1\le\delta\le M}\dim\mathcal D_\delta\le\sum_\beta\mathrm{weight}(\beta)$. Exchanging two indices permutes the
exponents, so each variable has mean exponent $n/k$ over all exponents, and $\sum_\beta\mathrm{weight}(\beta)$ is $\#\{\text{exponents}\}\cdot n/k$ times the sum of the costs of all variables. At most $k$ indices have $b\ge2r$ and $2r$ have $b<2r$, each deep in
$N/2$ letters, so the costs add up to at most $\frac N2(kP^{-2r}+2rP^{-1})\le N(kP^{-2r}+r^2P^{-1})$. Hence
\[
  \sum_\beta\mathrm{weight}(\beta)\le\#\{\text{exponents}\}\cdot\frac nk\,N\Bigl(\frac k{P^{2r}}+\frac{r^2}P\Bigr)=c_{\rm div}\#\{\text{exponents}\}.\qedhere
\]
\end{proof}

\subsection{Averaging}\label{ss:averaging}
A monomial in the entries of a matrix is \emph{bad} if its row weight $\sum\alpha_{ij}\rho_i$ exceeds a threshold.

\begin{proposition}[An invariant average]\label{prop:invariant-average}
Let $O$ be a valuation domain of characteristic $0$ in which $p$ is not a unit, $\iota\colon W\to O$ with residue field of at least $D+k$ elements, $D<p^f$, $L$ a
Levi subgroup and $\rho$, $t$ weights and a threshold. There is a linear form $I$ on polynomials in the entries of a $k\times k$ matrix, invariant under
conjugation by $L(W)$, vanishing on bad monomials, and congruent modulo any ideal $J$ to $p^{k^2f}\psi(1)$ on every $\psi$ of degree at most $D$ whose conjugates have
their bad coefficients in $J$.
\end{proposition}
\lean{New.Average.exists_isAverage, New.Average.IsAverage, New.Average.exists_isAdjointWeight, New.Average.IsAdjointWeight, New.Average.cast_choose_dvd_pow, New.Average.cast_multinomial_dvd_pow, New.Average.prod_factorial_mul_coeff_linSubst, New.Average.coeff_linSubst_monomial_eq_zero, New.Average.conjSubst, New.Average.conjSubst_diagGL_X, New.Average.evalAtOne, New.Average.evalAtOne_apply, New.Average.evalAtOne_conjSubst, New.Average.prod_zpow_eq_zpow_sum, New.Average.conjSubst_diagGL_zpow_monomial, New.Average.apply_monomial_eq_zero_of_weight_ne, New.Average.map_C_mul_mul_C, New.Average.eq_top_of_forall_linearMap_residueField_eq_zero, New.Average.eq_top_of_eval_monomial, New.Average.leviGeneric, New.Average.leviTensor, New.Average.schurMap, New.Average.leviMonomialValues, New.Average.scaledCoeff, New.Average.dualOperator, New.Average.tensorOrbit, New.Average.largeWeightSubmodule, New.Average.finite_largeWeightSubmodule, New.Average.tensorOrbit_apply, New.Average.schurMap_mulVec_single_mem_largeWeightSubmodule, New.Average.leviTensor_apply, New.Average.scaledCoeff_apply, New.Average.dualOperator_apply, New.Average.weight_eq_of_coeff_leviTensor_ne_zero, New.Average.isHomogeneous_leviTensor, New.Average.schurMap_apply_monomial, New.Average.schurMap_aeval, New.Average.leviGeneric_map_eval, New.Average.schurMap_leviMonomialValues, New.Average.dualOperator_monomial, New.Average.dualOperator_monomial_mulVec_single_eq_zero, New.Average.trace_leviTensor, New.Average.trace_dualOperator_monomial, New.Average.ite_inv_mul_eq_of_mem_levi, New.Average.leviGeneric_map_linSubst_transpose, New.Average.dualOperator_conjSubst, New.Average.schurMap_leviMonomialValues_mul, New.Average.schurMap_leviMonomialValues_inv_mul, New.Average.isHomogeneous_det_leviGeneric, New.Average.eq_top_of_schurMap_eq_leviMonomialValues, New.Average.largeWeightSubmodule_le_of_forall_leviMonomialValues, New.Average.schurMap_mem_largeWeightSubmodule, New.Average.largeWeightRep, New.Average.coe_largeWeightRep_apply, New.Average.trace_mem_of_forall_mem_smul_top, New.Average.largeWeightTrace, New.Average.largeWeightTrace_apply, New.Average.averagePart, New.Average.averagePart_apply, New.Average.averagePart_conjSubst, New.Average.range_dualOperator_monomial_le, New.Average.dualOperator_mulVec_single_mem_smul, New.Average.dualOperator_mulVec_mem_smul, New.Average.free_largeWeightSubmodule, New.Average.averagePart_monomial_eq_zero_of_lt, New.Average.largeWeightTrace_mem, New.Average.sum_trace_dualOperator, New.linSubst, New.kroneckerPi, New.fockPairing}

\begin{proof}
\emph{Adjoint weights.} An integer $u$ prime to $p$ is a unit of $O$: in the valuation domain one of $u$, $p$ divides the other, $p\mid u$ is excluded by a relation $1=au+bp$, and then $u\mid p$ gives $u\mid1$. A binomial coefficient $\binom nj$ with
$n<p^f$ is $p^v$ times such an integer, and $v\le f$ by Kummer's theorem, $v$ being the number of carries when $j$ and $n-j$ are added in base $p$; so it divides $p^f$ in $O$. A multinomial coefficient with at most $k^2$ parts and total degree below
$p^f$ is a product of at most $k^2$ such binomial coefficients, so it divides $p^{k^2f}$. Put $\eta_\gamma=p^{k^2f}/\binom{\abs\gamma}\gamma$ in degree below $p^f$ and $\eta_\gamma=0$ otherwise. For the form $\langle x^\alpha,x^\alpha\rangle=\alpha!$ on polynomials, with distinct
monomials orthogonal, the linear substitutions by a matrix and by its transpose are adjoint: written out for two monomials this is $\alpha!\,[x^\alpha]A\cdot x^\beta=\beta!\,[x^\beta]A^{\rm T}\cdot x^\alpha$, which follows from the multinomial theorem. Substitutions keep the degree, and
$\eta_\gamma=p^{k^2f}\gamma!/\abs\gamma!$ is $\gamma!$ times a constant of degree $\abs\gamma$, so the same adjointness holds for the diagonal form $\langle x^\gamma,x^\gamma\rangle=\eta_\gamma$.

\emph{The Schur algebra.} Let $U=(O^k)^{\otimes d}$, with basis tensors indexed by multi-indices $i\colon\{1,\dots,d\}\to\{1,\dots,k\}$, and let $T$ be the $d$-th tensor power of the transposed generic block matrix, whose entry at $(i,j)$ is the monomial
$\prod_lX_{j_li_l}$ when $i_l$ and $j_l$ lie in the same block for all $l$, and $0$ otherwise. The \emph{Schur algebra} of $L$ in degree $d$ consists of the matrices obtained by applying a linear form on the monomials of degree $d$ to the entries of $T$;
at the point $a\in L(W)$, evaluation gives $\iota(a)^{\otimes d}$. The points of $L(W)$ span the Schur algebra when the residue field has at least $d+k$ elements. By Nakayama's lemma it suffices that a form $\Phi$ of degree $d$ over the residue field
that vanishes at all points of $L$ with unit determinant is zero; $\Phi\cdot\det$ is a form of degree $d+k$ that vanishes at all points over the residue field, which has at least $d+k$ elements, so it is zero, and $\det\ne0$ gives $\Phi=0$
\cite{Green1980}. Consequently a submodule stable under all $\iota(a)^{\otimes d}$ is stable under the Schur algebra, and products of points are points.

\emph{The dual operator.} For a polynomial $\psi$ let $\psi^\sharp_d$ be the element of the Schur algebra obtained from the linear form $\alpha\mapsto\eta_\alpha[x^\alpha]\psi$ on the monomials of degree $d$: its entry at $(i,j)$ is $\eta_\alpha$ times the coefficient in $\psi$
of $\alpha=\prod_lX_{j_li_l}$ when the indices lie in the same blocks, and $0$ otherwise. By adjointness, moving the substitution onto the entries of $T$, the conjugate $\psi(\iota(a)^{-1}X\iota(a))$ has the dual operator
$\iota(a)^{\otimes d}\,\psi^\sharp_d\,\iota(a^{-1})^{\otimes d}$ for $a\in L(W)$. The trace of $\alpha^\sharp_d$ for a monomial $\alpha$ of degree $d$ is $\eta_\alpha$ times the number of multi-indices $i$ with $\prod_lX_{i_li_l}=\alpha$, which is the multinomial coefficient of
$\alpha$ when $\alpha$ is diagonal and $0$ otherwise; so $\operatorname{tr}\alpha^\sharp_d=p^{k^2f}\alpha(1)$ for $d<p^f$, and summing over $d\le D$ and the monomials of $\psi$, $\sum_{d\le D}\operatorname{tr}_U\psi^\sharp_d=p^{k^2f}\psi(1)$ when $\psi$ has degree at most $D<p^f$.

\emph{The average.} The weight of a basis tensor $j$ is $\sum_l\rho_{j_l}$. Let $U_+\subseteq U$ be the submodule generated under the Schur algebra by the basis tensors of weight above $t$. It is finitely generated, being a finite sum of images of $U$, and torsion
free, hence free over the valuation domain $O$; by the previous paragraph it is stable under the Schur algebra, and $L(W)$ acts on $U$ and on $U_+$ by automorphisms. Put
\[
  I(\psi)=\sum_{d\le D}\bigl(\operatorname{tr}_U\psi^\sharp_d-\operatorname{tr}_{U_+}\psi^\sharp_d\bigr).
\]
\emph{Invariance.} The dual operator of a conjugate is the conjugate of $\psi^\sharp_d$ by $\iota(a)^{\otimes d}$, which is an automorphism of $U$ and of $U_+$; traces are invariant under such conjugation.

\emph{Bad monomials.} The operator $\alpha^\sharp_d$ kills every basis tensor $j$ whose weight differs from the row weight of $\alpha$, since a nonzero entry at $(i,j)$ requires $\alpha=\prod_lX_{j_li_l}$. If $\alpha$ is bad, $\alpha^\sharp_d$ therefore maps $U$ into $U_+$:
the basis tensors it does not kill have weight above $t$, and their images under an element of the Schur algebra lie in $U_+$. Over the field of fractions, choose a complement of $U_+$ in $U$; in a basis adapted to it, $\alpha^\sharp_d$ is block triangular with zero block on the
complement, so its traces on $U$ and on $U_+$ agree, and $I(\alpha)=0$.

\emph{The congruence.} Let the bad coefficients of all conjugates of $\psi$ lie in $J$. By density, $U_+$ is spanned by the tensors $\iota(a)^{\otimes d}e_j$ with $a\in L(W)$ and $j$ of weight above $t$. With $\varphi$ the conjugate of $\psi$ by $a^{-1}$,
$\psi^\sharp_d\iota(a)^{\otimes d}e_j=\iota(a)^{\otimes d}\varphi^\sharp_de_j$, and $\varphi^\sharp_de_j$ is a combination of the $\alpha^\sharp_de_j$ over the monomials $\alpha$ of row weight equal to the weight of $j$, which are bad, with coefficients in $J$; each $\alpha^\sharp_de_j$ lies in
$U_+$. Hence $\psi^\sharp_d$ maps $U_+$ into $JU_+$, as $\iota(a)^{\otimes d}$ keeps $JU_+$. An endomorphism of a finite free module with values in $J$ times the module has its trace in $J$, so $\operatorname{tr}_{U_+}\psi^\sharp_d\in J$ and
$I(\psi)\equiv\sum_{d\le D}\operatorname{tr}_U\psi^\sharp_d=p^{k^2f}\psi(1)$ modulo $J$.
\end{proof}

\begin{proposition}[The averaging map]\label{prop:averaging-map}
Let $p$ be a non-unit of the valuation domain $O$ of characteristic $0$, $r=a+1$, $N=2\ell$ and $Nk(\ell+2)n+n+k<P^\ell$, and let $(b,b')$ be an edge pairing. For every $c$
there is a matrix $\mathrm{Av}$ such that no block diagonal translate of $\mathrm{Av}\,h$ has a term of defect above $9kc$ modulo $w^c$, and
$\langle\mathrm{Av}\,h,h'\rangle\equiv p^{Nc_0}\langle h,h'\rangle\pmod{w^c}$ for all $h$ and all $h'\in\mathcal M_{\rm all}$ of the dual edge.
\end{proposition}
\lean{New.FrobeniusCycle.exists_average_mem_defectConditions_and_dvd_sub, New.FrobeniusCycle.partialAverage, New.FrobeniusCycle.partialAverage_empty, New.FrobeniusCycle.partialAverage_univ_mulVec_mem_defectConditions, New.FrobeniusCycle.pow_dvd_pairing_partialAverage_insert_sub, New.FrobeniusCycle.contractOtherCopies, New.FrobeniusCycle.map_contractOtherCopies, New.FrobeniusCycle.map_contractOtherCopies_one, New.FrobeniusCycle.conjSubst_contractOtherCopies_one, New.FrobeniusCycle.contractOtherCopies_one_mem_restrictTotalDegree, New.FrobeniusCycle.abs_weight_div_sub_defect_le, New.FrobeniusCycle.lt_weight_and_lt_defect_of_not_dvd_coeff_contractOtherCopies, New.tensorDual, New.tensorDual_prod_rename, New.tensorDual_monomial, New.tensorDual_eq_sum, New.tensorDual_evalAtOne, New.tensorDualExcept, New.map_tensorDualExcept, New.exists_of_not_dvd_coeff_tensorDualExcept, New.tensorDualExcept_mem_restrictTotalDegree, New.FrobeniusCycle.frobContraction, New.FrobeniusCycle.frobContraction_evalAtOne, New.FrobeniusCycle.letterRep_mul_frobContraction, New.map_eq_sum_coeff_mul, New.dvd_map_of_forall_monomial}

\begin{proof}
\emph{Contractions.} Substitute $N$ generic matrices, one copy for each letter, in the operator of \cref{ss:frobenius-factors}, and for a set $J$ of copies let $\mathrm{Av}_J$ apply the average $I_j$ of \cref{prop:invariant-average} in the copies $j\in J$ and $p^{c_0}$ times the evaluation at $1$ in the others. At the identity matrices the substitution operator is $1$, so $\mathrm{Av}_\emptyset=p^{Nc_0}$, and $\mathrm{Av}=\mathrm{Av}_{\rm all}$.
The averages are taken for the Levi subgroup of the blocks $r$, $k-r$, the weights $\rho=e_r-e_a$ and the threshold $2c^*P^\ell$, $c^*=3kc$; they exist because the degree in one copy is at most $Nnk(\ell+2)P^\ell$, which is small against the size of the residue field.

\emph{Weight and defect in one copy.} For $g$ block diagonal, the translate by $g$ of $\mathrm{Av}\,h$ is the average $I_j$ applied to the polynomial that remains in the copy $j$ after the forms are applied in the other copies, in the frame $g$; the change of frame conjugates the remaining copy, under which $I_j$ is invariant. Let a coefficient at $\alpha$ of this polynomial in its row $\beta$ not be divisible by $w^c$. An invariant form
kills the monomials whose row and column weights differ, so the copies other than $j$ contribute nothing to the weight, and by \cref{lem:weight-defect} the row weight of $\alpha$ over $P^\ell$ is within $c^*$ of $\mathrm{def}_{j+\ell}(\beta)$. Hence a defect above $3c^*$ makes $\alpha$ bad, and a bad $\alpha$ forces a defect above $c^*$.

\emph{First property.} Modulo $w^c$, the polynomial that remains in the copy $j$, in a row $\beta$ of defect above $3c^*$ at the letter $j+\ell$, has only bad monomials, on which $I_j$ vanishes; so $w^c$ divides the coefficient of $\rho(g)\mathrm{Av}\,h$ at $\beta$.

\emph{Second property.} Adding one copy $j$ to $J$ changes the pairing with $h'\in\mathcal M_{\rm all}$ by $(I_j-p^{c_0}\mathrm{ev}_1)\psi$, where $\psi$ is the pairing of $h'$ with the polynomials that remain in the copy $j$. By \cref{prop:invariant-average} it suffices that the bad coefficients of the conjugates of $\psi$ are divisible by $w^c$. Such a coefficient is a combination, with the coefficients of the remaining polynomials in the frame $g$
as scalars, of pairings of $h'$ with translates of monomials $e_\beta$, and a nonzero scalar at a bad monomial forces $\mathrm{def}(\beta)>c^*$; by \cref{prop:edges}(c) these pairings are divisible by $w^c$. Adding the differences along a chain of subsets from $\emptyset$ to all copies gives $\langle\mathrm{Av}\,h,h'\rangle\equiv p^{Nc_0}\langle h,h'\rangle$ modulo $w^c$.
\end{proof}

\begin{proposition}[Conditions at an edge]\label{prop:edge-condition}
Let $p$ be a non-unit of $O$, the degree be large (\cref{def:large-degree}), $(b,b')$ an edge pairing and $c=5Nc_0$. There are a module $\mathcal C$ containing
$\mathcal M_{\rm all}$ and $w^c O^{\rm exp}$, a matrix $\mathrm{Av}$ with values in $\mathcal C$ that paired against $\mathcal M_{\rm all}$ is multiplication by $p^{Nc_0}$ modulo $w^c$, and a space $S$ over
the residue field containing the reductions of the $h$ with $w^{c-1}h\in\mathcal C$, with $[\GL_k(W):\text{parahoric}]\dim S\le(1+\theta)\#\{\text{exponents}\}$.
\end{proposition}
\lean{New.FrobeniusCycle.exists_isEdgeCondition, New.FrobeniusCycle.IsEdgeCondition, New.FrobeniusCycle.mem_translatesIn_of_pow_smul_mem, New.FrobeniusCycle.sqrtPrime_mem_maximalIdeal, New.FrobeniusCycle.charP_residueField, New.FrobeniusCycle.congruencePrecision}

\begin{proof}
Let $\mathcal C$ be the defect conditions modulo $w^c$ with threshold $9kc$ along $(r-1,r)$, $S$ the defect conditions over the residue field with threshold $3t$, $t=3kc$, and $\mathrm{Av}$ the averaging map of \cref{prop:averaging-map}; its hypothesis $Nk(\ell+2)n+n+k<P^\ell$ for $N=2\ell$ follows from the large degree, as $P^\ell=\sqrt q\ge n^2$ and $n\ge(Nk)^2+2$. Then $\mathcal M_{\rm all}\subseteq\mathcal C$ by \cref{prop:edges}(c),
multiples of $w^c$ lie in $\mathcal C$, the values of $\mathrm{Av}$ lie in $\mathcal C$ and its pairing property holds by \cref{prop:averaging-map}. If $w^{c-1}h\in\mathcal C$, the bad coefficients of the translates of $w^{c-1}h$ are divisible by $w^c$, so those of $h$ lie in the ideal generated by $w$, which lies in the maximal ideal since $p$ is not a unit; the reduction of $h$ lies in $S$. The residue field of $O$
has characteristic $p$, and the dimension bound is \cref{thm:defect-count} with $t=3kc\ge2(k+1)$, using $8Nk(3kc)P^{2r}\le\theta n$, a consequence of the size conditions: with $u=Nk\log q\ge27Nk$ the left side is at most $180Nk^3uP^{2r}$, and $(u/\theta)^5P^{3r}\le n$.
\end{proof}

\begin{definition}[Large degree]\label{def:large-degree}
For a Frobenius cycle, a rank $k$, a degree $n$, a block size $r$ and a proportion $\theta$, the degree is \emph{large} if $0<r$, $2r\le k$, $0<\theta\le1$, $n^4\le q$ and
$(Nk\log q/\theta)^5P^{3r}\le n$.
\end{definition}
\lean{New.FrobeniusCycle.IsLargeDegree, New.FrobeniusCycle.IsLargeDegree.two_le_rank, New.FrobeniusCycle.IsLargeDegree.four_le_mul, New.FrobeniusCycle.IsLargeDegree.mul_log_le_div, New.FrobeniusCycle.IsLargeDegree.mul_pow_le_degree, New.FrobeniusCycle.IsLargeDegree.twenty_seven_le_log_q, New.FrobeniusCycle.IsLargeDegree.mul_degree_add_lt_P_pow, New.FrobeniusCycle.IsLargeDegree.one_lt_degree, New.FrobeniusCycle.IsLargeDegree.degree_lt_q, New.FrobeniusCycle.IsLargeDegree.mul_log_pow_mul_le, New.FrobeniusCycle.IsLargeDegree.multinomialExponent_mul_le_degree, New.FrobeniusCycle.IsLargeDegree.mul_multinomialExponent_le_divisorConstant, New.FrobeniusCycle.IsLargeDegree.mul_defectThreshold_le_mul_degree, New.FrobeniusCycle.two_le_mul_multinomialExponent, New.FrobeniusCycle.multinomialExponent_le_mul_log, New.FrobeniusCycle.congruencePrecision_le_mul_log, New.FrobeniusCycle.divisorConstant_nonneg}

Let $X$ represent the classes of pairs of a $W$-lattice of rank $k$ and a free $O$-module with basis indexed by $H$, under a group acting freely. The \emph{edge
coordinates} record, for an edge $(x,b)$ into $x$, the representative of its origin, a basis change $g$ at the origin, a basis change at the terminus and the
transition matrix on $O^H$; an edge is determined by its origin and the parahoric coset of ${}^tg$. The \emph{edge Hecke operator} on functions $F\colon X\to O^I$,
$I=\{\text{exponents}\}\times H$, is
\[
  (AF)(x)=\sum_{b}\bigl({}^t(\rho(g_{(x,b)})\Delta^2\rho(g'_b))\otimes\mathrm{transition}_{(x,b)}\bigr)F(\mathrm{origin}(x,b)),
\]
$p^{Nn/2}$ times the sum of the values at the origins carried to $x$.
\lean{New.EdgeCoordinates, New.FrobeniusCycle.edgeHeckeOperator, New.FrobeniusCycle.edgeHeckeOperator_apply, New.FrobeniusCycle.depthPower, New.EdgeCoordinates.surjective_origin_originBasisChange}

\begin{theorem}[Elementary divisors]\label{thm:elementary-divisors}
Let $O$ be a valuation domain of characteristic zero, $T$ a Frobenius cycle with $p$ not a unit of $O$, and let the degree be large. Let $f$ be a linear map from the
functions $X\to O^I$ to a module $M$ and $Y\in\End M$ with $Yf=fA$. Then $Y$ keeps $L=f(O^{X\times I})$, and for every $m$ the colength of $YL+p^mL$ in $L$ divides $p^l$ for
some $l\le(3c_{\rm div}+\theta m)\,\#X\,\#I$. If $O$ is a discrete valuation ring, the length of $L/(YL+p^mL)$ is at most $l$ times that of $O/p$.
\end{theorem}
\lean{New.FrobeniusCycle.elementary_divisors, New.FrobeniusCycle.elementary_divisors_length, New.exists_elementary_divisors_mod_summand, New.valuedIn, New.mem_valuedIn, New.card_add_card_le_mul_finrank, New.smul_top_le_of_le_sup_smul_top, New.exists_finset_card_le_smul_top_le_sup_span, New.colengthDvd_mul_mul_of_smul_top_le, New.regroup, New.regroup_apply, New.regroup_surjective, New.edgewise, New.edgewise_mul, New.edgewise_mulVec, New.pairingMap, New.nearInverse, New.pairingMap_mul_nearInverse_apply, New.FrobeniusCycle.IsEdgePairing.transpose_mul_diagonal_mul, New.FrobeniusCycle.IsEdgePairing.edgeHeckeOperator_regroup, New.FrobeniusCycle.IsLargeDegree.exists_basis_det_dvd, New.FrobeniusCycle.IsEdgePairing.pairingMap_mul_nearInverse_one, New.FrobeniusCycle.IsEdgeCondition.pow_dvd_mul_sub_smul_one, New.FrobeniusCycle.IsEdgeCondition.exists_finset_smul_top_le_range_sup_span, New.FrobeniusCycle.exists_colengthDvd_range_pairingMap_mul_edgeRestriction}

\begin{proof}
\emph{Factorisation.} Let $\Delta$ be the depth scaling and $b$ the weights of an edge pairing (\cref{prop:edges}(b)). By the adjointness $(\Delta\rho(\gamma))^{\mathsf T}\mathrm{diag}(b)\Delta\rho({}^tg)=(\rho(g)\Delta^2\rho(\gamma))^{\mathsf T}\mathrm{diag}(b)$, on vectors multiplied by $b$ the operator $A$ is the composite of the restriction to edges, $\phi\mapsto(e\mapsto\Delta\rho(g_e)\phi(\mathrm{origin}\,e))$, with the adding map $\mathrm{Add}$, which pairs a function on
edges with the functions restricted to the dual edges (the edges into $x$ read from the dual lattices): at $(x,i)$ both sides are sums over the edges into $x$, term by term.

\emph{Two ends.} Every pair of a point of $X$ and a parahoric coset occurs among the edges, as an edge is determined by its origin and the parahoric coset of its basis change, the map being injective on a finite set; so it does among the dual edges. By \cref{prop:edges}(d) and \cref{thm:depth} (over the residue field of $O$, of characteristic $p$), the restriction is $Qd$ and the dual
restriction is $Q'd'$, with $Q$, $Q'$ bases of the functions that depend only on the origin and $\det d$, $\det d'$ dividing $w^{l}$, $l\le c_{\rm div}\,\#X\,\#\mathrm{exp}$ per basis vector of $O^H$.

\emph{Near inverse.} Let $\mathrm{Inv}$ apply the transpose of the left inverse $R'$ of $Q'$ and then, at each edge, the inverse transition, multiplication by $b'$ and the averaging map. With $1$ in place of the averaging map this is a right inverse of $\mathrm{Add}$ up to $p^{Nc_0}$, because $bb'=p^{Nc_0}$; with the averaging map, the entry of $\mathrm{Add}\circ\mathrm{Inv}$ is a sum over the edges of pairings of $\mathrm{Av}$ against the
columns of $Q'$, whose values lie in $\mathcal M_{\rm all}$, so by \cref{prop:edge-condition} $\mathrm{Add}\circ\mathrm{Inv}\equiv p^{2Nc_0}$ modulo $w^c$ entrywise; and the values of $\mathrm{Inv}$ satisfy the conditions $\mathcal C$.

\emph{Few generators.} By elementary divisors modulo the direct summand $\operatorname{im}Q$ there are an invertible $U$ and scalars $t_j$ with $\operatorname{im}Q+\operatorname{im}\mathrm{Inv}=\operatorname{im}Q+\operatorname{span}(t_jU_j)$, the left inverse of $Q$ killing the $U_j$ with $t_j\ne0$ (take a Smith form of the part of $\mathrm{Inv}$ in the complement $\ker R$). At the indices with $u=w^{c-1}\mid t_j$ the vector $t_jU_j$ is a
multiple of $u$; at the others $0\ne t_j\mid u$, and $(u/t_j)\,t_jU_j$ has values in $\mathcal C$, so $U_j$ reduces into $S$ at every edge. The columns of $Q$ and these $U_j$ have dual rows and reduce into $S$, so they are independent modulo the maximal ideal and their number is at most $\#\text{edges}\cdot\dim S=\#X[\GL_k(W):\text{parahoric}]\dim S\le(1+\theta)\#X\#\mathrm{exp}$; as $Q$ has $\#X\#\mathrm{exp}$
columns, at most $\theta\#X\#\mathrm{exp}$ indices are exceptional. Applying $\mathrm{Add}$, and using Nakayama's lemma with $u$ a multiple of $p^{2Nc_0}$ times the non-unit $w$ (as $c-1\ge4Nc_0+1$), $p^{2Nc_0}O^{X\times\mathrm{exp}}$ lies in the span of the image of $\mathrm{Add}\circ Q$ and of these at most $\theta\#X\#\mathrm{exp}$ further vectors.

\emph{Colengths add.} If $a\,O^E$ lies in the span of the image of a matrix $B$ and of a finite set $s$, then the colength of the image of $d'^{\mathsf T}Bd$ plus $zO^E$ divides $\det d'\cdot a^{\#E}\det d\cdot z^{\#s}$. With $B=\mathrm{Add}\,Q$, $a=p^{2Nc_0}$ and $z=p^m$, the exponent of $p$ is at most $c_{\rm div}\#E+2Nc_0\#E+\theta m\#E\le(3c_{\rm div}+\theta m)\#E$, since $Nc_0\le c_{\rm div}$ under the size conditions;
here $\#E=\#X\#\mathrm{exp}$ for each basis vector of $O^H$, so the total is at most $(3c_{\rm div}+\theta m)\#X\#I$. Carry the colength along $f$: $Yf=fA$, so $YL+p^mL=f(\operatorname{im}A+p^mO^{X\times I})$, which has colength dividing $p^l$ in $L$ by \cref{lem:colength}(d), the factored operator being $A$ on vectors multiplied by $b$. Over a discrete
valuation ring this bounds the length of $L/(YL+p^mL)$ by $l$ times that of $O/p$.
\end{proof}

\RPpart{part:spanning}{Spanning: a second moment}
\section{The second moment and the spanning theorem}\label{sec:moment}

Theorem~\ref{thm:B} asks for few translates $\mathfrak p_s$, $s\in\bar G$, whose images span almost all of the target. This part proves it by a
second-moment argument. If the Poincar\'e map, normalised, is nearly an isometry on the good part, and the operators $P^*sP$ have, on
average over $s\in\bar G$, a second moment nearly as small as the Cauchy--Schwarz inequality allows, then every subspace of the target has
a small preimage under some translate (\cref{thm:one-translate}), and a greedy choice of translates fills the target
(\cref{thm:few-translates}). The three inputs are: a bound for the dimension of the target, proved by comparing the good forms on $Y_0$
with those on the definite space $W_m$ (\cref{sec:multiplicities}); the near isometry; and the bound for the second moment. The last two
are the \emph{filling theorem}, whose proof by unfolding the Petersson products of Poincar\'e series occupies \cref{sec:bessel}
to \cref{sec:frames}.

In this section, for finite-dimensional complex inner product spaces, the norm $\norm A$ of a linear map is its Hilbert--Schmidt norm:
$\norm A^2=\operatorname{tr}(A^*A)=\sum_i\norm{Ab_i}^2$ for an orthonormal basis $(b_i)$, the sum of the squared moduli of the matrix entries in
orthonormal bases. For a subspace $U$, $\mathrm{pr}_U$ is the orthogonal projection, and $\norm{\mathrm{pr}_U}^2=\dim U$.
\lean{New.hilbertSchmidtVector, New.hilbertSchmidtNorm, New.hilbertSchmidtNorm_nonneg, New.inner_hilbertSchmidtVector, New.hilbertSchmidtNorm_sq_eq_trace, New.hilbertSchmidtNorm_sq_eq_sum, New.hilbertSchmidtNorm_sq_eq_sum_entries, New.hilbertSchmidtNorm_adjoint, New.hilbertSchmidtNorm_le_of_norm_le, New.orthoProj, New.adjoint_orthoProj, New.orthoProj_comp_self, New.hilbertSchmidtNorm_orthoProj_sq, New.hilbertSchmidtNorm_comp_orthoProj_le, New.hilbertSchmidtNorm_orthoProj_comp_sq, New.norm_sq_eq_add_of_isSymmetricProjection, New.hilbertSchmidtNorm_one_sub_mul_comp_sq_le, New.adjoint_rep_of_unitary}

\subsection{One translate}\label{ss:one-translate}
A linear map $A\colon S\to T$ is a \emph{near isometry in mean square} with error $\varepsilon$ if $\norm{A\,\mathrm{pr}_U}^2\ge\dim U-\varepsilon\dim S$ for every subspace
$U\subseteq S$. A family of maps $B_s\colon V\to W$ \emph{spreads} with error $\eta$ if for every subspace $F\subseteq W$, of dimension $\alpha\dim W$, some $B_s$ has
$\dim B_s^{-1}(F)\le((1+\alpha)/2+\eta)\dim V$.
\lean{New.IsNearIsometry, New.IsSpread, New.isNearIsometry_of_hilbertSchmidtNorm_le, New.IsNearIsometry.mono, New.IsNearIsometry.finrank_range_pos, New.IsNearIsometry.proj_comp}

\begin{lemma}\label{lem:near-isometry}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\norm{A^*A-1}^2\le\varepsilon^2\dim S$ with $\varepsilon\ge0$, then $A$ is a near isometry with error $\varepsilon$.
\item If $A$ is a near isometry with error $\varepsilon$ and an orthogonal projection $\mathrm{pr}$ satisfies $\norm{(1-\mathrm{pr})A}^2\le\delta\dim S$, then $\mathrm{pr}\,A$ is
a near isometry with error $\varepsilon+\delta$. For an orthogonal projection $p$ and any $q$, $\norm{(1-pq)A}^2\le\norm{(1-p)A}^2+\norm{(1-q)A}^2$.
\item If $\mathrm{pr}_0B$ is a near isometry with error $\varepsilon<1$ and $S\ne0$, then $\mathrm{pr}_0\ne0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We have
\[
  \norm{A\,\mathrm{pr}_U}^2=\operatorname{tr}(\mathrm{pr}_UA^*A\,\mathrm{pr}_U)=\dim U+\operatorname{tr}\bigl(\mathrm{pr}_U(A^*A-1)\bigr),
\]
and by Cauchy--Schwarz the last trace is at least
\[
  -\norm{\mathrm{pr}_U}\norm{A^*A-1}\ge-\sqrt{\dim U}\,\varepsilon\sqrt{\dim S}\ge-\varepsilon\dim S.
\]
(b) The norm splits as
\[
  \norm{A\,\mathrm{pr}_U}^2=\norm{\mathrm{pr}\,A\,\mathrm{pr}_U}^2+\norm{(1-\mathrm{pr})A\,\mathrm{pr}_U}^2,
\]
and the second term is at most $\norm{(1-\mathrm{pr})A}^2$. For the second claim write $1-pq=(1-p)+p(1-q)$; the two terms have orthogonal ranges, and $\norm{p(1-q)A}\le\norm{(1-q)A}$.
(c) Take $U=S$.
\end{proof}

\begin{theorem}[One translate]\label{thm:one-translate}
Let a finite group $\Gamma$ act unitarily on $T$, let $\mathrm{pr}_0$ be the orthogonal projection on a stable subspace $T_0$, and $B\colon S\to T$. If $\mathrm{pr}_0B$ is a near
isometry with error $\varepsilon\ge0$ and
\[
  \dim T_0\cdot\sum_{s\in\Gamma}\norm{B^*sB}^2\le\#\Gamma\,(1+\varepsilon)(\dim S)^2,
\]
then the maps $\mathrm{pr}_0sB\colon S\to T_0$, $s\in\Gamma$, spread with error $3\varepsilon/2$.
\end{theorem}
\lean{New.isSpread_of_second_moment, New.inner_hilbertSchmidtVector_translate, New.sq_sum_hilbertSchmidtNorm_orthoProj_comp_le}

\begin{proof}
Let $F\subseteq T_0$ have dimension $\alpha\dim T_0$. The vectors $sBB^*s^{-1}$ have Hil\-bert--Schmidt inner products $\langle sBB^*s^{-1},tBB^*t^{-1}\rangle=\norm{B^*s^{-1}tB}^2$,
and $\norm{\mathrm{pr}_FsB}^2=\langle\mathrm{pr}_F,sBB^*s^{-1}\rangle$. By Cauchy--Schwarz,
\[
  \Bigl(\sum_s\norm{\mathrm{pr}_FsB}^2\Bigr)^2\le\norm{\mathrm{pr}_F}^2\Bigl\|\sum_ssBB^*s^{-1}\Bigr\|^2=\dim F\cdot\#\Gamma\sum_s\norm{B^*sB}^2,
\]
which is at most $\alpha\,(\#\Gamma)^2(1+\varepsilon)(\dim S)^2$. Hence some $s$ has
\[
  \norm{\mathrm{pr}_FsB}^2\le\sqrt{\alpha(1+\varepsilon)}\dim S\le\tfrac{1+\alpha+\varepsilon}2\dim S.
\]
Let $U$ be the preimage of $F$ under $\mathrm{pr}_0sB$. On $U$ the maps
$\mathrm{pr}_0sB$ and $\mathrm{pr}_FsB$ agree, and $\mathrm{pr}_0sB=s\,\mathrm{pr}_0B$ is a near isometry with error $\varepsilon$ because $s$ is unitary and commutes with $\mathrm{pr}_0$. Hence
$\dim U-\varepsilon\dim S\le\norm{\mathrm{pr}_0sB\,\mathrm{pr}_U}^2\le\norm{\mathrm{pr}_FsB}^2$, and $\dim U\le(\frac{1+\alpha}2+\frac32\varepsilon)\dim S$.
\end{proof}

\begin{theorem}[Few translates]\label{thm:few-translates}
Let $V$, $W$ be nonzero, $0<\varepsilon<1/16$, and let maps $B_s\colon V\to W$ spread with error $3\varepsilon/2$. Then the images of a set $\Sigma$ of them with
\[
  \#\Sigma\cdot\dim V\le\tfrac52\bigl(1+\log(1/(16\varepsilon))\bigr)\dim W
\]
span a subspace of dimension at least $(1-16\varepsilon)\dim W$.
\end{theorem}
\lean{New.IsSpread.exists_few_le_finrank_iSup_range, New.IsSpread.exists_codim_le, New.IsSpread.exists_codim_le_max, New.finrank_sup_range_add_finrank_comap, New.finrank_biSup_map_le, New.finrank_biSup_range_le}

\begin{proof}
For $F\subseteq W$, $\dim(F+B_sV)+\dim B_s^{-1}F=\dim F+\dim V$. If $F$ misses more than $16\varepsilon\dim W$ dimensions, choose $s$ by spreading with $\alpha=\dim F/\dim W$:
$\dim B_s^{-1}F\le(\frac{1+\alpha}2+\frac32\varepsilon)\dim V$, so adding $B_sV$ adds at least $(\frac{1-\alpha}2-\frac32\varepsilon)\dim V\ge\frac25(1-\alpha)\dim V$ dimensions, since
$\frac32\varepsilon<\frac1{10}\cdot16\varepsilon\le\frac1{10}(1-\alpha)$. The codimension is multiplied by at most $1-\frac{2\dim V}{5\dim W}$. After $l$ greedy steps the missing share
is at most $\max(16\varepsilon,\exp(-2l\dim V/(5\dim W)))$; take $l=\lceil\frac52\log(1/(16\varepsilon))\dim W/\dim V\rceil$ (Wolsey's analysis of the greedy covering
\cite{Wolsey1982}).
\end{proof}

\begin{lemma}[Singular minors]\label{lem:singular-minors}
Let $\pi$ be a representation of a finite group $G$ by $n\times n$ matrices over a field with $q$ elements, $\pi'$ its contragredient, $A_0$, $A_1$ two $n\times m$
matrices, and $\Theta\ge0$ of positive type on $G$. If for every $v\ne0$ the $\Theta$-masses of the stabilisers of $A_0v$ under $\pi$ and of $A_1v$ under $\pi'$ are at most
$Y\ge0$, then
\[
  q\cdot\Theta\{s\in G\mid\det({}^tA_1\pi(s)A_0)=0\}\le2\Theta(G)+q^{m+n/2}Y .
\]
\end{lemma}
\lean{New.card_mul_sum_det_eq_zero_le, New.inner_sum_sum_eq_card_mul, New.norm_sq_sum_tmul_eq_card_mul_sum, New.expect_addChar_dotProduct, New.orthonormal_addChar_div_sqrt, New.inner_addChar_invTranspose_smul_single, New.re_sum_addChar_dotProduct_mul_le, New.card_le_card_filter_vecMul_eq_zero}

The proof rests on a bound for one character sum. Write $x\cdot z=\sum_ix_iz_i$, let $\psi$ be a primitive additive character of the field $k$, and let $\pi'(s)={}^t\pi(s)^{-1}$.

\begin{lemma}[A character sum of positive type]\label{lem:positive-type-sum}
Let $\Theta(a^{-1}b)=\langle u_a,u_b\rangle$ for vectors $u_a$ of a complex inner product space, and let $x,z\in k^n$. If the $\Theta$-masses of the stabiliser of $x$ under $\pi'$ and of $z$ under $\pi$ are at most $Y$,
then
\[
  \re\sum_{s\in G}\psi\bigl(x\cdot\pi(s)z\bigr)\,\Theta(s)\le q^{n/2}\,Y.
\]
\end{lemma}

\begin{proof}
In the space $\ell^2(k^n)$ let $e_\zeta$ be the indicator of the point $\zeta$, and let $\chi_w(\zeta)=q^{-n/2}\psi(-w\cdot\zeta)$; the $e_\zeta$ are orthonormal, and so are the $\chi_w$, since $\sum_\zeta\psi((w'-w)\cdot\zeta)$ is $q^n$ for $w=w'$ and $0$
otherwise. Put
\[
  X_0=\sum_{a\in G}e_{\pi(a)z}\otimes u_a,\qquad X_1=\sum_{a\in G}\chi_{\pi'(a)x}\otimes u_a.
\]
For an orthonormal family $(c_w)$ and any vector $w_0$, $\norm{\sum_ac_{\rho(a)w_0}\otimes u_a}^2=\sum_{a,b}[\rho(a)w_0=\rho(b)w_0]\,\Theta(a^{-1}b)$, and the substitution $b=as$ shows that this is $\#G$ times the $\Theta$-mass of the stabiliser
of $w_0$. Hence $\norm{X_0}^2\le\#G\,Y$ and $\norm{X_1}^2\le\#G\,Y$. On the other hand, the inner product being conjugate linear in the first argument, $\langle\chi_{\pi'(a)x},e_{\pi(b)z}\rangle=q^{-n/2}\psi\bigl((\pi'(a)x)\cdot\pi(b)z\bigr)=q^{-n/2}\psi\bigl(x\cdot\pi(a^{-1}b)z\bigr)$,
as ${}^t\pi(a)^{-1}x\cdot\pi(b)z=x\cdot\pi(a)^{-1}\pi(b)z$; so the substitution $b=as$ gives
\[
  \langle X_1,X_0\rangle=q^{-n/2}\,\#G\sum_s\psi\bigl(x\cdot\pi(s)z\bigr)\Theta(s).
\]
Finally $\re\langle X_1,X_0\rangle\le\norm{X_1}\norm{X_0}\le\frac12(\norm{X_1}^2+\norm{X_0}^2)\le\#G\,Y$.
\end{proof}

\begin{proof}[Proof of \cref{lem:singular-minors}]
For $s\in G$ let $Z_s={}^tA_1\pi(s)A_0$, an $m\times m$ matrix. If $\det Z_s=0$, the left kernel $\{y:{}^tyZ_s=0\}$ contains the $q$ multiples of a nonzero vector, so it has at least $q$ elements. Since $\Theta\ge0$,
\[
  q\cdot\Theta\{s:\det Z_s=0\}\le\sum_s\Theta(s)\,\#\{y\in k^m:{}^tyZ_s=0\}.
\]
By orthogonality of characters, $q^{-m}\sum_{v\in k^m}\psi(w\cdot v)$ is $1$ if $w=0$ and $0$ otherwise; with $w={}^tZ_sy$ the right side is
\[
  q^{-m}\sum_{y,v\in k^m}\ \sum_s\Theta(s)\,\psi\bigl((A_1y)\cdot\pi(s)(A_0v)\bigr).
\]
On the axes the character is $1$: the terms with $y=0$ give $q^{-m}\cdot q^m\,\Theta(G)=\Theta(G)$, and those with $v=0\ne y$ give at most the same. For $y\ne0\ne v$ the inner sum is the sum of
\cref{lem:positive-type-sum} with $x=A_1y$ and $z=A_0v$, whose stabilisers have mass at most $Y$ by hypothesis; its real part is at most $q^{n/2}Y$. There are fewer than $q^{2m}$ such pairs. The left side
is real, so taking real parts,
\[
  q\cdot\Theta\{s:\det Z_s=0\}\le2\Theta(G)+q^{-m}q^{2m}q^{n/2}Y=2\Theta(G)+q^{m+n/2}Y.\qedhere
\]
\end{proof}

\subsection{The spanning theorem}\label{ss:spanning-theorem}
Let $\mathcal P$ be the Poincar\'e map of \cref{def:poincare} for the linear form and archimedean point chosen in \cref{sec:bessel}, and let the source $\mathcal S$ (all source
forms, of dimension $D_X$) carry the standard inner product of its coordinates $(c,i)$, a class and a coordinate of the Bessel function (\cref{ss:poincare-series}). The
\emph{scaled Poincar\'e map} is $P=(\vol J\cdot\nu)^{-1/2}\mathcal P$, with $J$ the principal level and $\nu$ the covolume of its unipotent points. Let
$\deg=\prod_v\deg_v$ be the product of the formal degrees of the Bessel systems at the infinite places, $\mathrm{mass}_r$ the mass of the genus of the standard lattice
of rank $r$, and $\mathcal D_{\rm main}=D_X^2/(\deg\cdot\mathrm{mass}_r)$.
\lean{New.Data.goodPoincare, New.Data.levelRepresentation, New.Data.levelRepresentation_apply, New.Data.inner_levelRepresentation, New.Data.poincareScale, New.Data.poincareScale_pos, New.Data.scaledPoincare, New.mass, New.Data.comap_scaledPoincare_eq_comap_goodPoincare}

\begin{theorem}[Inputs of the spanning theorem]\label{thm:spanning-inputs}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\dimT\le\#\bar G\cdot\deg\cdot\mathrm{mass}_r$.
\item $e_0=g_0\otimes g_1$ is the tensor product of central idempotents $g_i$ of the group algebras of the factors of $\bar G$ above $p_i$, and the coefficient of $1-g_i$ at
the identity has real part at most $b^{-8}/2$.
\item $e_0P$ is a near isometry with error $5b^{-4}$.
\item $\sum_{s\in\bar G}\norm{P^*sP}^2\le(1+9b^{-4})\mathcal D_{\rm main}$; hence $\dimT\sum_s\norm{P^*sP}^2\le\#\bar G(1+9b^{-4})D_X^2$.
\end{enumerate}
\end{theorem}
\lean{New.Data.targetDim_le_card_mul_besselDegree_mul_mass, New.Data.finrank_principalForms_spaceW, New.Data.decreasingPosition_paramW, New.Data.bad_types_rare, New.Data.goodIdempotentAbove, New.Data.isCentralProj_goodIdempotentAbove, New.Data.levelRepresentation_goodIdempotentAbove_eq, New.Data.re_coeff_one_sub_goodIdempotentAbove_le, New.Data.isNearIsometry_e₀_comp_scaledPoincare, New.Data.sum_hilbertSchmidtNorm_scaledPoincare_sq_le, New.Data.targetDim_mul_sum_hilbertSchmidtNorm_sq_le, New.Data.hasAmplitudeBlocks_scaledPoincare, New.Data.finrank_targetForms_ne_zero}

\begin{proof}
(a) By \cref{thm:equal-multiplicities}(c) the target has the dimension of the good forms on the definite space $W_m$, which are among its forms of principal
level. There the level is free, so the dimension is the class number at the principal level times the dimension of the weight; the class sum at the maximal
level is $\mathrm{mass}_r$, the principal level has index $\#\bar G$ in it, and the dimension of the weight is the product of the compact formal degrees, which by
Weyl's dimension formula equal the degrees $\deg_v$ of the Bessel systems. (b) $e_0$ is the product over the two level primes of the sums of the label
idempotents of the good tuples (\cref{prop:e0}); a label idempotent is central. The coefficient at $1$ of the complement is the share of the bad tuples, which
is at most $b^{-8}/2$ by Green's degree formula and a count of polynomials (\cref{prop:bad-types}). (c) and (d) are the filling theorem
(\cref{thm:filling}) for the data of $D$, with the blocks of $P^*sP$ given by the unfolding of \cref{thm:unfolding} and (b).
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:B}}]
By \cref{thm:spanning-inputs}(c),(d) and \cref{thm:one-translate} with $\varepsilon=5b^{-4}\le(8b^2)^{-1}$, the maps $s\mapsto\#\bar G\,e_0s\mathcal P$, which have the same preimages as
$e_0sP$, spread with error $\frac32(8b^2)^{-1}$; in particular $\dimT\ge1$ by \cref{lem:near-isometry}(c). By \cref{thm:few-translates} with $\varepsilon=(8b^2)^{-1}$ there is $\Sigma$ with
$\#\Sigma\cdot D_X\le\frac52(1+\log(b^2/2))\dimT\le5\dimT\log(1+2b^2)$ such that the images of all source forms span at least $(1-2/b^2)\dimT$ dimensions. Restricted to the
ramified source forms, each translate loses at most the codimension $D_X-\dim\mathcal S^{\rm ram}\le b^{-8}D_X$ (\cref{prop:short-span}(c)), so the images of $\mathcal S^{\rm ram}$ span
at least $(1-2/b^2)\dimT-\#\Sigma\,b^{-8}D_X\ge(1-4/b^2)\dimT$ dimensions. The maps $\mathfrak p_s$ differ from $\#\bar G\,e_0s\mathcal P$ by the nonzero factors $c_B$, $c_{\rm ss}^{-1}$, so
they have the same images.
\end{proof}
\lean{New.Data.isSpread_goodPoincare, New.Data.exists_le_finrank_iSup_range_normalizedPoincare, New.Data.enough_forms, New.Data.five_halves_mul_one_add_log_le, New.Data.targetDim_pos}

\section{Equality of multiplicities}\label{sec:multiplicities}

The spaces $Y_0$ and $W_1,\dots,W_m$ have the same rank, level and parameter and differ only in their signs at the real places
(\cref{def:spaces-Y}); $W_m$ is definite. This section proves that their good forms have the same Hecke eigensystems with the same
multiplicities (\cref{thm:equal-multiplicities}). The tool is a comparison of simple trace formulas for a test function that is cuspidal at one split
place (\cref{ss:B-trace-comparison}): the good idempotent $e_0$ is a sum of idempotents of tuples of labels, one of which is primitive, and the
idempotent of a primitive label is cuspidal. This is the analogue of the Jacquet--Langlands correspondence for a definite inner form, and is used twice:
for the dimension of the target (\cref{thm:spanning-inputs}(a)) and, in \cref{part:lower}, for the determinants of Rallis' operators.

\subsection{Spherical Hecke operators away from the level}\label{ss:hecke-away}
A finite place $w$ is \emph{split off the level} if $\bar w\ne w$ and neither $w$ nor $\bar w$ is a chosen place. Let $G^M$ be the finite adelic points that are $1$ at the chosen
places. An element $a$ of the group algebra of $G^M$ is \emph{spherical} if in every representation of $G_{\rm f}$ it maps vectors fixed by the principal level $J_M$ to such
vectors. The \emph{Hecke algebra} $\mathcal H$ consists of the families of operators on the forms of principal level of all hermitian spaces $V$ of rank $r$ given by one
spherical element; it contains the operators $T_{w,i}$ for $w$ split off the level. For an \emph{eigensystem} $p$, a function of pairs $(w,i)$, the \emph{eigenpart} of $V$ is the
space of forms on which each $T_{w,i}$ acts by $p(w,i)$.
\lean{New.Data.IsSplitOffLevel, New.Data.IsSplitOffLevel.star, New.Data.offLevelGroup, New.Data.IsSplitOffLevel.ofSplitPlace_mem, New.Data.sphericalAlgebra, New.Data.mem_sphericalAlgebra, New.Data.mem_sphericalAlgebra_of_mem_universalLevelAlgebra, New.Data.heckeAlgebra, New.Data.mem_heckeAlgebra, New.Data.exists_heckeAlgebra_eq_asAlgebraHom, New.Data.exists_asAlgebraHom_eq_heckeSplit, New.Data.principalHeckeSplit, New.Data.coe_principalHeckeSplit_apply, New.Data.principalHeckeSplit_mem_heckeAlgebra, New.Data.heckeOperator, New.Data.coe_heckeOperator_apply, New.Data.eigenPart, New.Data.mem_eigenPart, New.mem_levelSpace_iff_forall_apply_eq, New.commute_asAlgebraHom_mapDomain_trivialOn, New.mapDomain_mem_universalLevelAlgebra, New.universalLevelAlgebra}

\begin{proposition}[Hecke algebra and eigensystems]\label{prop:hecke-eigen}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Forms of principal level are spherical at every place split off the level, and $T_{w,i}$ preserves them. The group algebra of $\bar G$ acts through integral lifts and
commutes with $\mathcal H$; so $\mathcal H$ acts on the good forms.
\item The eigenparts are independent, finitely many meet a finite-dimensional space, and they span the forms of principal level when these are finite-dimensional; a
form that is an eigenvector of all $T_{w,i}$ lies in an eigenpart, on which the Hecke polynomials act by the corresponding scalars.
\item For an eigensystem $q$ and a finite set $F$ of eigensystems there is $T\in\mathcal H$ that is $1$ on the $q$-eigenpart and $0$ on the $d$-eigenparts, $d\in F\setminus\{q\}$, of
all spaces at once; eigenparts are stable under $\bar G$.
\end{enumerate}
\end{proposition}
\lean{New.Data.principalForms_le_sphericalAt, New.Data.heckeSplit_mem_principalForms, New.Data.coe_principalRep_apply, New.Data.liftGroupAlgebra, New.Data.liftGroupAlgebra_add, New.Data.coe_principalRep_asAlgebraHom_apply, New.Data.liftResidue_apply_mem_levelSpace, New.Data.liftGroupAlgebra_mem_universalLevelAlgebra, New.Data.commute_heckeAlgebra_principalRep, New.Data.heckeOnGood, New.Data.coe_heckeOnGood_apply, New.Data.principalRep_mem_eigenPart, New.Data.iSupIndep_eigenPart, New.Data.finite_setOf_inf_eigenPart_ne_bot, New.Data.exists_mem_eigenPart_of_heckeSplit_eq_smul, New.Data.iSup_eigenPart_eq_top, New.Data.hasHeckePolynomial_of_mem_eigenPart, New.Data.smul_mul_heckeOperator_sub_smul_apply, New.Data.exists_hecke_proj_eigenPart}

\begin{proof}
(a) \emph{Sphericity.} Let $w$ be split off the level. The principal level $J_M$ consists of the integral points that reduce to $1$ at the chosen places, so it contains every integral point supported at $w$ and $\bar w$; hence a form of principal level is fixed by the part of the maximal compact subgroup supported there, that is, it is spherical at $w$. The operator $T_{w,i}$ is the
sum of the translates by representatives $g$ of the cosets $gK_w$ in the double coset of $\mathrm{diag}(\varpi1_i,1)$, placed at $w$ and $\bar w$; these elements are $1$ at the chosen places, so they commute with the parts of $J_M$ at the chosen places, and the part of $J_M$ at $w$ permutes the cosets. Hence $T_{w,i}$ preserves the forms of principal level, and one element of the group algebra of $G^M$ acts
as $T_{w,i}$ in every representation: its value at $1$ in the regular representation of $G^M$. Hence the $T_{w,i}$ lie in $\mathcal H$.

\emph{The group $\bar G$.} An element $g$ of $\bar G=\prod_x\GL_r(\F_x)$ acts on forms of principal level through an integral lift that is $1$ off the chosen places; the lift normalises $J_M$, so it maps vectors fixed by $J_M$ to such vectors, and two lifts differ by an element of $J_M$. An element of the group algebra of $\bar G$ acts through the corresponding combination of lifts. A spherical element is supported on $G^M$,
whose elements are $1$ at the chosen places, while the lifts are $1$ off them; elements supported at disjoint sets of places commute, so $\mathcal H$ commutes with the group algebra of $\bar G$, in particular with the idempotent $e_0$, and preserves its image, the good forms.

(b) \emph{Independence.} Eigenparts for different eigensystems are joint eigenspaces of the commuting family $T_{w,i}$ for different joint eigenvalues, so their sum is direct; in a finite-dimensional subspace only finitely many of them can be nonzero. \emph{Spanning.} The operators $T_{w,i}$ commute (\cref{ss:B-hecke-transfer}), and $T_{\bar w,i}$, the operator of the inverse double coset, is the adjoint of $T_{w,i}$ for the Petersson product;
so on a finite-dimensional space of forms of principal level they form a commuting family of normal operators, which by the spectral theorem has a basis of joint eigenvectors. A joint eigenvector $y$ lies in the eigenpart of the system $p(w,i)$ of its eigenvalues. On such a $y$ the Hecke polynomial $\sum_{i\le r}(-X)^i\Nm w^{\binom i2}T_{w,i}$ acts by $\sum_i(-X)^i\Nm w^{\binom i2}p(w,i)$.

(c) For each $d\in F\setminus\{q\}$ choose a pair $x=(w,i)$ with $d(x)\ne q(x)$, and let $T$ be the product over these $d$ of the operators $(T_x-d(x))/(q(x)-d(x))$. On a form with eigensystem $e$, the factor of $d$ acts by $(e(x)-d(x))/(q(x)-d(x))$, which is $1$ for $e=q$ and $0$ for $e=d$. The product lies in $\mathcal H$, which is an algebra, and acts in this way on all spaces at once. Eigenparts are stable under
$\bar G$ because $\bar G$ commutes with every $T_{w,i}$.
\end{proof}

\subsection{Equal traces}\label{ss:equal-traces}

\begin{theorem}[Equal multiplicities]\label{thm:equal-multiplicities}
Let $V$, $V'$ be hermitian spaces of rank $r$ over $E$ with signs for which the doubled parameter $2\varsigma$ has gap $\Delta$ at every infinite place.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $T\in\mathcal H$, $\operatorname{tr}(T\mid e_0\mathcal A(V))=\operatorname{tr}(T\mid e_0\mathcal A(V'))$; hence the two actions have the same characteristic polynomials and
determinants.
\item For every eigensystem $q$, $\dim(e_0\mathcal A(V)\cap\text{eigenpart }q)=\dim(e_0\mathcal A(V')\cap\text{eigenpart }q)$.
\item $\dimT=\dim e_0\mathcal A(W_j)$ for $1\le j\le m$.
\item The series of Rallis' inner product formula (\cref{part:lower}) acts on the forms of principal level of $V$ and of $V'$ as one element of $\mathcal H$; in particular it
preserves the good forms and has the same determinant on $e_0\mathcal A(V)$ and on $e_0\mathcal A(V')$.
\end{enumerate}
\end{theorem}
\lean{New.Data.trace_heckeOnGood_eq, New.Data.charpoly_heckeOnGood_eq, New.Data.det_heckeOnGood_eq, New.Data.finrank_goodForms_inf_eigenPart_eq, New.Data.goodForms_inf_eigenPart_eq_bot_of_eq_bot, New.Data.targetDim_eq_finrank_goodForms_spaceW, New.Data.trace_heckeOnGood_eq_sum, New.Data.trace_mul_tupleIdem_eq, New.Data.exists_isPrimitivePolynomial, New.Data.trace_heckeOnGood_eq_finrank, New.Data.exists_heckeAlgebra_inner_eq_inner_translate, New.Data.exists_rallisTerm_eq_inner, New.Data.exists_heckeAlgebra_eq_mul_inner_of_hasSum_rallisTerm, New.Data.exists_hecke_eq_rallisOperator, New.Data.rallisOnGood, New.Data.coe_rallisOnGood_apply, New.Data.det_rallisOnGood_eq}

\begin{proof}
(a) \emph{Reduction to the labels.} The idempotent $e_0$ is the sum of the idempotents $e_c$ of the good tuples of labels (\cref{prop:e0}); as $T$ commutes with $e_0$ and $e_0$ projects onto the good forms, $\operatorname{tr}(T\mid e_0\mathcal A(V))=\operatorname{tr}(Te_0\mid\mathcal A(V))=\sum_c\operatorname{tr}(Te_c\mid\mathcal A(V))$, the traces taken on the forms of principal level.

\emph{Cuspidality.} A good tuple $c$ has at each of the primes $p_0$, $p_1$ monic allowed polynomials of degree $r$ at the chosen places, one of which is primitive: irreducible, with a root that generates the units of the extension of degree $r$ of the residue field (\cref{lem:primitive-label}). Let $x$ be a chosen place with a primitive label. Green's class function of a monic irreducible polynomial of degree $r$ is cuspidal: it has mean zero over the unipotent radical of every
proper parabolic subgroup of $\GL_r(\F_x)$ cut out by coordinates (\cref{thm:B-green}). The idempotent $e_c$ is the product of the label idempotents, so the element of the group algebra of the finite points that acts as $Te_c$ on every space, the spherical element of $T$ times the lifts of $e_c$, is a test function that is cuspidal at the split place $x$.

\emph{Comparison.} The archimedean part of the kernel is the product of the discrete series idempotents of the type, whose doubled parameters have the gap $\Delta$ at every infinite place, for the signs of $V$ and of $V'$. The comparison of simple trace formulas (\cref{thm:B-trace-comparison}) shows that the trace of such a test function on the forms of principal level depends neither on the space nor on its signs. Summing over $c$ gives the equality of traces. Applied to the powers
$T^j$, which lie in $\mathcal H$, it gives the equality of the traces of all powers, hence of the characteristic polynomials (over a field of characteristic zero the power sums determine the characteristic polynomial), hence of the determinants.

(b) Finitely many eigensystems occur in the good forms of $V$ or of $V'$, which are finite-dimensional; let $F$ be the set of them together with $q$. By \cref{prop:hecke-eigen}(c) one $T\in\mathcal H$ is $1$ on the $q$-eigenpart and $0$ on the other eigenparts in $F$ of both spaces, and also on the eigenparts outside $F$, which are zero in the good forms. As the eigenparts span and are stable under $\bar G$, $T$ acts on $e_0\mathcal A(V)$ as the projection onto
$e_0\mathcal A(V)\cap(\text{eigenpart }q)$, whose trace is the dimension; the same holds for $V'$, and (a) gives the equality.

(c) Apply (a) to the identity, which lies in $\mathcal H$: the traces are the dimensions of the good forms of $Y_0$ and of $W_j$. The doubled parameter has the gap $\Delta$ for the signs of $Y_0$ and of every $W_j$ (\cref{def:spaces-Y}), and $\dimT$ is the dimension of the good forms of $Y_0$.

(d) \emph{One term.} A term of the series is a vacuum coefficient of the Weil representation times $\langle z,\gamma y\rangle$ for a representative $\gamma$ of a coset, divided by the number of matrices over the residue ring of the modulus. The representative is supported away from the places of the modulus, so it is $1$ at the chosen places. For such $\gamma$, let $K=K_0\cap G^M$ and $H=K\cap\gamma K\gamma^{-1}$, open in the compact group $K$; the mean
of the translations by $k\gamma$ over the cosets $kH$ is a spherical element, and since $K$ acts unitarily and fixes $z$, all its terms have the same inner product with $z$: it gives an element $p_\gamma\in\mathcal H$ with $\langle z,p_\gamma y\rangle=\langle z,\gamma y\rangle$ on every space. The vacuum coefficient does not depend on the space.

\emph{The series.} Let the series, times $a$ on $V$ and $a'$ on $V'$, converge to $B$ and $B'$. The pairs of functions $(z,y)\mapsto(a\langle z,py\rangle,a'\langle z,py\rangle)$ with one $p\in\mathcal H$ form a finite-dimensional, hence closed, subspace, since the forms of principal level are finite-dimensional; it contains the pair of every partial sum, hence the pair $(B,B')$. Hence one element of $\mathcal H$ acts as the series on both spaces. It preserves the good forms by
\cref{prop:hecke-eigen}(a), and (a) gives the equality of the determinants.
\end{proof}

\section{Bessel functions at a real place}\label{sec:bessel}

The Poincar\'e series of \cref{sec:moment} are built from Bessel functions at the infinite places: vector-valued functions on the real
unitary group $G_1$ of $Y_0$ that transform on the left by the generic character of the unipotent radical $U$ of the Bessel subgroup and by an
irreducible representation of $H=\U(X_0)$, and that lie in a discrete series. This section constructs them, with their normalisation, Schur's
bound for their derivatives, their decay, a cut of bounded support, and the \emph{open cell bound} for integrals of a Bessel function against its
translates. The local band limits at one place (\cref{sec:frames}) complete the list of properties that the filling theorem uses
(\cref{def:bessel-system}).

\subsection{The group and its frame}\label{ss:bessel-group}
Let $G_1$ be the complex unitary group of the hermitian form $J_1$ made of $\varrho$ hyperbolic planes $\langle e_a,e^*_a\rangle$, the standard positive form
on $X_0=\C^\kappa$, $\#\kappa=k$, and a vector $z$ with $h(z,z)=-1$; its rank is $r=k+2\varrho+1$. The \emph{frame} is $f=(e_1,\dots,e_\varrho,z)$, of $n=\varrho+1$
vectors. The \emph{Bessel unipotent group} $U$ consists of the isometries that are block upper unitriangular for the levels of the basis; $U^0\subseteq U$ fixes
the frame; $H=\U(X_0)$ is embedded on $X_0$; and the \emph{Bessel subgroup} is $R=UH$, a semidirect product, with the Haar measure $du\,dh$. The
\emph{length} of $y\in G_1$ is $\ell(y)=\inf_{s\in R}(\norm{sy}+1)$, and the \emph{frame box} of radius $\rho$ consists of the $y$ whose \emph{frame vectors}
$y^{-1}f_a$ have norm at most $\rho$.
\lean{New.Shape.G₁, New.Shape.J₁, New.Shape.besselFrame, New.Shape.Form.besselU, New.Shape.Form.besselU0, New.Shape.Form.besselH, New.Shape.Form.besselS, New.Shape.embedH_mem_besselS, New.Shape.embedH_conj_mem_besselU_iff, New.Shape.besselGraph, New.Shape.mem_besselGraph, New.Shape.mem_besselGraph_iff_mul_inv_mem, New.Shape.besselGraphChart, New.Shape.besselGraphMeasure, New.Shape.besselGraphMeasure_finiteOnCompacts, New.Shape.besselGraphMeasure_isMulRightInvariant, New.Shape.besselGraphMeasure_isMulLeftInvariant, New.DiscreteSeries.besselGraph_fst_mem_besselS, New.besselLength, New.besselLength_nonneg, New.frameBox, New.frameVector, New.continuous_frameVector, New.frameVector_mul_of_mem_besselFixer, New.frameVector_eq_sum, New.besselQuotMeasure}

Throughout, the Euclidean product is the one for which $e_a,x_i,z,e^*_a$ is an orthonormal basis, norms of vectors are Euclidean, and norms of matrices are
operator norms; $h(v,w)=\langle v,J_1w\rangle$. Since $J_1$ is a unitary involution, every $g\in G_1$ has $g^{-1}=J_1g^*J_1$, hence $\norm{g^{-1}}=\norm g$ and
$1\le\norm g$. An element $s\in R$ maps $f_b$ to $f_b$ plus a combination of the $f_a$ with $a<b$: its block $m(s)$ on the frame is upper unitriangular,
and elements of $H$ and of $U^0$ fix the frame.

\begin{lemma}[Frame vectors]\label{lem:frame-vectors}
Let $y,\gamma\in G_1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\norm{y^{-1}f_a}\le\norm y$; for $s\in U$, $y^{-1}f_a=\sum_bm(s)_{ba}\,(sy)^{-1}f_b$; for $s$ fixing the frame, $(sy)^{-1}f_a=y^{-1}f_a$.
\item The matrix $Z(\gamma)$ of the products $h(f_a,\gamma f_b)$ satisfies
\[
  Z(\gamma)_{ab}=h\bigl(y^{-1}f_a,\,y^{-1}\gamma f_b\bigr),\qquad\abs{Z(\gamma)_{ab}}\le\norm{y^{-1}f_a}\,\norm{y^{-1}\gamma f_b}.
\] For $s$ fixing the frame,
$Z(s\gamma)=Z(\gamma s)=Z(\gamma)$, and for $s\in U$, $Z(\gamma)=m(s)^*Z(s\gamma)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The frame vectors $f_a$ are unit vectors, and $y^{-1}$ applied to a unit vector has norm at most $\norm{y^{-1}}=\norm y$. Next $y^{-1}=(sy)^{-1}s$ and $sf_a=\sum_bm(s)_{ba}f_b$, so
$y^{-1}f_a=(sy)^{-1}sf_a=\sum_bm(s)_{ba}(sy)^{-1}f_b$; if $s$ fixes the frame, $m(s)=1$.

(b) The isometry $y^{-1}$ preserves $h$, which gives the first identity. For the inequality, $\abs{h(v,w)}=\abs{\langle v,J_1w\rangle}\le\norm v\,\norm{J_1w}=\norm v\,\norm w$, because $J_1$ is unitary. If $s$ fixes the frame, then
$Z(s\gamma)_{ab}=h(s^{-1}f_a,\gamma f_b)=h(f_a,\gamma f_b)$ and $Z(\gamma s)_{ab}=h(f_a,\gamma sf_b)=h(f_a,\gamma f_b)$. For $s\in U$, the frame block is multiplicative on $R$, since $R$ preserves the span of the frame, so
$s^{-1}f_a=\sum_cm(s)^{-1}_{ca}f_c$; as $h$ is conjugate linear in the first variable,
\[
  Z(s\gamma)_{ab}=h(s^{-1}f_a,\gamma f_b)=\sum_c\overline{m(s)^{-1}_{ca}}\,Z(\gamma)_{cb},
\]
that is $Z(s\gamma)=(m(s)^{-1})^*Z(\gamma)$, or $Z(\gamma)=m(s)^*Z(s\gamma)$.
\end{proof}

\begin{proposition}[Length and frames]\label{prop:length-frames}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the vectors $y^{-1}e_a$, $y^{-1}z$ and $y^{-1}e^*_a$ have norm at most $M\ge1$, then $\norm y+1\le8(\varrho+1)M$. The length is continuous, left invariant under $R$, and
$\ell(y)\le\norm{x^{-1}y}\,\ell(x)$.
\item The Gram--Schmidt vectors of the frame vectors are left invariant under $R$; if $\ell(y)\le M$ their norms lie in $[M^{-1},M]$, and conversely, if they lie in $[M^{-1},M]$
with $M\ge1$, then $\ell(y)\le8(\varrho+1)M$. The triangular change of basis depends continuously and measurably on $y$.
\item The \emph{discriminant} of a $(\varrho+1)\times(\varrho+1)$ matrix $Z$ with leading minors $D_l$ is $\mathfrak g(Z)=\abs{D_{\varrho+1}}^2-\abs{D_\varrho}^2$; up to sign it is the Gram
determinant of the frame and its image under an isometry with frame Gram matrix $Z$.
\end{enumerate}
\end{proposition}
\lean{New.norm_frameVector_le, New.norm_sum_le_mul_norm_sum_frameVector, New.besselLength_le_norm_mul_add_one, New.RealPlace.exists_norm_le_of_besselLength_le, New.besselLength_besselS_mul, New.besselLength_le_norm_inv_mul_mul_besselLength, New.continuous_besselLength, New.norm_J₁, New.norm_sum_rankOne_col, New.norm_add_one_le_of_mem_frameBox, New.norm_inner_J₁_le, New.realFrameGram_eq_inner, New.realFrameGram_mul_of_mem_besselFixer, New.realFrameGram_eq_frameMatrix_mul, New.norm_realFrameGram_le_mul, New.gramSchmidt_eq_of_sub_mem_span, New.orthoFrame, New.gramSchmidtMatrix, New.inner_orthoFrame_eq_zero_of_ne, New.frameVector_eq_sum_orthoFrame, New.exists_frameVector_mul_eq_orthoFrame, New.orthoFrame_besselS_mul, New.norm_orthoFrame_le, New.one_le_norm_mul_norm_orthoFrame, New.orthoFrame_ne_zero, New.norm_orthoFrame_mem_Icc, New.linearIndependent_orthoFrame, New.gramSchmidtMatrix_besselS_mul, New.continuous_orthoFrame, New.continuous_gramSchmidtMatrix, New.measurable_gramSchmidtMatrix, New.besselLength_le_of_norm_orthoFrame, New.besselLength_le_of_dual, New.frameDisc, New.realFrameGram, New.RealPlace.gramDiscReal, New.framePair, New.isotropicFramePair, New.det_eq_add_of_row_eq_add, New.det_fromBlocks_single, New.gram_framePair, New.det_gram_framePair, New.linkMatrix, New.link, New.latticeMiddleGram, New.middleInclusionMatrix, New.fromCols_middleInclusionMatrix, New.fromBlocks_scaleAt_mul_eq_one, New.fromBlocks_one_mul_eq_one, New.besselLatticeBasis, New.gram_besselLatticeBasis}

\begin{proof}
(a) Put $A=y^{-1}$. The Euclidean product is $\langle v,w\rangle=h(v,w)+\langle v,(1-J_1)w\rangle$, and $AJ_1A^*=J_1$. Hence $AA^*=J_1+A(1-J_1)A^*$ and
\[
  \norm A^2=\norm{AA^*}\le1+\norm{A(1-J_1)}\,\norm A .
\]
The columns of $1-J_1$ are $0$ at the $x_i$, $2z$ at $z$, and $\pm(e_a-e^*_a)$ at $e_a$ and $e^*_a$; so the columns of $A(1-J_1)$ have norm at most $2M$, and $\norm{A(1-J_1)}\le(4\varrho+2)M$.
Dividing by $\norm A\ge1$ gives $\norm A\le1+(4\varrho+2)M$, and $\norm y+1=\norm A+1\le2+(4\varrho+2)M\le8(\varrho+1)M$. Left invariance holds by definition. For $s\in R$,
$\norm{sy}\le\norm{sx}\norm{x^{-1}y}$ and $1\le\norm{x^{-1}y}$, so $\norm{sy}+1\le(\norm{sx}+1)\norm{x^{-1}y}$; take the infimum over $s$. Applying this with $x$ and $y$ exchanged,
$\ell(x)/\norm{y^{-1}x}\le\ell(y)\le\norm{x^{-1}y}\ell(x)$, and both bounds tend to $\ell(x)$ as $y\to x$.

(b) Let $g_a(y)$ be the Gram--Schmidt vectors of $y^{-1}f_1,\dots,y^{-1}f_n$ for the Euclidean product (not normalised). If two families $v$, $w$ satisfy $v_a-w_a\in\operatorname{span}(w_b:b<a)$ for all
$a$, they have the same Gram--Schmidt vectors: by induction the earlier ones agree, and the difference of the $a$-th vectors lies in the span $B$ of the earlier ones and is orthogonal to $B$, hence $0$.
For $s\in R$, (a) of \cref{lem:frame-vectors} applied to $s^{-1}$ shows that the frame vectors of $sy$ differ from those of $y$ by combinations of earlier ones, so $g(sy)=g(y)$.
Since $g_a$ is $y^{-1}f_a$ minus its projection to the earlier vectors, $\norm{g_a}\le\norm{y^{-1}f_a}\le\norm y$; and $yg_a$ is $f_a$ plus a combination of $f_b$, $b<a$, so $1\le\norm{yg_a}\le\norm y\norm{g_a}$.
If $\ell(y)\le M$, some $s\in R$ has $\norm{sy}<M$, and these bounds at $sy$, together with $g(sy)=g(y)$, give $\norm{g_a}\in[M^{-1},M]$.

Conversely let $\norm{g_a}\in[M^{-1},M]$. The Gram--Schmidt matrix is upper unitriangular, and is the frame block of an element $u\in U$ with $(uy)^{-1}f_a=g_a$. Put $w_a=J_1g_a/\norm{g_a}^2$ for $a\le\varrho$.
As $h(v,J_1w)=\langle v,w\rangle$, we get $h(g_b,w_a)=\delta_{ab}$; and $h(w_a,w_b)=h(g_a,g_b)/(\norm{g_a}^2\norm{g_b}^2)=0$ for $a,b<n$, since the $g_a$ are the images of the isotropic $e_a$ under an isometry. Hence $(w_a)_{a\le\varrho}$ is an isotropic system dual to the
frame $(g_b)$, and $\norm{w_a}=\norm{g_a}^{-1}\le M$. The images of $(e^*_a)$ under $(uy)^{-1}$ form another such system; two such systems differ by an element of $U^0$ (Witt's theorem with the frame fixed), so
$w_a=(uy)^{-1}u_0e^*_a$ for some $u_0\in U^0$, and $y'=u_0^{-1}uy$ has frame vectors $g_a$ and $y'^{-1}e^*_a=w_a$. By (a), $\ell(y)=\ell(y')\le\norm{y'}+1\le8(\varrho+1)M$. Continuity of $g$ and of the
triangular matrix follows along the Gram--Schmidt recursion, which divides only by the nonzero numbers $\norm{g_a}^2$.

(c) Let $D=\mathrm{diag}(0,\dots,0,-1)$ be the Gram matrix of the frame. For $h$, the Gram matrix of $(f,\gamma f)$ has the diagonal blocks $D$ and the off-diagonal blocks $Z$ and $Z^*$, $Z=Z(\gamma)$. Exchange the two block columns,
at the cost of the sign $(-1)^n$. For square $Z$, $W$ and the matrix $E$ with the single entry $c$ at $(t,t)$, $t$ the last index, expanding along the two rows of index $t$ gives
$\det\begin{pmatrix}Z&E\\E&W\end{pmatrix}=\det Z\det W-c^2\,\mathrm{adj}(Z)_{tt}\,\mathrm{adj}(W)_{tt}$. With $W=Z^*$, $c=-1$ and $\mathrm{adj}(Z)_{tt}=D_\varrho(Z)$ the determinant is $\abs{\det Z}^2-\abs{D_\varrho}^2=\mathfrak g(Z)$.
\end{proof}

For invertible $Z$ let $\xi(Z)=(Z^{-1})_{tt}$, the last diagonal entry of the inverse, and $\nu(Z)^2=1-\abs{\xi(Z)}^2$. By Cramer's rule $\xi=D_\varrho/\det Z$, so
\begin{equation}\label{eq:disc-nu}
  \mathfrak g(Z)=\abs{\det Z}^2\,\nu(Z)^2 .
\end{equation}
The \emph{open cell} $\Omega$ is the set of invertible $Z$ with $\abs{\xi(Z)}<1$; by \eqref{eq:disc-nu} it is the open set $\{\mathfrak g>0\}$.

\subsection{Bessel functions}\label{ss:bessel-functions}
A \emph{Bessel function} of type $\pi$, a unitary representation of $H$ on $\C^I$, is a bounded measurable $W\colon G_1\to\C^I$ with $W(uhy)=\psi(u)\pi(h)W(y)$ for $u\in U$,
$h\in H$, where $\psi(u)=\exp(\sigma(u)-\bar\sigma(u))$ and $\sigma(u)$ is the sum of the entries of $u$ just above the diagonal on the frame. For a doubled
Harish-Chandra parameter $l=2\lambda$ of large gap with discrete series coefficient $c_\lambda$ and formal degree $\deg$, the \emph{Bessel average} at a point $x$ and a
unit vector $v$ is $W_x(y)=\int_Rc_\lambda(x^{-1}sy)\,\pi(s)^{-1}v\,ds$.
\lean{New.IsBesselFunction, New.DiscreteSeries.besselIntegrand, New.DiscreteSeries.besselAverage, New.DiscreteSeries.besselAverage, New.DiscreteSeries.UnitarySignFrame, New.Filling.IsDiscreteSeriesBessel, New.convolve}

Here $\pi$ is extended to $R$ by $\pi(uh)=\psi(u)\pi(h)$; this is a unitary representation of $R$, since $\sigma$ is additive on $U$ and conjugation by $H$, which acts only on $X_0$, does not change the entries
above the diagonal on the frame. The coefficient $c_\lambda$ is written on $G_1$ through a unitary frame in which the form is diagonal (\cref{app:ds}); conjugation by this frame preserves operator norms. We write
$F*k$ for the right convolution $(F*k)(y)=\int_{G_1}k(a^{-1})F(ya)\,da$, and $e=\deg\cdot c_\lambda$. Since $c_\lambda(a^{-1})=\overline{c_\lambda(a)}$, the condition $F*e=F$ says that $F$ is fixed by the idempotent of the discrete
series, and Schur's orthogonality relations give $e*e=e$.

\begin{lemma}[The Bessel subgroup and unfolding]\label{lem:bessel-group}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The measure $du\,dh$ on $R$ is left and right invariant.
\item For measurable $f\ge0$ on $G_1$ and every $x$, $\int_{G_1}f=\int_{U\backslash G_1}\int_Rf(xsy)\,ds\,dy$.
\item If $l$ has gap $500r^3+A$, then $\abs{c_\lambda(g)}\le(2/\norm g)^{j+9r^2}$ for $j\le A$, and
\[
  \int_R\Bigl(\frac2{\norm{x^{-1}sy}}\Bigr)^{9r^2}ds\le16^{9r^2}\,V(x),\qquad V(x)=\vol\{s\in R:\norm{x^{-1}sx-1}\le1\},
\]
uniformly in $y$; and $0<V(x)<\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write the elements of $R$ as $hu$ with $h\in H$, $u\in U$. Right multiplication by $h'u'$ sends $hu$ to $(hh')(h'^{-1}uh'u')$, that is $(h,u)$ to $(hh',h'^{-1}uh'u')$: a right translation of $H$, and on $U$ the conjugation by $h'^{-1}$,
which preserves $du$ because $H$ acts on the entries of $U$ by unitary changes of coordinates, followed by a right translation of $U$. Left multiplication by $h'u'$ sends $hu$ to $(h'h)(h^{-1}u'h\,u)$, a left translation of $H$ and, over
each $h$, a left translation of $U$. Haar measures of $H$ (compact) and of $U$ (unipotent) are left and right invariant, so $du\,dh$ is.

(b) The quotient measure on $U\backslash G_1$ is defined by $\int_{G_1}f=\int_{U\backslash G_1}\int_Uf(uy)\,du\,dy$. Writing $s=hu$ and using this for the function $g\mapsto f(xhg)$,
\begin{align*}
  \int_{U\backslash G_1}\int_Rf(xsy)\,ds\,dy&=\int_H\int_{U\backslash G_1}\int_Uf(xhuy)\,du\,dy\,dh\\
  &=\int_H\int_{G_1}f(xhg)\,dg\,dh=\int_{G_1}f,
\end{align*}
by left invariance of Haar measure on $G_1$ and because $H$ has mass one.

(c) The first bound is \cref{prop:A-decay}(a) with $c=j+9r^2$, which is allowed since $9r^2\le500r^3$ and $j\le A$. For the integral put $J(s)=x^{-1}sx$, a homomorphism from $R$ to $G_1$, viewed in $\U(\varepsilon)$ of size $r$
through the unitary frame, and $y'=x^{-1}y$; then $x^{-1}sy=J(s)y'$. The group $R$ is closed ($U$ is defined by polynomial conditions and $H$ is compact), so $J$ is proper, and $ds$ is right invariant by (a). The last statement of
\cref{lem:A-covering} with $d=r$ and $c=9r^2>8r^2$ gives $\int_R(2/\norm{J(s)y'})^{9r^2}ds\le16^{9r^2}\,\vol\{s:\norm{J(s)-1}\le1\}$, uniformly in $y'$. The set in $V(x)$ is the preimage of a compact set under the
proper map $J$, hence compact, so $V(x)<\infty$; it contains the open neighbourhood $\{\norm{J(s)-1}<1\}$ of $1$, so $V(x)>0$.
\end{proof}

\begin{theorem}[Bessel averages]\label{thm:bessel-average}
Let $l$ have gap at least $500r^3$ plus an excess, and let $\pi$ be continuous.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The integrand is integrable and $W_x$ is a continuous Bessel function of type $\pi$, reproduced by the idempotent $\deg\cdot c_\lambda$; and
$\deg\norm{W_x}^2_{L^2(U\backslash G_1)}=\langle v,W_x(x)\rangle$.
\item If $\langle v,\pi(h)v\rangle$ is the coefficient of a parameter $u$ of $H$ and the volume of $\{s\in R:\norm{x^{-1}sx-1}\le1\}$ is at most $P$ times the modulus of the period
$\int_Rc_\lambda(x^{-1}sx)\langle v,\pi(s)^{-1}v\rangle ds$, then it is at most $P\deg\norm{W_x}^2$.
\item (Stationary point.) If $l$ is \emph{steep} (lowest $K$-type of weight $0$ on $X$ and decreasing weight in $[-3B,-B]$ on the other coordinates, with alternating signs) and
the parameters are bounded with excess at least $10^{30}((r+k)^2\log\beta)^3$, there is $x$ with $\ell(x)\le b^{5n}$ at which this volume is at most
$\beta^{20(r+k)^2}$ times the modulus of the period.
\end{enumerate}
\end{theorem}
\lean{New.DiscreteSeries.integrable_besselIntegrand, New.DiscreteSeries.continuous_besselIntegrand, New.DiscreteSeries.enorm_besselIntegrand, New.DiscreteSeries.lintegral_enorm_besselIntegrand_le, New.DiscreteSeries.besselAverage_mul, New.DiscreteSeries.isBesselFunction_besselAverage, New.DiscreteSeries.convolve_besselAverage, New.DiscreteSeries.enorm_besselAverage_le, New.DiscreteSeries.integrable_besselAverage, New.DiscreteSeries.formalDegree_mul_integral_norm_sq_besselAverage, New.DiscreteSeries.besselBallVolume, New.DiscreteSeries.besselBallVolume_ne_top, New.DiscreteSeries.besselBallVolume_ne_zero, New.DiscreteSeries.lintegral_decay_le_besselBallVolume, New.DiscreteSeries.norm_dsCoeffInFrame_le, New.DiscreteSeries.besselBallVolume_le_of_period, New.DiscreteSeries.IsSteep.exists_stationary_point, New.DiscreteSeries.lintegral_unfold_besselGraphMeasure, New.DiscreteSeries.measurePreserving_unfold_besselGraphMeasure, New.DiscreteSeries.exists_sub_one_mul_frameCols_eq, New.DiscreteSeries.exists_sub_one_mul_definiteCols_eq, New.DiscreteSeries.exists_besselGraph_fst_eq, New.DiscreteSeries.besselPairHom, New.DiscreteSeries.isProperMap_besselPairHom_fst, New.DiscreteSeries.subOnePair_besselPairHom_fst, New.DiscreteSeries.besselPairHom_snd_val, New.DiscreteSeries.subOnePair_besselPairHom_snd, New.DiscreteSeries.norm_frame_mulVec_le, New.DiscreteSeries.IsPosition.exists_mul_eq_frameCols_and_besselLength_le, New.DiscreteSeries.initCols_eq_of_frame, New.DiscreteSeries.lowersFlag_besselPairHom, New.DiscreteSeries.inducesOn_besselPairHom, New.DiscreteSeries.exists_besselPairHom_fst_eq, New.DiscreteSeries.mul_sqrt_mul_pow_le_pow}

\begin{proof}
(a) As $\pi$ is unitary and $\norm v=1$, the integrand has modulus $\abs{c_\lambda(x^{-1}sy)}\le(2/\norm{x^{-1}sy})^{9r^2}$, which by \cref{lem:bessel-group}(c) is integrable over $R$ with integral at most $16^{9r^2}V(x)$,
uniformly in $y$. Hence $W_x$ is bounded; it is continuous because the integrand is jointly continuous and dominated. For $s\in R$, the substitution $t\mapsto ts^{-1}$, allowed by right invariance, gives
\[
  W_x(sy)=\int_Rc_\lambda(x^{-1}t\mkern1.5mu sy)\mkern1.5mu \pi(t)^{-1}v\mkern1.5mu dt=\int_Rc_\lambda(x^{-1}t'y)\mkern1.5mu \pi(t's^{-1})^{-1}v\mkern1.5mu dt'=\pi(s)W_x(y),
\]
so $W_x$ is a Bessel function of type $\pi$. For the reproduction, exchange the integrals in $(W_x*e)(y)=\int_{G_1}e(a^{-1})W_x(ya)\,da$; the double integral converges absolutely by the covering bound and the
integrability of $c_\lambda$ over $G_1$ (\cref{lem:A-covering}). The inner integral is $\int_{G_1}c_\lambda(x^{-1}sya)\,e(a^{-1})\,da=(c_\lambda*e)(x^{-1}sy)=c_\lambda(x^{-1}sy)$.

For the norm, insert the definition of $W_x(y)$ in one factor of $\langle W_x(y),W_x(y)\rangle$ and move $\pi(s)^{-1}=\pi(s)^*$ to the other side:
\[
  \langle W_x(y),W_x(y)\rangle=\int_R\overline{c_\lambda(x^{-1}sy)}\,\langle v,\pi(s)W_x(y)\rangle\,ds=\int_R\Phi(sy)\,ds,
\]
where $\Phi(g)=\overline{c_\lambda(x^{-1}g)}\,\langle v,W_x(g)\rangle$.
By \cref{lem:bessel-group}(b) with $x=1$, $\norm{W_x}^2=\int_{G_1}\Phi$. Moreover $\overline{c_\lambda(x^{-1}g)}=c_\lambda(g^{-1}x)$, and with $g=xa$, $\int_{G_1}c_\lambda(g^{-1}x)W_x(g)\,dg=\deg^{-1}(W_x*e)(x)=\deg^{-1}W_x(x)$. Hence
$\deg\norm{W_x}^2=\langle v,W_x(x)\rangle$.

(b) By definition $\langle v,W_x(x)\rangle=\int_Rc_\lambda(x^{-1}sx)\langle v,\pi(s)^{-1}v\rangle\,ds$ is the period, and by (a) it equals $\deg\norm{W_x}^2\ge0$. The hypothesis on $\langle v,\pi(h)v\rangle$ identifies the integrand with the Laplace
integrand of \cref{thm:A-period}: for $s=uh$, $\langle v,\pi(s)^{-1}v\rangle=\overline{\psi(u)}\,\overline{c_u(h)}=\exp(\bar\sigma-\sigma)\,\overline{c_u(h)}$.

(c) Let $\mu$ be the lowest weight of $l$ and $\mu'$ that of $u$, which is $a$ at one coordinate and $0$ on $X$. Apply \cref{prop:A-stationary} with $d=\varrho$, $L=2n$ coordinates of $G_1$ outside $X$ and $L'=1$ coordinate
of $H$ outside $X$; then $L=L'+2d+1$ and there is a stationary position $(v_1,\dots,v_n;i_0)$ with $v_n$ of norm $-1$, whose entries, and those of $\mu^av_1$ for $a\le2\varrho$, are at most $M=(3B+a)^{2n}$. The vectors
$w_a=\mu^av_1$, $a\le2\varrho$, continue $v_1,\dots,v_n$, and by the residue computation in the proof of \cref{prop:A-stationary} their products are $0$ for $a+b<2\varrho$ and $-1$ for $a+b=2\varrho$. The columns of $i_0$ and
$v_1,\dots,v_n$ have the Gram matrix of the basis of $X_0$ and of the frame, and both families are independent; by Witt's theorem there is $x\in G_1$ carrying $i_0$ to the inclusion of $X_0$ and $v$ to the frame
(after the unitary frame of signs). The vectors $x^{-1}$-images of the $e^*_a$ are then given by the $w_a$, of norm at most $\sqrt rM$, and the argument of \cref{prop:length-frames}(b) gives $\ell(x)\le8n\sqrt rM\le b^{5n}$,
using $3B+a\le b^2$ and $8nr\le b$. For this $x$, conjugation $s\mapsto x^{-1}sx$ maps $R$ properly onto the group of the position: $x^{-1}sx-1$ lowers the flag of the $v_j$, with sum of coefficients
$\sigma(s)$, and induces on $i_0$ the image of $s$ in $H$; conversely every element of the group of the position arises. \Cref{thm:A-period} with $N=r+k$ bounds the volume of the $s$ with $\norm{x^{-1}sx}\le\beta+1$, which
contains the unit ball since $H$ is compact, by $\beta^{20(r+k)^2}$ times the modulus of the period.
\end{proof}

\begin{theorem}[Schur's bound, decay and cut]\label{thm:bessel-schur}
Let $F$ be a Bessel function of type $\pi$, integrable over $U\backslash G_1$ and reproduced by $\deg\cdot c_\lambda$, for $l$ of gap $500r^3+A$ with entries bounded by $L$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Schur.) $F$ has right derivatives $V_w$ along all words $w$ in the matrix units, again Bessel functions of type $\pi$; for $\abs w\le2n^2$ and integrable $\varphi$,
$\norm{g\mapsto\int\varphi(y)V_w(gy)dy}^2_{L^2(U\backslash G_1)}\le B^{2\abs w}\norm F_2^2\norm\varphi_2^2/\deg$ whenever $B\ge(r+1)^4(L+r+1+2n^2)$.
\item (Decay.) Let $x$ have $\ell(x)\le b^{5n}$ and $b^m\deg\norm{W_x}^2\ge$ the ball volume, with $b\ge2000$, $r+L+1\le b^4$, $m\le301r^2$, $3r^3f\le A$. The normalised
$F=cW_x$ with $\norm F_2^2=\#I$ and its cut $F^\flat=\chi(\ell/b^{6n+2})F$, $\chi$ a fixed cutoff, have a \emph{decay majorant}: a left $R$-invariant $w\le a<\infty$ with
$\max(1,\ell/b^{6n})^{3r^3f}\abs{F}$, $\max(1,\ell/b^{6n})^{3r^3f}\abs{F^\flat}\le w$ and $a\int w\le b^{400r^2}\#I$.
\item (Cut pair.) Then $F$ and $F^\flat$ are Bessel functions, $\norm F_2^2=\#I$, $\norm{F^\flat}_2^2\le\#I$, $F^\flat$ vanishes where $\ell>b^{6n+2}$, $F^\flat=F$ where $\ell\le\frac12b^{6n+2}$, and
$\norm{F-F^\flat}_2^2\le b^{-2r^3f}\#I$.
\item (Orthonormality.) If $\pi$ is irreducible, the operator $\int_{U\backslash G_1}F\otimes F^*$ is $1$ for $F$ and a scalar in $[0,1]$ for $F^\flat$; so the coordinates of
$F$ are orthonormal in $L^2(U\backslash G_1)$.
\end{enumerate}
\end{theorem}
\lean{New.IsBesselFunction.hasSchurBound_of_convolve_eq, New.isBoundedMeasurable_formalDegree_mul_dsCoeffInFrame, New.convolve_formalDegree_mul_dsCoeffInFrame_self, New.convolve_formalDegree_mul_dsCoeffInFrame_comp_frameEquiv, New.HCParam.HasLargeGap.norm_sq_eq_formalDegree_mul_integral, New.exists_derivative_kernels, New.IsBesselFunction.lintegral_enorm_sq_integral_inner_translate, New.IsBesselFunction.convolve_of_integrable, New.SchurLe, New.RealPlace.HasSchurBound, New.exists_isDecayMajorant_besselAverage, New.exists_isCutPair_besselAverage, New.IsDecayMajorant, New.IsCutPair, New.InCut, New.scaledBesselLength, New.one_le_scaledBesselLength, New.le_scaledBesselLength, New.besselCutoff, New.besselCutoff_mem_Icc, New.besselCutoff_eq_one, New.besselCutoff_eq_zero, New.besselCut, New.besselCut_apply, New.enorm_besselCut_le, New.enorm_besselCut_sub_le, New.inCut_of_besselCut_ne_zero, New.lt_besselLength_of_besselCut_ne, New.IsBesselFunction.besselCut, New.IsDecayMajorant.lintegral_sq_besselCut_sub_le, New.lintegral_besselGraph_mul_eq, New.besselLength_div_le_half_norm, New.scaledBesselLength_pow_mul_enorm_besselAverage_le, New.IsBesselFunction.smul_of_invariant, New.exists_enorm_sq_mul_eq, New.BesselSystem.orthonormal, New.IsBesselFunction.integral_mul_conj_embedH_mul, New.IsBesselFunction.integral_mul_conj_eq, New.IsCutPair.integrable_cut, New.IsCutPair.exists_integral_cut_mul_conj_eq, New.IsCutPair.lintegral_sq_inner_cut_le}

The proof uses two lemmas on the discrete series at one real place: the derivatives of the coefficient along words in the matrix units, and the decay of the coefficient measured against the formal degree.
The coefficient $c_\lambda$ is a smooth vector, and $U(\mathfrak g)c_\lambda$ is the space of its right derivatives, on which a matrix $X$ acts by the derivative along $X$. We norm it by
$\norm x=\deg^{1/2}\norm x_{L^2(\U(\varepsilon))}$, so that $\norm{c_\lambda}=1$, the formal degree being the inverse of $\int\abs{c_\lambda}^2$. Let $M_0$ be the least subspace that contains $c_\lambda$ and is stable under the
matrix units $E_{ab}$ with $\varepsilon_a=\varepsilon_b$, and $M_{s+1}=M_s+\sum_{a,b}E_{ab}M_s$.

\begin{lemma}[Steps of the filtration]\label{lem:filtration-steps}
Let $l$ have gap $500r^3+A$ and entries bounded by $L$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $x\in M_s$ and every matrix $X$, $Xx\in M_{s+1}$ and $\norm{Xx}\le(r+1)^4(L+r+1+s)\norm X\norm x$.
\item Let $\beta$ be a bump function on $\U(\varepsilon)$ with $c_\lambda*\beta=c_\lambda$, and $w$ a word of length $s$ in the matrix units, conjugated by the unitary frame. Then $c_\lambda*\partial_w\beta$ lies in $M_s$ and
\[
  \norm{c_\lambda*\partial_w\beta}\le\bigl((r+1)^4(L+r+1+s)\bigr)^s.
\]
\end{enumerate}
\end{lemma}
\lean{New.norm_frame_conj_single, New.exists_mem_filtration_smear_word}

\begin{proof}
(a) $Xx=\sum_{a,b}X_{ab}E_{ab}x$ lies in $M_{s+1}$ by definition. For the norm we bound $\Sigma(y)=\sum_{a,b}\norm{E_{ab}y}^2$ for $y\in M_s$. The $L^2$ product is invariant, so $E_{ab}$ is adjoint to $\varepsilon_a\varepsilon_bE_{ba}$, and
for the Casimir operator $\Omega=\sum_{a,b}E_{ab}E_{ba}$ and its compact part $\Omega_K$, the sum over the pairs with $\varepsilon_a=\varepsilon_b$,
\[
  \langle y,\Omega y\rangle=\sum_{\varepsilon_a=\varepsilon_b}\norm{E_{ba}y}^2-\sum_{\varepsilon_a\ne\varepsilon_b}\norm{E_{ba}y}^2,\qquad \Sigma(y)=2\langle y,\Omega_Ky\rangle-\langle y,\Omega y\rangle.
\]
On the discrete series $\langle y,\Omega y\rangle\ge\kappa_\lambda\norm y^2$ with $\kappa_\lambda=\sum_a(l_a^2-(2\rho)_a^2)/4$, and $\abs{(2\rho)_a}\le r$, so $-\langle y,\Omega y\rangle\le-\kappa_\lambda\norm y^2\le\frac{r^3}4\norm y^2$. On the other side, the generator $c_\lambda$ is the highest
vector of the lowest $K$-type, of weight $\Lambda$ with $\abs{\Lambda_a}\le L+r$. A $K$-type of $M_s$ has a highest vector not orthogonal to some $E_wc_\lambda$ with $w$ a word of length at most $s$, so its highest weight $\mu$ is the
weight of $E_wc_\lambda$, which has entries of modulus at most $N=L+r+s$; on that $K$-type $\Omega_K$ acts by $c_K(\mu)=\sum_a\mu_a(\mu_a+(2\rho_c)_a)\le rN(N+r)$. Hence $\Sigma(y)\le C\norm y^2$ with
$C=2rN(N+r)+r^3/4$. By Cauchy--Schwarz over the $r^2$ pairs and $\abs{X_{ab}}\le\norm X$,
\[
  \norm{Xx}\le\norm X\sum_{a,b}\norm{E_{ab}x}\le\norm X\bigl(r^2C\bigr)^{1/2}\norm x\le(r+1)^4(N+1)\norm X\norm x,
\]
since $r^2C\le(r+1)^8(N+1)^2$, an inequality between polynomials with nonnegative coefficients.

(b) Induction on $w$. For the empty word, $c_\lambda*\beta=c_\lambda\in M_0$ has norm $1$. Let $w=qw'$ with a first letter $q=(a,b)$, and let $M$ be the matrix unit $E_{ab}$ conjugated by the unitary frame; it has
operator norm $1$, as conjugation by a unitary matrix keeps the norm. Convolution on the left commutes with right derivatives, so $c_\lambda*\partial_w\beta$ is the derivative along $M$ of $x=c_\lambda*\partial_{w'}\beta$, that is $Mx$. By induction
$x\in M_{s-1}$ with $\norm x\le((r+1)^4(L+r+s))^{s-1}$, and (a) gives $Mx\in M_s$ with
\[
  \norm{Mx}\le(r+1)^4(L+r+s)\,\norm x\le\bigl((r+1)^4(L+r+1+s)\bigr)^s.\qedhere
\]
\end{proof}

\begin{lemma}[Formal degree and decay]\label{lem:degree-decay}
Let $l$ have gap $500r^3+A$ and entries bounded by $L$, and $K=2000(r+L+1)^6$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $R\ge1$, $\deg\cdot\vol\{g\in G_1:\norm g\le R\}\le4(KR^2)^{2r^2}$.
\item For every integer $M>8r^2$ the function $(2/\norm g)^M$ is integrable on $G_1$, and $\deg\int_{G_1}(2/\norm g)^Mdg\le8K^{2r^2}2^M$. In particular
\begin{equation}\label{eq:degree-decay}
  \deg\int_{G_1}\Bigl(\frac2{\norm g}\Bigr)^Mdg\le b^{50r^2+1}2^M\quad\text{if }b\ge2000,\ r+L+1\le b^4,
\end{equation}
and then, for $M=9r^2$, $\deg\cdot16^M\int_{G_1}(2/\norm g)^Mdg\le b^{99r^2}$.
\item If $b\ge2000$, $r+L+1\le b^4$ and $T\ge1$, then $\deg\cdot\vol\{g:\norm g\le T\}\le T^{9r^2}b^{99r^2}$.
\end{enumerate}
\end{lemma}
\lean{New.norm_frameEquiv, New.lintegral_formalDegree_mul_decay_le, New.formalDegree_mul_lintegral_decay_le, New.formalDegree_mul_volume_ball_le}

\begin{proof}
Conjugation by the unitary frame carries $G_1$ onto $\U(\varepsilon)$, keeps operator norms and carries Haar measure to Haar measure; so we may work on $\U(\varepsilon)$, whose matrices have size $r$. Put $\beta=r+L+1$.

(a) By \cref{prop:A-decay}(c), $\abs{c_\lambda}\ge1/2$ on the set of $g$ with $\norm{g-1}\le(200\beta^5)^{-1}$, so this set has volume at most $\int4\abs{c_\lambda}^2=4/\deg$. \Cref{lem:A-covering}, applied to the identity of $\U(\varepsilon)$ with
$y=1$, $D=200\beta^5$ and $\kappa=KR^2\ge600\beta^5R^2=3DR^2$, gives $\vol\{\norm g\le R\}\le(KR^2)^{2r^2}\cdot4/\deg$.

(b) Since $\norm g\ge1$, the layer cake formula and (a) with $R=t^{-1/M}\ge1$ give
\begin{align*}
  \int\norm g^{-M}dg&=\int_0^1\vol\{g:\norm g^{-M}>t\}\,dt\\
  &\le\frac{4K^{2r^2}}\deg\int_0^1t^{-4r^2/M}dt=\frac{4K^{2r^2}}\deg\cdot\frac M{M-4r^2}.
\end{align*}
As $M>8r^2$, the last factor is less than $2$; this proves the integrability, and multiplication by $\deg\cdot2^M$ gives the bound. If $b\ge2000$ and $r+L+1\le b^4$, then $K\le2000b^{24}\le b^{25}$ and $8\le b$, so
$8K^{2r^2}\le b^{50r^2+1}$, which is \eqref{eq:degree-decay}. For $M=9r^2$, $2^M16^M\le b^{2M}$, and $50r^2+1+18r^2\le99r^2$.

(c) Let $M=9r^2$. On the ball $\norm g\le T$, $1\le(T/\norm g)^M=(T/2)^M(2/\norm g)^M$. Integrating over the ball and using \eqref{eq:degree-decay},
\[
  \deg\cdot\vol\{\norm g\le T\}\le(T/2)^M\deg\int_{G_1}\Bigl(\frac2{\norm g}\Bigr)^Mdg\le T^Mb^{50r^2+1}\le T^{9r^2}b^{99r^2}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{thm:bessel-schur}]
(a) Let $X_\emptyset=e$ and $X_w=e*\partial_w\beta$ for a word $w$, where $\partial_w$ is the derivative along the letters of $w$ conjugated by the frame. By \cref{lem:filtration-steps}(b), as $\int\abs{X_w}^2/\deg=\norm{c_\lambda*\partial_w\beta}^2$,
$\int\abs{X_w}^2/\deg\le((r+1)^4(L+r+1+\abs w))^{2\abs w}\le B^{2\abs w}$ for $\abs w\le2n^2$, and $X_\emptyset*X_w=X_w$. Put $V_w=F*X_w$; since $F=F*e$, differentiating under the integral shows that along a curve
$\gamma$ with $\gamma'=\gamma Z$ the derivative of $V_w\circ\gamma$ is $\sum_{a,b}Z_{ab}V_{(a,b)w}\circ\gamma$, so the $V_w$ are the right derivatives of $F$. Convolution on the right commutes with left translations, so
each $V_w$ is again a Bessel function of type $\pi$. For the bound, the right translates of $F$ span a space on which $G_1$ acts by a multiple of the discrete series of $l$, because $F=F*e$; on it the operator of an
integrable kernel $k$ has norm at most $\norm k_2/\deg^{1/2}$ (Plancherel's inequality for the discrete series, from Schur's orthogonality). The function $g\mapsto\int\varphi(y)V_w(gy)\,dy$ is the image of $F$ under the
operators of $X_w$ and of $\varphi$; so its squared norm is at most $\norm F_2^2\cdot\deg^{-1}\int\abs{X_w}^2\cdot\deg^{-1}\int\abs\varphi^2\le B^{2\abs w}\norm F_2^2\norm\varphi_2^2/\deg$.

(b) Put $M=9r^2$, $\varphi(g)=(2/\norm g)^M$ and $\Phi(y)=\int_R\varphi(x^{-1}sy)\,ds$, which is left invariant under $R$ by \cref{lem:bessel-group}(a), and write $\tilde\ell(y)=\max(1,\ell(y)/b^{6n})$. Since
$\ell(y)=\ell(sy)\le\norm{x^{-1}sy}\,\ell(x)\le\norm{x^{-1}sy}\,b^{5n}\le\norm{x^{-1}sy}\,b^{6n}/2$ by \cref{prop:length-frames}(a) and $b\ge2$, every $s$ has $\tilde\ell(y)\le\max(1,\norm{x^{-1}sy}/2)$. Let $i=3r^3f\le A$ and $g=x^{-1}sy$. If $\tilde\ell(y)=1$, the decay of \cref{lem:bessel-group}(c) with $j=0$ gives $\tilde\ell(y)^i\abs{c_\lambda(g)}\le\varphi(g)$. Otherwise $\norm g\ge2\tilde\ell(y)>2$, and the decay with $j=i$
gives
\[
  \tilde\ell(y)^i\abs{c_\lambda(g)}\le\Bigl(\frac{\norm g}2\Bigr)^i\Bigl(\frac2{\norm g}\Bigr)^{i+M}=\varphi(g).
\] Integrating over $R$, $\tilde\ell^i\abs{W_x}\le\Phi$. Take $w=\abs c\,\Phi$; as $\abs{F^\flat}\le\abs F$, both bounds of the decay majorant hold. By \cref{lem:bessel-group}(c), $\Phi\le16^MV(x)$, so $w\le a=\abs c\,16^MV(x)$.
By \cref{lem:bessel-group}(b), $\int_{U\backslash G_1}\Phi=\int_{G_1}\varphi$. Using $c^2\norm{W_x}^2=\#I$ and $V(x)\le b^m\deg\norm{W_x}^2$,
\[
  a\int w=c^2\,16^M\,V(x)\int_{G_1}\varphi\le b^m\,\#I\cdot\deg\,16^M\int_{G_1}\varphi\le b^{m+99r^2}\,\#I\le b^{400r^2}\,\#I,
\]
where \cref{lem:degree-decay}(b) gives $\deg\,16^M\int\varphi\le b^{99r^2}$, and $m\le301r^2$.

(c) The constant $c$ exists: $V(x)>0$ and $V(x)\le b^m\deg\norm{W_x}^2$ give $\norm{W_x}_2>0$. The cut is $F^\flat(y)=\chi(\ell(y))F(y)$ with $\chi(t)=\max(0,\min(1,2-2t/R))$, $R=b^{6n+2}$; it is continuous, a Bessel function because $\ell$ is
left invariant under $R$ (\cref{prop:length-frames}(a)), equal to $F$ where $\ell\le R/2$ and zero where $\ell\ge R$, and $\abs{F^\flat}\le\abs F$, so $\norm{F^\flat}_2^2\le\#I$. Where $F^\flat\ne F$ we have $\ell>R/2$, so $\tilde\ell\ge b^2/2\ge b$ and
$b^{3r^3f}\abs{F^\flat-F}\le\tilde\ell^{3r^3f}\abs F\le w\le a$. Multiplying the two bounds $\abs{F^\flat-F}\le b^{-3r^3f}a$ and $\abs{F^\flat-F}\le b^{-3r^3f}w$ and integrating,
\[
  \norm{F^\flat-F}_2^2\le b^{-6r^3f}a\int w\le b^{400r^2-6r^3f}\,\#I\le b^{-2r^3f}\,\#I,
\]
since $100r^2\le r^3\le r^3f$.

(d) For $s\in H$, left translation by $s$ normalises $U$ and preserves its Haar measure, and the characters cancel in $W(y)\otimes W(y)^*$; so $\int_{U\backslash G_1}W(sy)\otimes W(sy)^*=\int W\otimes W^*$. With $W(sy)=\pi(s)W(y)$ this
says that the operator $T=\int W\otimes W^*$ commutes with $\pi(H)$, hence is a scalar by irreducibility, and its trace is $\norm W_2^2$. For $F$ this is $\#I$, so $T=1$; for $F^\flat$ the scalar lies in $[0,\norm{F^\flat}_2^2/\#I]\subseteq[0,1]$.
\end{proof}

\subsection{The open cell}\label{ss:open-cell}
For $\gamma\in G_1$ let $Z(\gamma)$ be the matrix of products of $f$ with $\gamma f$. The \emph{open cell} $\Omega$ is the set of invertible $Z$ whose inverse has last diagonal entry $\xi$
with $\abs\xi<1$; on it $\nu(Z)^2=1-\abs\xi^2$. There is an explicit real-analytic section $Z\mapsto\gamma_Z\in G_1$ with $Z(\gamma_Z)=Z$, with polynomial bounds for it and its
derivative where $Z$, $Z^{-1}$ and $\nu^{-1}$ are bounded (\emph{bounded in the cell}); by Witt's theorem $Z(\gamma)=Z\in\Omega$ determines $\gamma$ up to the fixer $U^0H$ of the frame on
both sides.
\lean{New.RealPlace.invCorner, New.Shape.openCell, New.RealPlace.oneSubNormSqInvCorner, New.RealPlace.IsBoundedInCell, New.RealPlace.diagLast, New.RealPlace.sectionCoeff, New.RealPlace.sectionFrame, New.RealPlace.sectionMatrix, New.RealPlace.mem_openCell, New.RealPlace.invCorner_conjTranspose, New.RealPlace.conjTranspose_mem_openCell_iff, New.RealPlace.gramDiscReal_eq_norm_det_sq_mul, New.RealPlace.mem_openCell_iff, New.RealPlace.continuous_gramDiscReal, New.RealPlace.isOpen_openCell, New.RealPlace.oneSubNormSqInvCorner_pos, New.RealPlace.differentiableAt_sectionMatrix, New.RealPlace.norm_sectionMatrix_le_and_norm_fderiv_le, New.RealPlace.IsBoundedInCell.norm_sectionMatrix_le, New.RealPlace.sectionMatrix_isometry, New.RealPlace.gramSection, New.RealPlace.coe_gramSection, New.RealPlace.measurable_gramSection, New.RealPlace.realFrameGram_gramSection, New.RealPlace.exists_eq_mul_gramSection_mul}

We say that $Z$ is \emph{bounded in the cell by $P$} if $Z\in\Omega$ and $\norm Z$, $\norm{Z^{-1}}$ and $\nu(Z)^{-1}$ are at most $P$. Let $F$ be the matrix with the columns $f$, and $F'$ that with the columns
$e^*_1,\dots,e^*_\varrho,x_{k_0}$ for a fixed index $k_0$. For $Z\in\Omega$ let $\zeta$ be the last row of $Z^{-1}$ and $Y(Z)$ the matrix with last row $(0,\dots,0,-1)$ and other rows those of $-\zeta^*\zeta$, halved outside the last
column. Then $F^\vee(Z)=F\,Y(Z)+F'\,\mathrm{diag}(1,\dots,1,\nu(Z))$ is a family dual to the frame ($F^*J_1F^\vee=1$) with Gram matrix $-\zeta^*\zeta$, the congruence of the Gram matrix $D$ of the frame by $Z^{-1}$. The section $\gamma_Z$ is the isometry
that maps $F$ to $F^\vee(Z)Z$, maps $F^\vee(Z^*)$ to $F(Z^*)^{-1}$ and fixes the $x_i$, $i\ne k_0$; its matrix is a polynomial in the entries of $Z$, $Z^{-1}$, $\nu$ and $\nu^{-1}$, written out in the archive.

\begin{proposition}[The section of the frame Gram map]\label{prop:gram-section}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $Z\in\Omega$, then $\gamma_Z\in G_1$ and $Z(\gamma_Z)=Z$. The map $Z\mapsto\gamma_Z$ is measurable on all matrices (the identity off $\Omega$) and real differentiable on $\Omega$.
\item If $Z(\gamma)=Z\in\Omega$, then $\gamma=s\gamma_Zs'^{-1}$ with $s$, $s'$ in the fixer $U^0H$ of the frame.
\item If $Z$ is bounded in the cell by $T\ge4$, then $\norm{\gamma_Z}\le T^{18}$ and the real derivative of $Y\mapsto\gamma_Y$ at $Z$ has norm at most $T^{25}$.
\item (Perturbation.) Let $Z$ be bounded in the cell by $T\ge4$ and $\norm{Y-Z}<T^{-6}$. Then $Y$ is invertible with $\norm{Y^{-1}}\le2T$ and $\norm{Y^{-1}-Z^{-1}}\le2T^{-4}$, $\nu(Y)^2\ge(1-8T^{-2})\nu(Z)^2$, and $Y$ is bounded in the cell by
$2T$; if moreover $T\ge8$ and $T\ge n$, then $\mathfrak g(Y)\ge\mathfrak g(Z)/2$.
\item (Sizes at and near a point.) If $n\le M$, the entries of $Z$ are at most $M^2$ and $\mathfrak g(Z)\ge M^{-1}$, then $Z$ is bounded in the cell by every $T\ge M^{8n}$. If moreover $M\ge8n$ and $P\ge M^{9n}$, every $Y$ with
$\norm{Y-Z}<P^{-6}$ has $\mathfrak g(Y)\ge\mathfrak g(Z)/2$ and is bounded in the cell by $P$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The products of $F$ with $\gamma_ZF=F^\vee(Z)Z$ are $F^*J_1F^\vee(Z)Z=Z$; the products of $F^\vee$ with $F$ are the identity off the last index, because $F^*J_1F'=\mathrm{diag}(1,\dots,1,0)$ and $F^*J_1F=\mathrm{diag}(0,\dots,0,-1)$, and the factor
$\mathrm{diag}(0,\dots,0,-1)$ keeps only the last row $(0,\dots,0,-1)$ of $Y(Z)$. That $\gamma_Z$ is an isometry is checked in the span of the orthonormal columns $(F\,|\,F')$, where $\gamma_Z$ acts as $yx^{-1}$ for the
matrices $x$, $y$ whose columns are $(FZ^{-1}\,|\,F^\vee(Z^*))$ and $(F^\vee(Z)\,|\,F(Z^*)^{-1})$: these two families have the same Gram matrix, which reduces to polynomial identities in the entries of $Z^{-1}$ given
$\nu^2=1-\abs\xi^2$; on the orthogonal complement $\gamma_Z$ is the identity. The entries are holomorphic in $(Z,W)$ at $W=Z^*$ near $\Omega\times\Omega$, the square root being taken of $1-\xi(Z)\xi(W)$, which lies in the slit plane; restricting to
$W=Z^*$ gives real differentiability, and measurability follows. (b) The families $(F\,|\,\gamma F)$ and $(F\,|\,\gamma_ZF)$ have the same Gram matrix, which is invertible because its determinant is $\pm\mathfrak g(Z)\ne0$
(\cref{prop:length-frames}(c)). By Witt's theorem some $g$ carries one to the other; $g$ fixes the frame, and so does $\gamma_Z^{-1}g\gamma$. (c) Write the matrix of $\gamma_Z$ as the value at $W=Z^*$ of a matrix in two variables $(Z,W)$. If $P\ge8$, $Z$ is bounded in the cell by $P$ and $W\in\Omega$ has $\norm{W^{-1}}\le P$, the formula gives the norm bound $P^{12}$:
$\norm{Y}\le2+8P^2$ for the coefficient matrix, $\abs s\le2$ and $\abs{s^{-1}}\le2P$ for the root $s$ of $1-\xi(Z)\xi(W)$, and the factors $F$, $F'$ have norm one. By (d) every $(Y,W)$ in the ball of radius $T^{-6}$ about $(Z,Z^*)$
satisfies these hypotheses with $P=2T\ge8$, so $\norm{\gamma_Z}\le(2T)^{12}\le T^{18}$ (as $2^{12}\le T^6$), and the two-variable matrix is holomorphic and bounded by $(2T)^{12}$ on that ball; Schwarz's lemma bounds its derivative at the centre by
$2(2T)^{12}T^6\le T^{25}$ (as $2^{13}\le T^7$). (d) $Y=Z(1+Z^{-1}(Y-Z))$ with $\norm{Z^{-1}(Y-Z)}\le T^{-5}\le1/2$ gives the inverse with $\norm{Y^{-1}}\le2T$, and
$Y^{-1}-Z^{-1}=Y^{-1}(Z-Y)Z^{-1}$ has norm at most $2T^{-4}$. Hence $\abs{\xi(Y)-\xi(Z)}\le2T^{-4}$, and since $\nu(Z)^2\ge T^{-2}$, $\nu(Y)^2\ge\nu(Z)^2-4T^{-4}\ge(1-8T^{-2})\nu(Z)^2$; the other bounds follow. For $\mathfrak g=\abs{\det}^2\nu^2$, write
$Z=(1-E)Y$ with $E=(Y-Z)Y^{-1}$, $\norm E\le2T^{-5}$; then $\abs{\det Z}\le(1+2T^{-5})^n\abs{\det Y}$, and
$\mathfrak g(Y)\ge(1+2T^{-5})^{-2n}(1-8T^{-2})\,\mathfrak g(Z)\ge e^{-4n/T^5}\cdot\frac78\,\mathfrak g(Z)\ge\frac12\mathfrak g(Z)$ for $T\ge8$ and $T\ge n$. (e) The operator norm of $Z$ is at most $nM^2\le M^3$.
By \eqref{eq:disc-nu}, with $\abs{\det Z}\le M^{3n}$ and $\nu(Z)^2\le1$, the inequality $M^{-1}\le\abs{\det Z}^2\nu^2$ bounds each factor below: $\abs{\det Z}^{-1}\le M^{1/2}$ and $\nu^{-2}\le M^{6n+1}$, so $\nu^{-1}\le M^{3n+1}$.
Cramer's rule gives $\norm{Z^{-1}}\le\abs{\det Z}^{-1}\norm{\mathrm{adj}\,Z}\le M^{1/2}\,n!\,M^{2(n-1)}\le M^{8n}$, as $n!\le M^n$. The second statement is (d) with $T=P/2$.
\end{proof}

\begin{theorem}[Mean value inequality]\label{thm:mean-value}
For measurable $f\ge0$ on $G_1$,
\[
  \int_\Omega c_G\,\mathfrak g(Z)^{k-1}\int_{U^0H}\int_{U^0H}f(s'\gamma_Zs)\,ds\,ds'\,dZ\le\int_{G_1}f ,
\]
with $c_G=\vol\U(k)/\vol\U(r)$ times the area of the unit sphere of $\C^k$. The law of $s\gamma_Z$ with density proportional to $\mathfrak g(Z)^{k-1}$ is at most the fibre measure of the
Gram map $Y\mapsto{}^t\bar YJ_1Y$ over the Gram matrix of the frame.
\end{theorem}
\lean{New.RealPlace.lintegral_gramSection_le, New.RealPlace.leGramFibre_gramSectionMeasure, New.RealPlace.lintegral_eq_lintegral_sphereMass_mul_dualFrameOfGram, New.RealPlace.dualFrameOfGram, New.RealPlace.gramSectionMeasure, New.RealPlace.sphereMass, New.Shape.openCellConst, New.Shape.openCellConst_pos, New.Shape.scaledVolumeRatio}

\begin{proof}
\emph{Dual tuples.} The tuples of $n$ vectors dual to the frame are $J_1F+Rp$, where $R$ has the columns $e_b$ and $x_i$ and $p$ runs over matrices. Every such tuple is $s\,y(T)$ for its Gram matrix $T$ and an element $s$ of the
fixer $U^0H$, where $y(T)$ is the standard dual tuple $e^*_b+\frac12\sum_aT_{ab}e_a$ ($b<n$), $-z+\sum_aT_{a,t}e_a+\sqrt{1+T_{tt}}\,x_{k_0}$ (defined when $1+T_{tt}\ge0$). Choosing first the $\varrho$ vectors $e^*_b+\dots$, which fixes the upper left block of $T$
and the unipotent part of $s$, and then the last vector, whose part in $X_0$ runs over a sphere of squared radius $1+T_{tt}$ (polar coordinates in $X_0$, with $H$ rotating it), Lebesgue measure is
\[
  dp=2^{-\varrho}\,m_k(1+T_{tt})\,dt\,ds,\qquad m_k(\rho)=\frac{\pi^k\rho^{k-1}}{(k-1)!}\ (\rho>0),
\]
with $t$ the real coordinates of $T$ and $ds$ Lebesgue measure on the unipotent parameters times the Haar probability measure of $H$.

\emph{Frames with given products.} For invertible $Z$, the tuples $y$ whose products with the frame form $Z$ are $y=y'Z$ with $y'$ dual to the frame, of Gram matrix $T'=Z^{-*}TZ^{-1}$ if $y$ has Gram matrix $T$. The substitution
costs $\abs{\det Z}^{2(\varrho+k)}$ in $dp$ and $\abs{\det Z}^{2(\varrho+1)}$ in $dT$, so $dp=\abs{\det Z}^{2(k-1)}2^{-\varrho}m_k(1+T'_{tt})\,dt\,ds$. At the Gram matrix $T_0=D$ of the frame, $T'=-\zeta^*\zeta$ and $1+T'_{tt}=\nu(Z)^2$, the dual tuple is
$F^\vee(Z)$, and $y(T')Z=\gamma_ZF$. By \eqref{eq:disc-nu}, $\abs{\det Z}^{2(k-1)}2^{-\varrho}m_k(\nu^2)=2^{-\varrho-1}\sigma_k\,\mathfrak g(Z)^{k-1}$, with $\sigma_k=2\pi^k/(k-1)!$ the area of the unit sphere of $\C^k$.

\emph{Below the fibre measure.} For a tuple $E$ of vectors, say that a measure $m$ on $G_1$ is \emph{below the fibre measure over $E$} if, for every lower semicontinuous $K\ge0$ on tuples $Y$ of the size of $E$ with
$\int_{T(Y)\in S}K\,dY\le C\vol S$ for all small open sets $S$ of hermitian matrices near the Gram matrix of $E$, one has $\int K(gE)\,dm(g)\le C$; here $T(Y)={}^t\bar YJ_1Y$ in its real coordinates and $dY$ is Lebesgue measure. This
is the sense in which the image of $m$ under $g\mapsto gE$ is at most the fibre measure $dY/dT$ of the Gram map \cite{Siegel1935}.

\emph{The section.} Let $\lambda$ be the law of $s\gamma_Z$ under $2^{-\varrho-1}\sigma_k\mathfrak g(Z)^{k-1}dZ\,ds$, $Z\in\Omega$. It is below the fibre measure over $F$: in the coordinates $(T,Z,s)$ above, the tuples with $Z\in\Omega$ have Lebesgue
measure with the density computed, continuous in $T$ at $T_0$, and the tuples with $Z\notin\Omega$ only add to $\int_{T(Y)\in S}K\,dY$.

\emph{From frames to Haar measure.} Three facts on the fibre measure give the comparison. (i) On bases, a measure below the fibre measure over the standard basis is at most $\vol\U(r)/2^r$ times Haar measure of $G_1$, normalised through its
compact dual; this is the computation of the fibre measure of the Gram map on bases. (ii) If $m$ is below the fibre measure over $E$, and $\nu$ fixes $E$ almost everywhere and maps, by $g\mapsto gE'$, to a measure below the fibre measure
of $Y'\mapsto({}^t\bar EJ_1Y',T(Y'))$ over $E'$, then $m*\nu$ is below the fibre measure over the joined tuple $(E,E')$, because Lebesgue measure on $(Y,Y')$ is the product. (iii) For $E'$ the dual vectors $e^*_b$, the measure
$2^{-\varrho}du$ on $U^0$ satisfies the hypothesis of (ii), by the coordinates of the dual tuples above; and for $E'$ the basis $x_i$ of $X_0$, the complement of the tuple $(f,e^*)$, which is definite, the measure $\vol\U(k)2^{-k}dh$ on $H$ does,
by (i) for $\U(k)$. Applying (ii) twice to $m=\lambda$ and then (i),
\[
  \lambda*2^{-\varrho}du*\frac{\vol\U(k)}{2^k}dh\le\frac{\vol\U(r)}{2^r}\,dg,\qquad\text{so}\qquad\lambda*ds\le\frac{\vol\U(r)}{2^{\varrho+1}\vol\U(k)}\,dg,
\]
as $r=k+2\varrho+1$. Integrating $f$ against $\lambda*ds$ gives the triple integral of the theorem with density $2^{-\varrho-1}\sigma_k\mathfrak g(Z)^{k-1}$; multiplying by $2^{\varrho+1}\vol\U(k)/\vol\U(r)$ turns it into $c_G\,\mathfrak g(Z)^{k-1}$ with
$c_G=\sigma_k\vol\U(k)/\vol\U(r)$. The second statement of the theorem is the paragraph on the section.
\end{proof}

\begin{theorem}[Open cell bound]\label{thm:open-cell}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $F$ satisfy Schur's bound with constants $P\ge8r$ and $D$, let every $Y$ within $P^{-6}$ of $Z$ be bounded in the cell by $P$ with $\mathfrak g(Y)\ge c>0$, and let $\varphi$ be integrable,
vanishing where $\norm y>P^{20}$. Then $\int\norm{\int\varphi(y)F(\gamma_Z(uh)^{-1}y)dy}^2$ over $(h,u)\in H\times U^0$ with $\norm u\le P^{20}$, for Haar measure times $c_Gc^{k-1}$, is at most
$P^{2000n^2}D\int\abs\varphi^2$.
\item For a Bessel system (\cref{def:bessel-system}) $X$ of scale $B$, if $\mathfrak g(Z(\gamma))>0$ and some $y$ has $y$, $\gamma^{-1}y$ in the frame box of radius $\rho\ge B$, there are a compact $A$,
shifts in the fixer of the frame averaged by a probability measure, and a measure $\nu$ of mass at most
\[
  \Bigl(\frac{\rho^{9n}}{\mathfrak g}\Bigr)^{10^5n^4}\frac{(\#I)^2}{\deg\cdot c_G\cdot(\mathfrak g/2)^{k-1}}
\]
such that the mean of $\norm{\int_A\varphi(z)W(\gamma tz)\otimes\overline{W(tz)}dz}^2$ is at most $\int\abs\varphi^2d\nu$ for bounded measurable $\varphi$.
\item For systems $X_v$ at all infinite places and $\varphi$ of modulus at most $1$, invariant under the fixers, with $\varphi\cdot(W^\flat(y)\otimes W^\flat(\gamma^{-1}y)^*)$ supported in the boxes, the integral of
this product has compact support and norm at most the root of the product of the local bounds of (b), plus $\int\abs\varphi\cdot\norm{W\otimes W^*-W^\flat\otimes W^{\flat*}}$.
\end{enumerate}
\end{theorem}
\lean{New.RealPlace.lintegral_gramSection_integral_le, New.lintegral_mul_le_of_frameMatrix_le, New.RealPlace.HasDerivWords, New.RealPlace.HasDerivWords.exists_hasDerivAt_gramSection_mul, New.RealPlace.sobolev_const_mul_le_pow, New.RealPlace.lintegral_gramSection_le_of_hasDerivWords, New.RealPlace.convolutionWeight, New.RealPlace.hasDerivWords_integral, New.volume_upperEntries_closedBall_le, New.Shape.fixerMeasure, New.Shape.fixerBall, New.RealPlace.isBoundedInCell_of_inv_le_gramDiscReal, New.RealPlace.gramDiscReal_div_two_le_and_isBoundedInCell, New.BesselSystem.IsOpenCellBound, New.BesselSystem.exists_isOpenCellBound, New.BesselSystem.IsKernelBound, New.BesselSystem.exists_isKernelBound_gramSection, New.isL2Contraction_of_columns, New.BesselSystem.isL2Contraction_gramSection, New.pairingBoundSq, New.BesselSystem.pairKernel, New.BesselSystem.piKernel, New.BesselSystem.enorm_integral_pairKernel_cut_le, New.BesselSystem.exists_isCompact_enorm_integral_piKernel_le, New.BesselSystem.hasCompactSupport_and_enorm_integral_piKernel_le}

The proof of (a) rests on three lemmas.

\begin{lemma}[Unfolding along the frame]\label{lem:unfold-frame}
Let $w,\phi\ge0$ be measurable on $G_1$, $w$ left invariant under $R$ and $\phi$ of integral at most $K$ on every orbit of $U^0$, and let $R_0\ge1$ bound the entries of $m(s)$ for every $s\in U$ with $\phi(y)\ne0\ne\phi(sy)$ for some $y$. Then
$\int_{G_1}\phi w\le K(2R_0)^{2n^2}\int_{U\backslash G_1}w$. If $Q$ is a measurable set of matrices bounded in the cell by $P\ge1$ with $\mathfrak g\ge c>0$ on $Q$, then
\[
  \int_Q\int_{H\times U^0}w\bigl(\gamma_Z(uh)^{-1}\bigr)\,c_Gc^{k-1}\,du\,dh\,dZ\le(2P^2)^{2n^2}\int_{U\backslash G_1}w .
\]
\end{lemma}

\begin{proof}
Unfold along $U$; it suffices to bound $\int_U\phi(sy)\,ds$. Write $s=u\,\tilde x\,u_0$ with $u\in U^0$, $\tilde x$ the unitriangular lift of the entries $x$ above the diagonal of $m(s)$, and $\phi(u_0y)\ne0$: the integral over $u$ is at most $K$, and it
vanishes unless all coordinates of $x$ lie in the disc of radius $R_0$; the box of these coordinates has volume at most $(2R_0)^{2n^2}$. For the second statement, let $\chi$ be a cutoff function for $U^0$ and $\phi$ its product with the
indicator of $\{y:Z(y)\in Q\}$; compute $\int\phi w$ once in the coordinates of \cref{thm:mean-value}, where on $Q$ the density of the open cell is at least $c_Gc^{k-1}$ and along an orbit of the fixer only $\chi$ changes, with integral $1$; and once by
the first statement. If $Z(y)$ and $Z(sy)$ are bounded in the cell by $P$ and $s\in U$, the entries of $m(s)$ are at most $P^2$, since $Z(y)=m(s)^*Z(sy)$ by \cref{lem:frame-vectors}(b).
\end{proof}

\begin{lemma}[Sobolev at the section]\label{lem:sobolev-section}
Let $(V_w)$ be a family of measurable functions indexed by words in an alphabet $\mathcal L$, with norms left invariant under $R$, such that along a curve with $\gamma'=\gamma X$, $\norm X\le C$, the derivative of
$V_w\circ\gamma$ exists with norm at most $\Lambda C\sum_{\lambda\in\mathcal L}\norm{V_{\lambda w}\circ\gamma}$, where $\Lambda\ge0$ and $\#\mathcal L\,\Lambda\le P^{44}$. Let $P\ge8r$, let every $Y$ within $P^{-6}$ of $Z$ be bounded in the cell by $P$ with $\mathfrak g(Y)\ge c>0$, and
let $\int_{U\backslash G_1}\norm{V_w}^2\le K$ for $\abs w\le2n^2$. Then
\[
  \int_{\norm u\le P^{20}}\bigl\|V_\emptyset\bigl(\gamma_Z(uh)^{-1}\bigr)\bigr\|^2\,c_Gc^{k-1}\,du\,dh\le P^{550n^2}K.
\]
\end{lemma}

\begin{proof}
Choose real linear coordinates $Y=Z+e(x)$ on the matrices of size $n$, preserving Lebesgue measure, whose coordinate vectors have norm at most $P^2/4$, such that the cube $[0,P^{-8}]^{2n^2}$ lies within $P^{-6}$ of $Z$. Along a
coordinate line $t\mapsto\gamma_{p(t)}k$ with $\norm k\le P^{20}$, the logarithmic derivative of $\gamma_{p(t)}k$ has norm at most $P^{85}$ by \cref{prop:gram-section}(c),(d), so the derivatives of $t\mapsto V_w(\gamma_{p(t)}k)$ are bounded by
$\Lambda P^{85}$ times the next members of the family. Sobolev's inequality on the cube (the value at a corner bounded by the mean squares of the mixed derivatives of order at most one in each coordinate) costs at most
$2P^8(1+(\#\mathcal L\Lambda P^{85})^2)$ per coordinate; integrating over the cube with \cref{lem:unfold-frame} costs $2P^2$ per coordinate. The product over the $2n^2$ coordinates is at most $(P^{275})^{2n^2}=P^{550n^2}$.
\end{proof}

\begin{lemma}[Derivatives of convolutions]\label{lem:convolution-derivatives}
Let $V_w$, for words $w$ in the matrix units, be bounded continuous functions on $G_1$ such that the derivative of $V_w\circ\gamma$ along $\gamma'=\gamma X$ is $\sum_{a,b}X_{ab}V_{(a,b)w}\circ\gamma$. Let $\psi$ be integrable weights on $G_1$, indexed by words in
the letters $((a,b),c,d)$, with $\psi_{((a,b),c,d)i}(y)=\psi_i(y)\,(y^{-1})_{ad}\,y_{cb}/R_0^2$. Then the functions $g\mapsto\int\psi_i(y)V_{i'}(gy)\,dy$, with $i'$ the word of the first components of $i$, satisfy the hypothesis of
\cref{lem:sobolev-section} with $\Lambda=R_0^2$.
\end{lemma}

\begin{proof}
Let $G_i(g)=\int\psi_i(y)V_{i'}(gy)\,dy$ and let $\gamma$ be a curve with $\gamma'=\gamma X$, $\norm X\le C$. For fixed $y$ the curve $\gamma(t)y$ has $(\gamma y)'=(\gamma y)(y^{-1}Xy)$, so by hypothesis
\[
  \frac d{dt}V_{i'}(\gamma(t)y)=\sum_{a,b}(y^{-1}Xy)_{ab}\,V_{(a,b)i'}(\gamma(t)y),\qquad (y^{-1}Xy)_{ab}=\sum_{c,d}(y^{-1})_{ad}X_{dc}y_{cb}.
\]
Multiplying by $\psi_i(y)$ and writing $\lambda=((a,b),c,d)$, the factor $\psi_i(y)(y^{-1})_{ad}y_{cb}$ is $R_0^2\,\psi_{\lambda i}(y)$, and the first components of $\lambda i$ form the word $(a,b)i'$. The derivatives are dominated by
$R_0^2C\sum_\lambda\abs{\psi_{\lambda i}}\sup\norm{V_{(a,b)i'}}$, which is integrable, so we may differentiate under the integral:
\[
  \frac d{dt}G_i(\gamma(t))=\sum_\lambda R_0^2X_{dc}\,G_{\lambda i}(\gamma(t)),
\]
whose norm is at most $R_0^2C\sum_\lambda\norm{G_{\lambda i}(\gamma(t))}$, because $\abs{X_{dc}}\le\norm X\le C$.
\end{proof}

\begin{proof}[Proof of \cref{thm:open-cell}]
(a) Let $V_w$ be the right derivatives of $F$ given by \cref{thm:bessel-schur}(a), and $\psi_i$ the weights of \cref{lem:convolution-derivatives} built from $\varphi$ with $R_0=P^{20}$; as $\varphi$ vanishes where $\norm y>P^{20}$, $\abs{\psi_i}\le\abs\varphi$. By Schur's
bound the convolutions $g\mapsto\int\psi_i(y)V_{i'}(gy)\,dy$ have squared norms at most $P^{2\abs i}D\int\abs\varphi^2\le P^{4n^2}D\int\abs\varphi^2$ for $\abs i\le2n^2$. There are $r^4$ letters and $\Lambda=P^{40}$, so $\#\mathcal L\Lambda\le P^{44}$, and
\cref{lem:sobolev-section} gives the bound $P^{550n^2}P^{4n^2}D\int\abs\varphi^2\le P^{2000n^2}D\int\abs\varphi^2$.

(b) Put $Z=Z(\gamma)\in\Omega$ and $M=\rho^{9n}/\mathfrak g(Z)$. The entries of $Z$ are at most $\rho^2$ by \cref{lem:frame-vectors}(b), so $\mathfrak g(Z)\le\rho^{8n}$ and $\rho\le M$, $M^{-1}\le\mathfrak g(Z)$; let $M_0=M^{9n}$ and $P=(M_0^5)^n$. By \cref{prop:gram-section}(b),
$\gamma t(h,u)=s\gamma_Z(uh)^{-1}$ for some $s\in R$ and a measurable $t\colon H\times U^0\to U^0H$. Take $A$ a compact tube over a set $\Omega_0\subseteq U^0$ of elements of norm at most $P^{20}$, the probability measure $m$ the fixer
measure conditioned on $\Omega_0$, and $\nu$ the measure $\norm W^2\,dz$ on $A$ times $(m(\Omega_0))^{-1}P^{2000n^2}\#I/\deg$. The Bessel system satisfies Schur's bound with $P\ge B^5$ and $D=\#I/\deg$ (\cref{def:bessel-system}); the near-point bounds
of \cref{prop:gram-section}(e) give the hypothesis of (a) with $c=\mathfrak g(Z)/2$. For each column of the kernel, (a) bounds the mean over $m$ of $\norm{\int_A\varphi(z)W(s\gamma_Z(uh)^{-1}z)\overline{W_j(tz)}\,dz}^2$; the norm of
$\int\psi(y)W(sgy)\otimes\overline{W(ty)}$ does not depend on $s,t\in R$. The mass of $\nu$ is at most $M^{10^5n^4}(\#I)^2/(\deg c_G(\mathfrak g/2)^{k-1})$, by $\int_A\norm W^2\le K(2R^2)^{2n^2}\#I$ for the measure $K$ of the fibres of $A$ along $U^0$, and
the identity $P^{2000n^2}M_0^5(MP^{40})^{2n^2}=M^{93600n^4+2n^2+45n}\le M^{10^5n^4}$. Finally, if $z$ is in the frame box of radius $\rho\le M$ and $\ell(s\gamma_Z(uh)^{-1}z)\le M$, then $\norm{u^{-1}z}\le M_0^{5}$: move $\gamma_Zz$ by an element of $U$ to a point of
norm at most $M$, and express the columns $z^{-1}e^*_a$ through the frames at both points with coefficients from $Z^{-1}$; so $z\in A$ for the tube of radius $M_0^5$.

(c) At each place (b) gives a compact $A_v$, measures $\nu_v$ and probability measures $m_v$ on the shifts. The operator bounds multiply over the places, so the mean over the product of the $m_v$ of the squared norm of the
pairing is at most $\int\abs\varphi^2d\prod\nu_v\le\prod_v\nu_v(G_1)$, as $\abs\varphi\le1$; hence some shift $t$ does no worse than the mean, and $\varphi$, being invariant under the fixers, is unchanged by it. After the translation by $t$ the cut
integrand lives on the compact set $\prod A_v$, where the difference with the uncut integrand is bounded by $\int\abs\varphi\,\norm{W\otimes W^*-W^\flat\otimes W^{\flat*}}$. The kernel $W(y)\otimes W(\gamma^{-1}y)^*$ is the adjoint of $W(\gamma^{-1}y)\otimes W(y)^*$, and
$\gamma^{-1}$ has the same discriminant as $\gamma$.
\end{proof}

\subsection{Bessel systems}\label{ss:bessel-systems}

\begin{definition}[Bessel system]\label{def:bessel-system}
A \emph{Bessel system} of scale $b\ge8r$ and decay rate $f$ consists of a finite set $I$, continuous functions $W$, $W^\flat\colon G_1\to\C^I$, a degree $\deg>0$ and an irreducible
unitary representation $\pi$ of $H$ on $\C^I$, such that $(W,W^\flat)$ is a cut pair of type $\pi$ with decay rate $f$ (\cref{thm:bessel-schur}(c)), $W$ satisfies Schur's bound with
constants $P$ and $\#I/\deg$ for every $P\ge b^5$, and $W^\flat$ has the \emph{local bounds} of \cref{thm:local-band-limits}: a sieve system of forms whose top form is the inner product
of normalised orbital integrals of $W^\flat$.
\end{definition}
\lean{New.BesselSystem, New.HasLocalBounds, New.FullOrCut.select, New.besselOrbitalIntegral, New.normalizedOrbitalIntegral, New.RealPlace.gramDiscReal, New.Shape.openCellConst}

\begin{theorem}[Bessel systems exist]\label{thm:bessel-systems-exist}
For admissible data and each infinite place $v$ there is a Bessel system of scale $b$ and decay rate $f$ whose full function is the Bessel function of the discrete series of
parameter $2\varsigma(v)$ (the target parameter, doubled) and whose type has the column numbers of the weight at $v$. Its degree is the formal degree, so that
$\deg_v$ is the dimension of the corresponding representation of the compact form, and $\log\prod_v\deg_v$ lies within explicit bounds; each system has at most $b^{2k}$
coordinates. The filling data of $D$ consist of $N$, $p_0$, $p_1$ with their chosen places, $\pi_N$, the generator $\varpi$ of the different, the level $K_0$ of $X_0$ and these
systems; the level $K_0$ is the preimage of the principal congruence subgroup $K(M)$, which includes the congruence modulo $\pi_N$.
\end{theorem}
\lean{New.Data.exists_besselSystem, New.Data.filling, New.Data.isDiscreteSeriesBessel_filling_besselSystem, New.Data.levelX_zero_eq_comap, New.Data.card_X₀, New.Data.unitarySignFrameY, New.Data.exists_unitary_schur_rep, New.Data.weylDimensionPoly_paramW_le, New.Data.volU_div_volU_le, New.Data.scaledVolumeRatio_le, New.Data.weylDimensionPoly_mul_scaledVolumeRatio_le, New.Data.abs_paramW_le, New.Data.exists_lowestKType_eq_ite, New.Data.realPlaceSizes, New.Data.exponent_add_le_mul_sq_r, New.Data.liftWeight_add_columnCount_le, New.Data.rank_add_le_cube, New.Data.rank_sq_mul_log_le, New.IsBesselFunction.integral_dsKernel_mul_eq_of_convolve_eq, New.Data.natCast_levelPrime_dvd_iff}

\begin{proof}
\emph{The type.} Let $\pi$ be the representation of $H=\U(X_0)$ given by the Schur matrices of the weight with the column numbers of the weight at $v$, written in an orthonormal basis for its invariant Gram form (write the positive
Gram matrix as $B^*B$ and conjugate by $B$). It is continuous, unitary and irreducible, and at a highest weight unit vector $e$ its coefficient $\langle e,\pi(h)e\rangle$ is the discrete series coefficient $c_u$ of the
parameter $u$ of this weight, a product of principal minors in the decreasing order of $u$. The lowest weight of $u$ is the number of columns of height one at a single index and $0$ elsewhere, and the entries of $u$ are at most $3a$.

\emph{The parameter.} Let $l=2\varsigma(v)$ in a unitary frame with the signs of $Y_0$. Its entries are at most $3a$; it is steep for $B$ (\cref{prop:grids}) with $3B$ plus the column number at most $b^2$; its gap exceeds $500r^3$ by at least
$r^7$, and $r^7\ge10^{30}((r+k)^2\log b^3)^3$ by \cref{prop:sizes}. Its formal degree is Weyl's dimension polynomial at $l$, at most $b^{2r^2}$ since each of the at most $r^2$ halved differences is at most $3a\le b^2$.

\emph{The point.} With $\beta=b^3\ge r+k+3a$, \cref{thm:bessel-average}(c) gives $x$ with $\ell(x)\le b^{5n}$ at which $V(x)\le\beta^{20(r+k)^2}\abs{\text{period}}$, and by \cref{thm:bessel-average}(b) $V(x)\le b^{60(r+k)^2}\deg\norm{W_x}^2$. As $k<r$,
$m=60(r+k)^2\le240r^2\le301r^2$.

\emph{The functions.} \Cref{thm:bessel-schur}(b),(c) give $F=cW_x$, reproduced by $e$, and its cut, forming a cut pair; the exponents satisfy $3\cdot20(r+k)^2+99r^2\le400r^2$. Schur's bound for $F$ (\cref{thm:bessel-schur}(a)) holds with every
$P\ge b^5\ge(r+1)^4(3a+r+1+2n^2)$ and $D=\norm F_2^2/\deg=\#I/\deg$. The local bounds of the cut follow from \cref{thm:local-band-limits}, whose size conditions hold with box radius $b^{6n+2}$ and exponent $k-(3n+6)$; they use the norm of the
matrix coefficient of $F$ and the volume of balls. The number of coordinates is the dimension of $\pi$, at most $b^{2k}$, and $\vol\U(k)/\vol\U(r)\le b^{r^2}$, so $\deg_v$ times the constant of the local bounds is at most $b^{4r^2}$.

\emph{The data.} The filling data record $N$, the primes $p_0,p_1$ with the places dividing $\pi_M$, the idele of $\pi_N$, the generator of the different and these systems. The level $D.\mathrm{level}_0$ of $X_0$ is the set of $k$ that satisfy the
congruence modulo $\pi_N$ and reduce to $1$ at the chosen places; as $p_0\ne p_1$ are unramified, $p_0p_1$ divides an integral adele exactly when both primes do, which happens exactly when its components at the chosen places and their
conjugates lie in the maximal ideals. Hence the level is the preimage of $K(M)$, $M=p_0p_1$.
\end{proof}

\section{Filling data and the unfolding of the second moment}\label{sec:unfolding}

The near isometry and the second moment of \cref{thm:spanning-inputs} are statements about the Petersson products of Poincar\'e series of Bessel
functions. This section sets up the abstract data of the \emph{filling theorem}, shows that the Poincar\'e map of \cref{def:poincare} is such a Poincar\'e
series, and unfolds the Petersson products into sums of \emph{amplitudes} over rational points (\cref{thm:unfolding}). The amplitude sums are then
the subject of \cref{sec:terms,sec:remaining,sec:main-term}.

\subsection{Filling data}\label{ss:filling-data}
A \emph{shape} gives $\varrho$, the index set $\kappa$ of $X_0$ and an index $k_0\in\kappa$; the space $V$ is $\varrho$ hyperbolic planes, $X_0$ and a line $Ez$ with $h(z,z)=-N$, and its Gram
matrix in the basis $e_1,\dots,e_\varrho$, $x_i$ $(i\in\kappa)$, $z$, $e^*_1,\dots,e^*_\varrho$ is the split Gram matrix. \emph{Filling data} over $E$ consist of a prime $N=\pi\bar\pi$ split as in
\cref{def:data}, two primes $p_0,p_1\in[b^{10},b^{11}]$ with $f$ chosen places each, $M=p_0p_1$, a purely imaginary generator $\varpi$ of the different, a free level $K_0$ of
$\U(X_0)$, a parameter $b$, and a Bessel system of scale $b$ at each infinite place, subject to size conditions ($10^5\le\varrho$, $1000(2\varrho+2)^9\le k\le f$,
$(200fk\,\mathrm{rd}_E)^{1000}\le b$, \dots). The lattice of $V$ has the basis in which $x_{k_0}$ is replaced by $x_{k_0}/\bar\pi+z/N$. Write $K$ for its stabiliser in the finite adelic
group, $\bar G=\prod\GL(\F_w)$ over the chosen places, $K\to\bar G$ the reduction, and $K(M)$ its kernel. A \emph{class} is a double coset $c$ of $\U(X_0)$ for $K_0$, with
representative $h_c$; the \emph{source} is the Euclidean space with coordinates $(c,i)$, $i$ a tuple of coordinates of the Bessel systems, of dimension $D_X$. The data are
\emph{admissible} if $K_0$ is the preimage of $K(M)$, the reduction is onto, and
\[
  b^{11kf}\mathcal D_{\rm id}\le\mathcal D_{\rm main}\le(M/b^6)^{kf}\mathcal D_{\rm id},\qquad \mathcal D_{\rm id}=\#\bar R_0\cdot D_X,\quad\mathcal D_{\rm main}=\frac{D_X^2}{\deg\cdot\mathrm{mass}_r},
\]
with $\bar R_0$ the reduction of the Bessel subgroup, together with bounds for $\varpi$, the scales of the frame, the number of Bessel coordinates, an index, and the Siegel constant.
\lean{New.Shape, New.Shape.Form.splitGram, New.Shape.BesselIndex, New.Filling, New.Filling.IsAdmissible, New.Filling.M, New.Filling.ratMiddle, New.Filling.latticeMiddle, New.Filling.G, New.Filling.GFin, New.Filling.ResidueGL, New.Filling.BesselCoord, New.Filling.Classes, New.Filling.frameProducts, New.Filling.latticeStabilizer, New.Filling.principalLevel, New.Filling.reducedImage, New.Filling.realM, New.Filling.basisScale, New.Filling.selfDualChar, New.Filling.frameScaleSq, New.Filling.frameScaleProd, New.Filling.unipotentCovolume, New.Filling.siegelConst, New.Filling.termDisc, New.Filling.latticeBasis, New.Filling.toLatticeBasis, New.Filling.ratToAdelic, New.Filling.adelicToInf, New.Filling.adelicToFin, New.Filling.ratToInf, New.Filling.ratToFin, New.Filling.inclHFin, New.Filling.classRep, New.Filling.translateByClassReps, New.Filling.termsOver, New.Filling.classUnipotent, New.Filling.classUnipotent₀, New.Filling.frameBoxRadius, New.Filling.levelMultiples, New.Filling.IsResidueDomain, New.Filling.ratTriangle, New.Filling.reducedPoints, New.Filling.reducedIndicator, New.Filling.IsBoxPartitionOfUnity, New.Filling.besselFn, New.Filling.besselKernel, New.Filling.sourceDim, New.Filling.besselDegree, New.Filling.besselDegree_pos, New.Filling.mainSecondMoment, New.Filling.unipotentOrder, New.Filling.scaledSiegelConst, New.Filling.identitySecondMoment, New.Filling.tailScale, New.Filling.classCutoff, New.Filling.amplitude, New.Filling.amplitudeMajorant, New.Filling.amplitudeSum, New.Filling.ideleM, New.Filling.unipotentChar, New.Filling.Agrees, New.Filling.IsStable, New.Filling.termsOfLink}

The size conditions in full are: $10^5\le\varrho$, $2^{-\varrho}\le b^{-6}$, $(\varrho+1)[E:\Q]\le2^{2\varrho}$, $1000(2\varrho+2)^9\le k\le f$, $(200fk\,\mathrm{rd}_E)^{1000}\le b$, $f\le b/1000$, $\mathrm{rd}_E\le b$, $\varrho+1\le b$,
$b^{19}\le M\le b^{23}$, $N\ge5$, and, with $n=\varrho+1$, $10^{10}n^4\le n^6$, $3n^6+12\le n^7\le k$. The chosen places for $p_i$ are $f$ in number, no place is chosen twice and no conjugate of a chosen
place is chosen, and an integral adele is divisible by $M$ exactly when it and its conjugate vanish modulo every chosen place. Admissibility asks moreover that $\abs\varpi_v\le b$, $1\le\abs{\kappa_v}\le b^{23}$ for
the numbers $\kappa_v$ below, $N\le b^{60n}$, that the Bessel coordinates be at most $b^{2kf}$ in number, that the elements of the stabiliser of the standard lattice of $X_0$ that preserve the lattice of $V$ have index at
least $(N^k/b)^f$ in it, and an upper bound for the Siegel constant of \cref{ss:filling-sizes}.

\emph{Scales.} At an infinite place $v$ put $\kappa_v=M\,v(\varpi)/(2\pi i)$, a real number because $\varpi$ is purely imaginary. The \emph{normalised basis} at $v$ scales $e_a$ by $\kappa_v^{\varrho-a+1}/\sqrt N$, $x_i$ by $1$, $z$ by $1/\sqrt N$ and
$e^*_a$ by the inverse of the scale of $e_a$; it carries the Gram matrix with middle block $\mathrm{diag}(1,\dots,1,-N)$ to the one with middle block $\mathrm{diag}(1,\dots,1,-1)$, so that the rescaled image $\gamma\mapsto\gamma_v$ maps the rational
group $\U(V)(E)$ into $G_1$ at every infinite place. The square of the scale of the frame vector of index $a=0,\dots,\varrho$ is $\kappa_v^{2(\varrho-a)}/N$, and $\Lambda$ denotes the product over $v$ and $a$ of these squares to the
powers $k+2(\varrho-a)$. The \emph{unipotent character} is $\psi_U(u)=\psi_{\rm f}(-\sigma(u)/(M\varpi))$ on the finite adelic points, with $\psi_{\rm f}$ the finite part of the standard additive character and $\sigma$ the sum of the entries just above
the diagonal on the frame; the character $x\mapsto\psi_{\rm f}(-x/\varpi)$ has $\hat\OO_E$ as its own dual, since $\varpi$ generates the different.

\emph{Groups.} For a class $c$, $U_c(M)$ is the group of rational $u\in U$ with $h_c^{-1}uh_c\in K(M)$, and $U^0_c(M)$ its subgroup fixing the frame. The reductions of the integral points of $U$, of $H$ (the copy of $\U(X_0)$) and of the Bessel
subgroup $R=UH$ are written $\bar U$, $\bar H$ and $\bar R_0$. A rational $\gamma$ is a \emph{term over} $(c,s,c')$, $s\in\bar G$, if $h_c^{-1}\gamma h_{c'}\in K$ with reduction $s$; terms compose like a groupoid: the product of terms over $(c,s,c')$ and $(c',t,c'')$ is a term over
$(c,st,c'')$, and the inverse of a term over $(c,s,c')$ is a term over $(c',s^{-1},c)$.

\begin{lemma}[The finite groups $\bar U$, $\bar H$, $\bar R_0$]\label{lem:reduced-groups}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\bar U$, $\bar H$ and $\bar R_0$ are the products of their projections to the chosen places. The factor of $\bar U$ at $w$ consists of the matrices over $\F_w$ that are block upper unitriangular for the levels of the basis, and
$\#\bar U=M^{f\varrho(2k+2\varrho+1)}$; the factor of $\bar H$ is $\GL_k(\F_w)$.
\item $\bar U\cap\bar H=1$, $\bar R_0=\bar U\bar H$ normalises $\bar U$, and $\#\bar R_0=\#\bar U\,\#\bar H$.
\item For admissible data, $\#\bar H$ is the index of $K_0$ in the group of points of $\U(X_0)(\Ad_{\rm f})$ whose image preserves the lattice of $V$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $e\in\hat\OO_E$ be an idempotent with $e\bar e=0$ that reduces to $1$ at a set $P$ of chosen places and to $0$ at the others; it exists because no chosen place is conjugate to a chosen place. If $u$, $u'$ are integral with
$u^*Ju'=J$, then $k=1+e(u-1)+\bar e(u'-1)$ preserves $J$ (the terms with the factor $e\bar e$ vanish), agrees with $1$ where $u$ and $u'$ do, and reduces like $u$ at $P$ and like $1$ elsewhere. Applied to $u$ and its inverse
adjoint $u'=J^{-1}(u^{-1})^*J$, which is again block unitriangular, this shows that the reductions are products over the places. A block unitriangular matrix over $\F_w$ lifts entry by entry to an integral one, completed by its
inverse adjoint. Counting the free entries of the level function with block sizes $1,\dots,1,k+1,1,\dots,1$ gives $\varrho(2k+2\varrho+1)$ entries; over the $2f$ residue fields of orders $p_0$, $p_1$ this gives $M^{f\varrho(2k+2\varrho+1)}$. For $\bar H$
lift a family in $\prod_w\GL_k(\F_w)$ to an integral $k$ that is $1$ away from the chosen places and their conjugates; its image preserves the lattice because either $\pi$ is a unit at $w$ or $w$ has norm $N$ and $k$ is $1$ there.
(b) An element of $\bar U\cap\bar H$ is unipotent and acts only on $X_0$, hence is $1$. Each element of the Bessel subgroup is a product of an element of $U$ and one of $H$, and $R$ normalises $U$. (c) $K_0$ is the
preimage of $K(M)$, the kernel of the reduction onto $\bar H$.
\end{proof}

\begin{lemma}[Strong approximation and the unipotent character]\label{lem:unipotent-character}
Let the data be admissible.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U(E)$ is dense in $U(\Ad_{\rm f})$. For $x\in U(\Ad_{\rm f})$ and $y\in\U(V)(\Ad_{\rm f})$ there is a rational $u\in U$ with $y^{-1}x^{-1}uy\in K(M)$, and then $\psi_U(u)=\psi_U(x)$.
\item For rational $\gamma\in U$, $\prod_v\exp\bigl(\sigma(\gamma_v)-\overline{\sigma(\gamma_v)}\bigr)=\overline{\psi_U(\gamma)}$, and the Bessel function satisfies $W(\gamma_\infty y)=\psi_U(\gamma)^{-1}W(y)$; in particular $W$ is invariant under $U_c(M)$.
\item The rational $\gamma\in U$ with $h_c^{-1}\gamma h_c$ integral map onto $\bar U$, and on them $\psi_U(\gamma)$ depends only on the reduction.
\item If $\gamma\in R(E)$ and $h_c^{-1}\gamma h_d\in K(M)$, then $c=d$ and $\gamma\in U_c(M)$. Every $s\in\bar R_0$ is the reduction of $h_c^{-1}\gamma h_d$ for some class $d$ and rational $\gamma\in R$, for every $c$.
\item (Freeness.) If $\gamma$ is a rational point of the standard unitary group in at most $k$ variables and $g^{-1}\gamma g$ is integral and reduces to $1$ at the chosen places of one of the primes, then $\gamma=1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $U$ is built floor by floor from Heisenberg groups $e^*_a\mapsto e^*_a+v+(\beta-h(v,v)/2)e_a$, whose parameters $(v,\beta)$, a vector and a skew element, can be approximated by rational ones (the skew elements $t-\bar t$, $t\in E$, are dense in the
skew finite adeles); so each floor, and $U(\Ad_{\rm f})$, lies in the closure of $U(E)$. As $y^{-1}K(M)y$ is open, a rational $u$ in $xyK(M)y^{-1}$ exists. Write $u=x\,k'$ with $k'\in yK(M)y^{-1}\cap U$; the character $\psi_U$ is additive on $U$ through $\sigma$, and $\sigma(k')$
is divisible by $M$ with integral quotient at the finite places (\cref{lem:reduced-groups} with $K(M)$ congruent to $1$ modulo $M$), so $\psi_U(k')=1$ because $\hat\OO_E$ is self-dual.

(b) In the normalised basis the sum of the entries above the diagonal on the frame of $\gamma_v$ is $-2\pi i$ times the $v$-component of $-\sigma(\gamma)/(M\varpi)$, by the choice of $\kappa_v$. The product over $v$ of the
exponentials is therefore the archimedean factor of the standard character at $-\sigma(\gamma)/(M\varpi)$, which by the product formula ($\psi$ is trivial on $E$) is the inverse of the finite factor $\psi_U(\gamma)$, that is its conjugate. The
local Bessel functions transform under $U$ by exactly these exponentials.

(c) Given $s\in\bar U$ lift it to an integral point $x$ of $U(\Ad_{\rm f})$ and apply (a) with $y=h_c$; the reduction of $h_c^{-1}uh_c$ is that of $x$, and $\psi_U$ agrees.

(d) Split $h_c^{-1}\gamma h_d$ into a part in $U$ and a part in $H$; the part in $H$ lies in $K(M)$ too and relates the representatives of $c$ and $d$ modulo $K_0$. As $K_0$ is free, $c=d$ and this part is $1$, so $\gamma$ is unipotent.
For the second statement split $h_ck=u\,h$ with $u\in U(\Ad_{\rm f})$, $h\in H(\Ad_{\rm f})$, approximate $u$ by a rational $x$ as in (a), and write $h=\eta\,h_d\,a$ with $\eta$ rational, $d$ a class and $a\in K_0$; then $\gamma=x\eta$ is a term
over $(c,s,d)$, since $h_c^{-1}\gamma h_d$ is $k$ times an element of $K(M)$.

(e) The $f$ chosen places above one prime have norm $p_i\ge b^{10}>(2k)^2$, and a nontrivial element of finite order of $\U(k)$ has eigenvalues whose differences from $1$ are algebraic integers of norm less than $(2k)^{2}$ at
some place above $p_i$; a rational element congruent to $1$ modulo all these places, conjugate into an integral group, has finite order (the definite unitary group is compact at infinity) and hence is $1$.
\end{proof}

\begin{lemma}[Eichler elements]\label{lem:eichler-elements}
Let $E$ contain a primitive $5040$th root of unity. For $a<b$ and an integer $x$ of $E$, $1+M x\,E_{ab}$ is the frame block $m(u)$ of some $u\in U_c(M)$; for every $u\in U_c(M)$ the entries of $m(u)$ above the diagonal are $M$ times integers of
$E$. For a row vector $l$ vanishing at $e_b$, $e^*_b$ for $b\le a$ and integral on the lattice of $c$, and a skew integer $s$, some $u\in U_c(M)$ has in the rows $e_b$ of $u-1$, outside the column $e^*_a$, the row $Ml$ at $e_a$ and zeros
elsewhere, and only the entry $Ms$ at $(e_a,e^*_a)$ when $l=0$.
\end{lemma}

\begin{proof}
For isotropic columns $x$ orthogonal to each other and to a matrix $u$, a skew $s$ and $\tau+\bar\tau=g$, the matrix $1+g\bigl(xu^*J-(u+x(\tau u^*Ju-s))x^*J\bigr)$ preserves $J$ (the Eichler map): expanding, the products through $x^*Ju$, $x^*Jx$ and $u^*Jx$ vanish
and the rest cancels. Along the columns $e_b$ it is unitriangular for the levels. With $g=M$ and $\tau=M\tau_0$ for an integer $\tau_0$ with $\tau_0+\bar\tau_0=1$ (available because $2$ is a unit times a norm in $E$, which contains a $5040$th root of unity), and
$x$, $u$ integral on the lattice of $c$, it is $\equiv1$ modulo $M$ on that unimodular lattice, hence lies in $U_c(M)$. A row vector integral on the lattice is $u^*J$ for an integral $u$, because the lattice is unimodular, and
the frame vector $f_b$ is part of a basis of the lattice, so an integral form taking the value $1$ at $f_b$ and $0$ at the other basis vectors off $X_0$ exists; this gives the element with prescribed frame block. Conversely, in the
basis of the lattice $M^{-1}(u-1)$ is integral and the frame belongs to this basis.
\end{proof}

\begin{proposition}[Cutoffs, covolume and blocks]\label{prop:blocks}
Let the data be admissible and $E$ contain a primitive $5040$th root of unity.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The image of $U_c(M)$ at the infinite places is discrete, a measurable cutoff $\beta_c$ exists, and for every $y$ the integral of $u\mapsto\beta_c(uy)$ over $U_\infty$ is a number $\nu$, the
\emph{unipotent covolume}, independent of $c$ and $y$; explicitly $\nu=(M^{\varrho(2(\varrho+k)+1)}/N^k)^f\vol(\hat\OO)^{-\varrho(\varrho+k)}\abs{D_E}^{\varrho/4}/\Lambda$, with $\Lambda$ the product of the
frame scales.
\item The block sums converge absolutely; for stable $T$ any measurable weight with orbit sums $1$ may replace $\beta_c(y)\beta_{c'}(\gamma^{-1}y)$; and replacing $W$ by its cut changes the
blocks by at most $\nu b^{-k^3f}/2$ in total.
\item For integral $u$, $u'\in U$, the block at $\bar us\bar u'^{-1}$ is $\psi_U(u)^{-1}\psi_U(u')$ times the block at $s$; so the block of a stable set vanishes unless $s$ agrees.
\item For the full Bessel function, the terms of the Bessel subgroup over $s=1$ give $\nu$ times the identity in the coordinates $(c,i)$.
\end{enumerate}
\end{proposition}
\lean{New.Filling.finite_classUnipotent_inter_compact, New.Filling.discreteTopology_map_ratToInf, New.Filling.exists_cutoff_classUnipotent, New.Filling.exists_classCutoff_eq_mul, New.Filling.lintegral_classCutoff_eq_unipotentCovolume, New.Filling.tsum_classCutoff_eq_one, New.Filling.unipotentCovolume_pos, New.Filling.unipotentCovolume_eq_prod, New.Filling.exists_tsum_classCutoff_mul_prod_enorm_le, New.Filling.tsum_amplitudeMajorant_lt_top, New.Filling.tsum_lintegral_enorm_besselKernel_sub_cut_le, New.Filling.hasSum_amplitudeSum_of_cutoff, New.Filling.amplitudeSum_mul_mul_inv, New.Filling.amplitudeSum_besselU_mul, New.Filling.amplitudeSum_eq_zero_of_not_agrees, New.Filling.amplitudeSum_besselS_one_eq_ite, New.Filling.summable_amplitude, New.Filling.enorm_amplitude_le, New.Filling.continuous_besselFn, New.Filling.continuous_besselKernel, New.Filling.enorm_besselKernel, New.Filling.isStable_besselS, New.Filling.rowCoords, New.Filling.measurePreserving_rowCoords, New.Filling.lintegral_classCutoff_eq_measure, New.Filling.freeLattice, New.Filling.exists_fundamental_domain_freeLattice, New.Filling.classUnipotentToInf}

Here the \emph{class cutoff} is $\beta_c=\beta^0_c\cdot\omega$, the product of a cutoff $\beta^0_c$ for $U^0_c(M)$ (whose translates under $U^0_c(M)$ add up to $1$) and the indicator $\omega$ of the \emph{reduced points} of \cref{prop:packing}(c); by
\cref{prop:packing}(c) its translates under $U_c(M)$ add up to $1$. A set $T$ of rational elements is \emph{stable} if $u^{-1}\gamma u'\in T\iff\gamma\in T$ for rational $u,u'\in U$, and $s$ \emph{agrees} if $\psi_U(u)=\psi_U(u')$ for integral $u,u'\in U$ with $\bar us=s\bar u'$.

\begin{proof}
(a) \emph{Discreteness.} For a compact set $C$ of matrices at the infinite places and a fixed pair of indices, an entry of $u\in U_c(M)$ with image in $C$ is a rational element lying in a compact set of adeles: at infinity it is bounded by $C$, and at the finite places
$h_c^{-1}uh_c$ is integral in the lattice basis. There are finitely many such elements, so the image is discrete; a measurable cutoff for a countable discrete group acting freely exists, and $U^0_c(M)$ maps injectively since an entry of $u$ is
determined by its image under an embedding.

\emph{Coordinates.} A point of $U_\infty$ is given, row by row, by the free entries of its row $e_a$ (the columns $e_b$, $e^*_b$ with $b>a$, and the middle block) and the imaginary part of its entry at $(e_a,e^*_a)$, at all places; these
\emph{row coordinates} carry the product of the Haar measures to Lebesgue measure. If the free entries of $u$ vanish in the rows $e_b$, $b>a$, and the entries at $(e_b,e^*_b)$ are real there, then the free entries in the row $e_a$ of $xu$ are the sums of those of
$x$ and $u$, and likewise for the imaginary part at $(e_a,e^*_a)$ once the free entries of the row $e_a$ vanish. Hence $U_c(M)$ translates the coordinates by explicit lattices, triangularly in the order of the rows from the last to the first.

\emph{The lattices.} The free entries of the row $e_a$ of the images of $U_c(M)$ form the lattice of vectors $(M\,s_j/s_{e_a}\,v(x_j))_{v,j}$, with $s$ the scales, for the rational vectors $x$ on the free columns whose transformed vector under the
block of the lattice basis of $c$ is integral (\cref{lem:eichler-elements} gives the converse inclusion); the block has determinant of generalised index $N^{-f}$, since the basis of the class differs from the identity only in the middle
block and its determinant is that of a unitary element over $\bar\pi$. The imaginary parts at $(e_a,e^*_a)$ form the lattice $(M/(\text{scale}^2)\,\mathrm{Im}\,v(s))_v$ for skew integers $s$, because the entry at $(e_a,e^*_a)$ is $M$ times a skew algebraic integer.
The covolume of the first lattice is $\bigl(\prod_vM^2/\text{scale}_{v,a}^2\bigr)^{\#\text{free}}/\vol(\hat\OO)^{\#\text{free}}$ with $2(\varrho-1-a)+k+1$ free columns, and the product over all rows of both covolumes is the stated number $\nu$, independent of $c$.

\emph{The integral.} Let $B\subseteq U_\infty$ be the box over measurable fundamental domains of these lattices; each coset $u\Gamma$ of the image $\Gamma$ of $U_c(M)$ meets $B$ in exactly one point, by the triangular translation. The inverse of $B$ is a
fundamental domain for the left translations by $\Gamma$, so the integral of $u\mapsto\beta_c(uy)$ over $U_\infty$, whose translates add up to $1$, is $\vol(B)=\nu$.

(b) \emph{Layers.} For $\gamma$ a term over $(c,s,d)$ write $\gamma^{-1}y$ for $\gamma_\infty^{-1}y$, and let $\tilde\ell(x)=\prod_v\max(1,\ell(x_v)/b^{6n})$. The terms whose points $\gamma^{-1}y$ have $\tilde\ell\le R$, weighted by $\beta_d(\gamma^{-1}y)$, have total weight at most
$(b^{6n^2}R^2)^{2nrf}$ by the packing of \cref{prop:packing}(b), applied in the space of tuples of frame vectors, of real dimension $2nrf$. If points with $\tilde\ell\le R$ have total weight at most $(KR^e)^d$ for all $R\ge1$, the weighted sum of $\tilde\ell^{-i}$ is at
most $2K^d$ as soon as $2ed<i$ (layer cake). With $i=r^3f$, which exceeds $8nrf$ since $8n<r^2$, this gives
\[
  \sum_d\sum_{\gamma\in T\text{ over }(c,s,d)}\beta_d(\gamma^{-1}y)\,\tilde\ell(\gamma^{-1}y)^{-r^3f}\le2b^{12n^3rf}.
\]
\emph{Convergence.} At each place the Bessel functions lie below a decay majorant $w_v\le a_v$ with the power $3r^3f$ of the scaled length to spare (\cref{thm:bessel-schur}(b)). Use the power $r^3f$ at $\gamma^{-1}y$ for the sum above and unfold $\beta_c$ at $y$
over $U$: for $w_v$ left invariant under $U$, $\int\beta_c(y)\prod_vw_v(y_v)\,dy=\nu\prod_v\int_{U\backslash G_1}w_v$, by (a). Hence the sum of the amplitude majorants is at most $\nu\cdot2b^{12n^3rf}\cdot b^{400r^2f}\cdot\#\{\text{Bessel coordinates}\}<\infty$, and the
amplitudes are summable; this also proves the uniform bound $\sum_{d,\gamma}\beta_d(\gamma^{-1}y)\prod_v\norm{W_v((\gamma^{-1}y)_v)}\le C$.

\emph{The cut.} Where the kernel of $W$ and that of $W^\flat$ differ, the cut acts at $y$ or at $\gamma^{-1}y$ at some place, so $\tilde\ell(y)\tilde\ell(\gamma^{-1}y)\ge b$, and the remaining power $2r^3f$ of the scaled lengths gains $b^{-2r^3f}$. The kernels differ by at most
\[
  2b^{-2r^3f}\prod_vw_v(y_v)\prod_va_v\,\tilde\ell(\gamma^{-1}y)^{-r^3f},
\]
and the same computation gives the bound
\[
  2\nu\cdot2b^{12n^3rf}\,b^{400r^2f}\,\#\{\text{coordinates}\}\,b^{-2r^3f}\le\nu b^{-k^3f}/2:
\]
the number of coordinates is at most $b^{2kf}$, and $12n^3rf+1+400r^2f+2kf+k^3f\le2r^3f$ because $12n^3+500\le k<r$.

\emph{Change of weight.} The group $U_c(M)\times U_{c'}(M)$ acts on the pairs $(\gamma,y)$, $\gamma\in T$ over $(c,s,c')$, by $(u\gamma u'^{-1},uy)$, preserving the measure and the kernel (for $T$ stable, by (b) of \cref{lem:unipotent-character}, the characters at $u$ and $u'$ being
trivial). Both $\beta_c(y)\beta_{c'}(\gamma^{-1}y)$ and the given weight are cutoffs for this action. Two cutoffs give every invariant measurable function the same integral, since under both weighted measures the function has the law it has on the
quotient; Fubini then identifies the sums of integrals.

(c) Approximate $u$, $u'$ modulo $K(M)$ by rational $x$, $x'\in U$ with the same characters (\cref{lem:unipotent-character}(a)); they are terms over $(c,\bar u,c)$ and $(c',\bar u',c')$. Moving the block by them, that is substituting $\gamma\mapsto x\gamma x'^{-1}$ and $y\mapsto x_\infty y$ with the change of weight
of (b), multiplies the kernel by $\psi_U(x)^{-1}\psi_U(x')$. If $\bar us=s\bar u'$ the block at $s$ is multiplied by this scalar without changing, so a nonzero block forces it to be $1$.

(d) By \cref{lem:unipotent-character}(d) only $\gamma\in U_c(M)$ with $c=c'$ contribute. By the change of weight the whole weight $\beta_c$ may be put on the single term $\gamma=1$; unfolding over $U$ at every place leaves $\nu$ times the product of the local inner products
$\int_{U\backslash G_1}W_{v,i}\overline{W_{v,j}}$, which are $\delta_{ij}$ by \cref{thm:bessel-schur}(d). The character of $U$ has modulus $1$ and cancels.
\end{proof}

\begin{proposition}[Packing and reduced points]\label{prop:packing}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Rigidity.) Let $\gamma$ be a term, and let $y$ have length at most $b^{6n+2}R$ and frame vectors of norm at most $\rho=b^{37n}R$. If the frame vectors of $\gamma^{-1}y$ and $y$ are within
$(N\rho)^{-1}$ of each other at every place, then $\gamma$ fixes the frame.
\item (Packing.) Terms $\gamma$ for which the points $\gamma^{-1}y$ have bounded length and frame vectors, and differ by elements of a real subspace $V$, have at most $(b^{6n^2}R^2)^{\dim V}$ frames
$\gamma f$; weights bounded by cutoffs add up to at most this bound.
\item (Reduced points.) For a measurable set $D$ of representatives modulo $M\OO_E$ of modulus at most $b^{26}$, a point is \emph{reduced} if the entries above the diagonal of its triangular
matrix lie in $D$; each point is moved to a reduced point by exactly one coset of unipotent elements, and the indicator of the reduced points is a partition of unity in boxes.
The \emph{boxed points} are the reduced points in the cut at every place; their frame vectors have norm at most $b^{37n}$.
\end{enumerate}
\end{proposition}
\lean{New.Filling.frameImage_eq_frameImage_one_of_close, New.Filling.encard_image_frameImage_le, New.Filling.tsum_le_of_le_classCutoff_mul, New.Filling.frameVector_sub_eq_sum, New.Filling.exists_gramSchmidtMatrix_le, New.Filling.isBoxPartitionOfUnity_reducedIndicator, New.Filling.IsBoxPartitionOfUnity.mem_frameBox, New.Filling.mem_frameBox_of_classCutoff_ne_zero, New.Filling.mem_boxedPoints_of_classCutoff_ne_zero, New.Filling.exists_classUnipotent_mul_mem_boxedPoints, New.Filling.measurable_classCutoff, New.Filling.exists_mem_classUnipotent_eq_one_add_smul, New.Filling.exists_eichler_classUnipotent, New.Filling.tsum_le_of_encard_range_le, New.Filling.tsum_le_relIndex_pow_mul, New.Filling.IsResidueDomain.exists_mul_mem_reducedPoints_iff_rightCoset, New.Filling.IsResidueDomain.isBoxPartitionOfUnity, New.Filling.exists_isResidueDomain, New.Filling.boxedPoints, New.Filling.inCut_of_mem_boxedPoints, New.Filling.mul_mem_boxedPoints_iff, New.Filling.mem_frameBox_of_mem_boxedPoints, New.Filling.measurableSet_boxedPoints, New.Filling.IsResidueDomain.measurableSet_reducedPoints, New.Filling.IsResidueDomain.norm_gramSchmidtMatrix_le, New.Filling.IsResidueDomain.mem_frameBox}

\begin{proof}
(a) Let $\delta$ bound the moves of the frame vectors. The products $Z(\gamma)_{ba}=h(f_b,\gamma f_a)$ are algebraic integers, as $h_c^{-1}\gamma h_{c'}$ is integral. At each place, $h(f_b,\gamma f_a)-h(f_b,f_a)$ is at most $N\norm{y^{-1}f_b}$ times the distance of the $a$-th frame vectors
of $\gamma^{-1}y$ and $y$ (\cref{lem:frame-vectors}(b)), hence less than $N\rho\delta\le1$ in modulus; an algebraic integer of modulus less than $1$ at every place is $0$. Hence $Z(\gamma)=Z(1)$, which says that $\gamma f_a-f_a$ has no components along $e^*_b$
and $z$; unitarity then makes the middle part of $\gamma f_a-f_a$ isotropic for the middle form, which is anisotropic off $z$, so it vanishes. The coordinates along the $e_b$ remain. By downward induction on $b$: the coordinates of $\gamma f_a$ and
$f_a$ along $e_x$ agree for $x>b$; the difference along $e_b$, times the ratio of the scales of $f_a$ and $e_b$, is at most $\norm{wy}$ times the distance of the frame vectors for every $w\in U$, by reading the row $b$ of $w$; the ratio of scales is at least
$b^{-23\varrho}$ and $\inf_w\norm{wy}\le\ell(y)\le b^{6n+2}R$, so the difference, an integer of $E$, has modulus less than $1$ at every place and vanishes.

(b) With $\rho=b^{37n}R$, terms with different frames give points of $V$ at distance at least $(N\rho)^{-1}$ by (a), applied to $\gamma'^{-1}\gamma$, which sends $\gamma^{-1}y$ to $\gamma'^{-1}y$. These points lie in a ball of radius $2\rho$ in $V$. Comparing volumes,
the number of frames is at most $(4N\rho^2+1)^{\dim V}\le(b^{6n^2}R^2)^{\dim V}$, using $N\le b^{60n}$. For weights: terms with the same frame differ by an element of $U^0_c(M)$ (\cref{lem:unipotent-character}(d) applied to $\gamma^{-1}\gamma'$), so their weights,
at most $x$ times the terms of a partition of unity, add up to at most $x$.

(c) Work in the group of unitriangular matrices over the ring of tuples over the infinite places. For $u\in U$, the triangular matrix of $u_\infty y$, read in the rational frame, is that of $y$ times $m(u)^{-1}$ (\cref{lem:frame-vectors}(a), \cref{prop:length-frames}(b)), and the kernel of
$u\mapsto m(u)$ on $U_c(M)$ is $U^0_c(M)$. By \cref{lem:eichler-elements} the image of $U_c(M)$ contains the elementary matrices $1+E_{ab}l$, $a<b$, $l\in M\OO_E$, and consists of unitriangular matrices with entries in $M\OO_E$ above the diagonal. If every element of the
ring has exactly one translate by $M\OO_E$ in $D$, then for every unitriangular $x$ exactly one element of such a group puts all entries of $x\gamma$ above the diagonal in $D$: the entries are coordinates graded by their distance from the diagonal, and the group
translates them one diagonal after the other. Hence the $u\in U_c(M)$ with $u_\infty y$ reduced form exactly one coset of $U^0_c(M)$, and the indicator of the reduced points has orbit sums $1$ against every weight with sums $1$ on the cosets of $U^0_c(M)$. A measurable
$D$ with points of modulus at most $b^{26}$ exists because $M\le b^{23}$ and $\mathrm{rd}_E\le b$ give a fundamental parallelotope of that size. For a reduced point the Gram--Schmidt matrix has entries at most $b^{26}$ in the normalised frame up to the scales, so the
frame vectors have norm at most $b^{27}\ell(y)$; in the cut, $\ell\le b^{6n+2}$, and $27+6n+2\le37n$.
\end{proof}

\subsection{The Poincar\'e series}\label{ss:poincare-series}
A hermitian space $V$ with a grading \emph{fits} filling data if its type, its indexing and its lattice agree with those of the data up to a central element. For $a=(c,i)$ let
$\phi_a(g)=\beta_c(y)W_i(y)$ if $g_{\rm f}$ lies in $h_cJ$ (with $J$ the principal level) and $0$ otherwise, $y$ the image of $g_\infty$; the \emph{Poincar\'e series} of a source vector $x$ is
$\sum_ax_a\sum_{\gamma\in\U(V)(E)}\phi_a(\gamma g)$.
\lean{New.Filling.Fits, New.Filling.stdPrincipalLevel, New.Filling.Fits.ratEquiv, New.Filling.Fits.adelicEquiv, New.Filling.Fits.realHomeomorph, New.Filling.Fits.finiteEquiv, New.Filling.Fits.cutBessel, New.Filling.Fits.poincareSeries, New.Filling.Fits.poincareMap, New.Filling.Fits.coe_poincareMap, New.Filling.Fits.sourceFormCoords, New.Filling.Fits.classPoint, New.Data.filling_fits, New.Data.sourceFormCoords, New.Filling.Fits.weylBesselEquiv}

Precisely, $V$ fits the data if the Bessel system at $v$ has type $(l_v,kw_v)$, the grading labels the basis in the standard way, the type kernel is idempotent, and the finite part of the point of $V$ is a finite idele times the image of a central
element $\eta$ of $\U(X_0)(\Ad_{\rm f})$ times the lattice basis times an integral matrix reducing to $1$ at the chosen places. Then the Gram matrix of $V$ is the rational Gram matrix of the data, and the point of $V$ gives identifications of the
rational, adelic, real and finite groups of $V$ with those of the data: the real one, $g_v\mapsto d_v^{-1}x_vg_vp^{-1}$ with $d_v$ the diagonal of scales and $p$ the unitary frame of signs, turns left translation into left translation and preserves Haar
measure; the finite one is conjugation by an integral matrix $\equiv1$ at the chosen places, so it preserves the lattice stabilisers, the reductions and the principal levels.

\begin{theorem}[Poincar\'e series and Bessel periods]\label{thm:unfolding}
Let $V$ fit admissible filling data, with $\jmath$ times the constant of the grading equal to $-(M\varpi)^{-1}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The Poincar\'e series converge absolutely to forms of the type and of the principal level, linear in $x$; the source forms of level $K_0$, read in the coordinates $(c,i)$ of their values at
the class representatives, form a space of dimension $D_X=\#\{\text{classes}\}\cdot\dim(\text{weight})>0$.
\item (Folding.) For a form $z$ of the type and principal level, $\int_{[\U(V)]}z\cdot\mathcal P_x=\vol J\sum_c\int_{G_\infty}\beta_c(y)\sum_ix_{(c,i)}W_i(y)\,z(g,x_c)\,dg$.
\item (Unfolding.) For $a=(c,i)$, $a'=(c',i')$ and $k\in K$ with reduction $s$, $\langle k\mathcal P_{a'},\mathcal P_a\rangle=\vol J\cdot A_{\rm all}(c,s,c')_{ii'}$.
\item (Period.) There are a real point $g_0$ and a linear form $t$ such that for every source form $\psi$ and every form $y$ of the conjugate type, $\int y\cdot\mathcal P\psi=\int_{[R]}\mathcal W(r)y(rg_0)dr$:
the Poincar\'e series of the Bessel function represents the Bessel period. In particular the Poincar\'e map of \cref{def:poincare} for $(g_0,t)$ is the Poincar\'e series with the
coordinates of the central translate of $\psi$.
\item Hence, for the scaled map $P=(\vol J\cdot\nu)^{-1/2}\mathcal P$, the block $(c,c')$ of $P^*sP$ is the conjugate of $A_{\rm all}(c,s,c')/\nu$ (\emph{the blocks are amplitude sums}).
\end{enumerate}
\end{theorem}
\lean{New.Filling.Fits.petersson_poincare, New.Filling.Fits.integral_mul_poincareSeries_eq_sum_classes, New.Filling.Fits.finrank_levelSpace_eq_sourceDim, New.Filling.Fits.exists_integral_poincareSeries_eq_period, New.Filling.Fits.exists_dotProduct_besselFn_eq_integral, New.Filling.Fits.integral_classCutoff_integral_mul, New.Filling.Fits.exists_integral_besselMeasure_eq_sum, New.Filling.Fits.exists_besselFn_eq_integral, New.Data.exists_poincareAt_eq_poincareMap_comp, New.Data.poincare_eq_poincareMap_comp, New.Data.poincare, New.Data.besselPoint, New.Data.besselForm, New.Filling.HasAmplitudeBlocks, New.Filling.hasAmplitudeBlocks_smul_of_inner_eq, New.Filling.HasAmplitudeBlocks.hilbertSchmidtNorm_sq_eq_secondMoment, New.Data.hasAmplitudeBlocks_scaledPoincare}

\begin{proof}
(a) \emph{One class.} For $a=(c,i)$ and adelic $g$, the sum of $\phi_a(ug)$ over $u\in U_c(M)$ is $W_i(y)$ if $h_c^{-1}\eta\,g_{\rm f}\in K(M)$ and $0$ otherwise: the Bessel function and the condition at the finite places are invariant under $U_c(M)$
(\cref{lem:unipotent-character}(b)), and the cutoffs add up to $1$. \emph{Convergence.} All terms of $\sum_\gamma\abs{\phi_a(\gamma g)}$ vanish unless some $\delta$ satisfies the level condition at the finite places; writing the terms as $\gamma^{-1}\delta$, those that do not
vanish are terms over $(c,1,c)$, and the uniform bound in the proof of \cref{prop:blocks}(b) at the point $\delta_\infty y$ bounds the sum uniformly in $g$. Hence the series converges absolutely and uniformly, $\phi_a$ is integrable on the adelic group, and the quotient
by the rational points has finite volume. \emph{Type and level.} Grouping the series by cosets of $U_c(M)$, each part is a translate of the Bessel function times an indicator at the finite places, which is fixed by right convolution with the type kernel
(at each place the kernel fixes the local function, \cref{thm:bessel-average}(a)). The level is principal because the condition at the finite places is. \emph{Dimension.} At a free level a form is a family of arbitrary values at the class representatives in the
weight, read in the coordinates of the Bessel systems by a fixed linear isomorphism intertwining the Schur matrices with the Kronecker product of the local representations; so the dimension is $D_X$, and $D_X>0$.

(b) For a bounded automorphic $z$, $z$ times the series is integrable on the quotient, and unfolding the sum over the rational points gives $\int_{\U(V)(\Ad)}z\,\phi_a$. On the coset $x_cJ$ of the finite group, $z$ does not depend on the finite part, so the integral
splits into $\vol J$ times $\int_{G_\infty}\beta_c(y)W_i(y)z(g,x_c)\,dg$.

(c) Apply (b) to $z=k\mathcal P_{a'}$, which is again a form of principal level because $K$ normalises $J$. At $(g,x_c)$ the term $\gamma^{-1}$ of the series of $a'$ survives exactly when $h_{c'}^{-1}\gamma_{\rm f}^{-1}x_ck\in K(M)$, that is when $\gamma$ is a term over $(c,s,c')$; the
sum and the integral can be exchanged entrywise by the absolute convergence of \cref{prop:blocks}(b). What remains is $\vol J$ times the $(i,i')$ entry of $A_{\rm all}(c,s,c')$.

(d) \emph{The Bessel function as one integral.} The group $R(F_\infty)$ is the product of the local groups $R$, and its Haar measure is a multiple of the product of the measures $du\,dh$. The local Bessel functions are integrals over $R$ of $c_\lambda(x^{-1}ry)\,\pi(r)^{-1}v$
(\cref{thm:bessel-average}); so their tensor product, paired with a vector $\zeta$ of the weight through the fixed isomorphism, is the integral over $s=na\in R(F_\infty)$ of $\overline{e(g_0^{-1}s^{-1}y)}\,\chi(s)^{-1}\,t(a\zeta)$, with $e$ the type kernel, $g_0$ the point with components $x_v$,
$\chi$ the character $r\mapsto\psi(-\sigma(r)/(M\varpi))$ of $R(\Ad)$, which is trivial on $H(\Ad)$, and $t$ a linear form absorbing the constants. The condition on $\jmath$ makes $\chi$ equal to the generic character $\psi_U$ on $U(\Ad)$.

\emph{Moving the quotient.} Insert this in (b): for a form $y$ of the conjugate type and principal level,
\[
  \int_{U_c\backslash G_\infty}\Bigl(\int_{R(F_\infty)}e(g_0^{-1}s^{-1}x)\,\mathcal W(s)\,ds\Bigr)\,y(x,h_c)\,dx=\int_{U_c\backslash R(F_\infty)}\mathcal W(s)\,y(sg_0,h_c)\,ds,
\]
because the kernel $e$ reproduces $y$; everything converges since $y$ is bounded, $e$ integrable and $\mathcal W$ integrable over $U_c\backslash R(F_\infty)$.

\emph{The period.} The weights $r\mapsto\beta_c(r_\infty)[r_{\rm f}\in h_cJ]$, summed over $c$, form a cutoff for the action of $R(E)$ on $R(\Ad)$: every $r$ can be moved by a rational element of $R$ so that its finite part lies in some $h_cJ$ (write $r=na$, $a_{\rm f}\eta=\delta\,h_c\,k$ with $\delta$
rational and $k\in K_0$, and approximate $n$ by a rational unipotent element), and if $g_{\rm f}\in h_dJ$ and $(\gamma g)_{\rm f}\in h_cJ$ for rational $\gamma\in R$ then $c=d$ and $\gamma\in U_c$ (\cref{lem:unipotent-character}(d)). Hence, with $J'=R(\Ad_{\rm f})\cap J$, $[R]/J'$ is the disjoint union of the
$U_c\backslash R(F_\infty)$, and $\int_{[R]}F=\vol(J')\sum_c\int_{U_c\backslash R(F_\infty)}F(s,h_c)\,ds$ for $F$ invariant under $J'$ on the right. The source function $\mathcal W(ua)=\psi_U(u)\,t(\check a_\infty^{-1}\psi(a_{\rm f}))$ of a form $\psi$ fixed by $K_0$ is right invariant
under $J'$: an element of $J'$ is $u\,a$ with $a\in K_0$ and $\chi(u)=1$. Both sides of the claimed identity are multiples of $\sum_c\int_{U_c\backslash R(F_\infty)}\mathcal W(s,h_c)y(sg_0,h_c)\,ds$, and the ratio of the factors goes into $t$. The Poincar\'e map of \cref{def:poincare},
which represents the Bessel period, therefore equals the Poincar\'e series with the coordinates of the central translate of $\psi$ by $\eta$, since both forms have the same inner product with every form.

(e) $\langle k\mathcal P_{a'},\mathcal P_a\rangle$ is the $(a,a')$ entry of $\mathcal P^*k\mathcal P$; divide (c) by $\vol J\cdot\nu$.
\end{proof}

\subsection{Sizes of the filling data}\label{ss:filling-sizes}

\begin{proposition}[Admissibility and the main second moment]\label{prop:filling-admissible}
For admissible data $D$, the filling data of \cref{thm:bessel-systems-exist} are admissible, and:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\bar R_0=\bar U\bar H$ with $\#\bar U=M^{f\varrho(2k+2\varrho+1)}$ and $\#\bar H$ the index of $K_0$ in the lattice stabiliser of $X_0$.
\item $\mathcal D_{\rm main}=(\#\bar H\,(N^k-1)^f\mathrm{mass}_k\,d)^2/(\deg\cdot\mathrm{mass}_r)$, with $d$ and $\deg$ the dimension and degree of the tensor product of the Bessel systems, and
$b^{11kf}\le\mathcal D_{\rm main}/\mathcal D_{\rm id}\le(M/b^6)^{kf}$.
\item (Mean values.) Let $\mathrm{fr}_v=N^k\mathrm{sph}_{k+1}\cdots\mathrm{sph}_r$ be the frame masses and $c_v=\mathrm{fr}_vN^kd_v^2/(\mathrm{sph}_k\deg_v)$. The two products
\[
  \#\bar H\,n_X\prod_v\frac{\mathrm{fr}_vd_v^2}{\deg_v}\qquad\text{and}\qquad\#\bar H^2\,\mathrm{mass}_k\prod_v\mathrm{sph}_kc_v
\]
are at most $(1+b^{-9})\mathcal D_{\rm main}$, and
\[
  \prod_v\mathrm{fr}_v\le(1+b^{-9})(1-N^{-k})^{2f}N^{kf}\,\mathrm{mass}_k/\mathrm{mass}_r.
\]
\end{enumerate}
\end{proposition}
\lean{New.Data.card_mul_prod_frameMass_le, New.Data.card_sq_mul_mass_mul_prod_le, New.Data.card_mul_card_classes_mul_prod_le, New.Data.filling_mainSecondMoment_eq, New.Data.mainSecondMoment_div_identitySecondMoment_mem_Icc, New.Data.mainSecondMoment_div_identitySecondMoment_eq, New.Data.abs_log_mainSecondMoment_div_identitySecondMoment_sub_le, New.Data.scaledSiegelConst_le, New.Data.filling_reduction_surjective, New.Data.card_besselSystem_le_pow, New.Data.card_besselCoord_le_pow, New.Data.log_filling_besselDegree_mem_Icc, New.Data.relIndex_latticeStabilizer, New.Data.card_classes_eq_card_mul_pow_mul_mass, New.Data.prod_frameMass_mul_div_eq, New.Data.prod_unitSphereMass_mul_div_eq, New.Data.unitSphereMass, New.Data.frameMass, New.Data.prod_frameMass_mul_le, New.Data.prod_frameMass_mul_openCellConst_eq, New.Data.log_prod_unitSphereMass, New.Data.abs_log_prod_unitSphereMass_sub_le, New.Filling.card_reducedImage_besselS, New.Filling.card_reducedImage_besselU, New.Filling.relIndex_sourceLevel, New.Filling.mem_reducedImage_besselU, New.Filling.mem_reducedImage_besselS, New.Filling.reducedImageBesselHEquiv, New.Filling.mem_reducedImage_iff_forall_place, New.Filling.disjoint_reducedImage_besselU_besselH, New.Filling.reducedImage_besselS_le_normalizer, New.Filling.isConjApart_chosenPlaces, New.card_unitriangular, New.unitriangularEquiv}

\begin{proof}
\emph{Fit and admissibility.} The finite frame of $Y_0$ is the graded lattice basis times an integral matrix $\equiv1$ at the chosen places, by the choice of $Y_0$; the graded basis scales only the string by the central unit $u=$ the lattice scale, so it is the
lattice basis of the filling data scaled by $u$ on the whole space and by $u^{-1}=\bar u$ on $X_0$: this is the fit. Reduction at the chosen places maps $K$ onto $\bar G$: lift the residues and write the lift in the lattice basis.

(a) is \cref{lem:reduced-groups}.

(b) An integral point of $\U(X_0)$ preserves the lattice of $V$ exactly when its row $k_0$ is the unit vector modulo every place dividing $\pi$; the stabiliser of the unit vector in $\GL_k(\F_w)$ under the inverse transpose has index $N^k-1$, and there are $f$ such places, so the
index is $(N^k-1)^f$. The classes have trivial automorphism groups, so their number $n_X$ is the index of $K_0$ in the stabiliser of the standard lattice times $\mathrm{mass}_k$; the index splits along $K_0\le\{\text{lattice preserving}\}\le\{\text{standard}\}$, giving
$n_X=\#\bar H(N^k-1)^f\mathrm{mass}_k$ and $D_X=n_Xd$. With $\mathcal D_{\rm id}=\#\bar R_0D_X=\#\bar U\#\bar H D_X$,
\[
  \frac{\mathcal D_{\rm main}}{\mathcal D_{\rm id}}=\frac{d\,(N^k-1)^f\,\mathrm{mass}_k}{\deg\cdot\mathrm{mass}_r\cdot\#\bar U}.
\]
Insert the size of the degree: from the formula
\[
  \deg=\exp\sum_{v}\sum_{k-1\le l<r}\Bigl(\sum_{i<l}\log(\varsigma_i-\varsigma_l)-\log l!\Bigr)
\]
and the bounds $W_v\le\varsigma_i-\varsigma_l$ for $i<k-1$ and $\varsigma_i-\varsigma_l\le$ the lift weight, the logarithm of $\deg$ plus $f\sum_{k-1\le l<r}\log l!$ lies between $\sum_vm(k-1)\log W_v$ and $\sum_vmr(\log W_v+1/x)$, with $m=r-k+1$. Insert also the
ratio of the masses ($\log(\mathrm{mass}_{l+1}/\mathrm{mass}_l)$ has the main term $f((l+\frac12)\log\mathrm{rd}_E+\log l!-(l+1)\log2\pi)$ with error $2^{1-\varrho}$, \cref{thm:B-siegel-formula}(d)) and the range of $N$. All factorials cancel except $(k-1)!$, the sums of indices
telescope, and up to a factor $b^{\pm kf/4}$ the ratio is $(Mb^{-15/2})^{kf}d\,((k-1)!)^f$. Since $1\le d((k-1)!)^f\le b^{5kf/4}$ and $b^{19}\le M$, the ratio lies in $[b^{11kf},(M/b^6)^{kf}]$.

(c) Here $\mathrm{sph}_l=(2\pi)^l/(\abs\varpi_v^{l-1/2}(l-1)!)$ is the mass of the unit sphere of $\C^l$ for the fibre measure when $\C$ carries $2/\abs\varpi_v$ and $\R$ carries $\abs\varpi_v^{-1/2}$ times Lebesgue measure; as $2\le\abs\varpi_v\le b$, $\mathrm{sph}_l\le1$.
The logarithm of $\prod_v\mathrm{sph}_{l+1}$ is $-f((l+\frac12)\log\mathrm{rd}_E+\log l!-(l+1)\log2\pi)$, with $\prod_v\abs\varpi_v=\mathrm{rd}_E^f$. Hence $\prod_v\mathrm{sph}_{l+1}$ is $\mathrm{mass}_l/\mathrm{mass}_{l+1}$ up to a factor $e^{\pm2^{1-\varrho}}$, and these ratios telescope over $k\le l<r$; the $2\varrho+1$ errors add up to at
most $\log(1+b^{-9})-4f/N$, and $\log(N^k/(N^k-1))\le2/N$ accounts for $(1-N^{-k})^{2f}$. This gives the bound for $\prod\mathrm{fr}_v$. The two products are $\#\bar H n_X(\prod\mathrm{fr}_v)d^2/\deg$ and $\#\bar H^2\mathrm{mass}_kN^{kf}(\prod\mathrm{fr}_v)d^2/\deg$ (the masses $\mathrm{sph}_k$ cancel), and with
$n_X=\#\bar H(N^k-1)^f\mathrm{mass}_k$ and the bound for $\prod\mathrm{fr}_v$ both are at most $(1+b^{-9})(n_Xd)^2/(\deg\mathrm{mass}_r)=(1+b^{-9})\mathcal D_{\rm main}$. Finally $\prod_v\mathrm{fr}_v\cdot c_G^f\abs{D_E}^{\varrho/2}=c_SN^{2kf}\vol(\hat\OO)^{\varrho+1+2\varrho(\varrho+k)}$ with the Siegel constant
$c_S=((2\pi)^k\mathrm{rd}_E^{1/2-k}/((k-1)!N^k))^f$, both sides being positive with logarithms linear in those of $2$, $\pi$, $N$, $\mathrm{rd}_E$ and the factorials; with (c) and the definition of $\nu$, in which $\Lambda$ cancels, this is the bound for the scaled Siegel constant
required by admissibility.
\end{proof}

\section{Terms, cells and the filling theorem}\label{sec:terms}

The blocks of $P^*sP$ are sums of amplitudes over rational terms $\gamma$ (\cref{thm:unfolding}). This section sorts the terms by the position of the frame
$f=(e_1,\dots,e_\varrho,z)$ relative to $\gamma f$, isolates those in the Bessel subgroup, which give the operators $r_\psi(s)$ of a twisted translation, and assembles the
\emph{filling theorem} (\cref{thm:filling}) from three bounds: the terms near the Bessel subgroup (\cref{thm:near-bessel}), the remaining terms
(\cref{sec:remaining}) and the main term (\cref{sec:main-term}).

\subsection{Frames, links and cells}\label{ss:links}
Let $A=\langle e_1,\dots,e_\varrho\rangle$, $A^+=A+Ez$, and for a rational isometry $\gamma$ let $Z(\gamma)$ be the matrix of products $h(f_a,\gamma f_b)$, with leading minors $D_l$. The
\emph{discriminant} of $\gamma$ is $\mathfrak g(\gamma)=\abs{D_{\varrho+1}}^2-N^2\abs{D_\varrho}^2$. For $t$ orthogonal to $A$ and $\gamma A$ the middle coordinates of $t$ and $\gamma^{-1}t$ in
$A^\perp/A=X_0\perp Ez$ form a pair; these pairs are the \emph{link} of $\gamma$. A \emph{norm-one pair occurs from} $j$ if for some $\zeta$ with $\zeta\bar\zeta=1$ and every index $a\ge j$ some
combination of $f$ equals some combination of $\gamma f$, both without coefficients above $a$ and with coefficients $\zeta$ and $1$ at $a$. The element $\gamma$ has \emph{cell rank} $j\le\varrho+1$ if a
norm-one pair occurs from $j$, $D_j\ne0$, and $j=\varrho+1$ exactly when $\mathfrak g(\gamma)\ne0$. It \emph{agrees} if $\psi_U(u)=\psi_U(u')$ for rational $u$, $u'\in U$ with $u\gamma=\gamma u'$. A term is
\emph{near} if some boxed point $y$ (\cref{prop:packing}(c)) has $\gamma^{-1}y$ boxed.

For a stable set $T$ of terms and $\Omega\subseteq\bar G$, the \emph{link second moment} of $T$ over $\Omega$ is the sum of $\norm{A_{T_\Lambda}(c,s,c')}^2$, for the cut function, over the
links $\Lambda$, the pairs of classes $(c,c')$ and the $s\in\Omega$; here $T_\Lambda$ is the set of terms of $T$ with link $\Lambda$. An element $s\in\bar G$ is \emph{open} if at some chosen place
above $p_0$ no proper leading minor of the Gram matrix of the frame products of $s$ vanishes. For a set $S_g$ of chosen places above $p_0$ and, at each $w\in S_g$, a nonzero vector $d_w$ of
the span of the frame modulo $w$ or modulo $\bar w$, the \emph{fixer} $\mathrm{fixer}(S_g,d)$ is the subgroup of the $s\in\bar G$ that fix every $d_w$.
\lean{New.Filling.secondMoment, New.Filling.linkSecondMoment, New.Filling.chosenPlaces}
\lean{New.Filling.zRowBlockDiagonal, New.commonLink, New.PairOccursAt, New.NormOnePairOccursFrom, New.Filling.ratGram, New.Filling.linkForm, New.Filling.classCoord, New.Filling.classCoordX₀, New.Filling.pairCountScale, New.Filling.HasCellRank, New.Filling.termDiscNorm, New.Filling.IsNear, New.Filling.CharsAgree, New.frameImage, New.Filling.linkIsometry, New.Filling.linkSource, New.Filling.linkTarget, New.Filling.positiveGram, New.Filling.isotropicSpan, New.Filling.commonIsotropic, New.Filling.isotropicPerp, New.Filling.perpToPositive, New.Filling.frameSum, New.Filling.framePerp, New.Filling.framePerpToX₀, New.Filling.linkedX₀, New.Filling.flagSpan, New.Filling.remainingTerms, New.Filling.mem_remainingTerms_iff}

Here $s\in\bar G$ acts modulo a place $w$ above $M$ by its component at $w$, and modulo $\bar w$ by the inverse adjoint of that component; $s$ \emph{meets} at a place if, modulo it, the span of the frame and its image under $s$ share a nonzero
vector, and the \emph{meeting norm} $\mathrm{mn}(s)$ is the norm of the product of the places where $s$ meets. An element fixing a nonzero vector of the span of the frame modulo a place meets there, and the reduction $\bar H$ of $\U(X_0)$ fixes the
frame, hence lies in every fixer.

\begin{lemma}[The link as an isometry]\label{lem:link-isometry}
Let $z^+$ be a vector of norm $N$ and $X_0\perp Ez^+$ the positive space with the coordinates of $X_0\perp Ez$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A vector $t$ is orthogonal to $A$ and $\gamma A$ exactly when the coordinates of $t$ and $\gamma^{-1}t$ at the $e^*_a$ vanish. The link is the image of $(A+\gamma A)^\perp$ under $t\mapsto([t],[\gamma^{-1}t])$, it has rank $k+1$, and
$I_\gamma=A\cap\gamma A$ is the kernel; so the link has the rank of $(A+\gamma A)^\perp/I_\gamma$.
\item For a pair $(y_0+\lambda'z,\,y'_0+\lambda z)$ of the link put $\mathrm{src}=y_0+\lambda z^+$ and $\mathrm{tgt}=y'_0+\lambda'z^+$. Both maps are bijections from the link onto $X_0\perp Ez^+$, and $\Upsilon_\gamma=\mathrm{tgt}\circ\mathrm{src}^{-1}$ is an
isometry of the positive space whose graph is the link; two elements have the same link exactly when they have the same $\Upsilon$.
\item On the big cell, for $\sigma$ fixing the hyperbolic planes and the Weyl element $w_p\colon e_a\mapsto p_ae^*_a$, the matrix $Z(w_p\sigma)$ is diagonal with entries $p_a$ and $t=h(z,\sigma z)$, so $\mathfrak g(w_p\sigma)=d\bar d(t\bar t-N^2)$ with
$d=\prod_ap_a$; the link of $w_p\sigma$ is the graph of the middle block of $\sigma$, so $w_p\sigma$ and $w_q\tau$ have the same link exactly when $\sigma=\tau$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The products of $t$ with $e_a$ read off the coordinate of $t$ at $e^*_a$; those with $\gamma e_a$ are the products of $\gamma^{-1}t$ with $e_a$, $\gamma$ being an isometry. The map to pairs is linear on $(A+\gamma A)^\perp$; its kernel consists of the $t$
whose middle and last blocks vanish together with those of $\gamma^{-1}t$, that is $A\cap\gamma A$. Since $\gamma A$ has rank $\varrho$ (the first $\varrho$ rows of $\gamma^{-1}$ are a left inverse of its first columns), the ranks of $A+\gamma A$ and $I_\gamma$ add up to
$2\varrho$, and those of $A+\gamma A$ and its orthogonal add up to $r$; so the link has rank $r-2\varrho=k+1$. (b) For $y$, $y'$ in $(A+\gamma A)^\perp$ their product is that of their middle coordinates in $X_0\perp Ez$ (the hyperbolic terms vanish), and the
same holds for $\gamma^{-1}y$, $\gamma^{-1}y'$. Comparing the two and moving the terms in $z$, which have norm $-N$, to the other side gives $\langle\mathrm{src}\,p,\mathrm{src}\,q\rangle=\langle\mathrm{tgt}\,p,\mathrm{tgt}\,q\rangle$ in the positive space. The positive form is
anisotropic (at an infinite place it is a sum of squares with positive weights), so a pair vanishes as soon as one of its images does; hence both maps are injective on the link, which has the dimension $k+1$ of the positive space, and bijective.
(c) $w_p\sigma$ maps $e_a$ to $p_ae^*_a$ and fixes $z$ up to $\sigma$; read off the products. For the link take $a=0$ in the description by coordinates: the pairs are $(\sigma_{\rm mid}y,y)$.
\end{proof}

\begin{lemma}[Common vectors of the two flags]\label{lem:common-vectors}
Let $\gamma$ agree.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\mu$, $\mu'$ are the coefficients at $j$ of a vector common to the flags of $f$ and $\gamma f$ (both without coefficients above $j$), they are the coefficients at every $l\ge j$ of such a common vector, and $\mu\bar\mu=\mu'\bar\mu'$.
\item If a nonzero common vector has top index $j$ (the least index above which its coordinates in both frames vanish), its two coordinates there have the same nonzero norm.
\item If $\mathfrak g(\gamma)=0$, $\gamma$ has a cell rank $j\le\varrho$: with $j$ the least index from which one pair $(\zeta,1)$, $\zeta\bar\zeta=1$, occurs, the leading minor $D_j$ is nonzero.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) It suffices to go one step up. A common vector at $j+1$ with coefficients $\mu$, $\mu'$ exists if every linear form $m$ killing $f_b$ and $\gamma f_b$ for $b\le j$ takes the same value on $\mu f_{j+1}$ and $\mu'\gamma f_{j+1}$. Let $x$, $y$ be the coordinates of the common vector
at $j$ in the two frames; for $r\in E$ the Eichler maps $u$ along $r\cdot(fx)$ and $w$ along $r\cdot(\gamma f\,y)$ with the vector representing $m$ lie in $U$, and as $fx=\gamma fy$ they satisfy $u\gamma=\gamma w$. Their characters are $\psi_{\rm f}$ at $r$ times the values of $m$ on the two shifted vectors
(\cref{lem:eichler-elements}, the factor $r$ cancelling the constants); agreement gives equality of $\psi_{\rm f}(rm(\cdot))$ for all $r$, hence of the two values. For the norms: at the last index the common vector is a multiple of $z$ in one frame and of $\gamma z$ in the
other, with norms $-N\mu\bar\mu$ and $-N\mu'\bar\mu'$. (b) Scale the pair at the top index; by (a) it recurs at the last index, where (a) gives equal norms; the coordinate in the first frame is nonzero because the vector is. (c) A norm-one pair occurs vacuously
from $\varrho+1$; $\mathfrak g=0$ gives a common nonzero vector, so by (b) a pair of nonzero coordinates with equal norms occurs at its top index $l\le\varrho$ and, scaled to $(\zeta,1)$, at all higher indices; so $j\le\varrho$. If $D_j=0$, some $y\ne0$ vanishing from $j$ on is killed by the
first $j$ rows of $Z(\gamma)$; the remaining rows kill $y$ too, because for every $w$ some vector shared by $f$ and $\gamma^{-1}f$ has coordinates $\bar w$ from $j$ on, and its pairing with $y$ is a multiple of $y_{\rm top}=0$. Then $\gamma fy$ lies in the span of $f$ although $y$
vanishes from $j$ on, which contradicts the minimality of $j$ by (b).
\end{proof}

\begin{lemma}[Meeting places]\label{lem:meeting-places}
Let $k$ be integral with agreeing reduction, and let $w$ be a place above $M$ where the spans of $f$ and $kf$ share a nonzero vector modulo $w$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Some common vector modulo $w$ has last coordinates $\mu$, $\mu'$ not both zero.
\item Let $t$ be an integral matrix with two columns such that $P=(f\,|\,kf)^*t$ vanishes except in the two rows of the last vectors of $f$ and $kf$, whose $2\times2$ determinant $\delta$ is a finite idele. Then $\mathrm{mn}(k)\le[\hat\OO:\delta\hat\OO]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As in \cref{lem:common-vectors}(a), modulo $w$: lift the data to $\hat\OO$ and compare the unipotent character on the Eichler maps $u$, $u'$ with $uk\equiv ku'$ modulo $M$; since $\hat\OO$ is self-dual for $x\mapsto\psi_{\rm f}(-x/\varpi)$, testing against every $r\in\hat\OO$ shows that
$M$ divides the difference of the lifted values, so the coefficients move up one index modulo $w$. Start at the top index of the shared vector and go up to the last index. (b) Modulo $w$, $P^*$ kills $(x,-y)$ for the common vector of (a), and only the two last columns of $P^*$ take part;
so $\delta\equiv0$ modulo $w$ at every place where $k$ meets. The index $[\hat\OO:\delta\hat\OO]$ is $\#\hat\OO/\delta$, which maps onto the product of the residue fields at those places.
\end{proof}

\begin{proposition}[Links and cells]\label{prop:links}
\begin{enumerate}[label=\textup{(\alph*)}]
\item After exchanging the $z$-coordinates of the members of each pair, the link is the graph of an isometry $\Upsilon_\gamma$ of the positive space $X_0\perp Ez^+$, $h(z^+,z^+)=N$. The link,
$\mathfrak g$, the norm-one pair condition and the cells are unchanged under $\gamma\mapsto u^{-1}\gamma u'$, $u,u'\in U$, and under inversion; so each cell is a stable set.
\item $\mathfrak g(\gamma)=0$ exactly if $A^+$ and $\gamma A^+$ meet nonzero; $\mathfrak g(\gamma)$ is totally positive or zero, by a norm identity at each infinite place; and for a term over a block the
entries of $Z(\gamma)$ are algebraic integers, of absolute value at most $b^{134n}$ when $\gamma$ is near.
\item If $\gamma$ agrees and $\mathfrak g(\gamma)=0$, then $\gamma$ has a cell rank $j\le\varrho$, and $j+\dim(A\cap\gamma A)=\varrho$; then $A=A_{\le j}\oplus I_\gamma$ and $\gamma A=\gamma A_{\le j}\oplus I_\gamma$ with
$I_\gamma=A\cap\gamma A$, and $(A^+_\gamma)^\perp/I_\gamma$ is isometric to $X_0\cap\Upsilon_\gamma^{-1}X_0$.
\item A stable set none of whose elements agrees has vanishing blocks. If the reduction $s$ of an integral $k$ agrees and the spans of $f$ and $sf$ meet modulo a place above $M$, a common vector
with last entries not both zero exists there; and the norm of the product of the places where they meet is at most the generalised index of a $2\times2$ determinant of products
with $k f$.
\end{enumerate}
\end{proposition}
\lean{New.Filling.mem_link_iff_linkIsometry, New.Filling.link_inv_mul_mul_of_mem_besselU, New.Filling.frameDisc_frameGram_inv_mul_mul_of_mem_besselU, New.NormOnePairOccursFrom.besselU_mul, New.NormOnePairOccursFrom.inv, New.Filling.isStable_hasCellRank, New.Filling.frameDisc_weylElem_mul, New.Filling.link_weylElem_mul_eq_iff, New.Filling.mem_link_weylElem_mul_iff, New.Filling.linkIsometry_frameImage_mulVec, New.Filling.mul_dotProduct_comp_indexX₀_eq_sub, New.Filling.termDisc_eq_zero_iff, New.Filling.termDisc_eq_zero_iff_exists, New.Filling.map_termDisc_eq_norm, New.Filling.norm_sq_middle_part_eq, New.Filling.termDisc_pos_or_eq_zero, New.Filling.isIntegral_frameProducts, New.Filling.IsNear.norm_frameProducts_le, New.Filling.IsNear.norm_map_leadingMinor_sq_le, New.Filling.CharsAgree.exists_hasCellRank, New.Filling.CharsAgree.hasCellRank_of_add_finrank_eq, New.Filling.HasCellRank.le_of_termDisc_eq_zero, New.Filling.HasCellRank.flagSpan_one_sup_commonIsotropic, New.Filling.HasCellRank.flagSpan_coe_sup_commonIsotropic, New.Filling.range_framePerpToX₀, New.Filling.ker_framePerpToX₀, New.Filling.form_framePerpToX₀, New.Filling.amplitudeSum_eq_zero_of_not_charsAgree, New.Filling.exists_pairOccursInColumnsAt_top_of_meetsAt, New.Filling.meetNorm_le_genIndex_det, New.Filling.le_genIndex_det_of_le_meetNorm, New.Filling.charsAgree_mul_mul_iff_of_mem_besselU, New.Filling.isStable_remainingTerms, New.Filling.MeetsAt, New.Filling.meetNorm, New.Filling.fixer, New.Filling.vectorFixer, New.Filling.FrameVector, New.Filling.IsOpenElement, New.Filling.InScalarCoset, New.Filling.mem_vectorFixer, New.Filling.reducedImage_besselH_le_fixer, New.Filling.integral_besselKernel_eq_zero_of_not_charsAgree, New.Filling.inclHFin_mem_latticeStabilizer_iff, New.Filling.mem_congruenceGL_iff_isIntMatrix_scaleAt, New.Filling.CharsAgree.mul_star_eq_of_pairOccursAt, New.Filling.mul_star_eq_and_pairOccursAt_of_le, New.Filling.CharsAgree.leadingMinor_ne_zero}

\begin{proof}
(a) is \cref{lem:link-isometry}(b). An element $v$ of $U$ is block unitriangular and fixes the last two blocks of a vector whose last block vanishes; so $t\mapsto vt$ carries the vectors that define the link of $\gamma$ to those that define the link of $u^{-1}\gamma u'$. It acts on the span of
the frame by the unitriangular matrix $m(v)$, so $Z(u^{-1}\gamma u')=m(u)^*Z(\gamma)m(u')$ has the same leading minors and the same $\mathfrak g$, and a common vector of the two flags with coefficients vanishing above $a$ keeps its coefficients at $a$. For inversion,
apply $\gamma^{-1}$ to the shared vector, exchange the two sides and scale by $\bar\zeta=\zeta^{-1}$.

(b) By \cref{prop:length-frames}(c) (with the middle block $-N$ at $z$) the Gram determinant of $(f,\gamma f)$ is $(-1)^n\mathfrak g(\gamma)$, and it vanishes exactly when the spans meet. For the sign, Cramer's rule gives $y$ with $Z(\gamma)y=(0,\dots,0,\det Z(\gamma))$
and last coordinate $D_\varrho$. The vector $t=\gamma fy$ is orthogonal to $e_1,\dots,e_\varrho$ and has product $\det Z$ with $z$; hence it has no part along the $e^*_a$, its $z$-coordinate is $-\det Z/N$, and, $\gamma$ being an isometry, at each infinite place
\[
  N\cdot\norm{t_{X_0}}^2=\abs{\det Z}^2-N^2\abs{D_\varrho}^2,
\]
the image of $\mathfrak g(\gamma)$. Hence $\mathfrak g(\gamma)$ is real and nonnegative at every infinite place, and it is totally positive unless it vanishes (if $\det Z=0$, the same identity gives $-N^2\abs{D_\varrho}^2\ge0$, so $\mathfrak g=0$). Integrality: the Gram matrix of
$h_c^{-1}\gamma h_{c'}$ in the lattice basis is that of $\gamma$, the frame belongs to the lattice basis, and $h_c^{-1}\gamma h_{c'}$ is integral. For a near term, at an infinite place $w$ the entry $(i,j)$ of $Z(\gamma_w)$ is $\kappa_w^{(\varrho-i)+(\varrho-j)}/N$ times that of $Z(\gamma)$, and
it is at most the product of the norms of the frame vectors of $y$ and $\gamma^{-1}y$ (\cref{lem:frame-vectors}(b)), both at most $b^{37n}$; with $1\le\abs{\kappa_w}$ and $N\le b^{60n}$ this gives $b^{134n}$.

(c) The cell rank is \cref{lem:common-vectors}(c). Let $j$ be the cell rank and $I_\gamma=A\cap\gamma A$. The common vectors with coefficients $(\zeta,1)$ at the indices $a\ge j$, minus their parts in $A_{\le j}$, lie in $I_\gamma$, and they are independent modulo $A_{\le j}$; hence $\dim I_\gamma\ge\varrho-j$, and
$D_j\ne0$ makes $A_{\le j}\cap I_\gamma=0$, so $A=A_{\le j}\oplus I_\gamma$, and likewise for $\gamma A$. For the isometry: the map $y\mapsto y_0$ from $(A^+_\gamma)^\perp$ to $X_0$ has kernel $I_\gamma$, sends the form of the whole space to the standard form of $X_0$ (the $z$-part of $y$ vanishes),
and has image $X_0^\gamma=X_0\cap\Upsilon_\gamma^{-1}X_0$: every $v\in X_0$ is the $X_0$-part of some $y$ orthogonal to $A$ and $\gamma A$ with $\lambda=0$, and the coefficient of $\Upsilon_\gamma v$ at $z^+$ is $\lambda'$. Here $\lambda=\bar\zeta\lambda'$ for every such $y$, because the pair $(\zeta,1)$ occurs at the
last index; with $\lambda=0$ this forces $\lambda'=0$, so $X_0^\gamma=X_0$ when $\mathfrak g(\gamma)=0$. A dimension count then gives $j+\dim I_\gamma=\varrho$.

(d) For a stable set of terms none of which agrees, compute the block with a weight adapted to the stabilisers of the cosets $\gamma\,U_{c'}(M)$ (\cref{prop:blocks}(b)): the term of each $\gamma$ is a multiple of the integral of the kernel against a cutoff for the stabiliser
$\Gamma$ of the coset. The kernel is invariant under $\Gamma$, so this is its integral over the quotient by $\Gamma$; and some $u\in\Gamma$ twists the kernel by the scalar $\psi_U(u)^{-1}\psi_U(u')\ne1$ (by (b) of \cref{lem:unipotent-character}), so the integral vanishes. The rest is
\cref{lem:meeting-places}.
\end{proof}

\subsection{The Bessel subgroup and its neighbourhood}\label{ss:near-bessel}
For $s\in\bar G$ let $r_\psi(s)$ be the operator on the source whose blocks are the conjugates of the amplitude sums of the terms in the Bessel subgroup, divided by $\nu$. For $s$ in the reduction
$\bar R_0$ of the Bessel subgroup it is the translation by $s$ twisted by the character, unitary, with $r_\psi(1)=1$ and $r_\psi(st)=r_\psi(s)r_\psi(t)$; it vanishes off $\bar R_0$. A set $\Omega\subseteq\bar G$
\emph{avoids the scalar cosets} if it meets no coset $\zeta\bar R_0$ for an integral $\zeta\ne1$ with $\zeta\bar\zeta=1$ (a root of unity, by Kronecker's theorem). Let $\psi_U^\natural$ be the mean of the
character $\psi_U$ of the integral unipotent elements, read in $\bar G$ and extended by $0$, over the conjugacy class.
\lean{New.Filling.besselTranslate, New.Filling.besselTranslate_eq_zero, New.Filling.besselTranslate_apply, New.Filling.besselTranslate_one, New.Filling.besselTranslate_mul, New.Filling.besselTranslate_mul_left, New.Filling.adjoint_besselTranslate, New.Filling.hilbertSchmidtNorm_besselTranslate_comp, New.Filling.trace_besselTranslate, New.Filling.AvoidsScalarCosets, New.scalarIsometry, New.Filling.reducedChar, New.Filling.reducedCharMean, New.Filling.reducedCharMean_conj, New.Filling.trace_besselTranslate_eq_mul_reducedChar, New.Filling.amplitudeSum_besselS_apply, New.Filling.amplitudeSum_besselS_inv, New.Filling.amplitudeSum_besselS_eq_zero, New.Filling.isStable_compl_besselS, New.Filling.exists_besselS_mem_termsOver, New.mem_besselS_of_pairOccursAt, New.Filling.exists_scalar_mul_besselS}

\begin{lemma}[The twisted translation]\label{lem:bessel-translate}
Let the data be admissible and $E$ contain a primitive $5040$th root of unity, and let $P$ have amplitude blocks for a representation $\rho$ of $\bar G$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item An element $\gamma$ of $R(E)$ acts on the values of the Bessel function by a unitary matrix $M_\gamma$: $W(\gamma_\infty y)=M_\gamma W(y)$, with $M_\gamma$ a scalar of modulus one times a tensor product of the local representations. If $\gamma$ is a term over $(c,s,c')$, the block of
the Bessel subgroup over $(c,s,c')$ is $\nu M_\gamma$, and that over $(c,s,d)$ vanishes for $d\ne c'$; the block over $(d,s^{-1},c)$ is its adjoint.
\item $r_\psi(s)=0$ for $s\notin\bar R_0$; for $s\in\bar R_0$, $(r_\psi(s)\phi)_c=\overline{M_\gamma}\,\phi_{c'}$ for any term $\gamma\in R(E)$ over $(c,s,c')$, which exists for every $c$ (\cref{lem:unipotent-character}(d)). Hence $r_\psi(1)=1$, $r_\psi(st)=r_\psi(s)r_\psi(t)$, $r_\psi(ts)=r_\psi(t)r_\psi(s)$ for
$t\in\bar R_0$, $s\in\bar G$, and $r_\psi(s)^*=r_\psi(s^{-1})$.
\item For $t\in\bar R_0$: $P^*\rho(st)P=(P^*\rho(s)P)\,r_\psi(t)$, $\rho(t)P=P\,r_\psi(t)$ when $\rho$ is unitary, and $P^*\rho(ts)P=r_\psi(t)\,P^*\rho(s)P$.
\item $\norm{P^*\rho(s)P-r_\psi(s)}^2$ is the second moment at $s$ of the terms off the Bessel subgroup, and $\operatorname{tr}r_\psi(s)=D_X\psi_U(s)$ when $s$ is $1$ above one of the primes.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $\gamma=u\eta$ with $u\in U(E)$ and $\eta_v$ acting on $X_0$ by $k_v\in\U(\kappa)$; left translation multiplies the Bessel function by $\otimes_v\pi_v(k_v)$ divided by $\psi_U(u)$ (\cref{lem:unipotent-character}(b)). Translation by $\gamma$ moves the block $(c',1,d)$ of
the Bessel subgroup to $(c,s,d)$ and acts on the kernel by $M_\gamma\otimes1$; the block $(c',1,d)$ is $\nu\,\delta_{c'd}$ times the identity (\cref{prop:blocks}(d)). The block at $(d,s^{-1},c)$ uses the inverse term, and the kernel of $\gamma^{-1}$ is the adjoint.
(b) If $\gamma$ is over $(c,s,c')$ and $\delta$ over $(c',t,c'')$, then $\gamma\delta$ is over $(c,st,c'')$ and $M_{\gamma\delta}=M_\gamma M_\delta$; the adjoint is (a). (c) A term $\delta$ of the Bessel subgroup over $(d,t^{-1},d')$ gives the column $(d,j)$ of $r_\psi(t)$; the blocks of all terms
transform in the same way under right translation by $\delta$, because the set of all terms is stable (\cref{prop:blocks}(b), moving blocks). This gives the first identity; the second follows because the difference $\rho(t)P-Pr_\psi(t)$ is orthogonal to all translates of the image
of $P$, hence to itself; the third is the adjoint of the second applied to $t^{-1}$. (d) The blocks of $P^*\rho(s)P-r_\psi(s)$ are the amplitude sums of the terms off the Bessel subgroup. For the trace, the diagonal blocks of the Bessel subgroup at $s$ that is $1$ above one
prime come from the unipotent terms over $(c,s,c)$, whose kernels are $\psi_U^{-1}$ times the identity.
\end{proof}

\begin{lemma}[Scalar cosets]\label{lem:scalar-cosets}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If a term $\gamma$ over $(c,s,c')$ has a norm-one pair occurring from $0$, then $\gamma\in\zeta R(E)$ and $s\in\zeta\bar R_0$ for an integral $\zeta$ with $\zeta\bar\zeta=1$; if a common vector with coefficients $1$, $1$ occurs at every index, $\gamma\in R(E)$.
\item An integral $\zeta$ with $\zeta\bar\zeta=1$ that is $1$ modulo every chosen place above one prime is $1$. The elements of a scalar coset $\zeta\bar R_0$ are not open, and there are at most $M^f\#\bar R_0$ of them in all scalar cosets.
\item The set of $s$ that coincide with an element of $\bar R_0$ above $p_i$ avoids the scalar cosets, and each such $s$ meets at the $f$ chosen places above $p_i$ and their conjugates.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At the index $0$ the common vector gives $\gamma e_1=\zeta e_1$, so $\zeta$ is the diagonal entry of $\gamma$ at $e_1$, an entry of the integral matrix $h_c^{-1}\gamma h_{c'}$. Then $\zeta^{-1}\gamma$ has common vectors with coefficients $1$, $1$ at every index; by induction $\zeta^{-1}\gamma e_b$ is
$e_b$ plus earlier frame vectors, so $\zeta^{-1}\gamma$ lies in $R$, and the scalar $\zeta$ is an element of the lattice stabiliser whose reduction is the residue of $\zeta$. (b) View $\zeta$ as an isometry of the standard lattice of rank one and apply the freeness of
\cref{lem:unipotent-character}(e). An element of $\bar R_0$ fixes $e_1$ modulo every chosen place, so for $s\in\zeta\bar R_0$ the frame vector $e_1$ is mapped to a multiple of itself, and the leading minors of positive size of the frame Gram matrix vanish ($e_1$ is
orthogonal to the frame). An element $\zeta t$ is determined by the residues of $\zeta$ at the chosen places and by $t$. (c) Such an $s$ fixes $e_1$ above $p_i$, so $\zeta\equiv1$ there and $\zeta=1$ by (b); and $e_1$ is a common vector.
\end{proof}

\begin{theorem}[Near the Bessel subgroup]\label{thm:near-bessel}
Let the data be admissible and $E$ contain a primitive $5040$th root of unity.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Expansion of the squares.) If $\Omega$ avoids the scalar cosets and the link second moment of the terms with $\mathfrak g\ne0$ over $\Omega$ is at most $C\nu^2$, then
$\bigl(\sum_{s\in\Omega}\norm{P_s-r_\psi(s)}^2\bigr)^{1/2}\le C^{1/2}+b^{-15}\mathcal D_{\rm id}^{1/2}$.
\item For $\Omega$ the set of $s$ that coincide with an element of $\bar R_0$ above $p_i$, $\sum_{s\in\Omega}\norm{P_s-r_\psi(s)}^2\le b^{-12}\mathcal D_{\rm id}$.
\item (Near isometry.) $\norm{P^*P-1}^2\le b^{-12}D_X$.
\item (Induced character.) $\sum_{s\in\bar G}\abs{\psi_U^\natural(s)}^2\le2$; for a central idempotent $x$ of the factor above $p_i$ with $\re x(1)\le b^{-8}/2$, $\re\operatorname{tr}r_\psi(x)\le b^{-4}D_X$ and
$\norm{xP}^2\le2b^{-4}D_X$.
\item For $e_0=g_0\otimes g_1$ with central idempotents $g_i$ such that $\re(1-g_i)(1)\le b^{-8}/2$: $\norm{(1-e_0)P}^2\le4b^{-4}D_X$, and $e_0P$ is a near isometry with error $5b^{-4}$.
\end{enumerate}
\end{theorem}
\lean{New.Filling.sqrt_secondMoment_compl_besselS_le, New.Filling.secondMoment_compl_besselS_le, New.Filling.HasAmplitudeBlocks.sum_hilbertSchmidtNorm_sub_besselTranslate_sq_le, New.Filling.HasAmplitudeBlocks.hilbertSchmidtNorm_sub_one_sq_le, New.Filling.sum_norm_reducedCharMean_sq_le, New.Filling.re_sum_coeff_mul_trace_besselTranslate_le, New.Filling.HasAmplitudeBlocks.hilbertSchmidtNorm_asAlgebraHom_comp_sq_le, New.Filling.HasAmplitudeBlocks.hilbertSchmidtNorm_one_sub_piTensorElem_comp_sq_le, New.Filling.HasAmplitudeBlocks.isNearIsometry_piTensorElem_comp, New.Filling.HasAmplitudeBlocks.hilbertSchmidtNorm_sum_smul_sub_besselTranslate_sq_le, New.Filling.HasAmplitudeBlocks.hilbertSchmidtNorm_sub_besselTranslate_sq, New.Filling.HasAmplitudeBlocks.rep_comp_eq_comp_besselTranslate, New.Filling.HasAmplitudeBlocks.adjoint_comp_rep_mul_right, New.Filling.HasAmplitudeBlocks.adjoint_comp_rep_mul_left, New.Filling.HasAmplitudeBlocks.hilbertSchmidtNorm_adjoint_comp_sq_le, New.Filling.AvoidsScalarCosets.amplitudeSum_compl_besselS_eq, New.Filling.AvoidsScalarCosets.not_normOnePairOccursFrom_zero, New.Filling.avoidsScalarCosets_setOf_exists_apply_eq, New.Filling.M_div_b_le_levelPrime_sq, New.Filling.prod_levelPrime_le_meetNorm_of_eq, New.Filling.sum_norm_sq_coeff_of_isCentralProj, New.Filling.integral_extendedBesselChar_conj_eq, New.Filling.sum_sq_norm_integral_extendedBesselChar_conjugate_le, New.Filling.extendedBesselChar_toPlaces_eq_reducedChar, New.Filling.mem_besselU_of_reduction_eq_one, New.Filling.inv_ideleM_mem_integralOff, New.Filling.finrank_source_eq_sourceDim, New.Filling.hilbertSchmidtNorm_one_sq_eq_sourceDim, New.Filling.le_sourceDim_div_of_card_nsmul_le, New.IsCentralProj.isSymmetricProjection}

\begin{proof}
(a) By \cref{lem:bessel-translate}(d) the left side is the square root of the second moment over $\Omega$ of the terms off $R$. Over $s\in\Omega$ these have the same blocks as the remaining terms $\Gamma^*$ of \cref{sec:remaining}: the terms off $R$ and off $\Gamma^*$ that do
not agree form a stable set with vanishing blocks (\cref{prop:links}(d)), and one that agrees, with $\mathfrak g=0$ and $A=\gamma A$, has a norm-one pair from $0$ by \cref{prop:links}(c) and so lies over no block at $s\in\Omega$ (\cref{lem:scalar-cosets}(a)). Split the second moment of
$\Gamma^*$ into the pairs of terms with the same link, which give the link second moment for the cut function, at most $C\nu^2$, and the pairs with different links or with $\mathfrak g=0$, at most $b^{-kf}\mathcal D_{\rm id}\nu^2$ by \cref{thm:remaining}. Passing from the cut to the full
function costs $b^{-20}\mathcal D_{\rm id}^{1/2}$ in the square root, by \cref{prop:blocks}(b); and $\sqrt{x+y}\le\sqrt x+\sqrt y$.

(b) Every $s\in\Omega$ meets at the $f$ chosen places above $p_i$ and at their conjugates (\cref{lem:scalar-cosets}(c)), so $\mathrm{mn}(s)\ge p_i^{2f}\ge(M/b)^f$, since each level prime is at most $b$ times the other. The link second moment over $\Omega$ is then at most
$(b^{2f}/\mathrm{mn})^k\mathcal D_{\rm main}\nu^2$ by \cref{thm:remaining}(c), and with $m=kf$ and $\mathcal D_{\rm main}\le(M/b^6)^m\mathcal D_{\rm id}$ this is at most $(b^3/M)^m(M/b^6)^m\mathcal D_{\rm id}=b^{-3m}\mathcal D_{\rm id}\le b^{-30}\mathcal D_{\rm id}$. Since $\Omega$ avoids the scalar cosets, (a) gives the bound.

(c) For $s\in\bar R_0$, $P_s-r_\psi(s)=(P^*P-1)r_\psi(s)$ by \cref{lem:bessel-translate}(c), which has the norm of $P^*P-1$ because $r_\psi(s)$ is unitary. Summing (b) over $s\in\bar R_0$, which lies in $\Omega$, gives $\#\bar R_0\norm{P^*P-1}^2\le b^{-12}\mathcal D_{\rm id}=b^{-12}\#\bar R_0D_X$.

(d) \emph{The induced character.} Let $T$ be the set of the chosen places and their conjugates, $K_T$ and $K_T(M)$ the integral points and the principal congruence subgroup of level $M$ at $T$, and $\chi_M$ the function equal to $\psi(\sigma(u)/M)$ on $uK_T(M)$, $u\in U$, and $0$ off $UK_T(M)$.
For $l$ in the lattice stabiliser, $\chi_M(l_T)$ is $\psi_U$ at the reduction of $l$, and $a(z)=\int_{K_T}\chi_M(yzy^{-1})\,dy$ is $\vol(K_T)$ times $\psi^\natural_U$ at the reduction of $z$ (translate $y$ by lifts of the elements of $\bar G$ and sum). The function $a$ is constant on the
cosets $\sigma(s)K_T(M)$ of lifts $\sigma(s)$ of the $s\in\bar G$, which are disjoint, so $\sum_s\abs{a(\sigma(s))}^2$ is at most $\int\abs a^2/\vol K_T(M)$. The completions at $T$ carry a large lattice datum of modulus $M$, with $3\varrho+6$ hyperbolic pairs and $k-(6\varrho+13)$
orthonormal vectors, and the mass bound at the finite places (\cref{thm:finite-mass} with $Q=2$) bounds this integral by $2\vol(K_T)^2$. Dividing by $\vol(K_T)^2$ gives $\sum\abs{\psi^\natural_U}^2\le2$.

\emph{The trace.} For a central idempotent $x$ of the factor above $p_i$, each $s$ in its support is $1$ above the other prime, so $\operatorname{tr}r_\psi(x)=D_X\sum_sx(s)\psi_U(s)=D_X\sum_sx(s)\psi^\natural_U(s)$ ($x$ is a class function). By Cauchy--Schwarz, with $\sum_s\abs{x(s)}^2=\re x(1)\le b^{-8}/2$ (compare the
coefficients of $1$ in $x^2=x$, using $x(s^{-1})=\overline{x(s)}$), $\re\operatorname{tr}r_\psi(x)\le D_X(b^{-8}/2\cdot2)^{1/2}=b^{-4}D_X$.

\emph{One prime.} $x$ acts through $\rho$ as an orthogonal projection, so
\[
  \norm{xP}^2=\operatorname{tr}(P^*xP)=\operatorname{tr}r_\psi(x)+\operatorname{tr}P'_x,\qquad P'_x=\sum_tx(t)\bigl(P_t-r_\psi(t)\bigr).
\] The map $F\mapsto\sum_tx(t)F(\cdot\,t)$ is a contraction on functions on the group; applied to $P_s-r_\psi(s)$ cut down to
$\Omega=\bar R_0G_i$, whose value at $s\in\bar R_0$ is $r_\psi(s)P'_x$ of norm $\norm{P'_x}$, it gives $\#\bar R_0\norm{P'_x}^2\le\sum_{s\in\Omega}\norm{P_s-r_\psi(s)}^2\le b^{-12}\mathcal D_{\rm id}$ by (b). Hence $\abs{\operatorname{tr}P'_x}\le\norm1\norm{P'_x}\le D_X^{1/2}(b^{-12}D_X)^{1/2}=b^{-6}D_X$, and $\norm{xP}^2\le2b^{-4}D_X$.

(e) $1-e_0=(1-g_0)+g_0(1-g_1)$ with orthogonal ranges, so $\norm{(1-e_0)P}^2\le\norm{(1-g_0)P}^2+\norm{(1-g_1)P}^2\le4b^{-4}D_X$ by (d) for the central idempotents $1-g_i$. By (c) and \cref{lem:near-isometry}(a), $P$ is a near isometry with error $b^{-6}$, and by
\cref{lem:near-isometry}(b) $e_0P$ is one with error $b^{-6}+4b^{-4}\le5b^{-4}$.
\end{proof}

\subsection{The filling theorem}\label{ss:filling-theorem}

\begin{theorem}[Filling theorem]\label{thm:filling}
Let $E$ carry Weil data and the filling data be admissible. Let $\rho$ be a unitary representation of $\bar G$ and $P$ a linear map from the source whose blocks are the amplitude sums
(\cref{thm:unfolding}(e)). Then
\[
  \sum_{s\in\bar G}\norm{P^*\rho(s)P}^2\le(1+9b^{-4})\,\mathcal D_{\rm main},
\]
$\norm{P^*P-1}^2\le b^{-12}D_X$, and for central idempotents $g_i$ as in \cref{thm:near-bessel}(e), $e_0P$ is a near isometry with error $5b^{-4}$.
\end{theorem}
\lean{New.Filling.HasAmplitudeBlocks.sum_hilbertSchmidtNorm_sq_le, New.Filling.sum_secondMoment_le, New.Filling.secondMoment_singleton, New.Filling.secondMoment_eq_sum_secondMoment_singleton, New.Filling.secondMoment_univ_eq_secondMoment_compl_besselS, New.Filling.card_inScalarCoset_le, New.Filling.pow_mul_identitySecondMoment_le_mul_mainSecondMoment, New.Filling.levelPrime_pow_le_meetNorm_of_mem_fixer, New.Filling.sum_secondMoment_inScalarCoset_le, New.Filling.eight_mul_M_pow_mul_identitySecondMoment_le, New.Filling.div_levelPrime_pow_mul_mainSecondMoment_le, New.Filling.secondMoment_fixer_univ_le, New.Filling.secondMoment_fixer_isOpenElement_le, New.Filling.levelPrime_pow_mul_sqrt_le, New.Filling.sum_leadingMinor_eq_zero_le, New.Filling.sum_not_isOpenElement_le, New.Filling.le_one_add_nine_mul_of_le_add}

The proof uses the following bounds.

\begin{lemma}[Fixers]\label{lem:fixers}
Let $\beta(s)=\norm{P^*\rho(s)P}^2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\beta$ is of positive type, so $\beta(s)\le\beta(1)\le2D_X$.
\item If $\#S_g=f$, then $\sum_{s\in\mathrm{fixer}(S_g,d)}\beta(s)\le b^{-6kf}\mathcal D_{\rm main}$.
\item Over the open elements of $\mathrm{fixer}(S_g,d)$, $\sum\beta(s)\le(1+4b^{-4})b^{-6k\#S_g}\mathcal D_{\rm main}$.
\item Let $\Gamma$ be a subgroup and $w$ a chosen place above $p_0$ such that the stabiliser in $\Gamma$ of every nonzero vector of the span of the frame modulo $w$ or $\bar w$ carries at most a share $b^{-6k}$ of $\sum_\Gamma\beta$. Then the elements of $\Gamma$ that are not open carry
at most a share $b^{-4}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the computation in the proof of \cref{thm:one-translate}, $\beta(a^{-1}b)=\langle u_a,u_b\rangle$ with $u_a=aPP^*a^{-1}$ in the Hilbert--Schmidt space, and a real function of positive type is largest at $1$ by Cauchy--Schwarz. By \cref{thm:near-bessel}(c),
$\norm{P^*P}\le\norm{P^*P-1}+\norm1\le(1+b^{-6})D_X^{1/2}$, so $\beta(1)\le2D_X$.

(b) Every $s$ in the fixer meets at all $f$ places above $p_0$, so $\mathrm{mn}(s)\ge p_0^f$. The scalar cosets of $\bar R_0$ contain at most $M^f\#\bar R_0$ elements (\cref{lem:scalar-cosets}(b)), each with $\beta\le2D_X$, which is at most $2M^f\mathcal D_{\rm id}\le\frac14b^{-6kf}\mathcal D_{\rm main}$
because $8M^f\le b\,b^{23f}$, $23f+1\le5kf$ and $b^{11kf}\mathcal D_{\rm id}\le\mathcal D_{\rm main}$. Off the scalar cosets the expansion of the squares (\cref{thm:near-bessel}(a)) applies with the link second moment of \cref{thm:remaining}(c) for $z=p_0^f$,
$(b^{2f}/p_0^f)^k\mathcal D_{\rm main}\le\frac18b^{-6kf}\mathcal D_{\rm main}$ as $b^{10}\le p_0$; with $b^{-15}\mathcal D_{\rm id}^{1/2}$ small, and the contribution $\norm{r_\psi(s)}^2=0$ off $\bar R_0$, the total is at most $b^{-6kf}\mathcal D_{\rm main}$.

(c) No open element lies in a scalar coset (\cref{lem:scalar-cosets}(b)), so the expansion of the squares applies with the link second moment of the main term (\cref{thm:main-term}), $C=(1+b^{-4})b^{-6k\#S_g}\mathcal D_{\rm main}$; with $x=b^{-4}$, $(1+x)^{1/2}\le1+x/2$ and
$b^{-15}\mathcal D_{\rm id}^{1/2}\le\frac x2C^{1/2}$, which follows from $b^{5kf}\mathcal D_{\rm id}\le b^{-6k\#S_g}\mathcal D_{\rm main}$, the square of the bound is at most $(1+4x)b^{-6k\#S_g}\mathcal D_{\rm main}$.

(d) Let $l<n$ and $\delta_l$ the leading minor of size $l$ of the frame Gram matrix at $w$; it is the determinant of the pairings of the first $l$ frame vectors with their images, ${}^t(Je)\,s\,e$ with $e$ the first $l$ frame vectors. Apply \cref{lem:singular-minors} to $\Gamma$ acting on the lattice
modulo $w$, a field with $p_0$ elements, with $A_0=e$, $A_1=Je$ and $\Theta=\beta$: the stabiliser of a vector $A_0v$ under $s$, and that of the form $A_1v$ under the contragredient, fix a nonzero vector of the span of the frame modulo $w$ or $\bar w$, so their masses are at most
$Y=b^{-6k}\sum_\Gamma\beta$. Hence $p_0\sum_{\delta_l=0}\beta\le2\sum_\Gamma\beta+p_0^{l+r/2}Y$, and $p_0^{l+r/2}\le b^{6k}$ (square, and use $p_0\le b^{11}$, $r=k+2n-1$ and $2000n\le k$) gives a share at most $3b^{-10}$. Summing over the $n$ minors, $3n\le3b\le b^6$, the elements that are not
open carry at most $b^{-4}$.
\end{proof}

\begin{proof}[Proof of \cref{thm:filling}]
A \emph{choice} is a set $S_g$ of chosen places above $p_0$ with, at each $w$, a nonzero vector $d_w$ of the span of the frame modulo $w$ or modulo $\bar w$; its \emph{mass} is $\mu(S_g,d)=\sum_{s\in\mathrm{fixer}(S_g,d)}\beta(s)$. Choose $(S_g,d)$ maximising $b^{6k\#S_g}\mu(S_g,d)$. Since the
fixer of the empty choice is $\bar G$, it suffices to show $\mu(S_g,d)\le(1+9b^{-4})b^{-6k\#S_g}\mathcal D_{\rm main}$.

If $S_g$ consists of all $f$ places, this is \cref{lem:fixers}(b). Otherwise take $w\notin S_g$. For every vector $d'$ at $w$, the stabiliser of $d'$ in the fixer is the fixer of $(S_g\cup\{w\},d\cup\{d'\})$, so by maximality it carries at most a share $b^{-6k}$ of $\mu(S_g,d)$. By
\cref{lem:fixers}(d) the elements of the fixer that are not open carry at most $x\mu$, $x=b^{-4}$, and by \cref{lem:fixers}(c) the open elements contribute at most $(1+4x)C$ with $C=b^{-6k\#S_g}\mathcal D_{\rm main}$. Hence $\mu\le(1+4x)C+x\mu$, and since $0\le x\le1/10$,
$(1-x)(1+9x)-(1+4x)=x(4-9x)\ge0$ gives $\mu\le(1+9x)C$. The other two statements are \cref{thm:near-bessel}(c),(e).
\end{proof}

\section{The remaining terms}\label{sec:remaining}

The \emph{remaining terms} $\Gamma^*$ are the rational $\gamma$ with $\mathfrak g(\gamma)\ne0$, together with those that agree, have $\mathfrak g(\gamma)=0$ and move $A$. This section bounds their contribution
to the second moment (\cref{thm:remaining}). A block of $\Gamma^*$ is bounded, orbit by orbit under the unipotent elements $U^0_c$ that fix the frame, by Schur's test with a weight made of
volume ratios at the real places (\cref{thm:schur-orbit}); its \emph{size} depends on the cell rank and on a \emph{gauge} of the term. Squaring and summing over pairs of near terms, a pair gains
from the discriminant of its \emph{common lattice} in $X_0$ (\cref{thm:gain}); and lattices of given corank and small discriminant, and frames over them, are few
(\cref{thm:frame-count}). Pairs whose links differ are negligible; pairs with equal links gain the norm of the places where the block meets.

\emph{Conventions.} Throughout the data are admissible (\cref{ss:filling-data}) and $E$ contains a primitive $5040$th root of unity. We write $f$ for the number of infinite places of $E$, $k=\dim X_0$,
$n=\varrho+1$, $\tau=b^{kf/4}$, so that $\tau^4=b^{kf}$, and $n_p=\#\bar R_0\,n_XN^{-kf}$, with $n_X$ the number of classes. Since $k\ge1000(2\varrho+2)^9$, every power $b^e$ with $e\le10^5n^9f$
is at most $\tau$, and so is the number $n^3+1$. For a finite idele $a$ the \emph{generalised index} $[a]$ is the inverse of the factor by which multiplication by $a$ scales Haar measure on the finite
adeles, and $[a]=0$ if $a$ is not a unit; for integral $a$ it is $\#\hat\OO/a\hat\OO$, and for $a\in E^\times$ it is $\mathrm{Nm}(a)=\abs{\mathrm N_{E/\Q}(a)}=\prod_v\abs a_v^2$, the product over the infinite places with the
chosen embeddings. For the discriminant $\mathfrak g(\gamma)$, which is fixed by complex conjugation, $\mathfrak g_{\rm Nm}=\prod_v\abs{\mathfrak g(\gamma)}_v$; it is a positive integer when $\mathfrak g(\gamma)\ne0$.
The lattice of a class $c$ is written $\Lambda$, and vectors are written in its coordinates, in which $h_c^{-1}\gamma h_{c'}$ is the matrix of a term.
\lean{New.genIndex, New.submoduleIndex, New.colLattice, New.Filling.finAdeleMatrix, New.Filling.finAdeleMatrix_conjTranspose, New.Filling.finAdeleMatrix_smul, New.Filling.map_conjTranspose, New.Filling.finAdeleMatrix_mul, New.Filling.finAdeleMatrix_add}

\subsection{Lattices over the finite adeles}\label{ss:lattices}
Let $\hat\OO$ be the ring of integral finite adeles of $E$. A \emph{lattice of rank $r$} in $\Ad_f^\kappa$ is the $\hat\OO$-span $L$ of the columns of $xa$, where $x$ is a $\kappa\times r$ matrix over $E$ with
independent columns and $a\in\GL_r(\Ad_f)$; its \emph{discriminant} is $\disc L=[\det((xa)^*(xa))]^{1/2}$. For a matrix $H$ over $\Ad_f$ with a left inverse (the passage to the coordinates of a lattice) and
a subspace $V$ of $E^\kappa$, the \emph{saturated lattice} $\Lambda_V$ is the set of points of the adelic span of $V$ that $H$ makes integral; its discriminant is written $d_H(V)$.
\lean{New.Filling.IsLatticeOfRank, New.Filling.discriminant, New.Filling.saturatedLattice, New.Filling.sublatticeBasis, New.Filling.sublatticeDiscriminant, New.Filling.sublatticeIndex}

\begin{lemma}[Discriminants]\label{lem:lattice-disc}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The discriminant does not depend on the basis $xa$ of $L$, and it is positive.
\item If $M\subseteq L$ is an $\hat\OO$-submodule of finite index, then $M$ is a lattice of rank $r$ and $\disc M=[L:M]\disc L$.
\item A matrix $\eta$ over $E$ with a left inverse maps lattices of rank $r$ to lattices of rank $r$; if $\eta^*\eta=1$, it keeps the discriminant.
\item $\Lambda_V$ is a lattice of rank $\dim V$, and $d_H(V)\ge1$ if every adelic matrix $m$ with $Hm$ integral has an integral Gram matrix $m^*m$. If $H$ maps a lattice $L$ of rank $r$ into
integral vectors, then for the span $W$ of $L$ one has $L\subseteq\Lambda_W$ with finite index $i$, and $\disc L=i\,d_H(W)$.
\item Every ideal of finite index of $\hat\OO$ is principal.
\end{enumerate}
\end{lemma}
\lean{New.Filling.genIndex_det_gram_eq_of_colLattice_eq, New.Filling.discriminant_colLattice, New.Filling.IsLatticeOfRank.discriminant_pos, New.Filling.det_gram_ne_zero, New.Filling.hasLeftInv_finAdeleMatrix_mul, New.Filling.exists_colLattice_fromCols_eq, New.Filling.exists_colLattice_eq_of_submoduleIndex_ne_zero, New.Filling.sqrt_genIndex_det_gram_mul, New.Filling.exists_colLattice_mul_eq_of_le, New.Filling.IsLatticeOfRank.of_submoduleIndex_ne_zero, New.Filling.IsLatticeOfRank.discriminant_eq_mul_submoduleIndex, New.Filling.IsLatticeOfRank.of_le_and_discriminant_eq_mul_index, New.Filling.colLattice_le_preimageLattice_iff, New.Filling.map_colLattice_finAdeleMatrix_mul, New.Filling.IsLatticeOfRank.map_of_hasLeftInv, New.Filling.IsLatticeOfRank.discriminant_map_of_unitary, New.Filling.IsLatticeOfRank.map_of_unitary, New.Filling.saturatedLattice_le, New.Filling.isLatticeOfRank_saturatedLattice, New.Filling.discriminant_saturatedLattice, New.Filling.one_le_sublatticeDiscriminant, New.Filling.IsLatticeOfRank.exists_eq_colLattice_sublatticeBasis_mul, New.Filling.isPrincipal_of_cardQuot_ne_zero, New.Filling.colLattice_mul, New.Filling.exists_isIntMatrix_mul_eq, New.Filling.colLattice_mul_le, New.Filling.exists_range_eq_colLattice, New.IsValuationPair.exists_square_colLattice_eq, New.IsValuationPair.isBezout, New.Filling.exists_isPrimitiveMatrix_mul_finAdeleMatrix, New.Filling.isPrimitiveMatrix_mul_sublatticeBasis, New.Filling.exists_sublatticeBasis_eq_finAdeleMatrix_mul, New.Filling.exists_finAdeleMatrix_mul_eq_sublatticeBasis_mul, New.Filling.sublatticeDiscriminant_sq_mul_genIndex_sq, New.Filling.sublatticeDiscriminant_pos, New.Filling.sublatticeDiscriminant_mul_index_sq_le}

\begin{proof}
(a) Two adelic bases $B$, $C$ of the same $\hat\OO$-module, $B$ with a left inverse, satisfy $C=BU$ and $B=CU'$ with $U$, $U'$ integral, so $U$ lies in $\GL_r(\hat\OO)$ and $[\det U]=1$. Since
$\det(C^*C)=\overline{\det U}\det U\det(B^*B)$ and the generalised index is multiplicative, the two Gram determinants have the same index. Positivity: at a complex embedding the Gram matrix of $r$
independent vectors is positive definite, so $\det(x^*x)\ne0$, and $[\det((xa)^*(xa))]=\mathrm{Nm}(\det x^*x)[\det a]^2>0$.

(b) Over each completion $\hat\OO_v$ is a principal ideal domain, and $\hat\OO$ satisfies the following exchange property: any $a$, $b$ are multiples of $(1-e)a+eb$ for an idempotent $e$. Column operations over $\hat\OO$
therefore bring a generating matrix $(C\mid R)$ of a module of finite index in $\hat\OO^r$ to a square matrix; hence $M$ has a basis $BA$ with $A$ integral and invertible over $\Ad_f$, and
$[L:M]=[\hat\OO^r:A\hat\OO^r]=[\det A]$. Then $\disc M^2=[\det A]^2\disc L^2$.

(c) The image of the span of the columns of $xa$ is the span of the columns of $(\eta x)a$, and $\eta x$ has independent columns. If $\eta^*\eta=1$ the Gram matrix does not change.

(d) There are a basis $y$ of $V$ and $a\in\GL_s(\Ad_f)$, $s=\dim V$, such that $Hya$ is primitive, that is integral with an integral left inverse $p$ (take a basis of the integral points of the span locally at each
place); the columns of $m=ya$ span $\Lambda_V$, because a point $mt$ of $\Lambda_V$ has $t=p(Hmt)$ integral. If $Hm$ integral forces $m^*m$ integral, the Gram determinant of $m$ is a nonzero integral idele, whose
index is at least $1$. Finally let $L$ have the basis $xa$ and let $W$ be the span of $x$, with chosen basis $S=yb$ of $\Lambda_W$. Then $x=yT$ with $T$ invertible over $E$, and $xa=SA$ with $A=b^{-1}Ta$; the
matrix $A=p\,H(xa)$ is integral, so $L\subseteq\Lambda_W$ with index $[\det A]$, and $\disc L=[\det A]\,d_H(W)$ as in (b).

(e) An ideal $I$ of finite index contains its index, a nonzero integer $m$. Hence $I$ is determined by its images in the finitely many factors $\hat\OO_v$ with $v\mid m$, each a power of the maximal ideal,
and the idele that is a uniformiser to that power at these places and $1$ elsewhere generates it.
\end{proof}

For an $R$-module $X$ let $\zeta_X(s)=\sum_M[X:M]^{-s}$, the sum over the submodules of finite index.
\lean{New.Filling.submoduleZeta, New.Filling.submoduleZeta_anti, New.Filling.cardQuot_comap, New.Filling.cardQuot_comap_of_surjective, New.Filling.tsum_relIndex_range_le_submoduleZeta, New.Filling.submoduleZeta_le_of_surjective, New.Filling.cardQuot_eq_cardQuot_map_fst_mul_comap_inr, New.Filling.eq_span_sup_of_map_fst_eq_span, New.Filling.tsum_quotient_cardQuot_inv_pow}

\begin{lemma}[Sums over sublattices]\label{lem:sublattice-zeta}
Let $R$ be a commutative ring whose ideals of finite index are principal.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\zeta_{R\times N}(s+1)\le\zeta_R(s+1)\,\zeta_N(s)$ for every $R$-module $N$.
\item $\zeta_{R^r}(r+\mu)\le\zeta_R(\mu)^r$.
\item For a lattice $L$ of rank $r$ over $\hat\OO$, $\sum_M[L:M]^{-(r+\mu)}\le\zeta_{\hat\OO}(\mu)^r$. For $\mu=2\varrho+4$ one has $\zeta_{\hat\OO}(\mu)\le2$, so the sum is at most $2^r\le2^k$ when $r\le k$.
\end{enumerate}
\end{lemma}
\lean{New.Filling.submoduleZeta_prod_le, New.Filling.submoduleZeta_pi_le, New.Filling.tsum_submoduleIndex_colLattice_inv_pow_le, New.Filling.IsLatticeOfRank.tsum_submoduleIndex_inv_pow_le, New.Filling.tsum_index_saturatedLattice_le}

\begin{proof}
(a) Let $M\subseteq R\times N$ have finite index. Its first coordinates form an ideal $I=(g)$ of finite index, and with $M'=M\cap N$ and any $n$ with $(g,n)\in M$, the module $M$ is spanned by $(g,n)$
and $M'$; the class of $n$ modulo $M'$ determines $M$. The index is $[R\times N:M]=[R:I]\,[N:M']$, and there are $[N:M']$ classes. Hence
\[
  \zeta_{R\times N}(s+1)\le\sum_I\sum_{M'}[N:M']\,\bigl([R:I][N:M']\bigr)^{-(s+1)}=\zeta_R(s+1)\,\zeta_N(s).
\]
(b) Induction on $r$, with $R^r=R\times R^{r-1}$: by (a), $\zeta_{R^r}(r+\mu)\le\zeta_R(r+\mu)\zeta_{R^{r-1}}(r-1+\mu)\le\zeta_R(\mu)\cdot\zeta_R(\mu)^{r-1}$, since $\zeta_R$ decreases in $s$.
(c) A lattice of rank $r$ is isomorphic to $\hat\OO^r$ through its basis, and the ideals of finite index of $\hat\OO$ are principal (\cref{lem:lattice-disc}(e)). Contraction to $\OO_E$ is injective on ideals
of finite index and keeps the index, so $\zeta_{\hat\OO}(\mu)$ is at most the Dedekind zeta value $\zeta_E(\mu)$, an Euler product; for $\mu=2\varrho+4$ and $(\varrho+1)[E:\Q]\le2^{2\varrho}$ its logarithm
is at most $(\log2)/(\varrho+1)$, so $\zeta_{\hat\OO}(\mu)^{\varrho+1}\le2$ and $\zeta_{\hat\OO}(\mu)\le2$.
\end{proof}

Fix $u$ in the finite adelic unitary group of $X_0=E^\kappa$ and consider the unimodular lattice $u\hat\OO^\kappa$ and the rational lattice $E^\kappa\cap u\hat\OO^\kappa$. For a subspace $T$ let $d(T)$ be the
discriminant of $T\cap u\hat\OO^\kappa$, a saturated lattice for $H=u^{-1}$, and write $\norm X$ for the Euclidean length of a vector over all infinite places together; $\mathrm{rd}_E$ is the root
discriminant.

\begin{proposition}[Siegel's lemma]\label{prop:siegel-lemma}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Jacobi.) $d(T)=d(T^\perp)$ for every subspace $T$.
\item (Siegel's lemma.) A subspace $T$ of codimension $s$ is the orthogonal of $s$ nonzero vectors $X_1,\dots,X_s$ of $E^\kappa\cap u\hat\OO^\kappa$ with
\[
  \Bigl(\prod_i\norm{X_i}\Bigr)^{2f}\le(8fs\,\mathrm{rd}_E)^{fs}\,d(T).
\]
\item $\sum_Td(T)^{-(k+1)}\le(200fk\,\mathrm{rd}_E)^{f(k+1)s}$, the sum over the subspaces $T$ of codimension $s$.
\end{enumerate}
\end{proposition}
\lean{New.Filling.siegel_lemma, New.Filling.tsum_sublatticeDiscriminant_inv_le, New.Filling.genIndex_sq_mul_abs_norm_eq, New.Filling.exists_det_ne_zero_prod_frameLength_le, New.Filling.one_le_ideleAbs_det_mul_sqrt, New.Filling.norm_archCoords_mulVec, New.Filling.frameLength_mkAdelicGL, New.Filling.mulVec_mem_baseLattice, New.Filling.one_le_norm_archCoords, New.Filling.exists_inv_sublatticeDiscriminant_pow_le_prod, New.Filling.finrank_ker_conjTranspose, New.Filling.ker_conjTranspose_mul_transpose, New.Filling.jacobi_perp_discriminant, New.Filling.IsKernelExtension, New.Filling.exists_isKernelExtension, New.Filling.mul_eq_zero_of_colSpan_le_ker, New.Filling.IsKernelExtension.colSpan_fromCols, New.Filling.IsKernelExtension.colSpan_le, New.Filling.IsKernelExtension.eq_zero_of_mulVec_mem, New.Filling.IsKernelExtension.finrank_eq, New.Filling.IsKernelExtension.hasLeftInv, New.Filling.IsKernelExtension.mul_eq_zero}

\begin{proof}
(a) Let $xb$ and $ya$ be the chosen bases of $T\cap u\hat\OO^\kappa$ and $T^\perp\cap u\hat\OO^\kappa$; the matrices $u^{-1}xb$ and $u^{-1}ya$ are primitive and $x^*y=0$. In the unimodular lattice $\hat\OO^\kappa$ two
orthogonal primitive sublattices of complementary ranks have Gram determinants of the same index: complete $u^{-1}xb$ to a basis of $\hat\OO^\kappa$; the inverse of its Gram matrix is integral and its block on the
complement is the inverse of the Gram matrix of the dual basis, which spans the projection of $u^{-1}ya$; this is Jacobi's identity for complementary minors of a unimodular matrix. As $u^{-1}$ is unitary it drops
out of the Gram matrices, which gives $[\det a]^2\,\mathrm{Nm}(\det y^*y)=[\det((xb)^*(xb))]$.

(b) Take $y$ and $a$ as in (a) for $T^\perp$, which has dimension $s$, and at each infinite place $v$ an $r_v\in\GL_s(\C)$ with $(y_vr_v)^*(y_vr_v)=1$. The adelic matrix $(r,a)$ has
$\abs{\det(r,a)}\cdot d(T)\ge1$: its infinite part cancels the norm of $\det y^*y$, and its finite part the index of $\det a$, by (a). Minkowski's second theorem over $E$ \cite{BombieriVaaler1983}, in its adelic
form for $(r,a)$, gives an invertible $B$ over $E$ with $a^{-1}B^{\rm T}$ integral and
\[
  \abs{\det(r,a)}\prod_i\ell(B_i)^{2f}\le(2fs\,\mathrm{rd}_E)^{fs},
\]
where $\ell(B_i)$ is the Euclidean length of the vectors $r_v^{-1}B_i$ at all places together. Put $X_i=yB_i$. Then $u^{-1}yB^{\rm T}=(u^{-1}ya)(a^{-1}B^{\rm T})$ is integral, so $X_i$ lies in $E^\kappa\cap u\hat\OO^\kappa$; $X_i\ne0$
because $B$ is invertible and $y$ has a left inverse; the $X_i$ span $T^\perp$, whose orthogonal is $T$; and $\norm{X_i}=\ell(B_i)$, because $y_vr_v$ is an isometry. Multiplying by $\abs{\det(r,a)}d(T)\ge1$ gives the bound,
with $2\le8$.

(c) Raise (b) to the power $k+1$: with $m=f(k+1)$ and $C=(8fk\,\mathrm{rd}_E)^m$, $d(T)^{-(k+1)}\le\prod_i C\norm{X_i}^{-2m}$. The subspace $T$ is recovered from the tuple $(X_i)$ as its orthogonal, so the sum over
$T$ is at most the $s$th power of $C\sum_X\norm X^{-2m}$ over the nonzero lattice vectors. These have length at least $1$ (an algebraic integer whose conjugates are all smaller than $1$ in modulus is $0$), so
they are $1$-separated, and since $2m$ exceeds the real dimension $2fk$ by at least $2$, a packing count over the shells $2^t\le\norm X<2^{t+1}$ gives $\sum_X\norm X^{-2m}\le5^{2m}$. As $200=5^2\cdot8$, this is the bound.
\end{proof}

\subsection{Schur's test for one orbit}\label{ss:schur-orbit}
For $\gamma\in G_1$ and $y$, let $\nu_\gamma(y)$ be the ratio of the volumes of the projections of $\gamma f$ and of $f$ to the negative space $yV_-$ of $J_1$. A term of cell rank $j$ has $i=\min(\varrho,j)$, and
its \emph{Schur weight} at $y$ is the boxed cutoff at $\gamma^{-1}y$ times $\prod_v\nu_\gamma(y_v)^{-(k+i)}$.
\lean{New.frameVolume, New.volumeRatio, New.volumeRatio_pos, New.volumeRatio_inv, New.volumeRatio_mul_left, New.measurable_volumeRatio, New.continuous_frameVolume, New.frameVolume_pos, New.frameVolume_mul_left, New.Filling.boxCutoff, New.Filling.besselCutNormSq, New.Filling.schurWeight, New.Filling.schurIntegral, New.Filling.measurable_boxCutoff, New.Filling.measurable_besselCutNormSq, New.Filling.measurable_schurWeight}

\begin{lemma}[Boxed points and integral vectors]\label{lem:box-integral}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $A$ maps injectively to vectors in $E^\iota$ whose entries are algebraic integers of modulus at most $r$ at every infinite place, then $\#A\le(1+2r)^{2\#\iota f}$.
\item The boxed points form a measurable set, invariant under left multiplication by unipotent elements fixing every frame vector at every place. At a boxed point $y$ the entries of the
Gram--Schmidt matrix have modulus at most $b^{26}$, and $y_v$ lies in the frame box of radius $b^{27}\ell(y_v)\le b^{37n}$.
\end{enumerate}
\end{lemma}
\lean{New.Filling.encard_le_of_isIntegral_norm_le, New.Filling.finite_setOf_levelMultiples_add_le, New.Filling.mem_levelMultiples, New.Filling.mem_boxedPoints_of_reducedIndicator_ne_zero, New.Filling.mul_mem_reducedPoints_iff, New.Filling.norm_basisScale_div_le_one, New.Filling.ratTriangle_eq_one_apply_of_le, New.exists_measurableSet_existsUnique_add_mem}

\begin{proof}
(a) Embed $A$ into $\C^{\iota\times\{v\}}$, a real space of dimension $2\#\iota f$. The image lies in the ball of radius $r$ for the maximum norm, and distinct points are at distance at least $1$, because a
nonzero algebraic integer has a conjugate of modulus at least $1$. Balls of radius $1/2$ around the points are disjoint and lie in the ball of radius $r+1/2$, which gives the count. (b) The reduced points are
defined by the entries above the diagonal of the triangular matrix, a measurable function, lying in a measurable set $D$ (\cref{prop:packing}(c)); such a $D$ exists because in each coset of $M\OO_E$ a measurable
injection to $\R$ picks a least point of a bounded set meeting the coset in a finite nonempty set. A unipotent $s$ fixing the frame leaves the frame vectors $y^{-1}f_a$ and the triangular matrix unchanged, and
it does not change the length. The scale of the frame vector of index $a$ is $\kappa_v^{\varrho-a}/\sqrt N$ with $\abs{\kappa_v}\ge1$, so ratios of later to earlier scales are at most $1$; a frame vector is a sum of
at most $\varrho+1\le b$ orthogonal vectors, each not longer than $\ell(y_v)$, with coefficients of modulus at most $b^{26}$. Hence its norm is at most $b^{27}\ell(y_v)$, and in the cut $b^{27}b^{6n+2}\le b^{37n}$.
\end{proof}

\begin{lemma}[A triangular basis of the negative space]\label{lem:triangular-basis}
Let $\gamma,y\in G_1$, let a norm-one pair occur for $\gamma$ from $j$, $i=\min(\varrho,j)$, and let the block $B$ of $Z(\gamma)$ on the subframe $e_1,\dots,e_i,z$ be invertible. There are vectors
$\omega_0,\dots,\omega_i$ of $yV_-$ with Gram matrix $-1$ whose products with the subframe form a lower triangular invertible matrix $L$ and whose products with the frame are those of the basis of the span
of $\gamma e_1,\dots,\gamma e_i,\gamma z$ dual to the subframe, times $L$. For such $(\omega,L)$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\omega$ is a basis of $yV_-\cap I_\gamma^\perp$ pairing perfectly with the subframe, $I_\gamma=A\cap\gamma A$;
\item $\abs{\det L}\le\rho^{i+1}$ if the frame vectors of $y$ have norm at most $\rho$, and $\abs{\det L}=\abs{\det L_1}\abs{L_{zz}}$ for the leading block $L_1$;
\item with $\omega'=\gamma(e_1,\dots,e_i,z)B^{-1}L$ and $v$ the parts in $X_0$ of the columns of $\omega'-\omega$, the differences $\omega'-\omega$ are orthogonal to the frame and have the Gram matrix of $v$;
\item if $y$ has length at most $\theta$, then $\abs{L_{zz}}^2\le\theta^{2(j-i)}(1+\abs{v_z}^2)$, with equality $\abs{L_{zz}}^2=1+\abs{v_z}^2$ when $j\le\varrho$;
\item $\abs{\det B}=\abs{D_j}$ for the leading minor $D_j$ of order $j$ of $Z(\gamma)$.
\end{enumerate}
\end{lemma}
\lean{New.RealPlace.exists_isTriangularBasis, New.RealPlace.IsTriangularBasis.isNegativeBasis, New.RealPlace.IsTriangularBasis.norm_det_le, New.RealPlace.IsTriangularBasis.norm_det_eq_mul_norm_last, New.RealPlace.IsTriangularBasis.conjTranspose_frameCols_mul_J₁_mul_sub_eq_zero, New.RealPlace.IsTriangularBasis.gram_differenceX₀, New.RealPlace.IsTriangularBasis.norm_last_le, New.RealPlace.IsTriangularBasis.norm_last_sq_eq_one_add_dotProduct_differenceX₀, New.RealPlace.IsTriangularBasis.norm_last_sq_le, New.RealPlace.IsTriangularBasis.apply_eq_frameVector_dotProduct, New.RealPlace.IsTriangularBasis.norm_dotProduct_J₁_mul_col_le_norm, New.RealPlace.IsTriangularBasis.conjTranspose_subframeCols_mul_J₁_mul_eq, New.RealPlace.IsTriangularBasis.det_ne_zero, New.RealPlace.IsTriangularBasis.gram_eq_neg_one, New.RealPlace.IsTriangularBasis.products_eq, New.RealPlace.IsTriangularBasis.triangular, New.RealPlace.IsTriangularBasis.J₁_mul, New.RealPlace.IsNegativeBasis.J₁_mul, New.RealPlace.IsNegativeBasis.det_ne_zero, New.RealPlace.IsNegativeBasis.orthogonal, New.RealPlace.inclMatrix_mul_dualProducts, New.RealPlace.frameCols_mul_mul_subframeCols, New.RealPlace.subframeIndex, New.RealPlace.subframeIndex_castSucc, New.RealPlace.subframeIndex_last, New.RealPlace.subframeIndex_injective, New.RealPlace.subframeIndex_self, New.RealPlace.le_and_ne_top_of_notMem_range, New.RealPlace.J₁_mulVec_eq_self, New.RealPlace.form_frameCols_mulVec, New.RealPlace.posSemidef_neg_gram_mul_frameCols, New.RealPlace.gram_definiteCols_mul_eq, New.RealPlace.J₁_mul_coe, New.RealPlace.J₁_mul_one_sub_J₁_mul, New.RealPlace.J₁_mul_inv_conjTranspose, New.RealPlace.J₁_mul_frameLeftInverse_conjTranspose, New.RealPlace.exists_eq_one_sub_J₁_mul, New.RealPlace.eq_mul_of_J₁_mul_eq_neg, New.RealPlace.frameLeftInverse, New.RealPlace.frameLeftInverse_mul_frameCols, New.RealPlace.frameCols_J₁_gram, New.RealPlace.realFrameGram_eq, New.RealPlace.conjTranspose_realFrameGram_mulVec}

\begin{proof}
The space $V_-$ is spanned by the columns of $(1-J_1)f$, and $yV_-$ is negative definite of dimension $\varrho+1$; a vector of $yV_-$ is determined by its products with the frame $f$, since the frame pairs perfectly
with $yV_-$ (the form is $\le0$ on the span of $f$, and $-\abs{x_z}^2$ on $fx$). Let $\omega_0$ be the vectors of $yV_-$ whose products with the frame are those of the dual basis
$\gamma(e_1,\dots,e_i,z)B^{-1}$; Gram--Schmidt for the negative form applied to $\omega_0$ gives $\omega=\omega_0L$ with $L$ lower triangular, invertible, and Gram matrix $-1$; the products of the subframe with
$\omega$ form $L$, because those with $\omega_0$ form the identity.

(a) A vector of $I_\gamma$ lies in $\gamma A$, so it is orthogonal to the frame of $\gamma$, hence to $\omega$; and the products with the subframe form the invertible $L$. As $\dim yV_-\cap I_\gamma^\perp=\varrho+1-\dim I_\gamma=i+1$,
$\omega$ is a basis. (b) $L_{al}$ is the product of $y^{-1}$ applied to the $a$th subframe vector with the unit vector $y^{-1}\omega_l$ of $V_-$, so $\abs{L_{al}}\le\rho$; Hadamard's inequality on the triangular $L$ gives
$\abs{\det L}\le\prod_a\abs{L_{aa}}\le\rho^{i+1}$, and the determinant of a triangular matrix is the product of the leading block and the last entry.
(c) The products of $\omega'$ and of $\omega$ with the frame coincide by construction, so $\omega'-\omega$ is orthogonal to the frame; a vector orthogonal to the frame has vanishing coordinates at the $e^*_a$
and at $z$ and its form is that of its part in $X_0$, up to the isotropic coordinates, which pair to zero.
(d) If $j\le\varrho$ the flags of $f$ and $\gamma f$ share a vector $fx=\gamma f x'$ with $x'_z=1$ and $\abs{x_z}=1$; it is a combination of the image of the subframe, and $\omega'_z$ is a multiple of it, hence lies in the span of
$f$, where it is orthogonal to the difference $\omega'_z-\omega_z$ (which is orthogonal to the frame). Therefore
\[
  -1=\langle\omega_z,\omega_z\rangle=\langle\omega'_z,\omega'_z\rangle+\abs{v_z}^2=-\abs{L_{zz}}^2+\abs{v_z}^2.
\]
At the top level $i=\varrho$ take $u$ unipotent with $\norm{uy}\le\theta$; as $\omega_z$ is orthogonal to $A$, its product with $z$ is that with $u^{-1}z$, so $\abs{L_{zz}}\le\norm{uy}\le\theta$, and $1+\abs{v_z}^2\ge1$.
(e) If $j=\varrho+1$ the subframe is the whole frame and $B=Z(\gamma)$. Otherwise $i=j$, and the shared vector at the index of $z$, corrected by the shared vectors at the indices from $i$ to $\varrho-1$, is a vector
$fx=\gamma fx'$ with $x'$ supported on the subframe, $x'_z=1$ and $\abs{x_z}=1$; its products with the subframe are $(0,\dots,0,-x_z)$, because the $e_a$ are isotropic and orthogonal to every frame vector, and $z$ has norm $-1$
for $J_1$. By Cramer's rule, replacing the last column of $B$ by $Bx'$ leaves the determinant unchanged, since $x'_z=1$; expanding along this column, $\abs{\det B}$ is the modulus of the leading
minor of order $i$.
\end{proof}

\begin{proposition}[The weight at one real place]\label{prop:volume-ratio}
Let a norm-one pair occur for $\gamma_0$ from $j$, $i=\min(\varrho,j)$, $Z$ the frame products of $\gamma_0$ with $\delta=\det$ of its block on the subframe $e_1,\dots,e_i,z$ nonzero, and let $y$ have length at most $\theta$
and frame vectors of norm at most $\rho$, $k\ge7$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\nu_\gamma(y)$ is the modulus of the determinant of the products of a negative basis of $yV_-\cap I_\gamma^\perp$ with $\gamma e_1,\dots,\gamma e_i,\gamma z$, divided by that with $e_1,\dots,e_i,z$; and
$\nu_\gamma(y)\ge2^{-i-1}\abs\delta\det(1+vv^*)/\abs{\det L}^2$ for a triangular basis $(\omega,L)$, with $v$ the parts in $X_0$ of the differences of two bases, which move affinely when $y$ is moved by a
unipotent element fixing the frame.
\item There is a measurable $\phi$ on $X_0^i$ with $\int\phi\le(2\rho^2)^{(i+1)i}(2^{i+1}\theta^{2(j-i)})^k/\abs\delta^{k+i}$ and $\nu_\gamma^{-(k+i)}\le\phi(A)$ whenever $\gamma$ has the same $Z$ and norm-one pairs from $j$, and
its subframe differs in $X_0$ from that of $\gamma_0$ by ${}^t\bar A$ times the first $i$ rows of the block.
\end{enumerate}
\end{proposition}
\lean{New.RealPlace.IsNegativeBasis.volumeRatio_eq, New.RealPlace.IsTriangularBasis.norm_det_mul_le_volumeRatio, New.RealPlace.differenceX₀_eq_add, New.RealPlace.exists_majorant_volumeRatio_inv_pow, New.RealPlace.IsNegativeBasis, New.RealPlace.IsTriangularBasis, New.RealPlace.exists_isTriangularBasis, New.RealPlace.differenceX₀, New.RealPlace.subframeCols, New.RealPlace.subframeBlock, New.RealPlace.volumeRatio_eq_norm_det, New.RealPlace.norm_det_subframeBlock, New.RealPlace.exists_common_vector_of_normOnePairOccursFrom, New.RealPlace.frameX₀Part, New.RealPlace.frameX₀Part_unipotentOf_inv_mul, New.RealPlace.imageBasis, New.RealPlace.dualProducts}

\begin{proof}
(a) Let $N$ be the matrix of the projection of $\gamma f$ to $yV_-$ in the basis given by the projection of $f$; then $\nu_\gamma(y)=\abs{\det N}$. Let $\omega$ be a negative basis of $yV_-\cap I_\gamma^\perp$ and $P$ the matrix of
the products of the frame with $\omega$; then $P(B_\omega)^{-1}$, with $B_\omega$ the rows of the subframe, holds the products with the basis dual to the subframe. For an index $b$ outside the subframe the
flags of $f$ and $\gamma f$ share a vector at $b$ with leading coefficients $\zeta$ and $1$, $\abs\zeta=1$, and the part of $N$ at these indices is unitriangular up to these factors; two triangular changes of basis
reduce $\abs{\det N}$ to the determinant of the products of $\omega$ with $\gamma e_1,\dots,\gamma e_i,\gamma z$ divided by that with $e_1,\dots,e_i,z$. For the lower bound take a triangular basis
(\cref{lem:triangular-basis}) and $K=\omega^*J_1\omega'$. The products of $\omega$ with the image of the subframe are $KL^{-1}B$ and those with the subframe are $L^*$, so
\[
  \nu_\gamma(y)=\abs{\det K}\,\abs\delta/\abs{\det L}^2.
\]
Expanding the form on $\omega'-\omega$, whose Gram matrix is $v^*v$ (\cref{lem:triangular-basis}(c)), gives $v^*v=\omega'^*J_1\omega'-1-K-K^*\le-1-K-K^*$, as the form is $\le0$ on the span of $\gamma f$. Thus the hermitian part of
$-K$ is at least $\frac12(1+v^*v)$, and the Ostrowski--Taussky inequality \cite{OstrowskiTaussky1951} gives $\abs{\det K}\ge\det(\frac12(1+v^*v))=2^{-i-1}\det(1+vv^*)$. If the part in $X_0$ of the image of the subframe
moves by ${}^t\bar A$ times the first $i$ rows of $B$, then $\omega'$ moves accordingly and $v$ moves by ${}^t\bar A$ times the first $i$ rows of $L$; the last column of $v$ does not move, since $L$ is lower
triangular. Left multiplication by a unipotent $u=u(a,b)$ fixing the frame adds ${}^t\bar a$ times the isotropic rows of $Z$ to the part in $X_0$ of $\gamma f$, which is a move of this kind.

(b) Fix a triangular basis at $y$ for $Z$ and write $v_0$ for the differences at $\gamma_0$, $L_1$ for the leading block of $L$, $c$ for the conjugate transpose of the first $i$ columns of $v_0$,
$G=1+v_{0,z}v_{0,z}^*$ and $C=(2^{i+1}\abs{\det L}^2/\abs\delta)^{k+i}$. Put
\[
  \phi(A)=C\,\bigl\lvert\det\bigl(G+(L_1^*A+c)^*(L_1^*A+c)\bigr)\bigr\rvert^{-(k+i)}.
\]
At a translate by $A$ the matrix $1+vv^*$ is $G+(L_1^*A+c)^*(L_1^*A+c)$, because the last column of $v$ is that of $v_0$ and the others are $v_0$'s plus ${}^t\bar A$ times the first $i$ rows of $L$; so (a)
gives $\nu_\gamma^{-(k+i)}\le\phi(A)$. Hua's bound \cite{Hua1963} for the integral of a negative power of $\abs{\det(G+Y^*Y)}$ over the rows of $Y=SA+c$, $S$ invertible and at least seven columns, gives
\[
  \int\phi\le C\,\abs{\det L_1}^{-2k}(\det G)^{-k}=\frac{(2^{i+1}\abs{\det L}^2)^i\,\bigl(2^{i+1}\abs{L_{zz}}^2/\det G\bigr)^k}{\abs\delta^{k+i}},
\]
with $\abs{\det L}=\abs{\det L_1}\abs{L_{zz}}$. Finally $\abs{\det L}\le\rho^{i+1}$ and $\abs{L_{zz}}^2/\det G\le\theta^{2(j-i)}$ (\cref{lem:triangular-basis}(b), (d)), since $\det G=1+\abs{v_{0,z}}^2$.
\end{proof}

\begin{lemma}[The lattice of columns]\label{lem:column-lattice}
For a class $c$ and a finite set $\iota$, the image of the $\iota$-tuples of vectors of $\Lambda\cap X_0$ under the conjugated embeddings is a discrete subgroup spanning $\prod_v(\C^\kappa)^\iota$ over $\R$; it has a
measurable fundamental domain of finite measure at least $1$.
\end{lemma}
\lean{New.Filling.mem_columnLattice, New.Filling.conjColumnsAtInfinity_apply, New.Filling.conjColumnsAtInfinity_injective, New.Filling.denseRange_conjColumnsAtInfinity, New.Filling.isIntegral_conjTranspose_mul, New.Filling.span_columnLattice, New.Filling.exists_int_eq_sum_re}

\begin{proof}
Hermitian products of vectors of $\Lambda\cap X_0$ are algebraic integers, as the basis of $X_0$ is orthonormal for the integral Gram matrix of the lattice. A nonzero vector has squared length an algebraic integer
whose conjugates are not all less than $1$, so the image is discrete. Every tuple of vectors of $X_0$ has a nonzero integer multiple in $\Lambda\cap X_0$ (clear the finitely many denominators), and $E$ is dense in
$\prod_v\C$, so the span is dense and closed, hence everything. The Euclidean product of two lattice points is $\sum_v\re\Phi_v(x)$ for the hermitian product $x$ of the two tuples, an algebraic integer. Let
$\iota\in E$ with $\iota^2=-1$ and let $t_v$ be the image of $x$ under the embedding at $v$ that sends $\iota$ to $\sqrt{-1}$; then $\re t_v=\re\Phi_v(x)$, and $t=\sum_vt_v$ is an algebraic integer equal to $(p-q\sqrt{-1})/2$, for the
traces $p$ of $x$ and $q$ of $\iota x$. Its squared modulus $(p^2+q^2)/4$ is an algebraic integer and rational, hence an integer, so $p$ and $q$ are even and $\sum_v\re\Phi_v(x)=p/2$ is an integer. The lattice therefore
has an integral Gram matrix in a basis, and its covolume is the square root of a positive integer.
\end{proof}

\begin{lemma}[Cauchy--Schwarz and integration in stages]\label{lem:schur-cs}
For classes $c$, $c'$ and a rational $\gamma$ write $I(c,c',\gamma,i)$ for the integral of the boxed cutoff of $c$ times the squared norm of the cut Bessel function times the Schur weight for $(c',\gamma)$ with
exponent $i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The square of the amplitude majorant of $\gamma$ for the cut Bessel functions is at most $I(c,c',\gamma,i)\,I(c',c,\gamma^{-1},i)$.
\item $\int\beta_c\norm{W^\flat}^2\le\nu\,\#I$, with $\#I$ the number of Bessel coordinates.
\item Let $F$ be measurable and invariant under $U^0_c(M)$, let $s$ be measurable with values in the fixer of the frame, and $B$ of finite positive measure. If $\int_BF(us(x)y)\,dx\le\abs BC$ for all $u$ in the fixer
and all boxed $y$, then $\int F\cdot\text{(boxed cutoff of $c$)}\cdot\norm{W^\flat}^2\le C\nu\,\#I$.
\end{enumerate}
\end{lemma}
\lean{New.Filling.inCut_of_besselKernel_ne_zero, New.Filling.lintegral_cutoff_mul_eq_mul_right, New.Filling.lintegral_cutoff_mul_le_of_average, New.Filling.enorm_besselSystem_cut_mul}

\begin{proof}
(a) Where the integrand of the majorant,
\[
  \beta_c(y)\,\beta_{c'}(\gamma^{-1}y)\,\norm{W^\flat(y)}\,\norm{W^\flat(\gamma^{-1}y)},
\]
is nonzero, every local factor is nonzero, each vanishes outside the cut, and by the definition of
the reduced points $y$ and $\gamma^{-1}y$ are boxed, so the cutoffs equal the boxed cutoffs. Write the integrand as the geometric mean of $\beta_c(y)\norm{W^\flat(y)}^2\nu(y)^{-(k+i)}\beta_{c'}(\gamma^{-1}y)$ and
$\beta_{c'}(\gamma^{-1}y)\norm{W^\flat(\gamma^{-1}y)}^2\nu(y)^{k+i}\beta_c(y)$; since $\nu_{\gamma^{-1}}(\gamma^{-1}y)=\nu_\gamma(y)^{-1}$ (exchanging the frames inverts the ratio), the substitution $y\mapsto\gamma y$ turns the integral of the
second into $I(c',c,\gamma^{-1},i)$, and Cauchy--Schwarz gives (a).
(b) The norm of $W^\flat$ is invariant under $U_\infty$, which acts on $W^\flat$ by a unitary character. Integrate over the orbits of $U_\infty$: the integral of $\beta_c$ over an orbit is $\nu$
(\cref{prop:blocks}(a)), and $\int_{U\backslash G}\norm{W^\flat}^2\le\#I$ (\cref{thm:bessel-schur}).
(c) Unfold along the fixer $G^0$ of the frame at the infinite places: the integral is an integral over orbits $G^0a$ with a measure of total mass one on each orbit. On an orbit inside the boxed points the
Bessel norms and all factors of the boxed cutoff are constant except the cutoff $p$ for $U^0_c(M)$; for a $\Gamma$-invariant $F$ and a cutoff $p$ of a countable group $\Gamma$ acting on a unimodular group,
$\int Fp$ does not change when $F$ is translated on the right (insert the sum of the translates of $p$ and substitute in each term). Averaging over the translations $s(x)$, $x\in B$, bounds the $p$-weighted
integral of $F$ over the orbit by $C$ times that of $p$; integrating over the orbits and using (b) gives the bound.
\end{proof}

For a term $\gamma$ of cell rank $j$ over $(c,s,c')$, $i=\min(\varrho,j)$, a term $p$ of its orbit is a \emph{lattice translate} of $p_0$ with parameter $l$, a matrix with columns in $\Lambda\cap X_0$, if modulo the isotropic space
the frame of $p$ is that of $p_0$ moved in $X_0$ by $M\,l$ times the first $i$ isotropic rows of $Z(\gamma)$. The \emph{Eichler shift} with parameter $x\in\prod_v(\C^\kappa)^i$ is the unipotent element that acts on $X_0$
by the product of the Eichler maps along $e_1,\dots,e_i$ with the parameters $\overline{M/\mathrm{sc}_v(e_l)}\,x_l$, $\mathrm{sc}_v$ the scales of the normalised basis. The \emph{isotropic row index}
$\mathrm{iri}(\gamma)$ is the index, in the lattice spanned by the products of $\Lambda\cap A$ with the frame of $h_c^{-1}\gamma h_{c'}$, of the sublattice coming from the $e_a$ with $a<j$.
\lean{New.Filling.IsLatticeTranslate, New.Filling.eichlerShift, New.Filling.shiftScaling, New.Filling.kernelBound, New.Filling.initialIsotropicIndex, New.Filling.isotropicRowsIndex, New.Filling.measurable_eichlerShift, New.Filling.eichlerShift_mem, New.Filling.IsLatticeTranslate.frameX₀Part_eq, New.Filling.frameMiddle_translateByClassReps_sub, New.Filling.HasCellRank.det_subframeBlock_ne_zero, New.Filling.HasCellRank.norm_det_subframeBlock, New.Filling.HasCellRank.of_mem_doubleCoset, New.Filling.frameProducts_eq_of_mem_doubleCoset, New.Filling.termsOver.of_mem_doubleCoset, New.Filling.col_frameMiddle_sub_mem, New.Filling.col_conjTranspose_mul_mem, New.Filling.realFrameGram_ratToInf_congr, New.Filling.realFrameGram_inv_mul_ratToInf, New.Filling.norm_det_submatrix_realFrameGram, New.Filling.norm_det_shiftScaling, New.Filling.kernelBound_le, New.Filling.kernelBound_nonneg}

\begin{lemma}[The orbit as lattice translates]\label{lem:orbit-translates}
Let $\gamma$ be a term of cell rank $j\ge1$ over $(c,s,c')$ and $i=\min(\varrho,j)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The terms of the orbit $U^0_c\gamma U^0_{c'}$ lie over $(c,s,c')$, have the cell rank $j$ and the matrix of products $Z(\gamma)$, and the middle parts of their frames differ from that of $\gamma$, row by row, by
$M$ times $\hat\OO$-combinations of the conjugates of the isotropic rows of the products of the frame of $h_c^{-1}\gamma h_{c'}$.
\item The orbit is the union of at most $\mathrm{iri}(\gamma)^k$ sets each consisting of lattice translates of one of its points.
\item At a place $v$ the local kernel of \cref{prop:volume-ratio}(b), in the parameters of the Eichler shift, has integral at most
\[
  \mathrm{kb}_v=\Bigl(\frac{(2\rho^2)^{i+1}N^j}{\abs{D_j}_v}\Bigr)^i\Bigl(\frac{(b^{13}/M^2)^iN^{(j-\varrho)_+}}{\abs{D_j}_v}\Bigr)^k,\qquad\rho=b^{37n},
\]
and $\prod_v\mathrm{kb}_v\le\tau\,(b^{13}/M^2)^{ikf}\mu_j^{-k/2}$, with $\mu_j=\mathrm{Nm}(D_j)$ divided by $N^{2f}$ at the top cell rank.
\end{enumerate}
\end{lemma}
\lean{New.Filling.HasCellRank.exists_isLatticeTranslate, New.Filling.tsum_orbit_le_of_isLatticeTranslate, New.Filling.HasCellRank.exists_majorant_lintegral_le_kernelBound, New.Filling.frameX₀Part_eichlerShift_inv_mul, New.Filling.prod_kernelBound_le, New.RealPlace.frameX₀Part_unipotentOf_inv_mul}

\begin{proof}
(a) Write $\delta=u\gamma x$ with $u\in U^0_c$, $x\in U^0_{c'}$. Moves fix the frame and keep the products, the cell rank, and the block (a move of $c$ is a term over $(c,1,c)$). The new frame is $u'=h_c^{-1}uh_c$ times the
old one in the lattice basis, and $M^{-1}(u'-1)$ is integral; off its last block of columns a row of $u'$ agrees with the identity, and the products of $e_a$ with the frame of $h_c^{-1}\gamma h_{c'}$ are the coordinates
of that frame along $e^*_a$. (b) The middle parts of two frames of the orbit differ by $k$ rows, which in a basis of $\Lambda\cap X_0$ lie in $M$ times the lattice spanned by all isotropic rows; colour each term by the
classes of these rows modulo $M$ times the sublattice of the rows $a<j$, at most $\mathrm{iri}^k$ colours. Two terms of one colour differ by $M$ times that sublattice; the rows of the leading block are independent, so the
adelic coefficients come from a rational $l$ with columns in $\Lambda\cap X_0$, and the terms are lattice translates. (c) With $\delta_u$ the leading minor in the unit frame, $\abs{\delta_u}=\abs{\kappa_v}^{2w}\abs{D_j}_v/N^j$
for $w=\sum_{a<j}(\varrho-a)$, and the shift scaling has $\abs{\det}=(M\sqrt N)^i/\abs{\kappa_v}^w$ (\cref{ss:filling-data}). Dividing the bound of \cref{prop:volume-ratio}(b) by the Jacobian $\abs{\det}^{2k}$ of the passage to the shift
parameters, the power of $\abs{\kappa_v}$ cancels in the $k$th power and may be dropped in the $i$th power ($\abs{\kappa_v}\ge1$); with $\theta=b^{6n+2}$ one has $2^{i+1}\theta^{2(j-i)}\le b^{13i}$ (as $i\ge1$, and $i=\varrho$ is
large when $j>i$). For the product, $\prod_v\abs{D_j}_v=\mathrm{Nm}(D_j)^{1/2}=N^{f(j-\varrho)_+}\mu_j^{1/2}$, and $D_j$ is a nonzero algebraic integer, so $\prod_v\abs{D_j}_v^{-i}\le1$; the remaining factor
$\bigl((2\rho^2)^{i+1}N^j\bigr)^{if}$ is at most $\tau$ because $N\le b^{60n}$.
\end{proof}

\begin{theorem}[Schur's test for one orbit]\label{thm:schur-orbit}
Let $\gamma$ be a term of cell rank $j\ge1$ over $(c,s,c')$, $i=\min(\varrho,j)$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Cauchy--Schwarz.) The square of the amplitude majorant of $\gamma$ (with the cut Bessel functions) is at most the product of the Schur integrals for $(c,c',\gamma)$ and $(c',c,\gamma^{-1})$.
\item (Orbit.) The frames of the orbit $U^0_c\gamma U^0_{c'}$ lie in at most $\mathrm{iri}^k$ cosets of a lattice, $\mathrm{iri}$ the isotropic row index of the term; summing the Schur weights over a lattice
translate and integrating in stages,
\[
  \sum_{\text{orbit}}\text{Schur integral}\le\nu\,\#I\cdot\tau^2(b^{13}/M^2)^{ikf}\bigl(\mathrm{iri}/\sqrt{\mu_j}\bigr)^k,\qquad\tau=b^{kf/4},
\]
with $\mu_j$ the normalised norm of the leading minor of order $j$.
\item Hence the square of the sum over the orbit of the absolute amplitudes is at most $(\nu\,\#I\,\tau^2(b^{13}/M^2)^{ikf})^2(N^f/\mathsf g^\sharp)^k$, with $\#I$ the number of Bessel coordinates and $\mathsf g^\sharp$ the
minor gauge ($N^f\mu_j$ divided by the two isotropic row indices).
\end{enumerate}
\end{theorem}
\lean{New.Filling.amplitudeMajorant_sq_le, New.Filling.lintegral_boxCutoff_le_of_average, New.Filling.tsum_orbit_le_of_isLatticeTranslate, New.Filling.exists_tsum_schurWeight_le, New.Filling.tsum_schurIntegral_le, New.Filling.sq_tsum_amplitudeMajorant_doubleCoset_le, New.Filling.tsum_amplitudeMajorant_orbit_le, New.Filling.HasCellRank.exists_majorant_lintegral_le_kernelBound, New.Filling.frameX₀Part_eichlerShift_inv_mul, New.Filling.eichlerShift, New.Filling.shiftScaling, New.Filling.kernelBound, New.Filling.IsLatticeTranslate, New.Filling.HasCellRank.exists_isLatticeTranslate, New.Filling.tsum_schurWeight_fibre_le, New.Filling.prod_kernelBound_le, New.Filling.tsum_schurWeight_ratToInf_mul, New.Filling.columnLattice, New.Filling.exists_isAddFundamentalDomain_columnLattice, New.Filling.integralColumns, New.Filling.conjColumnsAtInfinity, New.Filling.initialIsotropicIndex, New.Filling.lintegral_eq_lintegral_orbit, New.Filling.lintegral_classCutoff_mul_sq_le, New.Filling.div_tailScale_pow_mul_identitySecondMoment_le_cellRankSecondMoment, New.Filling.b_pow_div_M_sq_le}

\begin{proof}
(a) is \cref{lem:schur-cs}(a) with $i=\min(\varrho,j)$.

(b) Let $F$ be the sum of the Schur weights (exponent $i$) over the orbit. It is invariant under $U^0_c$, which permutes the orbit and fixes the frame, and the sum of the Schur integrals over the orbit is
$\int F\cdot(\text{boxed cutoff of }c)\cdot\norm{W^\flat}^2$. Fix $u$ in the fixer of the frame and a boxed $y$, and let $s(x)$ be the Eichler shift with parameter $x$. By \cref{lem:orbit-translates}(b) the
orbit is the union of at most $\mathrm{iri}^k$ sets $B$ of lattice translates of a point $p_0\in B$. \emph{Fibres.} Terms of $B$ with the same parameter $l$ have frames that differ only in the isotropic space, so the
points $p^{-1}y$ differ by elements of the space $V$ of $n$-tuples of isotropic vectors seen from $y$, of real dimension $2n\varrho f$; by packing (\cref{prop:packing}(b), with $R=1$ at boxed points) their weights add up
to at most $(b^{6n^2})^{\dim V}\le\tau$ times a common bound for $\prod_v\nu^{-(k+i)}$. \emph{From cosets to the lattice.} Let $\phi=\prod_v\phi_v$ be the product of the local kernels of
\cref{lem:orbit-translates}(c) for the base point $u^{-1}p_0$. By the formula for the parts in $X_0$ of the frames after an Eichler shift (\cref{prop:volume-ratio}(a)), at the point $us(x)y$ a term with parameter $l$ is a
translate of $u^{-1}p_0$ by the rescaled point $x+l$, so its ratio of volumes is bounded by $\phi(x+l)$; hence the sum of the weights over $B$ at $us(x)y$ is at most $\tau\sum_{q\in x+(\Lambda\cap X_0)^i}\phi(q)$.
\emph{From the lattice to an integral.} The mean of $x\mapsto\sum_q\phi(x+q)$ over a fundamental domain $D$ of the lattice of columns is $\int\phi/\abs D\le\prod_v\mathrm{kb}_v$, as $\abs D\ge1$ (\cref{lem:column-lattice}).
Hence the mean of $F(us(x)y)$ over $x\in D$ is at most $C=\mathrm{iri}^k\tau\prod_v\mathrm{kb}_v$, and \cref{lem:schur-cs}(c) gives the bound $C\nu\,\#I$; insert \cref{lem:orbit-translates}(c).

(c) By (a) the square of the sum over the orbit of the majorants is at most the product of the two sums of Schur integrals over the orbits of $\gamma$ and $\gamma^{-1}$; inversion maps the first orbit onto the
second, which has the same cell rank and the same $\mu_j$ (the products of $\gamma^{-1}$ are the conjugate transpose), and its isotropic row index is the other index of $\gamma$. Multiplying the two bounds of (b),
$\mathrm{iri}(\gamma)\mathrm{iri}(\gamma^{-1})/\mu_j=N^f/\mathsf g^\sharp$.
\end{proof}

\subsection{The size of a block}\label{ss:block-size}
For a term $\gamma$ of cell rank $j$ over $(c,s,c')$ put $i=\min(\varrho,j)$ and $k_\gamma=h_c^{-1}\gamma h_{c'}$. Let $\mu_j(\gamma)=\mathrm{Nm}(D_j)$, divided by $N^{2f}$ if $j=\varrho+1$; let the \emph{subframe minor} $\delta_*(\gamma)$ be the
determinant of the products of the subframe $e_1,\dots,e_j,z$ (the whole frame if $j\ge\varrho$) with its image under $\gamma$; let $\mathrm{iri}(k_\gamma)$ be the isotropic row index (\cref{ss:schur-orbit}) and
$t(k_\gamma)$, the \emph{torsion index}, the index of $\Lambda\cap A+k_\gamma(\Lambda\cap A)$ in $\Lambda\cap(A+k_\gamma A)$. The gauges of $\gamma$ are
\[
  \mathsf g^\sharp=\frac{\mathrm{Nm}(\delta_*)}{\mathrm{iri}(k_\gamma)\,\mathrm{iri}(k_\gamma^{-1})\,N^f},\qquad\mathsf g^{\max}=\max(\mathsf g^\sharp,\mathfrak g_{\rm Nm}),\qquad\mathsf g^*=M^{2if}\,\mathsf g^{\max},
\]
the minor gauge, the maximal gauge and the \emph{level gauge}. The \emph{cell second moment} $\mathcal D_j$ is $\mathcal D_{\rm main}$ at the top cell rank and $\tau^{-16}\mathcal D_{\rm id}$ below; the \emph{orbit bound} at gauge $x$ is
$\mathrm{ob}_j(x)=\tau^2(\mathcal D_j/(n_p(M^{2if}x)^k))^{1/2}$, and the \emph{size} of the orbit of $\gamma$ is $\mathrm{size}(\gamma)=\mathrm{ob}_j(\mathsf g^{\max})=\tau^2(\mathcal D_j/(n_p\mathsf g^{*k}))^{1/2}$, in units of $\nu$. A
\emph{near representative} of a set $T$ over $(c,s,c')$ is a near term of $T$ over the block that has a cell rank, is the chosen element of its orbit $U^0_c\gamma U^0_{c'}$, and lies over an agreeing $s$.
\lean{New.Filling.cellRankSecondMoment, New.Filling.orbitBound, New.Filling.termSize, New.Filling.levelGauge, New.Filling.minorGauge, New.Filling.maxGauge, New.Filling.minorNorm, New.Filling.isotropicRowsIndex, New.Filling.torsionIndex, New.Filling.latticeDisc, New.Filling.IsNearRepresentative, New.Filling.IsNearTermAt, New.Filling.IsNearRepresentativeAtCellRank, New.Filling.nearRepresentativesOver, New.Filling.cellRank, New.Filling.discriminantBound, New.Filling.secondMoment, New.Filling.linkSecondMoment, New.Filling.pairingBoundConst}

\begin{lemma}[Cell rank, minors and the subframe]\label{lem:padded}
Let $\gamma$ have cell rank $j$ and let $P_j$ be the matrix made of the first $j$ rows of $Z=Z(\gamma)$ and of rows of the identity below them.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\gamma$ has no other cell rank, $\gamma^{-1}$ has the cell rank $j$, and $\mu_j(\gamma^{-1})=\mu_j(\gamma)$.
\item $\det P_j=D_j\ne0$, and for $b\ge j$ the combination of $\gamma f$ with the coefficients of column $b$ of $P_j^{-1}$ lies in the span of $f$.
\item $\mathrm{Nm}(\delta_*)=N^{2f}\mu_j$; in particular $\delta_*\ne0$.
\item The subframe is a basis of $A^+/I_\gamma$, and its image under $\gamma$ a basis of $\gamma A^+/I_\gamma$.
\item $\mathsf g^\sharp=N^f\mu_j/(\mathrm{iri}(k_\gamma)\mathrm{iri}(k_\gamma^{-1}))$ and $\mathsf g^{\max}=\max(N^f\mu_j,\mathfrak g_{\rm Nm})/(\mathrm{iri}(k_\gamma)\mathrm{iri}(k_\gamma^{-1}))$; at the top cell rank both indices are $1$. The gauges are positive.
\end{enumerate}
\end{lemma}
\lean{New.Filling.HasCellRank.inv, New.Filling.minorNorm_inv, New.Filling.HasCellRank.paddedLeading_mul_inv, New.Filling.HasCellRank.abs_norm_det_updateRow_paddedLeading, New.det_updateRow_of_mulVec_eq_single, New.Filling.isotropicRowsIndex_top, New.Filling.isotropicRows_conjTranspose_mul_eq, New.Filling.HasCellRank.cellRank_eq, New.Filling.HasCellRank.hasCellRank_cellRank, New.Filling.HasCellRank.frameProducts_mulVec_eq_zero_of_shared, New.Filling.HasCellRank.eq_zero_of_frameProducts_mulVec_eq_zero, New.Filling.HasCellRank.eq_zero_of_mem_commonIsotropic, New.Filling.HasCellRank.exists_mem_commonIsotropic, New.Filling.frameImage_one_mulVec_mem_commonIsotropic_iff, New.linearIndependent_mkQ_col_and_colSpan_sup_eq, New.mulVec_eq_submatrix_mulVec_of_eq_zero_off, New.Filling.isIntMatrix_conjTranspose_mul_of_classCoordX₀, New.Filling.one_le_latticeDisc, New.Filling.card_eq_finrank_colSpan, New.Filling.classCoord_eq_fromBlocks, New.Filling.classCoord_gram, New.Filling.classCoord_mul_framePair, New.Filling.classCoord_mul_isotropicFramePair, New.Filling.framePair_translateByClassReps_mul_classCoord, New.Filling.gram_classCoordX₀, New.Filling.isIntMatrix_framePair}

\begin{proof}
(a) Let $j<j'$ both be cell ranks. Then $j'\le\varrho$, since the top rank is decided by $\mathfrak g\ne0$. The shared vector at the index $j'-1\ge j$ is $fx=\gamma fy$ with $y$ supported on the first $j'$ indices and
$y_{j'-1}=1$; its products with $e_a$, $a<j'$, vanish because $A$ is totally isotropic and orthogonal to $z$, so the leading block of order $j'$ of $Z$ kills the nonzero vector $y$, against $D_{j'}\ne0$. The
products of $\gamma^{-1}$ form $Z(\gamma)^*$, so its leading minors are the conjugates, $\mathfrak g$ is unchanged, and a shared vector $fx=\gamma fy$ gives $\gamma^{-1}fx'=fy'$ after exchanging the roles of the two frames.
(b) Expanding along the rows of the identity leaves the leading minor. For $b\ge j$, combining the shared vectors at the indices $j,\dots,\varrho$ (each with coefficient $1$ at its top index) gives $y$ with
$y_l=\delta_{lb}$ for $l\ge j$ and $\gamma fy$ in the span of $f$; as in (a) the first $j$ entries of $Zy$ vanish, so $P_jy$ is the $b$th unit vector.
(c) At the top rank $\delta_*=D_{\varrho+1}$. Below it, $\delta_*$ is the determinant of $P_j$ with its last row replaced by the last row of $Z$. The last column $y$ of $P_j^{-1}$ gives a shared vector
$\gamma z+\dots=\zeta z+\dots$ with $\zeta\bar\zeta=1$, and the last row of $Z$ sends $y$ to $h(z,\zeta z)=-N\zeta$; replacing a row of a matrix whose inverse has $y$ as that column multiplies the determinant by the new row
applied to $y$. Hence $\delta_*=-N\zeta D_j$ and $\mathrm{Nm}(\delta_*)=N^{2f}\mathrm{Nm}(D_j)$.
(d) Let $\gamma fx'\in I_\gamma$ with $x'$ supported on the subframe. It lies in $\gamma A$, and the columns of $\gamma f$ are independent, so $x'_z=0$; it lies in $A$, so its products with $e_a$, $a<j$, which are the
entries $(Zx')_a$, vanish; as $D_j\ne0$, $x'=0$. Coefficients outside the subframe are absorbed by $I_\gamma$: if $\mathfrak g=0$, $A=A_{\le j}+I_\gamma$ and $\gamma A=\gamma A_{\le j}+I_\gamma$ (\cref{prop:links}(c)), and if
$\mathfrak g\ne0$ there are none. The statement for $A^+$ follows by applying this to $\gamma^{-1}$, which carries $I_{\gamma^{-1}}$ to $I_\gamma$.
(e) is (c) and the definitions; at the top rank all isotropic vectors are counted, and $\mathfrak g\ne0$ there. The indices are finite, hence positive (\cref{thm:link-lattice} below), and $\mu_j>0$ by (b).
\end{proof}

\begin{lemma}[Orbit bounds]\label{lem:orbit-bound}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\abs{\mathfrak g(\gamma)}_v\le\abs{D_{\varrho+1}}_v^2$, and for a near term $\mathfrak g_{\rm Nm}\le b^{270n^2f}$ and $\mathsf g^*\le b^{n^3f}$.
\item $\mathcal D_j\le\mathcal D_{\rm main}$, $n_p\le\mathcal D_{\rm main}$, and $\mathcal D_j\ge\tau^{8-32i}\mathcal D_{\rm id}$ for $j\ge1$.
\item If $\gamma$ is near and $\mathfrak g_{\rm Nm}\ge1$, then $\mathrm{ob}_{\varrho+1}(\mathfrak g_{\rm Nm})\ge b^{-k^3f}$, and the product over the infinite places of the local bounds of \cref{thm:open-cell}(b) at $\gamma$ is at
most $(\nu\,\mathrm{ob}_{\varrho+1}(\mathfrak g_{\rm Nm})/2)^2$.
\item If $\gamma$ has cell rank $j\ge1$, lies over $(c,s,c')$ and $\mathfrak g_{\rm Nm}\le N^f\mu_j$, then the absolute amplitudes of its orbit add up to at most $\nu\,\mathrm{ob}_j(\mathsf g^{\max})$.
\end{enumerate}
\end{lemma}
\lean{New.Filling.norm_map_termDisc_le, New.Filling.IsNear.termDiscNorm_le, New.Filling.IsNear.levelGauge_le, New.Filling.cellRankSecondMoment_nonneg, New.Filling.orbitBound_top, New.Filling.pairCountScale_le_mainSecondMoment, New.Filling.div_tailScale_pow_mul_identitySecondMoment_le_cellRankSecondMoment, New.Filling.cellRankSecondMoment_le_mainSecondMoment, New.Filling.IsNear.inv_pow_le_orbitBound, New.Filling.pairingBoundConst, New.Filling.prod_pairingBoundSq_eq, New.Filling.prod_frameScaleSq_bounds, New.Filling.pairingBoundConst_le_mul, New.Filling.two_pow_mul_pairCountScale_mul_le, New.Filling.pairingBoundConst_le, New.Filling.prod_pairingBoundSq_le, New.Filling.b_pow_div_M_sq_le, New.Filling.tsum_amplitudeMajorant_orbit_le}

\begin{proof}
(a) $\mathfrak g=\abs{D_{\varrho+1}}^2-N^2\abs{D_\varrho}^2$ is a difference of two nonnegative numbers at each place, and it is $\ge0$ (\cref{prop:links}(b)). For a near term the entries of $Z$ are at most $b^{134n}$
(\cref{prop:links}(b)), so by Hadamard's inequality the squares of its minors are at most $b^{270n^2}$ at every place; the indices in the gauges are at least $1$, and $M^{2if}N^f\le b^{(46n+60n)f}$, with
$46n+60n+270n^2\le n^3$. (b) $\tau^{-16}\mathcal D_{\rm id}\le\mathcal D_{\rm id}\le\tau^{44}\mathcal D_{\rm id}\le\mathcal D_{\rm main}$ by admissibility, $n_p\le\mathcal D_{\rm id}$ as $\#I\ge1$, and for $i\ge1$, $\tau^{8-32i}\le\tau^{-24}\le\tau^{-16}$,
while $\mathcal D_{\rm main}\ge\mathcal D_{\rm id}$.
(c) Comparing squares, the pair count $n_p$ cancels against $n_p\le\mathcal D_{\rm main}$, and it remains that $M^{2\varrho fk}\mathfrak g_{\rm Nm}^k\le b^{(23\cdot2\varrho+270n^2)fk}\le b^{2k^3f}$, since $\varrho+1\le n\le k$. For the
local bounds: their product is a constant $C_{\rm pb}$ divided by $\mathfrak g_{\rm Nm}^{10^5n^4+k-1}\ge\mathfrak g_{\rm Nm}^k$. At a place the squared scales $s_a=\kappa_v^{2(\varrho-a)}/N$ of the frame have product between $b^{-60n^2}$ and
$b^{46n^2}$, and $\rho^{9n}/s^2\le b^{453n^2}$ for $\rho=b^{37n}$; with $(453\cdot10^5+92+184)n^6f\le10^5n^9f$ this gives
$C_{\rm pb}\le2^{kf}\tau(\#I)^2/(\deg\,c_G^f\Lambda^2)$, and with the bound for the scaled Siegel constant of admissibility (\cref{prop:filling-admissible}) and $2^{kf}n_pM^{2\varrho fk}\le\tau a_*\vol(\hat\OO)^n$, one gets
$C_{\rm pb}\le(\nu\tau^2/2)^2\mathcal D_{\rm main}/(n_pM^{2\varrho fk})$; dividing by $\mathfrak g_{\rm Nm}^k$ gives the claim.
(d) By \cref{thm:schur-orbit}(c), and as $\mathsf g^{\max}=\mathsf g^\sharp$ under the hypothesis, it suffices that $(\#I)^2(b^{13}/M^2)^{2ikf}N^{kf}\le\mathcal D_j/(n_pM^{2ikf})$. Since $b^{19}\le M$, $b^{13}/M^2\le(b^4M)^{-1}$, so the left side
is at most $(\#I)^2N^{kf}b^{-8ikf}M^{-2ikf}$. By (b), $\mathcal D_j/n_p\ge b^{2kf-8ikf}\mathcal D_{\rm id}/n_p=b^{2kf-8ikf}\#I\,N^{kf}$, as $\mathcal D_{\rm id}=\#\bar R_0n_X\#I$; and $\#I\le b^{2kf}$ by admissibility.
\end{proof}

\begin{theorem}[Size of a block]\label{thm:block-size}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The second moment of the difference between the blocks of $U$ and those for the cut functions is at most $b^{-40}\mathcal D_{\rm id}$; $\sqrt{\text{second moment}}$ is subadditive.
\item (Open cell.) For a near term with $\mathfrak g\ne0$ and a measurable weight $\omega\le1$ invariant under the fixer of the frame and zero at the points in the cut but not in the box, the integral of $\omega$
times the cut kernel has norm at most the root of the product of the local bounds of \cref{thm:open-cell}(b), plus the integral of $\omega$ times the difference of the kernels; and this is at most the
orbit bound at the top cell rank.
\item For a stable $T\subseteq\Gamma^*$, the cut block of $T$ over $(c,s,c')$ is at most $\nu$ times the sum of the sizes of the near representatives over the block (the near terms that are the chosen
element of their orbit and have a cell rank); there are none unless $s$ agrees.
\end{enumerate}
\end{theorem}
\lean{New.Filling.secondMoment_sub_cut_le, New.Filling.sqrt_secondMoment_add_le, New.Filling.secondMoment_nonneg, New.Filling.sum_norm_amplitudeSum_sub_cut_le, New.Filling.card_residueGL_mul_b_pow_le, New.Filling.enorm_integral_besselKernel_le, New.Filling.enorm_amplitudeSum_le_orbitBound_top, New.Filling.enorm_amplitudeSum_le_orbitBound, New.Filling.enorm_amplitudeSum_le_tsum_termSize, New.Filling.enorm_amplitudeSum_le_of_termDiscNorm_le, New.Filling.hasSum_amplitudeSum_fibre, New.Filling.enorm_amplitudeSum_le_tsum_fibre, New.Filling.hasCellRank_cellRank_of_mem, New.Filling.isNear_of_amplitudeMajorant_ne_zero, New.Filling.exists_isNearRepresentative_of_besselKernel_ne_zero, New.Filling.tsum_ite_representative_eq_one, New.Filling.tsum_representative_weight_eq_one, New.Filling.isIntegral_termDisc, New.Filling.eq_one_of_mul_eq_mul_of_termDisc_ne_zero, New.Filling.toReal_smul_besselKernel_eq_zero, New.Filling.amplitudeSum_eq_inter_compl_add_inter, New.Filling.IsNear.inv_pow_le_orbitBound, New.Filling.prod_pairingBoundSq_le, New.Filling.prod_pairingBoundSq_eq, New.Filling.prod_frameScaleSq_bounds, New.Filling.pairingBoundConst_le_mul, New.Filling.two_pow_mul_pairCountScale_mul_le, New.Filling.pairingBoundConst_le, New.Filling.norm_map_termDisc_le, New.Filling.IsNear.termDiscNorm_le, New.Filling.cellRankSecondMoment_nonneg, New.Filling.orbitBound_top, New.Filling.pairCountScale_le_mainSecondMoment}

\begin{proof}
(a) For fixed $c$ and $s$ the norms of the differences of the blocks, summed over $c'$, are at most $\eta=\nu b^{-k^3f}/2$ (\cref{prop:blocks}(b)); so the sum of their squares is at most $\eta^2$. Summing over $s\in\bar G$ and over the
$n_X\le\mathcal D_{\rm id}$ classes $c$ and dividing by $\nu^2$ gives at most $\#\bar G\,b^{-2k^3f}\mathcal D_{\rm id}/4$. The group $\bar G$ is a product of $f$ general linear groups of degree $2\varrho+k+1$ over each of the two residue fields
of order at most $p_i$, so $\#\bar G\le M^{(2\varrho+k+1)^2f}\le b^{23(2\varrho+k+1)^2f}$, and $23(2\varrho+k+1)^2f+40\le2k^3f$. The square root of the second moment is a multiple of the norm in an $\ell^2$ space of blocks, hence
subadditive.

(b) The first statement is \cref{thm:open-cell}(c) for the weight $\omega$. As $\mathfrak g$ is a nonzero algebraic integer, $\mathfrak g_{\rm Nm}\ge1$; by \cref{lem:orbit-bound}(c) the root of the product of the local bounds is
at most $\nu\,\mathrm{ob}_{\varrho+1}(\mathfrak g_{\rm Nm})/2$, and the integral of $\omega$ times the difference of the kernels is at most $\nu b^{-k^3f}/2\le\nu\,\mathrm{ob}_{\varrho+1}(\mathfrak g_{\rm Nm})/2$.

(c) \emph{Terms with $\mathfrak g\ne0$ throughout.} If $p\gamma=\gamma w$ with $p\in U^0_c$, $w\in U_{c'}$ and $\mathfrak g(\gamma)\ne0$, then $w$ fixes the frame of $\gamma^{-1}$, whose matrix of products with $f$ is invertible; so $w$ fixes vectors
whose dual coordinates form the identity matrix, $w=1$ and $p=1$. Hence in each double coset $U^0_c\gamma U_{c'}$ exactly one pair $(a,b)$ carries $\gamma$ to the chosen representative $a\gamma b^{-1}$, where the representative is chosen
to be a near representative if the double coset contains one. The weight $\phi_\gamma(y)=[\gamma\text{ is the representative}]\,\omega(y)$, $\omega$ the indicator of the reduced points, then has orbit sums $1$ (the reduced
indicator is a partition of unity in boxes, \cref{prop:packing}(c)), and \cref{prop:blocks}(b) lets it replace $\beta_c(y)\beta_{c'}(\gamma^{-1}y)$. If the representative $\gamma$ is a near representative, (b) bounds its integral by $\nu\,\mathrm{ob}_{\varrho+1}(\mathfrak g_{\rm Nm})$. Otherwise the cut
kernel of $\gamma$ vanishes at every reduced point: if it did not vanish at a reduced $y$, translating $\gamma^{-1}y$ into the boxed points by some $u\in U_{c'}$ (\cref{prop:packing}(c)) and taking the chosen element of the
orbit of $\gamma u^{-1}$ would give a near representative in the double coset.

\emph{Terms of one cell rank.} Let $T$ be stable with all elements of cell rank $j$ and none of cell rank $0$ over the block. On the stable part $K$ where $\mathfrak g_{\rm Nm}>N^f\mu_j$ the cell rank is the top one,
the indices are $1$ and $\mathsf g^{\max}=\mathfrak g_{\rm Nm}$, so the previous paragraph applies with $\mathrm{ob}_{\varrho+1}(\mathfrak g_{\rm Nm})=\mathrm{ob}_j(\mathsf g^{\max})$. Off $K$, sum the absolute amplitudes orbit by orbit: an orbit
whose sum is nonzero contains a term with a nonzero majorant, which is near (otherwise the boxed cutoffs at $y$ and $\gamma^{-1}y$ are never both nonzero and the Schur integrals vanish), and its chosen element is a near
representative, whose orbit contributes at most $\nu\,\mathrm{ob}_j(\mathsf g^{\max})$ by \cref{lem:orbit-bound}(d). The blocks vanish unless $s$ agrees (\cref{prop:blocks}(c)).

\emph{Sorting by the cell rank.} Every element of $\Gamma^*$ has a cell rank (\cref{lem:common-vectors}(c) for $\mathfrak g=0$; the top rank for $\mathfrak g\ne0$), the parts of $T$ of one cell rank are stable (\cref{prop:links}(a)), and
none has cell rank $0$, since a norm-one pair from $0$ would put $\gamma$ off $\Gamma^*$. The norm of the block is at most the sum of the norms of the blocks of these parts.
\end{proof}

\subsection{The lattice of a link and the gain}\label{ss:gain}
For a term $\gamma$ over $(c,s,c')$ let $\Lambda$ be the lattice of $c$. The vectors of $\Lambda$ orthogonal to $A$ and $\gamma A$ give a lattice $L^1_\gamma$ in the link; those whose $A$-part is divisible by $M$ give
$L^+_\gamma$; and the \emph{lattice of the term} $L_\gamma\subseteq\Lambda\cap X_0$ consists of the $v$ for which some vector of $v+M(\Lambda\cap A)$ is orthogonal to $\gamma f$. For two terms, their \emph{common link} is the
subspace of $X_0$ sent by both links to one vector of $X_0$, and their \emph{common lattice} $L_{12}$ is the part of $L_\gamma\cap L_{\gamma'}$ in it; its corank $l$ is $k$ minus its rank.
\lean{New.Filling.classLatticeX₀, New.Filling.termLattice, New.Filling.commonPart, New.Filling.pairLattice, New.Filling.pairDiscriminant, New.Filling.linkCorank, New.Filling.HasIntegralLifts, New.Filling.HasLevelLifts, New.Filling.linkMetric, New.Filling.linkDiscSq, New.Filling.linkMetric_posDef, New.Filling.LinkSplitting, New.Filling.linkVectors, New.Filling.linkVectorPairs, New.Filling.IsOrthogonalLift, New.Filling.subframeMinor, New.Filling.subframeIndices, New.Filling.paddedLeading, New.Filling.det_paddedLeading, New.Filling.isotropicRows, New.Filling.frameMiddle, New.Filling.IndexBelow, New.Filling.IndexNotBelow, New.submoduleIndex, New.colLattice, New.genIndex}

On pairs of middle coordinates $X_0\oplus Ez$ write $T=\mathrm{diag}(1,-N)$ for the middle Gram matrix, $\mathrm{lf}=\mathrm{diag}(T,-T)$ for the \emph{link form} and
$Q=\frac12\mathrm{diag}(T,T)+N^{-1}L^*L$, with $L$ the two $z$-rows of $T$, for the \emph{link metric}. For a matrix $v$ with columns in the link and $e\in\GL(\Ad_f)$ write $\mathrm{lds}(v,e)=\mathrm{Nm}(\det v^*Qv)[\det e]^2$, the
squared discriminant of the lattice with basis $ve$ for $Q$. The \emph{$z$-forms} of a pair are the products of its two members with $z$.
\lean{New.Filling.zFormIndex, New.Filling.zFormIndex_injective, New.Filling.lastFramePair, New.Filling.lastPair, New.Filling.listPair, New.Filling.eStarCols, New.Filling.classOf, New.Filling.sourceCols}

\begin{lemma}[Link forms and Liouville]\label{lem:liouville}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $t$ orthogonal to $A$, $\gamma A$ and $t'$ orthogonal to $A$, $\gamma'A$, the pairs $p$, $p'$ of $t$ and $t'$ in the links of $\gamma$ and $\gamma'$ have $\mathrm{lf}(p,p')=h(t,t')-h(t,\gamma\gamma'^{-1}t')$; in particular the link is
isotropic for the link form.
\item $Q$ is the mean of the forms of $X_0\perp Ez^+$ on the two images $\mathrm{src}$ and $\mathrm{tgt}$ of a pair; on the link it is the form of $X_0\perp Ez^+$ on the source; it is positive definite at every infinite
place, and independent columns have a nonzero Gram determinant.
\item (Liouville.) Let $Q'$ be positive definite at every infinite place, $a$, $b$ matrices over $E$ with $\det(a^*Q'b)\ne0$, $v$, $v'$ invertible finite adelic matrices, and $0\le x\le[\det(v^*(a^*Q'b)v')]$. Then
\[
  x^2\le[\det v]^2\,\mathrm{Nm}(\det a^*Q'a)\,\mathrm{Nm}(\det b^*Q'b)\,[\det v']^2.
\]
\end{enumerate}
\end{lemma}
\lean{New.Filling.liouville_gram, New.Filling.gram_linkMatrix_mul, New.Filling.framePair_last_eq_zRowBlockDiagonal_mul, New.Filling.dotProduct_linkMetric_mulVec, New.Filling.linkMetric_form_of_mem_link, New.Filling.linkMetric_eq_smul_fromBlocks, New.Filling.det_gram_linkMetric_ne_zero, New.Filling.positiveGram_posDef, New.Filling.gram_finAdeleMatrix_mul, New.Filling.conjTranspose_mul_mul_apply_eq_dotProduct, New.Filling.gram_linkMetric_eq_gram_sourceCols, New.Filling.gram_linkForm_eq_gram_sourceCols_sub}

\begin{proof}
(a) The columns of $t$ and $\gamma^{-1}t$ have vanishing coordinates at the $e^*_a$, and on such vectors the form is $T$ on the middle coordinates; so $\mathrm{lf}(p,p')=h(t,t')-h(\gamma^{-1}t,\gamma'^{-1}t')$, and $h(\gamma^{-1}t,\gamma'^{-1}t')=h(t,\gamma\gamma'^{-1}t')$
since $\gamma$ is an isometry. For $\gamma'=\gamma$ the two terms cancel. (b) Expand: $\frac12(T\oplus T)$ gives the mean of the forms of the two members, and $N^{-1}\abs{\text{$z$-form}}^2$ on each half turns $-N\abs\lambda^2$ into
$+N\abs\lambda^2$ after the exchange of the $z$-coordinates that defines $\mathrm{src}$ and $\mathrm{tgt}$. On the link $\mathrm{src}$ and $\mathrm{tgt}$ differ by the isometry $\Upsilon_\gamma$ (\cref{lem:link-isometry}). In the coordinates $Q$ is
diagonal with entries $1/2$ on $X_0$ and $N/2$ at $z$. (c) At each place the Gram matrix of the columns of $(a\mid b)$ for $Q'$ is positive semidefinite, which gives
$\abs{\det a^*Q'b}_v^2\le\det(a^*Q'a)_v\det(b^*Q'b)_v$; multiplying over the places and squaring, $\mathrm{Nm}(\det a^*Q'b)^2\le\mathrm{Nm}(\det a^*Q'a)\mathrm{Nm}(\det b^*Q'b)$. Since $[\det(v^*Xv')]=[\det v]\mathrm{Nm}(\det X)[\det v']$ for $X$ over $E$,
the hypothesis gives $x\le[\det v]\mathrm{Nm}(\det a^*Q'b)[\det v']$.
\end{proof}

\begin{lemma}[The vectors $z^+$ and $\Upsilon_\gamma^{-1}z^+$]\label{lem:link-vectors}
Let $\gamma$ be a term over $(c,s,c')$ and $X_0^\gamma=X_0\cap\Upsilon_\gamma^{-1}X_0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The products of $a\in X_0\perp Ez^+$ with $z^+$ and $\Upsilon_\gamma^{-1}z^+$ are $N$ times the $z^+$-coordinates of $a$ and $\Upsilon_\gamma a$; the vectors orthogonal to both are those of $X_0^\gamma$. For $y$ orthogonal to $A$ and $\gamma A$
with source $a$, these products are minus the products of $y$ with $\gamma z$ and $z$.
\item The products of $z^+$ and $\Upsilon_\gamma^{-1}z^+$ with the images of vectors of $\Lambda$ orthogonal to $A$ and $\gamma A$ are integral.
\item A vector $v\in X_0$ lies in $L^+_\gamma\cap X_0^\gamma$ if and only if $v\in\Lambda$ and some vector of $v+M(\Lambda\cap A)$ is orthogonal to $\gamma f$; hence $L_\gamma=L^+_\gamma\cap X_0^\gamma$.
\item Let $\gamma$ have cell rank $j$ and let $u$ be the $z^+$-coordinate of $\Upsilon_\gamma^{-1}z^+$. Then $\mathfrak g=\abs{D_j}^2(1-\abs u^2)$; the Gram matrix of $z^+$, $\Upsilon_\gamma^{-1}z^+$ is $N\bigl(\begin{smallmatrix}1&u\\\bar u&1\end{smallmatrix}\bigr)$, with
determinant $N^2\mathfrak g/\abs{D_j}^2$. If $\mathfrak g=0$, $\Upsilon_\gamma^{-1}z^+$ is a multiple of $z^+$; if $\mathfrak g\ne0$, the two are independent and the product over the places of the moduli of their Gram
determinant is $N^f\mathfrak g_{\rm Nm}/\mathsf g^\sharp$.
\item The pairs $\varepsilon$ of the link with sources $-\Upsilon_\gamma^{-1}z^+$ and $-z^+$ represent the $z$-forms: $\varepsilon^*Qw$ is the matrix of the $z$-forms of the columns $w$ of the link, and the Gram matrix of $\varepsilon$ for
$Q$ is that of $\Upsilon_\gamma^{-1}z^+$, $z^+$ in $X_0\perp Ez^+$.
\end{enumerate}
\end{lemma}
\lean{New.Filling.linkVectors_mulVec, New.Filling.frameImage_conjTranspose_mulVec_eq_zero_iff, New.Filling.linkIsometry_perpToPositive_apply, New.Filling.linkVectors_mulVec_perpToPositive, New.Filling.isIntMatrix_lastFramePair_mul, New.Filling.elim_mem_preimageLattice_classCoord_iff, New.Filling.HasCellRank.termDisc_eq_mul_linkIsometry_symm, New.Filling.gram_linkVectors, New.Filling.HasCellRank.det_gram_linkVectors_mul, New.Filling.HasCellRank.norm_det_gram_linkVectors, New.Filling.prod_norm_det_gram_linkVectors, New.Filling.linkVectorPairs, New.Filling.col_linkVectorPairs_mem, New.Filling.linkSource_col_linkVectorPairs, New.Filling.conjTranspose_linkVectorPairs_mul_mulVec_apply, New.Filling.col_mem_of_colSpan_le, New.Filling.linkVectorPairs_mul_linkMetric_mul, New.Filling.gram_linkVectorPairs, New.Filling.linkVectors}

\begin{proof}
(a) The first statement is the definition of the positive form, in which $z^+$ has norm $N$, and of $\Upsilon_\gamma$, an isometry. For $y$ in $(A+\gamma A)^\perp$ with pair $([y],[\gamma^{-1}y])$, the $z^+$-coordinate of the source
is the $z$-coordinate of $\gamma^{-1}y$ and that of the target, $\Upsilon_\gamma a$, is the $z$-coordinate of $y$; the products of $y$ with $z$ and of $\gamma^{-1}y$ with $z$ are $-N$ times these. (b) In the lattice basis, where the middle
block of the Gram matrix is integral, the linear forms $x\mapsto h(x,k_\gamma z)$ and $x\mapsto h(x,z)$ have integral coefficients when $k_\gamma$ stabilises the standard lattice. (c) Write the vector as $a+v$ with $a\in A$ and
$v\in X_0$; it lies in $\Lambda$ exactly when $a$ has integral coordinates and $v\in\Lambda\cap X_0$. A vector of $X_0$ in $X_0^\gamma$ has vanishing $z$-forms, and a lift $y=v-Ma$ orthogonal to $A$ and $\gamma A$ with
vanishing $z$-coordinate in $\gamma^{-1}y$ is orthogonal to $\gamma f$. (d) If $\mathfrak g=0$, then $X_0^\gamma=X_0$ (\cref{prop:links}(c)), so $\Upsilon_\gamma^{-1}z^+$ is orthogonal to $X_0$, hence $\mu z^+$, and $\abs\mu=1$ because $\Upsilon_\gamma$ is an isometry; both sides of the identity
vanish. If $\mathfrak g\ne0$, then $j=\varrho+1$ and $D=\det Z\ne0$; Cramer's rule gives $y$ with $Zy=De_z$ and $y_z=D_\varrho$, and the combination $\gamma fy$, which is orthogonal to the $e_a$ and has product $D$ with
$z$, shows that the link sends $y_0+D_\varrho z^+$, for some $y_0\in X_0$, to $-(D/N)z^+$. Hence $u=-ND_\varrho/D$ and $\abs D^2(1-\abs u^2)=\abs D^2-N^2\abs{D_\varrho}^2=\mathfrak g$. The Gram matrix follows from (a), and its determinant is
$N^2(1-\abs u^2)$. If $\mathfrak g\ne0$, $\abs u\ne1$ and the vectors are independent; at the top cell rank
$\mathsf g^\sharp=\mathrm{Nm}(D_{\varrho+1})/N^f$, and the product of $N^2\abs{\mathfrak g}_v/\abs{D_{\varrho+1}}_v^2$ over the places is $N^{2f}\mathfrak g_{\rm Nm}/\mathrm{Nm}(D_{\varrho+1})=N^f\mathfrak g_{\rm Nm}/\mathsf g^\sharp$. (e) By (b) of \cref{lem:liouville}
on the link $Q$ is the positive form on the sources, and by (a) the products of the source of a pair with $-\Upsilon_\gamma^{-1}z^+$ and $-z^+$ are its two $z$-forms.
\end{proof}

An \emph{orthogonal lift} of a basis $v$ of the link of $\gamma$ at cell rank $j$ is a matrix $u$ whose columns are orthogonal to $A$ and $\gamma A$, whose first columns, one for each $b\ge j$, are dual to the
$e^*_b$ and sent to $0$ in the link (they are a basis of $I_\gamma$), and whose other columns are orthogonal to the $e^*_b$ and sent to the columns of $v$.
\lean{New.Filling.IsOrthogonalLift, New.Filling.HasCellRank.exists_isotropic_inter_vector, New.Filling.IsOrthogonalLift.apply_inl, New.Filling.IsOrthogonalLift.conjTranspose_isotropicRows_mul_eq_zero, New.Filling.IsOrthogonalLift.dual, New.Filling.IsOrthogonalLift.gram_add_border, New.Filling.IsOrthogonalLift.linkMatrix_mul, New.Filling.IsOrthogonalLift.linkMatrix_mul_toCols₁, New.Filling.IsOrthogonalLift.orthogonal, New.Filling.IsOrthogonalLift.orthogonal_toCols₁, New.Filling.IsOrthogonalLift.toCols₁_eq_fromRows, New.Filling.IsOrthogonalLift.toCols₁_mul_framePair, New.Filling.IsOrthogonalLift.toCols₁_mul_self, New.Filling.toRows₁_gram_framePair_isotropicFramePair, New.Filling.toRows₂_gram_framePair_isotropicFramePair, New.Filling.submoduleIndex_colLattice_dvd_preimageLattice, New.Filling.IsOrthogonalLift.exists_basis_orthogonal, New.Filling.classCoord_orthogonal, New.Filling.gram_classOf, New.Filling.IsOrthogonalLift.toCols₁_mul_toCols₂, New.Filling.IsOrthogonalLift.toCols₁_mul_isotropicFramePair, New.Filling.IsOrthogonalLift.toCols₁_mul_lastPair, New.Filling.classCoord_mul_listPair, New.Filling.IsOrthogonalLift.exists_mul_classOf_eq_and_linkMatrix_mul_eq, New.Filling.IsOrthogonalLift.col_mem_colLattice_isotropicFramePair, New.Filling.IsOrthogonalLift.gram_classOf_add_border, New.Filling.IsOrthogonalLift.eq_mul_of_isotropicRows_mul_eq_zero}

\begin{theorem}[The lattice of a link]\label{thm:link-lattice}
Let $\gamma$ be a term of cell rank $j$ over $(c,s,c')$, $i=\min(\varrho,j)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\gamma$ has orthogonal lifts of a basis of its link, isometric to it for the link metric after a correction by the products with $z$ and $\gamma z$; adjoining two vectors of norm $N$ gives isotropic
lists $(e_a,z+z')$, $(\gamma e_a,\gamma z+z'')$, $a<j$, whose Gram determinant has norm the square of the norm of the subframe minor $\delta_*(\gamma)\ne0$ (Jacobi's identity in the quotient).
\item There is a basis of the link in $L^+_\gamma$ whose torsion index times discriminant is at most $M^{2if}\mathsf g^\sharp/N^f$.
\item The products of $z^+$ and $\Upsilon_\gamma^{-1}z^+$ with $L^1_\gamma$ are integral; their orthogonal complement is $X_0\cap\Upsilon_\gamma^{-1}X_0$; they are proportional if $\mathfrak g=0$ and independent otherwise,
with an explicit Gram determinant.
\end{enumerate}
Moreover the indices $\mathrm{iri}(k_\gamma)$, $\mathrm{iri}(k_\gamma^{-1})$ and $t(k_\gamma)$ are finite, and $\mathrm{iri}(k_\gamma)\mathrm{iri}(k_\gamma^{-1})t(k_\gamma)$ divides the index of the integral classes of the two lists.
\end{theorem}
\lean{New.Filling.exists_orthogonal_lift, New.Filling.IsOrthogonalLift.linkDiscSq_mul_sq_eq, New.Filling.exists_lifts_linkDiscSq_le, New.Filling.exists_hasLevelLifts_linkDiscSq_le, New.Filling.abs_norm_det_gram_eq_abs_norm_subframeMinor_sq, New.Filling.isotropicRowsIndex_mul_dvd_submoduleIndex, New.Filling.torsionIndex_dvd_submoduleIndex, New.Filling.HasCellRank.subframeMinor_ne_zero, New.Filling.HasCellRank.linearIndependent_mkQ_frameImage_and_sup_eq, New.Filling.HasCellRank.linearIndependent_mkQ_frameImage_one_and_sup_eq, New.Filling.HasCellRank.linearIndependent_mkQ_frameImage_coe_and_sup_eq, New.Filling.linkVectors_mulVec_perpToPositive_mem, New.Filling.linkVectors_mulVec_eq_zero_iff, New.Filling.exists_lift_mem_linkedX₀_iff_exists_orthogonal, New.Filling.HasCellRank.exists_linkIsometry_symm_eq_smul, New.Filling.linearIndependent_linkVectors_and_prod_norm_det, New.Filling.linearIndependent_linkVectors, New.Filling.prod_norm_det_gram_linkVectors, New.Filling.linkVectorPairs_mul_linkMetric_mul, New.Filling.gram_linkForm_eq_zero_of_le_link, New.Filling.HasCellRank.exists_shared_frame_vector, New.Filling.HasCellRank.minorGauge_eq, New.Filling.HasCellRank.maxGauge_eq, New.Filling.HasCellRank.abs_norm_subframeMinor, New.Filling.HasCellRank.minorNorm_pos, New.Filling.HasCellRank.unique, New.Filling.levelGauge_pos, New.Filling.isotropicRowsIndex_pos, New.Filling.torsionIndex_pos, New.Filling.maxGauge_pos}

\begin{proof}
(a) \emph{Lifts.} The three conditions on a column of $u$ form one linear system. For a column of $(0\mid v)$ in the link there is $t\in(A+\gamma A)^\perp$ with that image; a vector of $I_\gamma$ with prescribed coordinates at the
indices $b\ge j$ exists by \cref{prop:links}(c) (the shared vectors at these indices lie in $I_\gamma$ with leading coefficient $1$), and subtracting it corrects the products with the $e^*_b$, which read off the coordinates
at $e_b$. The first columns are orthogonal to both frames and to all columns. \emph{Isometry.} On vectors orthogonal to $A$ and $\gamma A$ the form factors through the map to pairs; by \cref{lem:liouville}(a) with $\gamma'=\gamma$
and (b), the Gram matrix of the lifts plus $N^{-1}$ times the products of their two $z$-forms is the $Q$-Gram matrix of $v$. \emph{The lists.} Order the vectors $e_a$, $\gamma e_a$ ($a<j$), $z$, $\gamma z$ list by list and
add $N$ to the diagonal entries of $z$ and $\gamma z$, which amounts to adjoining $z'$, $z''$ of norm $N$ orthogonal to everything. The two lists are isotropic, and exchanging the two halves of the rows turns the
Gram matrix into a block antidiagonal matrix whose off-diagonal block is the matrix of products of the subframe with its image; its determinant is $\pm\abs{\delta_*}^2$, and $\delta_*\ne0$ by \cref{lem:padded}(c).

(b) Pass to the quotient $(\Lambda\cap I_\gamma^\perp)/(\Lambda\cap I_\gamma)$, which is unimodular, with a basis $B$ and coordinates $q$; the classes of rational vectors orthogonal to $I_\gamma$ have the products of the
vectors (the first columns of a lift being a basis of $I_\gamma$, orthogonal to the others). Choose $e\in\GL(\Ad_f)$ so that the classes of the lifts of $ve$ form a primitive matrix, the lattice of the vectors whose lifts have
integral classes. In the quotient enlarged by $z'$, $z''$ of norm $N$, the classes of the lifts of $ve$ are orthogonal to the two lists, and with the border of (a) their Gram matrix is that of $ve$ for $Q$; the ranks add up,
since the rank of the quotient is twice the number of $a<j$ plus $k+1$. Jacobi's identity, applied in this enlarged lattice to the primitive lattice of the lifted classes of $ve$ and the lattice of the two lists,
compares $\mathrm{lds}(v,e)$ with the norm $(N^{2f}\mu_j)^2$ of the Gram determinant of the lists (by (a) and \cref{lem:padded}(c)); the enlargement contributes the factor $[N]^2=N^{4f}$, and the lattice of the lists has
index $\mathrm{ind}$ in the integral vectors of its span, finite because $\delta_*\ne0$. This gives $\mathrm{lds}(v,e)\cdot\mathrm{ind}^2=\mu_j^2$. The classes of the $e_a$, $\gamma e_a$ with $a<j$ span the classes of all of them. The chain of lattices obtained by adding in turn the classes of the $e_a$, those of the $k_\gamma e_a$, and the integral vectors of their span has indices divisible by
$\mathrm{iri}(k_\gamma)$, $\mathrm{iri}(k_\gamma^{-1})$ and $t(k_\gamma)$ respectively: the first two through the products with the two frames, which are defined on classes, and the third because a vector of the span differs
from the representative of its class by a vector of $I_\gamma$ in the lattice of the $e_a$ and $k_\gamma e_a$. Hence the product $w$ of the three indices divides $\mathrm{ind}$, is nonzero, and
$\mathrm{lds}(v,e)w^2\le\mu_j^2$. \emph{The level.} The lifts $tw$ of $ve$ have integral parts $m$ in $A$; the vectors $x$ for which $m x$ is congruent modulo $A\cap\gamma A$ to $M$ times a vector of $\Lambda\cap A$ form a
submodule of the integral vectors with a basis $B'$ of index dividing the index of $M\,L$ in $L$, where $L$ is the lattice of the isotropic rows of $Z(k_\gamma)$, a copy of $(\Lambda\cap A)/(\Lambda\cap I_\gamma)$ generated up to finite index by
$i$ vectors; so $[\det B']\le M^{2if}$. The lattice of $veB'$ lies in $L^+_\gamma$ (adding vectors of $I_\gamma$ makes the parts in $A$ divisible by $M$), and
\[
  t^2\,\mathrm{lds}(v,eB')=t^2\mathrm{lds}(v,e)[\det B']^2\le\frac{M^{4if}\mu_j^2}{(\mathrm{iri}\,\mathrm{iri}')^2}=\Bigl(\frac{M^{2if}\mathsf g^\sharp}{N^f}\Bigr)^2.
\]
(c) is \cref{lem:link-vectors}(b), (a), (d).
\end{proof}

\begin{lemma}[The cut]\label{lem:cut}
Let $\gamma$ be a term of cell rank $j$ over $(c,s,c')$ with $s$ agreeing, $x\le\mathrm{mn}(s)$ a positive integer, and $G=\max(\mathfrak g_{\rm Nm},N^f\mu_j)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A principal minor of order $r\le1+(j-\varrho)_+$ of the Gram matrix of $z^+$, $\Upsilon_\gamma^{-1}z^+$ has $\mathrm{Nm}\le(G/\mu_j)^2$.
\item If the columns of $w$ have integral lifts (they are images of vectors of $\Lambda$ that are adelic combinations of rational vectors orthogonal to $A$ and $\gamma A$), a minor of the matrix of the $z$-forms of $w$
that is a unit has generalised index at least $x$, provided both forms are chosen unless $x=1$.
\item Let the $r$ columns of $y$ lie in the link, $r\le1+(j-\varrho)_+$ and $r=2$ unless $x=1$, let the $z$-forms be injective on their span, and let them take on the basis $yv$ the values they take on a matrix with
integral lifts. Then $x^2\mu_j^2\le\mathrm{lds}(y,v)\,G^2$.
\item Let $m$ have a left inverse, columns in the link on which both $z$-forms vanish, and let $ma$ lie in $L^+_\gamma$. Then the span $V$ of the parts in $X_0$ of $m$ has dimension $\#\text{columns}$, the lattice
$\Lambda_V\cap L_\gamma$ is a lattice of rank $\dim V$, and its squared discriminant is at most $\mathrm{lds}(m,a)$.
\end{enumerate}
\end{lemma}
\lean{New.Filling.HasCellRank.abs_norm_minor_gram_linkVectors_mul_le, New.Filling.HasIntegralLifts.le_genIndex_det_zRowBlockDiagonal, New.Filling.minorNorm_sq_le_linkDiscSq_mul, New.Filling.HasLevelLifts.discriminant_sq_le, New.Filling.zRowBlockDiagonal_mul_linkMatrix_mul_classCoord, New.Filling.isotropicFramePair_mul_classCoord_eq_zero, New.Filling.toRows_classCoord_mul, New.Filling.submoduleIndex_termLattice, New.Filling.toRows₁_mul_eq_fromRows_zero, New.Filling.gram_linkMetric_eq_gram_toRows₁, New.Filling.HasLevelLifts.hasIntegralLifts, New.Filling.HasLevelLifts.mul, New.Filling.HasLevelLifts.submatrix, New.Filling.hasLevelLifts_of_col_mem, New.Filling.exists_basis_mulVec_mem_ideleM_smul, New.Filling.submoduleIndex_ideleM_smul_isotropicRows_dvd, New.Filling.submoduleIndex_ideleM_smul_eq, New.Filling.submoduleIndex_inf, New.Filling.submoduleIndex_inf_of_le, New.Filling.submoduleIndex_inf_comap, New.Filling.isotropicRowsIndex_mul_torsionIndex_ne_zero, New.Filling.isotropicRowsIndex_inv_pos}

\begin{proof}
(a) The minor is $1$, $N$ or the Gram determinant. $1\le(G/\mu_j)^2$ and $\mathrm{Nm}(N)=N^{2f}\le(G/\mu_j)^2$ because $G\ge N^f\mu_j$. For $r=2$, $j=\varrho+1$ and by \cref{lem:link-vectors}(d) the determinant has modulus
$N^2\abs{\mathfrak g}_v/\abs{D_j}_v^2$ at each place, so its norm is $N^{4f}\mathfrak g_{\rm Nm}^2/\mathrm{Nm}(D_j)^2=(\mathfrak g_{\rm Nm}/\mu_j)^2\le(G/\mu_j)^2$. (b) The values of the $z$-forms are the products of the integral lifts $n$ with $z$
and $k_\gamma z$ in the lattice basis, which are integral; if both are chosen, the lifts are orthogonal to $A$ and $k_\gamma A$, so their products with $(f\mid k_\gamma f)$ vanish except in the two rows of $z$ and $k_\gamma z$, and
\cref{lem:meeting-places}(b) bounds $\mathrm{mn}(s)$ by the index of the $2\times2$ determinant. (c) By \cref{lem:link-vectors}(e) the $z$-forms are the products with the pairs $\varepsilon$; choose $r$ of them that pair
nondegenerately with $y$, say $e$. The pairing $e^*Qyv$ is the minor of the $z$-forms, and its index is at least $x$ by (b); Liouville's inequality (\cref{lem:liouville}(c)) gives $x^2\le\mathrm{lds}(y,v)\,\mathrm{Nm}(\det e^*Qe)$, and by (a) and
\cref{lem:link-vectors}(e), $\mathrm{Nm}(\det e^*Qe)\mu_j^2\le G^2$. (d) Where both $z$-forms vanish the first halves of the pairs lie in $X_0$, the two halves have equal Gram matrices, and $Q$ is the standard Gram
matrix of the parts in $X_0$. The integral lifts $n$ of $ma$ show that the columns of the parts $pa$ lie in $L_\gamma$: $n$ is orthogonal to both frames, so the products of its middle part with the frame of $k_\gamma$
are those of its part in $A$, up to sign, and this part is divisible by $M$. Hence $\Lambda_V\cap L_\gamma$ contains the lattice of $pa$ with finite index in $\Lambda_V$, and its discriminant is at most that of $pa$
(\cref{lem:lattice-disc}(b)).
\end{proof}

\begin{lemma}[Splitting a link along a second one]\label{lem:link-splitting}
Let $\gamma$ be as in \cref{lem:cut}, $\gamma'$ any rational element, and let $x=1$ unless $j=\varrho+1$ and the links of $\gamma$ and $\gamma'$ are equal. The dimension of the intersection of the two links exceeds that of the
common link by at most $1+(j-\varrho)_+$, and by exactly $2$ if $j=\varrho+1$ and the links are equal. There are a basis of a complement of the intersection in the link of $\gamma$, of rank the corank $c^+$, and a lattice in
the complement whose basis vectors, moved along the intersection, have integral lifts, with squared discriminant $D$, such that the part of $L_\gamma$ in the common link is a full lattice there, of discriminant $d$, and
\[
  (t(k_\gamma)\,d\,x)^2D\le\mathsf g^{*2}.
\]
\end{lemma}
\lean{New.Filling.nonempty_linkSplitting, New.Filling.LinkSplitting, New.Filling.HasCellRank.finrank_link_inf_le, New.Filling.HasCellRank.finrank_link_inf_eq_add_two, New.Filling.HasLevelLifts.exists_orthogonal_split, New.Filling.IsKernelExtension.card_add_eq_finrank, New.Filling.LinkSplitting.CommonIndex, New.Filling.LinkSplitting.colSpan_common, New.Filling.LinkSplitting.colSpan_compl_le, New.Filling.LinkSplitting.colSpan_fromCols, New.Filling.LinkSplitting.commonCols, New.Filling.LinkSplitting.complCols, New.Filling.LinkSplitting.complLattice, New.Filling.LinkSplitting.complShear, New.Filling.LinkSplitting.discriminant_sq_mul_le, New.Filling.LinkSplitting.eq_zero_of_mulVec_mem, New.Filling.LinkSplitting.fintypeCommonIndex, New.Filling.LinkSplitting.hasIntegralLifts, New.Filling.LinkSplitting.isLatticeOfRank_commonPart, New.Filling.LinkSplitting.ctorIdx, New.Filling.LinkSplitting.mk.inj, New.Filling.LinkSplitting.mk.injEq, New.Filling.LinkSplitting.mk.sizeOf_spec}

\begin{proof}
\emph{Dimensions.} $\dim X_0^\gamma+(j-\varrho)_+=k$, and a vector of the intersection of the links whose $z$-forms vanish is the pair of a vector of the common link; the $z$-forms are two linear forms, of which only one is
independent of the other below the top rank (\cref{lem:link-vectors}(d)). If the links are equal at the top rank, the intersection is the whole link, of dimension $k+1$, and the common link is $X_0^\gamma$, of dimension $k-1$.
\emph{Splitting.} Take a basis of the link of $\gamma$ in three parts: $m$ spans the kernel of the two $z$-forms in the intersection, $m$ and $u$ together span the intersection, and $y$ completes them. Apply
\cref{thm:link-lattice}(b) to this basis: for some $\phi$ the lattice of $(m\mid u\mid y)\phi$ lies in $L^+_\gamma$ with $t^2\,\mathrm{lds}\le(M^{2if}\mathsf g^\sharp/N^f)^2$. Two integral changes of basis make $\phi$ block
triangular, which splits the squared discriminant into the product $\mathrm{lds}(m,a)\,\mathrm{lds}(u,v_0)\,\mathrm{lds}(y,v)$ of three graded pieces, each moved along the earlier pieces by shears and still with integral lifts.
The part $m$: its parts in $X_0$ span the common link, and \cref{lem:cut}(d) gives $d^2\le\mathrm{lds}(m,a)$. The part $u$ has rank $r$ at most $1+(j-\varrho)_+$, with $r=2$ when $x\ne1$, and the $z$-forms are injective on its span;
\cref{lem:cut}(c) gives $x^2\mu_j^2\le\mathrm{lds}(u,v_0)G^2$. The part $y$ has rank $c^+$, by the count of dimensions. Hence
\[
  (t\,d\,x)^2D\,\mu_j^2\le t^2\,\mathrm{lds}(m,a)\,\mathrm{lds}(u,v_0)\,\mathrm{lds}(y,v)\,G^2\le\Bigl(\frac{M^{2if}\mathsf g^\sharp G}{N^f}\Bigr)^2=\mathsf g^{*2}\mu_j^2,
\]
using $\mathsf g^\sharp G/(N^f\mu_j)=\mathsf g^{\max}$ (\cref{lem:padded}(e)).
\end{proof}

\begin{lemma}[The congruence and the index]\label{lem:congruence}
Let $\gamma$, $\gamma'$ be terms over one block $(c,s,c')$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $w$, $w'$ have integral lifts for $\gamma$, $\gamma'$, then $w^*(M^{-1}\mathrm{lf})w'$ is integral.
\item If $b'$, $b$ are $i$ columns of $X_0\perp Ez^+$ with the same Gram matrix, then $\mathrm{Nm}(\det(b-b')^*(b-b'))\le4^{2if}\mathrm{Nm}(\det b^*b)$.
\item If $y$, $y'$ have columns in the links of $\gamma$, $\gamma'$, $\mathrm{lf}$ pairs them nondegenerately, and $v^*(M^{-1}y^*\mathrm{lf}\,y')v'$ is integral, then $1\le(2/M)^{4if}\,\mathrm{lds}(y,v)\,\mathrm{lds}(y',v')$.
\item The part of $L_\gamma$ in the common link contains $L_{12}$ with an index dividing $t(k_{\gamma'})$.
\end{enumerate}
\end{lemma}
\lean{New.Filling.HasIntegralLifts.isIntMatrix_linkForm, New.Filling.abs_norm_det_gram_sub_le, New.Filling.one_le_mul_linkDiscSq, New.Filling.LinkSplitting.one_le_mul_linkDiscSq, New.Filling.det_conjTranspose_mul_linkForm_mul_ne_zero, New.Filling.abs_norm_det_smul, New.Filling.submoduleIndex_pairLattice_dvd_torsionIndex, New.Filling.map_commonPart_le, New.Filling.pairLattice_eq_commonPart_inf, New.Filling.frameImage_conjTranspose_mulVec, New.Filling.mulVec_sub_mem_colSpan_isotropicFramePair, New.Filling.exists_sub_one_mul_eq_isotropicFramePair_mul_add, New.Filling.translateByClassReps_mul_classCoord, New.Filling.sub_one_mulVec_mem_colSpan_isotropicFramePair, New.Filling.levelGauge_pos}

\begin{proof}
(a) The element $\delta=\gamma\gamma'^{-1}$ is a term over $(c,1,c)$, so its matrix $k$ in the lattice basis is congruent to $1$ modulo $M$. By \cref{lem:liouville}(a) the pairing of the lifts $n$, $n'$ is
$M^{-1}(n^*Jn'-n^*Jkn')=-n^*J\bigl(M^{-1}(k-1)\bigr)n'$ with the integral Gram matrix $J$ of the lattice, which is integral. (b) The Gram matrices of $b-b'$ and $b+b'$ are positive semidefinite and add up to $4$ times that of
$b$, which is $\Theta+\Theta^*$ for $\Theta$ twice the Gram matrix of $b$; so at each place the first is at most $\Theta+\Theta^*$ minus a positive semidefinite matrix, and its determinant is at most $2^i\abs{\det\Theta}$ (Ostrowski--Taussky,
\cite{OstrowskiTaussky1951}), that is $4^i$ times the determinant of the Gram matrix of $b$; take the product over the places. (c) Let $a$, $b$ be the sources of $y$, $y'$ and $u=\Upsilon_\gamma^{-1}\Upsilon_{\gamma'}$. By
\cref{lem:liouville}(a), (b) the link form pairs $y$ with $y'$ as $a$ with $(1-u)b$ in the positive space, so $M^{-1}a$ and $(1-u)b$ pair integrally after $v$, $v'$ and nondegenerately. Liouville's inequality gives
$1\le[\det v]^2\mathrm{Nm}(\det(M^{-1}a)^*(M^{-1}a))\,\mathrm{Nm}(\det((1-u)b)^*((1-u)b))[\det v']^2$, and with $\mathrm{Nm}(M^{-1})^{2i}=M^{-4if}$ and (b) this is at most $(2/M)^{4if}\mathrm{lds}(y,v)\,\mathrm{lds}(y',v')$.
(d) The common lattice $L_{12}$ is the intersection of $L_{\gamma'}$ with the part of $L_\gamma$ in the common link. A vector $v$ of that part has a lift $y=v-Ma$, $a\in\Lambda\cap A$, orthogonal to the frame of $\gamma$.
Let $m=\gamma'\gamma^{-1}$, which is $\equiv1$ modulo $M$ in the lattice basis. Then $my$ is orthogonal to the frame of $\gamma'$, since $h(my,\gamma'f)=h(\gamma^{-1}y,f)=h(y,\gamma f)=0$; and $(m-1)y$ lies in $A+\gamma'A$, because the
link isometries of $\gamma$ and $\gamma'$ agree on $v$: if $t'\in v+A$ is orthogonal to $A$ and $\gamma'A$, then $\gamma^{-1}y-\gamma'^{-1}t'\in A$ and $(m-1)y=(t'-y)+\gamma'(\gamma^{-1}y-\gamma'^{-1}t')$. Hence
$v=Ma+Mw+my$ with $w=-M^{-1}(m-1)y$ in $\Lambda\cap(A+k_{\gamma'}A)$, and the products of $v$ with the frame of $k_{\gamma'}$ are $M$ times those of $a+w$. The vectors of $k_{\gamma'}(\Lambda\cap A)$ have products $0$ with that
frame ($A$ is totally isotropic and orthogonal to $z$). Let $\pi(x)$ be the vector of the products of $x$ with the frame of $k_{\gamma'}$. The homomorphism $v\mapsto M^{-1}\pi(v)$ modulo $\pi(\Lambda\cap A)$ takes values in
$\pi(\Lambda\cap(A+k_{\gamma'}A))/\pi(\Lambda\cap A)$, a quotient of $\Lambda\cap(A+k_{\gamma'}A)/(\Lambda\cap A+k_{\gamma'}(\Lambda\cap A))$, whose order is $t(k_{\gamma'})$; its kernel is $L_{12}$, by the definition of $L_{\gamma'}$. The
index of $L_{12}$ is the order of the image, a divisor of $t(k_{\gamma'})$. Positivity of the gauges: the indices are finite by \cref{thm:link-lattice}.
\end{proof}

\begin{theorem}[Gain]\label{thm:gain}
Let $\gamma$, $\gamma'$ be terms of cell ranks $j$, $j'$ over one block $(c,s,c')$ with $s$ agreeing, and $x\le\mathrm{mn}(s)$. Then
\[
  \disc(L_{12})^2\le(2/M)^{2c^+f}\,\mathsf g^*(\gamma)\mathsf g^*(\gamma'),
\]
$c^+$ the codimension of the intersection of the two links in each; if $c^+=0$ and $\gamma$ has the top rank, the bound may be divided by $x^2$.
\end{theorem}
\lean{New.Filling.pairDiscriminant_sq_le, New.Filling.LinkSplitting.one_le_mul_linkDiscSq, New.Filling.nonempty_linkSplitting, New.Filling.torsionIndex_mul_discriminant_commonPart_le, New.Filling.submoduleIndex_pairLattice_dvd_torsionIndex, New.Filling.minorNorm_sq_le_linkDiscSq_mul, New.Filling.HasCellRank.abs_norm_minor_gram_linkVectors_mul_le, New.Filling.HasLevelLifts.discriminant_sq_le, New.Filling.HasIntegralLifts.isIntMatrix_linkForm, New.Filling.isLatticeOfRank_and_pairDiscriminant_le, New.Filling.isLatticeOfRank_pairLattice, New.Filling.one_le_pairDiscriminant, New.Filling.pairLattice_comm, New.Filling.pairDiscriminant_comm, New.Filling.IsNear.levelGauge_le, New.Filling.commonLink_comm, New.Filling.linkCorank_comm, New.Filling.linkCorank_eq_zero_iff, New.Filling.le_finrank_commonLink_add, New.Filling.termDisc_eq_zero_iff_of_link_eq, New.Filling.one_le_mul_linkDiscSq, New.Filling.map_commonPart_le, New.Filling.pairLattice_eq_commonPart_inf}

\begin{proof}
Let $X=x$ if $c^+=0$ and $j=\varrho+1$, and $X=1$ otherwise. If $X\ne1$ the links are equal, so $\mathfrak g$ vanishes for both or for neither (the link determines $X_0^\gamma$, which is $X_0$ if $\mathfrak g=0$ and a hyperplane
otherwise, \cref{lem:link-vectors}(d)); hence $\gamma'$ has the top rank as well. \emph{Congruence.} Split both links along their intersection by \cref{lem:link-splitting}, with complements $y$, $y'$ of rank $c^+$ and
squared discriminants $D$, $D'$. A vector of the complement of $\gamma'$ orthogonal for $\mathrm{lf}$ to the complement of $\gamma$ is orthogonal to the whole link of $\gamma$ (it is orthogonal to the intersection as well, since the intersection lies in the
link of $\gamma'$, which is isotropic for $\mathrm{lf}$), and that link is its own orthogonal, so it lies in both links and vanishes; the pairing is nondegenerate, and the terms along the intersection vanish. By \cref{lem:congruence}(a), (c),
$1\le(2/M)^{4c^+f}DD'$. \emph{Cut.} \cref{lem:link-splitting} gives $(t\,d\,X)^2D\le\mathsf g^{*2}$ and $(t'\,d'\,X)^2D'\le\mathsf g^{*\prime2}$, with $d$, $d'$ the discriminants of the parts of $L_\gamma$ and $L_{\gamma'}$ in the common link.
Multiplying and using the congruence,
\[
  (t\,d\,t'\,d'\,X^2)^2\le\bigl((2/M)^{2c^+f}\mathsf g^*\mathsf g^{*\prime}\bigr)^2.
\]
\emph{Index.} By \cref{lem:congruence}(d) and \cref{lem:lattice-disc}(b), $\disc(L_{12})\le d\,t'$ and, exchanging the two terms, $\disc(L_{12})\le d'\,t$. Hence $(\disc(L_{12})X)^2\le t\,d\,t'\,d'\,X^2\le(2/M)^{2c^+f}\mathsf g^*\mathsf g^{*\prime}$.
\end{proof}

\subsection{Counting lattices and frames}\label{ss:frame-count}
A class $c$ has the lattice $\Lambda\cap X_0$ of the vectors $v$ for which $g^{-1}v$ is integral with entry $k_0$ divisible by $\bar\pi$, $g$ the chosen representative of $c$. The \emph{lattice stabiliser cosets} are the cosets, in the
stabiliser of the standard lattice of $X_0$, of the subgroup of the elements whose row $k_0$ is congruent to that of $1$ modulo $\bar\pi$; by admissibility there are at least $(N^k/b)^f$ of them. Write $H=b^{n^3f}$.
\lean{New.Filling.InverseRowsCongruent, New.Filling.LatticeStabilizerCoset, New.Filling.BoundedDiscSublattice, New.Filling.unimodularLattice, New.Filling.RowVanishesModPiN, New.Filling.discWeightIfRowVanishes, New.Filling.subspaceDiscWeight, New.Filling.ClassBoundedDiscLattice, New.Filling.discriminantBound}

\begin{proposition}[Lattices of given corank]\label{prop:lattices-corank}
Let $r+l=k$. The sum of $\disc(L)^{-k}$ over all classes $c$ and all lattices $L\subseteq\Lambda\cap X_0$ of rank $r$ with $\disc L\le H$ is at most $\tau^{l+1}n_XN^{-kf}$.
\end{proposition}
\lean{New.Filling.sum_discriminant_inv_le, New.Filling.sum_classes_le_of_sum_translates_le, New.Filling.inv_mul_mem_of_inverseRowsCongruent, New.Filling.exists_mk_out_eq_embFin_mul, New.Filling.map_le_and_rowVanishesModPiN_of_out_eq, New.Filling.tsum_discriminant_inv_le_of_out_eq, New.Filling.genIndex_piN_eq_pow, New.Filling.mem_smul_intVectors_iff, New.Filling.sub_mem_smul_intVectors_of_values, New.Filling.encard_le_of_vecMul_mem_smul, New.Filling.encard_rowVanishesModPiN_le, New.Filling.exists_saturatedLattice_encard_rowVanishesModPiN_le, New.Filling.mul_inv_pow_le_of_mul_le, New.Filling.one_le_sublatticeDiscriminant_unimodular, New.Filling.sum_discWeightIfRowVanishes_eq_encard_mul, New.Filling.exists_sum_discWeightIfRowVanishes_le, New.Filling.sum_tsum_discWeightIfRowVanishes_le, New.Filling.tailScale_nonneg, New.Filling.add_mul_succ_pow_three_le, New.Filling.pow_mul_discriminantBound_pow_le, New.Filling.pow_mul_mul_rootDiscr_pow_le_tailScale, New.Filling.mul_rootDiscr_pow_le_tailScale_pow_div}

\begin{proof}
\emph{Means over the classes.} Let $A$ be a finite set mapped by $\varphi\mapsto a_\varphi$ into the finite adelic unitary group of $X_0$, and $F\ge0$ a function on the classes. If $\sum_{\varphi\in A}F(\text{class of }ua_\varphi)\le\#A\cdot B$ for every
$u$, then $\sum_cF(c)\le n_XB$: the defect $B-F$, a function on the double cosets, has nonnegative sums over the translates, and its integral over the double coset space, a weighted sum of its values with
the weights of the classes, is translation invariant; as the level fixes it, the integral is $\sum_c(B-F(c))$ up to the common weight. Apply this with the lattice stabiliser cosets, $a_\varphi$ an element of $\varphi$.

\emph{Unimodular lattices.} The chosen representative of the class of $ua_\varphi$ is $\eta uy$ with $\eta$ rational and $y$ in the coset $\varphi$, because the level is the preimage of $K(M)$. If $L$ lies in the lattice of that class, then
$\eta^{-1}L$ lies in $u\hat\OO^\kappa$ and the linear form \emph{row $k_0$ of $y^{-1}u^{-1}$}, the \emph{form} of $\varphi$, vanishes on it modulo $\bar\pi$; the rational isometry $\eta^{-1}$ keeps discriminants
(\cref{lem:lattice-disc}(c)). Hence the sum over the lattices of the class of $ua_\varphi$ is at most the sum over the lattices $L\subseteq u\hat\OO^\kappa$ of rank $r$, $\disc L\le H$, on which the form of $\varphi$ vanishes modulo $\bar\pi$.

\emph{Few forms vanish on a lattice.} Let $L\subseteq u\hat\OO^\kappa$ have rank $r$. By \cref{lem:lattice-disc}(d) it has a finite index $i$ in the saturated lattice $\Lambda_V$ of its span $V$, with basis $mA$ for a basis $m$ of
$\Lambda_V$, $[\det A]=i$, and $\disc L=i\,d(V)$. Extend $u^{-1}m$ to a basis $U$ of $\hat\OO^\kappa$. Integral forms whose values on $mA$ are divisible by an integral idele $d$ and which are pairwise incongruent modulo $d$ are at most
$[\det A]\,[d]^l$ in number: write the values on $mA$ as $dW$; the class of $W$ modulo the rows of $A$, of which there are $[\det A]$, fixes the values on $m$ modulo $d$, and the values on the other $l$ basis vectors have $[d]^l$
classes. Two cosets whose forms are congruent modulo $\bar\pi$ are equal (their inverses have congruent rows $k_0$). With $d=\bar\pi$ and $[\bar\pi]=N^f$, at most $i(N^f)^l$ cosets $\varphi$ have a form vanishing on $L$.

\emph{Summing.} Each such $\varphi$ contributes $(d(V)i)^{-k}$, and for $d(V)$, $i\ge1$ with $d(V)i\le H$ and $r\le k$,
\[
  i\,(d(V)i)^{-k}\le H^{\mu+2}d(V)^{-(k+1)}i^{-(r+\mu)},
\]
since $d(V)\,i^{1+\mu}\le H^{1+\mu}$. Sort the lattices $L$ by their span $V$; with $\mu=2\varrho+4$, \cref{lem:sublattice-zeta}(c) sums over the sublattices of $\Lambda_V$ and \cref{prop:siegel-lemma}(c) over the subspaces
of codimension $l$:
\[
  \sum_\varphi\sum_L\disc(L)^{-k}\le(N^f)^lH^{2\varrho+6}\,(200fk\,\mathrm{rd}_E)^{f(k+1)l}\,2^k.
\]
\emph{Constants.} $b^fH^{2\varrho+6}2^k\le\tau$, as $1+n^3(2\varrho+6)+1\le10^5n^9$; and $N^f(200fk\,\mathrm{rd}_E)^{f(k+1)}\le\tau$, comparing thousandth powers with $(200fk\,\mathrm{rd}_E)^{1000}\le b$ and $N\le b^{60n}$. Hence the right side is
at most $\tau^{l+1}/b^f$. Dividing by the number of cosets, at least $(N^k/b)^f$, the mean is at most $\tau^{l+1}N^{-kf}$, and the first step gives the claim.
\end{proof}

For a term $\gamma$ of cell rank $j$ let $\Xi_0$ be the first $\varrho$ rows of $Z=Z(\gamma)$, $\mathrm{fm}_j(Z)=M\det(P_jP_j^*)$ the \emph{frame modulus}, and let the \emph{shared vectors} be the coordinates in $A$ of the columns $b\ge j$
of $\gamma f\cdot\operatorname{adj}P_j$ (the others set to $0$). A \emph{move} is an element of $U^0_c(M)$. The \emph{part in $X_0$} of the frame of $\gamma$ is the matrix of the coordinates in $X_0$ of the vectors $\gamma f_a$.
\lean{New.Filling.sharedVectors, New.Filling.frameModulus, New.Filling.framePartX₀, New.Filling.IsLift, New.Filling.complementLattice, New.Filling.skewSolution, New.Filling.IsFrameSet}

\begin{lemma}[Short vectors and moves]\label{lem:frame-moves}
Let $\gamma$, $\gamma'$ have cell rank $j$ over blocks with first class $c$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $b\ge j$ or $b$ the last index, the combination of $\gamma f$ with the coefficients of column $b$ of $P_j^{-1}$ has no coordinates at the $e^*_a$, and its part in $X_0$ has squared length at most $1/5$ at every
place. A vector of $\Lambda\cap X_0$ of squared length less than $1$ at every place is $0$.
\item If $\gamma$ is near, the entries of $\operatorname{adj}P_j$ are at most $b^{(2+134n)\varrho}$ and those of the shared vectors at most $b^{182n^2}$ at every place; $[MD_j]\le b^{2n^3f}$ and $[\mathrm{fm}_j(Z)]\le b^{2n^3f}$.
\item Moves fix the frame, keep the products, the cell rank, the shared vectors and the blocks. Near terms with the same label whose frames agree after moves are equal.
\item If $Z(\gamma')=Z(\gamma)$ is integral, the shared vectors agree, the frames agree outside the isotropic space and their isotropic rows differ by $\mathrm{fm}_j(Z)X$ with $X$ integral, then a move carries the frame of $\gamma$ to
that of $\gamma'$.
\item For a matrix $\eta$ with columns in $\Lambda\cap X_0$ there is a move subtracting $M\eta\Xi_0$ from the part in $X_0$ of every frame. If $Z(\gamma')=Z(\gamma)$ is integral and the parts in $X_0$ are congruent modulo
$MD_j(\Lambda\cap X_0)$, they differ by $M\eta\Xi_0$ for such an $\eta$, and a move makes them equal.
\item If the lattice $L$ with basis $ya$ lies in $L_\gamma$, it has a rational lift: a matrix $w$ with $wa$ integral such that every vector of $L$ plus $M$ times the corresponding combination of the $e_a$ is orthogonal to $\gamma f$.
Two lifts whose rows are congruent modulo the rows of the Gram matrix of $ya$, a lattice of index $\disc(L)^2$ in the integral rows, are joined by a move. The lattice $\Lambda\cap X_0\cap L^\perp$ has rank $l=k-r$.
\end{enumerate}
\end{lemma}
\lean{New.Filling.HasCellRank.mulVec_eStar_eq_zero_and_sum_indexX₀_le, New.Filling.col_eq_zero_of_norm_lt_one, New.Filling.IsNearTermAt.eq_of_frameImage_eq, New.Filling.norm_adjugate_le, New.Filling.norm_adjugate_le_pow, New.Filling.norm_coeff_le_norm_sum_frameVector, New.Filling.sum_smul_frameVector_eq, New.Filling.norm_basisScale_besselFrame_le, New.Filling.norm_sum_div_basisScale_smul_frameVector_le, New.Filling.IsNear.norm_adjugate_paddedLeading_le, New.Filling.HasCellRank.exists_frameImage_one_mulVec_eq, New.Filling.frameProducts_mul_of_mem_besselU0, New.Filling.HasCellRank.sharedVectors_mul_of_mem_besselU0, New.Filling.HasCellRank.norm_sharedVectors_le, New.Filling.conjTranspose_skewSolution, New.Filling.skewSolution_mul, New.Filling.isIntMatrix_skewSolution, New.Filling.isStarStable_comap_Ô, New.Filling.frameModulus_ne_zero, New.Filling.isIntMatrix_paddedLeading, New.Filling.mul_paddedLeading_eq_submatrix_mul_isotropicRows, New.Filling.mul_adjugate_mul_isotropicRows, New.Filling.mulVec_adjugate_top_eq_zero, New.Filling.inclMatrix_conjTranspose_mul_frameImage, New.Filling.conjTranspose_mul_isotropicRows_eq_neg, New.Filling.frameImage_sub_mul_adjugate_apply_eq_zero, New.Filling.exists_frameImage_mul_eq_add_fromRows, New.Filling.exists_mem_classUnipotent₀_frameImage_mul_eq, New.Filling.exists_framePartX₀_mul_eq_sub_smul, New.Filling.HasCellRank.exists_framePartX₀_sub_eq, New.Filling.HasCellRank.exists_framePartX₀_mul_eq_of_sub_mem, New.Filling.HasCellRank.sum_norm_sq_sub_mul_inv_lt_one, New.Filling.exists_isLift, New.Filling.IsLift.exists_conjTranspose_framePartX₀_mul_eq_neg, New.Filling.IsLift.isIntMatrix, New.Filling.IsLift.orthogonal, New.Filling.exists_conjTranspose_mul_eq_of_row_mem, New.Filling.submoduleIndex_gram_eq_discriminant_sq, New.Filling.submoduleIndex_colLattice_gram_transpose, New.Filling.coe_mem_complementLattice, New.Filling.submoduleIndex_smul_complementLattice, New.Filling.IsNear.genIndex_M_mul_leadingMinor_le, New.Filling.IsNear.genIndex_frameModulus_le, New.Filling.genIndex_algebraMap_le_pow_of_norm_sq_le, New.Filling.frameModulus_mem_integralAdeles_of_isIntegral, New.Filling.frameProducts_castSucc_apply, New.Filling.frameProducts_top_apply, New.Filling.apply_inr_besselFrame_eq, New.Filling.frameMiddle_translateByClassReps, New.Filling.frameMiddle_translateByClassReps_mul_classCoordX₀, New.Filling.col_framePartX₀_sub_mem, New.Filling.exists_mul_eq_of_finAdeleMatrix_mul_eq, New.Filling.exists_isIntMatrix_mul_eq_of_col_mem, New.Filling.colLattice_smul, New.Filling.injective_restrictScalars_mulVecLin, New.Filling.isIntMatrix_mul_finAdeleMatrix_inv_smul, New.Filling.submoduleIndex_colLattice_mul, New.Filling.coe_mem_saturatedLattice, New.Filling.submoduleIndex_smul_saturatedLattice}

\begin{proof}
(a) For $b\ge j$ the vector lies in the span of $f$ (\cref{lem:padded}(b)), where the coordinates at the $e^*_a$ and in $X_0$ vanish. For the last index below $j$ we have $j=\varrho+1$, $P_j=Z$ and $Zx=e_z$; the vector
$y=\gamma fx$ is orthogonal to the $e_a$, so it has no coordinates at the $e^*_a$, and $h(z,y)=1$, so its coordinate along $z$ is $-1/N$. Comparing $h(y,y)=\abs{y_0}^2-1/N$, with $y_0$ the part in $X_0$, with
$h(y,y)=h(fx,fx)=-N\abs{x_z}^2$ gives $N\abs{y_0}^2=1-\abs{Nx_z}^2\le1$ at every place, and $N\ge5$. The squared length of a vector of $\Lambda\cap X_0$ is an algebraic integer; if all its conjugates are less than $1$ it is $0$, and the form is definite on $X_0$.
(b) Entries of an adjugate are minors of order $\varrho$ up to sign, so they are at most $(n^2B)^n$ if the entries are at most $B$; the entries of $Z$ are at most $b^{134n}$ for a near term. For the shared vectors, write the
vector as $\gamma fx=fw$ with $x$ a column of $\operatorname{adj}P_j$. At the boxed point $\gamma^{-1}y$ its length is bounded because $x$ is: with scales of the frame differing by at most $b^{23\varrho}$ and frame vectors of
length at most $b^{37n}$, it is at most $b^{(2+134n)\varrho}b^{1+23\varrho+37n}$ divided by a scale. At the boxed point $y$, a coefficient of a combination of the frame vectors is at most $b^{46n^2}$ times its length:
take $u$ unipotent with $uy$ small; its unitriangular matrix $T$ on the frame and $Tx$ are small, and $x=\operatorname{adj}T\,(Tx)$. The exponents add up to at most $182n^2$. For the indices: an element of $E$ whose squared
modulus is at most $b^e$ at every place has generalised index at most $b^{ef}$; and $\abs{MD_j}^2$, $\abs{\mathrm{fm}_j}^2\le b^{2n^3}$ at every place.
(c) A move $u$ fixes every frame vector, so $Z(u\gamma)=Z(\gamma)$, and the columns $b\ge j$ of $\gamma f\operatorname{adj}P_j$ lie in the span of $f$, which $u$ fixes; $h_c^{-1}uh_c$ is in the principal congruence subgroup, so $u$ is a
term over $(c,1,c)$. If $u\gamma$ and $u'\gamma'$ have equal frames, the reductions of the two terms lie in one coset of $\bar R_0$, and their labels are equal, so they have the same reduction; the classes agree, the terms lie in
one double coset, and both are its chosen element.
(d) With $P=\Xi_0$, $\delta=\det P_j$ and $\alpha$ the first $\varrho$ columns of $\operatorname{adj}P_j$, the difference of the isotropic rows is $\xi=\mathrm{fm}_jX$, and $\xi^*P$ is skew-hermitian because both frames have the Gram matrix of
$f$. The columns $b\ge j$ of $X\operatorname{adj}P_j$ vanish, as the shared vectors agree, and at the top cell rank the last column vanishes too (a matrix $\mu$ with $P^*\mu$ skew-hermitian kills the last column of $\operatorname{adj}Z$);
hence $X\alpha P=\delta X$. The matrix $\sigma=\bar\delta X\alpha-\delta(X\alpha)^*-\alpha^*P^*X\alpha$ is skew-hermitian, integral, and solves $\sigma P=\delta\bar\delta X$. An Eichler element of level $M$ with matrix $\sigma$ and zero part in the lattice of
$c$ fixes $f$ and adds $M\sigma P=\xi$ to the isotropic rows of every frame (\cref{lem:eichler-elements}).
(e) The Eichler map made from $\eta$, orthogonal to the frame, fixes the frame; in the coordinates of $X_0$ it subtracts $M\eta$ times the products with the $e_a$, which are the rows $\Xi_0$. If the difference $v$ of the parts in
$X_0$ is congruent to $0$ modulo $MD_j$, then $vP_j^{-1}=M\eta'$ with columns of $\eta'$ in $\Lambda\cap X_0$; the last column and the columns $b\ge j$ of $vP_j^{-1}$ are differences of two vectors of squared length at most $1/5$ by
(a), so their squared length is less than $1$, and by (a) they vanish. Hence $v=M\eta\Xi_0$ with $\eta$ the remaining columns, and the move of the first statement makes the parts equal.
(f) By the definition of $L_\gamma$ each basis vector has a lift over the finite adeles; the lifts solve a rational linear system, so there is a rational solution near any adelic one. Two lifts give maps $L\to M(\Lambda\cap A)$
whose difference, if each row is an integral combination of the rows of $(ya)^*(ya)$, is given by the products with a row $\eta$ of rational vectors of $L\subseteq\Lambda\cap X_0$ ($\eta=y(y^*y)^{-1}w^*$); by (e) a move
removes it. The rows of the Gram matrix span the image of $L$ in its dual, of index $\disc(L)^2$. The last statement is the rank of an orthogonal complement in a definite space.
\end{proof}

\begin{proposition}[Frames over a lattice]\label{prop:frames-over-lattice}
Let $L\subseteq\Lambda\cap X_0$ be a lattice of corank $l$ with $\disc L\le H$, and $B$ a set of near terms over blocks with first class $c$, with frames distinct modulo moves, each of some cell rank and with $L\subseteq L_\gamma$.
Then $\#B\le b^{2000n^6(l+1)f}$. In particular at most $b^{2000n^6(l+1)f}$ near representatives of a given label over $c$ have $L\subseteq L_\gamma$.
\end{proposition}
\lean{New.Filling.IsFrameSet.encard_le, New.Filling.encard_setOf_isNearTermAt_and_le_termLattice_le, New.Filling.IsFrameSet.encard_le_of_le_termLattice, New.Filling.IsFrameSet.encard_le_of_conjTranspose_mul_eq, New.Filling.IsFrameSet.encard_le_of_framePartX₀_eq, New.Filling.IsFrameSet.encard_le_of_sharedVectors_eq, New.Filling.IsFrameSet.encard_range_frameProducts_le, New.Filling.IsFrameSet.encard_range_sharedVectors_le, New.Filling.IsFrameSet.isIntegral_frameProducts, New.Filling.IsFrameSet.mem_termsOver, New.Filling.IsFrameSet.mono, New.Filling.IsFrameSet.near, New.Filling.IsFrameSet.separated, New.Filling.encard_le_of_colouring, New.Filling.encard_le_of_encard_range_le, New.Filling.isIntegral_sharedVectors}

\begin{proof}
Colour the terms successively; if every set of terms of one colour has at most $x$ elements and there are at most $C$ colours, there are at most $Cx$ terms, and colouring families of vectors of a module $K'$ modulo a module $K$
uses at most $[K':K\cap K']^{\#\text{family}}$ colours. \emph{Cell rank and products.} There are $\varrho+2\le b^{2f}$ cell ranks. The matrices $Z$ have integral entries of modulus at most $b^{134n}$, so by \cref{lem:box-integral}(a) there are
at most $(1+2b^{134n})^{2n^2f}\le b^{270n^3f}$ of them. Fix $j$ and $Z$, with $d=MD_j$ and $d'=\mathrm{fm}_j(Z)$. \emph{First round: the lift of $L$.} Colour the terms by the rows of their lifts of $L$ (\cref{lem:frame-moves}(f)) modulo the
lattice spanned by the Gram matrix of a basis of $L$; there are at most $(\disc L^2)^\varrho$ colours, and in one colour a move gives every frame the lift of one of them. \emph{Second round: the part in $X_0$.} With equal
lifts, the parts in $X_0$ of the frames have the same products with the basis of $L$, so they differ from that of one of them by vectors of $\Lambda\cap X_0\cap L^\perp$, of rank $l$; sort them modulo $d$ times this lattice,
$[d]^{ln}$ classes; in one class the parts are congruent modulo $d(\Lambda\cap X_0)$ and a move makes them equal (\cref{lem:frame-moves}(e)). \emph{Third round: the isotropic part.} The shared vectors are integral with entries at most
$b^{182n^2}$, so they take at most $b^{366n^4f}$ values; with equal shared vectors and equal parts in $X_0$, a term is determined by the isotropic rows of its moved frame modulo $d'$ (\cref{lem:frame-moves}(d)), which have
$[d']^{n\varrho}$ classes. With $\disc L\le H$ and $[d]$, $[d']\le b^{2n^3f}$ (\cref{lem:frame-moves}(b)) the three rounds give at most $b^{(366n^4+2n^3(\varrho+ln+n\varrho))f}$ terms, and
$2+270n^3+366n^4+2n^3(\varrho+ln+n\varrho)\le2000n^6(l+1)$. Near representatives of one label over $c$ have frames distinct modulo moves by \cref{lem:frame-moves}(c).
\end{proof}

\begin{theorem}[Counting]\label{thm:frame-count}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Sublattices.) Over a ring whose ideals of finite index are principal, $\sum_L[\Lambda:L]^{-(r+\mu)}$ over the sublattices of finite index of a free module of rank $r$ is at most $\zeta(\mu)^r$, a power of the
sum over the ideals (an upper bound in the direction of Hey's formula); for subspaces $T$ of codimension $s$, $\sum_Td(T)^{-(k+1)}\le(200fk\,\mathrm{rd}_E)^{f(k+1)s}$, by Siegel's lemma (a subspace of codimension $s$
is cut out by $s$ lattice vectors whose norms have a bounded product times its discriminant, Bombieri--Vaaler).
\item (Lattices of corank $l$.) $\sum_c\sum_L\operatorname{disc}(L)^{-k}$, over the lattices $L\subseteq\Lambda\cap X_0$ of corank $l$ and discriminant at most $b^{n^3f}$, is at most $\tau^{l+1}n_XN^{-kf}$.
\item (Frames over a lattice.) Near terms with a cell rank, different modulo moves, whose lattices contain a given $L$ of corank $l$ and discriminant at most $b^{n^3f}$, are at most $b^{2000n^6(l+1)f}$
in number: sorted by the matrix of products, the shared vectors, the part in $X_0$ and the part in the isotropic space, each round costs a bounded power.
\item (Pairs.) The sum of $\operatorname{disc}(L_{12})^{-k}$ over near pairs over agreeing blocks with corank $l\le n^3$ and discriminant at most $b^{n^3f}$ is at most $\tau^{l+2}n_p$.
\end{enumerate}
\end{theorem}
\lean{New.Filling.sum_discriminant_inv_le, New.Filling.encard_le_of_vecMul_mem_smul, New.Filling.IsFrameSet.encard_le, New.Filling.IsFrameSet, New.Filling.IsFrameSet.encard_le_of_framePartX₀_eq, New.Filling.IsFrameSet.encard_le_of_conjTranspose_mul_eq, New.Filling.IsFrameSet.encard_le_of_le_termLattice, New.Filling.encard_setOf_isNearTermAt_and_le_termLattice_le, New.Filling.sum_pairDiscriminant_inv_le, New.Filling.siegel_lemma, New.Filling.tsum_sublatticeDiscriminant_inv_le, New.Filling.sublatticeBasis, New.Filling.sublatticeDiscriminant, New.Filling.submoduleZeta, New.Filling.tsum_submoduleIndex_colLattice_inv_pow_le, New.Filling.IsLatticeOfRank.tsum_submoduleIndex_inv_pow_le, New.Filling.discriminant, New.Filling.saturatedLattice, New.Filling.IsLatticeOfRank, New.Filling.jacobi_perp_discriminant, New.Filling.exists_mem_classUnipotent₀_frameImage_mul_eq, New.Filling.IsNearTermAt.eq_of_frameImage_eq, New.Filling.HasCellRank.norm_sharedVectors_le, New.Filling.sharedVectors, New.Filling.frameModulus, New.Filling.exists_framePartX₀_mul_eq_sub_smul, New.Filling.exists_isLift, New.Filling.complementLattice, New.Filling.framePartX₀, New.Filling.HasCellRank.exists_framePartX₀_sub_eq, New.Filling.IsNear.genIndex_frameModulus_le, New.Filling.IsLabelledPair, New.Filling.exists_isLabelledPair_of_isNearPairOverAgreeingBlock, New.Filling.ClassBoundedDiscLattice, New.Filling.boundedDiscNearPairs, New.Filling.sum_pairDiscriminant_inv_le_tsum, New.Filling.tsum_le_tsum_mul_of_encard_le, New.Filling.two_mul_count_exponent_le, New.Filling.BoundedDiscSublattice, New.Filling.unimodularLattice, New.Filling.RowVanishesModPiN, New.Filling.tsum_discriminant_inv_le_of_out_eq, New.Filling.encard_rowVanishesModPiN_le}

\begin{proof}
(a) is \cref{lem:sublattice-zeta}(b), (c) and \cref{prop:siegel-lemma}(c). (b) is \cref{prop:lattices-corank}, and (c) is \cref{prop:frames-over-lattice}.

(d) If $l>k$ there are no lattices of corank $l$ and the sum is empty; let $l\le k$ and $r=k-l$. Fix $c$.

\emph{A pair determines a label and a lattice.} Let $(\gamma,\gamma')$ be a near pair over $(c,s,c')$ with $s$ agreeing. Both terms lie over the same block, so they have the same label $t$, the component of $s$ in its coset of $\bar R_0$, and both are near terms at $t$.
Their common lattice $L_{12}$ is cut out of $L_\gamma\cap L_{\gamma'}$, so it lies in the lattices of both terms and in $\Lambda\cap X_0$, and it is a lattice of rank the dimension of the common link, here $r$; by hypothesis $\disc L_{12}\le b^{n^3f}$.
Hence the map that sends $(c',\gamma,\gamma')$ to the label $t$ and the lattice $L=L_{12}$ lands in the set of pairs $(t,L)$ with $L\subseteq\Lambda\cap X_0$ of rank $r$ and $\disc L\le b^{n^3f}$, and the weight $\disc(L_{12})^{-k}$ of the pair is the weight $\disc(L)^{-k}$ of its image.

\emph{The fibres.} For a pair $(t,L)$ let $T(t,L)$ be the set of near representatives $(c',\gamma)$ of the label $t$ over $c$ with $L\subseteq L_\gamma$. If $(c',\gamma,\gamma')$ lies over $(t,L)$, both $(c',\gamma)$ and $(c',\gamma')$ lie in $T(t,L)$, and the triple is determined by these two
elements. Hence the fibre over $(t,L)$ has at most $\#T(t,L)^2$ elements, and by (c), as $L$ has corank $l$ and discriminant at most $b^{n^3f}$,
\[
  \#T(t,L)^2\le\bigl(b^{2000n^6(l+1)f}\bigr)^2\le b^{10^5n^9f}\le\tau,
\]
since $l+1\le2n^3$ gives $2\cdot2000n^6(l+1)\le8000n^9$, and every power $b^e$ with $e\le10^5n^9f$ is at most $\tau$.

\emph{The sum.} If every element of a set is sent to an element of the same weight, and each fibre has at most $x$ elements, the sum of the weights is at most $x$ times the sum over the images. Therefore
\[
  \sum_{c'}\sum_{\text{pairs over }(c,c')}\disc(L_{12})^{-k}\le\tau\cdot\#\bar R_0\cdot\sum_L\disc(L)^{-k},
\]
the last sum over the lattices $L\subseteq\Lambda\cap X_0$ of rank $r$ with $\disc L\le b^{n^3f}$. Summing over $c$ and applying (b),
\[
  \sum_c\sum_{c'}\sum_{\text{pairs}}\disc(L_{12})^{-k}\le\#\bar R_0\,\tau\,\tau^{l+1}n_XN^{-kf}=\tau^{l+2}n_p,
\]
with $n_p=\#\bar R_0\,n_XN^{-kf}$.
\end{proof}

\subsection{The remaining terms}\label{ss:remaining-sum}

Two terms lie in the same \emph{link class} if $\mathfrak g$ vanishes for neither and their links are equal.
\lean{New.Filling.InSameLinkClass, New.Filling.Piece, New.Filling.piece, New.Filling.piece_eq_some_iff, New.Filling.IsStable.inter_piece, New.Filling.IsNearPairOverAgreeingBlock.mem_boundedDiscNearPairs, New.Filling.IsNearPairOverAgreeingBlock.ofReal_termSize_mul_le, New.Filling.IsNearPairOverAgreeingBlock.one_le_pairDiscriminant, New.Filling.boundedDiscNearPairs, New.Filling.eq_of_mem_termsOver, New.Filling.isNearPairOverAgreeingBlock_of_mem_nearRepresentativesOver, New.Filling.mem_of_mem_nearRepresentativesOver, New.Filling.mem_termsOver_of_mem_nearRepresentativesOver, New.Filling.IsLabelledPair, New.Filling.IsLabelledPair.isLatticeOfRank, New.Filling.IsLabelledPair.isNearTermAt_left, New.Filling.IsLabelledPair.isNearTermAt_right, New.Filling.IsLabelledPair.le_classLatticeX₀, New.Filling.IsLabelledPair.le_termLattice_left, New.Filling.IsLabelledPair.le_termLattice_right}

\begin{lemma}[Pairs of near terms]\label{lem:pair-sum}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a near pair over $(c,c')$, the corank $l$ of the common lattice is at most $n^3$ and $\disc L_{12}\le H$.
\item If $(\disc L_{12}\,\eta)^2\le\mathsf g^*(\gamma)\mathsf g^*(\gamma')$ with $\eta>0$, both cell second moments are at most $D$, and $\tau^{l+6}D\eta^{-k}\le B$, then
$\mathrm{size}(\gamma)\mathrm{size}(\gamma')\le B\disc(L_{12})^{-k}/(\tau^{l+2}n_p)$.
\item If every pair of a family of near pairs, one family for each two classes, satisfies the hypotheses of (b) with some $\eta$ and $D$ and a common $B\ge0$, then the products of the sizes over all the families add up to
at most $\tau B$.
\item For a stable $T\subseteq\Gamma^*$, the squared norm of the cut block of $T$ over $(c,s,c')$ is at most the sum over the links $\Lambda$ of the squared norms of the blocks of the terms of $T$ with $\mathfrak g\ne0$ and link $\Lambda$, plus
$\nu^2$ times the sum of $\mathrm{size}(\gamma)\mathrm{size}(\gamma')$ over the pairs of near representatives of $T$ over the block that do not lie in the same link class.
\end{enumerate}
\end{lemma}
\lean{New.Filling.IsNearPairOverAgreeingBlock.corank_le_and_pairDiscriminant_le, New.Filling.cube_add_one_le_tailScale, New.Filling.exists_isLabelledPair_of_isNearPairOverAgreeingBlock, New.Filling.sum_pairDiscriminant_inv_le_tsum, New.Filling.tsum_le_tsum_mul_of_encard_le, New.Filling.two_mul_count_exponent_le, New.Filling.enorm_amplitudeSum_sq_le, New.Filling.enorm_amplitudeSum_mul_le}

\begin{proof}
(a) Let $i=c^+$ and $d=\disc L_{12}\ge1$. By \cref{thm:gain} and \cref{lem:orbit-bound}(a), $d^2\le(2/M)^{2if}H^2$, and $2/M\le b^{-18}$ because $2b\le b^{19}\le M$; so $b^{18if}d\le H$, which gives $d\le H$ and $18i\le n^3$. The corank of the common
lattice is at most $i+(j-\varrho)_+\le i+1$ (\cref{lem:link-splitting}), and $i+1\le n^3$.
(b) By definition $\mathrm{size}^2\le\tau^4D/(n_p\mathsf g^{*k})$, so $\mathrm{size}(\gamma)\mathrm{size}(\gamma')\le\tau^4D/(n_p(\mathsf g^*\mathsf g^{*\prime})^{k/2})\le\tau^4D\eta^{-k}d^{-k}/n_p$, and $\tau^4D\eta^{-k}\le B\tau^{-(l+2)}$.
(c) Sort the pairs by the corank $l\le n^3$ of their common lattice. By (b) and \cref{thm:frame-count}(d) the pairs of corank $l$ contribute at most $B\tau^{-(l+2)}n_p^{-1}\cdot\tau^{l+2}n_p=B$, and there are at most $n^3+1\le\tau$ coranks.
(d) Split $T$ into its pieces: one for each link $\Lambda$, consisting of the terms with $\mathfrak g\ne0$ and link $\Lambda$, and one for the terms with $\mathfrak g=0$. The pieces are stable, since $\mathfrak g$ and the link are invariant
(\cref{prop:links}(a)). By the triangle inequality the squared norm of the block is at most the sum over pairs of pieces of the products of their norms. The squares of the pieces with $\mathfrak g\ne0$ remain. Every other
product is at most $\nu^2$ times the sum of the products of the sizes of the near representatives of the two pieces (\cref{thm:block-size}(c) for each piece), and a pair of near representatives determines its two pieces;
such a pair does not lie in the same link class, since the pieces differ or one of them is the piece of $\mathfrak g=0$.
\end{proof}

\begin{theorem}[Remaining terms]\label{thm:remaining}
Let the data be admissible and $E$ contain a primitive $5040$th root of unity.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Pairs of near terms over agreeing blocks whose links differ, or for one of which $\mathfrak g=0$, contribute $\sum\mathrm{size}(\gamma)\mathrm{size}(\gamma')\le b^{-kf}\mathcal D_{\rm id}$.
\item Pairs with equal links and $\mathfrak g\ne0$ over blocks with $\mathrm{mn}(s)\ge z$ contribute at most $(b^{2f}/z)^k\mathcal D_{\rm main}$.
\item If the terms with $\mathfrak g\ne0$, taken link by link, have link second moment at most $w\nu^2$ over $\Omega$, the second moment over $\Omega$ of $\Gamma^*$ for the cut function is at most
$w+b^{-kf}\mathcal D_{\rm id}$; and if $\mathrm{mn}(s)\ge z$ on $\Omega$, the link second moment over $\Omega$ is at most $(b^{2f}/z)^k\mathcal D_{\rm main}\nu^2$.
\end{enumerate}
\end{theorem}
\lean{New.Filling.sum_termSize_mul_not_inSameLinkClass_le, New.Filling.sum_termSize_mul_inSameLinkClass_le, New.Filling.secondMoment_remainingTerms_le, New.Filling.linkSecondMoment_le_of_le_meetNorm, New.Filling.sum_termSize_mul_le, New.Filling.InSameLinkClass, New.Filling.termSize_sq_le, New.Filling.IsNearPairOverAgreeingBlock, New.Filling.IsNearPairOverAgreeingBlock.termSize_mul_le, New.Filling.IsNearPairOverAgreeingBlock.pairDiscriminant_sq_le, New.Filling.IsNearPairOverAgreeingBlock.corank_le_and_pairDiscriminant_le, New.Filling.cube_add_one_le_tailScale, New.Filling.cellRankSecondMoment_le_mainSecondMoment, New.Filling.pow_mul_mainSecondMoment_div_le, New.Filling.Piece, New.Filling.piece, New.Filling.enorm_amplitudeSum_mul_le, New.Filling.enorm_amplitudeSum_sq_le}

\begin{proof}
(a) Apply \cref{lem:pair-sum}(c) with $B=\tau^{-10}\mathcal D_{\rm id}$; then $\tau B=\tau^{-9}\mathcal D_{\rm id}\le\tau^{-4}\mathcal D_{\rm id}=b^{-kf}\mathcal D_{\rm id}$. Let $(\gamma,\gamma')$ be a pair as in (a), of cell ranks $j$, $j'$, with $i=c^+$. By \cref{lem:link-splitting}
the corank of the common lattice is at most $i+(j-\varrho)_+$. \emph{Equal links.} If $i=0$ the links are equal, so $\mathfrak g$ vanishes for both or for neither (\cref{lem:link-vectors}(d)); as the pair is not in one link class,
it vanishes for both, both terms lie below the top cell rank, the corank is $0$, and $\mathcal D_j=\mathcal D_{j'}=\tau^{-16}\mathcal D_{\rm id}$. Take $\eta=1$, $D=\tau^{-16}\mathcal D_{\rm id}$: \cref{thm:gain} gives
$\disc(L_{12})^2\le\mathsf g^*\mathsf g^{*\prime}$, and $\tau^6D=\tau^{-10}\mathcal D_{\rm id}=B$. \emph{Different links.} If $i\ge1$, take $\eta=(M/2)^{if}$ and $D=\mathcal D_{\rm main}\ge\mathcal D_j,\mathcal D_{j'}$ (\cref{lem:orbit-bound}(b)); by \cref{thm:gain}
$(\disc(L_{12})\eta)^2\le\mathsf g^*\mathsf g^{*\prime}$, and the corank $l$ is at most $i+1$. Put $m=kf$ and $x=\tau(2/M)^m$; since $2b\le M$, $x\le\tau^4(2/M)^m=(2b/M)^m\le1$. Then, with $\mathcal D_{\rm main}\le(M/b^6)^m\mathcal D_{\rm id}$,
\begin{align*}
  \tau^{l+6}\mathcal D_{\rm main}\eta^{-k}&\le\tau^7x^i\mathcal D_{\rm main}\le\tau^7x\,(M/b^6)^m\mathcal D_{\rm id}=\tau^8(2/b^6)^m\mathcal D_{\rm id}\\
  &\le\tau^8(b/b^6)^m\mathcal D_{\rm id}=\tau^{-12}\mathcal D_{\rm id}\le B.
\end{align*}
(b) Here the links are equal and $\mathfrak g\ne0$, so both terms have the top cell rank, $c^+=0$, and \cref{thm:gain} with $x=z\le\mathrm{mn}(s)$ gives $(\disc(L_{12})z)^2\le\mathsf g^*\mathsf g^{*\prime}$. The corank is at most $1$, and the
cell second moments are $\mathcal D_{\rm main}$. Take $\eta=z$, $D=\mathcal D_{\rm main}$ and $B=\tau^7\mathcal D_{\rm main}z^{-k}$ in \cref{lem:pair-sum}(c): the total is at most $\tau^8\mathcal D_{\rm main}z^{-k}=(b^{2f}/z)^k\mathcal D_{\rm main}$, as
$\tau^8=b^{2kf}$.
(c) By \cref{lem:pair-sum}(d), summing over $c$, $c'$ and $s\in\Omega$, the second moment of $\Gamma^*$ is at most the link second moment of the terms with $\mathfrak g\ne0$, divided by $\nu^2$, plus the sum of the products of
the sizes over the pairs of near representatives that do not lie in one link class; a pair determines its $s$, so each such pair occurs once, and by (a) their sum is at most $b^{-kf}\mathcal D_{\rm id}$. For the second
statement apply \cref{lem:pair-sum}(d) to the stable sets of the terms with $\mathfrak g\ne0$ and a fixed link: the square of the block of one link is at most $\nu^2$ times the sum over pairs of its near representatives, which lie in the
same link class; a pair determines its $s$ and its link, and (b) bounds the sum.
\end{proof}

\section{The main term}\label{sec:main-term}

The filling theorem (\cref{thm:filling}) needs one bound that is sharp to a factor $1+O(b^{-4})$: the link second moment of the open elements of a fixer
(\cref{thm:main-term}). The terms over an open reduction lie in the big cell of the Bruhat decomposition, so their class sums are sums over double cosets
$Uw_p\sigma U$ (\cref{ss:big-cell}). At a finite set of places each double coset sum is a Kloosterman sum times an orbital integral at infinity
(\cref{ss:kloosterman}). Siegel's formula, used as an upper bound, turns the sums over rational points into integrals over spheres at the finite places
(\cref{ss:siegel-top}), and a sieve over all places, entry by entry, removes the sums over the entries of the heads at the cost of a factor near $1$
(\cref{ss:sieve-systems,ss:sieve}). The section opens with the count of bad types used in \cref{thm:spanning-inputs}(b).

\subsection{Bad types are rare}\label{ss:bad-types}
Let $\mathbb k$ be a field with $q$ elements and $1<r<q$. Give every polynomial of degree $r$ over $\mathbb k$ the weight $\omega_{q,r}=(1-r/q)/q^r$. The idempotent of a tuple $c=(c_w)$
of labels over fields $\mathbb k_w$ is $e_c=\bigotimes_we_{c_w}$, with $e_{c_w}=\sum_g(\Xi_{c_w}(1)/\abs{G_w})\overline{\Xi_{c_w}(g)}\,g$ in $\C[G_w]$, $G_w=\GL_r(\mathbb k_w)$ (\cref{ss:B-green}).
\lean{New.IsAllowedPolynomial, New.IsPrimitivePolynomial, New.labelIdem, New.tupleIdem}

\begin{proposition}[Bad types]\label{prop:bad-types}
Let $M\ge1$ and $1<r<q$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item At most $(1+M+r)q^{r-1}$ monic polynomials of degree $r$ over $\mathbb k$ are not allowed for $M$, and at least $\varphi(q^r-1)/r$ are primitive.
\item If $(1+M+2r)/q\le\varepsilon$, the allowed polynomials of degree $r$ weigh at least $1-\varepsilon$; the polynomials that are not primitive weigh at most
$\exp\bigl(-1/(2r(2r\log q+1))\bigr)$.
\item For labels $c_w$ of degree $r$ over fields $\mathbb k_w$ with $q$ elements, the coefficient of $e_c$ at the identity has real part at least $\prod_w\omega_{q,r}$.
\item Let there be $f$ fields $\mathbb k_w$, each with $q$ elements, and let $(1+M+2r)/q\le\varepsilon\le1$ and $2r(2r\log q+1)L\le f$. Then the coefficient at the identity of
$1-\sum_ce_c$, the sum over the good tuples $c$ for $M$, has real part at most $f\varepsilon+e^{-L}$.
\item For admissible data and $i=0,1$, the idempotent $e_{p_i}$, the sum of the $e_c$ over the good tuples of labels at the chosen places above $p_i$, is a central idempotent,
$e_0=e_{p_0}\otimes e_{p_1}$, and the coefficient of $1-e_{p_i}$ at the identity has real part at most $b^{-8}/2$.
\end{enumerate}
\end{proposition}
\lean{New.card_not_isAllowedPolynomial_le, New.totient_le_mul_card_isPrimitivePolynomial, New.one_sub_le_card_allowed_mul, New.card_not_primitive_mul_le, New.prod_le_re_tupleIdem_coeff_one, New.re_coeff_one_sub_sum_tupleIdem_le, New.Data.bad_types_rare, New.Data.re_coeff_one_sub_goodIdempotentAbove_le, New.Data.goodIdempotentAbove}

\begin{proof}
(a) A monic polynomial of degree $r$ that is not allowed either is not a label, that is, vanishes at $0$ or is not squarefree, or has a root $x$ in $\mathbb k$ with $x^M=1$. In the first and the last case it has
a root $x$ with $x=0$ or $x^M=1$; there are at most $1+M$ such $x$, and for each of them $q^{r-1}$ monic polynomials of degree $r$ vanish at $x$. A polynomial that is not squarefree is $P^2B$ with $P$, $B$
monic, $e=\deg P\ge1$ and $\deg B=r-2e<r$; for each $e\le r/2$ there are $q^e\cdot q^{r-2e}\le q^{r-1}$ such products. In all there are at most $(1+M+r)q^{r-1}$ polynomials that are not allowed. A primitive
polynomial of degree $r$ is the minimal polynomial of a generator of the cyclic group $\F_{q^r}^\times$: if a generator has minimal polynomial of degree $d$, then it lies in $\F_{q^d}$, so $q^r-1$ divides $q^d-1$ and
$d=r$. There are $\varphi(q^r-1)$ generators, and each primitive polynomial has $r$ of them as roots.
(b) The $q^r$ monic polynomials of degree $r$ weigh $q^r\omega_{q,r}=1-r/q$ together, and by (a) those that are not allowed weigh at most $(1+M+r)q^{r-1}/q^r=(1+M+r)/q$; so the allowed ones weigh at least
$1-r/q-(1+M+r)/q=1-(1+M+2r)/q\ge1-\varepsilon$. For the others let $P$ be the number of primitive polynomials, $m=q^r-1$ and $A=2r(2r\log q+1)$. Then
\[
  q^r\le2m\le2\varphi(m)(2\log m+1)\le2rP(2r\log q+1)=AP,
\]
by $m\le\varphi(m)(2\log m+1)$, by (a) and by $\log m\le r\log q$. The polynomials that are not primitive number $q^r-P$, and each weighs at most $q^{-r}$, so together they weigh at most $1-P/q^r\le1-1/A\le e^{-1/A}$.
(c) The coefficient of $e_c$ at $1$ is $\prod_w\Xi_{c_w}(1)^2/\abs{G_w}$, the coefficient of a tensor product at $1$ being the product of the coefficients. For a label $c$ with irreducible factors of degrees $d_i$, Green's degree formula gives
$\Xi_c(1)=\prod_{j=1}^r(q^j-1)/\prod_i(q^{d_i}-1)$ \cite{Green1955}, while $\abs{\GL_r(\mathbb k)}=q^{r(r-1)/2}\prod_{j=1}^r(q^j-1)$. Hence
\[
  \frac{\Xi_c(1)^2}{\abs{\GL_r(\mathbb k)}}=\frac{\prod_{j=1}^r(q^j-1)}{q^{r(r-1)/2}\prod_i(q^{d_i}-1)^2}\ge\frac{q^{r(r+1)/2}\bigl(1-\sum_{j=1}^{r}q^{-j}\bigr)}{q^{r(r-1)/2}q^{2r}}\ge\frac{1-r/q}{q^r},
\]
using $\sum_id_i=r$, $\prod_i(q^{d_i}-1)\le q^r$ and $\prod_j(1-q^{-j})\ge1-\sum_jq^{-j}\ge1-r/q$.
(d) The coefficient of $1$ at the identity is $1$, and by (c) that of $\sum_ce_c$ is at least $\omega^f$ times the number of good tuples, $\omega=\omega_{q,r}$. A tuple of allowed polynomials is good unless none of its
members is primitive. Weighted by $\omega^f$, the tuples of allowed polynomials count at least $(1-\varepsilon)^f\ge1-f\varepsilon$ by (b), and those without a primitive member at most $\exp(-1/A)^f=\exp(-f/A)\le e^{-L}$, with $A=2r(2r\log q+1)$ as in (b), since
$AL\le f$. Hence the coefficient of $1-\sum_ce_c$ has real part at most $1-(1-f\varepsilon-e^{-L})=f\varepsilon+e^{-L}$.
(e) The idempotents are central by \cref{thm:B-green}, and their tensor product is $e_0$ by the definition of the good families (\cref{prop:e0}). At the chosen places above $p_i$ the residue fields have $q=p_i$
elements and there are $f$ of them; with the order $q_2$ of the characters in place of $M$, the rank $r$ of $Y_0$ and $L=9\log b$, the size conditions of the data give $1<r<p_i$, $(1+q_2+2r)/p_i\le1$,
$2r(2r\log p_i+1)\cdot9\log b\le f$ and $f(1+q_2+2r)/p_i+b^{-9}\le b^{-8}/2$, and (d) applies with $\varepsilon=(1+q_2+2r)/p_i$.
\end{proof}

\subsection{Open elements, the big cell and orbit sums}\label{ss:big-cell}
For a tuple $p=(p_0,\dots,p_{\varrho-1})$ of units the \emph{Weyl element} $w_p$ sends $e_a$ to $p_ae^*_a$ and $e^*_a$ to $e_a/\bar p_a$ for $a<\varrho$, and fixes $X_0$ and $z$. The
\emph{floor group} $G^{(\varrho)}$ is the group of isometries that fix the $e_a$ and $e^*_a$, $a<\varrho$. A \emph{head} is a tuple $p$ followed by a last entry $t$. The \emph{entry set} $\mathcal T$ is
the finite set of quotients of two elements of the finite set of nonzero integers $\delta$ of $E$ with $\abs\delta_v^2\le b^{270n^2}$ at every infinite place. For
rational $\gamma$ in the floor group and a class pair $(c,c')$, the \emph{orbit sum} $\mathcal A^U(c,s,c';\gamma)$ is the sum of the amplitudes of $u\gamma u'^{-1}$ over the pairs $(u,u')$ of
rational points of $U$ for which $u\gamma u'^{-1}$ is a term over $(c,s,c')$.
\lean{New.Floors.FloorGroups.weylElem, New.Shape.Form.floorGroup, New.Filling.boundedNonzeroIntegers, New.Filling.finite_boundedNonzeroIntegers, New.Filling.finite_quotient_boundedNonzeroIntegers, New.Filling.entrySet, New.Filling.cosetAmplitude, New.Filling.translateByClassReps, New.Filling.NamesLink, New.padTuple}

\begin{lemma}[Open elements lie in the big cell]\label{lem:big-cell}
Let $\gamma$ be a term over $(c,s,c')$. For each $l$ the leading minor of order $l$ of the matrix $Z(\gamma)$ of frame products is an algebraic integer, and at every chosen place $w$
its reduction modulo $w$ is the same minor of the frame Gram matrix of $s$ at $w$. Hence if $s$ is open, no proper leading minor of $Z(\gamma)$ vanishes.
\end{lemma}
\lean{New.Filling.leadingMinor_frameGram_map, New.Filling.exists_leadingMinor_reduceAt_eq, New.Filling.IsOpenElement.leadingMinor_ne_zero}

\begin{proof}
$Z(\gamma)$ is the matrix of the products of the frame with $h_c^{-1}\gamma h_{c'}$ applied to the frame, up to the integral change of basis by $h_c$ and $h_{c'}$, and $h_c^{-1}\gamma h_{c'}\in K$
has integral entries in the lattice basis; so its minors are integral at every finite place, hence algebraic integers. Its reduction at $w$ is $s_w$, and taking minors commutes with the ring map to the residue
field. If $s$ is open, at some chosen place above $p_0$ no proper leading minor of the frame Gram matrix of $s$ vanishes; a minor whose reduction is nonzero is nonzero.
\end{proof}

\begin{lemma}[Weyl elements and the norm equation]\label{lem:weyl-norm}
Let $\sigma$ be rational in the floor group, $t=h(z,\sigma z)$ the last diagonal entry of $Z(\sigma)$ and $\omega$ the coordinates of $\sigma z$ in $X_0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $N\omega^*\omega=t\bar t-N^2$; if $t\bar t\ne N^2$, then $\abs t_v>N$ at every infinite place.
\item $h_c^{-1}(w_p\sigma)h_{c'}=w_p(h_c^{-1}\sigma h_{c'})$, and $h_c^{-1}\sigma h_{c'}$ lies in the floor group; at $T$ the translate sends $z$ to $x-N^{-1}tz$ in the lattice basis, where $x$ is the part in $X_0$ of $\sigma z$
moved by the inverse of the representative of $c$.
\item At an infinite place $v$ the rescaled image of $w_p\sigma$ is $w_q$ times that of $\sigma$, with $q_a=v(p_a)$ times the squared scale of the frame vector $a$.
\item The link of $uw_p\sigma u'^{-1}$, $u,u'\in U$, is the link of $w_1\sigma$, and $\mathfrak g(uw_p\sigma u'^{-1})\ne0$ if $t\bar t\ne N^2$.
\end{enumerate}
\end{lemma}
\lean{New.Filling.NamesLink.frameProducts_top_top, New.Filling.NamesLink.isIntegralOff, New.Filling.NamesLink.link_eq, New.Filling.NamesLink.mem_entrySet, New.Filling.NamesLink.mem_floorGroup, New.Filling.NamesLink.reduction_eq, New.Filling.NamesLink.sq_lt_norm_sq}

\begin{proof}
(a) With $a$ the coordinate of $\sigma z$ at $z$ one has $t=h(z,\sigma z)=-Na$, and $-N=h(\sigma z,\sigma z)=\omega^*\omega-N\abs a^2$, since $\sigma z$ has no components along the hyperbolic planes; multiply by $N$. The difference
$t\bar t-N^2=N\omega^*\omega$ is nonnegative at each place, hence positive when it is not zero. (b) No $e^*_a$ has level below $\varrho$, and the Weyl element commutes with the change of basis entry by entry; the change of
basis on the right fixes $z$, so the column of $\sigma$ at $z$ remains, and in the lattice basis it is the vector $x-N^{-1}tz$, with $N=\pi\bar\pi$. (c) Each column of $w_p$ has one nonzero
entry; conjugating by the scales of the normalised basis multiplies the entries on the pair of floor $a$ by the squared scale or its inverse. (d) Both properties hold for $w_p\sigma$ and are invariant under $U$ on either
side (\cref{prop:links}(a)); the link of $w_p\sigma$ is that of $w_1\sigma$ by \cref{lem:link-isometry}(c), and $\mathfrak g(w_p\sigma)=\abs{d}^2(t\bar t-N^2)$, $d=\prod_ap_a$.
\end{proof}

\begin{proposition}[Class sums as orbit sums]\label{prop:orbit-sums}
Let the data be admissible, let the elements of $\mathcal T$ be units off a finite set $T$ of finite places, and let all terms over $(c,s,c')$ have nonzero leading minors
$D_1,\dots,D_\varrho$. Let $A$ be the block, for the cut function, of the terms over $(c,s,c')$ with $\mathfrak g\ne0$ and link $\Lambda$, and suppose $A\ne0$. Then there are $t\in\mathcal T$,
a rational $\sigma\in G^{(\varrho)}$ and $k\in K$ such that $t$ is the last diagonal entry of $Z(\sigma)$, $t\bar t-N^2$ is totally positive, $\Lambda$ is the link of $w_1\sigma$, $h_c^{-1}\sigma h_{c'}$
is integral off $T$, and $k$ reduces to $s$; and
\[
  A=\sum_{p\in\mathcal T^\varrho}\mathcal A^U\bigl(c,s,c';w_{p}\sigma\bigr),
\]
the sum over the heads $(p,t)$ of the orbit sums of the elements $w_p\sigma$.
\end{proposition}
\lean{New.Filling.exists_amplitudeSum_eq_sum_cosetAmplitude, New.Filling.translateByClassReps_inv_mul_mul, New.Filling.translateByClassReps_mem_floorGroup, New.Filling.orbitPoint_top_translateByClassReps_inv, New.Filling.mul_star_dotProduct_eq_last_frameProducts, New.Filling.translateByClassReps_weylElem_mul, New.Filling.leadingMinor_mem_boundedNonzeroIntegers, New.Filling.entry_mem_entrySet, New.Filling.isIntegralOff_of_mem_termsOver, New.Filling.isIntegralOff_weylElem_mul, New.Filling.sq_lt_norm_sq_last_frameProducts, New.Filling.injective_bigCellTerm, New.Filling.weylElem_padTuple, New.Filling.head_and_last_mem_entrySet, New.Filling.mem_termsOfLink_bigCell}
\lean{New.Filling.isStarStable_integralOff, New.Floors.IntegralPlace.modulus_evalPlaces_rpow_half}

\begin{proof}
\emph{The big cell.} A term with nonzero leading minors $D_1,\dots,D_\varrho$ lies in the big cell of the Bruhat decomposition for the flag $\langle e_1\rangle\subset\dots\subset A$: Gaussian elimination along the frame, with
the nonzero minors as pivots, writes $\gamma=uw_p\sigma u'^{-1}$ with $u,u'\in U(E)$ and $\sigma\in G^{(\varrho)}(E)$, and for fixed $\sigma$ the map $(p,u,u')\mapsto uw_p\sigma u'^{-1}$ is injective (the Weyl element depends only on the entries below
$\varrho$, so these may be completed by any last entry). The leading minor of order $l$ of $Z(\gamma)$ is that of $Z(w_p\sigma)$, the product $p_0\cdots p_{l-1}$ of the first entries, so $p_a=D_{a+1}/D_a$.

\emph{Entries.} The minors of a term with nonzero amplitude are nonzero integers with $\abs{D_l}_v^2\le b^{270n^2}$: at some $y$ both $W^\flat(y)$ and $W^\flat(\gamma^{-1}y)$ are nonzero, unipotent translates of the two
points lie in the boxes (\cref{prop:packing}(c)), the translates do not change the minors, and at points of the boxes the minors are bounded (\cref{lem:orbit-bound}(a)). Hence every entry $p_a$ lies in $\mathcal T$, and so
does $t=h(z,\sigma z)=D_{\varrho+1}/D_\varrho$.

\emph{The element $\sigma$.} Take a contributing term $\gamma_0=u_0w_{p_0}\sigma u_0'^{-1}$. Then $\mathfrak g(\gamma_0)=\abs{D_\varrho}^2(t\bar t-N^2)$, which is nonzero, so $t\bar t-N^2$ is nonzero and, by \cref{lem:weyl-norm}(a), totally
positive. The link of $\gamma_0$ is that of $w_1\sigma$ (\cref{lem:weyl-norm}(d)), and the link determines $\sigma$ up to the floor group's action by $U$ on both sides: by \cref{lem:link-isometry}(c), $w_p\sigma$ and $w_q\tau$ have the same link
exactly when $\sigma=\tau$. Hence every contributing term is $uw_p\sigma u'^{-1}$ with $p\in\mathcal T^\varrho$, each occurring once, and the block is the sum over the heads of the orbit sums. A lift $k\in K$ of $s$ exists because the
reduction is onto. The translate $h_c^{-1}\sigma h_{c'}$ is integral off $T$ because $h_c^{-1}\gamma_0h_{c'}$ is, and $h_c^{-1}u_0h_c$, $h_{c'}^{-1}u_0'h_{c'}$ and $w_{p_0}^{-1}$ are (the entries of $p_0$ and their inverses are units off $T$).
\end{proof}

\subsection{Kloosterman sums at a finite set of places}\label{ss:kloosterman}
Let $T$ be a finite set of finite places of $E$, stable under conjugation, and $E_T=\prod_{w\in T}E_w$, read as one ring with involution, integers $\OO_T$ and a Haar measure. Its unitary group
$G_T$ carries the congruence subgroup $K_T(M)$ of level $M$ in the group $K_T$ of integral points, the unipotent group $U_T$ and the character $\psi_{U}$. An element of the finite adelic
group is \emph{integral off $T$} if it and its inverse have integral entries outside $T$. The \emph{finite Bessel function} $\chi_M$ is $\psi_U(u)$ on $uK_T(M)$, $u\in U_T$, and $0$ off $U_TK_T(M)$.
For $x$, $s\in G_T$ the \emph{Kloosterman sum} is
\[
  \mathrm{Kl}(x,s)=\sum_{\substack{u,u'\in U_T/(U_T\cap K_T(M))\\ u^{-1}xu'\in sK_T(M)}}\chi_M(u)\overline{\chi_M(u')}.
\]
A \emph{filling datum at $T$} is a large lattice datum (\cref{ss:finite-data}) on $G_T$ whose modulus is the component of $M$ at $T$ and whose character is that of the data at $T$.
\lean{New.Filling.toPlaces, New.Filling.IsIntegralOff, New.Filling.IsFillingData, New.Floors.IntegralPlace.extendedBesselChar, New.Floors.PlaceData.UnipotentCosets, New.Floors.PlaceData.kloostermanSum, New.Filling.exists_isIntegralOff_toPlaces_eq, New.Filling.exists_isFillingData, New.Filling.exists_places_integralOff, New.Filling.eventually_mem_integralOff, New.Filling.exists_integralPlace, New.Filling.charOnPlaces_apply_eq_ψf, New.Filling.charOnPlaces_add_star}
\lean{New.Filling.ratToInf_weylElem, New.Filling.ratToInf_weylElem_mul, New.Filling.mem_unitaryLevel_iff, New.Filling.mem_latticeStabilizer_iff, New.Filling.exists_isAddHaarMeasure_skewAdjoint, New.Filling.exists_plancherel_kernel, New.Filling.forall_charOnPlaces_mul_eq_one_iff, New.Filling.locallyIntegrable_prod_one_add_sqrt, New.Filling.ofReal_genIndex_le_enorm_prod_sq, New.Filling.isMulLeftInvariant_haar_inv, New.Filling.star_neg_inv_deltaE}
\lean{New.Filling.IsFillingData.levelUnit_eq, New.Filling.IsFillingData.psi_eq, New.Filling.IsFillingData.toIsLargeLatticeData}

\begin{lemma}[The place $E_T$]\label{lem:place-T}
Let $T$ be finite and stable under conjugation.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For finitely many nonzero elements of $E$ there is such a $T$ off which they are units and off which $M^{-1}$, $N^{-1}$ and the lattice basis with its inverse are integral; every finite adele is
integral off all sufficiently large $T$.
\item A finite adelic point is integral, respectively integral and congruent to $1$ modulo an idele $u$ with $u^{-1}$ integral off $T$, exactly when it is integral off $T$ and its component at $T$ is so.
\item The integers $\OO_T$ are self-dual for the character $x\mapsto\psi_{\rm f}(-x/\varpi)$ read at $T$, which is trivial on traces; there is a Haar measure on the skew elements of mass $1$ on the integral ones,
the unitary group $G_T$ is unimodular, and the generalised index of $x\in E_T$ is at most the square of $\prod_{w\in T}(1+(\norm{x_w}^{-1}-1)^{1/2})$.
\item For $x$ with $x$, $x^{-1}$ integral off $T$, the square root of the modulus of its component at $T$ is $\prod_v\abs x_v^{-1}$ (the product formula); in particular the modulus of the component of $M$ is $(M^f)^{-2}$.
\end{enumerate}
\end{lemma}
\lean{New.Filling.eventually_mem_integralOff, New.Filling.exists_places_integralOff, New.Filling.mem_unitaryLevel_iff, New.Filling.mem_latticeStabilizer_iff, New.Filling.exists_isAddHaarMeasure_skewAdjoint, New.Filling.forall_charOnPlaces_mul_eq_one_iff, New.Filling.charOnPlaces_add_star, New.Filling.isMulLeftInvariant_haar_inv, New.Filling.ofReal_genIndex_le_enorm_prod_sq, New.Floors.IntegralPlace.modulus_evalPlaces_rpow_half, New.Filling.IsFillingData.modulus_levelUnit}

\begin{proof}
(a) It suffices that $T$ contain the finitely many places where the given adeles are not integral, together with their conjugates. (b) Integrality is a condition at each finite place, and it splits into the
condition at $T$ and the one off $T$; off $T$ the congruence modulo $u$ follows from integrality, as $u^{-1}$ is integral there. (c) Self-duality reduces by extension by zero to that of $\hat\OO_E$ for $\psi_{\rm f}(-\cdot/\varpi)$,
$\varpi$ generating the different; the character is trivial on traces because $\varpi$ is skew and $\psi_{\rm f}$ takes the same value at conjugate adeles. With $\iota^2=-1$ and $\tau+\bar\tau=1$ integral at $T$, the map
$(a,b)\mapsto\tau\iota a+b$ from pairs of skew elements onto $E_T$ takes the product of a Haar measure on the skew elements with itself to the Haar measure, and the integral skew elements to the integral elements.
An orthonormal basis over $\hat\OO_E$ identifies the adelic group with that of the standard form, whose measure is bi-invariant; pushing it forward from the points integral off $T$, each point at $T$ having
such a lift, shows that the inverse of a left Haar measure is left invariant. The bound for the index is checked place by place. (d) The inequality $[x]^{1/2}\le\prod_v\abs x_v$ for $x$ and for $x^{-1}$, integral off $T$,
gives equality; apply it to $M$ squared.
\end{proof}

\begin{theorem}[Orbit sums are Kloosterman sums]\label{thm:kloosterman}
Let the data be admissible and $T$ a finite set of finite places, stable under conjugation, off which $M^{-1}$, $N^{-1}$ and the lattice basis are integral.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The product $E_T$ is a finite place carrying a filling datum $F$ with $3\varrho+6$ further hyperbolic pairs and an orthonormal part of size $k-(6\varrho+13)$. Every point of $G_T$ is the
component at $T$ of a finite adelic point integral off $T$.
\item (Counting by measures.) Let $B$ be a subgroup of the finite adelic group and $\mu$ an s-finite measure on $G_T$, carried by the components at $T$ of the elements of $B$ integral off $T$
and right invariant under them. Then the order of the image of $B\cap K$ modulo $M$ times $\mu(K_T(M))$ is $\mu(K_T)$.
\item (Finite orbital integrals.) Let $Z$ be a group with $K_T(M)\le Z\le K_T$ and $W$ its \emph{Bessel vector}, with coordinates $W_a(y)=\chi_M(ya^{-1})$ at the cosets $a$ of $K_T(M)$ in $Z$. If
$ab^{-1}\in sK_T(M)$, then $\int_{G_T}W_a(y)\overline{W_b(x^{-1}y)}\,dy=\vol(K_T(M))\,\mathrm{Kl}(x,s)$.
\item (Orbit sums.) Let $\gamma=w_p\sigma$ with $\sigma\in G^{(\varrho)}(E)$, the inverses of the entries $p_a$ integral off $T$, and $h_c^{-1}\gamma h_{c'}$ integral off $T$. Let $x$ and $s$ be the components
at $T$ of $h_c^{-1}\gamma h_{c'}$ and of an integral point $k$ with reduction $\bar k$. Then
\[
  \mathcal A^U(c,\bar k,c';\gamma)=\mathrm{Kl}(x,s)\cdot\int_{G_\infty}W(y)\otimes W(\gamma^{-1}y)^*\,dy,
\]
with $W$ the full or the cut Bessel function at the infinite places.
\end{enumerate}
\end{theorem}
\lean{New.Filling.IsFillingData.card_reducedImage_mul_measure_congruenceSubgroup_eq, New.Floors.IntegralPlace.IsLargeLatticeData.besselOrbitalIntegral_besselVector_apply, New.Filling.IsFillingData.cosetAmplitude_eq_kloostermanSum_smul, New.Filling.IsFillingData.scaledOrbitalIntegral_smul_eq_cosetAmplitude, New.Filling.hasSum_besselOrbitalIntegral_cosetAmplitude, New.Filling.IsFillingData.mem_termsOver_iff, New.Filling.IsFillingData.exists_injective_mem_besselU_and_isIntegralOff, New.Filling.IsFillingData.extendedBesselChar_toPlaces_translateByClassReps, New.Filling.besselOrbitalIntegral_ratToInf_besselU_mul, New.Filling.IsFillingData.mem_principalLevel_iff, New.Filling.IsFillingData.reduction_eq_iff, New.Filling.IsFillingData.psi_simpleRootSum_eq_unipotentChar, New.Filling.IsFillingData.modulus_levelUnit, New.Filling.IsFillingData.unipotentOrder_mul_unipotentMass_eq_one, New.Floors.PlaceData.tsum_extendedBesselChar_mul_star_extendedBesselChar, New.Floors.PlaceData.inv_mul_mem_congruenceSubgroup_iff, New.Floors.PlaceData.unipotentCosets_eq_of_inv_mul_mem, New.Floors.PlaceData.exists_out_inv_mul_mem, New.Floors.IntegralPlace.extendedBesselChar_eq_of_inv_mul_mem, New.Filling.toPlaces_translateByClassReps_weylElem_mul, New.Filling.vectorOfLastEntry_evalPlaces}
\lean{New.integral_comp_quotientMk, New.inv_mul_out_coe_mem, New.Floors.PlaceData.inv_mul_out_mem, New.Floors.PlaceData.mem_unitaryLevel_one_of_inv_mul_mul_inv_mem}

\begin{proof}
(a) \emph{The datum.} In the lattice basis the Gram matrix of $X_0\perp Ez$ is integral with an integral inverse, over every
subring and so over $\OO_T$; hence the lattice of integral vectors at $T$ is unimodular. The Gram matrix of $X_0\perp Ez$ in the lattice basis splits at $T$ into $3\varrho+6$ further hyperbolic pairs and an orthonormal part of size $k-(6\varrho+13)$ (\cref{ss:finite-data}),
the subtraction being exact because $k$ is large. The rank conditions of a large datum hold because $k$ is large compared with $\varrho$ and with the degree of $E$, and the zeta value of $\OO_T$ is at most the global one
(\cref{ss:filling-data}); the character is that of \cref{lem:place-T}(c), and the modulus is the component of $M$. \emph{Lifting.} A point $y=1+z$ of $G_T$ has the lift $1+\phi(z)$, where $\phi$ extends each entry by zero;
the unitarity condition $z^*Jz+z^*J+Jz=0$ is preserved by $\phi$, and the lift is integral off $T$. If $y$ lies in $U_T$ or in $H_T$, so does the lift.
(b) Choose lifts $k_s\in B\cap K$ of the elements $s$ of the image of $B\cap K$ modulo $M$. Almost everywhere for $\mu$ the integral points at $T$ are the disjoint union of the cosets $K_T(M)k_s^{-1}$: a point of the support
of $\mu$ is the component of an element of $B$ integral off $T$, and if it is integral at $T$ it is integral (\cref{lem:place-T}(b)), hence lies in $B\cap K$ and in exactly one coset; by right invariance all the cosets have
measure $\mu(K_T(M))$.
(c) Put $yb$ for $y$; the integrand is then constant on the cosets $yK_T(M)$, because $\chi_M$ takes the same value at the points of a coset $yK_T(M)$ (it is $\psi(\sigma(u)/M)$ at $uk$ with $\sigma$ the sum of the entries at the
simple roots). For a left invariant measure and an open subgroup of finite volume, the integral of a function on the cosets is the volume of the subgroup times the sum over the cosets. In
$\sum_{y}\chi_M(ys^{-1})\overline{\chi_M(x^{-1}y)}$ a term is zero unless $yK_T(M)=usK_T(M)=xu'K_T(M)$ with $u$, $u'\in U_T$; these are unique modulo $U_T\cap K_T(M)$ (an integral $s$ normalises $K_T(M)$), and the value is
$\psi_U(u)\overline{\psi_U(u')}$. Hence $(u,u')\mapsto xu'K_T(M)$ is a bijection between the supports of the two sums that preserves the terms.
(d) \emph{Unfolding.} The group $U_c(M)\times U_{c'}(M)$ acts freely on the terms in $U\gamma U$, and each orbit contains one element $(r_w)^{-1}\gamma r'_{w'}$ for lists $r$, $r'$ of rational points of $U$, one in each coset $uU_c(M)$, $u'U_{c'}(M)$
for which $u^{-1}\gamma u'$ is a term; by \cref{prop:blocks}(b) the cutoffs may be replaced by the indicator of these representatives, so the orbit sum is the sum over the pairs of representatives giving a term of
the orbital integrals $\int W(y)\otimes W(\delta^{-1}y)^*dy$. \emph{Rational and local pairs.} By (a) and strong approximation, the translates $h_c^{-1}uh_c$ of the rational points $u$ of $U$ integral off $T$ match the cosets
$uU_c(M)$ with the cosets of $U_T\cap K_T(M)$ in $U_T$; in a term $u^{-1}\gamma u'$ over $(c,\bar k,c')$ the translates of $u$ and $u'$ are integral off $T$, and $(r_w)^{-1}\gamma r'_{w'}$ is a term over $(c,\bar k,c')$ exactly when
$w^{-1}xw'\in sK_T(M)$, by (b) of \cref{lem:place-T}. \emph{Phases.} For rational $u$, $u'$ of $U$, $J(u^{-1}\gamma u')=\psi_U(u)\overline{\psi_U(u')}J(\gamma)$ at infinity, the archimedean character of $U$ being, by the product formula for
$\psi$, the inverse of its finite part; and the finite Bessel function at the component at $T$ of the translate of $u$ is $\psi_U$ at the finite part of $u$, the character being trivial on the integral points off $T$ and
invariant under conjugation by $h_c$. Each pair therefore contributes $J(\gamma)$ times the term $\chi_M(w)\overline{\chi_M(w')}$ of the Kloosterman sum.
\end{proof}

\begin{corollary}[Orbit sums and the finite orbital integral]\label{cor:orbit-entry}
In the situation of \cref{thm:kloosterman}(d), let $K_T(M)\le Z\le K_T$, let $a$, $b$ be cosets of $K_T(M)$ in $Z$ with $k^{-1}ab^{-1}\in K_T(M)$, let $q$ and $l$ be the components at $T$ of $p$ and of $h_c^{-1}\sigma h_{c'}$, and let
$\kappa=\prod_{a<\varrho}\mathrm{mod}(q_a)^{e_a}$ be the head density. Then the entry $(a,b)$ of the scaled orbital integral of the Bessel vector of $Z$ at $w_ql^{-1}$, times $J(\gamma)$, is $\kappa\vol(K_T(M))$ times the
orbit sum $\mathcal A^U(c,\bar k,c';\gamma)$. Moreover the order of the reduction of $U(\hat\OO)$ modulo $M$ times the measure of $U_T\cap K_T(M)$ is $1$.
\end{corollary}
\lean{New.Filling.IsFillingData.unipotentOrder_mul_unipotentMass_eq_one, New.Filling.IsFillingData.scaledOrbitalIntegral_smul_eq_cosetAmplitude}

\begin{proof}
Both the entry at $T$ and the orbit sum contain the Kloosterman sum (\cref{thm:kloosterman}(c), (d)). For the last statement, by \cref{lem:place-T}(d) the floor $l<\varrho$ of $U_T\cap K_T(M)$ has volume $(M^f)^{-(2d_l+1)}$ with
$d_l=k+1+2(\varrho-l-1)$, and $\sum_{l<\varrho}(2d_l+1)=\varrho(2k+2\varrho+1)$, while the reduction of $U(\hat\OO)$ has $M^{f\varrho(2k+2\varrho+1)}$ elements (\cref{lem:reduced-groups}).
\end{proof}

\subsection{Siegel's formula as an upper bound}\label{ss:siegel-top}
For a hermitian matrix $\beta$ of size $k$ over $E$ and a function $f$ on the finite adelic vectors of rank $k$, the \emph{density} is $\delta(f,\beta)=\int_z\int_xf(x)\psi_{\rm f}(z(x^*x-\beta)/2)\,dx\,dz$, the
integral over the self-adjoint $z$. The \emph{Siegel constant} is
\[
  C_{\rm Sie}=\Bigl(\frac{\pi^k}{(k-1)!\,N^k}\Bigr)^f\abs{D_E}^{1/4}\vol(\hat\OO_E)^k,
\]
and the \emph{scaled Siegel constant} $C^\sharp_{\rm Sie}$ is $C_{\rm Sie}$ times the number of classes and the normalising factor of the local measures at $T$ (\cref{thm:siegel-top}(b)).
\lean{New.Filling.adelicFrequency, New.Filling.localFrequency, New.Filling.adelicFrequency_add, New.Filling.localFrequency_adelicFrequency_add, New.Filling.sub_adelicFrequency_mul_adeleOfLocal, New.Filling.ψf_adelicFrequency_mul, New.Filling.ψf_quadric_eq_mul, New.Filling.siegelConst, New.Filling.scaledSiegelConst, New.Filling.piNAt, New.Filling.piNAt_mul_star, New.Filling.x₀Part_mem_integralOff, New.Filling.orbitPoint_toPlaces_translateByClassReps}
\lean{New.Filling.continuous_adelicFrequency, New.Filling.continuous_localFrequency}

\begin{theorem}[Siegel's formula at a finite set of places]\label{thm:siegel-top}
Let the data be admissible, $T$ as in \cref{thm:kloosterman} and $F$ a filling datum at $T$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Densities.) Let $f$ be $\Psi\ge0$ at $T$ times the indicator of the vectors integral off $T$, with $\Psi$ continuous of compact support. Then $\delta(f,\beta)$ is the product of an integral
of Gauss sums of the standard lattice over the $z$ whose part $-\varpi z$ at $T$ is integral, and of the density of $\Psi$ at $T$; and
\[
  \abs{\delta(f,\beta)}\le(1+b^{-6})\vol(\hat\OO_E)^k\int_{y^*y=\beta}\Psi(y)\,d\mu_\beta(y),
\]
the integral over the sphere at $T$ for its fibre measure.
\item There is $D>0$ with $C^\sharp_{\rm Sie}=D\cdot\#\{\text{classes}\}\cdot C_{\rm Sie}$ and, for every $Z$ with $K_T(M)\le Z\le K_T$, $\mathrm{mr}(Z)\le\mu_H(K_T(M))\,\mu(K_T(M))^2\,[Z:K_T(M)]\,D$, where
$\mathrm{mr}(Z)=\mu(Z)\mu(K_T(M))/\mathrm{fl}^2$ is the \emph{normalised mass} and $\mathrm{fl}$ the mass of $U_T\cap K_T(M)$.
\item (Siegel's formula as an upper bound.) Let $\Psi\ge0$ have compact support at $T$ and be invariant under small translations and under the elements of $K_T(M)$ that fix all basis vectors
outside $X_0$. Let $\abs t_v>N$ at every infinite place. For pairs $(c,v)$ of a class and a rational vector $v$ of $X_0$ with $N(v^*v)=t\bar t-N^2$ and $x=h_c^{-1}v$ integral off $T$,
\begin{multline*}
  \sum_{(c,v)}\Psi\bigl(x-N^{-1}tz\bigr)\le(1+b^{-6})\,\#\{\text{classes}\}\,C_{\rm Sie}\prod_v(\abs t_v^2-N^2)^{k-1}\\
  \times\abs{\pi_N}_T^{-1}\int_{y^*y=(t\bar t-N^2)/N}\Psi(y-N^{-1}tz)\,d\mu(y).
\end{multline*}
\end{enumerate}
\end{theorem}
\lean{New.Filling.normDensity_indicator_eq_mul, New.Filling.IsFillingData.enorm_normDensity_le_mul_lintegral_normFiberMeasure, New.Filling.IsFillingData.exists_scaledSiegelConst_eq_and_massRatio_le, New.Filling.siegel_constant_eq, New.Filling.IsFillingData.siegel_sum_le_lintegral_sphere, New.Filling.hasCompactSupport_testFunction, New.Filling.IsFillingData.testFunction_mulVec, New.Filling.skewUnit_inv_mul_lastEntrySphereIndex_piNAt, New.Filling.IsFillingData.classes_eq_and_eq_of_inv_mul_mem_congruenceSubgroup}

\begin{proof}
(a) \emph{Splitting the frequency.} A skew frequency $b$ at $T$ becomes a self-adjoint finite adele $\tilde b$ by extension by zero and multiplication by $-\varpi^{-1}$, and the map $z\mapsto-\varpi z$ at $T$ is a left
inverse of $b\mapsto\tilde b$, compatibly with translations; the difference $z-\tilde b$ for $b$ the part of $-\varpi z$ at $T$ vanishes at $T$. With $\tau+\bar\tau=1$ at $T$, $\psi_{\rm f}(\tilde by/2)=\psi(\tau by_T)$ for the character
$\psi$ of the place $E_T$. \emph{Splitting the vector.} Write $x=y+w$ with $y$ the extension by zero of a vector at $T$ and $w$ an adelic vector integral at $T$. The phase $\psi_{\rm f}(\zeta(x^*x-\beta)/2)$, for
$\zeta=\tilde b+z'$ with $-\varpi z'$ integral at $T$, is the product of a phase off $T$ (in $w$ and $z'$) and a phase at $T$ (in $y$ and $b$): the values of the form at $x$ and $w$ differ only at $T$, and the cross term is
integral at $T$, so its phase is $1$. Integrating, $\delta(f,\beta)$ is the product of the integral over $z'$ of the Gauss sums of the standard lattice and of the density of $\Psi$ at $T$. \emph{The bound.} The
Gauss sums of the standard lattice, integrated over the self-adjoint $z'$ with $-\varpi z'$ integral at $T$, are bounded by $\vol(\hat\OO_E)^k$ times the ideal zeta sum of $\hat\OO_E$ at $\mu=3\varrho+4$, since
$2(\mu+1)\le k$; this zeta sum is at most $1+2^{-\varrho}\le1+b^{-6}$, by the Euler product bound of the proof of \cref{lem:sublattice-zeta}(c), now at $\varrho+2\varrho+4$
with $[E\,{:}\,\Q]\le2^{2\varrho}$. At $T$ Fourier inversion in the skew frequency turns the density of $\Psi$ into the
integral over the sphere $y^*y=\beta$ for its fibre measure.

(b) In $\mathrm{mr}(Z)=\mu(Z)\mu(K_T(M))/\mathrm{fl}^2$ cover $Z$ by its $[Z:K_T(M)]$ cosets of $K_T(M)$, so $\mu(Z)\le[Z:K_T(M)]\mu(K_T(M))$, and use $o\cdot\mathrm{fl}=1$ for the order $o$ of the reduction of the unipotent group
(\cref{cor:orbit-entry}). Take $D=\#\bar R_0\,o=\#\bar H\,o^2$; the first identity is the definition of $C^\sharp_{\rm Sie}$. For the measure $\mu_H$ of $H$, the integral points have mass $1$, and by \cref{thm:kloosterman}(b) the
group $K_T(M)\cap H$ has index $\#\bar H$ in them, so $\#\bar H\,\mu_H(K_T(M))=1$; hence $\mathrm{fl}^{-2}=o^2=D\,\mu_H(K_T(M))$.

(c) \emph{The test function.} Let $f$ be the function on adelic vectors of $X_0$ that is $\Psi(x-N^{-1}tz)$ at $T$, in the lattice basis, times the indicator of the vectors integral off $T$. It has compact support (a vector
in the support is an integral vector plus the extension by zero of its part at $T$, read off the support of $\Psi$), and it is invariant under the level of the finite adelic unitary group of $X_0$, because at $T$ an
element of the level acts on the vectors with last entry $t$ as an element of $H\cap K_T(M)$. \emph{Siegel--Weil.} By the Siegel--Weil formula for the definite space $X_0$ (\cref{thm:B-siegel-formula}), the class sum of $f$ at
$\beta=(t\bar t-N^2)/N$ is the mass times the archimedean density $\prod_v\pi^k\beta_v^{k-1}/(k-1)!$ times $\delta(f,\beta)$. At the free level the stabilisers are trivial, so the weighted count of the class sum is the plain
count of the pairs $(c,v)$; each pair of the sum has norm $\beta$ and is integral off $T$, so it is a term of the class sum. The bound of (a), the evaluation of the class sum of $1$ (the number of classes), the product
formula for $N=\pi_N\bar\pi_N$, which gives the modulus of $\pi_N$ at $T$ as a power of $N^{-1}$, and the expansion of $C_{\rm Sie}$ and $\beta_v=(\abs t_v^2-N^2)/N$ give the claim.
\end{proof}

The \emph{fibre pairing} of two heads $\omega$, $\omega'$ at $T$ is the integral over $H\cap G^{(\varrho)}$, the fixer of all basis vectors outside $X_0$, of the product of the scaled orbital integrals of the
Bessel vector of $Z$ at $w_\omega l^{-1}$ and $w_{\omega'}l^{-1}$; it is a function of $e=l^{-1}z$, and its integral over the vectors $e$ with $h(z,e)=t$ is the \emph{density at the last entry}
$J_{\rm last}(\omega,\omega';t)$ (\cref{ss:top-floor}).
\lean{New.Floors.PlaceData.fiberPairing, New.Floors.PlaceData.lastEntryDensity, New.Floors.PlaceData.scaledOrbitalIntegral, New.Floors.PlaceData.headDensity}

\begin{lemma}[Classes over one point]\label{lem:classes-point}
Let $F$ be a filling datum at $T$ and $K_T(M)\le Z\le K_T$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\gamma_1$, $\gamma_2$ be rational in the floor group with the same product $h(z,\gamma z)$ and the same part in $X_0$ of $\gamma z$, and let their left classes agree. If their translates by the class representatives
are integral off $T$ and lie in one coset of $K_T(M)$ at $T$, then $\gamma_1=\gamma_2$ and the right classes agree.
\item Let the heads $a_p$ have entries below $\varrho$ that are units off $T$, let $R$ be the Gram matrix of the tensors $\rho_p\int W(y)\otimes W((w_p\gamma)^{-1}y)^*dy$, and let $\rho_p$ times the head density be the same number $w$ for all
$p$. For integral $n_i$ in $Z$ at $T$ with distinct reductions $s_i$, the squared norms of $\sum_p\mathcal A^U(c,s_i,c';w_p\gamma)$, times $w^2$, $[Z:K_T(M)]$ and $\mu(K_T(M))^2$, add up to at most the sum against $R$ of the
pairings of the scaled orbital integrals at $T$ of two heads, at $g^{-1}$ for $g$ the component of $h_c^{-1}\gamma h_{c'}$.
\item If moreover $R$ is positive semidefinite, the classes $(c'_i,\bar n_i,\gamma_i)$ are distinct, the translates send $z$ to one point $e$ at $T$, and the left class, $h(z,\gamma_iz)$ and the part in $X_0$ of $\gamma_iz$
are the same for all $i$, then the squared norms of the class sums, times $w^2\mu_H(K_T(M))\mu(K_T(M))^2[Z:K_T(M)]$, add up to at most the real part of $\sum_{p,q}R_{pq}\,\mathrm{fp}(\omega_p,\omega_q;e)$.
\end{enumerate}
\end{lemma}
\lean{New.Filling.IsFillingData.classes_eq_and_eq_of_inv_mul_mem_congruenceSubgroup, New.Filling.IsFillingData.sum_sq_norm_sum_cosetAmplitude_le_headSumNormSq, New.Filling.IsFillingData.mul_sum_norm_sum_cosetAmplitude_sq_le_fiberPairing, New.Filling.orbitPoint_toPlaces_translateByClassReps, New.Filling.IsFillingData.exists_step_sum_fiberPairing}

\begin{proof}
(a) $\gamma_1^{-1}$ and $\gamma_2^{-1}$ give the same point $\gamma^{-1}z$, so $\gamma_1^{-1}\gamma_2$ fixes $z$ as well as the hyperbolic planes, hence lies in the floor group of level $\varrho+1$; its translate lies in the principal level,
which forces the right classes to agree and makes it unipotent with trivial part in the definite unitary group, hence trivial. (b) By \cref{cor:orbit-entry}, the entry $(b,A_ib)$ of the sum over the heads of the scaled
orbital integrals at $T$, with $A_ib$ the coset of $n_i^{-1}b$, is $w\mu(K_T(M))$ times the class sum at the reduction $s_i$; these entries are distinct as the $s_i$ are, and the sum against $R$ of the pairings of two heads is
the squared norm of the vector of all entries. (c) Group the classes by the pair of the right class and the rational element, and bound each group by (b); by (a) different pairs have positions in different cosets
of $K_T(M)$. Integrating over $H\cap G^{(\varrho)}$ and dividing by its measure of $K_T(M)$ turns the sum over the cosets into the fibre pairing at $e$.
\end{proof}

\begin{theorem}[Siegel's step]\label{thm:siegel-step}
Let the data be admissible, $T$ and $F$ as in \cref{thm:siegel-top}, and $Z$ a group with $K_T(M)\le Z\le K_T$. Let heads $a_p$, $p\in J$, have entries below $\varrho$ that are units off $T$
and last entry $t$ with $\abs t_v>N$ at every infinite place. Let $(c_i,\bar n_i,c'_i,\gamma_i)$, $i\in j$, be distinct, with $\gamma_i\in G^{(\varrho)}(E)$, $h(z,\gamma_iz)=t$, $h_{c_i}^{-1}\gamma_ih_{c'_i}$ integral off $T$ and
$n_i\in Z$ at $T$. Let $R$ be, for every $i$, the Gram matrix of the tensors $\rho_p\int W(y)\otimes W((w_p\gamma_i)^{-1}y)^*dy$, and let $\rho_p$ times the head density at $T$ be $r\sqrt G$ with
$G=\prod_v(\abs t_v^2-N^2)^{k-1}$. Then
\[
  r^2\sum_i\Bigl\|\sum_p\mathcal A^U(c_i,\bar n_i,c'_i;w_p\gamma_i)\Bigr\|^2\le(1+b^{-6})\,C^\sharp_{\rm Sie}\,\re\sum_{p,q}R_{pq}\,\frac{J_{\rm last}(a_p,a_q;t)}{\mathrm{mr}(Z)}.
\]
\end{theorem}
\lean{New.Filling.IsFillingData.sum_mul_norm_sum_cosetAmplitude_sq_le_lastEntryDensity, New.Filling.IsFillingData.mul_sum_norm_sum_cosetAmplitude_sq_le_fiberPairing, New.Filling.IsFillingData.sum_sq_norm_sum_cosetAmplitude_le_headSumNormSq, New.Filling.IsFillingData.exists_step_sum_fiberPairing}

\begin{proof}
Group the classes by the point $g_i$ of Siegel's sum, the left class and the part in $X_0$ of $\gamma_iz$. The translate of a term by the class representatives moves $z$ to the vector $x_i-N^{-1}tz$ with last entry $t$ over $g_i$
(\cref{lem:weyl-norm}(b)), which has norm $(t\bar t-N^2)/N$ and is integral off $T$. \emph{One point.} By \cref{prop:top-floor}(c) the positive part of the real part of $\sum_{p,q}R_{pq}\mathrm{fp}(\omega_p,\omega_q;\cdot)$ agrees on the top
quadric with a function $\Psi\ge0$ of compact support, invariant under small translations and under $H\cap K_T(M)$; by \cref{lem:classes-point}(c) its value at the point over $g_i$ bounds the classes there, times
$w^2\mu_H(K_T(M))\mu(K_T(M))^2[Z:K_T(M)]$ with $w=r\sqrt G$. \emph{Summing the points.} Siegel's formula (\cref{thm:siegel-top}(c)) bounds the sum of $\Psi$ over the points by $(1+b^{-6})n_XC_{\rm Sie}G\abs{\pi_N}_T^{-1}$ times the
integral of $\Psi$ over the sphere of $t$; almost every point of the sphere lies on the top quadric, where $\Psi$ is the real part of the sum of the fibre pairings, and by \cref{prop:top-floor}(a) the normalised integral over the
sphere is $\re\sum_{p,q}R_{pq}J_{\rm last}(a_p,a_q;t)$. \emph{Constants.} Dividing by $w^2\mu_H(K_T(M))\mu(K_T(M))^2[Z:K_T(M)]\ge w^2\mathrm{mr}(Z)/D$ (\cref{thm:siegel-top}(b)) and using $C^\sharp_{\rm Sie}=Dn_XC_{\rm Sie}$, the factor $G$ cancels against
$w^2=r^2G$.
\end{proof}

\subsection{Sieve systems}\label{ss:sieve-systems}
Let $C$ be a ring with a measure (a place, or a product of places), $u\colon C\to U$ a map to entries, $\psi$ a character of $C$ with $\psi(0)=1$, and $n\ge0$. A \emph{head} is a sequence of
entries. A \emph{sieve system} of length $n$ consists of forms $J_i(p,q)$, $0\le i\le n+1$, on pairs of heads, weights $\Lambda_i(p)\ge0$, a decay $\beta(\xi)\ge0$ for units $\xi$ and a mass bound $B_0$, such that:
\begin{enumerate}[label=\textup{(S\arabic*)}]
\item for $i\le n$, after giving both heads the entry $u(c)$ at position $i$, $c\mapsto\psi(\xi c)J_{i+1}$ is integrable; for $\xi=0$ its integral is $J_i(p,q)$, and for a unit $\xi$ its modulus is at
most $\beta(\xi)\Lambda_i(p)\Lambda_i(q)$;
\item for $i<n$, if the heads have entries $u(c)$, $u(c')$ at position $i$ and $\xi=\iota(c)-\iota(c')$ is a unit, then $\abs{J_{i+1}(p,q)}\le\beta(\xi)\Lambda_{i+1}(p)\Lambda_{i+1}(q)$;
\item the top form $J_{n+1}$ is continuous, and positive semidefinite on heads with a common entry at position $n$;
\item $\abs{J_0}\le B_0$.
\end{enumerate}
At a real place, $\beta(\xi)=\Theta\,b^{2000n^9}\ell_{k-n^7}(1/\abs\xi)$ with $\ell_j(r)=r^j\min(1,r)^6$, $\Theta$ the scaled volume ratio of the shape, and the weights are $\max(1,\abs\delta^{-1})^{n^6}$ over the
products $\delta=p_0\cdots p_l$, $l<j$, if these have modulus at most $b^{60n^2}$, and $0$ otherwise.
\lean{New.SieveSystem, New.dampedPower, New.headWeight, New.headWeight_nonneg, New.headAt, New.HasLocalBounds, New.Shape.scaledVolumeRatio}
\lean{New.SieveSystem.continuous, New.SieveSystem.integrable_and_integral_update, New.SieveSystem.norm_bot_le, New.SieveSystem.norm_le_of_isUnit_sub, New.SieveSystem.posSemidef, New.SieveSystem.psi_zero}

\begin{proposition}[Products, positivity, semicontinuity]\label{prop:sieve-products}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Finitely many sieve systems on $\C$, indexed by a finite set $\tau$, and one sieve system on $C$ have a product, which is a sieve system on $\C^\tau\times C$. Its forms, characters,
weights and bounds are the products of those of the factors, each factor read on the components of the heads.
\item Sum the forms $J_{i+1}$ over all pairs of heads from one finite family, with a common entry at position $i\le n$. The sum is integrable in the common entry, its integral is the sum of the
$J_i$, and its twisted integrals are bounded by $\beta(\xi)$ and the squared sums of the weights.
\item Such a sum of top forms against a positive semidefinite matrix is nonnegative, and its real part is lower semicontinuous in a parameter at each point at which the heads are continuous.
\end{enumerate}
\end{proposition}
\lean{New.SieveSystem.pi, New.norm_prod_mul_le_prod_mul, New.posSemidef_prod_mul, New.SieveSystem.integrable_mul_update, New.SieveSystem.integrable_update, New.SieveSystem.integral_update, New.SieveSystem.norm_integral_mul_update_le, New.SieveSystem.integrable_sum_update, New.SieveSystem.integral_sum_update, New.SieveSystem.norm_integral_mul_sum_update_le, New.SieveSystem.integrable_and_integral_sum_update, New.SieveSystem.sum_nonneg, New.SieveSystem.lowerSemicontinuousAt_sum, New.SieveSystem.sum_nonneg_and_lowerSemicontinuousAt}

\begin{proof}
(a) Everything is checked factor by factor. (S1): for heads in the product, the integrand over a common entry $c=(c_v,c_C)$ is the product of the integrands of the factors, each integrable, and Fubini on the product measure
factors the integral, at $\xi=0$ into the product of the $J_i$ and at a unit $\xi$ into a product bounded by $\prod_v\beta_v(\xi_v)\Lambda_{i,v}\Lambda_{i,v}\cdot\beta_C(\xi_C)\Lambda_{i,C}\Lambda_{i,C}$, since $\abs{\prod_va_v\cdot a}\le\prod_v\abs{a_v}\abs a$. (S3): the
entrywise (Hadamard) product of positive semidefinite kernels is positive semidefinite (Schur's product theorem), and a product of continuous functions is continuous. (S2) and (S4) are products of the local bounds.
(b) Integrability and the integral follow from (S1) by linearity of the finite sum; for the twisted integral, $\abs{\sum_{p,q}\int\psi(\xi c)J_{i+1}}\le\beta(\xi)\sum_{p,q}\Lambda_i(p)\Lambda_i(q)=\beta(\xi)(\sum_p\Lambda_i(p))^2$.
(c) \emph{Positivity}, by descent on $i$: at $i=n$ the sum is the value of a positive semidefinite form at $(1,\dots,1)$, by (S3); below, by (S1) it is the integral over a common next entry of the sums for $i+1$, which are
nonnegative. \emph{Semicontinuity}, again by descent: at $i=n$ the sum is continuous in the parameter wherever the heads are, by (S3); below, it is the integral over a common next entry of nonnegative functions that are
lower semicontinuous in the parameter, and Fatou's lemma gives lower semicontinuity of the integral.
\end{proof}

\begin{proposition}[Finite sieve system]\label{prop:finite-sieve}
Let the data be admissible, $F$ a filling datum at $T$ with $M^{-1}$ integral off $T$, $S_g$ a set of chosen places above $p_0$ and $d_w$ nonzero vectors as in the definition of the fixer. There is a
group $Z$ with $K_T(M)\le Z\le K_T$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $Z$ contains the component at $T$ of every integral element whose reduction lies in $\mathrm{fixer}(S_g,d)$;
\item the floor forms $J_j=\mathcal I_j/\mathrm{mr}(Z)$ of the Bessel vector of $Z$ for $j\le\varrho$ (\cref{ss:floor-forms}), followed by $J_{\varrho+1}=J_{\rm last}/\mathrm{mr}(Z)$ at the prime above $N$,
form a sieve system at $T$ for the character of the data, the decay $\xi\mapsto[\OO_T:\xi\OO_T]^{(k-n^7)/2}[\OO_T:\OO_T\cap\xi^{-1}\OO_T]^{-3}b^{n^9f}$, the weights with exponent $n^6$, and
$\abs{J_0}\le(1+b^{-6})b^{-6k\#S_g}$.
\end{enumerate}
\end{proposition}
\lean{New.Filling.IsFillingData.exists_intermediateGroup_sieveSystem, New.Filling.IsFillingData.exists_intermediateGroup_norm_floorForm_div_le, New.Filling.IsFillingData.massIntegral_full_le, New.Filling.norm_div_massRatio_le, New.Filling.IsFillingData.norm_floorForm_div_massRatio_le, New.Filling.IsFillingData.enorm_floorForm_zero_mul_le, New.Filling.IsFillingData.norm_floorForm_zero_div_massRatio_le, New.Filling.IsFillingData.posSemidef_lastEntryDensity, New.Filling.two_mul_M_pow_sq_pow_le, New.Filling.frequencyDecay, New.finHeadWeight}

\begin{proof}
Take $Z$ from \cref{prop:fixed-lines}, so that (a) holds and $\kappa(Z)\vol(K_T)b^{6k\#S_g}\le\kappa(K_T)\vol(Z)$ for the mass integral $\kappa(Z)=\int\abs{\int_Z\chi_M(yxy^{-1})dy}^2dx$. \emph{Descent.} For $j<\varrho$ floor $j$ is
the integral of floor $j+1$ over a common entry (\cref{thm:floor-descent}(b)), and at the top the integral of $J_{\rm last}$ over a common last entry is $\mathcal I_\varrho$ (\cref{prop:top-floor}(d)); the same integrals twisted by
$\psi(\xi c)$ are the floor forms with the weight $\psi(\xi Z_{jj})$. \emph{Decay.} By \cref{thm:finite-decay}, with $t=k-n^7$ and $K'=n^6$, both the twisted integrals and the forms at heads with entries whose frequency
$\xi=M^{-1}(p_i^{-1}-q_i^{-1})$ is a unit are at most $\mathrm{mr}(Z)$ times $[\OO_T:\xi\OO_T]^{(k-n^7)/2}[\OO_T:\OO_T\cap\xi^{-1}\OO_T]^{-6}(2/\abs M_T)^{n^6}$ times the finite head weights; the modulus of the level is $(M^f)^{-2}$
(\cref{lem:place-T}(d)), and $(2(M^f)^2)^{n^6}\le b^{n^9f}$ because $M\le b^{23}$; the decay keeps only the third power of the index of the denominator. \emph{Top.} $J_{\rm last}$ is continuous, and positive semidefinite on heads with a
common last entry, by \cref{prop:top-floor}(d). \emph{Mass.} $\mathcal I_0$ of the Bessel vector of $Z$, times $\mathrm{fl}^2$, is at most $\kappa(Z)$, both being integrals of $\abs{k_0}^2$ up to the factor $\mathrm{fl}^2$
(\cref{thm:floor-descent}(c)). The mass integral of the full group is at most $\vol(K_T)\vol(K_T(M))(1+b^{-6})$ by \cref{thm:finite-mass} with $Z=K_T$, $Q=2$ and $t=n$, since $\vol(K_T)\le1+2^{-n}$ and $2^{-n}+2^{-n}=2^{-\varrho}\le b^{-6}$.
Hence
\[
  \abs{J_0}\le\frac{\kappa(Z)}{\vol(Z)\vol(K_T(M))}\le\frac{\kappa(K_T)}{\vol(K_T)\vol(K_T(M))\,b^{6k\#S_g}}\le(1+b^{-6})\,b^{-6k\#S_g}.
\]
\end{proof}

\subsection{Poisson summation and the sieve}\label{ss:sieve}
For $\nu\in E$ write $[\nu]_v=\max(1,\abs\nu_v)^2$ at an infinite place and $[\nu]_{\rm f}$ for the norm of the denominator ideal of $\nu$. The \emph{constant of Poisson summation} in the entry $a$ is
$c_a=\vol(\hat\OO_E)/\prod_v\kappa_{v,a}^2$, with the squared frame scales $\kappa_{v,a}=\abs{\kappa_v}^{2(\varrho-a)}/N$ ($\kappa_v$ as in \cref{ss:filling-data}) at the infinite places.
\lean{New.denominator, New.mem_denominator, New.sum_absNorm_inv_sq_le, New.squareCorner, New.squareIndex, New.Filling.poissonConst, New.Filling.poissonConst_nonneg, New.Filling.frameScaleSq, New.Filling.ratPoint, New.Filling.charOnPlaces, New.Filling.globalChar, New.Filling.GlobalHead, New.Filling.unitOrOneAtPlaces, New.Filling.IsGlobalSieveSystem, New.Filling.BoundsDecay, New.Filling.scaledEntry, New.Filling.scaledHead, New.Filling.entryDensity, New.Filling.densitySum, New.Filling.decayConst, New.Filling.headProduct, New.Filling.globalWeight}

\begin{proposition}[Frequencies and one-sided Poisson summation]\label{prop:poisson}
Let $E$ be totally complex with $f$ infinite places.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every finite $X\subset E$, $\sum_{\nu\in X}\prod_v[\nu]_v^{-3}[\nu]_{\rm f}^{-3}\le(64\cdot38\,e^4)^f$.
\item For a finite set $X$ of nonzero $T$-integers and $\norm{c_v}^{-1}\le\abs{x_v}\le B$, $B\ge1$, the sum over $y\in X$ of the product of the decay factors at the infinite places and at $T$ is at most
$\prod_v\bigl(\abs{x_v}^k(bB^2)^3\bigr)$.
\item (One-sided Poisson summation.) Let $V$ be a set of $T$-integers, read at the infinite places scaled by $r_v>0$, and let $F\ge0$ be integrable and lower semicontinuous at these points, with Fourier transform at
each unit $\xi$ of modulus at most $\beta(\xi)M_0$. If $\varepsilon$ bounds the finite sums of $\beta$ over the nonzero $T$-integers, scaled by $2\pi i/(\varpi_vr_v)$, then
$\sum_{x\in V}F(x)\le\vol(\hat\OO_E)\prod_vr_v^{-2}\,(\varepsilon M_0+\int F)$.
\end{enumerate}
\end{proposition}
\lean{New.sum_height_inv_cube_le, New.Filling.sum_frequencies_le, New.Filling.frequency_term_le, New.Filling.sum_ratPoint_le_mul_add_integral_of_fourier_le, New.Filling.absNorm_denominator_le, New.Filling.measurePreserving_scale_evalPlaces, New.Filling.mem_ratIntegralOff_of_transform_ne_zero, New.Filling.extendToAdeles, New.Filling.integrable_extendToAdeles, New.Filling.lowerSemicontinuousAt_extendToAdeles, New.Filling.integral_stdAddChar_mul_extendToAdeles, New.exists_coset_label, New.sum_coset_weight_le, New.sum_weight_filter_denominator_eq_le}
\lean{New.denominator, New.mem_denominator, New.denominator_ne_bot, New.exists_mem_algebraMap_eq_mul, New.sum_absNorm_inv_sq_le, New.squareCorner, New.squareIndex, New.norm_lt_one_of_abs_lt, New.norm_sub_lt_one_of_squareIndex_eq, New.squareIndex_squareCorner, New.weight_le_weight_corner, New.pairwise_half_le_norm_squareCorner_sub, New.sum_weight_corner_le}

\begin{proof}
(a) \emph{Squares.} Cover $\C$ by the half-open squares of side $\frac12$ with corners $m/2$, $m\in\Z[i]$; two points of one square are at distance less than $1$, distinct corners at distance at least $\frac12$, and the weight
$\max(1,\abs w)^{-6}$ of a point is at most $64$ times that of the lower left corner of its square. The corners are $\frac12$-separated, so by packing their weights add up to at most $38$. \emph{Cosets.} If two elements of $X$
differ by an algebraic integer, a product over the places of squares of side $\frac12$ holds at most one of them, since the product of the absolute values of a nonzero algebraic integer is at least $1$; so the
archimedean weights $\prod_v\max(1,\abs\nu_v)^{-6}$ of such a set add up to at most $(64\cdot38)^f$. \emph{Denominators.} The numbers with a given denominator $\mathfrak b$ lie in $\mathrm N\mathfrak b$ cosets of $\OO_E$: with
$(a)=\mathfrak b\mathfrak c$, multiplication by $a$ maps them into $\mathfrak c$ and $\OO_E$ onto $(a)$, and $\mathfrak c/(a)$ has $\mathrm N\mathfrak b$ elements. Hence the sum is at most $(64\cdot38)^f\sum_{\mathfrak b}\mathrm N\mathfrak b\cdot\mathrm N\mathfrak b^{-3}$, and
$\sum_{\mathfrak b}\mathrm N\mathfrak b^{-2}\le\zeta_E(2)\le e^{2[E\,{:}\,\Q]}=e^{4f}$, by the Euler product with all coefficients $1$.
(b) Let $y\ne0$ be integral off $T$ and $r_v=\abs{c_vy}_v^{-1}$. The decay factor at $v$ is $r_v^k\min(1,r_v)^6$, and that at $T$ is $[\OO_T:y\OO_T]^{k/2}[\OO_T:\OO_T\cap y^{-1}\OO_T]^{-3}$. By the product formula, as $y$ is integral off $T$,
$[\OO_T:y\OO_T]\le\prod_v\abs y_v^2$, so $\prod_vr_v^k\,[\OO_T:y\OO_T]^{k/2}\le\prod_v\abs{c_v}^{-k}\le\prod_v\abs{x_v}^k$; and $\min(1,r_v)\le B\max(1,\abs y_v)^{-1}$, while the norm of the denominator of $y$ is at most
$[\OO_T:\OO_T\cap y^{-1}\OO_T]$. Hence the product of the decay factors is at most $\prod_v(\abs{x_v}^kB^6)$ times $\prod_v[y]_v^{-3}[y]_{\rm f}^{-3}$, and (a) with $64\cdot38\,e^4\le b^3$ gives the bound.
(c) Extend $F$ to the adeles: $G$ reads $F$ after scaling by $r$ at the infinite places and projecting to $T$ on the adeles integral off $T$, and is $0$ elsewhere. It is integrable, lower semicontinuous at the diagonal images
of the points of $V$, and invariant under the integral finite adeles that vanish at $T$. Scaling by $r$ at infinity and projecting to $T$ takes the measure on the adeles integral off $T$ to $\vol(\hat\OO_E)/\prod_vr_v^2$
times the product measure, the scaling having determinant $\prod_vr_v^2$. By Poisson summation for the lattice $E$ in $\Ad_E$, in its one-sided form for nonnegative lower semicontinuous integrable functions (approximate
$G$ from below by continuous functions of compact support), $\sum_{x\in E}G(x)\le\sum_{y\in E}\abs{\hat G(y/\varpi)}$, the dual lattice of $E$ being $\varpi^{-1}E$ for the standard character. By the invariance, $\hat G(y/\varpi)=0$ unless $y$ is a
$T$-integer (translation multiplies the transform by a value of the character, these values must be $1$, and $\hat\OO_E$ is its own dual); for a $T$-integer, $\abs{\hat G(y/\varpi)}=\vol(\hat\OO_E)\prod_vr_v^{-2}$ times the modulus of the
transform of $F$ at the point given by $y$ and the scales $2\pi i/(\varpi_vr_v)$. The term at $y=0$ is $\vol(\hat\OO_E)\prod_vr_v^{-2}\int F$, and the others are at most $\vol(\hat\OO_E)\prod_vr_v^{-2}\beta(\xi)M_0$, whose sum over the finitely many
relevant frequencies is at most $\varepsilon M_0$.
\end{proof}

For a head $p$ of length $i\le\varrho$ with entries in a finite set $A$ of units integral off $T$ together with their inverses, the \emph{global weight} is the product over the partial products $\delta=p_0\cdots p_l$, $l<i$, of
$\max(1,\norm{c_{l,v}\delta}_v^{-1})^{n^6}$ at each infinite place (or $0$ if $\norm{c_{l,v}\delta}_v>b^{60n^2}$) and of $[\OO_T:\delta\OO_T]^{n^6/2}$ at $T$ (or $0$ if $\delta\notin\OO_T$), where $c_{l,v}$ is the product of the squared scales of the
first $l+1$ entries.
\lean{New.Filling.headProduct_ne_zero, New.Filling.headProduct_mem_ratIntegralOff, New.Filling.headProduct_injective, New.Filling.prod_max_inv_norm_mul_sqrt_genIndex_le, New.Filling.inv_norm_prod_frameScaleSq_le, New.Filling.globalWeight_scaledHead, New.Filling.isIntegral_headProduct_and_norm_le, New.Filling.globalWeight_scaledHead_le, New.Filling.sum_globalWeight_le, New.Filling.one_le_pow_mul_prod_poissonConst, New.Filling.sq_sum_globalWeight_le, New.Filling.boundsDecay_prod, New.Filling.frameScaleSq_le_realM_pow, New.Filling.prod_abs_realM}

\begin{lemma}[Weights and decay]\label{lem:sieve-weights}
Let the data be admissible and $i\le\varrho$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the global weight of $p$ is nonzero, the partial products are integers of $E$ of modulus at most $b^{120n^2}$ at every infinite place; the weight is at most $b^{120n^8fi}$, and a head is determined by its partial
products.
\item The weights of the heads of length $i$ add up to at most $b^{130n^9f}$, and the square of the sum is at most $b^{400n^9f}\prod_{a<i}c_a$.
\item $\prod_v\abs{\kappa_v}=(M\,\mathrm{rd}_E/(2\pi))^f$, and the sums of the decay over nonzero $T$-integers, at all scales $c_v/\kappa_{v,a}$ with $\norm{c_v}^{-1}\le\abs{\kappa_v}/M$, are at most $C_{\rm dec}\,b^{2002n^9f}$, with
$C_{\rm dec}=\prod_v\Theta\bigl(\abs{\kappa_v}^{2\varrho+1}/(MN)\bigr)^{k-n^7}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A nonzero weight forces $\delta\in\OO_T$ and, as $\delta$ is integral off $T$, $\delta$ integral; the archimedean condition and $\prod_{a\le l}\kappa_{v,a}^{-1}\le b^{60n^2}$ (from $N\le b^{60n}$ and $\abs{\kappa_v}\ge1$) give $\abs\delta_v\le b^{120n^2}$. By the
product formula, $\prod_v\max(1,\norm{c_v\delta}^{-1})\cdot[\OO_T:\delta\OO_T]^{1/2}\le R^f$ when $R$ bounds $\abs\delta_v$ and $\norm{c_v}^{-1}$; with $R=b^{120n^2}$ each partial product contributes at most $(b^{120n^2})^{fn^6}$, and there are $i\le n$ of
them. The entry $p_j$ is the quotient of two consecutive partial products. (b) By (a) and \cref{lem:box-integral}(a) the heads with nonzero weight are at most $((1+2b^{120n^2})^{2f})^{i}$ in number, and each weighs at most
$b^{120n^8fi}$; the product is at most $b^{130n^9f}$. The constants of Poisson summation satisfy $\prod_{a<i}c_a\ge b^{-100n^2f}$, by $\kappa_{v,a}\le b^{46\varrho}$ and $\vol(\hat\OO_E)=(2/\mathrm{rd}_E)^f$; so the square $b^{260n^9f}$ is at most
$b^{400n^9f}\prod_{a<i}c_a$. (c) The square of $\prod_v\abs{\varpi}_v$ is the norm of the different, $\abs{D_E}=\mathrm{rd}_E^{2f}$. For the sums apply \cref{prop:poisson}(b) with $x_v=\kappa_v^{2\varrho+1}/(MN)$, for which $\norm{c_v/\kappa_{v,a}}^{-1}\le\abs{x_v}\le B$
with $B$ a power of $b$ of exponent $O(n)$; then $b^{2000n^9f}$ from the archimedean decay, $b^{n^9f}$ from the finite one and $(bB^2)^{3f}$ add up to at most $b^{2002n^9f}$, the factors $\Theta\abs{x_v}^{k-n^7}$ making up $C_{\rm dec}$.
\end{proof}

\begin{theorem}[The sieve]\label{thm:sieve}
Let the data be admissible, $U\subseteq A$ finite sets of units, and $M^{-1}$ and $t$, $t^{-1}$ for $t\in A$ integral off $T$. Let the forms $J_{T,i}$ at $T$ form a sieve system of length $\varrho$ with mass
bound $m_T$, and let them be multiplied by the forms of the Bessel systems at the infinite places (\cref{def:bessel-system}), whose mass bounds are $(1+b^{-10})/\deg_v$. Then the real part of the sum of
the products of the top forms over all pairs of heads with entries in $A$ and a common last entry in $U$ is at most
\[
  \Bigl(\prod_{a\le\varrho}c_a\Bigr)\Bigl(\prod_v\frac{1+b^{-10}}{\deg_v}\,m_T+b^{2403n^9f}C_{\rm dec}\Bigr),
\]
where $C_{\rm dec}=\prod_v\Theta\bigl(\abs{\kappa_v}^{2\varrho+1}/(MN)\bigr)^{k-n^7}$ is the constant of \cref{lem:sieve-weights}(c).
\end{theorem}
\lean{New.Filling.sieve, New.Filling.densitySum_le, New.Filling.densitySum_succ_le_mul_densitySum_add, New.Filling.densitySum_succ_le, New.Filling.re_le_of_last_entries_ne, New.Filling.re_sum_sum_le_densitySum_add, New.Filling.entryDensity_scaledEntry, New.Filling.scaledHead_snoc, New.Filling.entryDensity_nonneg, New.Filling.lowerSemicontinuousAt_entryDensity, New.Filling.boundsDecay_prod, New.Filling.headProduct_ne_zero, New.Filling.headProduct_mem_ratIntegralOff, New.Filling.headProduct_injective, New.Filling.isIntegral_headProduct_and_norm_le, New.Filling.globalWeight_scaledHead_le, New.Filling.sum_globalWeight_le, New.Filling.one_le_pow_mul_prod_poissonConst, New.Filling.sq_sum_globalWeight_le, New.Filling.frameScaleSq_le_realM_pow, New.Filling.prod_abs_realM, New.Filling.decayConst_nonneg}
\lean{New.Filling.selfDualChar_apply, New.Filling.charOnPlaces_evalPlaces, New.Filling.continuous_charOnPlaces, New.Filling.continuous_globalChar, New.Filling.coe_stdAddChar_apply, New.Filling.wave_two_pi_I_mul, New.Filling.stdAddChar_div_deltaE, New.Filling.extendToAdeles_of_mem, New.Filling.extendToAdeles_of_notMem, New.Filling.extendToAdeles_toAdele, New.Filling.extendToAdeles_sub_adeleOfLocal_add, New.Filling.prod_max_inv_norm_mul_sqrt_genIndex_le, New.Filling.inv_norm_prod_frameScaleSq_le, New.Filling.globalWeight_nonneg, New.Filling.globalWeight_scaledHead}

\begin{proof}
By \cref{prop:sieve-products}(a) the products form a sieve system over the infinite places and $T$, for the character $e^{c-\bar c}$ at the infinite places times the character of $T$, with mass bound
$B_0=\prod_v(1+b^{-10})\deg_v^{-1}m_T$, the global weights and the product of the decays. Write $\Sigma_i$ for the \emph{density sums}: $\Sigma_0$ is the real part of the mass, and for $i>0$ $\Sigma_i$ is the real part of the
sum over $t\in A$ of the sum of $J_i$ over the pairs of heads of length $i$ with entries in $A$ and common last entry $t$, read at the scaled entry $t$ (scaled at $v$ by $\kappa_{v,i-1}$). The sum in the theorem is at most
$\Sigma_{\varrho+1}$, the terms being nonnegative (\cref{prop:sieve-products}(c)).

\emph{Removing one entry.} Let $i\le\varrho$. The sum of $J_{i+1}$ over the pairs of heads of length $i$ at a common next entry $x$ is a nonnegative integrable function of $x$, lower semicontinuous at the scaled
rational points (\cref{prop:sieve-products}(b), (c)); its integral is the sum of $J_i$ over these pairs, and its transform at a unit $\xi$ is at most $\beta(\xi)$ times the squared sum $\Gamma_i$ of the weights. One-sided Poisson summation
(\cref{prop:poisson}(c)) with the scales $r_v=\kappa_{v,i}$ gives
\[
  \Sigma_{i+1}\le c_i\Bigl(\varepsilon\Gamma_i+\re\sum_{p,q}J_i(p,q)\Bigr),
\]
with $\varepsilon=C_{\rm dec}b^{2002n^9f}$ bounding the decay over the frequencies (\cref{lem:sieve-weights}(c), with $c_v=2\pi i/\varpi_v$, for which $\norm{c_v}^{-1}\le\abs{\kappa_v}/M$). In the sum over all pairs of heads of length $i\ge1$, the
pairs with equal last entries give $\Sigma_i$, and those with different last entries $t$, $s$ have the frequency $(1/t-1/s)/M$, a nonzero $T$-integer, so by (S2) each is at most the decay there times the two weights; their sum is
at most $\varepsilon\Gamma_i$ (\cref{lem:sieve-weights}(c) with $c_v=M$). Hence $\Sigma_{i+1}\le c_i(\Sigma_i+2\varepsilon\Gamma_i)$.

\emph{Induction.} With $\Gamma=b^{400n^9f}$ we have $\Gamma_i\le\Gamma\prod_{a<i}c_a$ (\cref{lem:sieve-weights}(b)), and induction on $i$ gives
\[
  \Sigma_i\le\Bigl(\prod_{a<i}c_a\Bigr)\bigl(B_0+2i\Gamma\varepsilon\bigr),\qquad i\le\varrho+1.
\]
At $i=\varrho+1$, $2(\varrho+1)\Gamma\varepsilon\le b^{n^9f}b^{400n^9f}b^{2002n^9f}C_{\rm dec}=b^{2403n^9f}C_{\rm dec}$, since $2(\varrho+1)\le k\le b$.
\end{proof}

\subsection{The main term}\label{ss:main-term-bound}
The \emph{normalising constant} $r$ is the product over the infinite places of $\sqrt{c_G}$ and the powers of the squared frame scales, divided by the number of Bessel coordinates, where
$c_G=\vol\U(k)^2/(\vol\U(k+2\varrho+1)\vol\U(k-1))$ is the open cell constant.
\lean{New.Filling.normalizingConst, New.Filling.normalizingConst_sq_pos, New.Shape.openCellConst, New.Filling.gramScalar_mul_headDensity}

\begin{lemma}[The constants of the main term]\label{lem:main-constants}
Let the data be admissible, $k=k'+1$, $w=\vol(\hat\OO_E)^n(\#I/\Lambda)^2/c_G^f$ with $\Lambda$ the product of the powers of the squared frame scales, and $u=b^{-1}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\prod_{a\le\varrho}c_a=r^2w$, and for a head with entries units off $T$ and last entry $t$ with $\abs t_v>N$, the product of the scalars of the normalised orbital integrals at the infinite places and of the head
density at $T$ is $r\bigl(\prod_v(\abs t_v^2-N^2)\bigr)^{(k-1)/2}$.
\item $C^\sharp_{\rm Sie}\,w\le(1+u^9)\mathcal D_{\rm main}\deg\,\nu^2$ and $C^\sharp_{\rm Sie}\,w\,C_{\rm dec}\le b^{n^9f}\#I\,\mathcal D_{\rm id}\nu^2$.
\item If $\#S_g\le f$, then
\[
  (1+u^6)C^\sharp_{\rm Sie}\prod_ac_a\Bigl(\prod_v\frac{1+u^{10}}{\deg_v}\cdot\frac{1+u^6}{b^{6k\#S_g}}+b^{2403n^9f}C_{\rm dec}\Bigr)\le r^2(1+u^4)\,b^{-6k\#S_g}\mathcal D_{\rm main}\nu^2.
\]
\end{enumerate}
\end{lemma}
\lean{New.Filling.one_add_inv_pow_ten_pow_le, New.Filling.one_add_pow_six_mul_add_pow_ten_le_one_add_pow_four}

\begin{proof}
(a) One factor $\kappa_{v,a}$ splits off each power in $\Lambda$, and the rest is the definition of $r$; for the head, the product formula cancels the entries of the head between the infinite places and $T$, and splitting off the
scale of the last frame vector in $r$ leaves $(\prod_v(\abs t_v^2-N^2))^{(k-1)/2}$. (b) The first is the bound for the scaled Siegel constant required by admissibility (\cref{prop:filling-admissible}), rewritten. For the second,
write $\mathrm{rd}_E=s^2$, $Q=Ms^2/(2\pi)$, so that $\prod_v\abs{\kappa_v}=Q^f$ and $\vol(\hat\OO_E)=(2/s^2)^f$. Apart from a common factor both sides are $f$th powers, of $A$ and of $b^{n^9}B$, and at one place $A$ is $B$ times
$(2/s^2)^{n+2\varrho^2}(s/s^{2\varrho})x^{-n^7}$ with $x=Q^{2\varrho+1}/(MN)$; these factors are at most $b^{n^9}$, as $2/s^2\le b$, $s/s^{2\varrho}\le1$ and $x^{-1}\le b^{23}b^{60n}$.
(c) The main part is at most $(1+u^9)^2(1+u^6)r^2b^{-6k\#S_g}\mathcal D_{\rm main}\nu^2$ by (a), (b) and $(1+u^{10})^f\le1+u^9$ (as $f\le b/1000$). The error part is at most $b^{2403n^9f}b^{n^9f}b^{2kf}\mathcal D_{\rm id}\nu^2r^2$, as $\#I\le b^{2kf}$;
since $k\ge512000n^9$ and $\#S_g\le f$, $2403n^9f+n^9f+2kf+10+6k\#S_g\le11kf$, and $b^{11kf}\mathcal D_{\rm id}\le\mathcal D_{\rm main}$ bounds the error by $u^{10}r^2b^{-6k\#S_g}\mathcal D_{\rm main}\nu^2$. Finally
$(1+u^6)\bigl((1+u^9)^2(1+u^6)+u^{10}\bigr)\le1+u^4$ for $0\le u\le10^{-3}$, all the powers on the left being at most $u^4/100$.
\end{proof}

\begin{theorem}[Main term]\label{thm:main-term}
Let $E$ carry Weil data, the filling data be admissible, $S_g$ a set of chosen places above $p_0$ and $d_w$ nonzero vectors.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Band limits.) Let $\sigma\in G^{(\varrho)}(E)$ have last frame product $t$. The product over the infinite places of the top forms of the Bessel systems at the heads $(p,t)$, $(q,t)$ is the
Gram matrix of the orbital integrals $\int W(y)\otimes W((w_p\sigma)^{-1}y)^*dy$ of the cut Bessel function, each weighted by
\[
  \prod_v\sqrt{c_G}\,(\abs{x_\varrho}^2-1)^{(k-1)/2}\abs I^{-1}\prod_{a<\varrho}\abs{x_a}^{k+1+2(\varrho-a-1)},
\]
with $x$ the scaled entries of the head at $v$.
\item For finitely many distinct $(c_i,\bar n_i,c'_i,\sigma_i)$ with $\sigma_i\in G^{(\varrho)}(E)$, last entries $t_i$ in a finite set of units off $T$ with $\abs{t_i}_v>N$, positions integral off $T$ and reductions in
$\mathrm{fixer}(S_g,d)$,
\[
  \sum_i\Bigl\|\sum_{p\in\mathcal T^\varrho}\mathcal A^U(c_i,\bar n_i,c'_i;w_p\sigma_i)\Bigr\|^2\le(1+b^{-4})\,b^{-6k\#S_g}\,\mathcal D_{\rm main}\,\nu^2.
\]
\item The link second moment of the terms with $\mathfrak g\ne0$ over the open elements of $\mathrm{fixer}(S_g,d)$ is at most $(1+b^{-4})b^{-6k\#S_g}\mathcal D_{\rm main}\nu^2$.
\end{enumerate}
\end{theorem}
\lean{New.Filling.linkSecondMoment_isOpenElement_le, New.Filling.sum_norm_sum_cosetAmplitude_sq_le, New.Filling.IsFillingData.mul_sum_norm_sum_cosetAmplitude_sq_le, New.Filling.prod_bandLimit_eq_gram, New.Filling.sieve_constant_le, New.Filling.scaledSiegelConst_mul_decayConst_le, New.Filling.prod_poissonConst_eq, New.Filling.one_add_inv_pow_ten_pow_le, New.Filling.one_add_pow_six_mul_add_pow_ten_le_one_add_pow_four}

\begin{proof}
(a) At each infinite place both heads end in the last frame product of $\sigma$, so by \cref{thm:local-band-limits}(b) the top form is the inner product of the normalised orbital integrals; the scaled orbital integrals of the
product vector are the products of the local ones, and the product over $v$ of the inner products is the Gram matrix of the products.

(b) \emph{Places.} Enlarge $T$ so that it contains the chosen places, the places above $N$ and $M$ and those where the lattice basis or the entries of the heads are not integral, and is stable under conjugation
(\cref{lem:place-T}(a)); take a filling datum at $T$ (\cref{thm:kloosterman}(a)) and $Z$ from \cref{prop:finite-sieve}, which contains the components of the $n_i$ because their reductions lie in the fixer. \emph{Siegel's step.} Group the
classes by their last entry $t$. For each $t$, \cref{thm:siegel-step} applies with $R$ the product of the top forms at the infinite places, which by (a) is the Gram matrix of the weighted orbital integrals, and with
$\rho_p$ the product of the scalars, for which $\rho_p$ times the head density is $r\sqrt G$ by \cref{lem:main-constants}(a). It bounds $r^2$ times the sum by $(1+b^{-6})C^\sharp_{\rm Sie}$ times the real part of the sum over the
heads of the product of the top forms at the infinite places and of $J_{\rm last}/\mathrm{mr}(Z)$ at $T$. \emph{The sieve.} Summed over $t$ this is the sum of \cref{thm:sieve} for the system of \cref{prop:finite-sieve}, with
$m_T=(1+b^{-6})b^{-6k\#S_g}$, so $r^2$ times the left side is at most the left side of \cref{lem:main-constants}(c). Dividing by $r^2>0$ gives the bound.

(c) The left side is a sum of squared norms of blocks; it suffices to bound finite sums of nonzero blocks. Let $s$ be open in the fixer. By \cref{lem:big-cell} every term over $(c,s,c')$ lies in the big cell, so by
\cref{prop:orbit-sums} each nonzero block of one link is a sum of orbit sums over the heads with entries in $\mathcal T$, for one $\sigma$. A block has two classes, a reduction and a link; distinct blocks give distinct tuples
$(c,c',\bar n,\sigma)$, as $\bar n$ is the reduction and $\sigma$ determines the link. Choosing $T$ so that the elements of $\mathcal T$ are units off $T$ and $M^{-1}$, $N^{-1}$ are integral off $T$, (b) applies to the finite family of
nonzero blocks, with last entries in $\mathcal T$.
\end{proof}

\section{Local band limits}\label{sec:frames}

The sieve of \cref{thm:sieve} asks, at each place, for a system of forms on pairs of heads: each form the integral of the next over a common entry, with decay in the
frequency, a mass close to $1/\deg$ at the bottom, and a positive top form. This section constructs these forms and proves the bounds, at a real place for the cut
Bessel functions of \cref{sec:bessel} (\cref{thm:local-band-limits}) and at a finite set of places for the finite Bessel vectors (\cref{thm:finite-decay,thm:finite-mass}).
Both cases rest on one abstract argument: the forms are integrals over a position and two frames of products of correlations; Cauchy--Schwarz pairs each frame with
itself; a weight made of \emph{depths} separates the two frames; and the gains from a frequency, from two different heads or from a deep vector, integrated over dyadic
shells of positions, give the decay.

The abstract part (\cref{ss:place-data,ss:floor-forms,ss:frame-tools,ss:frames-gains}) is proved for a place, a place datum and a gauge; the two kinds of place supply these
data in \cref{ss:real-place} and \cref{ss:finite-data}. The order of the argument is: sizes and lengths; the forms as integrals over a position and two frames; Plancherel's
formula on quadrics; depth; one frame; the separation of the two frames and the gains at one position; and the sum over the shells of positions.

\subsection{Places, place data and floors}\label{ss:place-data}
A \emph{place} is a locally compact ring $A$ with involution and Haar measure, with a trace-one element $\tau$, a skew unit $\delta$, a multiplicative \emph{modulus} $\abs u$ (the factor by which
$u$ scales the volume), a Haar measure on the skew elements, a character $\psi$ and a constant $c_A\ge1$ in Plancherel's formula. Two kinds occur: the complex place $\C$, with $\tau=\frac12$,
$\delta=i/2$, modulus $\abs x^2$, character $x\mapsto e^{x-\bar x}$ and $c_\C=\pi^2$; and an \emph{integral place}, a finite set of finite places read as one ring, with an open compact self-dual subring
$R$ of volume one.

Let $V$ be the space with basis $e_a$, $e^*_a$ ($a<\varrho$, hyperbolic pairs), the middle vectors and $z$, with Gram matrix of $\varrho$ hyperbolic planes and a middle block; $G$ is its unitary group and
$n=\varrho+1$. The vectors $e_a$, $e^*_a$ have \emph{floor} $a$, $z$ has floor $\varrho$ and the other middle vectors floor $\varrho+1$. Write $G^{(l)}$ for the isometries fixing the basis vectors of floor
below $l$, $R^{(l)}$ for those unitriangular on the first $l$ frame vectors $f_0=e_0,\dots,f_{\varrho-1}=e_{\varrho-1}$, $f_\varrho=z$, and $H=G^{(\varrho+1)}$. The \emph{Heisenberg group} of floor $a$ moves
$e^*_a$ by a vector of the higher floors and a skew multiple of $e_a$; it carries a Haar measure $\eta_a$. The Heisenberg element with vector $\omega$ and skew parameter $\beta$ sends $e^*_a$ to
$e^*_a+\omega+(\beta-\tau h(\omega,\omega))e_a$. Write $U_{(<l)}$ for the isometries unitriangular when all basis vectors of floor at least $l$ are put on one middle level, and $Y^{(l)}$ for the vectors orthogonal to
$e_b$, $b<l$, modulo the span of these.

\begin{definition}[Place datum]\label{def:place-datum}
A \emph{place datum} $F$ consists of a basis of the middle block made of $m+1$ hyperbolic pairs and orthonormal vectors indexed by $\iota$, a self-adjoint unit $M$ (the \emph{level}), an open set of
\emph{close pairs} of vectors containing $0$ with compact closure, a compact \emph{box} $K\subseteq G$, a measurable set of \emph{positions}, a measure on $G^{(\varrho)}$ carried to the measure of the top
quadric by $\sigma\mapsto\sigma^{-1}z$, and a right $H$-invariant measure $\mu_H$ carried by $H$ such that, for every $g$, the $h$ with $uhg\in K$ for some $u\in U$ have $\mu_H$-mass at most $1$.
\end{definition}
\lean{New.Floors.PlaceData.boxSet, New.Floors.PlaceData.closePairs, New.Floors.PlaceData.levelUnit, New.Floors.PlaceData.measureH, New.Floors.PlaceData.positions, New.Floors.PlaceData.topFloorMeasure, New.Floors.PlaceData.toHyperbolicBasis, New.Floors.PlaceData.isCompact_boxSet_and_measurableSet_positions, New.Floors.PlaceData.isOpen_closePairs_and_zero_mem_and_isCompact_closure, New.Floors.PlaceData.measureH_mem_and_invariant_and_le_one, New.Floors.PlaceData.neZero_measureH, New.Floors.PlaceData.sFinite_measureH, New.Floors.PlaceData.sFinite_topFloorMeasure, New.Floors.PlaceData.star_levelUnit, New.Floors.PlaceData.topFloorMeasure_mem_and_map_eq}
The \emph{floor measure} $\theta_l$ is carried by $G^{(l)}$; for $l\le\varrho$ the map $\sigma\mapsto\sigma^{-1}f_l$ carries it to the measure of the quadric through $f_l$, for $l<\varrho$ it lives on the big cell,
$\theta_{\varrho+1}=\mu_H$, and higher floors carry a unit mass at $1$. The \emph{group measure} is $\mathsf M=(\eta_{\varrho+1}*\theta_{\varrho+1})*\dots*(\eta_0*\theta_0)$, and $\mathsf m_j$ is the same convolution over the floors
below $j$. A point $g$ is \emph{near at $j$} if $R^{(j)}g$ meets $K$. A vector $\omega$ of $Y^{(l)}$ (the vectors orthogonal to the $e_b$, $b<l$, modulo their span) is \emph{stable} at $g$, $g'$ if
$(g^{-1}\omega,g'^{-1}\omega')$ is a close pair for some lift $\omega'$; $\mathfrak d_a(x,y)$ is the set of products $h(e_a,\omega)$ with $\omega\in Y^{(a)}$ stable at $x$ and $xy$, and the \emph{depth} of
$e_a$ is $\mathrm{dp}_a(x,y)=\vol(\mathfrak d_a(x,y))^{-1}$. With $X'$ the span of the orthonormal vectors outside two blocks of rank $2m+2$ and the \emph{volume exponent} $s=\dim X'-(3n+1+m)$, the
\emph{depth weight} of length $j$ is $\wp_j(x,y)=\prod_{a<j}\mathrm{dp}_a(x,y)^{-s}$.
\lean{New.Floors.PlaceData, New.Floors.PlaceData.ae_topFloorMeasure_mem_floorGroup, New.Floors.PlaceData.map_orbitPoint_topFloorMeasure, New.Floors.PlaceData.ae_measureH_mem_besselH, New.Floors.PlaceData.measureH_mconv_dirac, New.Floors.PlaceData.measureH_setOf_mul_mem_boxSet_le_one, New.Floors.PlaceData.floorMeasure, New.Floors.PlaceData.partialGroupMeasure, New.Floors.PlaceData.groupMeasure, New.Floors.PlaceData.quotientMeasureFrom, New.Floors.PlaceData.IsNear, New.Floors.PlaceData.blockRank, New.Floors.PlaceData.FreeIndex, New.Floors.PlaceData.freeIndex, New.Floors.PlaceData.orthonormalPart, New.Floors.PlaceData.IsShortFrom, New.Floors.PlaceData.IsStable, New.Floors.PlaceData.stableProducts, New.Floors.PlaceData.depth, New.Floors.PlaceData.volumeExponent, New.Floors.PlaceData.depthWeight, New.Floors.PlaceData.commonVectors, New.Floors.PlaceData.productDifferences, New.Floors.PlaceData.IsCommonBound, New.Floors.PlaceData.floorModulus, New.Floors.PlaceData.floorIndexEnum, New.Floors.PlaceData.upperGram, New.Floors.PlaceData.floorIndexEnum_injective, New.Floors.PlaceData.mem_range_floorIndexEnum, New.Floors.PlaceData.gram_inclMatrix_floorIndexEnum, New.Floors.PlaceData.floorQuadricMeasure_castSucc_eq_map, New.Floors.PlaceData.inclMatrix_mulVec_flatChart_eq_heisenbergElem_mulVec, New.Floors.PlaceData.measurePreserving_orbitPoint, New.Floors.PlaceData.measurePreserving_mulVec_orbitPoint, New.Floors.PlaceData.ae_floorMeasure_mem, New.Floors.PlaceData.lintegral_floorMeasure_congr, New.Floors.PlaceData.floorMeasure_top, New.Floors.PlaceData.quotientMeasureFrom_eq_succ_mconv, New.Floors.PlaceData.descConv_floorMeasure_succ, New.Floors.PlaceData.weylRatio_succ_mul_floorWeyl_inv, New.Floors.PlaceData.lintegral_weylRatio_mul, New.Floors.PlaceData.lintegral_floorMeasure_mul_right, New.Floors.PlaceData.ae_partialGroupMeasure_mem, New.Floors.PlaceData.partialGroupMeasure_mconv_dirac, New.Floors.PlaceData.isMulRightInvariant_groupMeasure, New.Floors.PlaceData.partialGroupMeasure_zero_eq, New.Floors.PlaceData.floorMeasure_ne_zero, New.Floors.PlaceData.partialGroupMeasure_ne_zero, New.Floors.PlaceData.lintegral_mul_left_eq_of_factor, New.Floors.PlaceData.lintegral_partialGroupMeasure_weylElem_inv_mul}

\begin{proposition}[Floor measures]\label{prop:floor-measures}
Let $F$ be a place datum.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $l\le\varrho$ and $s\in G^{(l)}$, $\sigma\mapsto s\sigma^{-1}f_l$ carries $\theta_l$ to the quadric measure of floor $l$; for $l<\varrho$, $\theta_{l+i}*\dots*\theta_l$ is the convolution of a law on the Weyl
elements of floor $l$, the floors above, and $\eta_l$.
\item For $l+i=\varrho+2$ the partial group measure from floor $l$ on is right invariant under $G^{(l)}$; in particular $\mathsf M$ is right invariant.
\item Left translation by the diagonal element $w_q^{-1}w_p$ multiplies integrals for $\theta_{\varrho+1}*\dots*\theta_0$ by $\prod_{a<j}\abs{p_a/q_a}^{k+2(\varrho-a)}$.
\item If $\mathsf M$ is a Haar measure and $\Phi\ge0$ is left invariant under $G^{(j)}$, then $\Phi(w_p^{-1}g)$ and $\Phi(g)$ have the same integral for $\mathsf m_j$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $V_l$ be the span of the basis vectors of floor at least $l$, enumerated as the pair $e_l$, $e^*_l$ followed by the higher floors; in this basis the form is a hyperbolic plane plus the form of the
higher floors, the pair of floor $l$ being orthogonal to the higher pairs. For $l<\varrho$ the quadric $h(v,v)=0$ of $V_l$ has the flat chart $((t,tu),\beta)$, $t$ a unit, $u$ a vector of the higher floors and $\beta$ skew,
and this point is the image of $e_l$ under the Heisenberg element of $(u,\beta)$ times the Weyl element $w_l(t)$ of floor $l$ (with $c=h(u,u)$ the products agree, $h(tu,tu)=\bar ttc$). Disintegrations of the volume of
$V_l$ along $h(v,v)$ are unique, and both the quadric measure and the image of the chart measure are members of such a disintegration at $0$. A chart point is the value of $\sigma\mapsto\sigma^{-1}f_l$ at a point of the
big cell, the inverse of $w_l(t)$ times a Heisenberg element; the inverse of the Heisenberg element of $(u,\beta)$ has parameters $(-u,c-\beta)$ with $c$ independent of $\beta$, and scaling the higher floors by $t$ has
modulus $\abs t$ to the power of their dimension, both changes of variables keeping the measure. For $s\in G^{(l)}$: $s$ preserves the volume of $V_l$ and the form, hence the disintegration. The same computation
writes $\theta_{l+i}*\dots*\theta_l$ as the law on the inverse Weyl elements of floor $l$, which commutes with the higher floors (carried by $G^{(l+1)}$), convolved with the higher floors and $\eta_l$.
(b) By induction on the number of floors. Write the measure as $\rho*\theta_l$; for a test function, the $\rho$-average is left invariant under $R^{(l+1)}\cap G^{(l)}$, and its $\theta_l$-integral does not change under right
translation by $R^{(l)}\cap G^{(l)}$: in $x\gamma\nu=((x\gamma)\nu(x\gamma)^{-1})x\gamma$ the factor $\nu$ drops out because the function is invariant under the conjugate, and $\gamma$ and $\gamma^{-1}$ carry the floor measure to the same
quadric measure. An element of $R^{(l+1)}\cap G^{(l)}$ is $un$ with $u\in G^{(l+1)}$, absorbed by induction, and $n$ in the Heisenberg group of floor $l$, absorbed by $\eta_l$. Since $G^{(0)}=G$, $\mathsf M$ is right invariant.
(c) The quotient $w_q^{-1}w_p$ is diagonal, with entry $p_a/q_a$ at $e_a$ and the conjugate inverse at $e^*_a$ for $a<j$. By induction it suffices to compare the translations by the elements of lengths $j+1$ and $j$: they
differ by a factor that takes $w_j((p_j/q_j)c)^{-1}$ to $w_j(c)^{-1}$; split off the Weyl element of floor $j$, integrate first over its parameter $c$, and substitute $rc$ for $c$, which costs $\abs r$ to the power of the
dimension $k+2(\varrho-j)$ of the free variables of floor $j$; almost every parameter is a unit.
(d) Factor $\mathsf M=\rho*\nu$, with $\rho$ the floors $j,\dots,\varrho+1$, carried by $G^{(j)}$, right invariant and commuting with $w_p$ (the floors from $j$ on are fixed by $w_p$). Take $f>0$ integrable for $\mathsf M$; for any $\mu$
with $\mathsf M=\rho*\mu$, the integral of $\Phi$ for $\mu$ is the integral of $\Phi f$ for $\mathsf M$ divided by the $\rho$-average of $f$, an expression that does not mention $\mu$. The translate of $\nu$ by $w_p$ is such a $\mu$, as
$\mathsf M$ is left invariant.
\end{proof}

A \emph{gauge} for $F$ is a filtration of $A$ by compact sets $\mathrm{Sz}_j$ (\emph{numbers of size $j$}, at most $L^j$ in modulus at a real place, with $L^jx$ integral at the finite places for a scale
$L$), with a constant $\Lambda\ge2$ whose powers bound moduli and volumes, such that $m\le9n$; a vector or matrix has size $j$ if all its entries have. A sequence $p$ of units is a \emph{head of length
$j$} if $(p_0\cdots p_{l-1})^{-1}$ has size $1$ for $l\le j$. The \emph{position ball} is the set of positions $x$ with $(x-1)/M$ of size $99n$.
\lean{New.Floors.Size, New.Floors.weylRatio, New.Floors.coe_weylRatio, New.Floors.weylRatio_inv, New.Floors.card_subtype_succ_le_floorOf_eq, New.Floors.IsOrthogonalBelow, New.Floors.CongrBelow, New.Floors.le_level_eStar, New.Floors.exists_eq_inl_of_level_lt, New.Floors.CongrBelow.refl, New.Floors.CongrBelow.symm, New.Floors.CongrBelow.trans, New.Floors.CongrBelow.apply_eStar, New.Floors.IsOrthogonalBelow.of_congrBelow, New.Floors.IsOrthogonalBelow.smul, New.Floors.CongrBelow.smul, New.Floors.IsOrthogonalBelow.mulVec, New.Floors.CongrBelow.mulVec, New.Floors.IsOrthogonalBelow.congrBelow_mulVec, New.Floors.CongrBelow.form_eq_left, New.Floors.CongrBelow.form_eq_right, New.Floors.CongrBelow.sub_smul, New.Floors.CongrBelow.form_sub_form, New.Floors.Size.vecsOfSize, New.Floors.Size.HasMatrixSize, New.Floors.Size.LengthLeAt, New.Floors.Size.InducedLengthLe, New.Floors.Size.IsBalanced, New.Floors.Size.AgreesModulo, New.Floors.Size.GaugesDifferLe, New.Floors.Size.HasShortDual, New.Floors.Size.IsHead, New.Floors.Size.IsHead.star_head, New.Floors.Size.mem_ofSize_mono, New.Floors.Size.neg_mem_ofSize, New.Floors.Size.star_mem_ofSize, New.Floors.Size.neg_one_pow_mul_mem_ofSize, New.Floors.Size.sum_fin_mem_ofSize, New.Floors.Size.sub_mem_ofSize, New.Floors.Size.HasMatrixSize.mono, New.Floors.Size.HasMatrixSize.one, New.Floors.Size.HasMatrixSize.sub, New.Floors.Size.hasMatrixSize_splitGram, New.Floors.Size.dotProduct_mem_ofSize, New.Floors.Size.HasMatrixSize.mulVec, New.Floors.Size.HasMatrixSize.mul, New.Floors.Size.mem_vecsOfSize_mono, New.Floors.Size.smul_mem_vecsOfSize, New.Floors.Size.sub_mem_vecsOfSize, New.Floors.Size.single_mem_vecsOfSize, New.Floors.Size.lengthLeAt_one_iff, New.Floors.Size.lengthLeAt_mulVec_iff, New.Floors.Size.form_mem_ofSize, New.Floors.Size.form_sub_form_mem_ofSize, New.Floors.Size.det_mem_ofSize, New.Floors.Size.det_mem_ofSize_of_last_row, New.Floors.Size.adjoint_apply_mem_ofSize, New.Floors.Size.HasMatrixSize.inv}
\lean{New.Floors.PlaceData.FloorMassLe, New.Floors.PlaceData.partialCorrelation, New.Floors.PlaceData.IsPairingKernel, New.Floors.PlaceData.invDepthWeight, New.Floors.PlaceData.pivotL1Norm, New.Floors.PlaceData.weightedSquare, New.Floors.PlaceData.weightedSquareSum, New.Floors.PlaceData.weightedSquareIntegral, New.Floors.Gauge, New.Floors.Gauge.one_le_loss, New.Floors.Gauge.leadingMinor_mem_ofSize_of_isNear, New.Floors.Gauge.positionsOfSize, New.Floors.PlaceData.isNear_mul_iff, New.Floors.PlaceData.IsNear.anti, New.Floors.PlaceData.IsNear.of_floorGroup_mul, New.Floors.PlaceData.measurableSet_isNear, New.Floors.PlaceData.quotientMeasureFrom_isNear_le, New.Floors.Size.mem_vecsOfSize_of_congrBelow_heisenbergElem, New.Floors.isOrthogonalBelow_single_eStar, New.Floors.congrBelow_sub_one_mulVec, New.Floors.Size.mem_vecsOfSize_and_mem_ofSize_of_heisenbergElem, New.Floors.Gauge.measurableSet_vecsOfSize, New.Floors.Gauge.isBalanced_of_isNear, New.Floors.Gauge.orbitPoint_mem_vecsOfSize, New.Floors.Gauge.measurableSet_positionsOfSize, New.Floors.PlaceData.IsPairingKernel.stronglyMeasurable_partialCorrelation, New.Floors.PlaceData.IsPairingKernel.mono, New.Floors.PlaceData.IsPairingKernel.integrable_quotientMeasureFrom, New.Floors.PlaceData.IsPairingKernel.integrable_quotientMeasureFrom_mconv_floorMeasure, New.Floors.PlaceData.IsPairingKernel.integrable_partialCorrelation_succ, New.Floors.PlaceData.IsPairingKernel.partialCorrelation_eq_integral_floorMeasure, New.Floors.PlaceData.IsPairingKernel.partialCorrelation_eq_integral_succ, New.Floors.PlaceData.IsPairingKernel.enorm_partialCorrelation_le, New.Floors.PlaceData.IsPairingKernel.partialCorrelation_mul_left}
\lean{New.Floors.Gauge.exists_blockKernel, New.Floors.Gauge.exists_commonBound, New.Floors.Gauge.exists_unit_smul_mem_closePairs, New.Floors.Gauge.hasMatrixSize_basisMatrix, New.Floors.Gauge.hasMatrixSize_boxSet, New.Floors.Gauge.isCompact_ofSize, New.Floors.Gauge.levelUnit_mem_ofSize, New.Floors.Gauge.loss, New.Floors.Gauge.loss_ne_top, New.Floors.Gauge.mem_vecsOfSize_of_mem_closePairs, New.Floors.Gauge.modulus_le, New.Floors.Gauge.one_le_kernelBound, New.Floors.Gauge.pairs_le, New.Floors.Gauge.toSize, New.Floors.Gauge.traceOne_div_mem_ofSize, New.Floors.Gauge.two_le_loss, New.Floors.Gauge.two_mul_blockRank_le, New.Floors.Gauge.volume_ofSize_le, New.Floors.Size.IsBalanced.exists_dual, New.Floors.Size.IsBalanced.inducedLengthLe, New.Floors.Size.mul_mem_ofSize, New.Floors.Size.neg_mem_iff_and_star_mem_iff, New.Floors.Size.ofSize, New.Floors.Size.splitGram_and_inv_mem, New.Floors.Size.sum_mem_ofSize, New.Floors.Size.zero_one_mem_ofSize}

\begin{lemma}[Sizes and lengths]\label{lem:sizes}
For a gauge:
\begin{enumerate}[label=\textup{(\alph*)}]
\item Sizes add under products, a sum of at most $r+1$ terms of size $i$ has size $i+1$, and $-x$, $\bar x$ have the size of $x$; the Gram matrix and its inverse have size $1$. A matrix of size $i$ maps vectors of size $j$
to vectors of size $i+j+1$, the product of matrices of sizes $i$ and $j$ has size $i+j+1$, and if an isometry has size $i$, its inverse has size $i+4$.
\item If $v$, $w$ have sizes $i$, $j$, then $h(v,w)$ has size $i+j+3$; if moreover $(v-v')/r$ and $(w-w')/r$ have sizes $i$, $j$ for a self-adjoint unit $r$ of size $1$, then $(h(v',w')-h(v,w))/r$ has size $i+j+6$.
\item A square matrix of order $j\le\varrho$ and size $7$ has determinant of size $8j$; of order $j+1$ with last row of size $9$, of size $9(j+1)$.
\item The quotient $w_q^{-1}w_p$ of two Weyl elements is diagonal; the number of basis vectors of floor at least $a+1$ is $k+1+2(\varrho-a-1)$. The group $R^{(j)}$ keeps $Y^{(l)}$ and congruence modulo the $e_b$, $b<l\le j$,
and $U_{(<l)}$ acts as $1$ on $Y^{(l)}$; the form $h(\omega,o)$ with $o\in Y^{(l)}$ depends only on the class of $\omega$.
\end{enumerate}
\end{lemma}
\lean{New.Floors.Size.mem_ofSize_mono, New.Floors.Size.neg_mem_ofSize, New.Floors.Size.star_mem_ofSize, New.Floors.Size.neg_one_pow_mul_mem_ofSize, New.Floors.Size.sum_fin_mem_ofSize, New.Floors.Size.sub_mem_ofSize, New.Floors.Size.HasMatrixSize.mono, New.Floors.Size.HasMatrixSize.one, New.Floors.Size.HasMatrixSize.sub, New.Floors.Size.hasMatrixSize_splitGram, New.Floors.Size.dotProduct_mem_ofSize, New.Floors.Size.HasMatrixSize.mulVec, New.Floors.Size.HasMatrixSize.mul, New.Floors.Size.mem_vecsOfSize_mono, New.Floors.Size.smul_mem_vecsOfSize, New.Floors.Size.sub_mem_vecsOfSize, New.Floors.Size.single_mem_vecsOfSize, New.Floors.Size.lengthLeAt_one_iff, New.Floors.Size.lengthLeAt_mulVec_iff, New.Floors.Size.form_mem_ofSize, New.Floors.Size.form_sub_form_mem_ofSize, New.Floors.Size.det_mem_ofSize, New.Floors.Size.det_mem_ofSize_of_last_row, New.Floors.Size.adjoint_apply_mem_ofSize, New.Floors.Size.HasMatrixSize.inv}

\begin{proof}
(a) The first three statements are axioms of a gauge, as are the sizes of $0$, $1$, of the Gram matrix $J$ and of $J^{-1}$; a number of size $i$ has every larger size, and a difference of two numbers of size $i$ has size $i+1$. An entry of $Av$, for $A$ of
size $i$ and $v$ of size $j$, is a sum of $r$ products of size $i+j$, hence of size $i+j+1$; an entry of a product of two matrices is such a sum as well. For an isometry $x$ of $J$ we have $Jx^{-1}=x^*J$, so $x^{-1}=J^{-1}(x^*J)$: the matrix $x^*$ has size
$i$, the product $x^*J$ size $i+1+1$, and $J^{-1}(x^*J)$ size $1+(i+2)+1=i+4$.

(b) The form is $h(v,w)=v^*(Jw)$. The vector $Jw$ has size $1+j+1$, and the product with $v^*$, whose entries have the size $i$ of those of $v$, has size $i+(j+2)+1=i+j+3$. For the difference, $v'=v-r\cdot(v-v')/r$ has size $(1+i)+1=i+2$, and, as $r$ and
$r^{-1}$ are self-adjoint,
\[
  \frac{h(v',w')-h(v,w)}r=-h\Bigl(v',\frac{w-w'}r\Bigr)-h\Bigl(\frac{v-v'}r,w\Bigr).
\]
The first term has size $(i+2)+j+3=i+j+5$, the second size $i+j+3$, which is at most $i+j+5$, and the difference costs one more: $i+j+6$.

(c) Induction on $j$. For $j=0$ the determinant is $1$, of every size. For $j\ge1$ expand along the first row: $\det Z=\sum_b(-1)^bZ_{0b}\det Z^{(0b)}$, where the minor $Z^{(0b)}$ of order $j-1$ has size $7$ and, by induction, determinant of size $8(j-1)$. Signs do not
change sizes, so each of the $j\le\varrho+1$ terms has size $7+8(j-1)$, and the sum has size $7+8(j-1)+1=8j$. For the second statement expand along the last row: each term is an entry of size $9$ times a minor of order $j$ with rows of size $7$, of size $8j$,
hence of size $9+8j$, and the sum has size $8j+10\le9(j+1)$ when $j\ge1$; for $j=0$ there is one term, $Z_{00}$, of size $9$.

(d) Column by column, $w_p$ sends $e_a$ to $p_ae^*_a$ and $e^*_a$ to $(\bar p_a)^{-1}e_a$ for $a<j$, and $w_q^{-1}$ sends them back with the factors of $q$; so $w_q^{-1}w_p$ is diagonal, with entry $p_a/q_a$ at $e_a$ and its conjugate inverse at $e^*_a$.
The basis vectors of floor at least $a+1$ are the $e_b$ and $e^*_b$ with $b>a$, $2(\varrho-a-1)$ in number, and the $k+1$ vectors of the middle block. An element $s$ of $R^{(j)}$ changes each $e_b$, $b<j$, by a combination of earlier ones. If $\omega$ is orthogonal
to the $e_b$, $b<l\le j$, so is $s\omega$, because $h(e_b,s\omega)=h(s^{-1}e_b,\omega)$ and $s^{-1}e_b$ is again a combination of the $e_c$, $c\le b$. If $\omega-\omega'$ is a combination of the $e_b$, $b<l$, so is $s(\omega-\omega')$: in a row of $s$ of level at least $l$ only
the columns $e_b$, $b<l$, can contribute, and there the entries of $s$ vanish. For $u\in U_{(<l)}$ and $\omega$ orthogonal to the $e_b$, $b<l$, the coordinates of $u\omega$ of level at least $l$ are those of $\omega$: an index of level at least $l$ is some $e^*_b$ or has
floor at least its level, and $u$ acts as $1$ there. Finally, if $o$ is orthogonal to the $e_b$, $b<l$, then $h(\omega+\sum_{b<l}c_be_b,o)=h(\omega,o)$.
\end{proof}

\begin{proposition}[Two gauges, balanced frames]\label{prop:two-gauges}
Let $\Gamma$ be a gauge for $F$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $g$ is near at $j$, each $e_a$, $a<j$, is balanced at $g$ with exponent $5$: some lift and some dual of $e_a$ are moved by $g^{-1}$ to vectors of size $5$.
\item Let $g$, $g'$ be isometries, $r$ a self-adjoint unit of size $1$, and suppose that the lengths at $g$ and $g'$ differ by at most $L^t$ modulo $r$ on $Y^{(j)}$, and that for $a<j$ the class of
$e_a$ has lifts of size $c$ at both points and a short dual that looks nearly the same from both points. Then they differ by at most $L^{t+(4c+12)j}$ modulo $r$ on the whole space, and
$(g'g^{-1}-1)/r$ has bounded size.
\item The leading minors of the matrix of frame products of a point near at $n$ have size $9n$; over a head $p$ of length $j$ the products $p_0\cdots p_{l-1}$ times the duals have bounded size,
and so do $g$ and $w_p^{-1}g$ (Cramer's rule).
\end{enumerate}
\end{proposition}
\lean{New.Floors.Size.leadingMinor_mem_ofSize, New.Floors.Size.GaugesDifferLe.of_succ, New.Floors.Size.GaugesDifferLe.on_whole_space_of_hasShortDual, New.Floors.Size.GaugesDifferLe.hasMatrixSize_sub_one, New.Floors.Size.head_prod_mul_dual_mem_ofSize, New.Floors.Size.head_products_mem_ofSize, New.Floors.Size.dual_mem_vecsOfSize, New.Floors.Size.head_entries_mem_ofSize, New.Floors.Size.hasMatrixSize_weylElem_inv, New.Floors.Size.hasMatrixSize_inv_of_mem_unipotentBelow, New.Floors.Size.hasMatrixSize_of_isHead}

\begin{proof}
(a) If $\xi g$ lies in the box for some $\xi\in R^{(j)}$, take the lift $\xi^{-1}e_a$ and the dual $\xi^{-1}e^*_a$; read at $g$ they are columns of $(\xi g)^{-1}$, which has size $1+4$ by \cref{lem:sizes}(a), the box having size $1$.

(b) \emph{One step.} Suppose the lengths differ by at most $L^t$ modulo $r$ on $Y^{(a+1)}$, that $e_a$ has lifts $f$, $f'$ of size $c$ at $g$, $g'$, and a dual $\zeta$ in $Y^{(a)}$ with $h(e_a,\zeta)=1$, $g^{-1}\zeta$ and
$(g^{-1}\zeta-g'^{-1}\zeta')/r$ of size $c$ for a lift $\zeta'$. For $\omega\in Y^{(a)}$ with $g^{-1}\omega$ of size $i$ write $\omega=\alpha\zeta+\omega_0$ with $\alpha=h(e_a,\omega)$, so that $\omega_0$ is orthogonal to $e_a$. The class of $\omega_0$ in
$Y^{(a+1)}$ has a lift $\omega_0'$ with $g'^{-1}\omega_0'$ close to $g^{-1}\omega_0$ modulo $r$. Let $\mu$ be the coefficient of $e_a$ in $\omega_0'-\omega_0$; pairing with the dual $\zeta$ bounds $\mu/r$ by \cref{lem:sizes}(b), and $\alpha\zeta'+\omega_0'-\mu f'$
is a lift of $\omega$ whose reading at $g'$ is close to $g^{-1}\omega$ modulo $r$. The sizes add up to $i+t+4c+12$. \emph{Descent.} Apply the step for $a=j-1,\dots,0$. \emph{The matrix.} On the whole space a class has one lift, so the
columns of $g$ read at $g'$ give those of $(1-x^{-1})/r$ for $x=g^{-1}g'$, and $(x-1)/r$ is the adjoint of $(x^{-1}-1)/r$ for the form, of size four more.

(c) \emph{Minors.} If $\xi g$ and $\xi'\gamma^{-1}g$ lie in the box with $\xi,\xi'\in R^{(l)}$, then $x=(\xi g)(\xi'\gamma^{-1}g)^{-1}=\xi\gamma\xi'^{-1}$ has size $7$, and the matrix of frame products of $x$ has the same leading minors of order at
most $l$ as that of $\gamma$; in $Jx$ the row of $e_a$ is the row of $e^*_a$ of $x$, and all rows of a leading minor but the last belong to the $e_a$, $a<\varrho$. By \cref{lem:sizes}(c) the minors have size $9n$. \emph{Cramer.} Let
$sg$ and $\eta w_p^{-1}g$ lie in the box with $s,\eta\in R^{(j)}$, and $a<j$. The block of $sw_p\eta^{-1}$ on the rows $e^*_b$ ($b<a$) and $i$ and the columns $e_d$ ($d\le a$) has size $7$, being part of
$(sg)(\eta w_p^{-1}g)^{-1}$, and it factors as $LC$ with $L$ the same block of $sw_p$, lower triangular with the $p_b$ on the diagonal (the row of $s$ at $e^*_b$ agrees with that of $1$ outside the columns $e^*_d$, $d<b$), and
$C$ the block of $\eta^{-1}$ on $e_0,\dots,e_a$, unitriangular. Hence $p_0\cdots p_a$ times the $i$th entry of $se^*_a$ is a minor of size $8\varrho$. For a head the inverses of the partial products have size $1$, so the entries of $se^*_a$
have size $8\varrho+1$, and $p_a$, $p_a^{-1}$, quotients of consecutive partial products, have size $10n$. Then $w_p^{-1}$ has size $10n$ (its entries are $0$, $1$, $\bar p_a$, $p_a^{-1}$), and if $s$ also lies in $U_{(<j)}$, comparing the
gauges at $1$ and $s^{-1}$ by (b) (they agree on $Y^{(j)}$, where $s$ acts as $1$, and the $e^*_a$ are short duals) bounds $s^{-1}$; writing $g=s^{-1}(sg)$ gives size $60n^2$ for $g$ and $99n^2$ for $w_p^{-1}g$.
\end{proof}

\subsection{Floor forms}\label{ss:floor-forms}
A function $W\colon G\to\C^I$ is a \emph{Bessel function of frequency $\eta$} if it is bounded, measurable and $W(ux)=\psi(\eta\sigma(u))W(x)$ for $u\in U$, $\sigma(u)$ the sum of the entries above the diagonal
of the frame block; it is a \emph{cut Bessel function} for $F$ if its frequency is $M^{-1}$ and $W(x)\ne0$ forces $ux\in K$ for some $u\in U$. The \emph{correlation from floor $j$ on} of a kernel $k$ is
$k_j(g,y)=\int k(\sigma g,\sigma y)\,d(\theta_{\varrho+1}*\dots*\theta_j)(\sigma)$. For heads $p$, $q$ the \emph{head density} is $\kappa_j(p,q)=\prod_{a<j}\abs{p_aq_a}^{d_a/2}$, $d_a=k+1+2(\varrho-a-1)$, and
\begin{gather*}
  \mathcal I_j(p,q;\omega)=\kappa_j(p,q)\int\!\!\int\Phi_j(x,g;\omega)\,d\mathsf m_j(g)\,d\mathsf M(x),\\
  \Phi_j(x,g;\omega)=\iint\omega(\sigma\tau^{-1})\,k_{j+1}(\sigma g,\sigma gx)\,\overline{k'_{j+1}(\tau w_p^{-1}g,\tau w_p^{-1}gx)}\,d\theta_j(\tau)\,d\theta_j(\sigma),
\end{gather*}
is the \emph{form of floor $j$} with weight $\omega$, where $k(g,y)=\langle W(g),W(y)\rangle$ and $k'$ is the same kernel twisted by $w_q^{-1}w_p$. Its integrand at a position $x$ has an $L^1$ norm
$\mathsf F_j(x;\omega)$, bounded by the \emph{majorant} $\mathsf F^\sharp_j(x)$, the integral over $\mathsf m_j$ of the product of the two integrals over floor $j$ of the moduli of the correlations. A point $y$ is
\emph{active} at $x$ if its correlation with $yx$ is nonzero and both points are near at $j$ after the Weyl elements are undone; $x$ has a \emph{deep vector} of depth $D$ if every active point has an $e_a$,
$a\ge j$, of depth at least $D$.
\lean{New.Floors.PlaceData.headDensity, New.Floors.Place.IsBessel, New.Floors.PlaceData.IsCut, New.Floors.PlaceData.pairingNormSq, New.Floors.PlaceData.partialCorrelationProduct, New.Floors.PlaceData.formIntegrand, New.Floors.PlaceData.floorForm, New.Floors.PlaceData.formIntegrandL1Norm, New.Floors.PlaceData.formMajorant, New.Floors.Gauge.weightedSquareProduct, New.Floors.PlaceData.IsActive, New.Floors.PlaceData.HasDeepVector, New.Floors.PlaceData.hasDeepVector_inv_iff, New.Floors.frameGram_diag_mul, New.Floors.PlaceData.enorm_floorForm_le, New.Floors.PlaceData.partialGroupMeasure_top, New.Floors.Gauge.isCompact_hasMatrixSize, New.Floors.Place.IsBessel.besselOrbitalIntegral_besselU_mul, New.Floors.PlaceData.IsCut.isNear_of_ne_zero, New.Floors.Gauge.leadingMinor_mem_ofSize_of_besselOrbitalIntegral_ne_zero, New.Floors.PlaceData.IsCut.formIntegrandL1Norm_le_formMajorant, New.Floors.Gauge.hasMatrixSize_of_ne_zero, New.Floors.Gauge.inner_besselOrbitalIntegral, New.Floors.Gauge.isPairingKernel_frameCorrelation, New.Floors.Gauge.isPairingKernel_frameCorrelation_one, New.Floors.PlaceData.partialCorrelationProduct_eq, New.Floors.PlaceData.floorForm_zero_eq_integral, New.Floors.PlaceData.integrable_and_integral_succ_eq_mul_floorForm, New.Floors.Gauge.integral_weight_mul_floorForm_succ, New.Floors.Gauge.integral_psi_mul_floorForm_succ}
\lean{New.Floors.Place.IsBessel.map_unipotent_mul, New.Floors.Place.IsBessel.toIsBoundedMeasurable, New.Floors.PlaceData.IsActive.inner_ne_zero, New.Floors.PlaceData.IsActive.isNear_left, New.Floors.PlaceData.IsActive.isNear_right, New.Floors.PlaceData.IsCut.exists_mul_mem_box, New.Floors.PlaceData.IsCut.toIsBessel, New.Floors.frameCorrelation}

\begin{lemma}[Pairing kernels and partial correlations]\label{lem:pairing-kernel}
Let $W$ be a cut Bessel function and $w=w_q^{-1}w_p$. The kernel $k(g,y)=\langle W(g),W(wy)\rangle$ is a \emph{pairing kernel} at floor $j$: it is measurable; for $n,n'\in U_{(<l)}$, putting $n$ before $g$ and $n'$ before $y$ multiplies
the correlation from floor $l+1$ on by $\psi((\sigma_0(wn'w^{-1})-\sigma_0(n))/M)$; $w$ commutes with $G^{(j)}$; the integral of $\abs{k(xg,xy)}$ over the floors from $l$ on is bounded independently of $g$, $y$; and a nonzero
correlation from floor $l$ on forces $g$ near at $l$. For a pairing kernel:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the correlation from floor $l$ on is an absolutely convergent integral, jointly measurable, equal to the integral over $\theta_l$ of the correlation from floor $l+1$ on, and its modulus is at most the integral over
$\theta_l$ of the modulus of the next one;
\item the correlation from floor $l\ge j$ on is invariant under left translation of both points by the same element of $R^{(l)}\cap G^{(j)}$;
\item if the $\sigma$ on each floor $a<n$ with $\sigma g$ near at $a+1$ have mass at most $V$ for $\theta_a$, then for every $c$ the $g$ with $gc$ near at $\varrho+2$ have mass at most $V^{n-l}$ for the floors from $l$ on.
\end{enumerate}
\end{lemma}
\lean{New.Floors.PlaceData.IsPairingKernel.conj_eq_self, New.Floors.PlaceData.IsPairingKernel.equivariance, New.Floors.PlaceData.IsPairingKernel.exists_lintegral_le, New.Floors.PlaceData.IsPairingKernel.isNear_of_partialCorrelation_ne_zero, New.Floors.PlaceData.IsPairingKernel.measurable}

\begin{proof}
For the cut Bessel function: conjugation by an element of the floor group keeps the entries summed by $\sigma_0$, and $w$ is diagonal; the first scalar leaves the inner product conjugated, that is inverted. The bound of the mass
comes from the floor masses (\cref{prop:quadric-plancherel}(a) below gives a finite $V$), and a nonzero value forces nearness because $W$ vanishes off the translates of the box. (a) The measure of the floors from $l$ on is that from
$l+1$ on convolved with $\theta_l$, and the claim is Fubini's theorem on the product, the integrand being integrable by the mass bound. (b) Descending induction on $l$: above the top floor the measure is the unit mass and
$s\in U$ commutes with $w$, so the character of the equivariance is $1$; below, the correlation is the integral of a function invariant by induction, and by \cref{prop:floor-measures}(b) the translate by $s$ has the same law.
(c) Induction on the number of floors: peel off the lowest floor $l$, of mass at most $V$; if $\sigma c$ is not near at $l+1$, no point $x\sigma c$ with $x$ on the higher floors is near; at the top only $\mu_H$ is left, of mass at most $1$ on near points.
\end{proof}

\begin{theorem}[Descent and mass]\label{thm:floor-descent}
Let $F$ have a gauge and $W$ be a cut Bessel function; let $p$, $q$ be sequences of units.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\abs{\mathcal I_j(p,q;\omega)}\le\kappa_j(p,q)\int\mathsf F_j(x;\omega)\,d\mathsf M(x)$, and $\mathsf F_j(x;\omega)\le\mathsf F^\sharp_j(x)$ if $\abs\omega\le1$.
\item (Descent.) Let $a<\varrho$, let the majorant of floor $a$ be integrable for $\mathsf M$, and let $\varphi$ be measurable with $\abs\varphi\le1$. Then $c\mapsto\varphi(c)\,\mathcal I_{a+1}((p,c),(q,c);1)$, with the entry
$a$ of both heads replaced by $c$, is integrable, and its integral is $\mathcal I_a(p,q;\varphi(Z_{aa}))$, where $Z_{aa}(x)=h(f_a,xf_a)$. In particular this holds for $\varphi(c)=\psi(\eta c)$.
\item (Mass.) $\mathcal I_0(p,q;1)=\int\abs{k_0(1,y)}^2\,d\mathsf M(y)$.
\item (Orbital integrals.) If $\mu$ is a Haar measure, $W$ is continuous, $p$, $q$ are heads of length $\varrho$ and $x\in G^{(\varrho)}$, then $\langle J(w_px),J(w_qx)\rangle$, with $J(\gamma)=\int W(y)\otimes W(\gamma^{-1}y)^*d\mu(y)$,
is the double integral of $\langle W(y),W(y')\rangle$ times the conjugate of $\langle W((w_px)^{-1}y),W((w_qx)^{-1}y')\rangle$. If $J(\gamma)\ne0$, the leading minors of the frame products of $\gamma$ have size $9n$, and
if $W(y)W((w_px)^{-1}y)\ne0$ the entries of $y$ have size $60n^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) is the triangle inequality, the majorant bounding the double integral over floor $j$ by the product of the moduli (the integrands of the two factors of the majorant are the moduli of the two correlations).

(b) \emph{The chart.} By \cref{prop:floor-measures}(a), $\theta_a$ is the law of $(w_a(c))^{-1}n$ for $c$ with a density $\rho$ and $n$ under $\eta_a$ times a measure $\zeta$ carried by $R^{(a+1)}\cap G^{(a)}$. \emph{The weight.} For $x$ in
$R^{(a+1)}\cap G^{(a)}$, which fixes $f_a$, multiplying $y$ by $x$ on either side leaves $Z_{aa}(y)=h(f_a,yf_a)$ unchanged; and $w_a(c)$ has the Gram entry $c$. Hence the weight $\varphi(Z_{aa})$ becomes $\varphi(c)$ after the substitution
$\tau=(w_a(c))^{-1}n\sigma$, $g'=n\sigma g$. \emph{The integrands.} The Weyl element of floor $a+1$ of the head with entry $c$ is $w_ap\cdot w_a(c)$, the twist $w_q^{-1}w_p$ is unchanged, and the new factor of the head density gives the density
$\rho(c)$; with these, the integrand of $\mathcal I_{a+1}$ at the heads with entry $c$ and the integrand of $\mathcal I_a$ have the same image measure. Fubini applies because the majorant is integrable and $\abs\varphi\le1$, the integral
of the modulus being at most that of the majorant.

(c) Below floor $0$ there is only the point $1$, and the Weyl elements of length $0$ are trivial, so the two factors of the integrand are complex conjugates and the form is the integral of $\abs{k_0(1,y)}^2$.

(d) The coordinate $i$ of $J(w_rx)$ is the integral of $W(y)_i\overline{W((w_rx)^{-1}y)}$; for a head $r$ the integrand is continuous by hypothesis and vanishes off the compact set of points of size $60n^2$, so Fubini gives the double
integral. If $J(\gamma)\ne0$, then $W(y)$ and $W(\gamma^{-1}y)$ are both nonzero for some $y$, so unipotent translates of $y$ and $\gamma^{-1}y$ lie in the box, and \cref{prop:two-gauges}(c) bounds the minors. If $W(y)\ne0$ and
$W((w_px)^{-1}y)\ne0$, the factor $x^{-1}\in G^{(\varrho)}$ does not affect nearness at $\varrho$, and \cref{prop:two-gauges}(c) solves the unipotent factors from the minors of the head.
\end{proof}

\subsection{Quadrics, depth and the gains}\label{ss:frame-tools}
The equation of a quadric is solved in a block of orthonormal coordinates: a measure $\rho$ on $V_b$ is \emph{solved} in a block if it is the volume in the coordinates off the block times measures in the block,
each of mass at most a bound on the vectors whose block coordinates have given size. A \emph{section} of the isotropic cone of $Y^{(a)}$ is the set $h(e_a,y)=c$ for a unit $c$; its points are $c\,n^{-1}e^*_a$ for $n$ in the Heisenberg
group of floor $a$, and it carries the measure $dy/dc=\abs c^r\,dn$, $r$ the rank of $Y^{(a+1)}$.
\lean{New.Floors.Place.IsDisintegration.continuous_integral}

\begin{lemma}[Volumes on quadrics and sections]\label{lem:quadric-volumes}
Let $\Gamma$ be a gauge with constant $\Lambda$, and let $y_X$ denote the vector of products of the basis vectors of $X'$ with $y$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The orthonormal basis vectors contain two disjoint blocks of $2m+2$ vectors, disjoint from the basis of $X'$. The volume of $V_b$ and the quadric measure of floor $b$ are solved in every such block, with mass at most
$\Lambda^{(2m+2)(j+1)}$ on the points of size $j$; and the volume of the numbers of size $j$ raised to the number of coordinates off $X'$ and off one block, times this bound, is at most $\Lambda^{99n(j+2)}$.
\item If $\varphi$ has integral at most $B$ over the vectors of size $j+4$ of $X'$, then $\varphi(y_X)$ has integral at most $\Lambda^{99n(j+6)}B$ over the vectors of size $j$ for either measure.
\item A set of skew elements whose differences, divided by $u$, have size $j+1$ has measure at most $\abs u^{1/2}\Lambda^{j+2}$. On the Heisenberg group of floor $a$: if $\Phi(n)\ne0$ forces a lift of $(n^{-1}-1)e^*_a$ divided by $u$ to have size
$j$ and $\Phi(n)\le C\Psi(\omega/u)$, and $\Psi$ has integral at most $I$ over the vectors of size $j$, then $\int\Phi\,d\eta_a\le C\abs u^{r+1/2}\Lambda^{j+2}I$.
\item The quadric measure of the isotropic cone of $Y^{(a)}$ is $dc$ times the section measures; for a unit $c$ and $\varphi$ with integral at most $B$ over the vectors of size $j+5$ of $X'$, $\varphi(y_X)$ has integral at most
$\abs c^{-1/2}\Lambda^{j+3}\Lambda^{99n(j+7)}B$ over the points of size $j$ of the section; and for a head $p$ of length $a+1$, $y$ in the box and $w_pn\nu y$ near at $a+1$, the section point $\bar p_an^{-1}e^*_a$ has size $20n$.
\end{enumerate}
\end{lemma}
\lean{New.Floors.Gauge.mem_vecsOfSize_of_floorBasis_mulVec, New.Floors.Gauge.exists_blocks, New.Floors.Gauge.exists_isSolvedIn, New.Floors.Gauge.volume_pow_mul_le, New.Floors.Gauge.setLIntegral_map_floorBasis_le, New.Floors.Gauge.setLIntegral_orthonormalPart_le, New.Floors.Gauge.skewMeasure_le_of_sub_mem_ofSize, New.Floors.Gauge.lintegral_heisenbergElem_skewMeasure_le, New.Floors.Gauge.lintegral_heisenbergMeasure_le, New.Floors.sectionPoint, New.Floors.sectionMeasure, New.Floors.measurable_sectionPoint, New.Floors.orbitPoint_floorWeyl_inv_mul, New.Floors.PlaceData.lintegral_floorQuadricMeasure_eq, New.Floors.exists_sectionPoint_heisenbergElem_eq, New.Floors.sectionPoint_apply_eq_zero_of_floorOf_lt, New.Floors.Size.sectionPoint_mem_vecsOfSize, New.Floors.weylElem_mulVec_eStar, New.Floors.orbitPoint_weylElem_mul, New.Floors.congrBelow_sectionPoint_orbitPoint, New.Floors.CongrBelow.orthonormalPart_conjTranspose_mulVec_eq, New.Floors.Gauge.sectionPoint_mem_vecsOfSize_of_isNear, New.Floors.Gauge.setLIntegral_sectionMeasure_le}

\begin{proof}
(a) Number the orthonormal indices with those of $X'$ first and the two blocks in the last $2(2m+2)$ places. Each entry of the floor basis is $0$, $1$ or an entry of the basis matrix, of size $1$, so coordinates cost four
more than vectors; the Gram matrix of the floor basis swaps the two entries of each pair and fixes the others. The equation of the quadric is solved in a block by the gauge axiom on the quadrics of a block (a disintegration
of the volume of the block along the standard form with masses at most $\Lambda^{(2m+2)(j+1)}$ in size $j$). There are at most $99n$ coordinates off $X'$, each costing at most $\Lambda^{j+1}$. (b) Pairing with the basis of $X'$ reads
off coordinates; solve the equation in a block disjoint from $X'$ and integrate the free coordinates. (c) For two differences $d_1$, $d_2$ the number $(\tau\delta^{-1}d_1+d_2)/u$ has size $j+3$, so the squared mass of the set is at most $\abs u$ times
the volume of the numbers of size $j+3$. On the Heisenberg group, $\eta_a$ is the image of $d\omega\,d\beta$; on the support the vector $\omega/u$ has size $j$, and so has $(c-\beta)/u$ with $c$ independent of $\beta$; integrate first over
$\beta$, then scale the coordinates $\omega$ by $u$, which costs $\abs u^r$. (d) The cone measure is the image under $\sigma\mapsto\sigma^{-1}e_a$ of the floor measure, which is the Weyl law convolved with $\eta_a$; the point
$(w_a(c)^{-1}n)^{-1}e_a$ is $cn^{-1}e^*_a$, and almost every $c$ is a unit. For the bound, integrate over the Heisenberg group at the scale $-1/c$ by (c): the power of $\abs c$ in the section measure cancels against that in
$\abs{c^{-1}}^{r+1/2}$, leaving $\abs c^{-1/2}$. For the size: $(w_pn\nu)^{-1}e_a$ is congruent to $\bar p_an^{-1}e^*_a$ modulo the $e_b$, $b<a$, as $w_p$ sends $e_a$ to $p_ae^*_a$; for the head $\bar p$ the entry $\bar p_a$ and $(n\nu)^{-1}e^*_a$ have size
$10n$ by \cref{prop:two-gauges}(c), and coordinates of floor below $a$ of a section point vanish.
\end{proof}

\begin{proposition}[Plancherel's formula on quadrics]\label{prop:quadric-plancherel}
Let $\Gamma$ be a gauge, $\Lambda$ its constant and $c=c_A$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The volume of $Y^{(b)}$ and the measure of the quadric of floor $b$ are \emph{solved} in every block of $2m+2$ orthonormal basis vectors: the other coordinates are free, and over each value of them
the points of the block with coordinates of size $j$ have mass at most $\Lambda^{(2m+2)(j+1)}$. A section $h(e_a,y)=c$ of the isotropic cone, for a unit $c$, is an orbit of the Heisenberg group of floor $a$.
\item The kernel $\psi(\xi h(v,y))$ from the vectors $y$ of size $j$ on the quadric of floor $b$ to the vectors $v$ of size $i$ multiplies square norms by at most
\[
  \Lambda^{99n(i+6)}\,\Lambda^{99n(j+6)}\,(c/\abs\xi)^{\dim X'}.
\]
\item (Parseval along a Heisenberg group.) If the characters of two points differ by the invertible frequency $\xi$ on the Heisenberg group $N$ of floor $a$, the integral over $N$ of the squared correlation from
floor $a+1$ on is at most $(c/\abs{\xi u})^{\dim X'}\abs u^{r_a+1/2}\Lambda^{100n(i+j+31)}$ times the integral over floor $a+1$ of the squared correlation from floor $a+2$ on, for suitable sizes $i$, $j$ and scaling
unit $u$; here $r_a$ is the rank of the vector part of $N$.
\end{enumerate}
\end{proposition}
\lean{New.Floors.Gauge.mem_vecsOfSize_of_floorBasis_mulVec, New.Floors.Gauge.exists_blocks, New.Floors.Gauge.exists_isSolvedIn, New.Floors.Gauge.volume_pow_mul_le, New.Floors.Gauge.setLIntegral_map_floorBasis_le, New.Floors.Gauge.setLIntegral_orthonormalPart_le, New.Floors.Gauge.skewMeasure_le_of_sub_mem_ofSize, New.Floors.Gauge.lintegral_heisenbergElem_skewMeasure_le, New.Floors.Gauge.lintegral_heisenbergMeasure_le, New.Floors.sectionPoint, New.Floors.sectionMeasure, New.Floors.measurable_sectionPoint, New.Floors.orbitPoint_floorWeyl_inv_mul, New.Floors.PlaceData.lintegral_floorQuadricMeasure_eq, New.Floors.exists_sectionPoint_heisenbergElem_eq, New.Floors.sectionPoint_apply_eq_zero_of_floorOf_lt, New.Floors.Size.sectionPoint_mem_vecsOfSize, New.Floors.weylElem_mulVec_eStar, New.Floors.orbitPoint_weylElem_mul, New.Floors.congrBelow_sectionPoint_orbitPoint, New.Floors.CongrBelow.orthonormalPart_conjTranspose_mulVec_eq, New.Floors.Gauge.sectionPoint_mem_vecsOfSize_of_isNear, New.Floors.Gauge.setLIntegral_sectionMeasure_le}
\lean{New.Floors.Gauge.floorMassLe_of_chart, New.Floors.Gauge.floorMassLe_one_of_le, New.Floors.Gauge.floorMassLe_one, New.Floors.Gauge.fourierSqNormLe_floorQuadricMeasure, New.Floors.Gauge.correlation_support, New.Floors.Gauge.correlation_plancherel, New.Floors.Gauge.partialCorrelation_heisenbergElem_eq_integral, New.Floors.Gauge.simpleRootSum_weylRatio_conj, New.Floors.Gauge.partialCorrelation_weylRatio_heisenbergElem, New.Floors.Gauge.parseval_heisenbergMeasure_le}

\begin{proof}
(a) is \cref{lem:quadric-volumes}(a), (d). For the floor masses: if $f$ is left invariant under $R^{(b+1)}$ and $f(\sigma g)\le\Psi(\sigma^{-1}f_b)$ with $\Psi$ of integral at most $C$ over the vectors of size $7$ of the quadric, then the integral of
$f(\sigma g)$ over the $\sigma$ with $\sigma g$ near at $b+1$ is at most $C$: replace $g$ by $\xi g$ in the box, $\xi\in R^{(b)}$, and note that the vectors $\sigma^{-1}f_b$ that count have size $1+6$. With (a) this gives floor masses at most $\Lambda^{99\cdot13n}$ times
the volume of the vectors of size $11$ of $X'$.

(b) In the coordinates of the floor basis, solve for $v$ and $y$ in two different blocks (\cref{lem:quadric-volumes}(a)); the kernel then acts on the orthonormal coordinates of $X'$, off both blocks, where $\psi(\xi h(v,y))$ is a
character in $y_X$ with frequency $\xi v_X$, and Plancherel's formula on $X'$ bounds it by $(c/\abs\xi)^{\dim X'}$ on square norms. Cauchy--Schwarz in the fibres of the blocks costs the masses of the blocks, $\Lambda^{99n(i+6)}$ and
$\Lambda^{99n(j+6)}$ by \cref{lem:quadric-volumes}(b).

(c) \emph{Correlations along $N$.} Let $n$ be the Heisenberg element of $(\omega,\beta)$. Moving $n$ to the left of $\sigma$ and applying the equivariance of the correlation to $\sigma n\sigma^{-1}$ (\cref{lem:pairing-kernel}), the correlation from floor $a+1$
on at $(n^\varepsilon x,ny)$ is the integral over floor $a+1$ of $\psi(-\xi h(\omega,\sigma^{-1}f_{a+1}))$ times the correlation from floor $a+2$ on at $(\sigma x,\sigma y)$; for the twist $w_q^{-1}w_p$ conjugation multiplies $\sigma_0$ on $N$ by $p_a/q_a$ if
$a<j$, so the frequency is $(p_a/q_a-\varepsilon)/M$ or $(1-\varepsilon)/M$. \emph{Parseval.} The correlation along $N$ is therefore a Fourier transform in the next frame vector. Fix $n_0$ in the support, write the element that moves
$x$ to bounded size as $tr$ with $t\in R^{(a+1)}\cap G^{(a)}$, $r\in U_{(<a+1)}$, and substitute $n=r^{-1}t^{-1}n(v)trn_0$; the measure is invariant under the group on both sides and under conjugation by $t$, the vector part of $n(v)$ is
$t^{-1}v+z$, and a lift of $(n(v)^{-1}-1)e^*_a/u$ has size $j$. Plancherel's bound (b) on floor $a+1$ at the frequency $-\xi\bar u$, with the measure of the Heisenberg group from \cref{lem:quadric-volumes}(c), gives the claim.
\end{proof}

\begin{lemma}[Stable vectors and the depth]\label{lem:stable}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A vector orthogonal to the $e_b$, $b<l$, and short from $g$ and $g'$ is stable at $g$, $g'$ with the same lift. The sets $\mathfrak d_a(x,y)$ form an open family in $(x,y)$, have nonzero finite volume, are unchanged when both points
are moved by an element of $R^{(a+1)}$ or the second point alone by an element of $U_{(<a)}$; hence so are the depths, which are measurable, nonzero and finite.
\item $\wp_{a+1}=\wp_a\cdot\mathrm{dp}_a^{-s}$, the weights are nonzero, finite, measurable and invariant under $R^{(j)}$ on both points, and the inverse weight (set to $0$ off the points near at $j$) is left invariant under $R^{(j)}$.
\item (Common bounds.) Let $W$ be the set of vectors of $X'$ killed by the rows of a matrix $v$ and short from $g$ and $gx$, and let $\varphi(u)$ bound $1/\vol\langle u,W\rangle$ and the volume of the $c$ with $\langle cu,W\rangle$ inside the
product differences. If $\sigma$ moves $W$ to vectors orthogonal to the $e_b$, $b<a$, then $\mathrm{dp}_a(\sigma g,\sigma gx)\le\varphi(y_X)$ for $y=\sigma^{-1}e_a$.
\end{enumerate}
\end{lemma}
\lean{New.Floors.PlaceData.depthWeight_mul_left, New.Floors.PlaceData.depthWeight_ne_zero_and_ne_top, New.Floors.PlaceData.measurable_depth, New.Floors.measurable_depthWeight, New.Floors.PlaceData.IsCommonBound.inv_volume_le, New.Floors.PlaceData.IsCommonBound.lintegral_le, New.Floors.PlaceData.IsCommonBound.measurable, New.Floors.PlaceData.IsCommonBound.volume_le}

\begin{proof}
(a) By definition a vector $\omega$ orthogonal to the $e_b$, $b<a$, is \emph{stable} at $x$ and $x'$ if the pair $(x^{-1}\omega,x'^{-1}\omega')$ is close for some lift $\omega'$ of its class; if $\omega$ is short from both points, $\omega'=\omega$ is such a lift. \emph{Openness.} Let $c=h(e_a,\omega)$
with $\omega$ stable at $x$, $xy$ and lift $\omega'$. The product $h(e_a,\omega)$ is the coordinate of $\omega$ at $e^*_a$; adding the same multiple of $e^*_a$ to $\omega$ and to $\omega'$ keeps the orthogonality to the $e_b$, $b<a$, and the congruence, and changes $c$
by that multiple. Close pairs form an open set and the readings at the two points are continuous in $(x,y)$, so all $c'$ near $c$ lie in $\mathfrak d_a(x',y')$ for $(x',y')$ near $(x,y)$. \emph{Volume.} The pair $(0,0)$ is close, so $0\in\mathfrak d_a(x,y)$, and the set is open,
hence of positive volume. It is bounded: $c=h(x^{-1}e_a,x^{-1}\omega)$ lies in the image of the compact closure of the close pairs under a continuous map, so the volume is finite. \emph{Invariance.} For $\xi\in R^{(a+1)}$ the vectors $\xi\omega$ and $\xi\omega'$ are read
at $\xi x$ and $\xi xy$ as $\omega$ and $\omega'$ are at $x$ and $xy$; they are orthogonal to the $e_b$, $b<a$, and congruent (\cref{lem:sizes}(d)); and $h(e_a,\xi\omega)=h(\xi^{-1}e_a,\omega)=h(e_a,\omega)$, as $\xi^{-1}e_a$ is $e_a$ plus a combination of the $e_b$, $b<a$,
which are orthogonal to $\omega$. For $\nu\in U_{(<a)}$ acting on the second point alone, replace the lift $\omega'$ by $\nu\omega'$, a lift of the same class since $\nu$ acts as $1$ on $Y^{(a)}$; its reading at $\nu z$ is that of $\omega'$ at $z$. The depth
$\mathrm{dp}_a=1/\vol\mathfrak d_a$ is therefore nonzero, finite and invariant in the same way; it is measurable because $\{(x,y,c):c\in\mathfrak d_a(x,y)\}$ is open, so the volume of its sections is lower semicontinuous.

(b) The weight of length $j$ is by definition $\wp_j=\prod_{a<j}\mathrm{dp}_a^{-s}$, which gives the recursion; each factor is nonzero, finite and measurable by (a). An element of $R^{(j)}$ lies in $R^{(a+1)}$ for $a<j$, so every factor, and the weight, is invariant
when both points are moved by it. Nearness at $j$ is invariant under $R^{(j)}$, a group, so the inverse weight, extended by $0$, is left invariant under $R^{(j)}$.

(c) Let $w\in W$. The vector $\sigma w$ is orthogonal to the $e_b$, $b<a$, by hypothesis, and its readings at $\sigma g$ and $\sigma gx$ are $g^{-1}w$ and $(gx)^{-1}w$, a close pair, as $w$ is short from $g$ and $gx$. By (a) it is stable at $\sigma g$, $\sigma gx$, and
$h(e_a,\sigma w)=h(\sigma^{-1}e_a,w)=h(y,w)$. Hence $\mathfrak d_a(\sigma g,\sigma gx)$ contains $\langle y,W\rangle=\{h(y,w):w\in W\}$, which depends only on $y_X$, as $W\subseteq X'$. Hence $\vol\mathfrak d_a\ge\vol\langle y_X,W\rangle\ge1/\varphi(y_X)$, and
$\mathrm{dp}_a(\sigma g,\sigma gx)\le\varphi(y_X)$.
\end{proof}

\begin{proposition}[Depth]\label{prop:depth}
Let $\Gamma$ be a gauge, $x$ a position and $s$ the volume exponent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Deep vectors are rare.) For every $g$ the integral of $\mathrm{dp}_a(\sigma g,\sigma gx)^s$ for $\theta_a$ over the $\sigma$ with $\sigma g$ near at $a+1$ is at most $\Lambda^{10^4n}$.
\item (Long coordinates force depth.) If $g\in K$ and $g^{-1}y$ lies in the position ball, the integral of $\mathrm{dp}_a(g,ny)^{-s}$ over the $n$ in the Heisenberg group of floor $a$ with $ny$ close below
$a$ at $g$ is at most $\abs M^{r_a+1/2}\Lambda^{4600n}$.
\item (The weights.) For a head $p$ of length $j$ and $g$ near at $j$, the integral of the inverse weight $\wp_j^{-1}$ at $w_p\nu g$ over the Heisenberg measures below $j$ is at most $\Lambda^{10^6n^3}\prod_{a<j}\abs{p_a}^{-(r_a+1/2)}$;
and the integral of $\wp_j$ over the $\nu$ with $g^{-1}\nu y$ in the position ball is at most a product of constants $\Lambda^{O(n^2)}$, one for each floor.
\item (Bounded depths bound the position.) If $x$, $xy$, $w_p^{-1}x$, $w_q^{-1}xy$ are near at $j$ for heads $p$, $q$ of length $j$ and $M^{-1}$ has size $1$, then for $a<j$ the set $\mathfrak d_a(x,y)$ contains a unit
whose inverse has size $10n$; and if every $\mathfrak d_a$, $a\ge j$, contains such a unit, then $(y-1)/M$ has size $99n$.
\end{enumerate}
\end{proposition}
\lean{New.Floors.PlaceData.IsShortFrom.isStable, New.Floors.PlaceData.isOpen_setOf_mem_stableProducts, New.Floors.PlaceData.stableProducts_mul_left, New.Floors.PlaceData.stableProducts_unipotentBelow_mul, New.Floors.PlaceData.volume_stableProducts_ne_zero_ne_top, New.Floors.PlaceData.depth_ne_zero, New.Floors.PlaceData.depth_ne_top, New.Floors.PlaceData.depth_mul_left, New.Floors.PlaceData.depth_unipotentBelow_mul, New.Floors.PlaceData.le_depth_iff, New.Floors.PlaceData.IsCommonBound.depth_le, New.Floors.PlaceData.depthWeight_succ, New.Floors.PlaceData.depthWeight_div_succ, New.Floors.PlaceData.invDepthWeight_mul_left, New.Floors.PlaceData.measurable_invDepthWeight, New.Floors.Gauge.isOrthogonalBelow_orthonormalPart_mulVec, New.Floors.Gauge.floorMassLe_depth_pow, New.Floors.Gauge.floorsConst, New.Floors.Gauge.mulVec_apply_inl_of_mem_floorGroup, New.Floors.Gauge.lintegral_depth_pow_section_le, New.Floors.Gauge.lintegral_invDepthWeight_succ_le, New.Floors.Gauge.lintegral_invDepthWeight_le, New.Floors.Gauge.lintegral_mul_invDepthWeight_le, New.Floors.Gauge.floorConst, New.Floors.Gauge.form_sub_form_heisenbergElem_inv_mulVec, New.Floors.Gauge.closeBelow, New.Floors.Gauge.hasMatrixSize_mul_inv_sub_one, New.Floors.Gauge.exists_lift_of_mem_closeBelow, New.Floors.Gauge.form_inv_mulVec_inv_mulVec_cancel, New.Floors.Gauge.star_smul_orthonormalPart_dotProduct, New.Floors.Gauge.lintegral_heisenbergMeasure_inv_depth_le, New.Floors.Gauge.lintegral_depthWeight_succ_le, New.Floors.Gauge.lintegral_depthWeight_le, New.Floors.Gauge.exists_hasMatrixSize_of_isNear, New.Floors.Gauge.hasShortDual_of_mem_stableProducts, New.Floors.Gauge.gaugesDifferLe_last_quotient_of_close, New.Floors.Gauge.hasMatrixSize_sub_one_of_forall_stableProducts, New.Floors.Gauge.exists_unit_mem_stableProducts_of_isHead, New.Floors.Gauge.hasMatrixSize_sub_one_of_stableProducts}

\begin{proof}
(a) For $g$ in the box the depth at $\sigma g$ is at most $\varphi(y_X)$, $y=\sigma^{-1}e_a$, for the common bound of the gauge (\cref{lem:stable}(c)); a subspace of large rank of common vectors exists by the gauge axiom. The bound over size $7$ on the quadric
comes from the bound $\Lambda^{99n(j+1)}$ for $\varphi^s$ over size $7+4$ on $X'$, at the cost of a factor $\Lambda^{99n(7+6)}$ (\cref{lem:quadric-volumes}(b)).

(b) \emph{The range.} Two points of the position ball give a matrix $(gx(gy)^{-1}-1)/M$ of size $14$: $y=M((y-1)/M)+1$ has size $3$, $gy$ size $5$ and its inverse size $9$. Hence, up to a factor in $U_{(<a)}$, $n^{-1}$ is the quotient of two points
close to $g$, and a lift $v$ of $(n^{-1}-1)e^*_a$ has $v/M$ of size $17$. \emph{The pairing.} Pair a stable vector $\zeta$ with a common vector $u$ of $g$ and $y$: by unitarity $g$ and $y$ drop out, and for the Heisenberg element $n$ of $(\omega,\beta)$ the
identity $h(\zeta,o)-h(n^{-1}\zeta',o)=\overline{h(e_a,\zeta)}h(\omega,o)$ shows that the inverse depth at $g$ and $ny$ is at most $\varphi(\omega_X/M)$. Integrating by \cref{lem:quadric-volumes}(c) with $u=M$, the skew variable adds $17+2$ to the
exponent, and the total is at most $4600n$.

(c) \emph{Inverse weights.} Move $g$ into the box and induct on the length. At floor $a$ the vector $(w_pn\nu)^{-1}e_a$ is a lift of a point of the section $h(e_a,z)=\bar p_a$ (\cref{lem:quadric-volumes}(d)), and its depth is at most $\varphi(z_X)$ for the
common vectors orthogonal to the earlier vectors $(w_pn\nu)^{-1}e_b$, multiples of the $\nu^{-1}e^*_b$; the section integral gives $\abs{p_a}^{-(r_a+1/2)}\Lambda^{10^6n^2}$, the weight of length $a$ does not see the new Weyl and Heisenberg factors, and
the measure is invariant under $n$ and under conjugation by the element that moved $g$. There are at most $n$ floors. \emph{Weights.} Unless the integral vanishes, some $g^{-1}\tau y$ is a close position; translate by $\tau$. On a coset
$U_{(<a)}z$ the depth of $e_a$ is constant (\cref{lem:stable}(a)), so it leaves the integral, and Fubini with (b) gives the factor $\abs M^{r_a+1/2}\Lambda^{4600n}$ at floor $a$.

(d) \emph{Under a head.} At $z=x$ and $z=xy$ the vector $z^{-1}e^*_a$ has size $8\varrho+7$ (\cref{prop:two-gauges}(c)), so a small multiple of $e^*_a$ is short from both points, and its product with $e_a$ is a unit of $\mathfrak d_a$ with inverse of size $10n$.
\emph{The position.} A unit $c\in\mathfrak d_a$ with $c^{-1}$ of size $1$ gives a short dual of size $5$ modulo $M$: divide a stable vector by $c$. If $ux$ and $vxy$ lie in the box with $(vxy-ux)/M$ of size $2$, the lengths at $x$ and $xy$ differ by size
$9$ modulo $M$ on $Y^{(\varrho)}$, the lift being $v^{-1}u\omega$ and $x^{-1}\omega-(xy)^{-1}v^{-1}u\omega=(vxy)^{-1}(vxy-ux)x^{-1}\omega$. Descend from $Y^{(\varrho)}$ to the whole space by \cref{prop:two-gauges}(b): each floor costs $4\cdot5+12$, and $9+32\varrho$
leaves room below $99n$; below $j$ the heads provide the units, from $j$ on the hypothesis does.
\end{proof}

\subsection{One frame, two frames, and the gains}\label{ss:frames-gains}
Write $\mathrm{ws}_l(g)=\wp_l(g,gx)\abs{k_{l+1}(g,gx)}^2$ for the \emph{weighted square} of floor $l$, $\mathsf b_l$ for the sums $\mathsf b_l(g)=\int(\mathrm{ws}_l+\mathsf b_{l+1})(\sigma g)\,d\theta_l(\sigma)$ ($l<n$, and $0$ from $n$ on), and
$\mathsf B_l$ for the integral of $\mathsf b_l$ over the floors below $l$, the \emph{second moment} of one frame. The \emph{cost} of floor $l$ on the position ball is $\abs M^{r_l+1/2}c^{\dim X'}\Lambda^{4900n}$. The weighted product
$\Pi_j(x)$ is the product of the second moments of the two correlations at $x$, times the squared product of the $\abs{p_a}^{-(r_a+1/2)}$ over $a<j$ and the cube of $\Lambda^{10^6n^3}$.
\lean{New.Floors.PlaceData.weightedSquareSum.induct_unfolding}

\begin{lemma}[One frame]\label{lem:one-frame}
Let $k$ be a pairing kernel at floor $j$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\int\abs{k_{l+1}(\sigma g,\sigma gx)}^2d\theta_l(\sigma)\le\mathsf b_l(g)/\wp_l(g,gx)$; the weighted squares and their sums are measurable, left invariant under $R^{(l+1)}$, resp.\ $R^{(l)}$, and zero off the points near at
$l+1$, resp.\ $l$; and $\mathsf B_l$ is the integral of $\mathrm{ws}_l$ over the floors up to $l$ plus $\mathsf B_{l+1}$, so $\mathsf B_l\le\mathsf B_0$.
\item (Cauchy--Schwarz on a floor.) If for every $z$ the $\theta_l$-integral of $u(\sigma z)$ over the $\sigma$ with $\sigma z$ near at $l+1$ is at most $K$, and $\abs{k_{l+1}(\sigma g,\sigma y)}^2\le u(\sigma g)v(\sigma)$, then the square of the
$\theta_l$-integral of $\abs{k_{l+1}(\sigma g,\sigma y)}$ is at most $K\int v\,d\theta_l$.
\item (One floor up.) The cut square of floor $l$ (the squared correlation above floor $l$, set to $0$ where the positions of $(g,y)$ in the position ball have measure zero) has integral over the Heisenberg group of floor $l$, at
$(g,ny)$, at most the cost of floor $l$ (or $1$ at the top floor) times the integral of the cut square of floor $l+1$ over floor $l+1$.
\item (One frame.) Over the position ball the weighted square of floor $l$ has integral at most the product of the costs of the floors times the squared $L^2$ norm of $k$, and $\int\mathsf B_j\,d\mathsf M$ over the position ball is at most $n$
times this.
\end{enumerate}
\end{lemma}
\lean{New.Floors.PlaceData.lintegral_partialCorrelation_sq_le, New.Floors.PlaceData.IsPairingKernel.measurable_weightedSquareSum, New.Floors.PlaceData.IsPairingKernel.fixesLeft_weightedSquare_and_eq_zero, New.Floors.PlaceData.IsPairingKernel.fixesLeft_weightedSquareSum_and_eq_zero, New.Floors.PlaceData.IsPairingKernel.pivotL1Norm_sq_le, New.Floors.PlaceData.IsPairingKernel.pivotL1Norm_sq_le_of_floorMassLe_one, New.Floors.PlaceData.IsPairingKernel.weightedSquareIntegral_eq_add_succ, New.Floors.PlaceData.IsPairingKernel.weightedSquareIntegral_le_weightedSquareIntegral_zero, New.Floors.Gauge.lintegral_invDepthWeight_floorMeasure_le, New.Floors.Gauge.lintegral_invDepthWeight_descConv_le, New.Floors.PlaceData.IsPairingKernel.lintegral_weightedSquare_le_weightedSquareSum, New.Floors.lintegral_weightedSquareIntegral_le_of_lintegral_le, New.Floors.PlaceData.IsPairingKernel.enorm_partialCorrelation_mul_of_mem_unipotentBelow, New.Floors.Gauge.closeMass, New.Floors.Gauge.cutSquare, New.Floors.Gauge.climbConst, New.Floors.Gauge.closeMass_mul_mul, New.Floors.Gauge.measurable_cutSquare, New.Floors.Gauge.exists_centre_of_isNear, New.Floors.Gauge.lintegral_cutSquare_le, New.Floors.Gauge.exists_factor_cutSquare_le, New.Floors.Gauge.lintegral_weightedSquare_le, New.Floors.Gauge.lintegral_weightedSquareIntegral_le}

\begin{proof}
(a) The weight is invariant under the floor group of $l$, so it leaves the integral of the weighted square, a part of $\mathsf b_l$. Invariance: left translation by $R^{(l+1)}$ multiplies the kernel by a character value of modulus one, and
descending induction along the recursion of $\mathsf b_l$, with \cref{prop:floor-measures}(b) absorbing the translation; the vanishing off near points is the pairing kernel axiom. Splitting the last factor $\theta_l$ of the convolution of
the floors up to $l$ gives the recursion. (b) The floor measure lives on the floor group, so the integrand may be cut to the set where the mass bound holds; then Cauchy--Schwarz. (c) If the mass of the position ball is zero,
both sides vanish; otherwise it is the same at $\sigma g$, $\sigma y$ (substitute $\nu\mapsto\sigma^{-1}\nu t$). Below the top floor, write the element that moves $g$ into the box as $t\nu$ with $t\in R^{(l+1)}\cap G^{(l)}$ and $\nu\in U_{(<l+1)}$; for $n$
with $ny$ close below $l$, a lift of $(tn_0(tn)^{-1}-1)e^*_l$ divided by $M$ has size $17$ (\cref{prop:depth}(b)), and Parseval's inequality (\cref{prop:quadric-plancherel}(c)) with frequency $M^{-1}$ gives the cost of floor $l$. On the top floor
only $H$ is left, of mass at most $1$ on near points, and Cauchy--Schwarz gives the constant $1$. (d) \emph{Factorisation.} By induction on the floors from the top down, $\mathsf M$ factors as the convolution of the measure of the unipotent group
of the first $l$ floors with an s-finite measure $\rho$ (a form of Weil's quotient integral formula), and the integral of the cut square against $\rho$ and the floors up to $l$, times the costs of the floors below $l$, is at most the product
of all costs times the squared $L^2$ norm: above the top floor there is no cost; at each step the cut square of floor $l+1$ is left invariant under $U_{(<l+1)}$, so \cref{prop:floor-measures}(d) lets the second point move by $\sigma$, and (c) applies
for each second point. \emph{The weight.} Put $x=g^{-1}\nu y$ with $\nu$ in the unipotent group of the first $l$ floors: the modulus of the correlation does not depend on $\nu$, and the weight has integral over $\nu$ at most the product of
the costs (\cref{prop:depth}(c), second part). Summing over the floors $l$ from $j$ to $\varrho$ gives the factor $n$.
\end{proof}

\begin{theorem}[One frame and two frames]\label{thm:frames}
Let $\Gamma$ be a gauge, $\mathsf M$ a Haar measure, $k$ a correlation kernel at floor $j\le\varrho$, and $p$ a head of length $j$ with Weyl element $w_p$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (One frame.) Over the position ball, the integral of the weighted second moment $\int\wp_j(g,gx)\abs{k_{j+1}(g,gx)}^2d\mathsf m_j(g)$ is at most $n\prod_{l<\varrho}\Lambda_l$ times the squared
$L^2$ norm of $k$ for $\theta_{\varrho+1}*\dots*\theta_0$ in each variable, where the $\Lambda_l$ are the costs of the floors, powers of $\Lambda$.
\item (Separating the frames.) Let $B$, $B'$ be measurable, left invariant under $R^{(j)}$ and zero off the points near at $j$, and where $f\ne0$ let
\[
  f(g)^2\le C\,\frac{B(g)}{\wp_j(g,gx)}\cdot\frac{B'(w_p^{-1}g)}{\wp_j(w_p^{-1}g,w_p^{-1}gx)}.
\]
Then $(\int f\,d\mathsf m_j)^2\le CD^2\int B\int B'$, with $D=\Lambda^{10^6n^3}\prod_{a<j}\abs{p_a}^{-(r_a+1/2)}$. A variant holds when one pivot runs over a section of the isotropic cone.
\end{enumerate}
\end{theorem}
\lean{New.Floors.PlaceData.exists_ne_zero_of_pivotL1Norm_ne_zero, New.Floors.PlaceData.lintegral_partialCorrelation_sq_le, New.Floors.PlaceData.IsPairingKernel.measurable_weightedSquareSum, New.Floors.PlaceData.IsPairingKernel.fixesLeft_weightedSquare_and_eq_zero, New.Floors.PlaceData.IsPairingKernel.fixesLeft_weightedSquareSum_and_eq_zero, New.Floors.PlaceData.IsPairingKernel.pivotL1Norm_sq_le, New.Floors.PlaceData.IsPairingKernel.pivotL1Norm_sq_le_of_floorMassLe_one, New.Floors.PlaceData.IsPairingKernel.weightedSquareIntegral_eq_add_succ, New.Floors.PlaceData.IsPairingKernel.weightedSquareIntegral_le_weightedSquareIntegral_zero, New.Floors.Gauge.lintegral_invDepthWeight_floorMeasure_le, New.Floors.Gauge.lintegral_invDepthWeight_descConv_le, New.Floors.PlaceData.IsPairingKernel.lintegral_weightedSquare_le_weightedSquareSum, New.Floors.lintegral_weightedSquareIntegral_le_of_lintegral_le, New.Floors.PlaceData.IsPairingKernel.enorm_partialCorrelation_mul_of_mem_unipotentBelow, New.Floors.Gauge.closeMass, New.Floors.Gauge.cutSquare, New.Floors.Gauge.climbConst, New.Floors.Gauge.closeMass_mul_mul, New.Floors.Gauge.measurable_cutSquare, New.Floors.Gauge.exists_centre_of_isNear, New.Floors.Gauge.lintegral_cutSquare_le, New.Floors.Gauge.exists_factor_cutSquare_le, New.Floors.Gauge.lintegral_weightedSquare_le, New.Floors.Gauge.lintegral_weightedSquareIntegral_le, New.Floors.PlaceData.headDensity_sq_mul_eq_modulus, New.Floors.Gauge.headDensity_mul_lintegral_le_mul_pairingNormSq}

\begin{proof}
(a) is \cref{lem:one-frame}(d). (b) Cauchy--Schwarz with the weights crossed: $B$ at $g$ is paired with the inverse weight at $w_p^{-1}g$, and $B'$ at $w_p^{-1}g$ with the inverse weight at $g$,
\[
  \Bigl(\int f\Bigr)^2\le C\int\frac{B(g)}{\wp_j(w_p^{-1}g,\cdot)}\,d\mathsf m_j\cdot\int\frac{B'(w_p^{-1}g)}{\wp_j(g,\cdot)}\,d\mathsf m_j .
\]
In the first integral put $w_pg$ for $g$ (\cref{prop:floor-measures}(d)); in the second, $w_p^{-1}$ is the Weyl element of the head $\bar p$. Then integrate each inverse weight over the unipotent group of the floors below $j$ by
\cref{prop:depth}(c), the functions $B$, $B'$ being invariant under it. \emph{Section variant.} For a head of length $i+1$, pair $\wp_i\varphi_1^2$ at $g$ with the inverse weight of length $i+1$ at $w^{-1}g$, and $\wp_{i+1}\varphi_2^2$ at $w^{-1}g$
with that of length $i$ at $g$; where the left side is not zero both points are near and the weights cancel; integrate first over the Heisenberg group of floor $i$, which fixes the other factor, then shift by $w$ and integrate over floor $i$
and the unipotent group of the floors below. The inverse weight of length $i$ at $w_i(p)w_{i+1}(p)^{-1}g$ is the inverse weight of $g$ for points near at $i+1$, since it does not see the last factor of the Weyl element.
\end{proof}

\begin{theorem}[The gains at one position]\label{thm:gains}
Let $W$ be a cut Bessel function, $p$ a head of length $j\le\varrho$, $q$ a second sequence of units, $x$ a position and $\mathsf M$ a Haar measure. Write $\Pi_j(x)$ for the product of the weighted second
moments of the two correlations, times $\Lambda^{3\cdot10^6n^3}\prod_{a<j}\abs{p_a}^{-(2r_a+1)}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Frequency.) If $\psi(\eta z)=\psi(\xi z)$ for a unit $\xi$ and all $z$ of size $200n^2$, then with the weight $\psi(\eta Z_{jj})$, $\mathsf F_j(x)^2\le(c/\abs\xi)^{\dim X'}\Pi_j(x)$.
\item (Two heads.) If $j=i+1$ and $\xi=(p_i^{-1}-q_i^{-1})/M$ is a unit, then with weight $1$, $\mathsf F_j(x)^2\le(c/\abs\xi)^{\dim X'}\Pi_j(x)$.
\item (Deep vector.) If the mass of floor $j$ near the next floor is at most $V\ge1$ and $x$ has a deep vector of depth $\sigma^{-1}$, then $\mathsf F^\sharp_j(x)^2\le\sigma^sV^2\Pi_j(x)$.
\end{enumerate}
\end{theorem}
\lean{New.Floors.Gauge.sq_lintegral_le_mul_lintegral, New.Floors.Gauge.sq_lintegral_le_weightedSquareProduct, New.Floors.PlaceData.deepModulus, New.Floors.PlaceData.IsPairingKernel.measurable_deepModulus, New.Floors.PlaceData.IsPairingKernel.pivotL1Norm_le_sum_deepModulus, New.Floors.Gauge.lintegral_deepModulus_sq_le, New.Floors.Gauge.pivotL1Norm_sq_le_of_deep, New.Floors.Gauge.formMajorant_sq_le_of_floorMassLe, New.Floors.Gauge.formMajorant_sq_le_of_hasDeepVector, New.Floors.Gauge.formMajorant_sq_le, New.Floors.PlaceData.formMajorant_zero_eq, New.Floors.Gauge.formMajorant_zero_sq_le_of_hasDeepVector, New.Floors.Gauge.formIntegrandL1Norm_sq_le_of_char, New.Floors.Gauge.sub_one_mulVec_eStar_mem_vecsOfSize, New.Floors.Gauge.lintegral_heisenbergMeasure_le_of_heads, New.Floors.PlaceData.invDepthWeight_weylElem_of_isNear_succ, New.Floors.Gauge.lintegral_indicator_le_of_section, New.Floors.Gauge.sq_lintegral_mul_comp_weylElem_inv_le_of_section, New.Floors.Gauge.partialCorrelation_mul_eq_integral_sectionPoint, New.Floors.Gauge.lintegral_section_le, New.Floors.Gauge.formIntegrandL1Norm_sq_le_of_heads}

\begin{proof}
(a) Where the double integral does not vanish, $g$ and $w_p^{-1}g$ are near at $j$, and one $t$ moves both to bounded size; on the supports the Gram entry $Z_{jj}$ of $\sigma\tau^{-1}$ has size $200n^2$, where the hypothesis applies. Hence the weight
is the character $\psi(\xi Z_{jj})$, the inner integral is $f(\sigma)$ times the conjugate of a Fourier transform of the second correlation along the quadric of the pivot, and Cauchy--Schwarz in $\sigma$ with the Plancherel bound of
\cref{prop:quadric-plancherel}(b) for the correlation (the transform over the vectors of size $i$ is at most $\Lambda^{99n(i+6)}\Lambda^{99n(j+12)}(c/\abs\xi)^{\dim X'}$ times the squared $L^2$ norm on the floor) gives the gain; \cref{thm:frames}(b)
separates the frames.

(b) \emph{The phase of the lifts.} For $n$ in the Heisenberg group of floor $i$ let $y'$ be the point over $n$ of the section $h(e_i,y')=\bar p_i$. The next vector $y=\sigma^{-1}e_{i+1}$ is orthogonal to $e_i$ and $e^*_i$, so
$h(y',y)=-p_ih(\omega,y)$, and the correlation from floor $i+1$ on at $(ng,ng')$ is the integral over $y$ of $\psi(-\xi h(y',y))$ times the correlation from floor $i+2$ on, which does not depend on $y'$. \emph{Plancherel on the section.} Over the $n$
with $w_png$ near at $i+1$, the squared $L^2$ norm of $n\mapsto\int\psi(-\xi h(y',y))\varphi(\sigma)d\theta_{i+1}$ is at most $(c/\abs\xi)^{\dim X'}\abs{p_i}^{-(r_i+1/2)}\Lambda^{10^6n^3}$ times that of $\varphi$: apply Parseval along $N$ with frequency
$-\xi p_i$ and scale $p_i^{-1}$ to the set of $n$ at which both $w_png$ and $ng$ are near; some $t\in G^{(i+1)}$ moves $ng$ to size $99n^2$, and the column $(t_0n_0(tn)^{-1}-1)e^*_i$ has size $198n^2+6$, so $p_i$ times it has size $999n^2$.
Separating the frames with the first pivot on a section (\cref{thm:frames}(b), variant) gives the gain.

(c) \emph{The cut at the first deep vector.} If for each $\sigma$ in the floor group with $k(\sigma g,\sigma gx)\ne0$ some vector from floor $l$ on has depth at least $D$, then the integral over floor $l$ of the modulus of the correlation from floor $l+1$ on is at most a
sum over $a$ with $l\le a<\varrho$ of the integrals, over the floors from $l$ to $a$, of the modulus cut to the points at which the vector of floor $a$ has depth at least $D$: downward induction on $l$, a frame being deep on floor $l$ or its first deep
vector coming later. \emph{One piece.} Cauchy--Schwarz against the inverse weight of length $a+1$, whose integral is a power of $\Lambda$ times the inverse weight of length $l$ (\cref{lem:one-frame}(a), with \cref{prop:depth}(a) on each floor), and
$1\le\sigma\,\mathrm{dp}_a$ where the cut modulus is not zero, give the square of a piece at most $\sigma^s\Lambda^{10^4n\varrho}\mathsf b_l/\wp_l$. Summing at most $\varrho$ pieces bounds the square of the first pivot by $\sigma^s\Lambda^{10^6n^3}\mathsf b_l/\wp_l$;
the second pivot is bounded by the mass $V$ (\cref{lem:one-frame}(b)). Where the second modulus is not zero, $W$ vanishes at neither translate, so both points are near along the whole orbit under the floor group, and the active points are the ones
considered; at floor $0$ every point is near as soon as the box is not empty, and both pivots give the same integral.
\end{proof}

\begin{theorem}[The sum over the shells]\label{thm:shells}
Let $S_i$ be shells of height $2^i$ for $\Gamma$ and heads $p$, $q$ of length $j\le\varrho$ (sets of positions covered by few position balls whose scales are at most $\Lambda\cdot2^{2i}$, such that a large height forces a
deep vector at each point) covering the support of $f$. Let $W$ be a cut Bessel function, $V\ge1$ bound the mass of floor $j$, $f\le\mathsf F^\sharp_j$, and for $e<1$ let $f(x)^2\le(Ve^s)^2\Pi_j(x)$ on the positions. If
$9\cdot10^7n^4+r\le s$, then
\[
  \kappa_j(p,q)\int f\,d\mathsf M\le V\min(1,e)^r\,\Lambda^{4\cdot10^8n^4}\,\mathcal N(W),
\]
with $\mathcal N(W)$ the shell normalisation of $W$, the squared $L^2$ norm of its correlation over $(U\backslash G)^2$ times the constants of the gauge.
\end{theorem}
\lean{New.Floors.PlaceData.shellNormalization, New.Floors.Gauge.IsShell, New.Floors.Gauge.IsShell.subset_positions, New.Floors.Gauge.IsShell.inv_height_mul_height, New.Floors.Gauge.IsShell.setLIntegral_le, New.Floors.Gauge.IsShell.setLIntegral_formMajorant_le, New.Floors.Gauge.IsShell.setLIntegral_le_inv_height, New.Floors.Gauge.lintegral_le_of_shells}
\lean{New.Floors.Gauge.IsShell.exists_cover, New.Floors.Gauge.IsShell.hasDeepVector, New.Floors.Gauge.IsShell.height_ne_top, New.Floors.Gauge.IsShell.one_le_height}

\begin{proof}
\emph{A gain on the position ball.} If $f^2\le e^2\Pi_j$ on a subset of the position ball of a gauge $\Gamma'$, then $\kappa_j(p,q)\int f$ over it is at most $e$ times $\mathcal N(W)$ times $\Lambda^{1500000n^3+1}\Lambda'^{25000n^2}$: square both sides, split by
Cauchy--Schwarz into two integrals of second moments, bound them by \cref{thm:frames}(a) (the second up to the modulus of left translation by $w_q^{-1}w_p$, \cref{prop:floor-measures}(c)), and note that in the product of
$\abs{p_aq_a}^{r_a}$, $\abs{p_a}^{-(2r_a+1)}$ and $\abs{p_a/q_a}^{r_a+1}$ the powers of $\abs{p_a}$ cancel and $\abs{q_0\cdots q_{j-1}}^{-1}\le1$ is left. \emph{One shell.} A shell of height $H$ is covered by at most $2H^{9n}$ position balls of
gauges with constants at most $\Lambda H^2$, so its integral is at most $e\Lambda^{2\cdot10^6n^3}H^{10^5n^2}\mathcal N(W)$. \emph{Remote shells.} If $H>\Lambda^{2400n^2}$ and $\tau^{800n^2}=H^{-1}$, every active point has a vector of depth at least
$\tau^{-2}$ after the head (the shell condition), and \cref{thm:gains}(c) gives the gain $V\tau^s$. \emph{Trading gain for height.} It suffices to find $g\le e$ with the gain $Vg^s$ and $g^{9\cdot10^7n^4}H^{1+10^5n^2}\le\Lambda^{29\cdot10^7n^4}$: below
the threshold take $g=e$, beyond it the smaller of $e$ and $\tau$; with $9\cdot10^7n^4+r\le s$ the shell contributes at most $H^{-1}V\min(1,e)^r\Lambda^{3\cdot10^8n^4}\mathcal N(W)$. \emph{Sum.} The heights are $2^i$ and $\sum_i2^{-i}=2$.
\end{proof}

\subsection{A real place}\label{ss:real-place}
At the complex place, with the Hermitian space of $\varrho$ hyperbolic planes, the standard positive form on $\kappa$ and one vector $z$ with $h(z,z)=-1$, the \emph{real place sizes} are $\rho=b^{6n+2}\ge8r$ for the
box radius, $b\ge2$, $k=s+3n+6\ge n^7$, $s>10^9n^3$ and $\varrho\ge10^8$. The place datum has box $\norm x\le\rho$, close pairs of squared length less than $1$, and Haar measure; the gauge measures sizes by powers of $L$. A
\emph{cut Bessel function at a real place} is the cut, at size $\rho$, of a normalised Bessel function of irreducible type $\pi$ (\cref{def:bessel-system}), forming a cut pair with base $b$ and decay rate $f$. Its
normalised forms are $\mathcal J_i=c_W\mathcal I_i$, $c_W=\vol\U(k)/(\vol\U(r)(\lambda\#I)^2)$, and its \emph{normalised cell integral} $\Xi(p)$ is the orbital integral at the chart of the top floor, times the scalar
$\sqrt{c_G}(\abs{x_\varrho}^2-1)^{(k-1)/2}\abs I^{-1}\prod_{a<\varrho}\abs{x_a}^{k+1+2(\varrho-a-1)}$ of \cref{thm:main-term}(a).
\lean{New.Floors.dualColumnGaussian, New.Floors.heisenbergElem_mulVec_single_eStar, New.Floors.heisenbergElem_mulVec_single_eStar_of_lt, New.Floors.dualColumnGaussian_succ_mul_heisenbergElem, New.Floors.lintegral_heisenbergMeasure_complex, New.Floors.lintegral_dualColumnGaussian_ascConv, New.Floors.dualColumnGaussian_inv, New.Floors.lintegral_dualColumnGaussian_inv_besselHaar, New.Floors.ascConv_heisenbergMeasure_eq_besselHaar, New.Floors.RealPlaceSizes, New.Floors.norm_apply_le_one_of_sq_add_sq_lt_one, New.Floors.map_embedH_mconv_dirac, New.Floors.RealPlaceSizes.complexData, New.Floors.RealPlaceSizes.haarRatio, New.Floors.RealPlaceSizes.leGramFibre_mconv_floorMeasure, New.Floors.apply_of_mem_floorUnipotent, New.Floors.RealPlaceSizes.leGramFibre_partialGroupMeasure, New.Floors.RealPlaceSizes.inv_groupMeasure_le, New.Floors.RealPlaceSizes.groupMeasure_eq_haarRatio_smul, New.Floors.RealPlaceSizes.haarRatio_le, New.Floors.RealPlaceSizes.lintegral_quotientMeasureFrom_eq_haarRatio_mul, New.Floors.RealPlaceSizes.haarRatio_ne_zero_and_groupMeasure_eq_smul, New.Floors.volume_closedBall_pi_complex, New.Floors.exists_unitary_mul_submatrix_eq_zero, New.Floors.measurePreserving_normSq_prod_compl, New.Floors.norm_unitary_conjTranspose_mulVec_le, New.Floors.setLIntegral_inv_pow_sphereDensity_le, New.Floors.exists_orthonormal_ker_lintegral_le, New.Floors.RealPlaceSizes.four_le, New.Floors.RealPlaceSizes.norm_sq_mulVec_of_fixed, New.Floors.RealPlaceSizes.norm_le_of_mem_productDifferences, New.Floors.RealPlaceSizes.closedBall_subset_image_commonVectors, New.Floors.volume_closedBall_eq_ofReal_pi_mul_sq, New.Floors.inv_volume_le_of_closedBall_subset, New.Floors.volume_le_of_subset_closedBall, New.Floors.J₁_mulVec_eq_self_of_apply_eq, New.Floors.RealPlaceSizes.card_freeIndex_complexData, New.Floors.RealPlaceSizes.card_freeIndex_complexData_le, New.Floors.RealPlaceSizes.exists_rank_le_and_fixed_of_mulVec_eq_zero, New.Floors.RealPlaceSizes.exists_orthonormal_mul_eq_zero_and_fixed, New.Floors.RealPlaceSizes.exists_isCommonBound, New.Floors.norm_toLp_sq_le, New.Floors.RealPlaceSizes.smul_mem_closePairs, New.Floors.RealPlaceSizes.gauge, New.Floors.RealPlaceSizes.mem_gauge_ofSize_iff, New.Floors.RealPlaceSizes.norm_leadingMinor_le_of_isNear, New.Floors.lengthAt, New.Floors.inducedLength, New.Floors.realDepth, New.Floors.lengthAt_nonneg, New.Floors.lengthAt_smul, New.Floors.inducedLength_nonneg, New.Floors.realDepth_nonneg, New.Floors.inducedLength_sq_lt_iff, New.Floors.realDepth_lt_iff, New.Floors.RealPlaceSizes.mem_stableProducts_iff, New.Floors.RealPlaceSizes.stableProducts_eq, New.Floors.RealPlaceSizes.depth_eq, New.Floors.RealPlaceSizes.lengthLeAt_of_lengthAt_le, New.Floors.RealPlaceSizes.lengthAt_le_of_lengthLeAt}
\lean{New.Floors.IsCutBessel, New.Floors.positionBall, New.Floors.measurableSet_positionBall, New.Floors.dyadicShell, New.Floors.exists_mem_dyadicShell, New.Floors.notMem_positionBall_of_mem_dyadicShell, New.Floors.IsCutBessel.formConst, New.Floors.IsCutBessel.isCut_complexData, New.Floors.IsCutBessel.mem_ofSize_gauge, New.Floors.IsCutBessel.isHead_gauge_iff, New.Floors.IsCutBessel.norm_leadingMinor_le_of_besselOrbitalIntegral_ne_zero, New.Floors.IsCutBessel.mul_pow_four_le_s, New.Floors.IsCutBessel.volumeExponent_eq, New.Floors.IsCutBessel.max_pow_le_mul_max_one_pow, New.Floors.IsCutBessel.headWeight_succ_of_le, New.Floors.IsCutBessel.exists_gauge_isHead, New.Floors.IsCutBessel.pairingNormSq_le, New.Floors.IsCutBessel.formMajorant_eq_zero_of_lt, New.Floors.IsCutBessel.floorForm_eq_zero_of_lt, New.Floors.IsCutBessel.exists_sq_le_realDepth, New.Floors.IsCutBessel.hasDeepVector_of_notMem, New.Floors.IsCutBessel.floorMassLe, New.Floors.IsCutBessel.one_le_massBound, New.Floors.IsCutBessel.two_mul_div_pow_le_of_pow_le, New.Floors.IsCutBessel.isShell_dyadicShell, New.Floors.IsCutBessel.formConst_mul_lintegral_le, New.Floors.IsCutBessel.formConst_mul_setLIntegral_compl_positionBall_le, New.Floors.IsCutBessel.lintegral_formMajorant_ne_top, New.Floors.IsCutBessel.shell_bound_le_dampedPower, New.Floors.IsCutBessel.pi_sq_div_sq_pow_le, New.Floors.IsCutBessel.norm_floorForm_le}
\lean{New.Floors.RealPlaceSizes.complexData_boxSet, New.Floors.RealPlaceSizes.complexData_closePairs, New.Floors.RealPlaceSizes.complexData_levelUnit, New.Floors.RealPlaceSizes.complexData_measureH, New.Floors.RealPlaceSizes.complexData_positions, New.Floors.RealPlaceSizes.complexData_toHyperbolicBasis, New.Floors.RealPlaceSizes.complexData_topFloorMeasure, New.Floors.RealPlaceSizes.eight_mul_r_le_rho, New.Floors.RealPlaceSizes.k_eq, New.Floors.RealPlaceSizes.mul_cube_lt_s, New.Floors.RealPlaceSizes.pow_seven_le_k, New.Floors.RealPlaceSizes.rho_eq, New.Floors.RealPlaceSizes.ten_pow_le_varrho, New.Floors.RealPlaceSizes.two_le_b, New.Floors.IsCutBessel.irreducible, New.Floors.IsCutBessel.toIsCutPair, New.Floors.IsCutBessel.toRealPlaceSizes}

\begin{proposition}[The place $\C$]\label{prop:complex-place}
Assume the real place sizes.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The convolution of the Heisenberg measures is Lebesgue measure in the free entries of $U$; the group measure is a positive finite multiple $h_\C$ of the Haar measure of $G_1$, with $h_\C\le\vol\U(r)/\vol\U(k)$, and
for $U$-invariant functions $\int d(\theta_{\varrho+1}*\dots*\theta_0)=h_\C\int_{U\backslash G_1}$.
\item For $x$, $y\in G_1$ and a matrix $v$ with at most $n$ rows there are, for every $d\le\dim X'-3n$, $d$ orthonormal vectors of $X'$ killed by $v$ and carried by $x^{-1}$ and $(xy)^{-1}$ into the space on
which the form is the identity; hence common bounds as in \cref{prop:depth}(a) exist.
\item $\mathfrak d_a$ is a disc and $\mathrm{dp}_a=\pi^{-1}\inf_\zeta(\abs\zeta_x^2+\abs\zeta_{xy}^2)$ over the duals $\zeta$ of $e_a$ in $Y^{(a)}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) \emph{Heisenberg measures.} At $\C$ the Heisenberg element of floor $a$ with vector $v$ and skew parameter $ri$ puts $v$ and $r$ into the free entries of the column $e^*_a$ and fixes the earlier $e^*_b$, while an element of $U_{(<a)}$ keeps the free
entries of the column $e^*_a$. Hence the Gaussian $\exp(-\pi\sum_{b<l}(\sum_i\abs{g_{i,e^*_b}}^2+(\im g_{e_b,e^*_b})^2))$ factors into a standard Gaussian on the Heisenberg group of the last floor and the Gaussian of the lower floors, and has
integral $1$ against $\eta_0*\dots*\eta_{l-1}$, by induction. At $y^{-1}$ this Gaussian is the standard Gaussian in the free entries of the rows $e_a$ of $y$, as $y^{-1}=J_1y^*J_1$; so it has integral $1$ against the Haar measure of $U$ too.
Both measures are invariant under $U$ and give the Gaussian the integral $1$, hence they agree. \emph{Haar measure.} The group measure is right invariant (\cref{prop:floor-measures}(b)), hence a multiple $h_\C$ of the Haar measure of
the unimodular group $G_1$. For the bound compare two descriptions of the fibre measure of the Gram map on the tuples $(y_0,y^*_0,\dots,y_{\varrho-1},y^*_{\varrho-1},y_\varrho)$: by Haar measure, and by choosing the vectors in turn (adding the frame
vector $e_a$, then the dual $e^*_a$; each floor measure, halved, is at most the fibre measure), which gives that the image of the group measure under inversion is at most $\vol\U(r)/\vol\U(k)$ times Haar measure; compare the measures of a
ball. For $U$-invariant $f$: $\mathsf M=du*\theta$, so $(g,u)\mapsto ug$ carries $\theta\times du$ to $h_\C$ times Haar measure, and $\theta$ represents the quotient. (b) The conditions $vw=0$ and that $x^{-1}w$, $(xy)^{-1}w$ lie in the space on which $J_1$ is the
identity are at most $3n$ linear conditions on $X'$; take $d$ columns of a unitary matrix in the kernel of the matrix of the conditions (eigenvectors of $C^*C$ for the eigenvalue $0$). For the common bound put $\varphi(u)=36/\abs{O^*u}^2$: if
$\abs{O^*u}^2=t\ne0$, the products of $u$ with the common vectors cover the disc of radius $\sqrt t/2$ (a multiple of $OO^*u$ of length at most $\frac12$), so $1/\vol\langle u,W\rangle\le36/t$, and the product differences lie in the unit disc; passing to
the basis $Q$ of a unitary completion and keeping of the coordinates in the block only $\abs{O^*u}^2$, the integral of $(36/\abs{O^*u}^2)^s$ over the vectors with entries at most $L^j$ is at most $(L^2)^{99n(j+1)}$, by the integral of
$(36/r)^s$ against the density $\pi^{s+1}r^s/s!$. (c) A number $c$ lies in $\mathfrak d_a$ exactly when $c=h(e_a,\omega)$ for $\omega$ orthogonal to the $e_b$, $b<a$, with a lift $\omega'$ of its class and $\abs\omega_x^2+\abs{\omega'}_{xy}^2<1$; for
$c\ne0$ write $\omega=c\zeta$ with $h(e_a,\zeta)=1$, and the bound $1$ on the squared lengths becomes $1/\abs c^2$. Hence $\mathfrak d_a$ is the disc $\abs c^2d<1$ for the infimum $d$, of area $\pi/d$.
\end{proof}

\begin{lemma}[Shells at a real place]\label{lem:real-shells}
Let $W^\flat$ be a cut Bessel function at a real place and $p$, $q$ heads of length $j\le\varrho$ for the gauge of size $L\ge\rho$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every list there is $L\ge\rho$ making $p$, $q$ heads of length $j$ with $L^K\le\rho^K$ times the weights of the heads (of exponent $K$, cut-off $R$ bounding the partial products); the squared $L^2$ norm of the
correlation over $(U\backslash G_1)^2$ is at most $h_\C^2\#I$; and the forms vanish if a partial product of $p$ or $q$ exceeds $\rho^{9n}$.
\item (Far means deep.) If $x$ is outside the position ball at a scale $T\ge L^{11n}$ and $T^{-1}\le\tau/2$, every active point has a vector $e_a$, $a\ge j$, of depth at least $\tau^{-2}$; the dyadic shell of height $2^i$ (the least power of
$2$ bounding the entries of $x-1$) is a shell for this gauge; and the floor masses are at most $(\pi\rho^{24})^k\rho^{9999n}$.
\item For $1\le t$ and $\varphi$ below the majorant with $\varphi^2\le((\pi\rho^{24})^k\rho^{9999n}t^{-s})^2\Pi_j$ if $t>1$, the normalised integral of $\varphi$ times $\#I$ is at most $\Theta L^{10^9n^4}\rho^{24k}t^{10^8n^4}t^{-s}$; the majorants
are integrable; and if $\mathsf F_j(x)^2\le(\pi/\abs y)^{2(k-5)}\Pi_j(x)$ for every gauge adapted to $p$, then $\#I\abs{c_W\mathcal I_j}\le\Theta b^{2000n^9}\ell_{k-n^7}(1/\abs y)$ times the weights of $p$ and $q$.
\end{enumerate}
\end{lemma}
\lean{New.Floors.IsCutBessel.formConst, New.Floors.IsCutBessel.mem_ofSize_gauge, New.Floors.IsCutBessel.isHead_gauge_iff, New.Floors.IsCutBessel.mul_pow_four_le_s, New.Floors.IsCutBessel.volumeExponent_eq, New.Floors.IsCutBessel.max_pow_le_mul_max_one_pow, New.Floors.IsCutBessel.headWeight_succ_of_le, New.Floors.IsCutBessel.exists_gauge_isHead, New.Floors.IsCutBessel.pairingNormSq_le, New.Floors.IsCutBessel.formMajorant_eq_zero_of_lt, New.Floors.IsCutBessel.floorForm_eq_zero_of_lt, New.Floors.IsCutBessel.exists_sq_le_realDepth, New.Floors.IsCutBessel.hasDeepVector_of_notMem, New.Floors.IsCutBessel.floorMassLe, New.Floors.IsCutBessel.one_le_massBound, New.Floors.IsCutBessel.two_mul_div_pow_le_of_pow_le, New.Floors.IsCutBessel.isShell_dyadicShell, New.Floors.IsCutBessel.formConst_mul_lintegral_le, New.Floors.IsCutBessel.formConst_mul_setLIntegral_compl_positionBall_le, New.Floors.IsCutBessel.lintegral_formMajorant_ne_top, New.Floors.IsCutBessel.shell_bound_le_dampedPower, New.Floors.IsCutBessel.pi_sq_div_sq_pow_le, New.Floors.IsCutBessel.norm_floorForm_le, New.Floors.positionBall, New.Floors.dyadicShell, New.Floors.exists_mem_dyadicShell, New.Floors.notMem_positionBall_of_mem_dyadicShell}

\begin{proof}
(a) Induction on $j$: $L$ is the largest of $\rho$ and the inverse norms of the partial products, and each step enlarges $L$ once for $p$ and once for $q$, at the cost $\max(L,x)^K\le L^K\max(1,x)^K$. For the norm, the integral over $y$
is at most $h_\C\norm{W^\flat(x)}^2$, as $\int W\otimes W^*\le1$ on the quotient, and unfolding by \cref{prop:complex-place}(a) gives the factor $h_\C$. An active point would bound the partial products of both heads by
\cref{prop:two-gauges}(c); there are none, so the majorant vanishes. (b) Otherwise $T^{-1}$ lies in each disc $\mathfrak d_a$, $a\ge j$, and \cref{prop:depth}(d) in the gauge of size $T$ puts $x$ in the position ball. A position of the dyadic shell of
height $2^i$ is outside the position ball at any $T\ge1$ with $2T^{99n}\le2^i$, and is covered by the position balls of at most $2(2^i)^{9n}$ gauges of constant at most $L^22^{2i}$; at $T=L^{11n+1}/\tau$, $T^{99n}$ is at most half the height
when $L^{2400n^2}\le\tau^{400n^2}2^i$. The floor mass is \cref{prop:quadric-plancherel}(a) in the gauge of size $\rho$, whose constant is $\rho^2$. (c) \cref{thm:shells} with the mass bound $V=(\pi\rho^{24})^k\rho^{9999n}$, the gain $t^{-1}$ and
$r=s-10^8n^4$; at $\C$ the level is $1$, $c=\pi^2$ and the constant is $L^2$, and $h_\C$, $\#I$ and the volumes cancel, leaving powers of $\pi$, $\rho$ and $L$. With $t=1$ the bound is finite, so the majorants are integrable. For the
last statement take $t=\max(1,\rho^{24}\abs y)$ in a gauge for both heads: the weights of the heads pay the size $L$ of the gauge if their partial products are at most $R$, and otherwise the form is $0$ by (a); for $t>1$,
$(\pi^2/\abs y^2)^m\le((\pi\rho^{24})^k\rho^e/(\rho^{24}\abs y)^s)^2$ for $s\le m\le k$, which is the gain (c) asks for; and the bound at this $t$ is at most $\Theta b^{2000n^9}\ell_{k-n^7}(1/\abs y)$, comparing exponents of $b$ with
$\rho=b^{6n+2}$, $10^8\le\varrho$ and $k=s+3n+6$.
\end{proof}

\begin{theorem}[Local band limits at a real place]\label{thm:local-band-limits}
Let $W^\flat$ be a cut Bessel function at a real place of a Bessel function $W$, with decay rate $f\ge4000n$, and let $\deg>0$ with: the matrix coefficient of $W$ has squared $L^2$ norm at most $(\#I)^2/\deg$,
$\deg\cdot\Theta\le b^{4r^2}$, and the ball of radius $T\ge1$ in $G_1$ has volume at most $T^{9r^2}b^{99r^2}/\deg$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the normalised forms $\mathcal J_0,\dots,\mathcal J_\varrho$, followed by the Gram form $\langle\Xi(p),\Xi(q)\rangle$ of the normalised cell integrals, form a sieve system of length $\varrho$ on $\C$ for the character $e^{c-\bar c}$, the
weights of exponent $n^6$ and cut-off $b^{60n^2}$, and the decay $\Theta b^{2000n^9}\ell_{k-n^7}(1/\abs\xi)$, with $\abs{\mathcal J_0}\le(1+b^{-10})/\deg$; in detail:
\begin{enumerate}[label=\textup{(\roman*)}]
\item (Mass.) $\abs{\mathcal J_0(p,q;1)}\le(1+b^{-10})/\deg$ for all $p$, $q$;
\item (Frequency.) for $i\le\varrho$ and $\nu\ne0$, $\#I\cdot\abs{\mathcal J_i(p,q;e^{\nu Z_{ii}-\overline{\nu Z_{ii}}})}\le\Theta b^{2000n^9}\ell_{k-n^7}(1/\abs\nu)\Lambda_i(p)\Lambda_i(q)$;
\item (Unequal entries.) for $i+1\le\varrho$ and $\nu=p_i^{-1}-q_i^{-1}\ne0$, $\#I\cdot\abs{\mathcal J_{i+1}(p,q;1)}\le\Theta b^{2000n^9}\ell_{k-n^7}(1/\abs\nu)\Lambda_{i+1}(p)\Lambda_{i+1}(q)$;
\end{enumerate}
\item if $\sigma\in G^{(\varrho)}$ and the last entries of $p$ and $q$ both equal $h(z,\sigma z)$, the top form is the inner product of the normalised orbital integrals of $W^\flat$ and $\sigma$ at $p$ and at $q$.
\end{enumerate}
\end{theorem}
\lean{New.Floors.normalizedCellIntegral, New.Floors.IsCutBessel.continuous_normalizedCellIntegral, New.Floors.IsCutBessel.inner_embedH_mul, New.Floors.IsCutBessel.inner_normalizedCellIntegral_eq_of_last_entry, New.Floors.IsCutBessel.partialCorrelationProduct_top_eq, New.Floors.IsCutBessel.descent_last_entry_of_norm_le_one, New.Floors.IsCutBessel.integrable_and_integral_wave_mul_inner_normalizedCellIntegral, New.Floors.quotientPairing, New.Floors.sq_lintegral_enorm_inner_le, New.Floors.isBesselFunction_sub, New.Floors.IsCutBessel.enorm_quotientPairing_sub_le, New.Floors.IsCutBessel.formIntegrandL1Norm_zero_eq, New.Floors.lintegral_add_sq_le, New.Floors.IsCutBessel.rho_le_pow, New.Floors.IsCutBessel.r_eq_add, New.Floors.IsCutBessel.norm_le_of_mem_positionBall, New.Floors.sq_error_mul_ballBound_le, New.Floors.IsCutBessel.setLIntegral_quotientPairing_sq_le, New.Floors.IsCutBessel.scaledVolumeRatio_mul_pow_div_pow_le, New.Floors.one_add_inv_pow_twelve_sq_add_le, New.Floors.IsCutBessel.enorm_formConst_mul_le_one, New.Floors.IsCutBessel.norm_floorForm_zero_le, New.Floors.IsCutBessel.norm_floorForm_wave_le, New.Floors.IsCutBessel.norm_floorForm_heads_le, New.Floors.IsCutBessel.integrable_and_integral_wave_mul_floorForm_succ, New.Floors.exists_hasLocalBounds_of_isCutBessel}

\begin{proof}
\emph{Descent below the top.} For $i<\varrho$, with the entries at $i$ replaced by a common unit, the integral over $c$ of $e^{\xi c-\overline{\xi c}}$ times the normalised form of floor $i+1$ converges and is the normalised form of floor $i$ with the
weight $x\mapsto e^{\xi Z_{ii}(x)-\overline{\xi Z_{ii}(x)}}$, by \cref{thm:floor-descent}(b) and the integrability of the majorants (\cref{lem:real-shells}(c)). \emph{The top floor.} Apply \cref{thm:floor-descent}(b) at floor $\varrho$ with the chart of the
top floor (the boost with parameter $c/\min(1,\abs c)$) and its density; at a unit $c$ the integrand is the Gram form of $\Xi$: both measures are the group measure, $h_\C$ times Haar measure, the Gram form is a double integral for
Haar measure (substitute $(y,yx)$), the partial correlations are averages over $\U(\kappa)$ of inner products, which $\U(\kappa)$ keeps, and $h_\C$ cancels against $c_W$ while the open cell constant is the constant of the density times the
ratio of volumes in $c_W$. \emph{Continuity and positivity of the top form.} Near $p$ all nearby lists are heads for one gauge, so the integrand of the orbital integral is supported in a fixed compact set and jointly continuous, and
$\Xi$ is that orbital integral times a continuous real factor; positivity is that of a Gram matrix. (b) Both sides have the same normalising factors and are double integrals; on the right multiply both variables by an element of
$G^{(\varrho)}$ that commutes with the Weyl elements.

(i) \emph{Floor $0$.} The integrand at floor $0$ is $h_\C^2\abs{\langle W^\flat,R(x)W^\flat\rangle}^2$, the matrix coefficient in $L^2(U\backslash G_1)$, because it is left invariant under $U$ and the Weyl elements are trivial. Split the positions at the scale
$T=b^{6r}\rho^{11n}$. \emph{The position ball.} There $\norm x\le b^{700nr}$. Replacing $W^\flat$ by $W$ changes the matrix coefficient by at most $2b^{-r^3f}\#I$ at every position, since the difference is
$\langle W^\flat-W,R(x)W^\flat\rangle+\langle W,R(x)(W^\flat-W)\rangle$ and $\norm{W^\flat-W}\le b^{-r^3f}\sqrt{\#I}$; with the volume bound of the ball, $(2b^{-r^3f})^2T^{9r^2}b^{99r^2}\le b^{-24}$ for $f\ge4000n$, and Minkowski's inequality in
$L^2$ gives at most $(1+b^{-12})^2(\#I)^2/\deg$ for the coefficient of $W^\flat$ on the ball. \emph{Remote positions.} These have a deep vector (\cref{lem:real-shells}(b)), and \cref{lem:real-shells}(c) bounds them by
$\Theta\rho^{10^9n^4}\rho^{24k}t^{10^8n^4}/t^s\le b^{-12}/\deg$ with $t=b^{6r}$, using $r=s+5n+5$, $k=s+3n+6$ and $10^{10}n^4\le s$, which follows from $k\ge n^7$ and $\varrho\ge10^8$. With $c_Wh_\C\le1$ and $(1+b^{-12})^2+b^{-12}\le1+b^{-10}$ the mass is at most $(1+b^{-10})/\deg$.

(ii), (iii) For a gauge adapted to both heads, \cref{thm:gains}(a), resp.\ (b), gives at every position the gain $(\pi^2/\abs\nu^2)^{\dim X'}$ with $\dim X'=k-5$ at $\C$ (the hypotheses of (a) hold for $\eta=\nu$, $\xi=\nu$; in (b) the frequency is
$\nu$ since the level is $1$), and \cref{lem:real-shells}(c) integrates it. The local bounds of the sieve do not keep the factor $\#I$.
\end{proof}

\subsection{Finite places}\label{ss:finite-data}
Let $A$ be an integral place with integers $R$ and character $\psi$ trivial on traces. A place datum $F$ for the Gram matrix of $X_0\perp Az$ in the lattice basis (\cref{ss:filling-data}) is a \emph{lattice
datum} if the Gram matrix and the basis are integral and unimodular over $R$, the box is the group $K$ of integral isometries, the close pairs are the pairs of integral vectors congruent modulo the level $g$,
the measures are normalised on $K$, and an isotropic vector is dual to $z$. It is \emph{large} if moreover $\zeta_R(m)^n\le1+2^{-n}$ for the ideal zeta sum, $m<9n$, $\#\iota\ge53n$, and the unitary group is
unimodular. Write $K(g)$ for the principal congruence subgroup; for $K(g)\le Z\le K$ the \emph{Bessel vector} $W_Z$ has the coordinates $W_a(y)=\chi_g(ya^{-1})$ at the cosets $a$ of $K(g)$ in $Z$, and the
\emph{mass integral} is $\kappa(Z)=\int_G\abs{\int_Z\chi_g(yxy^{-1})\,dy}^2dx$.
\lean{New.Floors.vectorOfLastEntry, New.Floors.form_vectorOfLastEntry, New.Floors.continuous_vectorOfLastEntry, New.Floors.PlaceData.congruenceSubgroup, New.Floors.IntegralPlace.congruentPairs, New.Floors.IntegralPlace.isOpen_congruentPairs_and_isCompact_closure, New.Floors.IntegralPlace.IsLatticeData, New.Floors.IntegralPlace.exists_right_invariant_measure_besselH, New.Floors.IntegralPlace.exists_isIntMatrix_hyperbolicBasis, New.Floors.IntegralPlace.isIntMatrix_floorBasis, New.Floors.HyperbolicBasis.floorBasis_mulVec_eq_zero, New.Floors.IntegralPlace.star_dotProduct_mulVec_mem_integers, New.Floors.IntegralPlace.isIntMatrix_vecMulVec_star_vecMul, New.Floors.IntegralPlace.flatChart_mem_intVectors, New.Floors.IntegralPlace.topEichler_mem_unitaryLevel_one, New.Floors.IntegralPlace.exists_measure_floorGroup_top, New.Floors.IntegralPlace.exists_isLatticeData, New.Floors.IntegralPlace.IsLargeLatticeData.closePairs_eq, New.Floors.IntegralPlace.IsLargeLatticeData.two_le_two_div_modulus, New.Floors.IntegralPlace.IsLargeLatticeData.inv_modulus_pow_le, New.Floors.IntegralPlace.IsLargeLatticeData.idealZeta_mul_inv_modulus_pow_le, New.Floors.IntegralPlace.IsLargeLatticeData.boxSet_eq, New.Floors.IntegralPlace.IsLargeLatticeData.isUnimodular_splitGram, New.Floors.IntegralPlace.IsLargeLatticeData.isIntMatrix_basisMatrix, New.Floors.IntegralPlace.IsLargeLatticeData.idealZeta_le_two, New.Floors.IntegralPlace.IsLargeLatticeData.star_dotProduct_splitGram_mulVec_mem, New.Floors.IntegralPlace.IsLargeLatticeData.exists_kernel_isDisintegration_coordinateBox_le, New.Floors.IntegralPlace.IsLargeLatticeData.mem_of_mem_productDifferences, New.Floors.IntegralPlace.IsLargeLatticeData.exists_intGL_mulVec_mem_commonVectors, New.Floors.IntegralPlace.IsLargeLatticeData.exists_isCommonBound, New.Floors.IntegralPlace.IsLargeLatticeData.gauge, New.Floors.IntegralPlace.IsLargeLatticeData.leadingMinor_mem_of_isNear, New.Floors.IntegralPlace.IsLargeLatticeData.exists_mul_heisenbergElem_mem_unitaryLevel_iff, New.Floors.IntegralPlace.IsLargeLatticeData.heisenbergMeasure_eq_floorModulus, New.Floors.IntegralPlace.IsLargeLatticeData.ascConv_unitaryLevel, New.Floors.IntegralPlace.IsLargeLatticeData.ascConv_mconv_unitaryLevel_coset, New.Floors.IntegralPlace.IsLargeLatticeData.groupMeasure_boxSet_le, New.Floors.IntegralPlace.IsLargeLatticeData.mul_le_mconv_boxSet, New.Floors.IntegralPlace.IsLargeLatticeData.volume_intUnits_le_weylLaw_boxSet, New.Floors.IntegralPlace.IsLargeLatticeData.le_partialGroupMeasure_boxSet, New.Floors.IntegralPlace.IsLargeLatticeData.isHaarMeasure_groupMeasure}
\lean{New.Floors.IntegralPlace.extendedBesselChar, New.Floors.IntegralPlace.extendedBesselChar_eq_zero, New.Floors.IntegralPlace.exists_besselU_of_extendedBesselChar_ne_zero, New.Floors.IntegralPlace.norm_extendedBesselChar_le_one, New.Floors.IntegralPlace.extendedBesselChar_eq, New.Floors.IntegralPlace.extendedBesselChar_besselS_mul, New.Floors.IntegralPlace.extendedBesselChar_mul_of_mem_unitaryLevel, New.Floors.IntegralPlace.extendedBesselChar_besselU_mul, New.Floors.IntegralPlace.continuous_extendedBesselChar, New.Floors.IntegralPlace.unitaryLevel_le_unitaryLevel_one, New.Floors.PlaceData.IntermediateGroup, New.Floors.PlaceData.unipotentMass, New.Floors.PlaceData.massIntegral, New.Floors.PlaceData.IntermediateGroup.le_unitaryLevel_one, New.Floors.PlaceData.IntermediateGroup.Cosets, New.Floors.PlaceData.IntermediateGroup.massRatio, New.Floors.PlaceData.IntermediateGroup.besselVector, New.Floors.PlaceData.unipotentMass_ne_zero_and_ne_top, New.Floors.PlaceData.exists_mem_congruenceSubgroup_of_inner_ne_zero, New.Floors.PlaceData.IntermediateGroup.isOpen, New.Floors.PlaceData.IntermediateGroup.exists_forall_mul_inv_mem_congruenceSubgroup_iff_eq, New.Floors.IntegralPlace.inv_modulus_eq_sqrt_genIndex_sq, New.Floors.IntegralPlace.exists_unit_leadingCoord_iff_mem_integers, New.Floors.IntegralPlace.IsLargeLatticeData.box_eq, New.Floors.IntegralPlace.IsLargeLatticeData.groupMeasure_ne_top, New.Floors.IntegralPlace.IsLargeLatticeData.massRatio_ne_zero_and_ne_top, New.Floors.IntegralPlace.IsLargeLatticeData.setLIntegral_congruenceSubgroup_integral_sq, New.Floors.IntegralPlace.IsLargeLatticeData.isCut_besselVector, New.Floors.IntegralPlace.IsLargeLatticeData.leadingMinor_mem_of_besselOrbitalIntegral_ne_zero, New.Floors.IntegralPlace.IsLargeLatticeData.unipotentMass_mul_inner_besselVector, New.Floors.IntegralPlace.IsLargeLatticeData.card_cosets_mul_groupMeasure, New.Floors.IntegralPlace.IsLargeLatticeData.ascConv_setOf_mul_mem_le_one, New.Floors.IntegralPlace.IsLargeLatticeData.enorm_sq_besselVector_mul_unipotentMass, New.Floors.IntegralPlace.IsLargeLatticeData.enorm_sq_besselVector_mul_le_one, New.Floors.IntegralPlace.IsLargeLatticeData.lintegral_enorm_sq_besselVector, New.Floors.IntegralPlace.IsLargeLatticeData.lintegral_inner_besselVector_sq_mul_le, New.Floors.IntegralPlace.IsLargeLatticeData.pairingNormSq_mul_le_massRatio, New.Floors.IntegralPlace.IsLargeLatticeData.enorm_integral_extendedBesselChar_eq_enorm_mul}
\lean{New.Floors.IntegralPlace.IsLargeLatticeData, New.Floors.IntegralPlace.IsLargeLatticeData.psi_add_star, New.Floors.IntegralPlace.IsLargeLatticeData.toIsLatticeData, New.Floors.IntegralPlace.IsLargeLatticeData.unimodular, New.Floors.IntegralPlace.IsLargeLatticeData.zeta_le_and_le_card, New.Floors.IntegralPlace.IsLatticeData.exists_isotropic, New.Floors.IntegralPlace.IsLatticeData.integral_data, New.Floors.IntegralPlace.IsLatticeData.volume_le_and_boxSet_closePairs_positions_eq, New.Floors.instFintypeCosets}

\begin{proposition}[Lattice data]\label{prop:lattice-data}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $N$ is self-adjoint and integral, $g$ a self-adjoint integral unit and $k=\#\iota+2m+1$, the Gram matrix of $X_0\perp Az$ has a lattice datum of level $g$.
\item For a large lattice datum $\mathsf M$ is a Haar measure, $\vol(K)\le1+2^{-n}$, and the Heisenberg measures of the congruence subgroup are given by $\abs g^{r_a+1/2}$.
\item $W_Z$ is a cut Bessel function; $\mathrm{fl}\cdot\langle W_Z(y),W_Z(yx)\rangle$ is the integral over $U$ of $1_Z(uy)\chi_g(uyx(uy)^{-1})$, $\mathrm{fl}$ the mass of $U\cap K(g)$; and $\mathrm{fl}$ times the squared $L^2$ norm of its
correlation over $(U\backslash G)^2$ is at most $\mathrm{mr}(Z)=\vol(Z)\vol(K(g))/\mathrm{fl}^2$.
\item (Depth at the finite places.) If $x$ is near at $a+1$, $\mathfrak d_a(x,y)$ is an ideal of $R$ and the depth is its index; the forms vanish unless the leading products of both heads are integral; and a
large denominator of $(x-1)/g$ forces a deep vector.
\end{enumerate}
\end{proposition}
\lean{New.Floors.IntegralPlace.IsLargeLatticeData.inv_two_pow_le_groupMeasure, New.Floors.IntegralPlace.IsLargeLatticeData.exists_stableProducts_eq_unit_mul_integers, New.Floors.IntegralPlace.IsLargeLatticeData.stableProducts_subset, New.Floors.IntegralPlace.IsLargeLatticeData.exists_ideal_depth_eq, New.Floors.IntegralPlace.IsLargeLatticeData.exists_unit_mem_stableProducts, New.Floors.IntegralPlace.IsLargeLatticeData.exists_mem_boxSet_hasMatrixSize_of_inner_ne_zero, New.Floors.IntegralPlace.IsLargeLatticeData.prod_mem_of_formMajorant_ne_zero, New.Floors.IntegralPlace.IsLargeLatticeData.exists_unit_multiple_of_prod_mem, New.Floors.IntegralPlace.IsLargeLatticeData.two_div_modulus_pow_le_mul_sqrt_genIndex_pow, New.Floors.IntegralPlace.IsLargeLatticeData.exists_gauge_of_formMajorant_ne_zero, New.Floors.IntegralPlace.IsLargeLatticeData.mem_positions_of_formMajorant_ne_zero, New.Floors.IntegralPlace.IsLargeLatticeData.exists_star_eq_common_multiple, New.Floors.IntegralPlace.IsLargeLatticeData.exists_volume_stableProducts_le}

\begin{proof}
(a) \emph{The basis.} The matrix $E$ that makes the plane of $x_{k_0}$ and $z$ hyperbolic, turns $2m$ orthonormal vectors into $m$ hyperbolic pairs by a $c$ with $\bar cc=-1$ and keeps the others, is integral, each entry reducing to the norm of $c$,
the trace-one element or $\bar N=N$; in it the coordinate at $z$ is the coefficient at the second vector of the first pair, and the bases of all floors are integral. \emph{The top floor.} With an integral isotropic $u$ dual to $z$ of $z$-coordinate $0$, the
scaled Eichler map along $u$ attached to an integral $e$ with unit $z$-coordinate $r$, $1+r^{-1}(ruh(v,\cdot)-(v+su)h(u,\cdot))$, is an integral isometry; its image of the chart measure gives a measure on $G^{(\varrho)}$ carried to the top quadric
and of mass at least the volume of the units of $R$ on $K$. \emph{The measure of $H$} is the right Haar measure of $H$ with $\nu(H\cap K)=1$: the $h\in H$ with $hy\in UK$ lie in one right coset of $H\cap K$. The close pairs form an open set containing $0$ with
compact closure, the image of the pairs of integral vectors under $(\omega,\delta)\mapsto(\omega,\omega-g\delta)$.
(b) \emph{Heisenberg masses.} Some $u$ in a subgroup of $U_{(<a)}$ moves the Heisenberg element of $(v,\beta)$ into $K(g)$ exactly when $g^{-1}v$ and $g^{-1}\beta$ are integral; the preimage of $S\cdot K(g)$ in the chart is a box, each coordinate of a floor above
$a$ contributing $\abs g$ and $\beta$ contributing $\abs g^{1/2}$, so the mass is $\abs g^{r_a+1/2}$, and over the floors below $j$ the product. \emph{The box.} Unfolding at level $1$ bounds $\mathsf M(K)$ by the mass of the frames near the box, and each of
the $n$ floors contributes at most $\zeta_R(m)$ (in the gauge of scale $1$ every size is $R$, of volume $1$; solve the equation in a block and let the other coordinates be free in $R$); so $\mathsf M(K)\le\zeta_R(m)^n\le1+2^{-n}$. Each floor
contributes at least the volume of the units of $R$ (for a unit $u$ the Weyl element $w_l(u)$ lies in the box, and the density $\abs u^d$ is $1$), so the box has positive mass; $\mathsf M$ is right invariant, hence a multiple $d\nu$ of a unimodular
Haar measure, with $d$ finite and nonzero.
(c) \emph{The function $\chi_g$.} It is $\psi(\sigma(u)/g)$ on $uK(g)$, independently of $u$ (two choices differ by an element of $K(g)$, and $\psi$ is trivial on the integers, which are self-dual), right invariant under $K(g)$, hence continuous, of modulus
at most $1$, and left translation by an element $x$ of the Bessel subgroup in $uK(g)$ multiplies it by $\psi(\sigma(u)/g)$ ($\sigma$ is additive on the Bessel subgroup). Hence $W_Z$ is a cut Bessel function: bounded, measurable, of frequency $g^{-1}$ and zero off
$UK$. \emph{Correlations.} On $U$ the integrand $1_Z(uy)\chi_g(uyx(uy)^{-1})$ is the sum over the cosets $c$ of $a_c$ times the indicator of a set $S_c$, and $S_c$ has mass $\mathrm{fl}$ whenever $a_c\ne0$; this gives $\mathrm{fl}\langle W_Z(y),W_Z(yx)\rangle$. At $x=1$,
$\mathrm{fl}\norm{W_Z(y)}^2$ is the mass of the $u$ with $uy\in Z$, at most $1$ since $Z$ lies in the integral points, where the floor volumes are $1$. \emph{Norms.} The squared norm of $\sqrt{\mathrm{fl}}W_Z$ on $U\backslash G$ is $\mathsf M(Z)$, the number of cosets
times $\mathsf M(K(g))$; for fixed $x$, the integral over $y$ of $\abs{\langle W_Z(x),W_Z(y)\rangle}^2$ times $\mathrm{fl}^2$ is at most $\norm{W_Z(x)}^2\vol(K(g))$, only a set of mass $\vol(K(g))/\mathrm{fl}$ counting (the integral point $ux$ normalises
$K(g)$); integrate over $x$.
(d) \emph{Ideals.} A stable vector $w$ with second lift $w+d$ is a point $(w,d)$ of a lattice on which a matrix is integral; giving the coordinate of $w$ at $e^*_a$ the leading weight, the coordinates at it of such points form $cR$ for a unit $c$, by a
triangular basis of the lattice. If $x$ is near at $a+1$ and $\xi x$ is integral, so is $\xi w=(\xi x)(x^{-1}w)$, which has the same product with $e_a$; so $\mathfrak d_a\subseteq R$ is an ideal, and its volume is the inverse of its index. \emph{Heads.} Where the
integrand of the majorant is not zero, the frames $y$, $yx$ and their translates by the inverses of the Weyl elements are near at $j$, and in the gauge of scale $1$ every size means integral, so \cref{prop:two-gauges}(c) makes the leading products
integral. \emph{A scale for two heads.} With common multiples $\beta$, $\gamma$ of the leading products of $p$ and $q$, the scale $\alpha=g\bar\beta\bar\gamma\beta\gamma$ makes $p$, $q$ heads, $g^{-1}$ and the $1/p_i-1/q_i$ of size $1$, and $\Lambda^E\le(2/\abs g)^K$ times the
finite head weights of $p$ and $q$ when $4E\le K$. \emph{Far means deep.} Let $c$ divide every common denominator of $(x-1)/g$, with $\abs c\Lambda^{990n^2}\le\sigma^{400n^2}$, $\sigma<1$, in the gauge of scale $\alpha$ ($\Lambda=2/\abs\alpha$). Each $\mathfrak d_i$ is $d_iR$ for a unit $d_i$ of $R$, of volume
$\abs{d_i}$. If $\abs{d_i}>\sigma^2$ for all $i\ge j$, the $d_i$ have a common multiple $C$ in $R$, fixed by the involution, of modulus at least $\sigma^{4n}$; in the gauge of scale $\alpha^{10n}C$ every $d_i^{-1}$ has size $1$, so \cref{prop:depth}(d)
gives $(x-1)/g$ of size $99n$, the power $(\alpha^{10n}C)^{99n}$ is a common denominator, and $c$ divides it: $\abs c\ge\abs\alpha^{990n^2}\abs C^{99n}\ge\Lambda^{-990n^2}\sigma^{396n^2}$, against the hypothesis, as $4\cdot99<400$ leaves a factor $\sigma<1$.
Hence some $\mathfrak d_i$, $i\ge j$, has volume at most $\sigma^2$, that is depth at least $\sigma^{-2}$.
\end{proof}

\begin{theorem}[Decay at the finite places]\label{thm:finite-decay}
Let $F$ be a large lattice datum with level $g$, $K(g)\le Z\le K$, $p$, $q$ sequences of units, $t+10^{10}n^4\le k$ and $10^{10}n^4\le K'$. Let either (a) $\omega(x)=\psi(\xi h(f_j,xf_j))$, or (b) $\omega=1$, $j=i+1$ and
$\xi=(p_i^{-1}-q_i^{-1})/g$. Then
\[
  \abs{\mathcal I_j(p,q;\omega)}\le\mathrm{mr}(Z)\,[R:\xi R]^{t/2}\,[R:R\cap\xi^{-1}R]^{-6}\,(2/\abs g)^{K'}\,\Lambda^{\rm f}_{K',j}(p)\Lambda^{\rm f}_{K',j}(q),
\]
with the finite head weights $\Lambda^{\rm f}$.
\end{theorem}
\lean{New.Floors.PlaceData.idealShell, New.Floors.IntegralPlace.IsLargeLatticeData.exists_denominator_ideal, New.Floors.IntegralPlace.IsLargeLatticeData.exists_generator_of_mem_idealShell, New.Floors.IntegralPlace.IsLargeLatticeData.hasDeepVector_of_mem_idealShell, New.Floors.IntegralPlace.IsLargeLatticeData.exists_gauge_idealShell_subset, New.Floors.PlaceData.dyadicShell, New.Floors.IntegralPlace.IsLargeLatticeData.two_pow_clog_le_two_mul, New.Floors.IntegralPlace.IsLargeLatticeData.isShell_dyadicShell, New.Floors.IntegralPlace.IsLargeLatticeData.lintegral_shells_le, New.Floors.IntegralPlace.IsLargeLatticeData.lintegral_formMajorant_ne_top, New.Floors.IntegralPlace.IsLargeLatticeData.exists_unit_common_divisor, New.Floors.IntegralPlace.IsLargeLatticeData.exists_unit_formIntegrandL1Norm_sq_le, New.Floors.IntegralPlace.IsLargeLatticeData.modulus_le_inv_denomIndex, New.Floors.IntegralPlace.IsLargeLatticeData.min_sqrt_genIndex_pow_le, New.Floors.IntegralPlace.IsLargeLatticeData.enorm_floorForm_le, New.Floors.IntegralPlace.IsLargeLatticeData.modulus_le_inv_of_le_cardQuot, New.Floors.IntegralPlace.IsLargeLatticeData.modulus_le_half, New.Floors.IntegralPlace.IsLargeLatticeData.modulus_le_volume_nonunits, New.Floors.IntegralPlace.IsLargeLatticeData.hasDeepVector_of_notMem_congruenceSubgroup, New.Floors.IntegralPlace.IsLargeLatticeData.setLIntegral_compl_congruenceSubgroup_le_pow, New.Floors.IntegralPlace.IsLargeLatticeData.setLIntegral_compl_congruenceSubgroup_le, New.Floors.IntegralPlace.IsLargeLatticeData.massIntegral_le_main_add_error}

\begin{proof}
\emph{Shells.} For $x\in G$ the common denominators in $R$ of the entries of $(x-1)/g$ form a principal ideal $J=cR$, $c$ a unit of $A$ in $R$, of index $\abs c^{-1}$ (take $c=t^{-1}$ for the content $t$ of the vector listing $1$ and these entries). Sort the
positions by $J$, and into dyadic shells by the index. The shell of $J$ lies in the position ball of the gauge of scale $\bar cc$, whose constant is $2[R:J]^2$; at most $2(2^t)^m$ ideals have index at most $2^t$, as $\zeta_R(m)\le2$; and if
$\Lambda^{990n^2}\le\sigma^{400n^2}[R:J]$, the shell has a deep vector of depth $\sigma^{-2}$ (\cref{prop:lattice-data}(d)). Hence the dyadic shells are shells in the sense of \cref{thm:shells}, and with the mass of floor $j$ bounded in the gauge of scale $1$,
\[
  \kappa_j(p,q)\int f\le\min(1,e)^r\,\mathrm{mr}(Z)\,\Lambda^{10^9n^4}
\]
whenever $f\le\mathsf F^\sharp_j$ has the gain $e^s$ and $r+10^8n^4\le k$. \emph{The gain.} Two units $\xi$, $\beta$ have a common divisor $\eta$ over $R$ congruent to $\xi$ modulo $\beta R$ (for an integral idempotent $e$, $d=\xi-e(\xi-\beta)$ divides both).
At each position \cref{thm:gains}(a) or (b), in the gauge of \cref{prop:lattice-data}(d), gives units $\eta$, $w$ with $w$, $\xi w$, $\xi/\eta$ integral, the gain $(c_A/\abs\eta)^{\dim X'}$ with $c_A=1$, so that $c_A/\abs\eta=e^2$ for $e=[R:\eta R]^{1/2}$, and
$\min(1,e)^2\le\abs w/\abs{\alpha^{200n^2}}$. Since $wR\subseteq R\cap\xi^{-1}R$, $\abs w\le[R:R\cap\xi^{-1}R]^{-1}$; and as $\xi/\eta$ is integral, $\min(1,e)^{t+12}\le[R:\xi R]^{t/2}$ times the sixth power of $\Lambda^{200n^2}/[R:R\cap\xi^{-1}R]$. The exponents
of $\Lambda$ add up to at most $K'/4$, which the weights and $(2/\abs g)^{K'}$ absorb (\cref{prop:lattice-data}(d)).
\end{proof}

\begin{theorem}[The mass at the finite places]\label{thm:finite-mass}
Let $F$ be a large lattice datum with congruence group $K(g)$, $K(g)\le Z\le K$, and $\vol=\mathsf M$. Let $Q\ge2$ be such that every unit $c$ of $A$ with $c\in R$ and $c^{-1}\notin R$ has modulus at most $Q^{-1}$, and let
$t+2\cdot10^9n^4\le k$. Then the integral of the majorant $\mathsf F^\sharp_0(\cdot;W_Z)$ over the complement of $K(g)$ is at most $Q^{-t}\mathrm{mr}(Z)$, and
\[
  \kappa(Z)\le\vol(Z)\vol(K(g))\,\bigl(\vol(Z)+Q^{-t}\bigr).
\]
\end{theorem}

\begin{proof}
\emph{On $K(g)$.} For $x\in K(g)$ every conjugate $yxy^{-1}$, $y\in Z$, lies in the normal subgroup $K(g)$ of $K$, where $\chi_g=1$, as $Z$ normalises $K(g)$; so the inner integral is $\vol(Z)$, and this part of $\kappa(Z)$ is $\vol(Z)^2\vol(K(g))$.
\emph{Off $K(g)$.} If $x\notin K(g)$, every point active at $x$ has an index $a$ with $\mathrm{dp}_a\ge Q$: otherwise each $\mathfrak d_a$ contains a unit of $R$ and $(x-1)/g$ is integral, as in the gauge of scale $1$ every size means integral
(\cref{prop:depth}(d)). Summing over the shells in the gauge of scale $1$, where $\Lambda=2$, with the gain $Q^{-s}$ gives the integral of the majorant off $K(g)$ at most $Q^{-(t+n)}\mathrm{mr}(Z)2^{10^9n^4}\le Q^{-t}\mathrm{mr}(Z)$, the spare powers of
$Q^{-1}\le2^{-1}$ absorbing $2^{10^9n^4}$. \emph{The mass integral.} The inner integral $\int_Z\chi_g(yxy^{-1})dy$ has the modulus of $\mathrm{fl}$ times the integral of $\langle W_Z(z),W_Z(zx)\rangle$ over $U\backslash G$ (integrate
\cref{prop:lattice-data}(c) over $y$), so the mass integral off $K(g)$ is $\mathrm{fl}^2$ times the form of floor $0$ there (\cref{thm:floor-descent}(c)), at most $\mathrm{fl}^2\cdot Q^{-t}\mathrm{mr}(Z)=Q^{-t}\vol(Z)\vol(K(g))$.
\end{proof}

\begin{proposition}[Fixed vectors save a power of $b$]\label{prop:fixed-lines}
Let the filling data be admissible, $F$ a filling datum at $T$, $M^{-1}$ integral off $T$, $S_g$ a set of chosen places above $p_0$ and $d_w$ nonzero vectors as in the definition of the fixer. There is $Z$
with $K_T(M)\le Z\le K_T$ that contains the component at $T$ of every integral element whose reduction lies in $\mathrm{fixer}(S_g,d)$, and
\[
  \kappa(Z)\vol(K_T)\,b^{6k\#S_g}\le\kappa(K_T)\vol(Z).
\]
\end{proposition}
\lean{New.Filling.chosenPlacesAndConj, New.Filling.mem_chosenPlacesAndConj, New.Filling.b_pow_ten_le_q, New.Filling.card_le_b_of_subset_chosenPlacesAndConj, New.Filling.volume_integers_diff_intUnits_le, New.Filling.add_inv_pow_mul_mul_pow_le, New.Filling.range_toPlaces_latticeStabilizer, New.Filling.v_ideleM_lt_one, New.Filling.reduceAt_eq_zero_of_inv_ideleM_smul, New.Filling.mem_of_inv_ideleM_mem_integralOff, New.Filling.IsFillingData.reduction_eq_one, New.Filling.index_comap_vectorFixer, New.Filling.exists_exponent_le_k, New.Filling.IsFillingData.massIntegral_mul_le_of_relIndex_eq, New.Filling.IsFillingData.exists_intermediateGroup_one_place, New.Filling.placeFiber, New.Filling.evalFiber, New.Filling.evalFiber_apply, New.Filling.forall_placeFiber, New.Filling.eq_iff_evalFiber_eq, New.Filling.mem_O_iff_evalFiber_mem, New.Filling.charOnPlaces_eq_prod_fibers, New.Filling.toFibers, New.Filling.toFibers_apply, New.Filling.toFibers_toPlaces, New.Filling.toFibers_surjective, New.Filling.mem_unitaryLevel_iff_toFibers, New.Filling.unitaryLevel_eq_comap_toFibers, New.Filling.mem_besselU_iff_toFibers, New.Filling.measurableEmbedding_toFibers, New.Filling.extendedBesselChar_eq_prod_toFibers, New.Filling.IsFillingData.levelUnit_eq_map_evalFiber, New.Filling.IsFillingData.exists_massIntegral_pi_eq, New.Filling.IsFillingData.massIntegral_pi_mul_le, New.Filling.exists_option_eq_some_iff, New.Filling.IsFillingData.exists_intermediateGroup_places}

\begin{proof}
\emph{Few non-units.} Every place of $T$ is a chosen place or the conjugate of one (as $M^{-1}$ is integral off $T$, $T$ contains every chosen place), so the residue fields have at least $b^{10}$ elements and $T$ has at most $4f\le b$ places; an integer
that is a unit of $E_T$ but not of $R$ is divisible by the uniformiser at some place, each such set having volume at most $b^{-10}$; so the non-units have volume at most $b^{-9}$, and $Q=b^9$ in \cref{thm:finite-mass}. \emph{One place.} At a block
$\{w,\bar w\}$, $w\in S_g$, take for $Z$ the components of the integral elements whose reduction at $w$ fixes $d_w$; as the reduction and the component at $w$ are onto, its index in $K$ is $p_0^r-1$, the number of nonzero vectors. An integral
element whose component at $T$ lies in $K_T(M)$ has reduction $1$ at $w$ (each entry of $M^{-1}(k-1)$ is integral at $w$), so $K_T(M)\le Z$. Choose $t$ with $t+1+n+2\cdot10^9n^4\le k$, $6k\le9t$ and $t+1<r$. Then $\vol(Z)=\vol(K)/(p_0^r-1)$ is small,
\cref{thm:finite-mass} bounds $\kappa(Z)\le\vol(Z)\vol(K(g))(\vol(Z)+b^{-9t})$, and the part of the outer integral over $K(g)$ gives $\kappa(K)\ge\vol(K)^2\vol(K(g))$; with $B=b^9$, $(z+B^{-(t+1)}k)B^t\le k$ when $B^{t+1}z\le k$, and the gain is
$b^{9t}\ge b^{6k}$. \emph{Several places.} Split $T$ into the blocks $T\cap\{w,\bar w\}$, $w\in S_g$, and the rest, where $Z=K$. The completions, the character, the unitary group, its level and $U$, the Bessel function and the measures are products
over the blocks (the character of an adele supported on $T$ is the product of those of its parts; the unitary group over $T$ is the product of those over the blocks, a measurable embedding with dense image); so for products of groups the volume
is a constant $t$ times the product of the volumes, and the mass integral is $t^3$ times the product of the mass integrals. Hence the inequalities of the blocks multiply, those of $S_g$ giving one factor $b^{6k}$ each.
\end{proof}

\subsection{The top floor}\label{ss:top-floor}
For two heads $\omega$, $\omega'$ and $l\in G^{(\varrho)}$ the \emph{scaled orbital integral} is the head density times $\int W_Z(y)\otimes W_Z(lw_\omega^{-1}y)^*dy$, indexed by pairs of cosets. The \emph{fibre pairing}
$\mathrm{fp}(\omega,\omega';e)$ is the integral over $H$ of the pairing of the scaled orbital integrals at $l$ and $hl$; it depends only on $e=l^{-1}z$, a point of the \emph{last vector quadric}. The \emph{density at
the last entry} is
\[
  J_{\rm last}(\omega,\omega';t)=\abs\pi^{-1}\int_{h(z,e)=t}\mathrm{fp}(\omega,\omega';e)\,d\mu_t(e),
\]
for the measure $dx/d\langle x,x\rangle$ on the sphere over $t$, where $\pi\bar\pi=N$.
\lean{New.Floors.sum_sum_mul_integral, New.Floors.sum_sum_mul_integral_nonneg, New.Floors.lintegral_ofReal_re_sum_sum_mul, New.Floors.eventually_forall_apply_add_smul_eq, New.Floors.exists_unit_forall_apply_eq_of_inv_smul_sub_mem, New.Floors.exists_step_function_extension, New.Floors.besselOrbitalIntegral_apply, New.Floors.besselOrbitalIntegral_congr, New.Floors.exists_ne_zero_of_besselOrbitalIntegral_ne_zero, New.Floors.IntegralPlace.modulus_eq_of_inv_mul_mem_units, New.Floors.PlaceData.scaledOrbitalIntegral, New.Floors.PlaceData.besselVector_apply, New.Floors.PlaceData.besselVector_mul_left, New.Floors.PlaceData.besselVector_mul_right, New.Floors.PlaceData.unfoldedPairing, New.Floors.frameGram_top_eq_of_mem_besselH, New.Floors.inv_weylElem_mul_inv_mul, New.Floors.IntegralPlace.IsLargeLatticeData.exists_gauge_isHead, New.Floors.IntegralPlace.IsLargeLatticeData.eventually_scaledOrbitalIntegral_mul_eq_self, New.Floors.IntegralPlace.IsLargeLatticeData.exists_isCompact_scaledOrbitalIntegral_support, New.Floors.IntegralPlace.IsLargeLatticeData.inner_scaledOrbitalIntegral, New.Floors.IntegralPlace.IsLargeLatticeData.hasMatrixSize_of_unfoldedPairing_ne_zero, New.Floors.IntegralPlace.IsLargeLatticeData.exists_lintegral_enorm_unfoldedPairing_le, New.Floors.IntegralPlace.IsLargeLatticeData.integrable_unfoldedPairing, New.Floors.IntegralPlace.IsLargeLatticeData.integrable_inner_scaledOrbitalIntegral, New.Floors.PlaceData.unfoldedPairing_mul_inv, New.Floors.IntegralPlace.IsLargeLatticeData.identDistrib_unfoldedPairing, New.Floors.integral_prod_prod_prod_prod_symm, New.Floors.IntegralPlace.IsLargeLatticeData.floorForm_top_eq_integral}
\lean{New.Floors.Place.IsDisintegration.continuous_integral, New.Floors.Place.normFiberMeasure, New.Floors.lastEntrySphereIndex, New.Floors.measurePreserving_append_last, New.Floors.lastVectorQuadric, New.Floors.isClosedEmbedding_vectorOfLastEntry, New.Floors.middleBasisMatrix, New.Floors.gram_middleBasisMatrix, New.Floors.vectorOfLastEntry_eq_mulVec, New.Floors.IntegralPlace.isDisintegration_normFiberMeasure, New.Floors.IntegralPlace.normFiberMeasure_eq_map, New.Floors.IntegralPlace.normFiberMeasure_eq_map_flatChart, New.Floors.IntegralPlace.ae_normFiberMeasure_dotProduct_eq, New.Floors.IntegralPlace.ae_vectorOfLastEntry_mem_lastVectorQuadric, New.Floors.HyperbolicBasis.measurePreserving_inclMatrix_flatChart, New.Floors.flatChart_comp_sumAssoc, New.Floors.HyperbolicBasis.measurePreserving_vectorOfLastEntry_flatChart, New.Floors.HyperbolicBasis.integral_floorQuadricMeasure_top}
\lean{New.Floors.continuous_lastEntrySphereIndex, New.Floors.PlaceData.continuous_besselVector, New.Floors.PlaceData.continuous_unfoldedPairing}

\begin{lemma}[Fibre measures and scaled orbital integrals]\label{lem:top-tools}
Let $F$ be a large lattice datum of the Gram matrix of $X_0\perp Az$, $\pi\bar\pi=N$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The vector $e=x-N^{-1}tz$ has $h(e,e)=x^*x-t\bar t/N$ and $h(z,e)=t$, and in the basis made of the $x_i$ and $\pi^{-1}z$, in which the Gram matrix is $\mathrm{diag}(1,\dots,1,-1)$, its coordinates are $x$ and $-\bar\pi^{-1}t$. In rank at least two the
volume of $\kappa\to A$ disintegrates along $\omega\mapsto\omega^*\omega$ into fibre measures carried by the spheres, and the map $(t,p)\mapsto x-N^{-1}tz$, $x$ the point of the chart $p$ of the sphere $x^*x=t\bar t/N-N$, carries $\abs\pi^{-1}dt$ times
the chart measure to the top quadric measure.
\item The scaled orbital integrals are locally constant in the head and on $G^{(\varrho)}$ and vanish for $l$ outside a compact set; their pairing at $l$ is the head density times the integral of
$\langle W_Z(y_1),W_Z(y_2)\rangle\overline{\langle W_Z((w_ql^{-1})^{-1}y_2),W_Z((w_pl^{-1})^{-1}y_1)\rangle}$ over two copies of the group, where nonzero integrands have entries of size $60n^2$; these pairings are integrable over $H$.
\item A locally constant function supported in a compact set, invariant on its support under a group of integral matrices, agrees on its domain with a compactly supported function invariant under small translations and that group.
\item For a weight $\varphi$ invariant under $H$ on both sides, the integrand $\varphi(l^{-1})$ times the pairing integrand has the law of the integrand of the form of floor $\varrho$; for $\varphi(x)=\psi(\xi h(z,xz))$, $l\mapsto\varphi(l^{-1})$ times the pairing of the scaled
orbital integrals is integrable for the top two floors with integral $\mathcal I_\varrho(p,q;\psi(\xi\theta))$.
\end{enumerate}
\end{lemma}
\lean{New.Floors.vectorOfLastEntry, New.Floors.form_vectorOfLastEntry, New.Floors.continuous_vectorOfLastEntry, New.Floors.Place.normFiberMeasure, New.Floors.lastEntrySphereIndex, New.Floors.measurePreserving_append_last, New.Floors.lastVectorQuadric, New.Floors.isClosedEmbedding_vectorOfLastEntry, New.Floors.middleBasisMatrix, New.Floors.gram_middleBasisMatrix, New.Floors.vectorOfLastEntry_eq_mulVec, New.Floors.IntegralPlace.isDisintegration_normFiberMeasure, New.Floors.IntegralPlace.normFiberMeasure_eq_map, New.Floors.IntegralPlace.normFiberMeasure_eq_map_flatChart, New.Floors.IntegralPlace.ae_normFiberMeasure_dotProduct_eq, New.Floors.IntegralPlace.ae_vectorOfLastEntry_mem_lastVectorQuadric, New.Floors.HyperbolicBasis.measurePreserving_inclMatrix_flatChart, New.Floors.flatChart_comp_sumAssoc, New.Floors.HyperbolicBasis.measurePreserving_vectorOfLastEntry_flatChart, New.Floors.HyperbolicBasis.integral_floorQuadricMeasure_top}

\begin{proof}
(a) In the lattice basis only $x_{k_0}=\bar\pi v-\pi^{-1}z$ and $\pi^{-1}z$ pair with $v=x_{k_0}/\bar\pi+z/N$, and only $\pi^{-1}z$ pairs with $z$; the $x_i$ are orthonormal and orthogonal to $\pi^{-1}z$, of norm $-\pi\pi^{-1}=-1$. Disintegrations along a form are
unique; in a basis with Gram matrix of a hyperbolic plane plus $1$ the flat chart gives a disintegration (its values lie on the quadric where the first parameter is a unit, almost surely). The basis of $X_0$ and $\pi^{-1}z$ form a basis of
$X_0\oplus Az$ that begins with a hyperbolic pair, so its flat chart gives the quadric measure of norm $-N$; regrouping the indices, the last coordinate of this chart is $-\bar\pi^{-1}t$ and the others are those of the chart of the sphere, which
solve for the coordinate along the first vector from the same remaining norm; the map appending $ut$ carries $\abs u\,dt$ times the measures to the volume. Fubini in $(t,p)$ gives the integral formula.
(b) For heads of a gauge, the integrand of a scaled orbital integral vanishes off a compact set $C$ (\cref{thm:floor-descent}(d)); for $(r,s)$ near $(p,1)$ the argument changes, for all $y\in C$, by a right translation from the open group $K(g)$,
under which $W_Z$ is invariant; a gauge of scale $\bar\alpha\alpha$ for $\alpha$ near $0$ absorbs the finitely many inverse products locally uniformly in the head. If the integral at $l$ is not zero, some $y$ and $y'=lw^{-1}y$ lie in a compact set, and
$l=y'y^{-1}w$. The pairing formula is Fubini; the integral of the norm over the floors from $i$ on is at most a constant times $\abs{\langle W_Z(y_1),W_Z(y_2)\rangle}$, a continuous function vanishing off a compact set.
(c) For a small unit $u$, $\varphi$ is constant on the classes $(y+uR^n)$ meeting the support (units are dense); give $\Phi$ this value on these classes and $0$ elsewhere. (d) Substitute $l=k\tau(g\sigma)^{-1}$, $y_1=g\sigma y$, $y_2=y_1x$ with $g$, $k$ in $H$
and $\sigma$, $\tau$ in $G^{(\varrho)}$, compare the laws by integrating a measurable test function, and use Fubini for the first four variables of a function on a product of five spaces; the Weyl elements commute with the floor group, and the factor
$k^{-1}$ fixes $z$, so the entry at $l^{-1}$ is $h(z,l^{-1}z)$.
\end{proof}

\begin{proposition}[The top floor]\label{prop:top-floor}
Let $F$ be a large lattice datum of the Gram matrix of $X_0\perp Az$, with $z$ of norm $-N$, and $K(g)\le Z\le K$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Fibre measures.) For $f$ continuous with compact support, $t\mapsto\abs\pi^{-1}\int f(x-N^{-1}tz)\,d\mu_t(x)$, the integral over the sphere $x^*x=t\bar t/N-N$ of $X_0$, is integrable, with integral the
integral of $f$ over the quadric of vectors of norm $-N$.
\item The scaled orbital integrals are locally constant in the head and on $G^{(\varrho)}$ and vanish off a compact set; their pairings are integrable over $H$.
\item For every $e$ and every positive semidefinite matrix $R$, $\sum_{a,b}R_{ab}\mathrm{fp}(\omega_a,\omega_b;e)$ is a nonnegative real; on the top quadric its positive real part agrees with a function $\Psi\ge0$ of compact
support, invariant under small translations and under $H\cap K(g)$. The sums over $p$ of the pairings of the scaled orbital integrals over the congruence cosets of the links above $e$ are bounded by the fibre
pairing at $e$.
\item $J_{\rm last}$ is continuous, its sums against positive semidefinite matrices over heads with a common last entry are nonnegative, and, with the last entries replaced by a common $t$,
$\int\psi(\xi t)J_{\rm last}\,dt=\mathcal I_\varrho(p,q;\psi(\xi\theta))$, $\theta$ the last diagonal entry of the frame Gram matrix.
\end{enumerate}
\end{proposition}
\lean{New.Floors.PlaceData.fiberPairing, New.Floors.mul_inv_mem_besselH_of_orbitPoint_eq, New.Floors.PlaceData.fiberPairing_orbitPoint, New.Floors.mulVec_mem_lastVectorQuadric, New.Floors.PlaceData.headSumNormSq, New.Floors.PlaceData.headSumNormSq_eq_sum, New.Floors.PlaceData.headSumNormSq_nonneg, New.Floors.orbitPoint_mem_lastVectorQuadric, New.Floors.IntegralPlace.IsLargeLatticeData.two_le_card, New.Floors.IntegralPlace.IsLargeLatticeData.lintegral_headSumNormSq_eq, New.Floors.IntegralPlace.IsLargeLatticeData.sum_fiberPairing_nonneg, New.Floors.PlaceData.scaledOrbitalIntegral_mul_left, New.Floors.sum_indicator_mul_le_of_inv_mul_mem, New.Floors.IntegralPlace.IsLargeLatticeData.sum_headSumNormSq_le_fiberPairing, New.Floors.IntegralPlace.IsLargeLatticeData.fiberPairing_mulVec, New.Floors.IntegralPlace.IsLargeLatticeData.exists_isCompact_fiberPairing_support, New.Floors.IntegralPlace.IsLargeLatticeData.exists_section_orbitPoint, New.Floors.IntegralPlace.IsLargeLatticeData.eventually_fiberPairing_eq, New.Floors.IntegralPlace.IsLargeLatticeData.exists_step_function_eqOn_fiberPairing, New.Floors.IntegralPlace.IsLargeLatticeData.floorForm_top_eq_integral_floorQuadric, New.Floors.PlaceData.lastEntryDensity, New.Floors.IntegralPlace.IsLargeLatticeData.integral_lastEntryDensity, New.Floors.IntegralPlace.IsLargeLatticeData.continuous_lastEntryDensity, New.Floors.IntegralPlace.IsLargeLatticeData.integrable_fiberPairing_vectorOfLastEntry, New.Floors.PlaceData.sum_lastEntryDensity_eq, New.Floors.IntegralPlace.IsLargeLatticeData.sum_lastEntryDensity_nonneg, New.Floors.IntegralPlace.IsLargeLatticeData.sum_lastEntryDensity_nonneg_and_eq_inv_mul_lintegral}

\begin{proof}
(a) is \cref{lem:top-tools}(a). (b) is \cref{lem:top-tools}(b). (c) Two elements $l$, $l'$ of $G^{(\varrho)}$ with $l^{-1}z=l'^{-1}z$ differ on the left by an element of $H$, and $\mu_H$ is right invariant, so the fibre pairing is a function of $e$. Write $R=Q^*Q$: the sum
against $R$ of the pairings at $l$ splits over the coordinates (pairs of cosets) of the scaled orbital integrals, the term of a coordinate being $v^*Rv$ for the vector $v_a$ of the coordinates of the heads $\omega_a$; so it is nonnegative, and its integral
over $H$ is the sum of the fibre pairings. The fibre pairing is invariant under $H\cap K(g)$ (substitute $ky$ for $y$; $k$ commutes with the Weyl element), vanishes unless $e$ lies in the image of a compact set, and is locally constant along the last
vector quadric: the map $l\mapsto l^{-1}z$ has local sections on the quadric (conjugate by $l$ the Eichler map that takes $lx$ to $z$), and the scaled orbital integrals do not see the section near $1$. By \cref{lem:top-tools}(c) it agrees with a step
function $\Psi$. For the last statement, the right side is an integral over $H$; each element of distinct right cosets of $K(g)$ over one $e$ gives a coset of the congruence group on which the integrand is its term (for $g\in H$ with $g\beta_\theta\in K(g)$
the scaled orbital integrals at $gl_0$ are those at $l_\theta$, being invariant under $H\cap K(g)$), and these cosets are disjoint.
(d) \emph{Integral formula.} The measure on the floor group is $\mu_H*\theta_\varrho$, and $l\mapsto l^{-1}z$ maps $\theta_\varrho$ to the top quadric measure, so by \cref{lem:top-tools}(d) $\mathcal I_\varrho(p,q;\psi(\xi\theta))$ is the integral over the top quadric of
$\psi(\xi h(z,e))\Phi(e)$ for any continuous $\Phi$ extending the fibre pairing. With the step function $\Phi$ of (c) and (a), this is $\int\psi(\xi t)J_{\rm last}(p,q;t)\,dt$: almost every $t$ is a unit, and the fibre pairing does not see the entry
$\varrho$ of the heads. \emph{Continuity.} Near $(p,q)$ the fibre pairing does not change, and its step function does not see the change of the last entry; what moves is the sphere, and the fibre measures depend continuously on the index
(\cref{lem:top-tools}(a), splitting a continuous function of compact support into positive and negative parts). \emph{Positivity.} For heads with a common last entry $t$, the sum of the densities against $R$ is $\abs\pi^{-1}$ times the integral of the
sums of the fibre pairings against $R$ at $x-N^{-1}tz$ over the sphere, which are nonnegative by (c), the fibre pairing being integrable there as it agrees with a continuous function of compact support on the sphere.
\end{proof}

\RPpart{part:lower}{The lower bound: the determinant and one lift}
\section{The norm of one lift}\label{sec:one-lift-norm}

Theorem~\ref{thm:C} is a lower bound for the covolume and the index of a family of target forms, obtained from \cref{thm:twist-for-each-prime} applied to
the twisted lattice $L_{\mathcal T}$ of \cref{ss:target-lattice}. Its inputs are the volumes $Z(\vartheta)=\det(\Theta_\vartheta^*\Theta_\vartheta)$ of the lower chain at the
$m$-fold twists $\vartheta$ and auxiliary forms that complete a family to a basis. This part computes the volumes: the norm of one theta lift is given by
Rallis' formula (this section); theta integrals of spaces of complementary ranks are exchanged (\cref{sec:exchange}); the chain of $m$ lifts is
arranged in a triangle whose squares are exchanges, so that its volume is a product of volumes of single lifts times ratios of Hecke values
(\cref{sec:chain-norm}); auxiliary forms are built by moving periods along paths through two grids of spaces (\cref{sec:auxiliary}); and the height of
the ratio $Z_j(1)/Z_j(\xi^j)$ for one lift is bounded through a comparison operator, false lifts and Hecke values
(\cref{sec:comparison,sec:false-lifts,sec:theorem-C}).

\subsection{The lift of a descent pair and its adjoint}\label{ss:lift-adjoint}
Let $O$ be a descent pair (\cref{ss:descent-pairs}) with spaces $W$ of rank $r$ and $V=I_n$, $n=r+t$, level places $M$ (the chosen places) and $Q$, and
character $\mu$. For a vector $\xi$ of the representation of the weight of $O$ let $\varphi_W(\xi)=v_{P_\xi}\otimes\Psi_{\rm bl}\otimes\mathrm{vac}$ be the datum with the Fock
polynomial of $\xi$ at the real places and the block datum at the finite places. The \emph{vector kernel} $\theta_W(g,h)$, for $g\in\U(W)(\Ad)$ and a finite
point $h$ of $\U(V)$, is the vector of the weight representation whose pairing with $\zeta$ is the theta kernel of $\varphi_W(\bar\zeta)$ at $(g,h)$; for fixed $g$
it is an algebraic form $\theta_W(g,\cdot)$ on $V$. For a doubled parameter $l$ on $W$ that fits $O$ (\cref{prop:descent-pairs}(b)) and a form $y$ on $W$ of
type $l$, the \emph{lift} is
\[
  \Theta_Wy=\int_{[\U(W)]}y(g)\,\theta_W(g,\cdot)\,dg,
\]
the theta lift of $y$ by the datum of the highest vector, read as an algebraic form on $V$. For $1\le j\le m$ and a tame character $\vartheta$, the lift
$\Theta_{j,\vartheta}$ is $\Theta_W$ for the $j$-th descent pair $(W_j,V_j)$ with the character $\mu^0_j\vartheta^j$, on the forms of principal level $J_M$ on $W_j$.
\lean{New.DescentPair.vectorKernel, New.DescentPair.gramForm_vectorKernel, New.DescentPair.vectorKernelForm, New.DescentPair.normalizedDescent_eq_inner_vectorKernelForm, New.DescentPair.thetaLift, New.DescentPair.ofAlgForm_thetaLift, New.DescentPair.coe_thetaLift, New.Data.singleLift, New.Data.singleLift_apply, New.DescentPair.FitsParams.isArrow_fockDatum, New.DescentPair.FitsParams.isArrow_swap_fockDatum}

\begin{lemma}[The vector kernel]\label{lem:vector-kernel}
Let $O$ be a descent pair and $g\in\U(W)(\Ad)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The pairing of $\theta_W(g,h)$ with $\xi$ in the Gram form, conjugate linear in its first argument, is the conjugate of the theta kernel of $\varphi_W(\bar\xi)$ at $(g,h)$.
\item For rational $\gamma\in\U(V)$ and $k$ in the level of $V$,
\[
  \theta_W(g,\gamma xk)=c(k)\rho(\gamma)\theta_W(g,x),\qquad c(k)=\prod_{w\in Q}\psi_w(\det k_w)^{-1}.
\]
Here $\rho$ is the representation of the weight of $O$: at an infinite place $\tau$ it is the weight with $k^+(\tau,i)+k^-(\tau,N-i)$ columns of height $i$ and the power
$-\sum_{1\le i<N}k^-(\tau,i)$ of the determinant, $N$ being the rank of $V$. The level character $c$ is formed with the block $k_w$ of the reduction of $k$ at $w$ on the rows and
columns of the embedding of $W$. Hence $\theta_W(g,\cdot)$ is an algebraic form on $V$.
\item The normalised descent of a form $\Xi$ on $V$ has at $g$ the value
\[
  \sum_h\frac{\langle\theta_W(g,h),\Xi(h)\rangle}{\#(\Gamma\cap hKh^{-1})}=\langle\theta_W(g,\cdot),\Xi\rangle,
\]
the sum over representatives $h$ of the double cosets $\Gamma\backslash\U(V)(\Ad_{\rm f})/K$.
\end{enumerate}
\end{lemma}
\lean{New.DescentPair.conjKernel_apply, New.DescentPair.gramForm_vectorKernel_left, New.DescentPair.normalizedDescent_apply, New.DescentPair.vectorKernelForm_apply, New.DescentPair.vectorKernel_equivariant, New.DescentPair.vectorKernel_mul_level, New.DescentPair.vectorKernel_rational_mul}

\begin{proof}
(a) The theta kernel of $\varphi_W(\xi)$ is linear in $\xi$, because the Fock polynomial $P_\xi$ is, and the weight representation carries the nondegenerate Gram form; so the conjugate of the kernel of $\varphi_W(\bar\xi)$ is a conjugate
linear form in $\xi$, represented by a unique vector, which is $\theta_W(g,h)$; the kernel is formed with the characters of $O$ at the point $(g,1,h)$, whose component in $\U(V)(\Ad)$ is trivial at the infinite places. (b) The operator
$c(k)\rho(\gamma)$ is unitary for the Gram form and onto, so it suffices to pair both sides with its values. There the equivariance of the conjugate kernel under the rational points and the level applies (\cref{prop:descent-pairs}, whose
proof records it): the level multiplies the block datum by the level character (\cref{prop:descent-pairs}(a)), and the rational points act through the weight of the highest vector. (c) The normalised descent is the class sum
over $\Gamma\backslash\U(V)(\Ad_{\rm f})/K$ of the conjugate theta kernel at $(g,h)$ applied to $\Xi(h)$, each class weighted by the inverse of the order of its automorphism group (\cref{prop:descent-pairs}(c)); by (a) the summand is
$\langle\theta_W(g,h),\Xi(h)\rangle$, and the class sum is the inner product of algebraic forms.
\end{proof}

\begin{proposition}[Lift and descent]\label{prop:lift-descent}
Let $O$ be a descent pair and $l$ a parameter on $W$ that fits $O$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Equivariance.) Let $k$ be an integral point of $\U(W)(\Ad_{\rm f})$ with reduction $s$ at the chosen places, and $k'$ a lift of $\mathrm{diag}(s_w,1)$ to $\U(V)(\Ad_{\rm f})$. Then $(k,k')$
multiplies $\varphi_W(\xi)$ by $\chi(s)^{-1}$, $\chi(s)=\prod_w\psi_w(\det s_w)$; the lift of the translate of $y$ by $k$ is $\rho(s)\Theta_Wy$, where $\rho(s)$ acts on forms on $V$ by $\chi(s)$ times
translation by $k'$; and $(\theta\Xi)(gk)=\theta(\rho(s)\Xi)(g)$ for the normalised descent $\theta$.
\item (Adjointness.) The normalised descent of a form $\Xi$ on $V$ is a form of type $l$ on $W$, its value at $g$ is $\langle\theta_W(g,\cdot),\Xi\rangle$, and
$\langle\Theta_Wy,\Xi\rangle=\langle y,\theta\Xi\rangle$, the class sum product on $V$ against the Petersson product on $W$. In particular $\theta\Xi=0$ exactly when $\Xi$ is orthogonal to
all lifts.
\item (Hecke polynomials.) Let $w$ be split with $w$, $\bar w$ off $M\cup Q$, $q$ its norm, and $\alpha$, $\beta$ the Frobenius values at $w$ of the characters of $O$ on $W$ and on $V$. If $y$
is spherical at $w$ with Hecke polynomial $p(X)$, then $\Theta_Wy$ is spherical at $w$ with Hecke polynomial $\prod_{i<t}(1-q^i\alpha X)\cdot p(q^t\alpha\beta^{-1}X)$.
\end{enumerate}
\end{proposition}
\lean{New.DescentPair.omega_fockDatum_eq_inv_prod_smul, New.DescentPair.coe_formAction, New.DescentPair.normalizedDescent_mul_eq_normalizedDescent_formAction, New.DescentPair.thetaLift_formRep, New.DescentPair.hasHeckePolynomial_thetaLift, New.DescentPair.inner_thetaLift, New.DescentPair.isForm_normalizedDescent, New.DescentPair.integrable_smul_vectorKernelForm, New.DescentPair.ofAlgForm_vectorKernelForm, New.DescentPair.thetaLift_eq_integral, New.Data.inner_singleLift, New.Data.coe_adjoint_singleLift, New.Data.adjoint_singleLift_apply, New.Data.singleLift_eq_integral, New.Data.normalizedDescent_eq_zero_iff, New.Data.ofAlgForm_singleLift, New.Data.singleLift_principalRep}

\begin{proof}
(a) \emph{The datum.} Finite points act only on the finite part $\Psi_{\rm bl}\otimes\mathrm{vac}$ of the datum, and on it the pair $(k,k')$ acts by the substitution $X\mapsto k'^{-1}Xk$ of the reductions times the characters. The block datum is supported on
the matrices that are the inclusion at $M$, and $k'^{-1}\iota s=\iota$ there since $k'$ reduces to $\mathrm{diag}(s_w,1)$; at $w\in Q$ the block on the embedded rows is multiplied by $s_w$, which multiplies $\psi_w(\det)$ by $\psi_w(\det s_w)^{-1}$
(\cref{prop:descent-pairs}(a)). Hence $(k,k')$ multiplies $\varphi_W(\xi)$ by $\chi(s)^{-1}$. \emph{The action on forms.} The action $\rho(s)$ on a form on $V$ is $\chi(s)$ times translation by $k'$, the weight representation twisted by the
power of the determinant of the pair. \emph{The lift.} Substituting $gk^{-1}$ for $g$ in the integral defining $\Theta_W(y(\cdot\,k))$ and moving $k$ into the datum together with $k'$, the scalar $\chi(s)^{-1}$ from the datum and the translation by $k'$
combine to $\rho(s)$. \emph{The descent.} Both $(\theta\Xi)(gk)$ and $\theta(\rho(s)\Xi)(g)$ are multiples of conjugates of transposed lifts (\cref{prop:descent-pairs}(c)); the transposed lift is equivariant under $(k',k)$, and the scalar $\chi(s)^{-1}$ of the datum
matches the conjugate of $\chi(s)$ from the conjugated form.

(b) \emph{Type.} The descent is a multiple of the lift from $V$ to $W$ of the conjugate form by the datum of the highest vector (\cref{prop:descent-pairs}(c)), and this datum is an arrow from $V$ to $W$ between the conjugate types
(\cref{prop:descent-pairs}(b)), so the descent is a form of type $l$. Its value at $g$ is $\langle\theta_W(g,\cdot),\Xi\rangle$ by \cref{lem:vector-kernel}(c). \emph{Convergence.} A coordinate of $g\mapsto y(g)\theta_W(g,\cdot)$ in an orthonormal basis of the forms on $V$ is
$y$ times the conjugate of a form on $W$, and forms are square integrable on $[\U(W)]$; so the map is integrable, and evaluation at a point of $\U(V)(\Ad)$, being continuous and linear, commutes with the integral. Hence $\Theta_Wy$ is the
integral of $y(g)\theta_W(g,\cdot)$, both sides having the same image under the injective map from algebraic forms to functions. \emph{Adjointness.} Pass from the class sum product on $V$ to the Petersson product, which multiplies by the
index of the level and the dimension of the weight, and move the lift to the other side, where it becomes the conjugate of the transposed lift; by \cref{prop:descent-pairs}(c) this is the normalised descent. In particular $\theta\Xi=0$
exactly when $\langle y,\theta\Xi\rangle=0$ for all $y$, that is when $\Xi$ is orthogonal to all lifts.

(c) At $w$ both characters are unramified and the datum is the vacuum, so the unramified correspondence for the theta lift transfers the Hecke polynomial (\cref{ss:B-hecke-transfer}): the Satake parameters of the lift are those of $y$ shifted by
$q^t\alpha\beta^{-1}$ together with the $t$ parameters $q^i\alpha$, $i<t$, of the trivial part.
\end{proof}

\subsection{The block datum}\label{ss:block-datum}
Write $c_Q=(\Nm Q)^{rt}\prod_{w\in Q}\prod_{i=t+1}^{t+r}(1-q_w^{-i})$ and $c_M=\prod_{w\in M}\prod_{i=t+1}^{t+r}(1-q_w^{-i})/\#\GL_r(\F_w)$. A finite datum is \emph{sharp} for a level $J$ off
a set $S_0$ of places if it is the vacuum off $S_0$ and its matrix coefficient at the finite points integral off $S_0$ is $\langle F,F\rangle$ on $J$ and $0$ elsewhere
(\cref{ss:B-rallis}); its \emph{mass} is $\langle F,F\rangle/[K_0:J]$.
\lean{New.DescentPair.blockFn, New.DescentPair.blockDatum_eq_vacuumDatum, New.DescentPair.blockMass, New.DescentPair.gramFactor, New.DescentPair.twistFactor, New.DescentPair.chosenFactor, New.DescentPair.chosenFactor_ne_zero}
\lean{New.DescentPair.stdLevelIndex_mul_blockMass}

\begin{proposition}[The block datum is sharp]\label{prop:block-sharp}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The sum of $\abs{\Psi_{\rm bl}(x)}^2$ over the $n\times r$ matrices modulo $\pi_MQ$ is $\#\prod_{w\in Q}\GL_r(\F_w)\cdot(\Nm Q)^{tr}$.
\item If $\Psi_{\rm bl}(x)\ne0$, the block of $x$ on the embedded rows is the reduction of an integral point of $J_M$; and $\Psi_{\rm bl}\otimes\mathrm{vac}$ is sharp for $J_M$ off the places of
$\pi_MQ$ and their conjugates (if the signs of $W$ agree or $\pi_MQ\ne(1)$), with mass $c_\Psi$.
\item The \emph{Gram factor}, the index of the level on $V$ times $\sum\abs{\Psi_{\rm bl}}^2$ over the index of $J_M$, divided by the number of matrices modulo $\pi_MQ$, is $c_Mc_Q$; and
$c_M\ne0$.
\end{enumerate}
\end{proposition}
\lean{New.card_isUnit_submatrix, New.star_mulChar_det_mul_self, New.DescentPair.bijective_map_levelResidueAt, New.DescentPair.blockFn_normSq, New.DescentPair.exists_reductionGL_eq_submatrix_of_blockFn_ne_zero, New.DescentPair.isSharpFn_blockFn, New.DescentPair.isSharp_blockDatum, New.DescentPair.stdLevelIndex_levelGroup_mul_card, New.DescentPair.gramFactor_div_card}

\begin{proof}
\emph{The function.} The block datum, defined modulo $\pi_M^2Q$, is also the vacuum datum of the function $\Psi_{\rm bl}$ modulo $\pi_MQ$, which is $0$ unless the reduction $x_w$ at every chosen place $w$ is the inclusion matrix of the embedding
$\iota\colon r\hookrightarrow n$, and is then $\prod_{w\in Q}\psi_w(\det x'_w)$ with $x'_w$ the block on the rows $\iota$: the two moduli have the same places, and both functions factor through the reductions there.

(a) By the Chinese remainder theorem a matrix modulo $\pi_MQ$ is the family of its reductions at the chosen places and the places of $Q$. The squared modulus of $\Psi_{\rm bl}$ is a product of local indicators. At a chosen place it counts one
matrix. At $w\in Q$, for a multiplicative character $\chi$ of a finite field and a square matrix $X$, $\abs{\chi(\det X)}^2$ is $1$ if $X$ is invertible and $0$ otherwise; over a finite commutative ring $R$ the $n\times r$ matrices whose block on
the rows $\iota$ is invertible number $\#\GL_r(R)\cdot(\#R)^{(n-r)r}$, the block being an element of $\GL_r(R)$ and the other rows free. Multiplying over $w\in Q$ gives $\#\prod_Q\GL_r(\F_w)\cdot(\Nm Q)^{tr}$.

(b) \emph{Lifting the block.} If $\Psi_{\rm bl}(x)\ne0$, the block of $x$ is $1$ at the chosen places and invertible at the places of $Q$; by strong approximation for the integral points with the reduction map onto, this family is the reduction of an integral
point of $W$ that reduces to $1$ at every chosen place, that is of $J_M$. \emph{Sharpness.} The matrix coefficient of $\Psi_{\rm bl}\otimes\mathrm{vac}$ at an integral point $g$ off the places of $\pi_MQ\overline{\pi_MQ}$ is
$\sum_x\overline{\Psi_{\rm bl}(x)}\Psi_{\rm bl}(xg)$. For $g\in J_M$ the transformation law of the datum for the pair $(k,1)$ shows that $\Psi_{\rm bl}$ is fixed, so the coefficient is $\langle\Psi_{\rm bl},\Psi_{\rm bl}\rangle$. The support is carried into $J_M$ by
the inclusion matrix, so by the criterion of \cref{thm:B-rallis}(d) for a function on matrices modulo a modulus, which applies when the signs of $W$ agree or the modulus is not $(1)$, the coefficient vanishes off $J_M$. The mass is
$c_\Psi=\sum\abs{\Psi_{\rm bl}}^2/(\#\text{matrices}\cdot[K_0:J_M])$, with $[K_0:J_M]=\prod_{w\in M}\#\GL_r(\F_w)$.

(c) The index of the level on $V$, times the order of $\prod_{w\in Q}\GL_r(\F_w)$, is the product over the places of $M$ and $Q$ of the index in $\GL_n(\F_w)$ of the group fixing the basis vectors $\iota$: the component of the level is this
group at a place of $M$ and a parabolic at a place of $Q$, and at $w\in Q$ the index of the parabolic times $\#\GL_r(\F_w)$ is the index of the group fixing $r$ basis vectors. That index is the number of $n\times r$ matrices of rank $r$ over
$\F_w$, whose proportion among all $n\times r$ matrices is $\prod_{i=t+1}^{t+r}(1-q_w^{-i})$. With (a), the Gram factor divided by the number of matrices is $\prod_{w\in M}\prod_i(1-q_w^{-i})/\#\GL_r(\F_w)\cdot(\Nm Q)^{rt}\prod_{w\in Q}\prod_i(1-q_w^{-i})=c_Mc_Q$.
Finally $c_M\ne0$ because $q_w^i\ne1$ for $i\ge1$.
\end{proof}

\subsection{Rallis' formula for one lift}\label{ss:norm-one-lift}
For a tame character $\vartheta$ and $1\le j\le m$, the \emph{Rallis series} $R_{j,\vartheta}$ on the forms of level $J_M$ on a space of rank $r$ is
$R_{j,\vartheta}y=\sum_\gamma\mathrm{mc}(\gamma)\,\gamma y$, the sum over the finite points modulo those integral away from the places of $\pi_MQ$ and their conjugates, taken at representatives
supported off these places and acting by right translation, with the \emph{vacuum coefficient} $\mathrm{mc}(\gamma)=(\chi_V(\det\gamma)\,\mathrm{fm}(\gamma)^{r+t})^{-1}$ for the character $\chi_V$ of the
$j$-th pair on the side of $V_j$ and the finite multiplier $\mathrm{fm}$ of the Weil representation. Since $r+t>2r$ (Weil's range), the series converges absolutely and $R_{j,\vartheta}y$ is a
form of level $J_M$.
\lean{New.Data.rallisTerm, New.Data.liftSeries, New.Data.two_mul_card_rowIndex_lt, New.Data.exists_principalForms_eq_liftSeries, New.Data.hasSum_cosetTerm_of_eq_liftSeries, New.Data.exists_end_eq_liftSeries, New.Data.rallisOperator, New.Data.hasSum_inner_rallisOperator}
\lean{New.Data.coe_rallisOperator_apply}

\begin{lemma}[The Rallis series]\label{lem:rallis-series}
Fix $j$, $\vartheta$ and a space of rank $r$. Then $2r<r+t$; for forms $x$, $y$ of level $J_M$ the series $z=R_{j,\vartheta}y$ is a form of level $J_M$ with $\langle x,z\rangle=\sum_\gamma\mathrm{mc}(\gamma)\langle x,\gamma y\rangle$, the
series of inner products converging absolutely; and $y\mapsto R_{j,\vartheta}y$ is a linear endomorphism of the forms of level $J_M$ whose matrix coefficients are these sums.
\end{lemma}

\begin{proof}
The rank of $V_j$ is $r+t$ with $t>r$ by the construction of the descent pairs (\cref{ss:descent-pairs}). By \cref{prop:block-sharp}(b) the block datum is sharp for $J_M$, so off $\pi_MQ$ the character is unramified and $J_M$ contains the integral
points there; the series of the Rallis formula (\cref{thm:B-rallis}(b), (c)) converges absolutely in Weil's range and its sum is invariant under $J_M$, so it is a form of level $J_M$. The Petersson product with the series may be taken term by
term, by absolute convergence. A form is determined by its inner products, which are sums of terms linear in $y$; this gives the endomorphism.
\end{proof}

\begin{theorem}[Norm of one lift]\label{thm:norm-one-lift}
Let $1\le j\le m$. There is a constant $c_j\ne0$, independent of the tame character $\vartheta$, such that for every $\vartheta$, with $\Theta_j=\Theta_{j,\vartheta}$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Theta_j$ is injective on the forms of level $J_M$ on $W_j$;
\item $\langle\Theta_jx,\Theta_jy\rangle=c_jc_Q\sum_\gamma\mathrm{mc}(\gamma)\langle x,\gamma y\rangle$, the sum over the cosets of the finite points modulo those integral away from $\pi_MQ$;
\item $\Theta_j^*\Theta_j=c_jc_Q\,R_{j,\vartheta}$ on the forms of level $J_M$;
\item $\Theta_j$ commutes with $\bar G$, acting on $W_j$ by translation and on $V_j$ by $\rho$; if $y$ lies in a Hecke eigenspace with eigenvalues $p(w,i)$, then $\Theta_jy$ is spherical at each split $w$
off the level places with Hecke polynomial the $q$-Pochhammer polynomial of rank $t$ times the polynomial of the eigenvalues, at rescaled variables; and the operator
$H_w(X)=\sum_i(-X)^iq^{i(i-1)/2}T_{w,i}$ at $X_*=(\alpha q^{t-1})^{-1}$, $\alpha$ the Frobenius value of the character on $W_j$, kills every lift.
\end{enumerate}
\end{theorem}
\lean{New.Data.singleLift_injective, New.Data.exists_hasSum_rallisTerm_inner_singleLift, New.Data.exists_hasSum_inner_singleLift, New.Data.exists_adjoint_singleLift_comp_eq, New.Data.hasLiftHeckePolynomial_singleLift, New.Data.heckePolyOnForms_liftHeckeRoot_singleLift_eq_zero}

\begin{proof}
\emph{Rallis' formula.} By \cref{prop:block-sharp}(b) the block datum is sharp for $J_M$ with mass $c_\Psi$, and the real vector is the Fock vector of the joint harmonic $v_P$, which is an edge (\cref{prop:descent-pairs}(b)). Rallis' inner product formula for sharp data in
Weil's range (\cref{thm:B-rallis}(c)) applies to the lift by $v_P\otimes\Psi_{\rm bl}\otimes\mathrm{vac}$: it is injective on the $J_M$-invariant forms of the type, which is (a), and
\[
  \langle Lx,Ly\rangle_{\rm Pet}=A\,c_\Psi\sum_\gamma\mathrm{mc}(\gamma)\langle x,\gamma y\rangle
\]
with $A\ne0$ depending only on the spaces and the real data. These do not involve $\vartheta$, which has weight $0$; they are the same as for the trivial character.

(b) The class sum product on $V_j$ is the index of the level times the dimension of the weight times the Petersson product. With $c_\Psi=\sum\abs{\Psi_{\rm bl}}^2/(\#\text{matrices}\cdot[K_0:J_M])$, the index of the level on $V_j$ times $c_\Psi$ is the Gram
factor divided by the number of matrices modulo $\pi_MQ$, which is $c_Mc_Q$ by \cref{prop:block-sharp}(c). Hence $\langle\Theta_jx,\Theta_jy\rangle=A\dim\,c_Mc_Q\sum_\gamma\mathrm{mc}(\gamma)\langle x,\gamma y\rangle$. The chosen places, the ranks and the weight do not depend
on $\vartheta$, so $c_j=A\dim c_M$ is a constant independent of $\vartheta$, nonzero as $A\ne0$ and $c_M\ne0$.

(c) By \cref{lem:rallis-series}, $\langle x,R_{j,\vartheta}y\rangle=\sum_\gamma\mathrm{mc}(\gamma)\langle x,\gamma y\rangle$, so (b) says $\langle\Theta_jx,\Theta_jy\rangle=c_jc_Q\langle x,R_{j,\vartheta}y\rangle$ for all $x$, $y$, that is $\Theta_j^*\Theta_j=c_jc_QR_{j,\vartheta}$; the adjoint of $\Theta_j$ is the
descent by \cref{prop:lift-descent}(b).

(d) Equivariance is \cref{prop:lift-descent}(a) with $k$ the chosen lift of $s$, the chosen places being among the places of the pair. The Hecke polynomial is \cref{prop:lift-descent}(c) for an eigenform: with $p(w,\cdot)$ the eigenvalues of
the $T_{w,i}$, the polynomial $p(X)$ of $y$ is $\sum_i(-X)^iq^{i(i-1)/2}p(w,i)$, and the polynomial of the lift is $\prod_{i<t}(1-q^i\alpha X)$, the $q$-Pochhammer polynomial of rank $t$, times $p(q^t\alpha\beta^{-1}X)$. The factor $1-q^{t-1}\alpha X$ vanishes at
$X_*$, so $H_w(X_*)$ kills the lift of every form in an eigenpart; the eigenparts span the forms of level $J_M$ (\cref{prop:hecke-eigen}(b)), and $H_w(X_*)$ kills all lifts by linearity.
\end{proof}

\section{The exchange identity}\label{sec:exchange}

The chain $\Theta_\vartheta$ is a composite of $m$ twisted lifts, while Rallis' formula computes the norm of one lift. To pass from one to the other the lifts
are moved past each other. The tool is an identity between theta integrals to $\U(W)$ from two spaces $V$ and $V'$ of complementary ranks,
$\operatorname{rk}W=\operatorname{rk}V+\operatorname{rk}V'$: on matched ramified data the two theta integrals are proportional, with a constant whose modulus is given by Hecke
$L$-values (\cref{thm:exchange}). For trivial characters an identity of this shape is the Siegel--Weil formula; here the characters are tamely ramified, the
constant is controlled only in absolute value and up to a factor free of the character, and that is what the norms of chains require.

The proof has four steps. Matched data are reduced to standard data: the difference of the two sides is an equivariant lift, whose kernel is a stable space, and a stable space that contains one
standard datum contains every datum with a matched function (\cref{ss:standard-data-suffice}). On standard data the identity is first proved at the top of a tower, for a triple in which the large space is
$V'\oplus W_1$ and $W_1$ splits off a hyperbolic plane; there it follows from an identity of periods over $[\U(W_1)]$, which a smooth form of Witt's theorem provides (\cref{ss:large-triple}). The identity
then descends along hyperbolic planes, by constant terms along isotropic lines, which are Tate integrals (\cref{thm:B-tower}). The factor produced at the top is the equal rank ratio, which is shown to be one
nonzero constant for a suitable vector (\cref{ss:equal-rank-ratio}).

\subsection{Matched functions and the statement}\label{ss:exchange-statement}
Let $W$, $V$, $V'$ be hermitian spaces with index sets $n$, $a$, $b$ and signs $s$, $t$, $t'$, and let $\sigma\colon b\sqcup a\to n$ order the index set of $W$. For an invertible $k$ write
$y_k$ for the columns $b$ of $k$ and $x_k$ for the rows $a$ of $k^{-1}$. For a modulus $\mathfrak m$ (a nonzero ideal of $\OO_E$ prime to its conjugate) and a character $\chi$ of
$(\OO_E/\mathfrak m)^\times$, functions $\Phi$ on $a\times n$ and $\Psi$ on $n\times b$ matrices modulo $\mathfrak m$ are \emph{matched} if $\Phi$ vanishes off the $x_k$, $\Psi$ off the $y_k$, $k\in\GL_n(\OO_E/\mathfrak m)$,
and $\Phi(x_k)=\chi(\det k)\Psi(y_k)$. A character $\nu$ of $[\U(1)]$ is \emph{tame for $(\mathfrak m,\chi)$} if it has a weight $\mu$ at the infinite places and its tame part is ramified
exactly at the places dividing $\mathfrak m$ and gives $\chi$ on the residue ring. For $e\ge0$ put
\[
  L_*(e)=\Bigl(\prod_{w\mid\mathfrak m}q_w\Bigr)^{e^2}\prod_{z=1}^{e}\abs{L^S(z,\nu)}^2,\qquad L_*(-e)=L_*(e)^{-1},
\]
with $L^S$ the partial Hecke $L$-function of the base change $x\mapsto\nu(x/\bar x)$ without the places $S$ of $\mathfrak m$ and their conjugates. The \emph{rank twist} is
$\gamma=\nu^{-1}\upsilon^{\lfloor\abs n/2\rfloor}$, with $\upsilon$ the splitting character of the Weil data. The \emph{space character} of a character $\alpha$ on a space of rank $p$ is
$x\mapsto\alpha(x/\bar x)\upsilon(x)^{-p}$. For a real Fock vector $x$ and a function $\Phi$ modulo $\mathfrak m$, $\theta_{W,V}(x,\Phi)$ denotes the theta integral over $[\U(V)]$ of the datum with real
part $x$, the function $\Phi$ at the places of $\mathfrak m$ and the vacuum at the other finite places, as a function on $\U(W)(\Ad)$; a real vector is \emph{Schwartz} if all its Fock moments are
finite.
\lean{New.Exchange.adjointCoords, New.Exchange.adjointCoords_finEquiv_apply, New.Exchange.IsSchwartzVector.adjointDatum, New.Exchange.neg_mem_flipSpace_Gamma_iff, New.AreMatched.right_eq_pow_mul_apply_smul, New.Exchange.exists_localDatum_adjointDatum_eq_smul, New.Exchange.exists_mul_thetaSmall_adjointDatum_eq_mul_integral, New.Exchange.thetaLarge_eq_smul_of_areMatched, New.Exchange.exists_rowColExchangeIdentity_of_even_rank, New.Exchange.exchange_of_matches, New.Exchange.integral_thetaOnRealData_eq_zero, New.Exchange.isSchwartzVector_realPairWeil, New.Exchange.thetaLargeVanishes_of_equalRankThetaRatio_eq_zero, New.Exchange.exists_equalRankThetaRatio_ne_zero, New.Exchange.eq_mul_of_integral_pairTheta, New.Exchange.exists_thetaLarge_eq_mul_quotMeasure, New.Exchange.exists_quotMeasure_mul_eq_mul_integral_pairTheta, New.Exchange.exists_equalRankThetaRatio_sq_eq, New.Exchange.exists_equalRankThetaRatio_const_ne_zero, New.Exchange.exists_equalRankThetaRatio_add_plane, New.Exchange.equalRankThetaRatio_eq_of_signs_eq, New.Exchange.exists_equalRankThetaRatio_eq_const, New.Exchange.spaceChar_mul_spaceChar_eq_iff, New.Exchange.exists_areMatched_modDatum_eq, New.Exchange.exchange_theorem, New.Exchange.exchange_identity}

\begin{theorem}[Exchange identity]\label{thm:exchange}
Let $\abs n=\abs a+\abs b$, $\abs a=\abs b+2e$, let $W$ have as many negative signs $q$ as $V$ and $V'$ together, with $2q+2\le\abs n\le2\mu(\tau)+2q$ at every infinite place $\tau$, and let $v$
be a real Schwartz vector for $(V',W)$. There are $C>0$ and a Schwartz vector $x$ for $(W,V)$, chosen before $\mathfrak m$ and $\nu$, such that every character $\nu$ of weight $\mu$ that is tame
for $(\mathfrak m,\chi)$ has a number $c$ with:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\abs c^2=C\,L_*(e)\ne0$;
\item for all characters $\alpha$, $\alpha'$ whose space characters on $V$ and on $V'$ multiply to the inverse base change of $\nu$, and for all matched $\Phi$, $\Psi$ modulo $\mathfrak m$,
\[
  \theta_{W,V}(x,\Phi)=c\cdot\theta_{V',W}(v,\Psi)\qquad\text{on }\U(W)(\Ad),
\]
the character of $W$ being the rank twist $\gamma$.
\end{enumerate}
\end{theorem}

The identity is used in two forms. The first exchanges a lift and a transposed lift in a square of four spaces; the second makes the real data explicit as
determinants when one of the spaces is definite.

\begin{corollary}[One square]\label{cor:one-square}
Let $U_1$, $U_2$, $A$, $A'$ be hermitian spaces with $W=U_1\oplus U_2$, $\operatorname{rk}A=\operatorname{rk}A'+2t$, the number $N$ of negative signs of $W$ that of $A$ and $A'$ together, and
$2N+2\le\operatorname{rk}W\le2\mu(\tau)+2N$. For $i$ in a set $I$ let the pairs $(U_1,A)$, $(U_2,A)$, $(A',U_1)$, $(A',U_2)$ carry characters of $[\U(1)]$ and polynomials making them edges of fixed types,
whose space characters multiply in pairs to the inverse base change of a character $\nu_i$ tame for $(\mathfrak m_i,\chi_i)$. Let $\Theta_i(x)$ be the lift from $U_1$ to $A$ followed by the transposed
lift to $U_2$, and $\Theta'_i(y)$ the transposed lift to $A'$ followed by the lift to $U_2$, with the indicator functions of the blocks of $x$, $y$ as data modulo $\mathfrak m_i$. Then both transform by
$\chi_i(\det g)$ under $x\mapsto gx$, and there are $C>0$ and $\kappa$, possibly $0$, and for each $i$ a number $c_i$ with $\abs{c_i}^2=C\,L_{*,i}(t)\ne0$, such that
\[
  \sum_y\Psi'(y)\,\Theta'_i(y)=\frac\kappa{c_i}\sum_x\Psi(x)\,\Theta_i(x)
\]
for all matched functions $\Psi$, $\Psi'$ modulo $\mathfrak m_i$.
\end{corollary}
\lean{New.Exchange.pairWeil_modDatum_single_mul_left, New.Exchange.pairWeil_modDatum_single_mul_right, New.Exchange.hasLeftInv_transpose_of_areMatched, New.Exchange.hasLeftInv_of_areMatched, New.Exchange.IsTameFor.exists_inv_rankTwist_inv, New.Exchange.integral_integral_sum_eq, New.Exchange.exists_integrable_kernel_bound, New.Exchange.exists_eq_mul_of_forall_polyVector, New.Exchange.modKernel_single_sum_left, New.Exchange.modKernel_single_sum_right, New.Exchange.upIntegrand, New.Exchange.downIntegrand, New.Exchange.upIntegrand_add, New.Exchange.upIntegrand_sub, New.Exchange.exists_upIntegrand_bound, New.Exchange.integrable_upIntegrand, New.Exchange.exists_norm_integral_upIntegrand_sub_le, New.Exchange.integrable_downIntegrand, New.Exchange.integral_upIntegrand, New.Exchange.integral_downIntegrand, New.Exchange.integral_sum_upIntegrand_eq_mul, New.Exchange.exists_integral_upIntegrand_eq_mul_integral_lift, New.Exchange.pairTransposedLift_comp_pairLift_mul, New.Exchange.pairLift_comp_pairTransposedLift_mul, New.Exchange.integral_transposedLift_mul_transposedLift, New.Exchange.integral_integral_sum_downIntegrand, New.Exchange.ne_zero_of_norm_sq_eq, New.Exchange.IsSquare, New.Exchange.exists_sum_pairLift_comp_pairTransposedLift_eq_smul, New.Exchange.equivariant_and_exists_sum_eq_of_areMatched, New.Exchange.one_square_identity_of_isEdgeFamily}

\begin{corollary}[Explicit exchange of class sums]\label{cor:explicit-exchange}
Let $W$ of rank $n$ and $V'$ of rank $b$ both have $l$ negative signs, $I_a$ the definite standard space, $n=b+a$, $a=b+2d$ and $2l+2\le n$. For each infinite place $\tau$ let $\iota_\tau$ index
$p\times m$ matrices $\eta_{\tau,i}$. There is $C$, possibly $0$, such that every character $\alpha$ of weight $l-\#\iota_\tau$ tame for $(\mathfrak m,\chi)$ has a number $c$ with
$\abs c^2=C/L_*(d)$ for the character $\mu=\alpha^{-1}\upsilon^{b+d}$, and for matched $\Phi$, $\Psi$ for $\chi^{-1}$: $c$ times the class sum over $\U(I_a)$ of the kernel with datum $\Phi$ and the product of
the determinants of the $\eta_{\tau,i}$ stacked over the variables equals the integral over $[\U(V')]$ of the kernel with datum $\Psi$ and the polynomial
$\prod_\tau\det(y^-_\tau)^{\#\iota_\tau+n-2l}\prod_{\tau,i}\det(\eta_{\tau,i}y_\tau)$, where $y_\tau$ is the block of variables with both signs positive and $y^-_\tau$ the block with both signs negative.
\end{corollary}
\lean{New.Rows.blockSigns, New.Rows.posBlockEmb, New.Rows.coe_inv_posBlockEmb, New.Rows.posBlockEmb_mem_blockDiagAlg, New.Rows.principalMinor_posBlockEmb_eq_det, New.Rows.principalMinor_posBlockEmb_eq_one, New.Rows.card_neg_blockSigns, New.Rows.continuous_posBlockEmb, New.Rows.matchedPoly, New.Rows.matchedPoly_smul, New.Rows.posFockVector, New.Rows.differentiable_apply_bind₁_pow_smul, New.Rows.realPairWeil_stackedDetProd, New.Rows.realPairWeil_matchedPoly, New.Rows.standardFrame, New.Rows.frameTorus, New.Rows.det_frameTorus, New.Rows.stackedDet_standardFrame, New.Rows.exists_mul_eq_circle_mean, New.Rows.exists_eval_stackedDet_eq, New.Rows.exists_stackedDetProd_eq_sum_unitary, New.Rows.exists_mul_apply_eq_apply_matchedPoly, New.Rows.exists_clm_eq_thetaIntegral_modDatum, New.Rows.exists_linearMap_eq_integral_modKernel, New.Rows.integral_modKernel_stackedDetProd, New.Rows.exists_stdClassSum_eq_of_exchange, New.Rows.exists_stdClassSum_eq_mul_integral_modKernel, New.Rows.exists_mul_stdClassSum_eq_integral_modKernel, New.Rows.areMatched_det_one, New.Rows.integral_one_quotMeasure_of_isEmpty, New.Rows.matchedPoly_of_isEmpty, New.Rows.modKernel_one_of_isEmpty, New.Rows.integral_modKernel_matchedPoly_of_isEmpty}

The two corollaries are deduced from \cref{thm:exchange} in \cref{ss:exchange-corollaries}.

\subsection{Standard data suffice}\label{ss:standard-data-suffice}
Let $F$ be a finite product of non-archimedean local fields with integers $O$ and $\chi$ a tame character of $F$ (its restriction to $O^\times$ factors through a finite ring with a primitive
character). The \emph{standard datum} of an integral matrix $z$ is $\mathrm{std}_z(y)=\chi^{-1}(\det(zy))$ at integral $y$ with $\det(zy)\in O^\times$, and $0$ elsewhere; the \emph{row datum} is $\chi^{-1}$ of the
determinant of $z$ stacked on the variable. The \emph{section} of $\Psi$ at a left invertible $y$ is $\sum_g\chi(\det g)\Psi(yg)$ over representatives of $\GL_b(F)/\GL_b(O)$; $(\Phi,\Psi)$ is a
\emph{same-section pair} if both are Schwartz--Bruhat on left invertible matrices and the section of $y\mapsto\Phi(y^{\mathsf T})$ at $x_k^{\mathsf T}$ is $\chi(\det k)$ times that of $\Psi$ at $y_k$ for every $k$.
\lean{New.Rows.blockRowDatum, New.Rows.blockColDatum, New.Rows.areMatched_block, New.exists_linearMap_eq_sum, New.IsCommonCosetRep, New.exists_isCommonCosetRep, New.exists_linearMap_eq_sum_and_isCommonCosetRep, New.commonCosetSum, New.commonCosetRep, New.commonCosetSum_eq_sum, New.isCommonCosetRep_commonCosetRep, New.existsUnique_isPrimitiveMatrix_mul_commonCosetRep, New.existsUnique_isPrimitiveMatrix_mul_inv_commonCosetRep, New.localSection, New.localSection_eq_sum, New.sameSectionPairs, New.mem_sameSectionPairs_iff, New.mul_firstCols, New.sameSectionPairs.translate_mem, New.exists_isPrimitiveMatrix_localSection_eq, New.isIntegralUnit_one_sub_uniformizer_mul, New.isOpen_setOf_isIntegralUnit, New.isClopen_setOf_isPrimitiveMatrix, New.exists_eq_invLastRows_iff_isPrimitiveMatrix, New.exists_finset_isPrimitiveMatrix_mul_inv_commonCosetRep, New.sameSectionPairs.exists_linear_factor, New.AreMatched.apply_invLastRows_eq_of_isPrimitiveMatrix, New.AreMatched.isPrimitiveMatrix_of_apply_transpose_ne_zero, New.AreMatched.isLocallyConstant_comp_transpose, New.AreMatched.mem_sameSectionPairs}

A matrix over $F$ is \emph{primitive} if it is integral and has an integral left inverse. Let $\varpi\in O$ be the product of uniformisers of the factors of $F$; it is invertible in $F$ and topologically
nilpotent, and $O/\varpi O$ is the product of the residue fields.

\begin{lemma}[Primitive matrices and cosets]\label{lem:common-cosets}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $t\in O$ the element $1-\varpi t$ is a unit of $O$; the units of $O$ form an open subset of $F$; and the primitive $n\times a$ matrices form an open and closed set. A square matrix is
primitive exactly when it is integral with determinant a unit of $O$.
\item There are representatives $r_q$ of the cosets $q$ in $\GL_b(F)/\GL_b(O)$ such that for every $n\times b$ matrix $y$ with a left inverse exactly one $q$ makes $yr_q$ primitive and exactly one makes
$yr_q^{-1}$ primitive. For such $y$ the matrices $g$ with $yg$ primitive form one coset $u\GL_b(O)$.
\item A matrix $x$ is the block $x_k$ of rows $a$ of $k^{-1}$ for some $k\in\GL_n(O)$ exactly when $x^{\mathsf T}$ is primitive.
\item If $\Phi$ is locally constant with compact support in the matrices $x$ with $x^{\mathsf T}$ left invertible, there is a finite set of cosets $q$ in $\GL_a(F)/\GL_a(O)$ such that every $x$ in the
support has $x^{\mathsf T}r_q^{-1}$ primitive for one of them.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $x=\varpi t$. The multiples of $1-x$ by elements of $O$ form a compact set, which contains $1-x^k=(1-x)(1+x+\dots+x^{k-1})$ for every $k$; as $x^k=\varpi^kt^k$ with $t^k$ in the compact set $O$,
$x^k\to0$, so the set contains $1$, and $1-x$ is a unit. If $sx=1$ with $s\in O$, then $sz\in1-\varpi O$ for integral $z$ close to $x$, so $sz$ and hence $z$ is a unit: the units are open. An integral matrix
is primitive exactly when its reduction modulo $\varpi$ has full column rank at every factor (a left inverse of the reduction lifts to an integral $L$ with $Lx\in1+\varpi M(O)$, and $Lx$ is invertible by the
first claim); this condition is open and closed on the open and closed set of integral matrices. For a square matrix the adjugate divided by a unit determinant is an integral inverse, and conversely
the determinant of an integral inverse inverts $\det x$.

(b) Every left coset $g\GL_b(O)$ has a representative $r$ with $r^{\mathsf T}=r$ (by the elementary divisor theorem, $g=k_1dk_2$ with $k_i\in\GL_b(O)$ and $d$ diagonal, and $k_1dk_1^{\mathsf T}$ lies in the
coset). For symmetric representatives inversion agrees with the inverse transpose $g\mapsto(g^{\mathsf T})^{-1}$, which permutes the left cosets because $\GL_b(O)$ is stable under transposition. If $y$ has a left
inverse, some $yu$ is primitive (elementary divisors again), and if $yu$ and $yg$ are both primitive, with $L$ an integral left inverse of $yu$, then $u^{-1}g=L\,yg$ is integral, and symmetrically
$g^{-1}u$ is, so $g\in u\GL_b(O)$. Hence exactly one representative $r_q$ makes $yr_q$ primitive, and since the $r_q^{-1}$ again run over representatives of all cosets, exactly one $q$ makes $yr_q^{-1}$ primitive.

(c) If $x=x_k$ with $k\in\GL_n(O)$, the identity $k^{-1}k=1$ gives $x\,k_{\cdot a}=1$ for the columns $a$ of $k$, so $x^{\mathsf T}$ has the integral left inverse $k_{\cdot a}^{\mathsf T}$. Conversely, if
$x^{\mathsf T}$ is primitive, the rows of $x$ reduce to linearly independent rows at every factor, so they complete to an integral matrix $m$ with determinant a unit (complete the reductions to a basis and
lift), and $k=m^{-1}$ lies in $\GL_n(O)$ with $x_k=x$.

(d) By (b) each $x$ in the support has $x^{\mathsf T}r_q^{-1}$ primitive for one $q$, and the set of $x$ for which a given $q$ works is open, by (a). The support is compact, so finitely many of these open
sets cover it.
\end{proof}

\begin{proposition}[Matched functions]\label{prop:matched}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The block determinant functions $\Phi(x_1\ x_2)=\chi^{-1}(\det x_2)f(x_2^{-1}x_1)$ and $\Psi\binom{y_1}{y_2}=\chi^{-1}(\det y_1)f(-y_2y_1^{-1})$ are matched.
\item Matched functions over $O$, with $\Psi$ locally constant, form a same-section pair; same-section pairs are stable under $(\Phi,\Psi)\mapsto(\chi(\det g)\Phi(\cdot g),\Psi(g^{-1}\cdot))$; and a linear map of
$\Phi$ invariant under $\Phi\mapsto\chi(\det g)\Phi(g\,\cdot)$ is, on same-section pairs, a linear function of $\Psi$ alone.
\item Functions modulo $\mathfrak m$ matched for the residue character give matched local functions over $O$ with the same adelic data.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Here the matrices are cut along $\sigma$: $x=(x_1\ x_2)$ with $x_2$ the square block of size $a$, and $y=\binom{y_1}{y_2}$ with $y_1$ the square block of size $b$; the functions are $0$ where the square block
is not invertible. \emph{Supports.} If $x_2$ is invertible, the block triangular matrix with rows $(1\ 0)$ and $(x_1\ x_2)$ is invertible, and its inverse $k$ has $x_k=x$; if $y_1$ is invertible, the matrix
with columns $\binom{y_1}{y_2}$ and $\binom01$ is invertible and has $y_k=y$. \emph{The identity.} Let $k$ be invertible with $x_k=(x_1\ x_2)$ and $y_k=\binom{y_1}{y_2}$. The rows $a$ of $k^{-1}$ times the columns $b$ of
$k$ vanish, so $x_1y_1+x_2y_2=0$, and Jacobi's identity for complementary minors gives $\det y_1=\det x_2\cdot\det k$. Hence $x_2$ is invertible exactly when $y_1$ is, and then $x_2^{-1}x_1=-y_2y_1^{-1}$, so
\[
  \Phi(x_k)=\chi^{-1}(\det y_1)\chi(\det k)f(-y_2y_1^{-1})=\chi(\det k)\Psi(y_k);
\]
otherwise both sides are $0$.

(b) \emph{Matched functions are a same-section pair.} Let $\Phi$, $\Psi$ be matched over $O$ with $\Psi$ locally constant. The matrices $y_k$, $k\in\GL_n(O)$, are primitive, and by \cref{lem:common-cosets}(c)
so are the transposes of the $x_k$; both functions therefore vanish off the primitive matrices (after transposing $\Phi$), whose set is open, closed and compact within the integral matrices. The function
$y\mapsto\Phi(y^{\mathsf T})$ is locally constant: its pull-back to the compact group $\GL_n(O)$ under $k\mapsto x_k^{\mathsf T}$ is $k\mapsto\chi(\det k)\Psi(y_k)$, which is locally constant, and the image of this map
is the open set of primitive matrices. Hence both functions are Schwartz--Bruhat. By \cref{lem:common-cosets}(b), for a left invertible $y$ there is $g$ with $yg$ primitive, and the section at $y$ of a
function that vanishes off the primitive matrices is the single term $\chi(\det g)\Psi(yg)$. Let $k\in\GL_n(F)$, and choose $g\in\GL_a(F)$, $u\in\GL_b(F)$ with $x_k^{\mathsf T}g$ and $y_ku$ primitive. Put
$j=k\,\mathrm{diag}(u,(g^{\mathsf T})^{-1})$ in the order of $\sigma$; then $y_j=y_ku$, $x_j=g^{\mathsf T}x_k$ and $\det j\det g=\det k\det u$, so the section condition at $k$ is the identity
$\Phi(x_j)=\chi(\det j)\Psi(y_j)$. For it, $x_j^{\mathsf T}$ is primitive, so $x_j=x_i$ for some $i\in\GL_n(O)$ (\cref{lem:common-cosets}(c)). The columns $y_i$ and $y_j$ both span the kernel of the rows $x_i$,
so $y_j=y_ig'$ for some $g'\in\GL_b(F)$, and $g'=Ly_j$ is integral for an integral left inverse $L$ of $y_i$, as is its inverse; hence $g'\in\GL_b(O)$, and $i'=i\,\mathrm{diag}(g',1)\in\GL_n(O)$ has $x_{i'}=x_i$ and
$y_{i'}=y_j$. For any $P$ with $Py_j=1$, the matrix with rows $P$ and $x_j$ times $j$ is block triangular with unit diagonal, because $x_jy_j=0$ and $x_j$ times the columns $a$ of $j$ is $1$; so
$\det j$ is the inverse of that determinant and depends only on $(x_j,y_j)$. Hence $\det j=\det i'$, and the matching for $i'$ gives the identity.

\emph{Translation.} Let $g\in\GL_n(F)$. The rows $a$ of $(g^{-1}k)^{-1}$ are $x_kg$ and the columns $b$ of $g^{-1}k$ are $g^{-1}y_k$. Substituting in the definition of the sections, the section of
$y\mapsto\chi(\det g)\Phi(y^{\mathsf T}g)$ at $x_k^{\mathsf T}$ is $\chi(\det g)$ times the section of $y\mapsto\Phi(y^{\mathsf T})$ at $x_{g^{-1}k}^{\mathsf T}$, which is $\chi(\det g)\chi(\det g^{-1}k)$ times the section of
$\Psi$ at $g^{-1}y_k$, that is $\chi(\det k)$ times the section of $\Psi(g^{-1}\cdot)$ at $y_k$. The support conditions are clearly preserved.

\emph{A linear function of $\Psi$.} Let $\Lambda$ be linear on the functions of $a\times n$ matrices with $\chi(\det g)\Lambda(\Phi(g\,\cdot))=\Lambda(\Phi)$ for all $g\in\GL_a(F)$ and all locally constant $\Phi$
of compact support in the matrices with left invertible transpose. For $x$ with $x^{\mathsf T}$ primitive choose $k(x)\in\GL_n(O)$ with $x_{k(x)}=x$ (\cref{lem:common-cosets}(c)), and let $\Phi_\Psi$ be the
function equal to $\chi(\det k(x))$ times the section of $\Psi$ at $y_{k(x)}$ at such $x$ and to $0$ elsewhere; put $T(\Psi)=\Lambda(\Phi_\Psi)$, which is linear in $\Psi$. Let $(\Phi,\Psi)$ be a same-section pair.
By \cref{lem:common-cosets}(d), $\Phi=\sum_q\Phi_q$ for finitely many cosets $q$, where $\Phi_q$ is $\Phi$ on the $x$ with $x^{\mathsf T}r_q^{-1}$ primitive and $0$ elsewhere. Let $m_q(x)=\Phi(r_q^{\mathsf T}x)$ if
$x^{\mathsf T}$ is primitive and $m_q(x)=0$ otherwise; then $\Phi_q(x)=m_q((r_q^{\mathsf T})^{-1}x)$, and the invariance of $\Lambda$ gives $\Lambda(\Phi_q)=\chi(\det r_q)\Lambda(m_q)$. At an $x$ with $x^{\mathsf T}$
primitive, $\sum_q\chi(\det r_q)m_q(x)$ is the section of $y\mapsto\Phi(y^{\mathsf T})$ at $x^{\mathsf T}$, and by the same-section property it equals $\chi(\det k(x))$ times the section of $\Psi$ at $y_{k(x)}$, that
is $\Phi_\Psi(x)$; both vanish at the other $x$. Hence $\Lambda(\Phi)=\sum_q\chi(\det r_q)\Lambda(m_q)=\Lambda(\Phi_\Psi)=T(\Psi)$.

(c) Let $\pi$ be the reduction from the integers at the places of $\mathfrak m$ to $\OO_E/\mathfrak m$, and let $\Phi'=\Phi\circ\pi$ and $\Psi'=\Psi\circ\pi$ on integral matrices, $0$ elsewhere. Reduction modulo
$\mathfrak m$ sees only the components at these places, so the adelic data of $\Phi$ and $\Phi'$ (and of $\Psi$ and $\Psi'$) agree. The map $\pi$ is onto and detects units, being compatible with the residue
maps, and on units the local character and the residue character are both the product of the residue characters of the tame part. \emph{Supports.} If $\Phi'(x)\ne0$, then $x$ is integral and $\pi(x)$ is
the block of rows of the inverse of an invertible matrix modulo $\mathfrak m$, so the reduction of $x^{\mathsf T}$ has a left inverse; this lifts, and $x^{\mathsf T}$ is primitive by \cref{lem:common-cosets}(a),
so $x=x_k$ with $k\in\GL_n(O)$ by \cref{lem:common-cosets}(c). Likewise for $\Psi'$. \emph{Values.} For $k\in\GL_n(O)$, $\pi(x_k)=x_{\pi(k)}$ and $\pi(y_k)=y_{\pi(k)}$, so
$\Phi'(x_k)=\chi(\det\pi(k))\Psi'(y_k)$, with $\chi(\det\pi(k))$ the local character at $\det k$. Finally $\Psi'$ is locally constant, as it factors through the reduction on the open and closed set of
integral matrices.
\end{proof}

An \emph{equivariant lift} on a space $M$ of Schwartz--Bruhat functions at the ramified places $S$ is a linear map $\mathcal D$ from $M$ to automorphic functions on $\U(X)$ that turns translation
at $S$ into right translation up to a character of the determinant and has values invariant under the integral points off $S$.

The places $S$ of a split tame character are split over the totally real subfield, so a point of a unitary group supported on $S\cup\bar S$ is determined by its component at $S$, an element of
$\GL$ over $E_S=\prod_{w\in S}E_w$, and every element of $\GL(E_S)$ occurs. Write $\chi_{\rm loc}(t)=\nu(t/\bar t)\abs t^{\operatorname{rk}W/2}$ on $E_S^\times$.

\begin{lemma}[Translation laws]\label{lem:translation-laws}
Let $(\nu,S)$ be a split tame character, $\operatorname{rk}W=\abs b+\operatorname{rk}V$ even, and let both characters of the pair $(W,V)$ be the rank twist $\gamma$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For a finite point $k$ of $\U(V)$ supported on $S\cup\bar S$, with component $k_S$ at $S$, the Weil representation of $(1,k^{-1})$ carries the datum with real part $v$ and the function $\Phi$ at $S$
to $\chi_{\rm loc}(\det k_S)$ times the datum with $x\mapsto\Phi(k_Sx)$ in place of $\Phi$.
\item For a finite point $g$ of $\U(W)$ supported on $S\cup\bar S$, with component $g_S$, the theta integral $\theta_{W,V}$ of $y\mapsto\chi_{\rm loc}(\det g_S)^{-1}\Phi(yg_S^{-1})$ at $xg$ is that of $\Phi$ at
$x$ divided by $(\upsilon\abs\cdot^{1/2})(\det g_S)^{\abs b}$.
\item With $\Psi(g_S\,\cdot)$ in place of $\Phi$, the same holds for the theta integral $\theta_{V',W}$ of the small side.
\item Both theta integrals are right invariant under the integral points of $\U(W)$ that are trivial at $S$, and the small side is linear in $\Psi$.
\item If $v$ has all moments finite, $\theta_{W,V}(v,\Phi)(g)$ is, on same-section pairs $(\Phi,\Psi)$ for $\chi_{\rm loc}$, a linear function of $\Psi$.
\end{enumerate}
\end{lemma}
\lean{New.Exchange.thetaSmall, New.Exchange.IsTargetBounded.pairWeil_one_left, New.Exchange.thetaIntegral_smul, New.Exchange.ReadsAt.pairWeil_localDatum_of_mem_supportedOn, New.Exchange.pairWeil_inv_localDatum, New.Exchange.thetaLarge_translate_mul, New.Exchange.thetaSmall_translate_mul, New.Exchange.thetaLarge_mul_of_mem_stdLevel, New.Exchange.thetaSmall_mul_of_mem_stdLevel, New.Exchange.exists_linear_thetaSmall, New.Exchange.exists_linear_thetaLarge, New.Exchange.exists_isEquivariantLift_eq_thetaLarge_sub_smul}

\begin{proof}
(a) A finite point $(g,h)$ supported on a set of places $A$ and its conjugate acts on the datum given by a function $\varphi$ at $A$ by the substitution $x\mapsto\varphi(h^{-1}xg)$ of the components at $A$,
times $\chi_W(\det h)\chi_V(\det g)^{-1}\abs{\det g}^{\operatorname{rk}V/2}\abs{\det h}^{-\operatorname{rk}W/2}$, the determinants taken at $A$, with $\chi_W$, $\chi_V$ the space characters of the two characters of
the pair; this is the explicit form of the finite Weil representation in the Schr\"odinger model (\cref{ss:B-weil}). Take $A=S$ and $(g,h)=(1,k^{-1})$. The determinant of $k$ is the idele equal to
$t=\det k_S$ at $S$, to $\bar t^{-1}$ at $\bar S$ and to $1$ elsewhere; evaluating the space character of the rank twist in rank $\operatorname{rk}W$ and the modulus at this idele gives the scalar
$\nu(t/\bar t)\abs t^{\operatorname{rk}W/2}=\chi_{\rm loc}(\det k_S)$, the powers of the splitting character entering $\gamma$ and the space character compensating each other.

(b) Right translation of the theta integral by $g$ is the Weil representation of $(g,1)$ on the datum. By the formula of (a) for $(g,1)$ the datum of $\Phi'=\chi_{\rm loc}(\det g_S)^{-1}\Phi(\cdot\,g_S^{-1})$
becomes that of $\Phi$, times $\chi_{\rm loc}(\det g_S)^{-1}$ and the value at $\det g$ of $\chi_V^{-1}\abs\cdot^{\operatorname{rk}V/2}$, with $\chi_V$ the space character of $\gamma$ in rank $\operatorname{rk}V$. At the idele
$\det g$, equal to $d=\det g_S$ at $S$ and $\bar d^{-1}$ at $\bar S$, the factors $\nu(d/\bar d)$ cancel and the moduli and splitting characters combine to
$(\upsilon\abs\cdot^{1/2})(d)^{\operatorname{rk}V-\operatorname{rk}W}=(\upsilon\abs\cdot^{1/2})(d)^{-\abs b}$, as $\operatorname{rk}W-\operatorname{rk}V=\abs b$.

(c) On the small side the datum is $y\mapsto\Psi(y^{\mathsf T})$ at the conjugate places $\bar S$, where $g$ has the component $(\bar g_S^{\mathsf T})^{-1}$; transposing, the substitution becomes
$\Psi\mapsto\Psi(g_S\,\cdot)$. The characters of the small side are $\nu\upsilon^{\operatorname{rk}W/2}$ on $W$ and $\upsilon^{\abs b}$ on $V'$, and the scalar, now a value at the component $\bar d^{-1}$ at $\bar S$,
is again $(\upsilon\abs\cdot^{1/2})(d)^{-\abs b}$.

(d) An integral point trivial at $S$ fixes the vacuum at the other finite places and does not touch the components at $S$, so it fixes the datum. Linearity of the small side holds because the
theta integral is linear in the datum and is given, on data of polynomial growth, by an absolutely convergent integral.

(e) The functional $\Lambda(\Phi)=\theta_{W,V}(v,\Phi)(g)$, extended linearly to all functions, satisfies $\chi_{\rm loc}(\det k)\Lambda(\Phi(k\,\cdot))=\Lambda(\Phi)$ for $k\in\GL_a(E_S)$: by (a) the datum of
$\Phi(k\,\cdot)$ is $\chi_{\rm loc}(\det k)^{-1}$ times the translate of that of $\Phi$ by a point of $\U(V)$ supported on $S\cup\bar S$, and the integral over $[\U(V)]$ does not see this translate. The last
part of \cref{prop:matched}(b) gives the linear function of $\Psi$.
\end{proof}

\begin{proposition}[Equivariant lifts]\label{prop:equivariant-lift}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\operatorname{rk}W=\operatorname{rk}V'+\operatorname{rk}V$ be even, $v$, $v'$ real Schwartz vectors and $c\in\C$. There are $M$ and an equivariant lift $\mathcal D$, for the character
$\upsilon^{-\abs b}\abs\cdot^{-\abs b/2}$ of the determinant, such that every locally constant $\Psi$ with a matched $\Phi$ lies in $M$ and $\mathcal D\Psi=\theta_{W,V}(v,\Phi)-c\,\theta_{V',W}(v',\Psi)$.
\item (Stable spaces.) Let $P$ be a $\GL_n(F)$-stable space of locally constant compactly supported functions vanishing off a set $U$. If $P$ contains $r\cdot\mathrm{std}_s$ for an $\N$-valued $r$ with
$r(x)\ne0$ at an integral $x$ with $sx=1$, then $P$ contains every locally constant $\Psi$ with a matched $\Phi$.
\item (Self-dual lattices suffice.) Let $D$, $D_1$ be adapted splittings of $X$ over $W_1$ along $b$ lines and of $W_1$ along one more line, and let $f=\mathcal D\Psi_0$ for the standard datum of the dual
block of the frame of $D$. If $f$ vanishes at self-dual lattices along $D$, that is, its Fourier coefficients along the centre of the unipotent radical vanish at the test pairs of $V'$ (the form
of $V'$ at the points spanning a self-dual lattice, or an invertible form not represented by the signs of $V'$ at some real place), then $\mathcal D$ vanishes on every locally constant datum with a
matched function.
\item (Negative indices.) If the weights are less than the number of positive signs of the complement $Z$ of $D$, and $T$ is invertible and at some real place not of the form $-c^*c$, then
the Fourier coefficient at $\jmath T$ of the theta integral vanishes, provided the unfolded terms are absolutely integrable.
\end{enumerate}
\end{proposition}

The proof of (b) is an average over $\GL_n(O)$, that of (c) a Gauss sum of shears, and that of (d) an argument with a compact group; they are given in three lemmas.

\begin{lemma}[Averaging]\label{lem:exchange-averaging}
Statement \textup{(b)} of \cref{prop:equivariant-lift} holds. More precisely, let $\Psi$ be locally constant with a matched function, let $c$ be such that $\Psi$ is invariant under translation by
$\varpi^cM_{n\times b}(O)$, and let $d=\varpi^{-c}(1-x(s-\varpi^cs))$. Then for $k\in\GL_n(O)$ and all $y$,
\[
  \Psi(k^{-1}x)\,p(dky)=\abs{p(dky)}\,\Psi(y),\qquad p=r\cdot\mathrm{std}_s,
\]
and the average of $y\mapsto\Psi(k^{-1}x)p(dky)$ over $k\in\GL_n(O)$ is a positive multiple of $\Psi$.
\end{lemma}

\begin{proof}
\emph{Invariance.} The matrices $t$ with $\Psi(\cdot+t)=\Psi$ form an open subgroup, because $\Psi$ is locally constant with compact support; it contains $\varpi^cM(O)$ for large $c$, the integral matrices being
compact and $\varpi^c\to0$. \emph{The matrix $d$.} As $sx=1$, the matrix $e=xs$ is idempotent; $d=\varpi^{-c}(1-e)+e$, with inverse $d^{-1}=\varpi^c(1-e)+e$, and $dx=x$, $sd=s$. \emph{The identity.} If
$p(dky)\ne0$, then $z=dky$ is integral and $g=sz=sky$ lies in $\GL_b(O)$. Then $ky=d^{-1}z=\varpi^c(1-e)z+xg$, so $y\equiv k^{-1}xg$ modulo $\varpi^cM(O)$, and $\Psi(y)=\Psi(k^{-1}xg)$. The matrix $k^{-1}x$ is
primitive, so it is $y_{k'}$ for some $k'\in\GL_n(O)$, and $k'\,\mathrm{diag}(g,1)$ has the same rows $x_{k'}$ of the inverse and the columns $k^{-1}xg$; the matching at the two matrices gives
$\Psi(k^{-1}xg)=\chi(\det g)^{-1}\Psi(k^{-1}x)$. On the other hand $p(dky)=r(z)\chi^{-1}(\det g)$. Hence
\[
  \Psi(k^{-1}x)p(dky)=r(z)\chi^{-1}(\det g)\chi(\det g)\Psi(y)=\abs{p(dky)}\Psi(y),
\]
since $r(z)\ge0$ and $\abs{\chi^{-1}(\det g)}=1$. If $p(dky)=0$ both sides vanish. \emph{The average.} The family $k\mapsto\Psi(k^{-1}x)p(dk\,\cdot)$ is locally constant on the compact group $\GL_n(O)$ with
values in $P$ (each value is a multiple of a translate of $p$), so its mean is a finite combination of elements of $P$ and lies in $P$. By the identity the mean is $I(y)\Psi(y)$ with
$I(y)=\int\abs{p(dky)}\,dk$. Where $\Psi(y)\ne0$, $y=y_l$ for some $l\in\GL_n(O)$; and $x$, being integral with the integral left inverse $s$, is $y_j$ for some $j\in\GL_n(O)$; the substitution $k\mapsto kjl^{-1}$
preserves the Haar measure and gives $I(y)=I(x)$. At $k=1$, $p(dx)=p(x)=r(x)\chi^{-1}(\det sx)=r(x)\ne0$, and $p(dk x)$ is locally constant in $k$, so $I(x)>0$. Hence $\Psi=I(x)^{-1}\cdot(\text{mean})\in P$.
\end{proof}

Let $A$ be an \emph{integral frame}: an integral basis of $F^n$ with column blocks $K$, $I$, $L$ ($K$ and $L$ of size $n\times b$) whose inverse is integral with row blocks $K'$, $I'$, $L'$, so that
$K'K=L'L=1$ and $K'L=L'K=0$. Let $\psi$ be an additive character of $F$ with conductor $O$, $\eta$ the primitive character of $R=O/\varpi O$ with $\eta\circ\pi=\chi^{-1}$ on units and $0$ on the rest of $O$, and
$l$ a section of the reduction of $b\times b$ matrices with $l(1)=1$. Let $S_z(y)=\mathrm{std}_{K'}(y+LzK'y)$ be the shears of the standard datum $S_0=\mathrm{std}_{K'}$.

\begin{lemma}[Gauss sums of shears]\label{lem:gauss-shears}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The row datum of the dual block $L'$ is $\varepsilon\,\chi^{-1}(\det x(K\ I))$ at integral $x$ with $\det x(K\ I)$ a unit, and $0$ elsewhere, for a constant $\abs\varepsilon=1$.
\item For integral $z$ the shear fixes $S_0$; for $r$ over $O$ and integral $x$, $\mathrm{std}_{L'}(LrK'x-\varpi x)=\eta(\det\pi(r))\,\mathrm{std}_{K'}(x)$; and if $\eta(\det\pi(T))=0$, then
\[
  \sum_r\eta(\det r)\,\psi\bigl(\varpi^{-1}\tr(T\,l(r))\bigr)=0,
\]
the sum over the $b\times b$ matrices $r$ over $R$.
\item Let $P$ be a $\GL_n(F)$-stable space as in \cref{prop:equivariant-lift}(b), and $M$ a space containing all $S_z$. Suppose that $P$ contains every $f\in M$ with $\Lambda(f)=0$ for all matrices $T$ and all
functionals $\Lambda$ such that $\Lambda(S_z)=\psi(\tr Tz)\Lambda(S_0)$ for all $z$ and $\Lambda(S_0)=0$ when $T\in\GL_b(O)$. Then $P$ contains every locally constant $\Psi$ with a matched function.
\end{enumerate}
\end{lemma}
\lean{New.Exchange.IntegralFrame.exists_stdRowDatum_eq_stdDatum, New.Exchange.exists_pow_smul_add_eq, New.Exchange.IntegralFrame.stdColDatum_shear_of_isIntMatrix, New.Exchange.sum_mul_addChar_lift_eq_zero, New.Exchange.invOnUnits_det_eq_resChar_det, New.Exchange.IntegralFrame.stdColDatum_mul_sub_smul, New.Exchange.IsEquivariantLift.apply_eq_zero_of_centreCoeff_eq_zero, New.Exchange.SplitTameChar.isIntMatrix_glue_hermitian, New.Exchange.IsSelfDualTestPair, New.Space.Splitting.VanishesAtSelfDual, New.Space.Splitting.centreCoeff_eq_zero_of_orthonormal, New.Exchange.IsEquivariantLift.partialMean_shear, New.Exchange.IsEquivariantLift.exists_linear_partialMean, New.Exchange.IsEquivariantLift.shearInvariant_stdColDatum, New.Exchange.IsEquivariantLift.apply_eq_zero_of_areMatched}

\begin{proof}
(a) The square matrix with rows $L'$ and $x$, times the integral basis $(L\ K\ I)$ of unit determinant, is block triangular with diagonal blocks $1$ and $x(K\ I)$; so its determinant is a unit exactly when
$\det x(K\ I)$ is, and the constant is $\varepsilon=\chi(\det(L\ K\ I))$. (b) $K'(y+LzK'y)=K'y$ because $K'L=0$, and the added term is integral when $K'y$ is, so $S_z=S_0$. For the second identity let $k$, $u$ be
the lifts of $K'x$, $L'x$; then $L'(LrK'x-\varpi x)=rk-\varpi u$, and $\chi^{-1}\circ\det$ of it, cut off to units, is $\eta(\det\pi(r))\eta(\det\pi(k))$ because $\varpi u$ vanishes modulo $\varpi$. For the Gauss sum,
$x\mapsto\psi(\varpi^{-1}x)$ descends to a primitive additive character $\phi$ of $R$, and the pairing of $T$ with $l(r)$ reduces to that of $\pi(T)$ with $r$; for the primitive character $\eta$ of the finite ring, the
transform $\sum_r\eta(\det r)\phi(\tr(\pi(T)r))$ is a constant times $\eta^{-1}(\det\pi(T))$, which is $0$.

(c) Put $G=\sum_r\eta(\det r)S_{\varpi^{-1}l(r)}$, an element of $M$. Let $\Lambda$ be a functional with the shear law for $T$. If $T$ were not integral, the shears by integral $z$, which fix $S_0$, would give
$\psi(\tr Tz)=1$ for all integral $z$, contradicting the conductor; so $T$ is integral. If $T\in\GL_b(O)$, then $\Lambda(S_0)=0$ and $\Lambda(G)=0$. Otherwise $\eta(\det\pi(T))=0$ and
$\Lambda(G)=\sum_r\eta(\det r)\psi(\varpi^{-1}\tr(Tl(r)))\Lambda(S_0)=0$ by (b). Hence $G\in P$. Evaluate $G$ at $w=-\varpi^{-1}y$. The term of $r$ is $\eta(\det r)\mathrm{std}_{K'}(x)$ with
$x=w+\varpi^{-1}Ll(r)K'w$; as $K'L=0$, $K'x=K'w$, so $w=x-\varpi^{-1}Ll(r)K'x$ and $y=Ll(r)K'x-\varpi x$. By (b), $\mathrm{std}_{L'}(y)=\eta(\det r)\mathrm{std}_{K'}(x)$, so every nonzero term equals
$\mathrm{std}_{L'}(y)$, and the translate $y\mapsto G(-\varpi^{-1}y)$, which lies in $P$, is $r'\cdot\mathrm{std}_{L'}$ for the $\N$-valued function $r'$ counting the nonvanishing terms. At $x_0=L-\varpi K$, which is
integral with $L'x_0=1$, the term $r=1$ has $K'w=1$ and $x=K$, so it is $\mathrm{std}_{K'}(K)=1$; hence $r'(x_0)\ne0$, and \cref{lem:exchange-averaging} applies with $s=L'$.
\end{proof}

\begin{lemma}[No invariant functional]\label{lem:no-invariant}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $Y$ be a subspace of finite dimension of a Banach space on which a compact group acts by bounded operators, stable under the group, in which only $0$ is fixed. Then an invariant bounded
functional vanishes at every vector of $Y$ with continuous orbit.
\item Let $\mu(\tau)$ be less than the number of positive signs of $t$, let $s$ have a positive sign and $\abs b$ more negative signs than $t$, and let the Gram matrix of the columns of $x$ for the signs $s$
not be of the form $-c^*c$. Then there is an isometry $u$ at $\tau$ such that every functional on the Fock space that is invariant under the compact stabiliser of $ux$, acting by the real Weil representation of
weight $\mu$, is zero.
\item Statement \textup{(d)} of \cref{prop:equivariant-lift} holds: under its hypotheses the Fourier coefficient at $\jmath T$ of the theta integral vanishes at every point.
\end{enumerate}
\end{lemma}
\lean{New.Exchange.exists_unitary_mulVec_eq_single, New.Exchange.exists_unit_dotProduct_col_eq_zero, New.Exchange.exists_mem_maxCompactU_eq_rotation, New.Exchange.mulSingle_mem_blockDiagAlg, New.Exchange.realPairWeil_rotation_polyVector, New.Exchange.eval_eq_zero_of_rotation_fixed, New.Exchange.apply_eq_zero_of_forall_fixed_eq_zero, New.Exchange.eq_zero_of_stabilizer_fixes_polyVector, New.Exchange.realPairWeil_mulSingle_mem_map_homogeneousSubmodule, New.Exchange.exists_isometry_fock_functional_eq_zero, New.Exchange.haar_map_mul_right_of_isCompact, New.Exchange.integral_theta_pairWeil_stabilizer_eq_zero, New.Exchange.homSlice_pairWeil_stabilizer_mul, New.Exchange.centreCoeff_eq_zero_of_not_representedBy}

\begin{proof}
(a) The mean of the orbit of $w\in Y$ over the compact group lies in $Y$ (a closed finite-dimensional stable subspace) and is fixed, so it is $0$; the invariant functional takes the same value at $w$ and at the
mean.

(b) \emph{Choice of $u$.} The Gram form of $x$ is not negative semidefinite, so it represents $1$, and by Witt's theorem an isometry $u$ carries a vector of the span of $x$ to the positive basis vector $e_i$;
replace $x$ by $ux$. \emph{Rotations.} Let $z$ be a point of the Fock variables. There is a unit vector $r$ supported on the negative signs of $s$ that kills the $\abs b$ columns of $x$ and the columns $j$ of $z$ with $t_j=-1$.
Indeed, these conditions define a linear map $f$ from the space of vectors on the negative signs of $s$, of dimension $\abs b+\#\{j:t_j=-1\}$, to a space of the same dimension. If $f$ were injective it
would be onto; but $e_i=xc$ for some vector $c$, and for $r$ supported on the negative signs the $\abs b$ coordinates $r^{\mathsf T}x$ of $f(r)$ satisfy $r^{\mathsf T}x\,c=r_i=0$, a nontrivial linear relation, so $f$ is
not onto. A nonzero vector of its kernel, normalised, is $r$. For $\abs\eta=1$ the rotation $c_\eta$ by $\bar\eta$ of the line of $\bar r$ lies in
the maximal compact subgroup, as it preserves every form commuting with the projection onto that line, and it fixes $x$. Acting at $\tau$ by the real Weil representation on the Fock vector of a polynomial
$P$, it is a substitution times $\eta^N$ with $N=\#\{j:t_j=1\}-\mu(\tau)>0$: the substitution multiplies $\sum_i\bar r_iX_{\tau,i,j}$ by $\bar\eta$ if $t_j=-1$, and $\sum_ir_iX_{\tau,i,j}$ by $\eta$ if $t_j=1$, and fixes the
orthogonal combinations. At the point $z$ the first kind of combination vanishes, so the value at $z$ of the moved polynomial is $g(\eta)$ for a polynomial $g$ with $g(0)=0$. If all $c_\eta$ fix the vector of $P$,
then $g$ is constant on the circle, with mean $g(0)=0$, so $P(z)=0$; as $z$ is arbitrary, $P=0$. \emph{Functionals.} The stabiliser acts on the polynomial vectors of each degree by a scalar times a linear
substitution, so these finite-dimensional spaces are stable and contain no nonzero fixed vector; by (a) an invariant functional kills them, and polynomial vectors are dense.

(c) If no rational frame has Gram matrix $T$, the coefficient is an empty sum. Otherwise, after unfolding, it is the integral of the term of one frame $x$ over the adelic stabiliser $S_x$ of $x$ modulo its
rational points. Let $\tau$ be a real place at which $T$ is not of the form $-c^*c$ and $u$ as in (b), and let $C$ be the intersection of $S_x$ with the conjugate by $u$ of the maximal compact subgroup at $\tau$.
Right translation by an element of a compact subgroup preserves the left Haar measure of $S_x$ (the modular function is $1$ on compact subgroups: both measures agree on the compact set $AC$), so the integral
equals the integral of the mean of the term over right translates by $C$. On the slice at $x$ the stabiliser acts by the Weil representation of the smaller pair $(Z,Y)$, with the character $\nu$ when the
character of the large pair is $\nu\upsilon^{\abs b}$; so, for each fixed finite part, the mean is a bounded functional on the Fock space at $\tau$ invariant under the compact stabiliser of $ux$, and it is zero by (b).
Data with fixed finite parts determine the functional, so the coefficient vanishes.
\end{proof}

\begin{proof}[Proof of \cref{prop:equivariant-lift}]
(a) Let $M$ be the space of second members $\Psi$ of same-section pairs $(\Phi,\Psi)$ for $\chi_{\rm loc}$ and $\sigma$. By \cref{lem:translation-laws}(e) there is a linear $T$ on $M$ with
$T(\Psi)=\theta_{W,V}(v,\Phi)$ for every same-section pair; put $\mathcal D\Psi=T(\Psi)-c\,\theta_{V',W}(v',\Psi)$. Its values are automorphic, being theta integrals. The space $M$ is stable under translation by
$\GL_n(E_S)$ (\cref{prop:matched}(b)), and by \cref{lem:translation-laws}(b), (c) translation of the pair by $g_S$ multiplies both theta integrals, read at $xg$, by $(\upsilon\abs\cdot^{1/2})(\det g_S)^{-\abs b}$;
so $\mathcal D$ turns translation at $S$ into right translation, for the character $\upsilon^{-\abs b}\abs\cdot^{-\abs b/2}$ of the determinant. Invariance under the integral points off $S$ is
\cref{lem:translation-laws}(d). If $\Psi$ is locally constant with a matched $\Phi$ for the semilocal character, the pair is matched for $\chi_{\rm loc}$ too, since $\abs{\det k}=1$ for $k\in\GL_n(O)$, so it is
a same-section pair by \cref{prop:matched}(b); hence $\Psi\in M$ and $\mathcal D\Psi=\theta_{W,V}(v,\Phi)-c\,\theta_{V',W}(v',\Psi)$.

(b) is \cref{lem:exchange-averaging}.

(c) \emph{Reduction to unimodular indices.} Let $P=M\cap\ker\mathcal D$. It is stable under translation at $S$: by equivariance, the image of a translate of a killed datum is a multiple of a translate of $0$. Let the
integral frame $A$ be the frame of $D$ read at $S$, so that $\Psi_0$ is the standard datum of its dual block, and let $M'$ be the span of the shears of $\Psi_0$. For a point $x$ and an index $T$, the Fourier
coefficient of $\mathcal D\Psi$ along the centre of the unipotent radical of $D$ at $x$ is a linear functional $\Lambda_{T,x}$ of $\Psi\in M$, and the shear of the datum by $z$ along the frame at $x$ multiplies it by
$\psi_S(\tr T_Sz)$, where $T_S$ is the component at $S$ of $\delta^{-1}T$ and $\delta$ the inverse different idele: the shear is the action of a central element of the radical supported on $S\cup\bar S$. Take
the points $x=(1,g)$ with $g$ trivial at $S$. If $\Lambda_{T,x}(\Psi_0)=0$ whenever $T_S\in\GL_b(O)$, then every $f\in M'$ killed by all these functionals has all central Fourier coefficients of $\mathcal Df$ equal to $0$
at the points $(1,g)$ (hermitian matrices are periods of the centre, so only skew-hermitian indices occur), hence $\mathcal Df(1,g)=0$, and by weak approximation and the equivariance at $S$, $\mathcal Df=0$. Hence
$f\in P$, and \cref{lem:gauss-shears}(c) shows that $P$ contains every locally constant datum with a matched function.

\emph{Unimodular indices are test pairs.} It remains to show $\Lambda_{T,(1,g)}(\Psi_0)=0$ when $\tau=\delta^{-1}T$ is unimodular at $S$. The index is skew-hermitian and invertible; write $T=\jmath\beta$. The extra line of
$D_1$ gives shears: the partial means of $f$ along one more isotropic vector are invariant under the local shears $y\mapsto y+uwly$, because such a shear is the action of a unipotent point supported on $S\cup\bar S$
that fixes the frame of $D$ and the vector of the line, and the standard datum $\Psi_0$ is fixed by the corresponding shears of the datum. By this invariance it suffices to show the vanishing at the
points $x=n(l,z)m(q_0,g)$ of the parabolic subgroup of $D$ at which the Gram matrix of $q_0$ for $\tau$ is unimodular at every finite place: such a matrix is obtained by gluing a hermitian matrix integral
at $S\cup\bar S$ with one integral at the other places, and the glued matrix has integral finite part. A unimodular hermitian matrix over $\hat\OO_E$ has an integral orthonormal basis $k$, so with
$q_0=\alpha_0q$ the columns of $qk$ are orthonormal for $\beta$ at the finite places. If $\beta$ is not represented by the signs of $V'$ at some real place, $(\jmath\beta,q)$
is a test pair of the second kind. Otherwise $\beta$ and the form of $V'$ are equivalent at every place, hence over $E$ by Landherr's theorem, $\beta=c^*J'c$ with $c$ rational; moving the rational Levi point
$m(c,1)$ from the index to the point and past the radical turns $(\beta,q)$ into $(J',\alpha_0cq)$, and the columns of $V'^{-1}_xcqk$ are those of a unitary point, so this is a test pair of the first kind. In both
cases the coefficient vanishes by hypothesis.

(d) is \cref{lem:no-invariant}(c).
\end{proof}

\subsection{The large triple and the removal of planes}\label{ss:large-triple}
The \emph{exchange identity for standard data} $\mathrm{RC}(W,V,V';x,y;\ell)$ asserts that $x$ and $y$ are Schwartz and that there is $C$ such that every tame $\nu$ of weight $\mu$ has a number $c$ with
\[
  C\abs c^2=L_*\bigl(\operatorname{rk}V-\lfloor\operatorname{rk}W/2\rfloor\bigr)\,\ell(\nu),\qquad\theta_{W,V}(x,\mathrm{row}_z)=c\,\theta_{W,V'}(y,\mathrm{std}_z)
\]
for all integral $z$, where $\mathrm{row}_z$ is the row datum of $z$.
\lean{New.Exchange.thetaOnRealData, New.Exchange.RepresentedBy.of_conjTranspose_mul_mul, New.Exchange.SlicesVanishOutside, New.Exchange.coordMatrix_mul_fromBlocks_eq_fromCols, New.Exchange.hasIntegrableTerms_localDatum_of_eq_stdDatum, New.Exchange.thetaTerm_localDatum_of_eq_stdDatum, New.Exchange.centreCoeff_thetaIntegral_localDatum_eq_zero, New.Exchange.thetaTerm_eq_and_centreCoeff_eq_zero, New.Exchange.thetaOnRealData_boxProd_eq_mul, New.Exchange.thetaLarge_eq_apply_one_of_even_rank, New.Exchange.equalRankThetaRatio, New.Exchange.RowColExchangeIdentity, New.Exchange.mem_map_sum_iff_fixes_cols, New.Exchange.map_snd_adeleMatrix_inv_mul, New.Exchange.exists_blockSumOne_mul_mem_stdLevel, New.Exchange.namedVector_det_fromCols_eq_boxProd, New.Exchange.namedVector_det_star_eq_vacElem, New.Exchange.det_mem_idelesUnitOff_of_mul_mem, New.Exchange.stdColDatum_transpose_eq_stdDatum, New.Exchange.gram_sum_fromRows_one_zero, New.Exchange.thetaTerm_stdRowDatum_mul_of_mem_stdLevel, New.Exchange.thetaTerm_stdRowDatum_eq, New.Exchange.thetaTerm_stdColDatum_eq, New.Exchange.infiniteDet, New.Exchange.infiniteDet_apply, New.Exchange.det_eq_realIdele_mul_finIdeleIncl, New.Exchange.IsPeriodIdentity, New.Exchange.thetaOnRealData_smul, New.Exchange.thetaOnRealData_mul_real, New.Exchange.adeleMatrix_inv_sum_mul_mul_fromRows, New.Exchange.exists_integral_thetaTerm_eq_of_periods, New.Exchange.hasIntegrableTerms_and_centreCoeff_thetaLarge_eq_zero, New.Exchange.hasIntegrableTerms_and_centreCoeff_thetaSmall_eq_zero, New.Exchange.exists_centreCoeff_eq_mul_of_isPeriodIdentity, New.Exchange.exists_thetaLarge_eq_smul_of_isPeriodIdentity, New.Exchange.rowColExchangeIdentity_of_periods}

The row datum and the standard datum of an integral $z$ are matched (\cref{lem:gauss-shears}(a) and the definitions): $\mathrm{row}_z$ vanishes off the rows of inverses of matrices in $\GL_n(O)$, $\mathrm{std}_z$
off the corresponding columns, and their values differ by $\chi(\det k)$; both are Schwartz--Bruhat for tame $\chi$. Hence an identity on standard data is the case of \cref{thm:exchange} that the equivariant
lifts of \cref{prop:equivariant-lift} extend to all matched data.

\begin{proposition}[The large triple]\label{prop:large-triple}
Let $D$ split $X$ as $W_1$ plus a hyperbolic space and $D_1$ split $W_1$, of even rank, as $W$ plus a hyperbolic plane, both adapted, and let $V=V'\oplus W_1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Unfolded along $D$, the theta kernel of $(X,V)$ on a standard datum is a sum of integrable terms, each an explicit factor times the theta functional of $(W_1,V)$; on a product of real data this
functional is that of $(W_1,V')$ times the theta kernel of $(W_1,W_1)$.
\item (Equal ranks.) The theta integral of $(W_1,W_1)$ on $\chi^{-1}\circ\det$ is constant on $\U(W_1)$.
\item If for every tame $\nu$ an identity of periods over $[\U(W_1)]$ holds between the real slices of $v$ and $v'$, with a weight $\rho\ge0$ nonzero near $1$ and a period $I_0(\nu)$, and either the
real slices of $v$ vanish at points whose Gram matrix is not represented by the signs of $V'$ or $t'=-1$ and the signs of $W_1$ contain a $1$ with at most half equal to $-1$, then
$\mathrm{RC}(X,V,V';v,v';\ell)$ holds with $\ell(\nu)=\abs{I_0(\nu)}^2/L_*(\operatorname{rk}W_1/2)$.
\item (Real vectors.) For Schwartz vectors $v$ for $(W_1,V')$ and $v_1$ for $(W_1,W_1)$ there are $\Phi$ for $(X,V'\oplus W_1)$ and $\Lambda$ for $(X,V')$ whose slice at $0$ for the exchanged splitting is $v$, with
$\mathrm{RC}(X,V'\oplus W_1,V';\Phi,\Lambda;\ell)$ and $\ell(\nu)$ the equal rank ratio of $v_1$ (below).
\end{enumerate}
\end{proposition}
\lean{New.Exchange.exists_isSchwartzVector_realSlice_eq, New.Exchange.exists_isSchwartzVector_realSlice_zero_eq, New.Exchange.exists_contDiff_witt, New.Exchange.isSchwartzVector_realBoxProd, New.Exchange.exists_contDiff_eventuallyEq_inv, New.Exchange.exists_mul_mul_eq_and_gram_eq, New.Exchange.IsWittBump, New.Exchange.exists_contDiff_witt_and_bump, New.Exchange.mul_gram_inv_mul_of_isUnit_det, New.Exchange.exists_sum_one_eq_mul_mul_sum, New.Exchange.placeMatrices, New.Exchange.realSlice_eq_slice_placeMatrices_symm, New.Exchange.frameProjection, New.Exchange.unitaryMovedFrame, New.Exchange.exchangeSection, New.Exchange.exists_isSchwartzVector_realSlice_bump, New.Exchange.exists_isSchwartzVector_exchangeSection, New.Exchange.exchangeSection_frameProjection_mul, New.Exchange.exists_unitary_pair_of_frame, New.Exchange.prod_conj_pow_eq_norm_div, New.Exchange.realPairWeil_exchangeSection, New.Exchange.atRealPlace_inv_sum_mul_fromRows, New.Exchange.gram_signMatrix_fromRows_one_zero, New.Exchange.IsWittBump.exists_mul_fromRows_mul_eq_of_ne_zero, New.Exchange.IsWittBump.eventually_bump_frameProjection_ne_zero, New.Exchange.IsWittBump.isPeriodIdentity, New.Exchange.exists_rowColExchangeIdentity_sum}

The proof occupies the rest of this subsection up to the definition of the cone integral. Throughout, the frame of $D$ is $(k\mid i\mid l)$ with dual isotropic blocks $k$, $l$ of size $\abs b$ and the
embedding $i$ of $W_1$; the parabolic subgroup of $D$ consists of the points $n(c,z)m(q,g)$ of its unipotent radical times its Levi subgroup $\GL_b\times\U(W_1)$; at the places of $S$ the frame read in the
local coordinates is an integral frame $(K\ I\ L)$ (\cref{lem:gauss-shears}). For an adelic matrix $x$ of size $\abs b\times\operatorname{rk}V$, the \emph{real slice} of a real datum $v$ for $(X,V)$ at $x$ is the real
datum for $(W_1,V)$ obtained in the mixed model of $D$ by fixing the value $x$ on the frame $k$. The \emph{theta functional on real data} $\vartheta_{F,p,x}(\varphi)$ of the pair $(W_1,V)$ is the theta
distribution at the datum with real part $\varphi$ and finite part a vector $F$, moved by the Weil representation at a point $p$ of $\U(W_1)\times\U(V)$ and by the Heisenberg translation by $x$.

\begin{lemma}[Unfolded terms]\label{lem:unfolded-terms}
Let $\Phi(y)=\varepsilon\,1_O(y)\chi^{-1}(\det(y(K\ I)N))$ at $S$, for a number $\varepsilon$ and a fixed matrix $N$, be Schwartz--Bruhat, and let $v$ be a real Schwartz vector. Put $\beta'=\beta\upsilon^{\abs b}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The terms of the theta kernel of $v\otimes\Phi$, with characters $\beta'$, $\gamma$, at $n(c,z)m(q,g)$ are integrable over $[\U(V)]$.
\item Let $x$ be a rational $\abs b\times\operatorname{rk}V$ matrix with standard coordinates $x'$, and write $x'q=\alpha_0Y$. At $(n(c,z)m(q,g),k)$ the term of $x$ is the product of
$\psi(\tfrac12\tr(zx^*Jx))\,\chi_V(\det q)^{-1}\abs{\det q}^{\operatorname{rk}V/2}$, with $\chi_V$ the space character of $\gamma$ in rank $\operatorname{rk}V$; of a nonzero constant $\kappa_{\rm vac}$ if the finite part
$y$ of $k^{-1}Y$ is integral, and $0$ otherwise; and of the theta functional of $(W_1,V)$, for the finite slice of $\Phi$ at $y$, the Heisenberg translation by $x'c^*J_s$ and the point $(g,k)$, at the real slice of
$v$ at $k^{-1}Y$.
\item If the signs $t'$ represent at the real places the Gram matrix of every $x$ at which the real slice of $v$ is nonzero, but do not represent $T$, then the Fourier coefficient at $\jmath T$ of the theta
integral of $v\otimes\Phi$ vanishes at every point $n(c,z)m(q,g)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The criterion for integrable terms asks that, where $\Phi(y)\ne0$, $y$ times the frame $(k\mid i)$ moved by the inverse of the point be right invertible at $S$. There $\det(y(K\ I)N)$ is a unit, and the moved
frame is the frame times a block triangular matrix with diagonal blocks the Levi components, so the right inverse is that triangular matrix times $NM^{-1}$, with $M$ the unit matrix $y(K\ I)N$. (b) The point of the parabolic subgroup is
$(n(c,z),1)\cdot(m(q,g),k)$ and acts in two steps. The radical gives the character $\psi(\tfrac12\tr(zx^*Jx))$ and the Heisenberg operator at $x'c^*J_s$; the Levi element gives the space character, the
modulus $\abs{\det q}^{\operatorname{rk}V/2}$ and the evaluation at $k^{-1}x'q$; and the value of $v\otimes\Phi$ there splits into the real slice of $v$ and the finite slice of $\Phi$. The finite slice of the vacuum
at the other places is $\kappa_{\rm vac}$ times the vacuum if the finite part is integral and $0$ otherwise. (c) The coefficient is the sum of the terms of the rational $x$ with Gram matrix $T$. Write
$q=\alpha_0q'$ and $Y=x'q'$; the Gram matrix of $k^{-1}Y$ is congruent to $T$ by $q'$, so, as being represented is preserved by congruence, it is not represented by $t'$, and the real slice there vanishes; each term is
a multiple of the theta functional at that slice, hence $0$.
\end{proof}

\begin{lemma}[Product formula]\label{lem:product-formula}
For the pair $(W_1,V'\oplus W_1)$, the datum built from a vector $f$ for $(W_1,V')$ and a vector $F$ for $(W_1,W_1)$, the translation $(c;0)$ and the point $(g,u\oplus l)$, the theta functional with characters
$\alpha$, $\alpha\beta$ at a product $\varphi\otimes w$ of real data is the theta functional of $(W_1,V')$ with characters $\alpha$, $\beta$ at $f$, $c$, $(g,u)$, $\varphi$, times the theta kernel of $(W_1,W_1)$ with
characters $\alpha$, $\alpha$ at $(g,l)$ for the datum $w\otimes F$.
\end{lemma}

\begin{proof}
The datum is a product along the decomposition $V'\oplus W_1$ of the target, and the Weil representation, the Heisenberg operator and the theta distribution act factor by factor; on the second factor the
translation is by $0$, and the characters of the two factors multiply to those of the sum.
\end{proof}

\begin{proof}[Proof of \cref{prop:large-triple}(a)]
By \cref{lem:unfolded-terms}(a), (b), applied to the row datum of the dual block, the terms are integrable and have the stated form, since by \cref{lem:gauss-shears}(a) this datum is
$\varepsilon$ times a function of the form there with $N=1$, $\abs\varepsilon=1$; the vanishing of the Fourier coefficients is \cref{lem:unfolded-terms}(c). The product formula is \cref{lem:product-formula}.
\end{proof}

\begin{proof}[Proof of \cref{prop:large-triple}(b)]
Let $F$ be the theta integral of $(W_1,W_1)$ at $v$ and the datum $\chi^{-1}\circ\det$ on $\GL_n(O)$ at $S$. It is the image of the standard datum under the equivariant lift of
\cref{prop:equivariant-lift}(a) for the triple $(W_1,W_1,0)$ with $c=0$: here $b$ is empty, the standard datum lives on matrices with no column, and the row datum of the empty matrix is $\chi^{-1}\circ\det$.
Translation at $S$ fixes every function of matrices with no column and the character of the lift is trivial, as $\abs b=0$; so $F$ is right invariant under all points supported on $S\cup\bar S$. By
\cref{lem:translation-laws}(d) it is right invariant under the integral points trivial at $S$, and it is automorphic. Its constant term along $D_1$ at a Levi point $(u,x)$ is, by \cref{thm:B-tower}(d) for the
pair $(W_1,W_1)$ over $(W,W)$, a constant times the theta integral of $(W,W)$ at the cone integral, at $x$; since the two smaller spaces have equal rank, this holds at every Levi point, so the constant term is a
function of $x$ alone. If $F$ is invariant under the unipotent radical of $D_1$, it equals its constant term, and its values on the Levi subgroup do not depend on the $\GL_1$ component. The weak form of strong
approximation (\cref{ss:B-siegel-weil}) then shows that $F$ is constant.
\end{proof}

For a tame $\nu$, real data $v$ of $(X,V'\oplus W_1)$ and $v'$ of $(X,V')$, a function $\rho$ of the real points of $\U(X)$ and a number $I_0$, the \emph{identity of periods} asserts: for each real point $h$
there is a point $p$ of $\U(V')\times\U(W_1)$ at the infinite places such that for all invertible $B$, characters $\beta$, vectors $f$, matrices $x$ and points $g$, $y$,
\begin{multline*}
  \int_{[\U(W_1)]}\vartheta_{f\boxtimes\chi^{-1}\circ\det,\,(g,y\oplus u),\,(x,0)}\bigl(\omega(ph)\,v_{(ph)^{-1}(B,0)}\bigr)\,du\\
  =\frac{\rho(h)I_0}{\nu(\zeta/\bar\zeta)\abs\zeta^{\operatorname{rk}W_1/2}}\,\vartheta_{f,(g,y),x}(v'_B),
\end{multline*}
where $v_{x}$ is the real slice of $v$ at $x$, $\omega$ the real Weil representation with the power $\lfloor\operatorname{rk}W_1/2\rfloor-\mu$ of the determinant, $\zeta$ the idele equal to $\det B$ at the
infinite places and to $1$ at the finite places, the characters on the left are $\gamma$, $\gamma\beta$ and on the right $\gamma$, $\beta$, with $\gamma=\nu^{-1}\upsilon^{\lfloor\operatorname{rk}W_1/2\rfloor}$. A
pair $(T,q)$ is a \emph{test pair} for $V'$ if either $T$ is the form of $V'$ and $q=\alpha_0V'_xY$ where the finite part of $Y$ times some $k\in\GL_b(\hat\OO_E)$ is unitary, so that the columns of $V'_xY$ span a lattice
self-dual for $T$; or $T$ is invertible and not of the form $a^*\mathrm{diag}(t')a$ at some infinite place.

\begin{lemma}[Periods give the identity]\label{lem:periods-identity}
Let $\operatorname{rk}W_1$ be even, $\rho\ge0$ nonzero near $1$, and assume the condition on the signs or the slices in \cref{prop:large-triple}(c). There is $K>0$ such that for every tame $\nu$ for which the
identity of periods holds with $\rho$ and $I_0$ there is $C$ with $\abs C=K\abs{I_0}$ and:
\begin{enumerate}[label=\textup{(\alph*)}]
\item at $n(c,z)m(q,g)$ the Fourier coefficient at $\jmath T$ of $\theta_{X,V'\oplus W_1}(v,\mathrm{row})$ is $C$ times that of $\theta_{X,V'}(v',\mathrm{std})$, for the row and standard data of the dual block
$L'$ of the frame, whenever $(T,q)$ is a test pair for $V'$;
\item for every integral $z$ at $S$, $\theta_{X,V'\oplus W_1}(v,\mathrm{row}_z)=C\,\theta_{X,V'}(v',\mathrm{std}_z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{Test pairs of the second kind.} On the small side every rational $x$ has Gram matrix represented by $t'$, so the coefficient at a $T$ not represented is an empty sum. On the large side it vanishes by
\cref{lem:unfolded-terms}(c) under the condition on the slices; under the other condition, $t'=-1$, the complement has a positive sign and the weights are below the number of its positive signs, so
\cref{lem:no-invariant}(c) applies. \emph{Test pairs of the first kind.} Then each coefficient is the integral of one term of the unfolded kernel: on the large side the rational frames with Gram matrix $J'$ form
one orbit under the rational points of $V'\oplus W_1$ (Witt's theorem), that of $(1;0)$, whose stabiliser is the group of rational points of $W_1$ (the rational points of the sum fixing the first block
of columns); on the small side they form the orbit of $1$, with trivial stabiliser. The integral over $W_1(E)\backslash\U(V'\oplus W_1)(\Ad)$ of the term of $(1;0)$ is unfolded in stages through $\U(V')\times\U(W_1)$, with the weight $\rho$ cut
off at the finite places; the constant $R\ne0$ of this unfolding depends only on the spaces. For a point $(g_\infty,u)$, the term of $(1;0)$ integrated over the translates by $\U(V')\times[\U(W_1)]$ is computed
as follows. It vanishes unless a block diagonal translate of $u$ lies in the stabiliser of the standard lattice, because the finite part of $k^{-1}(Y,0)$ must be integral and Witt's theorem over $\hat\OO_E$ moves
the first columns to those of $1$. Otherwise translate by the block diagonal point $(\delta_1,\delta_2)$ at infinity and $(u_1,u_2)$ at the finite places and compare at each $y\in\U(V')$. The finite part $x$ of
$B=y^{-1}Y$ is integral with $\det x$ a unit, the finite slices are multiples of $f\boxtimes(\chi^{-1}\circ\det)$ and of the vacuum (\cref{lem:unfolded-terms}(b)), the real point acts through the real slice, and
the integral over $[\U(W_1)]$ is the left side of the identity of periods. Comparing the scalars, $\det B=\det Y/\det y$ splits into an archimedean and a finite factor, $\det y$ is unitary and $\det x$ a unit, so
both have absolute value $1$; on a unit $\zeta$ of $\hat\OO_E$, $\chi^{-1}(\bar\zeta)=\chi^{-1}(\zeta)\nu(\zeta/\bar\zeta)$, and the two functionals of $(W_1,V')$ differ by $\nu(\det y)^2$. The result is
$\rho(g_\infty)\kappa_0\varepsilon\nu(d_0/\bar d_0)I_0$ times the integral over $\U(V')$ of the term at $1$ of the small kernel, with $d_0$, $\kappa_0$ depending only on the spaces and $D$. Integrating over
$g_\infty$ against the unfolding gives (a) with $C=R\kappa_0\varepsilon\nu(d_0/\bar d_0)I_0$, whose modulus is $K\abs{I_0}$ with $K=\abs{R\kappa_0}>0$.

(b) Let $\mathcal D$ be the equivariant lift of \cref{prop:equivariant-lift}(a) for the triple $(X,V'\oplus W_1,V')$, $v$, $v'$ and the constant $C$, so that $\mathcal D\Psi$ is the difference of the two sides on
matched data. Its value $f$ at the standard datum of the dual block has, by (a), vanishing Fourier coefficients at all test pairs: $f$ vanishes at self-dual lattices along $D$. By
\cref{prop:equivariant-lift}(c), with the extra line of $D_1$, $\mathcal D$ vanishes on all locally constant data with matched functions, among them $\mathrm{std}_z$ with its partner $\mathrm{row}_z$.
\end{proof}

\begin{proof}[Proof of \cref{prop:large-triple}(c)]
By \cref{lem:periods-identity}(b), for each $\nu$ the identity on standard data holds with $c=C$, $\abs c=K\abs{I_0(\nu)}$. The rank of $V=V'\oplus W_1$ minus half that of $X$ is
$\abs b+\operatorname{rk}W_1-(2\abs b+\operatorname{rk}W_1)/2=\operatorname{rk}W_1/2$, so
\[
  K^{-2}\abs c^2=\abs{I_0(\nu)}^2=L_*(\operatorname{rk}W_1/2)\,\ell(\nu),
\]
which is $\mathrm{RC}(X,V,V';v,v';\ell)$ with the constant $K^{-2}$. Both vectors are Schwartz by hypothesis.
\end{proof}

The real vectors of (d) are built with a smooth form of Witt's theorem. For a hermitian $J$ and a frame $x_0$ with invertible Gram matrix, \emph{smooth Witt data} near $x_0$ consist of a smooth function $\gamma$ on
square matrices inverting the Gram matrix of $x_0$, unitary elements $k(y)$ of $\U(J)$ depending smoothly on frames $y$, and a smooth, compactly supported, nonnegative function $\sigma$ on families of frames
with $\sigma=1$ at the constant family $x_0$, such that wherever $\sigma$ does not vanish each frame $y$ of the family has invertible Gram matrix inverted by $\gamma$ and lies in the span of $k(y)x_0$.

\begin{lemma}[Smooth Witt theorem]\label{lem:smooth-witt}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $J$ hermitian and a frame $x$ with invertible Gram matrix there are elements $k(y)\in\U(J)$, indexed by all frames $y$ and smooth in $y$, such that for $y$ near $x$ the columns of $y$ are linear
combinations of those of $k(y)x$. Smooth Witt data exist near every such frame.
\item The orthogonal projection $x(x^*Jx)^{-1}x^*Jx_0$ of $x_0$ to the span of $x$ does not change when $x$ is multiplied on the right by an invertible matrix.
\item If $g$, $k$ are unitary for the signs $t'\oplus s$ and $u$ for $t'$, and $kx_0u=g^{-1}x_0$ for $x_0=\binom10$, then $gk\,\mathrm{diag}(u,1)=\mathrm{diag}(1,q)$ with $q$ unitary for $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $L(a)$ be the projection of a matrix $a$ to the Lie algebra of $\U(J)$ along the matrices that keep the span of $x$; then $a-L(a)$ keeps the span of $x$. The map $T(a)=\exp(L(a))(a-L(a))$ is smooth with
derivative at $1$ equal to $(\mathrm{id}-L')+L'=\mathrm{id}$, so it has a smooth local inverse $A$ near $1$. For $y$ near $x$ choose smoothly a matrix $z(y)$ near $1$ with $z(y)x=y$ (for instance from a
right inverse of $x$), and put $k(y)=\exp(L(A(z(y))))$; then $z(y)=k(y)(A(z(y))-L(A(z(y))))$ and the second factor keeps the span of $x$, so $y=z(y)x$ lies in the span of $k(y)x$. Extend $k$ smoothly to all
frames with a cut-off. For the Witt data, matrix inversion agrees near the invertible Gram matrix of $x_0$ with a smooth function (the adjugate divided by a smooth function equal to the determinant nearby),
and $\sigma$ is a bump function supported where the frames are close to $x_0$. (b) Replacing $x$ by $xC$ replaces the projection by $xC(C^*x^*JxC)^{-1}C^*x^*Jx_0$, which is the same. (c) The point $gk\,\mathrm{diag}(u,1)$
is unitary and fixes $x_0$, so it preserves the span of $x_0$ and its orthogonal complement, and acts as $1$ on the first.
\end{proof}

\begin{lemma}[Prescribed slices]\label{lem:prescribed-slices}
Let $D$ be adapted, and let $D^{\rm sym}$ be the splitting with the two isotropic frames exchanged.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Taking the slice at $0$ is onto on Schwartz vectors: every Schwartz $v$ for $(W_1,V')$ is the slice at $0$ of a Schwartz vector for $(X,V')$.
\item If $\tau\ge0$ is smooth, compactly supported and nonzero somewhere, and $v$ is Schwartz, there are $\kappa\in\C$ and a Schwartz $\Lambda$ for $(X,V')$ whose slice at each $x$ is $\tau(x)\kappa$ times the
real Weil translate $\omega(1)v$, and whose slice at $0$ for $D^{\rm sym}$ is $v$. The same holds with $\tau(x)$ replaced by $\sigma(x,0)\abs{\prod_w\det(x_w)^{N_w}}^2$ for exponents $N$.
\item Let $\sigma$ be smooth of compact support, $z$ and $k$ smooth maps on frames and $v$, $v_1$ Schwartz. Then some Schwartz $\Phi$ for $(X,V'\oplus W_1)$ has at every $x$ the slice
\[
  \Bigl(\sigma(y)\sigma(x')\kappa\prod_w\overline{\det(x'_w)_1}^{\,2\mu(w)}\Bigr)\,\omega(1,k\circ y)(v\boxtimes v_1),
\]
with $y=z\circ x$ and $x'_w=k(y_w)^{-1}x_w$,
where $(x'_w)_1$ is the upper square block, $\omega$ the real Weil representation twisted by the power $\operatorname{rk}W_1/2-\mu$ of the determinant, and $\boxtimes$ the external product, which preserves Schwartz
vectors.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) Choose $\kappa$ so that $\tau\kappa$ and the Gaussian slices of the vacuum have the same integral. The slice at $0$ for $D^{\rm sym}$ is the integral of all slices for $D$ (Fourier transform along the isotropic
frame), so the section $\tau\kappa\,\omega(1)v$ gives $v$. To compare, tensor both vectors with zero terms: both sides are integrals of slices for the Lebesgue measure, which is a multiple of the Haar measure moved
by the change of frame; in real and finite coordinates both integrands are a function of the real variable times the same function of the finite one, Fubini splits off the real integrals, and these agree by the
choice of $\kappa$. The vector with prescribed smooth compactly supported slices times a Schwartz vector exists and is Schwartz, the slices being Schwartz in the frame variable. With the second weight the
same argument applies, since $x$ is recovered from the frame $(x,0)$ in the support of $\sigma$. (a) is (b) for $D^{\rm sym}$ with the standard bump function, the splitting opposite to $D^{\rm sym}$ being $D$.
(c) The scalar of the section times the determinant factor of the Weil representation is $\sigma\cdot\sigma$ times a polynomial in the entries of $x$, of $k(z(x))$ and of their conjugates; on the support,
$x=k(y)w(x)$ with $w(x)$ in the support of $\sigma$, and the entries of the unitary matrix are entries of $k(z(x))$ or $0$. Hence the section is smooth with compact support in $x$, with values Schwartz vectors, and a
vector with these slices exists. The external product is an iterated integral of translates of the vacuum against $v_1$ and then $v$, and padding a vector with zeros does not increase its norms, so it preserves
Schwartz vectors.
\end{proof}

\begin{lemma}[The identity of periods for Witt data]\label{lem:witt-periods}
Let $(\gamma,k,\sigma)$ be smooth Witt data near $x_0=\binom10$ for the signs $t'\oplus s$, let $\operatorname{rk}W_1=2j$, let the slice of $\Phi$ at $x$ be the section of \cref{lem:prescribed-slices}(c) with
$y$ the family of projections of $x_0$ to the spans of the $x_w$ formed with $\gamma$, and let the slice of $\Lambda$ at $x$ be $\sigma(x,0)\abs{\prod_w\det(x_w)^{j+\mu(w)}}^2\kappa$ times $v$. Then the identity of
periods holds for $\Phi$, $\Lambda$ with the weight $\rho(h)$, the value of $\sigma$ at the projections of $x_0$ to the spans of the $(h_w)^{-1}x_0$, and the period $I_0$, the value at $1$ of the theta integral
of $(W_1,W_1)$ at $v_1$ and $\chi^{-1}\circ\det$.
\end{lemma}

\begin{proof}
Fix $h$ and let $y$ be these projections. If $\sigma(y)=0$ both sides vanish, since $\rho(h)=0$ and the section vanishes. Otherwise each frame $(h_w)^{-1}x_0$ lies in the span of $k(y_w)x_0$, so
$(h_w)^{-1}x_0=k(y_w)x_0c_w$ with $c_w$ carrying the form of signs $t'$ to the Gram matrix of $(h_w)^{-1}x_0$, which is that form; so $c_w$ is a unitary $u_w$, and by \cref{lem:smooth-witt}(c) $\mathrm{diag}(u,q^{-1})hk(y)=1$
for a unitary $q$. Take $p=\mathrm{diag}(u,q^{-1})$. The slice of $\Phi$ is read at $A=h^{-1}x_0u^{-1}B$, which spans the same space as $x_1=h^{-1}x_0$, so by \cref{lem:smooth-witt}(b) the projections
for $A$ may be replaced by those for $x_1$, which are $y$. The group elements cancel: $k(y)^{-1}A=x_0u\,u^{-1}B=(B;0)$, and $\omega(ph)$ carries the section to $\sigma(y)\sigma(B,0)\kappa\prod_w\overline{\det B_w}^{\,2\mu(w)}$
times $v\boxtimes v_1$. By \cref{lem:product-formula}, the theta functional of this product vector is the functional of $(W_1,V')$ at $v$ times the theta kernel of $(W_1,W_1)$ at $v_1$; the second factor integrates
over $[\U(W_1)]$ to the theta integral at $v_1$, which is the constant $I_0$ by \cref{prop:large-triple}(b) and does not depend on $g$. Finally
$\prod_w\overline{\zeta_w}^{\,2\mu(w)}=\abs{\prod_w\zeta_w^{j+\mu(w)}}^2/(\nu(\zeta/\bar\zeta)\abs\zeta^{j})$ for $\zeta=\det B$ at the infinite places, as $\nu$ has weight $\mu$; so the left side is
$\rho(h)I_0/(\nu(\zeta/\bar\zeta)\abs\zeta^j)$ times the functional at $\sigma(B,0)\abs{\prod\det B_w^{j+\mu(w)}}^2\kappa v$, which is the slice of $\Lambda$ at $B$.
\end{proof}

\begin{proof}[Proof of \cref{prop:large-triple}(d)]
Take smooth Witt data near $x_0$ (\cref{lem:smooth-witt}(a)), the vector $\Phi$ of \cref{lem:prescribed-slices}(c) with the projections of $x_0$ as $z$, and the vector $\Lambda$ of \cref{lem:prescribed-slices}(b)
with $\sigma(x,0)\abs{\prod\det(x_w)^{j+\mu(w)}}^2$, whose slice at $0$ for $D^{\rm sym}$ is $v$. By \cref{lem:witt-periods} the identity of periods holds for every tame $\nu$ with $\rho\ge0$, $\rho(1)=\sigma(x_0)=1$, so
$\rho$ is nonzero near $1$ by continuity, and $I_0(\nu)$ the theta integral of $v_1$ at $1$. Where the slice of $\Phi$ is nonzero the frame is $k(y)x_0c$ and $c$ represents its Gram matrix by the signs $t'$, so the
real slices of $\Phi$ vanish at the points whose Gram matrix is not represented by $t'$. Part (c) gives $\mathrm{RC}$ with $\ell(\nu)=\abs{I_0(\nu)}^2/L_*(\operatorname{rk}W_1/2)$, the equal rank ratio of $v_1$.
\end{proof}

For an adapted splitting $A$ of $W'=W\oplus H$ and $X$ of $V'=V\oplus H$, $H$ a hyperbolic plane, the \emph{cone integral} $\mathrm{cone}_z(v')$ of a Schwartz vector $v'$ for $(W',V')$ is the integral of the
cone integrand over the maximal compact subgroup of $\U(V')$ and the families of nonzero complex numbers at the infinite places, with exponent $z$.
\lean{New.Exchange.lineVector_ne_zero, New.Exchange.sum_norm_sq_lineVector_pos, New.Exchange.lineVector_isotropic, New.Exchange.maxCompactInf, New.Exchange.conePoint, New.Exchange.conePoint_apply, New.Exchange.continuous_conePoint, New.Exchange.maxCompact_fst_mem_maxCompactU, New.Exchange.sum_norm_sq_conePoint, New.Exchange.realSlice_eq_slice_conePoint, New.Exchange.hasCompactSupport_of_norm_sq_mem_Icc, New.Exchange.HasPosMellinTransform, New.Exchange.HasPosMellinTransform.mul_sqrt_pow, New.Exchange.hasPosMellinTransform_comp_conePoint, New.Exchange.exists_hasPosMellinTransform_mulVec_eq_smul, New.Exchange.exists_slice_eq_smul_realPairWeil, New.Exchange.exists_coneIntegrand_eq_smul, New.Exchange.thetaLarge_realPairWeil, New.Exchange.exists_thetaLarge_cone_eq_mul, New.Exchange.exists_thetaLarge_cone_eq}
\lean{New.Exchange.neg_mem_neg_Gamma_iff, New.Exchange.isForm_neg_iff_and_integral_neg, New.Exchange.mem_ratVectors_hom_move, New.Exchange.exists_circle_thetaIntegral_localDatum_eq_mul, New.Exchange.exists_thetaLarge_eq_mul_thetaLarge, New.Exchange.exists_thetaLarge_thetaSmall_eq_circle_mul, New.Exchange.exists_isBaseAdapted, New.Exchange.realSlice_zero_congr, New.Exchange.realSlice_zero_comp, New.Exchange.stdColDatum_mul_transpose_mem_schwartzBruhat, New.Exchange.homSlice_localDatum_stdColDatum, New.Exchange.theta_zeroTerm_stdColDatum_eq_zero, New.Exchange.integral_thetaSmall_lineRadical_eq_mul_thetaSmall, New.Exchange.RowColExchangeIdentity.congr_second_space, New.Exchange.RowColExchangeIdentity.of_planeConstantTerm_eq, New.Exchange.RowColExchangeIdentity.cone, New.Exchange.RowColExchangeIdentity.dualCone, New.Exchange.exists_rowColExchangeIdentity_removing_plane, New.Exchange.exists_rowColExchangeIdentity_removing_planes}
\lean{New.Exchange.ThetaLargeVanishes, New.Exchange.ThetaLargeVanishes.congr_spaces, New.Exchange.negCount_sumElim_hyperbolicSigns_unit, New.Exchange.ThetaLargeVanishes.of_add_plane, New.Exchange.ThetaLargeVanishes.of_add_planes}

\begin{proposition}[Removing planes]\label{prop:removing-planes}
Let $W$ have even rank.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every Schwartz vector $v$ for $(W,V)$ has a Schwartz $v'$ for $(W',V')$ and a positive analytic $B$ with $\theta_{W,V}(\mathrm{cone}_z(v'),\cdot)=B(z)\,\theta_{W,V}(v,\cdot)$ on standard data for all $z>0$.
\item Let $z=\operatorname{rk}V-\operatorname{rk}W/2$. If $z\ge0$, the identity $\mathrm{RC}(W',V',U;x,y;\ell)$ gives
\[
  \mathrm{RC}\bigl(W,V,U;\mathrm{cone}_{z+1}(x),y_0;\ell\bigr),
\]
with $y_0$ the zero term of $y$. If $z<0$, the same holds with the dual cone integral of exponent $-z$, on the other side of Poisson's formula. Consequently the identity descends along any number of planes of an
adapted splitting, if $V'$ has as many more negative signs than $V$ as planes.
\item Triples of spaces with the same signs have the same theta integrals up to one translation and numbers of modulus one.
\item (Vanishing descends.) If the theta integral of $(W\oplus H^j,V\oplus H^j)$ vanishes on all Schwartz vectors and standard data, so does that of $(W,V)$, provided $-k\le\operatorname{rk}V-\operatorname{rk}W/2$ with
$k\le\mu$.
\end{enumerate}
\end{proposition}

Write $x_B$ for the adelic vector spanning the isotropic line of $X$, with components $x_{B,w}$ at the infinite places; for $p=(\kappa,a)$ with $\kappa$ in the maximal compact subgroup of $\U(V')$ let
$\mathrm{cp}(p)=\kappa^{-1}x_Ba$ be the corresponding point of the isotropic cone, and $\abs a$ the module of the idele equal to $a$ at the infinite places and $1$ elsewhere.

\begin{lemma}[The image of the cone integral]\label{lem:cone-image}
Let $A$ and $X$ be adapted and $\operatorname{rk}W$ even.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Each $x_{B,w}$ is nonzero and isotropic, and $\kappa$ keeps lengths: the squared length of $\mathrm{cp}(\kappa,a)$ at $w$ is $\abs{a_w}^2$ times that of $x_{B,w}$.
\item There are a smooth compactly supported $\beta\ge0$ and a smooth family $k(x)$ of real points of $\U(V')$ such that $\rho(\kappa,a)=\beta(\mathrm{cp}(\kappa,a))$ has a positive Mellin transform (for every real
$z$ the integral of $\rho(\kappa,a)\abs a^z$ converges and is positive) and, for $x=\mathrm{cp}(\kappa,a)$ with $\beta(x)\ne0$, $\kappa k(x)$ multiplies $x_B$ by $a$ at each infinite place.
\item Every Schwartz $v$ for $(W,V)$ has a Schwartz $v'$ for $(W',V')$ such that at each $(\kappa,a)$ the cone integrand of $v'$ with exponent $z$ is $\rho(\kappa,a)\abs a^z$ times a translate of $v$ by a real point of
$\U(V)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The vector $x_B$ is part of an adapted frame, so its infinite components are nonzero and isotropic; $\kappa$ is unitary for the standard form at each infinite place. (b) Choose $k$ place by place: by Witt's
theorem, applied smoothly as in \cref{lem:smooth-witt}(a), there is a smooth family $k(x)$ carrying $x_B$ to $x$ for isotropic $x$ near the cone, and $\beta\ge0$ is a bump function nonzero at $x_B$ and supported where
$k$ carries $x_B$ to $x$ on isotropic $x$ and where the squared length at each place is within a factor $2$ of that of $x_B$. The point $x=\kappa^{-1}x_Ba$ is isotropic, so $k(x)x_B=x$, that is $\kappa k(x)x_B=x_Ba$.
By (a) the function $\rho$ vanishes unless $\frac12\le\abs{a_w}^2\le2$ at every place, so it has compact support; it is continuous, nonnegative and nonzero at $(1,1)$, so all its Mellin integrals converge and are
positive. (c) Write $v$ as the zero term along $\Hom(W,B)$ of a vector $v^B$, and let $v'$ be the vector with slices $\beta(x)\,k(x)v^B$ along $A$ (slices can be prescribed: the powers of the determinants in the real
Weil representation are absorbed into $\beta$). For $x=\mathrm{cp}(\kappa,a)$ the line term is the zero term along $\Hom(W,B)$ of the slice of $\kappa v'$ at $x_Ba$, which is $\beta(x)\kappa k(x)v^B$. The point
$\kappa k(x)$ multiplies $x_B$ by $a$, so under the zero term it acts through $\U(V)$, with a power of $\abs a$ and a phase that cancels the phase in the cone integrand.
\end{proof}

\begin{proof}[Proof of \cref{prop:removing-planes}(a)]
Let $v'$ be as in \cref{lem:cone-image}(c), and let $B(z)$ be the integral of $\rho(p)\abs a^z$ over $p$, which is positive for all $z$. A Mellin transform that converges for every real exponent is analytic, so $B$ is analytic. The theta integral
over $[\U(V)]$ takes the same value at $v$ and at its translates by real points of $\U(V)$, twisted by the power $\lfloor\operatorname{rk}W/2\rfloor-\mu$ of the determinant, because right translation in $h$ does not
change the integral. Exchanging the cone integral with the integral over $[\U(V)]$, which is allowed by the integrability of the cone kernel (\cref{thm:B-tower}(b)), gives
\begin{align*}
  \theta_{W,V}(\mathrm{cone}_z(v'),\mathrm{row}_y)(g)&=\int\rho(p)\abs a^z\,\theta_{W,V}(v,\mathrm{row}_y)(g)\,dp\\
  &=B(z)\,\theta_{W,V}(v,\mathrm{row}_y)(g)
\end{align*}
for $z>0$, every tame character, every integral $y$ and every $g$.
\end{proof}

\begin{lemma}[Change of point and sign]\label{lem:change-of-point}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Passing to the opposite signs, by the identity on matrices, preserves forms of a given type and integrals over the quotients, provided it matches the rational points of the two spaces.
\item Let the points of $W$ and $W_1$ differ by a rational matrix on the left and an adelic unitary $k$ on the right, and let $V$, $V_1$ have the same signs. For any characters, the theta integral of $(W,V)$
at $g$ of the datum with real part $v$, a function $\Phi$ at $S$ and the vacuum elsewhere is $u$ times that of $(W_1,V_1)$ at $kg$, with $\abs u=1$ independent of $v$, $\Phi$, $g$.
\item For triples $(W,V,V')$ and $(W_1,V_1,V'_1)$ with the same signs there is a point $\gamma$ of $\U(W)(\Ad)$ such that for every split tame character the two theta integrals of the second triple at $g$ are, up to
numbers of modulus one, those of the first at $\gamma g$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The unitary groups of the signs $s$ and $-s$ are the same subgroup with the same Haar measure, and forms and integrals depend on the signs only through this subgroup and the relation $s_i=s_j$, which is the
same for $-s$. (b) By Landherr's theorem there are a rational $c'$ and an adelic unitary $k'$ moving the point of $V_1$ to that of $V$. Left translation by $(k,k')$ carries the theta kernel of $(W,V)$ to that of
$(W_1,V_1)$ up to the value $\beta(\det k)/\alpha(\det k')$ of the characters: a space enters the theta functional only through its rational vectors, which correspond (the rational matrix $x$ goes to $c'xc^{-1}$),
and the datum and the Weil representation depend on the spaces only through their signs. Translation by $k'$ identifies the quotients by $V(E)$ and $V_1(E)=k'V(E)k'^{-1}$. (c) Landherr's theorem moves the point of
$W$ to that of $W_1$; then both integrals are cases of (b).
\end{proof}

\begin{lemma}[The side of the small space]\label{lem:small-side}
Let $A$ split one hyperbolic plane off $W'$ with complement $W$, adapted, let $y$ be a real Schwartz vector for $(W',U)$ and $z$ integral at $S$. The constant term along $A$ at the Levi point $(1,g)$ of the theta
integral of $(W',U)$ at $y$ and the standard datum of $z$ composed with the projection to $W$ is the constant $\kappa_{\rm vac}$ of $A$ times the theta integral of $(W,U)$ at the zero term $y_0$ of $y$ and
$\mathrm{std}_z$.
\end{lemma}

\begin{proof}
The constant term is a sum over the rational vectors $x$ of $U$ of their terms, and only the isotropic ones contribute, the term of an anisotropic vector being $0$ by definition. The term $x=0$ is the right
side: the slices of the datum are multiples, by $\kappa_{\rm vac}$, of data for $(W,U)$ with the standard datum of $z$, the projection to $W$ read at $S$ being the transpose of the inclusion read at $\bar S$. A
nonzero isotropic $x$ is the frame of a splitting of $U$, and the theta functional of $\Hom(W,U_0)$ vanishes on the zero term along the line of $x$ of the translated datum: the functional is invariant under the
translations along $h^{-1}x$, so it kills data supported on matrices that do not annihilate $h^{-1}x\ne0$, and the standard datum lives on matrices of full rank. Both sides are integrals over $[\U(U)]$, and the
integrands agree at each $h$.
\end{proof}

\begin{proof}[Proof of \cref{prop:removing-planes}(b)]
\emph{One plane, by a constant term.} Suppose that the exchange identity for standard data holds for $(W',V',U)$ at $x$ and $y$, with the function $\ell$ and the constant $D$, and that for every tame $\nu$ the constant term along $A$ of the theta integral of $(W',V')$ at $x$ and the
plane datum of $w$ is, at $(1,g)$, $\gamma\ne0$ times the theta integral of $(W,V)$ at the cone integral $x^\flat$ of $x$ (on a side $\beta$, with exponent $z'>0$) and $\mathrm{row}_w$, where
$\abs\gamma^2L_*(e)=C\,L_*(e+1)$ for $e=\operatorname{rk}V-\operatorname{rk}W/2$. Taking constant terms along $A$ in the identity for $(W',V',U)$ at the matrices $w\,\mathrm{pr}_W$, \cref{lem:small-side} gives
\[
  \gamma\,\theta_{W,V}(x^\flat,\mathrm{row}_w)(g)=c\,\kappa_{\rm vac}\,\theta_{W,U}(y_0,\mathrm{std}_w)(g),
\]
so the identity for $(W,V,U)$ holds at $x^\flat$, $y_0$ with the factor $c\kappa_{\rm vac}/\gamma$. Its size: as $\operatorname{rk}V'-\operatorname{rk}W'/2=e+1$,
\[
  \frac{DC}{\abs{\kappa_{\rm vac}}^2}\Bigl\lvert\frac{c\kappa_{\rm vac}}\gamma\Bigr\rvert^2=\frac{C\,D\abs c^2}{\abs\gamma^2}=\frac{C\,L_*(e+1)\ell(\nu)}{\abs\gamma^2}=L_*(e)\ell(\nu).
\]
The cone integral of a Schwartz vector is Schwartz (\cref{thm:B-tower}(b)), and so is the zero term.

\emph{The two signs of $e$.} If $e=z\ge0$, \cref{thm:B-tower}(d) gives the hypothesis with $x^\flat=\mathrm{cone}_{z+1}(x)$ and $\abs\gamma=C'L^\sharp(z+1)$, and $\abs\gamma^2L_*(z)=C'^2L_*(z+1)$ by
\cref{thm:B-tower}(a). If $e=-z-1<0$, it gives the hypothesis at $(1,g)$ with $x^\flat=\mathrm{cone}^*_{z+1}(x)$ and $\abs\gamma=C'L^\sharp(z+1)$, and again $\abs\gamma^2L_*(-z-1)=C'^2L_*(-z)$ by \cref{thm:B-tower}(a).

\emph{Removing one plane.} In general $V'$ need not split over $V$; but if $V'$ has one negative sign more than $V$ and the ranks match, there is a space $V_1$ with the signs of $V'$ and an adapted splitting over
$V$ (relabel the hyperbolic sum along a bijection of the index sets that matches the signs). By \cref{lem:change-of-point}(b) the identity for $V'$ gives the identity for $V_1$, with a factor of the same
modulus. Then the preceding paragraphs apply.

\emph{Several planes.} By strong induction on the number of planes: an adapted splitting of $W'$ along $d+2$ planes is the composite of one along $d+1$ planes down to $W\oplus H$ and the tautological one of the last
plane, the partner of $W\oplus H$ is $V\oplus H$, and zero terms compose along composite splittings (the zero term along the composite is the zero term along the second of the zero term along the first,
which holds for adelic data and so for their real parts).
\end{proof}

\begin{proof}[Proof of \cref{prop:removing-planes}(c), (d)]
(c) is \cref{lem:change-of-point}(c). (d) Descend one plane at a time; one plane raises each rank by two and each number of negative signs by one, so by (c) the intermediate spaces may be taken to split, and for the pair with $i$ planes
the number $\operatorname{rk}V-\operatorname{rk}W/2$ becomes $e+i\ge-k$. For one
plane, let $e=\operatorname{rk}V-\operatorname{rk}W/2\ge-k$ and let $v$, $y$, $g$ be given; put $I=\theta_{W,V}(v,\mathrm{row}_y)(g)$. By (a) there are $v'$ and a positive analytic $B$ with
$\theta_{W,V}(\mathrm{cone}_x(v'),\mathrm{row}_y)(g)=B(x)I$ for $x>0$. By \cref{thm:B-tower}(c) there is an analytic $\mathcal Z$ whose value at $e+1$ is the constant term of the theta integral of $(W',V')$ at $v'$
and the plane datum of $y$, that is the row datum of the integral matrix $y$ times the projection to $W$, and which for $x\ge1$ equals $\varepsilon P(x)L^S(x,\nu)B(x)I$ with $P(x)=\abs{\alpha_0}^x\prod_{w\in S}q_w^{x-1/2}>0$. By \cref{thm:B-tower}(e), $L^S$ continues to an analytic $\Lambda$ on
$x>-k$ without zeros at the integers $j>-k$. The function $R(x)=\varepsilon P(x)\Lambda(x)B(x)I$ is analytic on $x>-k$ and agrees with $\mathcal Z$ for $x\ge1$, so, the interval being connected, $\mathcal Z=R$ on
$x>-k$. At $e+1>-k$ the value $\mathcal Z(e+1)$ is a constant term of a function that vanishes by hypothesis, so $R(e+1)=0$; and $\varepsilon$, $P(e+1)$, $\Lambda(e+1)$, $B(e+1)$ are nonzero. Hence $I=0$.
\end{proof}

\subsection{The equal rank ratio and the proof}\label{ss:equal-rank-ratio}
The \emph{equal rank ratio} of a Schwartz vector $v$ for $(Y,Y)$, $Y$ of even rank, is $\abs{I(v)(1)}^2/L_*(\operatorname{rk}Y/2)$, where $I(v)$ is the theta integral of $(Y,Y)$ at $v$ and $\chi^{-1}\circ\det$.

The large triple and the removal of planes combine to an identity on standard data whose factor is an equal rank ratio.

\begin{lemma}[From the top of the tower]\label{lem:top-down}
Let $W_0=H\oplus W$ with $H$ a hyperbolic plane, let $W$ have even rank $\operatorname{rk}U+\operatorname{rk}V$, and let $U$ and $W$ together have $\operatorname{rk}U+(\text{number of negative signs of }V)$ negative signs.
For Schwartz vectors $z$ for $(W_0,W_0)$ and $y$ for $(W,U)$ there is a vector $v$ for $(W,V)$ with $\mathrm{RC}(W,V,U;v,y;\ell)$, where $\ell(\nu)$ is the equal rank ratio of $z$.
\end{lemma}

\begin{proof}
The tower is $W$, $W_0$, $X=H^{\operatorname{rk}U}\oplus W_0$. Let $A$ be the tautological splitting of $W_0$ over $W$. By \cref{lem:prescribed-slices}(a) there is a Schwartz $w$ for $(W_0,U)$ with zero term $y$ along $A$.
By \cref{prop:large-triple}(d), applied to the splitting of $X$ over $W_1=W_0$ along $\operatorname{rk}U$ lines, to $D_1=A$, to the small space $U$, and to $w$ and $v_1=z$, there are $x$ for $(X,U\oplus W_0)$ and $x'$ for
$(X,U)$ with $\mathrm{RC}(X,U\oplus W_0,U;x,x';\ell)$ and with $w$ as the slice of $x'$ at $0$ for the exchanged splitting. Remove the $\operatorname{rk}U+1$ planes of the composite splitting of $X$ over $W$: the large
space $U\oplus W_0$ has $\operatorname{rk}U+1$ more negative signs than $V$, by the hypothesis on the signs and the one negative sign of $H$, and the zero term of $x'$ along the composite splitting is the zero term
along $A$ of its zero term $w$, that is $y$, zero terms being taken in stages. \Cref{prop:removing-planes}(b) gives $\mathrm{RC}(W,V,U;v,y;\ell)$ for some $v$.
\end{proof}

\begin{proposition}[The equal rank ratio]\label{prop:equal-rank-ratio}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The ratio depends on $Y$ only through its signs; adding an adapted hyperbolic plane multiplies it by a constant $C>0$ independent of $\nu$.
\item For $J$ positive definite of rank $2k$, $Y=H\oplus J$ and $k\le\mu$, there is a Schwartz $v$ whose ratio is one number $C\ne0$ for all tame $\nu$ of weight $\mu$: the exchange identity for
$(J,J,0)$ and for $(J,0,J)$ give $C\abs c^2=L_*(k)\cdot$ratio and $C'\abs{c'}^2=L_*(-k)\cdot$ratio, and Fubini on $(J,J)$ gives $cc'=$ const.
\item If $\operatorname{rk}W=2k+2q$, $q$ the number of negative signs, and $k\le\mu$, there are $v$ for $(H\oplus W,H\oplus W)$ and $C\ne0$ with ratio $C$ for every tame $\nu$ of weight $\mu$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) \emph{Signs.} Let $Y_1$ have the signs of $Y$, where $Y$ has even rank and an adapted splitting over a space with one plane less. By \cref{lem:change-of-point}(b) the theta integral of $(Y_1,Y_1)$ at $1$ is a
number of modulus one times that of $(Y,Y)$ at some point $\gamma$; the latter is constant by \cref{prop:large-triple}(b), so the two values at $1$ have the same modulus, and the ratios agree. \emph{A plane.} Let
$\operatorname{rk}W=2d$ and $A$ an adapted splitting $W'=W\oplus H$. For $v$ Schwartz for $(W,W)$, \cref{prop:removing-planes}(a) gives $v'$ for $(W',W')$ and $B>0$ with
$\theta_{W,W}(\mathrm{cone}_{d+1}(v'),\cdot)=B(d+1)\,\theta_{W,W}(v,\cdot)$ on standard data. The theta integral of $(W',W')$ at $v'$ and $\chi^{-1}\circ\det$ is constant (\cref{prop:large-triple}(b)), so it is equal to
its constant term along $A$ at $(1,1)$; by \cref{thm:B-tower}(d) for the pair $(W',W')$ over $(W,W)$, with $e=\operatorname{rk}W-\operatorname{rk}W/2=d$ and no extra rows (the row datum of the empty matrix being
$\chi^{-1}\circ\det$), this constant term is $\kappa\,\theta_{W,W}(\mathrm{cone}_{d+1}(v'),\chi^{-1}\circ\det)(1)$ with $\abs\kappa=C_0L^\sharp(d+1)$. Hence $I(v')(1)=\kappa B(d+1)I(v)(1)$ and, by \cref{thm:B-tower}(a),
\[
  \frac{\abs{I(v')(1)}^2}{L_*(d+1)}=\frac{C_0^2L^\sharp(d+1)^2B(d+1)^2\abs{I(v)(1)}^2}{L^\sharp(d+1)^2L_*(d)}=C_0^2B(d+1)^2\,\frac{\abs{I(v)(1)}^2}{L_*(d)}.
\]
The constant $C_0^2B(d+1)^2>0$ does not depend on $\nu$.

(b) Write $r(v)$ for the ratio of $v$ for $Y=H\oplus J$, and $\mathrm{vol}$ for the volume of $[\U(0)]$, which is positive.

\emph{The identity used twice.} Fix a Schwartz $v$ for $(Y,Y)$. By \cref{lem:top-down} for the triple $(J,J,0)$ with $z=v$ and the vacuum for $(J,0)$, there are $B$ and a Schwartz $y$ for $(J,J)$ such that for every
$\nu$ the theta integral of $(J,J)$ at $y$ and $\chi^{-1}\circ\det$ is $c_1\mathrm{vol}$ with $B\abs{c_1}^2=L_*(k)r(v)$: the small side is the theta integral of $(J,0)$ at the vacuum, which is $\mathrm{vol}$ times the value
$1$ of the datum at $0$. By \cref{lem:top-down} for the triple $(J,0,J)$ with $y$ on the small side, there are $C$ and a number $\xi$ (a vector of the Fock space $\C$ of $(J,0)$) such that $\mathrm{vol}\cdot\xi$ is $c_2$
times the integral over the first $[\U(J)]$ of the theta kernel of $(J,J)$ at $y$, with $C\abs{c_2}^2=L_*(-k)r(v)$; on the zero space the theta kernel only reads the value $1$ of the datum at $0$. Both identities
concern the theta kernel of the same datum on $(J,J)$, integrated once over each group; as $J$ is definite both quotients are compact and Fubini's theorem applies, so $\mathrm{vol}\cdot\xi=c_2c_1\mathrm{vol}$ and
$\xi=c_1c_2$. Since $L_*(k)L_*(-k)=1$,
\[
  r(v)^2=\bigl(L_*(k)r(v)\bigr)\bigl(L_*(-k)r(v)\bigr)=BC\abs{c_1c_2}^2=BC\abs\xi^2,
\]
which does not depend on $\nu$.

\emph{Non-vanishing.} Fix $\nu$, and suppose $r(v)=0$ for every Schwartz $v$. Then the theta integral of $(Y,Y)$ at $\chi^{-1}\circ\det$ vanishes at every Schwartz vector, being constant with value $0$ at $1$.
Let $X=H^{2k}\oplus Y$ and consider the triple $(X,J^-\oplus Y,J^-)$, with $J^-$ the negative definite space of rank $2k$. For a Schwartz $w$ for $(Y,J^-\oplus Y)$, expanding $w$ into coherent states shows that the
integral over $l\in[\U(Y)]$ of the theta functional at $w$, the vector $f\boxtimes(\chi^{-1}\circ\det)$ and the point $(g,y\oplus l)$ is a theta integral of $(Y,Y)$, hence $0$: each coherent state is a product of
coherent states for the two summands, and evaluating the first factor leaves a datum for $(Y,Y)$. Hence the identity of periods holds for every pair of vectors with the period $I_0=0$, and
\cref{lem:periods-identity}(b) applies, its condition on signs holding because $J^-$ has only negative signs and $Y$ has $2k+1$ positive signs and one negative. It gives $C$ with $\abs C=K\cdot0$, so the
theta integral of $(X,J^-\oplus Y)$ vanishes on all Schwartz vectors and standard data. The space $X$ is $J\oplus H^{2k+1}$ up to signs, and $J^-\oplus Y$ has the signs of $H^{2k+1}$; for the pair $(J,0)$ one has
$\operatorname{rk}0-\operatorname{rk}J/2=-k$ with $k\le\mu$, so by \cref{prop:removing-planes}(d) the theta integral of $(J,0)$ vanishes on all Schwartz vectors and standard data. But at the vacuum and the standard
datum of the empty matrix its value at $1$ is $\mathrm{vol}\ne0$. Hence for each $\nu$ some Schwartz $v$ has $r(v)\ne0$.

\emph{The first floor.} Fix one $\nu_0$ and a Schwartz $v$ with $r(v)\ne0$ for $\nu_0$. For every $\nu$, $r(v)\ge0$ and $r(v)^2$ is the number found above, which is $r_{\nu_0}(v)^2>0$; so $r(v)$ is the same positive
number $C$ for all $\nu$.

(c) By induction on $q$. If $q=0$, $W$ has the signs of the definite space of rank $2k$, so $H\oplus W$ has the signs of $H\oplus J$, and (b) and the first part of (a) give the claim. If $q\ge1$, let
$W_0=H^{q-1}\oplus J$, which has $q-1$ negative signs and rank $2k+2(q-1)$; by induction there is $v$ for $(H\oplus W_0,H\oplus W_0)$ with constant ratio $C\ne0$. Adding an adapted plane to $H\oplus W_0$ gives a space
$Y$ with the signs of $H\oplus W$, and by the second part of (a) a vector $v'$ with ratio $C'C$, $C'>0$; by the first part of (a) the same vector serves for $H\oplus W$.
\end{proof}

For the passage from $(V',W)$ to a pair with source $W$, let $V'^-$ be the opposite space of $V'$, with signs $-t'$, and let the \emph{adjoint datum} $y^{\rm ad}$ of a real vector $y$ for $(V',W)$ be its image under the
change of coordinates that sends a matrix to its conjugate transpose, scaled at the finite places by an integral unit $\epsilon$ of norm $-1$.

\begin{lemma}[Adjoint data]\label{lem:adjoint-data}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $y$ is Schwartz, so is $y^{\rm ad}$; and the passage to the opposite signs carries the rational points of $V'$ onto those of $V'^-$.
\item There is $a$ with $\abs a=1$ such that, for every Schwartz--Bruhat $\Psi$ on left invertible matrices with a matched function, the datum with real part $y^{\rm ad}$, the function $x\mapsto\Psi(x^{\mathsf T})$ at $\bar S$ and
the vacuum elsewhere is $a$ times the image of the datum with real part $y$, the function $\Psi$ at $S$ and the vacuum elsewhere.
\item Let $\operatorname{rk}W$ be even and $\gamma=\nu^{-1}\upsilon^{\operatorname{rk}W/2}$. There is $d$ with $\abs d=1$ such that $\gamma(\det g)$ times the theta integral of $(W,V'^-)$ over $[\U(V'^-)]$ at $y^{\rm ad}$ and
$\Psi^{\mathsf T}$ at $\bar S$ is $d$ times the integral over $[\U(V')]$ of the theta kernel of $(V',W)$, both characters $\gamma$, at $y$ and $\Psi$ at $S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The real part of the change of coordinates preserves the norm and the measure, hence all Fock moments. The second claim holds because the opposite space has the same unitary group. (b) The component of $\epsilon$
at $S$ is a unit $\varepsilon$; the change of coordinates transposes the matrix and scales it by $\varepsilon$, and for matched functions multiplying the argument by a unit divides the second function by
$\chi(\varepsilon)^{\abs b}$, the value of $\chi$ at the determinant of the scalar matrix. Both data have real part $y^{\rm ad}$, and the functions that name their finite parts agree up to this constant. (c) The
change of coordinates changes the theta kernel by a constant of modulus one and the datum by $a$; the identity of the rational points carries the integral over $[\U(V'^-)]$ to the one over $[\U(V')]$; and, since
$\operatorname{rk}W$ is even, the characters of the two kernels differ by $\gamma(\det g)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:exchange}]
\emph{Reductions.} Put $\abs n=2\abs b+2e$, so $\operatorname{rk}W$ is even and $\operatorname{rk}V-\operatorname{rk}W/2=(\abs a-\abs b)/2=e$. Let $k=\abs n/2-q$; the hypotheses give $k\le\mu(\tau)$ at every $\tau$
and $k\ge1$. By \cref{prop:equal-rank-ratio}(c) there are a Schwartz $z$ for $(H\oplus W,H\oplus W)$ and $C_0\ne0$ with equal rank ratio $C_0$ for every tame character of weight $\mu$; as ratios are nonnegative,
$C_0>0$.

\emph{Standard data.} The opposite space $V'^-$ has $\abs b$ minus the number of negative signs of $V'$ negative signs, so $V'^-$ and $W$ together have $\abs b$ plus the number of negative signs of $V$, which is the
condition of \cref{lem:top-down} for the triple $(W,V,V'^-)$. With $z$ and $y=v^{\rm ad}$, Schwartz by \cref{lem:adjoint-data}(a), it gives a vector $x$ for $(W,V)$ and a constant $C_1$ such that every tame $\nu$ of
weight $\mu$ has $c$ with $C_1\abs c^2=L_*(e)C_0$ and $\theta_{W,V}(x,\mathrm{row}_z)=c\,\theta_{W,V'^-}(v^{\rm ad},\mathrm{std}_z)$ for all integral $z$. As $L_*(e)>0$ and $C_0>0$, $C_1\ne0$ and $c\ne0$; put
$C=C_0/C_1$, so $\abs c^2=C\,L_*(e)$, and $C>0$. The vector $x$ and $C$ are chosen before the character.

\emph{Matched data.} Let $\mathcal D$ be the equivariant lift of \cref{prop:equivariant-lift}(a) for $(W,V,V'^-)$, $x$, $v^{\rm ad}$ and $c$. Its kernel $P=M\cap\ker\mathcal D$ is stable under translation at $S$, and
it contains the standard datum of an integral matrix, with multiplicity one, whose partner is the row datum. By \cref{prop:equivariant-lift}(b) it contains every locally constant $\Psi$ with a matched $\Phi$, and
\cref{prop:equivariant-lift}(a) identifies $\mathcal D\Psi$ with the difference of the two sides; so $\theta_{W,V}(x,\Phi)=c\,\theta_{W,V'^-}(v^{\rm ad},\Psi^{\mathsf T})$ for all such pairs.

\emph{Back to $(V',W)$.} By \cref{lem:adjoint-data}(c), the right side is $c\,d\,\gamma(\det g)^{-1}$ times the integral of the theta kernel of $(V',W)$; with the convention that the second character of
$\theta_{W,V}$ enters as its inverse at $\det g$, this is the identity of (b) for the characters $\alpha=1$ and $\alpha'=\gamma$, with the constant $cd$, $\abs{cd}=\abs c$.

\emph{Data modulo $\mathfrak m$.} A character $\nu$ tame for $(\mathfrak m,\chi)$ is a split tame character with $S$ the set of places of $\mathfrak m$, since $\mathfrak m$ is prime to its conjugate, and its $L_*(e)$ is the
number of the theorem. By \cref{prop:matched}(c), matched functions $\Phi$, $\Psi$ modulo $\mathfrak m$ give matched local functions over the integers at $S$, with $\Psi'$ locally constant, that define the same
adelic data; the identity for these is the identity for $\Phi$, $\Psi$.

\emph{Other characters.} The space characters of $\alpha$ in rank $\abs a$ and of $\alpha'$ in rank $\abs b$ multiply to the inverse of the base change of $\nu$ exactly when $\alpha\alpha'=\gamma$, since
$\abs a+\abs b=\abs n$ is even. For such $\alpha$, $\alpha'$ the twist law of the Weil representation multiplies the kernel of $(W,V)$ with characters $\gamma$, $\alpha$ and the kernel of $(V',W)$ with characters
$\alpha'$, $\gamma$ by the same factor $\alpha(\det g)^{-1}$ relative to the case $(1,\gamma)$, so the identity with the same $c$ holds for them.
\end{proof}

\subsection{Proof of the corollaries}\label{ss:exchange-corollaries}
\emph{One square.} Throughout, for a matrix $x$ modulo $\mathfrak m$ the \emph{point datum} at $x$ is the datum given by the indicator function of $x$ at the places of $\mathfrak m$; the kernel of a pair with point datum
$x$ and the Fock vector of a polynomial $P$ is written $\theta[x,P]$. For a set of forms $f_1$, $f_2$ of rapid decay, the \emph{up integrand} is the theta kernel of $(U_1\oplus U_2,A)$ with point datum $x$ and real
part $w$ at $(g_1\oplus g_2,h)$, times $f_1(g_1)f_2(g_2)\nu_0(\det g_2)$, and the \emph{down integrand} is the same for $(A',U_1\oplus U_2)$ and a point datum $y$.

\begin{lemma}[Point data and integrability]\label{lem:point-data}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $k$ be the chosen integral finite point of $\U(T)$ with residue $g$ modulo $\mathfrak m$. In the Weil representation of $\U(S)\times\U(T)$ twisted by $\alpha$, $\beta$, the point $k^{-1}$ of $\U(T)$ sends the point
datum at $gx$ to $\alpha(\det k)^{-1}$ times the point datum at $x$; similarly a point $k$ of $\U(S)$ with residue $g$ sends the point datum at $yg$ to $\beta(\det k)^{-1}$ times that at $y$.
\item If $\Psi$, $\Psi'$ are matched over the residue ring, $\Psi$ vanishes off the matrices whose transpose has a left inverse and $\Psi'$ off the left invertible matrices.
\item If $\nu$ is tame of weight $\mu$ for $(\mathfrak m,\chi)$, the inverse of $\nu^{-1}\upsilon^{\abs N/2}$ is tame for $(\mathfrak m,\chi)$ of some weight.
\item If $b_2\nu_0=b_1$, the kernel of $(U_1\oplus U_2,A)$ at $g_1\oplus g_2$ for the point datum $x$ and the product $P_1P_2$, with characters $a_1a_2$ and $b_1$, is the product of the kernels of $(U_1,A)$ and
$(U_2,A)$ for the column blocks of $x$, divided by $\nu_0(\det g_2)$; and likewise for $(A',U_1\oplus U_2)$ and the row blocks of $y$ when $b_1'\nu_0=b_2'$.
\item For $\mathfrak m\ne(1)$, $x$ with left invertible transpose and forms of rapid decay, there are $N$ and $D'$ such that the up integrand is integrable for the product of the quotient measures and bounded by $D'$
times the $N$-th Fock moment of $w$, and its integral $J(w)$ satisfies $\abs{J(w)-J(w')}\le D'\cdot(\text{moment of }w'-w)$. The same holds for the down integrand at a left invertible $y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The finite Weil representation acts on point data by substitution and the character of the determinant, as in \cref{lem:translation-laws}(a). (b) By the support condition $\Psi$ lives on the rows of inverses of
invertible matrices, whose transposes have left inverses, and $\Psi'$ on columns of invertible matrices. (c) Inverting turns $\chi$ into $\chi^{-1}$ and then back, and a power of the restriction of $\upsilon$ changes only the
weight. (d) The datum and the polynomial are products along the decomposition of the source, the theta series of a product is the product of the theta series, and the characters on the source multiply. (e) The
kernel grows at most like a power of the heights of $g_1$, $g_2$, uniformly in $h$, with a constant times a Fock moment of $w$; the rapid decay of $f_1$, $f_2$ absorbs the power and the character has modulus one.
The integrand is additive in $w$, so the integral is Lipschitz in the stated sense.
\end{proof}

\begin{lemma}[Up and down]\label{lem:up-down}
Let $(U_1,A)$, $(U_2,A)$ be edges $e_1\to e$, $\bar e_2\to\bar e$, and $(A',U_1)$, $(A',U_2)$ edges $\bar e'\to\bar e_1$, $e'\to e_2$, for families of characters indexed by $i\in I$, with $b_2\nu_0=b_1$ on $A$ and $b'_1\nu_0=b'_2$ on
$A'$, and let $w$ be a real datum with finite moments.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For the Fock vector of $P_1P_2$, the integral of the up integrand at $x$ is the integral over $[\U(A)]$ of the product of the theta lifts of $f_1$ and $f_2$; for $P_1'P_2'$, that of the down integrand at $y$ is the
integral over $[\U(A')]$ of the product of the transposed lifts, which is the pairing on $U_2$ of $f_2$ with the transposed lift of $f_1$ to $A'$ followed by the lift to $U_2$.
\item There is one number $\kappa$ such that for every $i$, every $x$ with left invertible transpose and all forms, the integral of the up integrand at $w$ is $\kappa$ times the pairing of $f_2$ with the lift of $f_1$ to $A$
followed by the transposed lift to $U_2$.
\item Replacing $x$ by $gx$ multiplies the lift from $U_1$ to $A$ followed by the transposed lift by $\chi(\det g)$, if the inverse of the product of the characters on $U_1$ and $U_2$ is tame for $(\mathfrak m,\chi)$; and
replacing $y$ by $yg$ multiplies the transposed lift to $A'$ followed by the lift by $\chi(\det g)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:point-data}(d) the kernel is a product, and integrating over $U_1\times U_2$ the products with $f_1$, $f_2$ gives the two lifts, by Fubini (\cref{lem:point-data}(e)); on the side of $A'$ the lift from $U_2$ is
adjoint to the transposed lift. (b) A polynomial is a sum of products $Q_1Q_2$ of polynomials on $(U_1,A)$ and $(U_2,A)$, and the lifts with $Q_1$, $Q_2$ are real averages of the lifts along the edges: averaging over the
real points multiplies the pairing on $A$ by a number fixed by the real data, the same for all $i$. Hence for polynomial vectors the integral is $\kappa(P)$ times the pairing, with $\kappa$ linear in $P$; the numbers
$\Lambda_j(w)$ indexed by the cases $j=(i,x,f_1,f_2)$ are Lipschitz for one moment (\cref{lem:point-data}(e)), and the functions $j\mapsto\Lambda_j(\text{polynomial vector})$ lie on the line through the pairings, which is
closed; polynomial vectors are dense in every moment, so the same holds for $w$ with one $\kappa$. (c) Translate the lifted form by the inverse of an integral point $k$ of $\U(A)$ with residue $g$: the column blocks of $gx$
are $g$ times those of $x$, and by \cref{lem:point-data}(a) the scalar is the product of the two characters at $\det k$, which is $\chi(\det g)$ by tameness of its inverse. The other path is the same with an integral
point of $\U(A')$ and the row blocks of $yg$.
\end{proof}

\begin{proof}[Proof of \cref{cor:one-square}]
All four products of the characters on the pairs are the rank twist of $\nu_i^{-1}$ for $W$: in even rank, two space characters multiply to the inverse base change of $\nu_i$ exactly when the characters
multiply to the rank twist, as in the last step of the proof of \cref{thm:exchange}. One character $\nu_0$ relates both pairs: $\nu_0=b_1/b_2$ on $A$, and then $b'_1\nu_0=b'_2$ on $A'$. The equivariance under $x\mapsto gx$ and $y\mapsto yg$ is \cref{lem:up-down}(c), with
\cref{lem:point-data}(c) for tameness. Apply \cref{thm:exchange} to $W=U_1\oplus U_2$ with $V=A$, $V'=A'$ and the Fock vector $v$ of $P'_1P'_2$, which is Schwartz; it gives $C$, a Schwartz $w$ for $(W,A)$ and, for
each $i$, $c_i$ with $\abs{c_i}^2=C\,L_{*,i}(t)\ne0$, so $c_i\ne0$. Let $\kappa$ be the number of \cref{lem:up-down}(b) for $w$. Forms on $U_2$ are determined by their pairings with the forms $f_2=\bar z$ of the conjugate
type. Expand the identity of \cref{thm:exchange} at $g_1\oplus g_2$ in point data, $\Psi=\sum_x\Psi(x)1_x$ and $\Psi'=\sum_y\Psi'(y)1_y$, multiply it by $f_1(g_1)f_2(g_2)\nu_0(\det g_2)$, and integrate over $[\U(U_1)]\times[\U(U_2)]$.
On the side of $A$ the sum over $x$ runs over matrices with left invertible transpose (\cref{lem:point-data}(b)), so each term is integrable and gives $\kappa$ times the pairing with $\Theta_i(x)f_1$; on the side of
$A'$ the sum runs over left invertible matrices and each term gives the pairing with $\Theta'_i(y)f_1$ (\cref{lem:up-down}(a)). Hence
\[
  \kappa\sum_x\Psi(x)\langle z,\Theta_i(x)f_1\rangle=c_i\sum_y\Psi'(y)\langle z,\Theta'_i(y)f_1\rangle
\]
for all $z$ and $f_1$, and dividing by $c_i$ gives the corollary.
\end{proof}

\emph{Explicit exchange.} Let $j\colon m\sqcup l\to n$ split the index set of $W$ by sign and $f\colon p\sqcup l\to b$ that of $V'$, with $e\colon p\sqcup a\to m$. At each infinite place $\tau$, the \emph{stacked
determinant product} $\mathrm{sd}_\eta$ is the product over $i\in\iota_\tau$ of the determinants of $\eta_{\tau,i}$ stacked over the $a\times m$ matrix of variables, columns ordered by $e$, and the \emph{matched
polynomial} $\mathrm{mp}_\eta=\prod_\tau\det(y^-_\tau)^{\#\iota_\tau+n-2l}\prod_{\tau,i}\det(\eta_{\tau,i}y_\tau)$ is the polynomial of \cref{cor:explicit-exchange}. The \emph{standard frame} $\eta^0$ is the $p\times m$ matrix
$(1\ 0)$ for $m\simeq p\sqcup a$, and the \emph{frame torus} $t_z$, $\abs z=1$, is the diagonal point of $\U(m)$ with entries $z^{-2}$ on $p$ and $z^{-1}$ on $a$ at every place; the point $\mathrm{pb}(k)$ is $k\in\U(m)$
placed in the block of positive signs of $W$.

\begin{lemma}[Laws of the two polynomials]\label{lem:two-polynomials}
Let $\gamma_\tau=l-\#\iota_\tau$ and let the real Weil representation twist $(x,u)$ by $\prod_\tau\det u_\tau^{\gamma_\tau}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $k\in\U(m)$, $(\mathrm{pb}(k),u)$ carries the Fock vector of $\mathrm{sd}_{\eta(k^{\mathsf T})^{-1}}$ to that of $\mathrm{sd}_\eta$ times $\prod_\tau\det k_\tau^{-\#\iota_\tau}$; and $\mathrm{pb}(k)$ carries the
Fock vector of $\mathrm{mp}_\eta$ to that of $\mathrm{mp}_{\eta k^{\mathsf T}}$ times the same factor. Scaling all matrices by $w$ multiplies $\mathrm{mp}$ by $w^{\#p\#\iota_\tau}$ at each place.
\item (Circle mean.) For every Fock vector $y$ there is $\kappa$ such that for every functional $\ell$ invariant under $\U(a)$ the mean over $\abs z=1$ of $\ell(\Omega_z y)$ is $\kappa\,\ell(\mathrm{sd}_{\eta^0})$, where
$\Omega_zy$ is $y$ moved by $(\mathrm{pb}(t_z),z^{-1})$ times $z^{-\abs a\sum_\tau\#\iota_\tau}$.
\item (Polarisation.) For nonempty $a$, $\mathrm{sd}_\xi$ and $\mathrm{mp}_\xi$ are finite combinations, with the same coefficients, of the same polynomials for the unitary translates $\eta^0k_\tau^{\mathsf T}$ of
the standard frame.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The pair acts by a substitution of the variables and the vacuum character. For $\mathrm{sd}$ the vacuum character is $\det u^{\gamma_\tau-l}=\det u^{-\#\iota_\tau}$, which cancels the powers of $\det u$ produced by the
substitution on the $a$ side, and the substitution on the $m$ side turns $\eta(k^{\mathsf T})^{-1}$ into $\eta$ with the factor $\det k^{-\#\iota_\tau}$. For $\mathrm{mp}$ the substitution fixes the block of variables with
negative signs and multiplies the block $y$ with positive signs by $k^{\mathsf T}$, and entry by entry $\eta(k^{\mathsf T}y)=(\eta k^{\mathsf T})y$; the vacuum character gives $\det k^{\gamma_\tau-l}$. Each factor depending on
the matrices is a $p\times p$ determinant, which gives the scaling.

(b) The mean is continuous in $y$ and the functions of $\ell$ proportional to $\ell(\mathrm{sd}_{\eta^0})$ form a closed line, so it suffices to treat Fock vectors of polynomials $P$, which are dense. Let
$\mathrm{cols}=j\circ e$ on $a$ be the columns of the variables met by the stacked determinants of $\eta^0$, and let $\mathrm{sc}(s)$ be $\ell$ at the Fock vector of $P$ with the variables outside $\mathrm{cols}$ multiplied by
$s$. The torus $t_z$ and the scalar $z^{-1}$ act on the variables by substitutions; comparing them variable by variable, and with the scalars of $\Omega_z$ cancelling, $\ell(\Omega_zP)=\mathrm{sc}(z)$. The function $\mathrm{sc}$
is a polynomial in $s$, so its mean over the circle is $\mathrm{sc}(0)$, the value of $\ell$ at $P_0$, the polynomial $P$ with the variables outside $\mathrm{cols}$ set to $0$. Read $P_0$ as a polynomial in square
$a\times a$ matrices in the columns $\mathrm{cols}$; since $\ell$ is invariant under $\U(a)$, its value at the translate of $P_0$ by $u$ is $\mathrm{sc}(0)$ times $\prod_\tau\det u_\tau^{\#\iota_\tau}$, both substitutions keeping the
columns $\mathrm{cols}$, mixed by $u$, and killing the other variables. Averaging over $\U(a)$ with the weight $\prod_\tau\det u_\tau^{-\#\iota_\tau}$ projects onto the line of $\prod_\tau\det^{\#\iota_\tau}$, so
$\mathrm{sc}(0)=\kappa\,\ell(\prod_\tau\det^{\#\iota_\tau})$ with $\kappa$ depending only on $P_0$; and for the standard frame the stacked determinant at $\tau$ is the minor of the variables in the columns $\mathrm{cols}$, so this is
$\kappa\,\ell(\mathrm{sd}_{\eta^0})$.

(c) At each point $x$ there are an $m\times p$ matrix $Y$ and a number $d$ with $\det(\xi;x_\tau)=d\det(\xi Y)$ for all $\xi$ (expand the stacked determinant along the rows of $\xi$). By irreducibility of the module of
products of determinants under the unitary group, $\prod\det(\xi_{\tau,i}Y_\tau)$ is a finite combination of the same polynomials for the unitary translates of $\eta^0$, with coefficients independent of $Y$; reading
the same combination in $\mathrm{mp}$ (the factor of the negative block being common) gives the claim.
\end{proof}

\begin{lemma}[The archimedean step]\label{lem:archimedean-step}
For nonempty $a$ there is a polynomial $Q_0$ such that every real vector $v$ has a number $\kappa$ with the following property. Let $\ell_g$ be continuous functionals with
$\ell_g(\omega(x_1,x_2)w)=\ell_{gx_1}(w)$, and $\ell'$ a linear form on polynomials with $\ell_x(v)=\ell'(Q)$ whenever $x$ carries the Fock vector of $Q_0$ to that of a polynomial $Q$. Then
$\kappa\,\ell_1(\mathrm{sd}_\eta)=\ell'(\mathrm{mp}_\eta)$ for all $\eta$.
\end{lemma}

\begin{proof}
Take $Q_0=\mathrm{mp}_{\eta^0}$. The functionals $\ell_g$ are invariant under the second group, so \cref{lem:two-polynomials}(b) applies to $\ell_{\mathrm{pb}(k)}$: the circle mean of $\ell_{\mathrm{pb}(k)}(\Omega_zv)$ is
$\kappa\,\ell_{\mathrm{pb}(k)}(\mathrm{sd}_{\eta^0})=\kappa\prod_\tau\det k_\tau^{-\#\iota_\tau}\ell_1(\mathrm{sd}_{\eta^0k^{\mathsf T}})$ by \cref{lem:two-polynomials}(a). On the other hand $\ell_{\mathrm{pb}(k)}(\Omega_zv)$ is a power of $z$ times
$\ell_{\mathrm{pb}(kt_z)}(v)$, the second group being invisible, and by \cref{lem:two-polynomials}(a) the point $\mathrm{pb}(kt_z)$ carries $Q_0$ to $\prod_\tau\det(kt_z)_\tau^{-\#\iota_\tau}$ times
$\mathrm{mp}_{\eta^0t_zk^{\mathsf T}}=\mathrm{mp}_{z^{-2}\eta^0k^{\mathsf T}}$; so the hypothesis gives it as $\ell'$ of that polynomial. By the scaling law and $\det t_z=z^{-(2\abs p+\abs a)}$ the powers of $z$ cancel, and the integrand of
the circle mean is the constant $\prod_\tau\det k_\tau^{-\#\iota_\tau}\ell'(\mathrm{mp}_{\eta^0k^{\mathsf T}})$. Cancelling the nonzero power of $\det k$ gives the identity for the unitary translates $\eta^0k^{\mathsf T}$; both sides are linear in the polynomials, so \cref{lem:two-polynomials}(c) extends it to
all $\eta$.
\end{proof}

\begin{proof}[Proof of \cref{cor:explicit-exchange}]
\emph{Class sums.} The theta integral over $\U(I_a)$ at a point of $\U(W)$, with finite part $\Phi$, is a continuous linear functional of the real part: it is the lift of the constant function $1$, of rapid decay on a
definite group, against the datum $w\otimes\Phi$. The integral over $[\U(V')]$ of the kernel with datum $\Psi$ and a polynomial $Q$ is a linear form in $Q$, the kernels being rapidly decreasing as $\Psi$ lives on left
invertible matrices. For a character $\alpha$ tame of weight $l-\#\iota_\tau$ and $\Phi$ matched with $\Psi$ for $\chi^{-1}$, the kernel of $(W,I_a)$ with the polynomial $\mathrm{sd}_\eta$ does not depend on the real part of
the point of $\U(I_a)$, since $\U(I_a)(\R)$ fixes the vector of $\mathrm{sd}_\eta$ up to the character absorbed by the weight, and translation by $k$ in the stabiliser of the standard lattice replaces $\Phi$ by
$\alpha(\det k)\Phi(k^{-1}\cdot)$, which is $\Phi$ since $\alpha(\det k)=\chi(\det k)$ and $\Phi(k^{-1}y)=\chi(\det k)^{-1}\Phi(y)$. Hence the integral over $[\U(I_a)]$ is the class sum.

\emph{Transfer.} With $Q_0$ from \cref{lem:archimedean-step}, suppose that at every point the theta integral over $\U(I_a)$ with datum $\Phi$, $v$ is $c$ times the integral over $[\U(V')]$ of the kernel with data $\Psi$,
$Q_0$. Apply \cref{lem:archimedean-step} to $\ell_g$ the theta integral over $\U(I_a)$ at $g(y,1)$ as a functional of the real datum and $\ell'$ the integral over $[\U(V')]$ as a functional of the polynomial; if $y$ carries
$Q_0$ to $Q$, the hypothesis at $g(y,1)$ is the required relation. It gives $c'$, depending on $v$, with $c'$ times the class sum for $\Phi$, $\mathrm{sd}_\eta$ equal to $c$ times the integral for $\Psi$, $\mathrm{mp}_\eta$.

\emph{The exchange.} Write $n=2l+2s_0$ and $\alpha_0=\alpha\upsilon^{-l}$, of weight $-\#\iota_\tau$, and $\nu=\alpha_0\upsilon^{-s_0}$. Then $\nu^{-1}$ is tame for $(\mathfrak m,\chi^{-1})$ of weight $\#\iota_\tau+s_0$, and
$n\le2(\#\iota_\tau+s_0)+2l$. Apply \cref{thm:exchange} to $(W,I_a,V')$, which satisfies its hypotheses ($a=b+2d$, the $l$ negative signs of $W$ are those of $V'$, $2l+2\le n$), with the Fock vector of $Q_0$ on the side of $V'$. It
gives $C>0$, a real datum $v$ and for each $\alpha$ a number $c_0$ with $\abs{c_0}^2=C\,L_*(\nu^{-1},d)\ne0$. In the exchange identity $W$ and $V'$ carry the character $\upsilon^l\alpha_0=\alpha$ and $I_a$ the character $1$: the
rank twist of $\nu$ is $\upsilon^{l+s_0}\nu=\alpha$, and the space characters of $1$ in rank $a$ and of $\alpha$ in rank $b$ multiply to the inverse base change of $\nu^{-1}$. The transfer gives $c'$ with $c'$ times the class sum
equal to $c_0\alpha_0(\det g)$ times the integral, twisting the standard characters by $\alpha_0$ multiplying the kernels by values of $\alpha_0$ and of $\beta(\det g)^{-1}$.

\emph{The constant.} The kernels of the corollary, with the characters $\alpha$, $\beta$ on $(W,I_a)$ and $\alpha/\beta$, $\alpha$ on $(V',W)$, differ from those with the standard characters by values of $\alpha_0$ at the determinants
and by $\beta(\det g)^{-1}$, in the same way on both sides; so the relation of the transfer becomes $c$ times the class sum equal to the integral, with $c=c'/c_0$, and $\abs c^2=\abs{c'}^2/(C\,L_*(\nu^{-1},d))$. As
$l+s_0=b+d$, $\nu^{-1}=\alpha^{-1}\upsilon^{b+d}=\mu$, so $\abs c^2=C'/L_*(d)$ for $\mu$, with $C'=\abs{c'}^2/C$, which may be $0$.

When $b$ is empty, $\sigma$ identifies $a$ with $n$, the functions $\chi\circ\det$ on $a\times n$ matrices and $1$ on $n\times0$ matrices are matched for $\chi^{-1}$ (the block determinant functions of \cref{prop:matched}(a) for the
constant $f=1$), the matched polynomial is $1$, the kernel of $(V',W)$ is $\alpha(\det g)$ at $(x,g)$, and the quotient of the trivial group has volume $1$; so the right side of the corollary is $1$ and it computes the class
sum itself.
\end{proof}

\section{The norm of the chain}\label{sec:chain-norm}

The lower chain $\Theta_\vartheta=\iota_\vartheta$ goes from the target forms on $Y_0$ through $Y_1,\dots,Y_{m-1}$ to the definite space $Y_m$, mostly outside Weil's range. Its
Gram operator is computed by arranging the lifts in a triangle whose rows are chains of lifts starting from copies of $Y_0$ and whose descents remove the first
block; the squares of the triangle commute up to constants by the exchange identity, and a descent along one square turns a chain of $n+1$ lifts into a chain of
$n$ lifts one row lower. At the bottom only single lifts remain, whose norms are given by Rallis' formula (\cref{thm:norm-one-lift}). The result is a factorisation
of the volume $Z(\vartheta)$ into the volumes of the single lifts times ratios of Hecke values (\cref{thm:factorisation}).

The section has four parts: linear algebra over a finite ring, which moves a datum around one square (\cref{ss:square-law}); the abstract triangle, in which the Gram form of a full chain is computed
by induction on its length (\cref{ss:triangles}); the triangle of theta lifts, whose squares are instances of the one-square identity (\cref{ss:theta-triangle}); and the bookkeeping of the constants, which
are ratios of Hecke values up to powers of the norm of the modulus (\cref{ss:hecke-ratios,ss:chain-norm}).

\subsection{The finite square law}\label{ss:square-law}
Let $R$ be a finite commutative ring and $\chi$ a multiplicative character. Functions $L$ on $a\times n$ matrices and $L'$ on $n\times b$ matrices, with $\sigma\colon b\sqcup a\to n$, satisfy the
\emph{square law with constant $c$} if both transform by $\chi\circ\det$ (on the left, resp.\ the right) and $\sum\Psi L'=c\sum\Phi L$ for all matched $\Phi$, $\Psi$ (\cref{ss:exchange-statement}). The \emph{point
datum} is the indicator of the inclusion matrix $\binom10$; for a function $p$ on $n\times a$ matrices the \emph{next datum} is the function on $(n\sqcup b)\times(a\sqcup b)$ matrices with the value
$p(-\eta)/\#M_{n\times b}(R)$ at $\binom{\eta\ s}{0\ 1}$ and $0$ elsewhere.
\lean{New.Exchange.SquareLaw, New.Exchange.pointDatum, New.Exchange.nextDatum, New.Exchange.swapFirstTwo, New.Exchange.sum_eq_sum_fromRows, New.Exchange.sum_eq_sum_fromCols, New.Exchange.sum_eq_sum_fromBlocks, New.Exchange.inclMatrix_inl, New.Exchange.sum_nextDatum_mul, New.Exchange.star_nextDatum, New.Exchange.sum_inv_det_mul_eq_card_mul, New.Exchange.SquareLaw.card_mul_apply_fromRows_eq, New.Exchange.SquareLaw.sum_eq_nextDatum, New.Exchange.blockInlGL, New.Exchange.blockInlGL_sumEmpty, New.Exchange.matchOf, New.Exchange.exists_firstCols_eq_mul_of_invLastRows_eq, New.Exchange.areMatched_matchOf, New.AreMatched.unique, New.AreMatched.translate, New.Exchange.hasLeftInv_submatrix_invLastRows, New.Exchange.hasLeftInv_toCols_of_hasLeftInv_toRows, New.Exchange.exists_eq_firstCols, New.Exchange.matrixFourier_nextDatum_fromBlocks, New.Exchange.exists_sum_matrixFourier_nextDatum_eq, New.Exchange.SquareLaw.exists_sum_matrixFourier_eq_sum_nextDatum}

In this subsection matched functions are taken over all of $R$: $\Phi$ vanishes off the rows $x_k$ of the inverses and $\Psi$ off the columns $y_k$ of the invertible matrices $k$ over $R$, and
$\Phi(x_k)=\chi(\det k)\Psi(y_k)$. The \emph{Fourier transform} of a function $f$ of matrices is $\hat f(\rho)=\sum_vf(v)\psi(\tr(\rho v))$ for an additive character $\psi$; a character is \emph{primitive} if it is
nontrivial on every nonzero ideal, and for a multiplicative character this means that for every $a\ne0$ some $\chi(1+ca)$ is neither $0$ nor $1$.

\begin{lemma}[Matched functions over a finite ring]\label{lem:finite-matching}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $x_\gamma=x_{\gamma'}$ for invertible $\gamma$, $\gamma'$, then $y_{\gamma'}=y_\gamma h$ for an invertible $h$ with $\det\gamma'=\det\gamma\det h$.
\item If $\Psi$ vanishes off the $y_\gamma$ and $\chi(\det h)\Psi(yh)=\Psi(y)$ for invertible $h$, the function $\Phi$ with $\Phi(x_\gamma)=\chi(\det\gamma)\Psi(y_\gamma)$ and $0$ off the $x_\gamma$ is well defined and
matched with $\Psi$. A function matched with $\Psi$ is unique, and if $\Phi$, $\Psi$ are matched, so are $x\mapsto c\chi(\det g)\Phi(xg)$ and $y\mapsto c\Psi(g^{-1}y)$.
\item If $f(g)=\chi(\det g)v$ for all invertible $g$, then $\sum_u\chi^{-1}(\det u)f(u)$ over all square matrices $u$ is $\#\GL(R)\,v$, where $\chi^{-1}$ is read as $0$ at non-units.
\item Let $R$ be such that any two elements are multiples of $(1-\varepsilon)r+\varepsilon s$ for some idempotent $\varepsilon$, and split $N\sqcup n$ into $b$ and $a$. If the rows $N$ or the rows $n$ of an
$(N\sqcup n)\times b$ matrix $y$ have a left inverse, then $y=y_\gamma$ for an invertible $\gamma$; and for invertible $k$, if the rows $N$ of $y_k$ have a left inverse, so have the columns $n$ of $x_k$, and
conversely.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both blocks of columns span the kernel of the common rows $x_\gamma$, so they differ by an invertible $h$. Stacking a matrix $P$ with $Py_\gamma=1$ on $x_\gamma$ gives a square matrix whose product with $\gamma$ is
block triangular with unit diagonal blocks, because $x_\gamma y_\gamma=0$ and $x_\gamma$ times the other columns of $\gamma$ is $1$; with $h^{-1}P$ in place of $P$ the same holds for $\gamma'$, and comparing
determinants gives $\det\gamma'=\det\gamma\det h$. (b) Well defined by (a) and the transformation of $\Psi$; matched by construction; unique because a matched function is determined on the $x_\gamma$ and vanishes
elsewhere; and the translates are matched because $x_\gamma g=x_{g^{-1}\gamma}$, $g^{-1}y_\gamma=y_{g^{-1}\gamma}$ and $\chi(\det g)\chi(\det g^{-1}\gamma)=\chi(\det\gamma)$. (c) The nonzero terms are those of invertible $u$,
each equal to $v$. (d) Extend a left inverse $L$ of the rows $N$ of $y$ by zero to a left inverse $s$ of $y$; stacking $s$ on a complement gives an invertible matrix (the hypothesis on $R$ allows one to choose
complements componentwise), whose inverse has $y$ as its first columns. For the second statement, the square matrix with rows $s$ and $x_k$ has determinant inverse to $\det k$, and reading $P^{-1}P=1$ in the
columns $n$, the rows $s$ contribute nothing, so the columns $n$ of $x_k$ have a left inverse; the converse is symmetric.
\end{proof}

\begin{proposition}[Square law]\label{prop:square-law}
Let $L$, $L'$ satisfy the square law with constant $c$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For an $a\times b$ matrix $w$, $\#\GL_b(R)\,L'\binom1{-w}=c\,\#\GL_a(R)\,L(w\ 1)$.
\item With $L'$ evaluated at $y$ stacked on the inclusion of $a$ in $a\sqcup b$ and $L$ at the inclusion of $n$ in $n\sqcup b$ placed left of $x$, $\#\GL_a(R)\sum_yp(y)L'(\cdot)=c\,\#\GL_{n\sqcup b}(R)\sum_x\mathrm{next}(p)(x)L(\cdot)$.
\item If the additive and multiplicative characters of $R$ are primitive, there is $\gamma$ with $\abs\gamma^{-2}=\#R^{\#T(\#T+2\#N)}$ such that the same identity holds for the Fourier transforms of the
conjugates of $p$ and of $\mathrm{next}(p)$, with $\gamma c$ in place of $c$.
\end{enumerate}
\end{proposition}

In (c) the shapes are $n=N$, $a=N\sqcup T$ and $b=T$.

\begin{proof}
(a) Let $\delta$ be the indicator of $w$ among the $a\times b$ matrices. The block determinant functions $\Phi(x_1\ x_2)=\chi^{-1}(\det x_2)\delta(x_2^{-1}x_1)$ and
$\Psi\binom{y_1}{y_2}=\chi^{-1}(\det y_1)\delta(-y_2y_1^{-1})$ are matched (\cref{prop:matched}(a), which holds over any commutative ring). The matrices $y$ with $\Psi(y)\ne0$ are $\binom1{-w}y_1$ with $y_1\in\GL_b(R)$, and there
$\Psi(y)L'(y)=\chi^{-1}(\det y_1)\chi(\det y_1)L'\binom1{-w}$, so $\sum\Psi L'=\#\GL_b(R)L'\binom1{-w}$. Likewise the matrices $x$ with $\Phi(x)\ne0$ are $x_2(w\ 1)$ with $x_2\in\GL_a(R)$, and $\sum\Phi L=\#\GL_a(R)L(w\ 1)$.
The square law gives the identity.

(b) Order $n\sqcup a\sqcup b$ so that $a$ comes first, and apply (a) with $a$ in the role of $b$ and $n\sqcup b$ in the role of $a$, at $w=\binom{-y}0$ for an $n\times a$ matrix $y$. Then $\binom1{-w}$ is $y$ stacked on
the inclusion $\binom10$ of $a$ in $a\sqcup b$, and $(w\ 1)$, with the columns reordered, is $\begin{pmatrix}1&-y&0\\0&0&1\end{pmatrix}$. For $x=\binom{\eta\ s}{0\ 1}$ the matrix obtained by placing the inclusion of $n$ in
$n\sqcup b$ left of $x$ is $\begin{pmatrix}1&\eta&s\\0&0&1\end{pmatrix}$, which the unipotent matrix $\binom{1\ -s}{0\ \ 1}$ of determinant $1$ carries to $\begin{pmatrix}1&\eta&0\\0&0&1\end{pmatrix}$; so $L$ there does not depend
on $s$ and equals $L(w\ 1)$ with $y=-\eta$. Summing (a) over $y$ with the weights $p(y)$ and writing $y=-\eta$, the right side is $c\,\#\GL_{n\sqcup b}(R)$ times the sum over $\eta$ and the average over $s$ of
$p(-\eta)L(\cdots)$, which is the sum weighted by $\mathrm{next}(p)$ (\cref{lem:finite-matching}, and the description of the sums over block matrices as iterated sums over the blocks).

(c) \emph{Fourier transform of the next datum.} At a block matrix $\binom{A\ B}{C\ D}$ the transform of $\mathrm{next}(p)$ is $\hat p(-A)\psi(\tr D)$ if $C=0$ and $0$ otherwise: the sum over $s$ of $\psi(\tr(Cs))$ is
$\#M(R)$ or $0$ according as $C=0$ or not, the additive character being primitive. \emph{The Gauss sum.} Let $G=\sum_d\chi(\det d)\psi(\tr d)$ over the $T\times T$ matrices $d$; for primitive characters
$\abs G^2=\#R^{\#T^2}$. For a function $L$ transforming by $\chi\circ\det$ on the left, the weight given by the transform of $\overline{\mathrm{next}(p)}$ spreads over all corner blocks $d$ with the factor $\psi(\tr d)$,
while the weight $\mathrm{next}(\hat{\bar p})$ lives on $d=1$. Replacing $d$ by $gd$ multiplies the term by $\chi(\det g)$, so the transform in $d$ at $1$ is $G$ times the value at $d=1$, and the sum over the blocks
$s$ contributes the number $\#R^{\#N\#T}$ of such blocks. Hence the two weighted sums of $L$ differ by a constant $\gamma_0$ with $\abs{\gamma_0}^2=\#R^{\#T^2}\#R^{2\#N\#T}=\#R^{\#T(\#T+2\#N)}$. \emph{The identity.}
Apply (b) to $q=\hat{\bar p}$ and replace $\mathrm{next}(q)$ by $\gamma_0^{-1}$ times the transform of $\overline{\mathrm{next}(p)}$; here $a=N\sqcup T$ and $n\sqcup b=N\sqcup T$, so the two general linear groups in (b) have the same
order and cancel. The constant is $\gamma=\gamma_0^{-1}$.
\end{proof}

\subsection{Abstract triangles}\label{ss:triangles}
A \emph{triangle of size $m$} consists of inner product spaces $F_{i,n}$, arrows $a_{i,n}\colon F_{i,n}\to F_{i,n+1}$ along the rows, descents $d_{i,n}\colon F_{i,n+1}\to F_{i+1,n}$, nonzero weights $w_n$ and isometries
$j_i\colon V\to F_{i,0}$, all depending on a parameter, such that the squares commute up to scalars, $\langle v,a(j_iy)\rangle=\langle dv,j_{i+1}y\rangle$ on the copies of $V$, and $d\circ a$ maps each copy injectively to
the next. The \emph{weighted chain} $X_{i,n}$ is the composite of the first $n$ arrows of row $i$, each multiplied by its weight. A triangle \emph{has square moduli} $L$ for a unital multiplicative
relation $c\sim f$, read \emph{$c$ has modulus $f$}, if the square at $(i,n)$ reads $w_n\,a\circ d=(w_{n+2}/\bar\beta)\,d\circ a$ with $\beta$ of modulus $L_{i+1,i+n+2}$, and the adjoint law holds with constants of modulus $1$.
\lean{New.blockTriangular_fromBlocks_blockNumber_succ_iff, New.card_parabolic_blockNumber_succ, New.Exchange.SquareCommutes, New.Exchange.SquareAdjoint, New.Exchange.IsTriangle, New.Exchange.HasSquareModuli, New.Exchange.weightedChain, New.Exchange.weightedChain_zero_apply, New.Exchange.weightedChain_succ_apply, New.Exchange.ChainCommutes, New.Exchange.ChainAdjoint, New.Exchange.ChainCommutes.succ, New.Exchange.ChainAdjoint.succ, New.Exchange.IsTriangle.exists_chainAdjoint, New.Exchange.chainCommutes_zero, New.Exchange.IsTriangle.exists_chainCommutes, New.Exchange.HasSquareModuli.exists_chainCommutes, New.Exchange.IsTriangle.exists_chainCommutes_and_chainAdjoint, New.Exchange.IsTriangle.eq_zero_of_weightedChain_eq_zero, New.Exchange.IsTriangle.ne_zero_of_chainCommutes, New.Exchange.IsTriangle.ne_zero_of_squareCommutes, New.Exchange.IsTriangle.inner_weightedChain_succ, New.Exchange.IsTriangle.exists_inner_weightedChain_eq}

Here the square at $(i,n)$, for $i+n+2\le m$, has the corners $F_{i,n+1}$, $F_{i,n+2}$, $F_{i+1,n}$, $F_{i+1,n+1}$; \emph{commuting up to $\beta$} means $w_n\,a\circ d=(w_{n+2}/\bar\beta)\,d\circ a$ on $F_{i,n+1}$, the second
scalar being read as $0$ where $\beta=0$. The \emph{adjoint law} with constant $\kappa$ asks that every $z\in F_{i,n+2}$ have a vector $x\in F_{i,n+1}$ with $\langle av,z\rangle=\langle v,x\rangle$ for all $v$ and
$\langle dx,y\rangle=\kappa\langle dz,ay\rangle$ for all $y$. The weights are real in the application, and the inner products are conjugate linear in the first argument. Two laws for chains are used:
\emph{$d$ moves past the $n$-chain up to $\beta$} if
\[
  X_{i+1,n}\circ d\circ a=\frac{w_{n+1}}{w_1w_0\bar\beta}\,d\circ X_{i,n+1}\qquad\text{on }F_{i,0},
\]
and \emph{the arrow after the $n$-chain is adjoint to $d$ up to $\kappa$} if $\langle z,a(X_{i,n}j_iy)\rangle=\kappa\langle dz,X_{i+1,n}j_{i+1}y\rangle$ for all $z\in F_{i,n+1}$ and $y\in V$.

\begin{lemma}[Chain laws]\label{lem:chain-laws}
Consider a triangle of size $m$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $d$ moves past the empty chain up to $1$. If $d$ moves past the $n$-chain of row $i$ up to $\beta$ and the square at $(i,n)$ commutes up to $\beta'$, then $d$ moves past the $(n+1)$-chain up to $\beta\beta'$. Hence for
$i+n<m$ it moves past the $n$-chain up to the product of the constants of the squares $(i,0),\dots,(i,n-1)$; under square moduli $L$ this product has modulus $\prod_{i+1<k\le i+1+n}L_{i+1,k}$.
\item The arrow after the empty chain is adjoint to $d$ up to $1$. If the arrow after the $n$-chain is adjoint to $d$ up to $\kappa$ and the square at $(i,n)$ satisfies the adjoint law with $\kappa'$, then the
arrow after the $(n+1)$-chain is adjoint to $d$ up to $\kappa\kappa'$. Under square moduli the constant has modulus $1$.
\item If $d$ moves past the $n$-chain up to $\beta$, the arrow after it is adjoint up to $\kappa$, and $j_{i+1}x'=d(a(j_ix))$, then for all $z\in V$
\[
  \langle X_{i,n+1}j_ix,\,X_{i,n+1}j_iz\rangle=\kappa\beta\,\frac{w_0w_1w_n}{w_{n+1}}\,\langle X_{i+1,n}j_{i+1}x',\,X_{i+1,n}j_{i+1}z\rangle.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $n=0$, $X_{i,1}=w_0a$, so $d\circ X_{i,1}=w_0\,d\circ a$, and $\frac{w_1}{w_1w_0}w_0\,d\circ a=d\circ a$. For the induction, $X_{i+1,n+1}\circ d\circ a=w_n\,a\circ X_{i+1,n}\circ d\circ a=\frac{w_{n+1}}{w_1w_0\bar\beta}\,(w_n\,a\circ d)\circ X_{i,n+1}$,
and by the square $w_n\,a\circ d=\frac{w_{n+2}}{\bar\beta'}\,d\circ a$; since $X_{i,n+2}=w_{n+1}\,a\circ X_{i,n+1}$, the result is $\frac{w_{n+2}}{w_1w_0\overline{\beta\beta'}}\,d\circ X_{i,n+2}$. The moduli multiply, which gives the
product over the squares. (b) For $n=0$ this is the adjoint law on the copies. For the induction, let $z\in F_{i,n+2}$ and let $x$ be the vector of the adjoint law of the square at $(i,n)$. Then, with
$u=X_{i,n+1}j_iy=w_n\,a(X_{i,n}j_iy)$,
\begin{align*}
  \langle z,au\rangle&=\langle x,u\rangle=w_n\langle x,a(X_{i,n}j_iy)\rangle\\
  &=w_n\kappa\langle dx,X_{i+1,n}j_{i+1}y\rangle=w_n\kappa\kappa'\langle dz,a(X_{i+1,n}j_{i+1}y)\rangle,
\end{align*}
which is $\kappa\kappa'\langle dz,X_{i+1,n+1}j_{i+1}y\rangle$. (c) Apply (b) with $z$ replaced by $X_{i,n+1}j_ix\in F_{i,n+1}$ and $X_{i,n+1}j_iz=w_n\,a(X_{i,n}j_iz)$:
\[
  \langle X_{i,n+1}j_ix,X_{i,n+1}j_iz\rangle=w_n\kappa\langle d\,X_{i,n+1}j_ix,X_{i+1,n}j_{i+1}z\rangle.
\]
By (a), $d\,X_{i,n+1}j_ix=\frac{w_1w_0\bar\beta}{w_{n+1}}X_{i+1,n}(d\,a\,j_ix)=\frac{w_1w_0\bar\beta}{w_{n+1}}X_{i+1,n}j_{i+1}x'$, and the scalar leaves the first argument as its conjugate.
\end{proof}

\begin{theorem}[Chains in triangles]\label{thm:triangle-chains}
Let a triangle of size $m$ be given.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $i+n\le m$, $X_{i,n}$ is injective on the copy of $V$; for $i+n<m$ there is $\beta$, nowhere zero, with $X_{i+1,n}\circ d\circ a=(w_{n+1}/(w_1w_0\bar\beta))\,d\circ X_{i,n+1}$ on $F_{i,0}$.
\item Under square moduli $L$, let $s\colon U\to V$, endomorphisms $S_i$ of $U$ and functions $C_i$ of modulus $1$ satisfy $w_0\langle ax,a(sy)\rangle=C_i\langle x,s(S_iy)\rangle$ for each row. Then for $i+n=m$
\[
  \langle X_{i,n}x,X_{i,n}y\rangle=\kappa\,\frac{w_0w_1^n}{w_n}\,\bigl\langle x,s(S_i\cdots S_{m-1}y)\bigr\rangle,\qquad\abs\kappa=\prod_{i<r<k\le m}L_{r,k}.
\]
\item The block triangular group with one diagonal block $N$ and $j$ blocks $T$ has order $\#\GL_N(R)\,\#\GL_T(R)^j\,\#R^k$, with $k$ independent of $R$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) \emph{Injectivity}, by induction on $n$ for all $i$ at once. For $n=0$, $X_{i,0}$ is the identity and $j_i$ is an isometry. Let $X_{i,n+1}j_iy=0$ with $i+n+1\le m$. By \cref{lem:chain-laws}(a),
$X_{i+1,n}(d\,a\,j_iy)$ is a multiple of $d\,X_{i,n+1}j_iy=0$; as $d\circ a$ maps the copy in row $i$ to that in row $i+1$, $d\,a\,j_iy=j_{i+1}x$ for some $x$, and by induction $x=0$; as $d\circ a$ is injective on the copy,
$y=0$. \emph{The constant.} \Cref{lem:chain-laws}(a) gives $\beta$. If $\beta(t)=0$ at some parameter, the scalar is $0$, so $X_{i+1,n}$ kills $d\,a\,j_iy=j_{i+1}x$ for every $y$; choosing $y\ne0$ gives $x\ne0$, contradicting
injectivity. (The same argument shows that the constants of the squares have no zero.)

(b) By induction on $n$, with $i=m-n$. For $n=0$ both sides are $\langle x,sy\rangle$. Let $i+n+1=m$. By \cref{lem:chain-laws}(a), (b), $d$ moves past the $n$-chain of row $i$ up to $\beta$ and the arrow after it is
adjoint up to $\kappa_0$, with $\abs{\kappa_0\beta}=\prod_{i+1<k\le m}L_{i+1,k}$. Let $j_{i+1}x'=d\,a\,j_ix$. By \cref{lem:chain-laws}(c) and the induction hypothesis for row $i+1$,
\[
  \langle X_{i,n+1}x,X_{i,n+1}sy\rangle=\kappa_0\beta\frac{w_0w_1w_n}{w_{n+1}}\cdot\kappa'\frac{w_0w_1^n}{w_n}\langle x',s(S_{i+1}\cdots S_{m-1}y)\rangle,
\]
with $\abs{\kappa'}=\prod_{i+1<r<k\le m}L_{r,k}$. By the adjoint law on the copies, $\langle x',sT'y\rangle=\langle a\,j_ix,a\,j_i(sT'y)\rangle$ for $T'=S_{i+1}\cdots S_{m-1}$, which is $w_0^{-1}C_i\langle x,s(S_iT'y)\rangle$ by hypothesis.
Collecting, the constant is $\kappa=\kappa_0\beta\kappa'C_i$, of modulus $\prod_{i<r<k\le m}L_{r,k}$, and the weights give $w_0w_1^{n+1}/w_{n+1}$.

(c) A matrix indexed by $N$ and $j+1$ copies of $T$ is block upper triangular exactly when its upper left corner, indexed by $N$ and $j$ copies, is block upper triangular and its lower left corner vanishes.
An invertible such matrix is therefore a triple: an invertible block triangular matrix of the smaller shape, an arbitrary upper right block, and an invertible last diagonal block. Hence the order for $j+1$ is that
for $j$ times $\#\GL_T(R)\,\#R^{\#T(\#N+j\#T)}$, and induction gives the formula with $k=\sum_{l<j}\#T(\#N+l\#T)$.
\end{proof}

\subsection{The triangle of theta lifts}\label{ss:theta-triangle}
For a flag $z$ and the $m$-fold twist $\vartheta$, the node $(i,n)$ of the triangle carries the space of the interval $[i+1,i+n]$: the stem and the blocks $i+1,\dots,i+n$, with signs and doubled parameter
of the grid (\cref{prop:grids}); the nodes $(i,0)$ carry the space at $(0,0)$ negated $i$ times. For $z=\mathrm{false}$ the row $i=0$ is the chain $Y_0\to\dots\to Y_m$ twisted by $\vartheta$; for
$z=\mathrm{true}$ the second chain, untwisted, has blocks of length $t-1$ and starts from $Y_0$ plus a line. The \emph{lift} $(i,n)\to(i,n+1)$ adds the block $n+i+1$: its character is the character of
lift $n+i+1$, twisted by $\vartheta^{n+i+1}$ if $z$ is false, times a power of $\upsilon$, its polynomial is the joint harmonic, and its finite datum is the point datum modulo the modulus $\mathfrak m$ of
the triangle. The \emph{descent} $(i,n+1)\to(i+1,n)$ is a transposed lift along a left pair, removing the first block; the \emph{ascent} $(i+1,n)\to(i,n+1)$ is a transposed lift along the reversed
pair, adding the first block. The \emph{weights} are the orders $N_{z,\vartheta,n}$ of the general linear group of the node $(0,n)$ modulo $\mathfrak m$. The \emph{base} is the space of forms at $(0,0)$ fixed by
the level $J_M$ (for $z$ false) or by the principal level of $\varpi^{\lceil b\rceil}$ (for $z$ true).
\lean{New.integral_neg_quotMeasure, New.formNegEquiv, New.formNegEquiv_apply_neg, New.formNegEquiv_formRep, New.Exchange.modTransposedLift_eq_sum, New.Exchange.lift_modDatum_apply, New.Exchange.IsEdgeFamily.modTransposedLift_apply, New.Exchange.IsEdgeFamily.modTransposedLift_formRep_inv_apply, New.pairWeil_flipScalar, New.oppositeChar, New.Exchange.IsEdgeFamily.exists_inner_modLift_eq_inner_modTransposedLift, New.Data.TriangleForm, New.Data.triangleRep, New.Data.triangleLift, New.Data.triangleNegEquiv, New.Data.triangleNegEquiv_succ_apply, New.Data.triangleBaseLevel, New.Data.triangleBase, New.Data.mem_triangleBase_iff, New.Data.triangleEmbedding, New.Data.triangleNegEquiv_triangleRep, New.Data.triangleBaseLevel_le_stdLevel, New.Data.triangleRep_triangleNegEquiv_of_mem_triangleBaseLevel, New.Data.levelOfSubgroup_bot_le_triangleBaseLevel, New.Data.hasLevel_triangleNegEquiv, New.Data.exists_triangleRep_triangleLift_eq_smul, New.Data.isSharp_pointDatum, New.Data.triangleFirstLift, New.Data.TriangleCoset, New.Data.triangleRallisTerm, New.Data.two_mul_card_gridIndex_zero_lt, New.Data.mem_triangleBase_of_inner_eq_inner_triangleFirstLift, New.Data.eq_zero_of_triangleFirstLift_eq_zero, New.Data.exists_hasSum_triangleRallisTerm, New.Data.exists_hasSum_inner_triangleFirstLift, New.Data.exists_flipPoly_map_conj_eq, New.Data.triangleKernel, New.Data.leftPairChar, New.Data.EdgePoly, New.Data.EdgeDatum, New.Data.IsLeftPair, New.Data.IsReversedPair, New.Data.triangleTransposedLift, New.Data.triangleReversedLift, New.Data.triangleDatumLift, New.Data.triangleLift_eq_triangleDatumLift, New.Data.triangleTransposedLift_eq_sum, New.Data.triangleReversedLift_eq_sum, New.Data.fourierDatum, New.Data.isEdgeFamily_triangleKernel, New.Data.exists_isLeftPair, New.Data.exists_isReversedPair}

\begin{proposition}[The triangle of lifts]\label{prop:theta-triangle}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (First lifts.) For $i<m$, the first lift $a$ of row $i$, read on the base, satisfies: if $\langle v,x\rangle=\langle ay,ax\rangle$ for all $x$, then $v$ lies in the base, and $v=0$ forces $y=0$; and
$N_{z,\vartheta,0}\langle ax,ay\rangle$ is a constant independent of $\vartheta$ times the Rallis series of the terms $\langle x,gy\rangle$ over the cosets of the finite points modulo those integral off $\mathfrak m$.
\item (Commutation.) In the square with nodes $(i,n+1)$, $(i,n+2)$, $(i+1,n)$, $(i+1,n+1)$, the descent with datum $\Psi$ followed by the lift, weighted by $N_n$, is $\overline{\beta(\vartheta)}^{-1}$ times the lift
followed by the descent with datum $\mathrm{next}(\Psi)$, weighted by $N_{n+2}$; for $z$ false, $\abs{\beta(\vartheta)}^2$ is the square of the ratio $\varrho_{i+1,i+n+2}(\vartheta)$ of Hecke values (below) times a constant and a
fixed power of $\Nm Q$. In the twisted triangle the adjoint form of the second commutation holds with a constant of squared modulus a constant times a fixed power of $\Nm Q$.
\item With suitable descents these data form a triangle of size $m$; for $z$ false it has square moduli $\varrho$ up to powers of $\Nm Q$.
\item For forms $x$, $y$ of level $J_M$ on $Y_0$, $\langle\iota_\vartheta x,\iota_\vartheta y\rangle=[K_0:J]\,\dim\cdot\langle ux,uy\rangle$, where $u$ is the weighted chain of row $0$ and $J$ the last level; in particular $\iota_\vartheta$ is
injective.
\end{enumerate}
\end{proposition}
\lean{New.Data.negCount_gridSigns_add, New.Data.negCount_gridSigns_add_lt, New.Data.card_gridIndex_add_card_gridIndex, New.Data.card_gridIndex_le_quotientPair_negWeight, New.Data.gridChar_mul_leftPairChar, New.Data.exists_squareLaw_triangleTransposedLift, New.Data.exists_triangleLift_triangleTransposedLift_comm, New.Data.exists_squareLaw_triangleReversedLift, New.Data.HasAbsUpToNormPower.of_norm_sq_mul_card_pow_eq_one, New.Data.exists_triangleLift_triangleReversedLift_comm, New.Data.reversalScalar, New.Data.exists_conj_modKernel_leftPair_eq, New.Data.exists_inner_triangleTransposedLift_eq, New.Data.exists_inner_triangleReversedLift_eq, New.Data.exists_triangleLift_reversalScalar_eq, New.Data.exists_inner_triangleLift_eq, New.Data.exists_triangleTransposedLift_adjoint_comm, New.Data.exists_isTriangle, New.Data.index_rangeParabolic_inl_eq, New.Data.stdLevelIndex_lastLevel_eq_prod, New.Data.triangleGLCard_false_eq_prod, New.Data.exists_stdLevelIndex_lastLevel_eq, New.Data.inner_lowerChainAtLevel, New.Data.lowerChainAtLevel_injective}

The proof rests on four lemmas: general facts on lifts with finite data, the first lift of a row, the hypotheses of the one-square identity for the squares of the triangle, and the adjoints of descents.
For a pair of spaces $(S,T)$, characters and a polynomial making an edge, and a function $\Psi$ of matrices modulo $\mathfrak m$, write $\mathrm{lift}_\Psi$ for the theta lift from $S$ to $T$ and $\mathrm{lift}^{\mathsf T}_\Psi$ for the
transposed lift from $T$ to $S$, with the finite datum $\Psi$ at $\mathfrak m$ and the vacuum elsewhere.

\begin{lemma}[Lifts with finite data]\label{lem:mod-lifts}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Integrals over the quotient of the opposite space $S^-$ are integrals over that of $S$, and forms of a parameter on $S$ and on $S^-$ correspond by a linear isometry commuting with the finite translations.
\item The lift of $y$ is the integral of $y$ against the theta kernel, and the transposed lift of a form $x$ of the conjugate type is the integral of $x$ against the kernel over the quotient of $T$; the transposed
lift of the translate of $x$ by $u^{-1}$ is the integral against the translated kernel. Both are linear in $\Psi$: the lift with datum $\Psi$ is $\sum_x\Psi(x)$ times the lift with the indicator of $x$.
\item The pair of central scalar matrices of the modulus acts on a datum by a value of the character of the pair.
\item If the polynomial $\Phi$ makes an edge from $S$ to $T$ and $\Phi'$ one from $S^-$ to $T$ with the opposite characters $(\alpha_M)^{-1}\upsilon^{\#M}$, then for every $\Psi$ there is $\Psi'$ such that the transposed lift from $T$ to $S^-$
with $\Phi'$, $\Psi'$ is the adjoint of the lift from $S$ to $T$ with $\Phi$, $\Psi$, forms on $S$ and $S^-$ being identified by (a).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The identification of the unitary groups of $S$ and $S^-$ carries rational points to rational points and Haar measure to Haar measure (\cref{lem:change-of-point}(a)); a function is a form on $S^-$ exactly when its
pull-back is a form on $S$, and the integrals defining the inner products agree. (b) is the definition of the lifts, with Fubini's theorem for the absolutely convergent integrals of forms of rapid decay
against kernels of polynomial growth, and the transposed kernel at a translated point is the translated kernel. (c) The central scalar acts on the matrices by a scalar, which the Weil representation turns into
the value of the pair character. (d) Negating $S$ conjugates the theta kernel up to a factor $c$, replacing $\Psi$ by some $\Psi_0$ and $\Phi$ by its conjugate; the conjugate polynomial is the signed transpose of
some polynomial (the signs square to $1$), and it is traded for $\Phi'$ at the cost of a factor $\kappa$, since both make edges between the same types. The adjoint of the lift is then the transposed lift
along the opposite space.
\end{proof}

\begin{lemma}[The first lift]\label{lem:first-lift}
Let $i<m$ and let $a$ be the first lift of row $i$ read on forms at $(0,0)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The index set of the node $(0,1)$ has more than twice as many elements as that of $(0,0)$, so Rallis' formula applies to $a$.
\item The point datum modulo $\mathfrak m$, with the vacuum off $\mathfrak m$, is sharp for the principal level $J$ of $\mathfrak m$, with mass the inverse of the number of matrices of its size modulo $\mathfrak m$ divided by
$N_{z,\vartheta,0}$.
\item For an integral point $u$ at $(i,0)$ there is a finite point $g$ at $(i,1)$ such that $a$ intertwines the right translations by $u$ and by $g$ up to a scalar of modulus $1$.
\item Statement (a) of \cref{prop:theta-triangle} holds.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is a count of indices: the node $(0,1)$ carries the space at $(0,0)$ and one block of length $t$ (or $t-1$), and by the choice of the parameters of the grids (\cref{prop:grids}) this block is longer
than the rank at $(0,0)$. (b) The matrix
coefficient of the point datum at an integral point $g$ is the number of matrices $x$ with the inclusion $x_0$ at both $x$ and $xg$; on the support the transpose of the inclusion is a left inverse, so $x_0g=x_0$
forces $g$ to fix the inclusion, which defines the principal level, and the character is trivial off $\mathfrak m$ because its tame part is. The mass is $\langle F,F\rangle/[K_0:J]$ with $\langle F,F\rangle$ the
inverse of the number of matrices and $[K_0:J]=N_{z,\vartheta,0}$. (c) Choose $g$ integral with reduction $u\oplus1$; the pair $(u,g)$ fixes the inclusion matrix, the support of the point datum, so it acts on the
datum through the pair character, a number of modulus one; and since the parameters at the two ends correspond, the data form an edge, so the lift intertwines. (d) \emph{The level of $v$.} Let $u$ be in the base
level and $x$ arbitrary. Then $\langle uv,ux\rangle=\langle v,x\rangle=\langle ay,ax\rangle$, and by (c) $\langle ay,a(ux)\rangle=\langle a(u^{-1}y),ax\rangle$ up to a scalar of modulus one that cancels because $u^{-1}$ fixes $y$; the reduction
of the base level onto the relevant finite group is onto, so testing against all translates gives $uv=v$. \emph{Rallis' formula.} By (a), (b), \cref{thm:B-rallis}(c) applies to the first edge of row $i$ with the point
datum, which is sharp for a level fixing the copy of $y$: the lift is injective on the base and $\langle ax,ay\rangle$ is a constant times the mass times the Rallis series. Multiplying by $N_{z,\vartheta,0}$ cancels the
factor of the mass that depends on $\vartheta$, so the constant $C$ depends only on the spaces and the real data. If $v=0$, then $\langle ay,ay\rangle=0$, so $ay=0$ and $y=0$ by injectivity.
\end{proof}

\begin{lemma}[The squares satisfy the hypotheses]\label{lem:square-hyp}
Let $i+n+1<m$ and consider the square of \cref{prop:theta-triangle}(b).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The two diagonals of the square have the same number of negative signs, and fewer than half of the signs at $(0,n+1)$, with either offset, are negative; the ranks along a row form an arithmetic
progression.
\item Let $\nu$ be the character of the quotient pair $n+1$, the quotient of the untwisted characters of lifts $j+n+1$ and $j$ (for any $j$), of weight $-c_\tau$ with $c_\tau=(n+1)\Delta$. The rank in column $n+1$
is at most $c_\tau$, and the character of the lift adding the block $n+i+2$ at an end, times the character of the left pairs of row $i$ at the complementary end, is $\nu\vartheta^{n+1}\upsilon^{\operatorname{rk}/2}$, the rank
twist of $(\nu\vartheta^{n+1})^{-1}$ ($\vartheta$ replaced by $1$ if $z$ is true).
\item For each linear form $L$, the functions $A(\xi)$ and $B(\eta)$ obtained by applying $L$ to the two composites around the square, each edge having as datum the indicator of a block of $\xi$ or $\eta$, satisfy the square
law with constant $\kappa/c$, where $\abs c^2$ is a constant times $L_*$ of $(\nu\vartheta^{n+1})^{-1}$ up to the block length $t-z$ at the places of the modulus.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The signs of the grid at a node are products of the signs of the stem and of the blocks, and comparing the parities of the exponents of $-1$ entry by entry shows that the two diagonals agree; only stem
entries can be negative, the added blocks having sign $+1$, which gives the bound. The rank of a node is the rank of the stem plus $t$ (or $t-1$) per block. (b) Written additively, the identity compares the
exponents of each basic character in the geometric progression of the lift characters; the rank bound is the comparison of the number of blocks with the weight $(n+1)\Delta$. (c) By (a), (b) the square
satisfies the hypotheses of \cref{cor:one-square}: the spaces $U_1$, $U_2$ are the nodes $(i+1,n)$, $(i,n+1)$, $A$ and $A'$ the two other corners, $N$ the common number of negative signs, $2N+2\le\operatorname{rk}W$ by the
bound on the negative signs, $\operatorname{rk}W\le2\mu+2N$ by the rank bound, and $(\nu\vartheta^{n+1})^{-1}$ is tame for the modulus of the triangle with the character $\chi_\vartheta$ of the residue ring. The upper and the lower
lift have the same character, of index $n+i+1$. The corollary gives the square law with constant $\kappa/c$ and $\abs c^2=C\,L_*(t-z)$.
\end{proof}

\begin{lemma}[Adjoints of descents]\label{lem:descent-adjoints}
In the twisted triangle, let $\Phi$ make an edge along the left pair from $(i+1,n)$ to $(i,n+1)$ and $\Phi'$ along the reversed pair, and let $\hat\Psi$ be the Fourier transform of the conjugate of $\Psi$. Let $r$ be the
central scalar matrix of the modulus at the nodes of column $n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The conjugate of the theta kernel of the left pair with datum $\Psi$ and polynomial $\Phi$ is $\tau(\vartheta)\ne0$ times the kernel from $W$ to $V$ with datum $\hat\Psi$ and the signed transpose of $\bar\Phi$, translated
by $r$, with $\abs{\tau(\vartheta)}^2$ a constant times a fixed power of $\Nm Q$.
\item The adjoint of the descent with $\Phi$ and $\Psi$ is $c(\vartheta)$ times the translation by $r^{-1}$ followed by the ascent with $\Phi'$ and $\hat\Psi$, and conversely, with $\abs{c(\vartheta)}^2$ of the same form.
\item The lift commutes with the translations by $r^{-1}$ at the two nodes up to a scalar of modulus $1$, and every form at $(i,n+1)$ has an image under the adjoint of the lift.
\item (Second commutation.) Let $x'$ be the image of $x$ under the adjoint of the lift from $(i,n+1)$ to $(i,n+2)$. The transposed lift of $x$ with $\mathrm{next}(\Psi)$, followed by the adjoint of the lift from $(i+1,n)$ to
$(i+1,n+1)$, is $\overline{\kappa(\vartheta)}$ times the transposed lift of $x'$ with $\Psi$, with $\abs{\kappa(\vartheta)}^2$ a constant times a fixed power of $\Nm Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Conjugating the theta kernel replaces the datum by the Fourier transform of its conjugate and the polynomial by the signed transpose of its conjugate (the Weil representation of the opposite pair), and moves
the point by the central scalar; the constant is a value of the Gauss sum of the finite datum, of squared modulus a power of the order of the residue ring, that is a constant times a power of $\Nm Q$.
(b) Reverse the kernel of the descent by (a) and trade the transposed polynomial for $\Phi'$ and a constant: the lift of the conjugate of $x$ along the reversed pair appears, and writing both sides as integrals and
conjugating under the integral gives the adjoint. The converse is the same with the roles exchanged, writing $\Phi'$ as the signed transpose of the conjugate of some polynomial. (c) The central pair acts on
the datum of the lift through its character (\cref{lem:mod-lifts}(c)), so the lift intertwines the two translations up to a value of that character; adjoint images exist because the spaces of forms of fixed
level are finite dimensional. (d) By (b) the first descent is a multiple of a translated ascent; the ascent commutes with the lift by the square law for the reversed pairs, which holds by \cref{lem:square-hyp}
for the reversed square with a constant $c$ independent of $\vartheta$ (the two middle spaces have equal rank, so the product of $L$-values is empty), together with \cref{prop:square-law}(c) for the Fourier
transforms, the character $\chi_\vartheta$ being primitive because the modulus is squarefree; the translations pass the lift by (c); and (b) turns the ascent back into a descent. The constants have squared moduli
constants times powers of $\Nm Q$.
\end{proof}

\begin{proof}[Proof of \cref{prop:theta-triangle}]
(a) is \cref{lem:first-lift}(d).

(b) \emph{The first commutation.} By \cref{lem:mod-lifts}(b) both finite data may be expanded in point data. By \cref{lem:square-hyp}(c), for each linear form the two composites satisfy the square law with constant $\kappa/c$,
and \cref{prop:square-law}(b) turns the sum weighted by $\Psi$ on the descent side into the sum weighted by $\mathrm{next}(\Psi)$ on the other side, the orders of the two general linear groups being the weights
$N_n$ and $N_{n+2}$ (the index types of the nodes unfold to the sum types of the square law). As this holds for every linear form, the operators agree with the factor $\kappa/c$, which is written
$\overline{\beta(\vartheta)}^{-1}$ and read as $0$ where $\beta=0$. \emph{The modulus.} For $z$ false, $\abs c^2$ is a constant times $L_*$ of $(\nu\vartheta^{n+1})^{-1}$, which by \cref{prop:moduli}(b) is a constant times $(\Nm Q)^{z^2}$ times the square of
the ratio $\varrho_{t}(\nu;\vartheta^{n+1})$, and this ratio is the quotient ratio $\varrho_{i+1,i+n+2}(\vartheta)$ by the definition of the quotient pairs. \emph{The second commutation} is \cref{lem:descent-adjoints}(d).

(c) Define the descents $d_{i,n}$ by their data, by recursion on $n$: at $n=0$ the datum makes the descent the adjoint of the first lift on the copies of the base (\cref{lem:mod-lifts}(d)), and the datum at $n+1$ is
the next datum of the datum at $n$. The squares commute up to constants by the first commutation, with the moduli of (b); the adjoint law of the squares is the second commutation in adjoint form, with constants
of modulus $1$ up to a norm power; the adjoint law on the copies holds by the choice at $n=0$. For the return to the base and the injectivity, let $a$ be the first lift and $y$ in the base, and let $v$ be the form
whose copy in row $i+1$ is $d(a(j_iy))$. Then $\langle v,x\rangle=\langle ay,ax\rangle$ for all $x$, so $v$ lies in the base and $v=0$ forces $y=0$, by \cref{lem:first-lift}(d). The relation \emph{has modulus up to a
norm power} is unital and multiplicative by \cref{prop:moduli}(a).

(d) \emph{Indices.} In $\GL(Y_1)$ over a commutative ring the block upper triangular group and the opposite parabolic of the first block have the same index, both consisting of the matrices with one vanishing
block. The index of the last level $J$ in $K_0$ is the product of the orders of $\GL(Y_m)$ over the residue fields at the chosen places and of the indices of the block upper triangular groups over the residue
fields at the places of $Q$; the weight $N_n$ is the product of the orders of the general linear group of the node $(0,n)$ over the same residue fields. Every quantity is a product over the chosen places times
a product over the places of $Q$; the factors at the chosen places do not depend on $\vartheta$, and at $w\in Q$, by \cref{thm:triangle-chains}(c) for the flag group, the count leaves a fixed power of $q_w$. Hence
\[
  [K_0:J]=C\,(\Nm Q)^k\,\delta(\vartheta)^m\,\frac{N_m}{N_0N_1^m}
\]
with $C$, $k$ independent of $\vartheta$ and $\delta(\vartheta)$ the Gram factor of the first descent pair (\cref{prop:block-sharp}(c)). \emph{The inner product.} The function of the algebraic form $\iota_\vartheta v$ is the chain
of lifts of $v$, the weights of the lifts being the indices of the principal levels, that is the orders $N_n$; the inner product of algebraic forms on $Y_m$, a sum over the classes of $J$, is $[K_0:J]$ times the
dimension of the weight times the Petersson product. This gives the formula. If $\iota_\vartheta y=0$, the chain of lifts of $y$ vanishes, and chains are injective by \cref{thm:triangle-chains}(a).
\end{proof}

\subsection{Ratios of Hecke values}\label{ss:hecke-ratios}
For a character $\nu$ of $[\U(1)]$, $s\ge1$ and a tame character $\vartheta$ with set of places $Q$, put $\varrho_s(\nu;\vartheta)=\prod_{z=1}^s\abs{L^{MQ}(z,(\nu\vartheta)^{-1})/L^M(z,\nu^{-1})}$, where $L^M$ omits the chosen places and their
conjugates and $L^{MQ}$ also the places of $Q$. For $0\le i<j\le m$ the \emph{quotient ratio} $\varrho_{i,j}(\vartheta)$ is $\varrho_t$ of the quotient of the untwisted characters of lifts $j$ and $i$ at $\vartheta^{j-i}$;
these characters $\chi_0(\upsilon^{-\Delta}\chi_M)^j$ form a geometric progression. A function $c$ of the $m$-fold twists \emph{has modulus $f$ up to a norm power} if $\abs{c(\vartheta)}^2=C(\Nm Q)^k f(\vartheta)^2$ for all
$\vartheta$, with $C$ and $k$ independent of $\vartheta$ ($C=0$ allowed).
\lean{New.Data.card_residueRing_twistModulus, New.Data.lRatioProd, New.Data.CriticalPair.L_inv, New.Data.CriticalPair.L_mul_inv, New.Data.lRatioProd_nonneg, New.Data.CriticalPair.ofReal_lRatioProd, New.Data.CriticalPair.lRatioProd_eq_prod_norm_div, New.Data.CriticalPair.lValueProd_mul_inv_eq, New.Data.CriticalPair.lRatioProd_one_pow, New.Data.HasAbsUpToNormPower, New.Data.HasAbsUpToNormPower.mul, New.Data.HasAbsUpToNormPower.of_norm_sq_eq_mul_card_zpow, New.Data.HasAbsUpToNormPower.one, New.Data.HasAbsUpToNormPower.const, New.Data.HasAbsUpToNormPower.inv, New.Data.HasAbsUpToNormPower.prod, New.Data.HasAbsUpToNormPower.exists_norm_div_eq, New.Data.CriticalPair.hasAbsUpToNormPower_of_norm_sq_eq_lValueProd, New.Data.IsRamifiedRatio, New.Data.HasSmallRatios.heightLe_inv_rpow_mul_prod, New.Data.IsRamifiedRatio.nonneg, New.Data.IsRamifiedRatio.apply_one, New.Data.quotientPair, New.Data.quotientPair_character, New.Data.isRamified_quotientPair, New.Data.quotientRatio, New.Data.quotientRatio_add_eq_lRatioProd, New.Data.isRamifiedRatio_quotientRatio, New.Data.isPrimitiveMulChar_of_isTameFor, New.Data.CriticalPair.isTameFor_mul, New.Data.CriticalPair.isTameFor_mul_inv, New.Data.CriticalPair.lValueProd_mul_zpow_eq, New.Data.CriticalPair.isTameFor_mul_and_lValueProd_eq, New.Data.CriticalPair.isTameFor_inv_mul_pow}

\begin{proposition}[Moduli]\label{prop:moduli}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The relation \emph{has modulus $f$ up to a norm power} is unital and multiplicative and closed under finite products. If $f\ge0$, $f(1)=1$ and $c(1)\ne0$, then $\abs{c(\vartheta)/c(1)}=(\Nm Q)^{e/2}f(\vartheta)$ for an
integer $e$.
\item Let $p=(\nu,z)$ be a ramified pair (\cref{def:critical-pair}) and $\xi$ a twist, $\mathfrak m=\varpi^eQ$ with $e\ne0$. Then $\nu\xi$ and its inverse are tame for $\mathfrak m$, and for both $L_*$ is that of $\nu$ at the chosen
places times $(\Nm Q)^{z^2}$ and the square of $\varrho_z(\nu;\xi)$.
\item $\varrho_{i,j}$ is a ramified ratio for $i<j\le m$; $\prod_{i<j}\varrho_{i,j}(1)=1$ and the product is nonnegative.
\end{enumerate}
\end{proposition}

Here a function $F$ of the twist is a \emph{ramified ratio} if for a fixed $1\le n\le m$ and a ramified pair $(\nu,z)$ one has $F(\vartheta)=\varrho_z(\nu;\vartheta^n)$ for all $\vartheta$.

\begin{proof}
\looseness=-1 (a) \emph{Unital and multiplicative.} The constant $1$ has modulus $1$ with $C=1$, $k=0$; if $\abs c^2=C(\Nm Q)^kf^2$ and $\abs{c'}^2=C'(\Nm Q)^{k'}f'^2$, then $\abs{cc'}^2=CC'(\Nm Q)^{k+k'}(ff')^2$; constants have modulus $1$ and
inverses have the inverse modulus when $C\ne0$; finite products follow by induction. A function whose squared modulus is a constant times a power of the order of the residue ring of $\varpi^eQ$ has modulus $1$ up to a
norm power, because that order is $(\prod_{w\in M}q_w)^e\Nm Q$, the first factor being independent of $\vartheta$. \emph{The normalised value.} At the trivial twist $Q$ is empty and $f(1)=1$, so $\abs{c(1)}^2=C$, and
$C\ne0$; dividing, $\abs{c(\vartheta)/c(1)}^2=(\Nm Q)^kf(\vartheta)^2$, and as $f\ge0$ the square root is $(\Nm Q)^{k/2}f(\vartheta)$; take $e=k$.

(b) \emph{Tameness.} The tame part of $\nu$ is nontrivial exactly at the chosen places and that of $\xi$ exactly at the places of $Q$, and these sets are disjoint; so the tame part of $\nu\xi$ is nontrivial exactly at
the places of $\mathfrak m$ (here $e\ne0$ is used), and its character on $\OO_E/\mathfrak m$ is the product of the local characters. The weight of $\nu\xi$ is that of $\nu$, $\xi$ having weight $0$. The inverse is tame with
the inverse character and the opposite weight. For the squarefree modulus $\varpi Q$ the character is primitive: if $a\ne0$, some residue of $a$ is nonzero, say at $w$, and the local character is nontrivial at
some unit $x$; by the Chinese remainder theorem choose $c$ with $1+ca$ equal to $x$ at $w$ and to $1$ at the other places. \emph{The $L$-values.} A character of $[\U(1)]$ and its inverse have the same partial
$L$-function, the base changes differing by the conjugation, which permutes the places; so $\abs{L^{MQ}(i,(\nu\xi)^{\pm1})}=\abs{L^M(i,\nu^{\pm1})}\varrho_{(i)}$ with $\varrho_{(i)}$ the $i$-th factor of $\varrho_z(\nu;\xi)$, and the
places of $\mathfrak m$ are the chosen places and those of $Q$, so the norm factor of $L_*$ is $(\prod_{w\in M}q_w)^{z^2}(\Nm Q)^{z^2}$. Multiplying the squares of the factors for $1\le i\le z$ gives the claim.

(c) The quotient pair of index $n=j-i$ is the pair of the character $(\upsilon^{-\Delta}\chi_M)^n$ and the integer $t$; its tame part $\chi_M^n$ is nontrivial exactly at the chosen places because $1\le n\le m$, and since
the untwisted lift characters form a geometric progression, $\varrho_{i,j}(\vartheta)=\varrho_t(\nu_n;\vartheta^n)$. At the trivial twist each factor is $L/L$ with $L\ne0$ (no zero on $[1,\infty)$, \cref{thm:B-tower}(a)), so the
product is $1$; each factor is a quotient of absolute values, so the product is nonnegative.
\end{proof}

\subsection{The norm of the chain and the factorisation}\label{ss:chain-norm}
For $1\le j\le m$ let $Z_j(\vartheta^j)=\det(u^*u)$ for the $j$-th single lift $u=\Theta_{j,\vartheta^j}$ restricted to the good forms on $W_j$ (the \emph{lift volume}), and $Z(\vartheta)=\det(\Theta_\vartheta^*\Theta_\vartheta)$ on the target (the
\emph{chain volume}). Let $R_\vartheta$ be the product, in the order $j=1,\dots,m$, of the Rallis series of the $j$-th lift at $\vartheta^j$, acting on the target as spherical Hecke operators.
\lean{New.normDet_sq_eq_pow_mul_det, New.Data.liftDeterminant, New.Data.normDet_goodLift_sq_pos, New.Data.liftDeterminant_pos, New.Data.Θ, New.Data.chainDeterminant, New.Data.chainDeterminant_pos, New.Data.exists_normDet_goodLift_sq_eq, New.Data.rallisProduct, New.Data.exists_inner_weightedChain_eq, New.Data.exists_inner_chain_eq, New.Data.isRamifiedRatio_of_mem_sigma, New.Data.card_sigma_Ioc_le, New.Data.prod_quotientRatio_one, New.Data.prod_quotientRatio_nonneg, New.Data.HasAbsUpToNormPower.exists_norm_div_eq_mul_prod_quotientRatio, New.Data.exists_adjoint_chain_comp_eq_smul_rallisProduct, New.Data.exists_chainDeterminant_eq_pow_mul_prod_liftDeterminant, New.Data.exists_div_chainDeterminant_one_eq, New.Data.exists_chainDeterminant_pos_and_div_chainDeterminant_one_eq, New.Data.HasSmallRatios.heightLe_inv_rpow_mul_prod_quotientRatio, New.Data.range_tupleIdem_le, New.Data.singleLift_asAlgebraHom, New.Data.range_goodLift_le}

\begin{lemma}[Volumes]\label{lem:volumes}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $U$, $V$ be inner product spaces of finite dimension, $u\colon U\to V$ linear, and $S$ an endomorphism of $U$ such that $\langle ux,uy\rangle=a\langle x,Sy\rangle$ for all $x$, $y$.
Then $\det(u^*u)=a^{\dim U}\det S$.
\item For $1\le j\le m$ there is $A_j\ne0$ such that for every tame $\vartheta$
\[
  Z_j(\vartheta^j)=(A_jc_Q)^{\dimT}\det R_{j,\vartheta^j},
\]
where the determinant is that of the Rallis series of the $j$-th lift on the target forms; and $Z_j(\vartheta^j)>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The hypothesis says $u^*u=aS$; take determinants. (b) By \cref{thm:norm-one-lift}(c) the Gram operator of the $j$-th lift on the forms of level $J_M$ is $c_jc_QR_{j,\vartheta^j}$, and on the good forms, which are
stable, the same holds; (a) gives $Z_j=(c_jc_Q)^{d}\det R_{j,\vartheta^j}$, with $d$ the dimension of the good forms of $W_j$. The good forms on $W_j$ and on $Y_0$ correspond with the same Hecke eigenvalues (\cref{thm:equal-multiplicities}), and
the Rallis series acts on both by the same spherical Hecke operator, so its determinant is the same on the two spaces and the dimensions agree: $d=\dimT$, and $A_j=c_j$. Positivity is the injectivity of the lift (\cref{thm:norm-one-lift}(a)).
\end{proof}

\begin{lemma}[Gram form of the chain]\label{lem:chain-gram}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are $\kappa(\vartheta)$ with modulus $\prod_{1\le i<j\le m}\varrho_{i,j}$ up to a norm power such that on the target forms the Gram form of the weighted chain $u$ of row $0$ of the twisted triangle is
\[
  \langle ux,uy\rangle=\kappa(\vartheta)\,\frac{N_0N_1^m}{N_m}\,\#M_\vartheta^{-m}\,\langle x,R_\vartheta y\rangle,
\]
with $\#M_\vartheta$ the number of matrices indexed by $Y_1\times Y_0$ modulo $\varpi Q$.
\item There are numbers $c(\vartheta)$ of modulus $\prod_{i<j}\varrho_{i,j}$ up to a norm power with $\langle\Theta_\vartheta x,\Theta_\vartheta y\rangle=c(\vartheta)c_Q^m\langle x,R_\vartheta y\rangle$ for all target forms $x$, $y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{prop:theta-triangle}(a), for the first lift $a$ of row $i$, $N_0\langle ax,ay\rangle$ is a constant $C_i$ times the Rallis series, that is $C_i\#M_\vartheta^{-1}\langle x,R_{i+1,\vartheta^{i+1}}y\rangle$ on the base: the
node $(i,1)$ carries the space of lift $i+1$, the Rallis terms are divided by the number of matrices of the point datum, and on target forms the series is the spherical Hecke operator $R_{i+1,\vartheta^{i+1}}$. Put
$S_i=C_i\#M_\vartheta^{-1}R_{i+1,\vartheta^{i+1}}$; the hypothesis of \cref{thm:triangle-chains}(b) holds with the constants $1$, and $s$ the inclusion of the target forms in the base. The triangle has square moduli
$\varrho_{i,j}$ up to norm powers (\cref{prop:theta-triangle}(c)), so \cref{thm:triangle-chains}(b) for $i=0$, $n=m$ gives the formula with $\kappa$ of modulus $\prod_{0<r<k\le m}\varrho_{r,k}$ times the constant
$\prod C_i$, which is free of $\vartheta$.

(b) By \cref{prop:theta-triangle}(d), $\langle\Theta_\vartheta x,\Theta_\vartheta y\rangle=[K_0:J]\dim\langle ux,uy\rangle$, and by the proof of (d), $[K_0:J]=C(\Nm Q)^k\delta(\vartheta)^mN_m/(N_0N_1^m)$. The orders $N_n$ cancel against those of (a),
leaving $C(\Nm Q)^k\dim\,\kappa(\vartheta)(\delta(\vartheta)/\#M_\vartheta)^m$. By \cref{prop:block-sharp}(c), $\delta(\vartheta)/\#M_\vartheta=c_Mc_Q$, with $c_M\ne0$ independent of $\vartheta$ (the chosen places and the ranks do not depend
on $\vartheta$). Hence $c(\vartheta)=C\dim\,c_M^m(\Nm Q)^k\kappa(\vartheta)$, whose modulus is $\prod\varrho_{i,j}$ up to a norm power by \cref{prop:moduli}(a).
\end{proof}

\begin{theorem}[Norm of the chain]\label{thm:chain-norm}
There are $C>0$, an integer $e$ and numbers $c(\vartheta)$ such that for every $m$-fold twist $\vartheta$
\[
  \abs{c(\vartheta)}=C(\Nm Q)^{e/2}\prod_{1\le i<j\le m}\varrho_{i,j}(\vartheta),\qquad\Theta_\vartheta^*\Theta_\vartheta=c(\vartheta)\,c_Q^m\,R_\vartheta\quad\text{on }\mathcal T.
\]
\end{theorem}

\begin{theorem}[Factorisation of the volume]\label{thm:factorisation}
The volumes $Z(\vartheta)$ and $Z_j(\vartheta^j)$ are positive, and there is an integer $e$ such that for every $m$-fold twist $\vartheta$
\[
  \frac{Z(\vartheta)}{Z(1)}=\Bigl((\Nm Q)^{e/2}\prod_{1\le i<j\le m}\varrho_{i,j}(\vartheta)\Bigr)^{\dimT}\prod_{j=1}^m\frac{Z_j(\vartheta^j)}{Z_j(1)}.
\]
Put $s(\vartheta)=(\Nm Q)^{e/2}\prod_{i<j}\varrho_{i,j}(\vartheta)$. If a family of twists $\xi_\iota$ has small ratios (\cref{def:small-ratios}), the family $s(\xi_\iota)^{-1}$ has height at most
$m^2tx_1$.
\end{theorem}

\begin{proof}[Proof of \cref{thm:chain-norm,thm:factorisation}]
\emph{The norm of the chain.} \Cref{lem:chain-gram}(b) gives $c(\vartheta)$ with $\Theta_\vartheta^*\Theta_\vartheta=c(\vartheta)c_Q^mR_\vartheta$ on $\mathcal T$, the Gram form determining the operator. If $c(1)\ne0$, \cref{prop:moduli}(a), with
$f=\prod_{i<j}\varrho_{i,j}\ge0$ and $f(1)=1$ (\cref{prop:moduli}(c)), gives $\abs{c(\vartheta)}=\abs{c(1)}(\Nm Q)^{e/2}f(\vartheta)$, and $C=\abs{c(1)}>0$. If $c(1)=0$, then $\Theta_1^*\Theta_1=0$, so $\Theta_1=0$, and as
$\Theta_1$ is injective (\cref{prop:theta-triangle}(d)) the target is $0$; then any numbers serve, for instance $c(\vartheta)=f(\vartheta)$ with $C=1$, $e=0$.

\emph{Positivity.} $Z(\vartheta)=\det(\Theta_\vartheta^*\Theta_\vartheta)$ is the square of the norm of the determinant of an injective map (\cref{prop:theta-triangle}(d)), hence positive; $Z_j>0$ by \cref{lem:volumes}(b).

\emph{The factorisation.} By \cref{lem:volumes}(a) and \cref{thm:chain-norm},
\[
  Z(\vartheta)=(c(\vartheta)c_Q^m)^{\dimT}\det R_\vartheta,\qquad\det R_\vartheta=\prod_{j=1}^m\det R_{j,\vartheta^j},
\]
the determinant of a product being the product of the determinants. By \cref{lem:volumes}(b) each $\det R_{j,\vartheta^j}$ is $Z_j(\vartheta^j)/(A_jc_Q)^{\dimT}$; the powers $\vartheta^j$ have the same modulus $Q$ as $\vartheta$, hence the same $c_Q$. Hence
\[
  Z(\vartheta)=c(\vartheta)^{\dimT}\prod_{j=1}^m\frac{Z_j(\vartheta^j)}{A_j^{\dimT}},
\]
the factors $c_Q$ cancelling. Divide by the same identity at $\vartheta=1$, where $Q$ is empty: the $A_j$ cancel, and $(c(\vartheta)/c(1))^{\dimT}$ is a positive real number, being a quotient of positive numbers by
positive numbers; so it is its modulus $\bigl((\Nm Q)^{e/2}\prod\varrho_{i,j}(\vartheta)\bigr)^{\dimT}$.

\emph{The height.} By \cref{prop:moduli}(c) each $\varrho_{i,j}$ is a ramified ratio, a product of at most $t$ ratios of $L$-values of a ramified pair at a power $\xi_\iota^n$, $1\le n\le m$; for a family with small ratios
the inverse of each such ratio has height at most $x_1$ (\cref{def:small-ratios}), so the inverse of $\varrho_{i,j}(\xi_\iota)$ has height at most $tx_1$. There are at most $m^2$ pairs $i<j$. The norm $\Nm Q$ is prime to the
prime of $\iota$, so its power does not raise the height. Heights add over products, which gives $m^2tx_1$.
\end{proof}

\begin{proposition}[The range of the lift on good forms]\label{prop:range-good-lift}
For a tame $\vartheta$ and $1\le j\le m$, the range of the lift on good forms is spanned by the lifts of good Hecke eigenforms whose lifts lie in the range of the idempotent of one good tuple family.
\end{proposition}

\begin{proof}
\emph{The idempotents.} Let the group algebra of the product of the finite groups $\GL_r$ at the chosen places act on a space of forms. The idempotent of a good tuple family is its product with the central idempotent
$e_0$, the sum of the idempotents of all good tuple families (\cref{prop:e0}), so its range lies in that of $e_0$. \emph{Equivariance.} The lift commutes with the group algebra: both sides of the identity are sums
over the group, and the lift commutes with each group element (\cref{thm:norm-one-lift}(d)), the element acting on the forms of $W_j$ by translation and on those of the larger space of the descent pair by the
action $\rho$. \emph{Spanning.} Good forms are the values of $e_0$, and Hecke eigenforms span the forms of principal level (\cref{prop:hecke-eigen}(b)), so it suffices to treat $e_0y$ with $y$ an eigenform. Split $e_0$ into
the idempotents of the good tuple families: each piece of $y$ is again a good eigenform, since the idempotents commute with the Hecke operators, and by equivariance its lift lies in the range of the same
idempotent.
\end{proof}

\section{Auxiliary forms}\label{sec:auxiliary}

\Cref{thm:twist-for-each-prime} needs, besides the family $y$ under study, auxiliary forms $z_i$ completing it to a basis, whose twisted lifts become integral
after multiplication by a scalar $\gamma(\xi)$ of controlled size, and whose untwisted lifts are short. This section constructs them (\cref{thm:auxiliary-forms}).
The idea is to read the values of the chain $\Theta_\vartheta y$ through periods of forms on two grids of spaces, and to move these periods along paths through the
grids, turn by turn, from the \emph{first path}, along which the periods compute the pairing with $\Theta_\vartheta$, to the \emph{last path}, along which all spaces
are definite and the periods are finite sums with explicit denominators and sizes. Each turn is an exchange on one square of a grid, whose constant is a ratio of
Hecke values; there are $m^2$ turns.

\subsection{Moves, paths and path data}\label{ss:paths}
The two grids $Y^a_b$ and $\tilde Y^b_a$, $0\le a,b\le m$, are those of \cref{ss:grids}; a \emph{node} is a triple $(z,a,b)$. Fix an $m$-fold twist $\vartheta$ with set of places $Q$, let $\varpi=\pi_M$ and
$\mathfrak b=\varpi^{\lceil b\rceil}$, and let the \emph{grid modulus} be $\mathfrak m=\mathfrak bQ$. An \emph{edge tuple} is a matrix modulo $\mathfrak m$ for each pair of adjacent nodes. The \emph{lift move}
$(a,b)\to(a+1,b)$ in grid $z$ is the theta lift with the character of the horizontal edge of index $a$, the joint harmonic of the two nodes at infinity and the indicator of a matrix modulo $\mathfrak m$ at the
finite places; the \emph{transposed move} $(a,b+1)\to(a,b)$ is the transposed lift with the character of the vertical edge, which carries $\vartheta^{b+1}$. The character of an edge of index $l$ is
$\mu_{l+1}\vartheta^{l+1}\upsilon^{\lfloor N/2\rfloor}$ (vertical) or $\mu_{l+1}\upsilon^{\lceil N/2\rceil}$ (horizontal), with $\mu_{l+1}$ the untwisted character of lift $l+1$ and $N$ the rank of the end.
In grid $Y$ conjugate forms move; in grid $\tilde Y$ forms move.
\lean{New.Data.instNeZeroNatB, New.Data.gridLevelGen, New.Data.gridModulus, New.Data.gridModulus_one_ideal, New.Data.triangleTwist, New.Data.triangleExponent, New.Data.instNeZeroTriangleExponent, New.Data.triangleModulus, New.Data.triangleModulus_false, New.Data.triangleModulus_true, New.Data.gridModulus_ideal_le_triangleModulus_ideal, New.Data.reduceToTriangle, New.Data.piM_dvd_gridLevelGen, New.Data.gridSpace, New.Data.gridKernel, New.Data.GridForm, New.Data.gridChar, New.Data.gridChar_true, New.Data.gridChar_false, New.Data.gridTamePart, New.Data.triangleGLCard, New.Data.GridNode, New.Data.NodeIndex, New.Data.nodeLevel, New.Data.levelIndex, New.Data.gridLevelForms, New.Data.isConjKernelPair_gridKernel, New.Data.gridChar_hasWeight, New.Data.isEdgeFamily_grid_succ_left, New.Data.isEdgeFamily_grid_succ_right, New.Data.gridSpace_diag, New.Data.gridSpace_subdiag, New.Data.pointTransposedLift, New.Data.transposedChain, New.Data.transposedChain_of_lt, New.Data.transposedChain_self, New.Data.transposedMove, New.Data.liftMove, New.Data.gridChar_det, New.Data.levelIndex_eq_card_GL_untwisted, New.IsSumOfRootsOfUnity, New.IsSumOfRootsOfUnity.zero, New.IsSumOfRootsOfUnity.of_isOfFinOrder, New.IsSumOfRootsOfUnity.mul_left, New.IsSumOfRootsOfUnity.sum, New.IsSumOfRootsOfUnity.mul_mem_nsmul, New.Data.EdgeTuple, New.Data.NodeFamily, New.Data.IsVerticalEdge, New.Data.edgeChar, New.Data.tuplesOn, New.Data.edgeMatrixCountBound, New.Data.vectorCountBound, New.Data.IsAdmissibleFamily, New.Data.tupleAction, New.Data.edgeCharProd, New.Data.IsPathDatum, New.Data.IsPathDatum.mono, New.Data.edgeCharProd_mul, New.Data.isOfFinOrder_edgeCharProd, New.Data.tupleAction_mul, New.Data.tupleAction_one, New.Data.mem_tuplesOn, New.Data.tuplesOn_empty, New.Data.sum_tuplesOn_insert, New.Data.sum_tuplesOn_tupleAction, New.Data.IsPathDatum.sum_tupleAction, New.Data.card_matrix_le_edgeMatrixCountBound, New.Data.card_tuplesOn_le, New.Data.columnEdge, New.Data.rowEdge, New.GridPath.formMap, New.GridPath.edges_append, New.GridPath.formMap_append, New.GridPath.formMap_congr, New.GridPath.eq_and_le_of_mem_edges, New.GridPath.card_edges_le, New.TwoGridPath.edges, New.Data.card_tuplesOn_edges_le, New.Data.PeriodTriple, New.Data.gridPeriod, New.Data.IsProportional}

The \emph{triangle modulus} of grid $z$ is $\mathfrak m_0=\varpi Q$ for $z$ false and $\mathfrak b$ for $z$ true; it divides $\mathfrak m$, and it is the modulus of the point data along the first columns. The \emph{level}
of a node is a subgroup of the invertible matrices modulo $\mathfrak m$: trivial at the nodes $Y_b=Y^0_b$ and the kernel of reduction modulo $\mathfrak b$ elsewhere. A \emph{node family} is an invertible matrix $g_q$
modulo $\mathfrak m$ at each node $q$; it acts on edge tuples by $S(p,q)\mapsto g_q^{-1}S(p,q)g_p$, and the \emph{edge character product} of a family on a set $w$ of edges is the product over the edges $(p,q)\in w$ of their
characters at $\det g_q/\det g_p$. A family is \emph{admissible} if at the two ends $Y^0_m$ and $\tilde Y^m_0$ it lies in the level of the node, and at each $\tilde Y^a_a$ it is $g\oplus1$ for its member $g$ at $Y^a_a$. A
complex number is a \emph{sum of at most $N$ roots of unity} if it is $\sum_{i\le N}\zeta_i$ with each $\zeta_i$ a root of unity or $0$.

\begin{lemma}[Tuples and data]\label{lem:tuples}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Sums of at most $N$ roots of unity are closed under multiplication by roots of unity, and a sum over a finite set $X$ of such numbers is a sum of at most $\#X\cdot N$ roots of unity.
\item The action on tuples is a right action, the edge character product is multiplicative in the family, and its values are roots of unity. A sum over the tuples supported on $w$ does not change when the
tuples are moved by a family; for a path datum $\Psi$ on $w$ and an admissible $g$, $\sum_S\Psi(S)f(gS)$ is the edge character product of $g$ times $\sum_S\Psi(S)f(S)$.
\item The number of matrices of an edge between nodes with indices at most $m$ is at most $N_{\mathfrak m}=\#(\OO_E/\mathfrak m)^{(2n_m)^2}$, and a path through the two grids has at most $2m$ edges; so at most $N_{\mathfrak m}^{2m}$
tuples are supported on it.
\item The map along a path is the composite of the moves by the matrices of its edges, a transposed move where the second index drops and a lift move where the first grows; it depends only on the matrices of
its edges and is multiplicative under concatenation of paths.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A root of unity times a root of unity is a root of unity, and sums concatenate. (b) $(gh)S=h(gS)$ by associativity of matrix multiplication, and the edge character product of $gh$ is the product by the
multiplicativity of the characters; the characters of the edges are of finite order on the residue ring, so their values are roots of unity. Moving by a family is a bijection of the tuples supported on $w$, which
gives the invariance of the sum; for a path datum, $\Psi(g^{-1}S)$ is $\Psi(S)$ times the inverse of the character product, and substituting $S\mapsto gS$ gives the formula. (c) The ranks of the nodes with indices at
most $m$ are at most $2n_m$; each step of a path changes one index by one, and the indices run from $0$ to $m$. (d) is the definition, with the composites associated.
\end{proof}

A \emph{path through the two grids} goes from $(m,0)$ to $(0,m)$ by steps up or left and meets the diagonal once, at $(l,l)$; its first half lies in grid $\tilde Y$ and its second half in grid $Y$, and both
halves are recorded as paths from $(0,m)$ to $(l,l)$. The \emph{first path} is the pair of first columns, through $(0,0)$; the \emph{last path} goes through $(m,m)$. A \emph{turn} replaces a node $(i,j)$ by
$(i+1,j+1)$. A \emph{path datum} on a set $w$ of edges is a function $\Psi$ of the edge tuples that depends only on the matrices at $w$, is fixed by the admissible families of invertible matrices at the nodes
up to the characters of the edges, vanishes unless the vertical edges carry left invertible matrices, and has as values sums of at most $N$ roots of unity. The \emph{period} of $\Psi$ on a path $\Gamma$ at a
real point $g$ of $\U(\tilde Y^l_l)$ is, for a twist, a conjugate form $y'$ on $Y_m$ and a form $\varphi$ on $\tilde Y^m_0$, the sum over the tuples $S$ of $\Psi(S)$ times the pairing at $g$ of the images of $y'$ and
$\varphi$ along the two halves. Write $\Psi\propto\Xi$ if at every real point the period of $\Psi$ is a multiple of $\Xi$ by a number that depends neither on the twist nor on the forms; a pair of paths
$(\Gamma',\Gamma)$ \emph{transfers periods} with bound $k$ and constants $c(\vartheta)$ if path data $\Psi'$ on $\Gamma'$ give path data $\Psi$ on $\Gamma$ with the root of unity bound multiplied by $k$, and $\Psi\propto\Xi$
implies $\Psi'\propto\Xi/c$.
\lean{New.GridPath.append, New.GridPath.column, New.GridPath.row, New.GridPath.column_self, New.GridPath.column_of_lt, New.GridPath.le_and_le, New.GridPath.eq_row, New.GridPath.squares_append, New.GridPath.bounds_of_mem_squares, New.GridPath.squares_row, New.GridPath.notMem_squares_down_right_append, New.GridPath.squares_right_down_append, New.GridPath.exists_corner_or_eq_down_or_eq, New.TwoGridPath, New.TwoGridPath.first, New.TwoGridPath.last, New.TwoGridPath.mem_squares, New.TwoGridPath.diagonalIndex_le, New.TwoGridPath.squares_subset, New.TwoGridPath.squares_first, New.TwoGridPath.squares_last, New.TwoGridPath.Turn.squares_eq, New.TwoGridPath.Turn.mem_product, New.TwoGridPath.Turn.exists_corner_of_lt, New.TwoGridPath.Turn.exists_half_true_eq_of_gt, New.TwoGridPath.Turn.exists_eq_down_and_eq_right, New.TwoGridPath.exists_turn, New.TwoGridPath.turn_induction}

The pairing at the diagonal node is the \emph{diagonal period}: for a conjugate form $y$ on $Y^j_j$ and a form $\varphi$ on $\tilde Y^j_j=Y^j_j\oplus E\tilde e_j$, the integral over $[\U(Y^j_j)]$ of $y(h)\varphi((h\oplus u^j)g)$, where $u$ is the
\emph{flip scalar} $\bar t/t$ of $\U(1)$, $t$ a fixed idele generating $\mathfrak m$ times a fixed idele of the Weil data. A monotone path in one grid from $(a_0,b_0)$ to $(a,b)$ is a word in the steps \emph{down}
$(a,b+1)\to(a,b)$ and \emph{right} $(a,b)\to(a+1,b)$; its \emph{squares} are the unit squares between it and the first column, named by their lower left corners: a step down from $(a,b+1)$ contributes the $(i,b)$
with $i<a$. The squares of a path through the two grids are those of its half in $Y$, the mirror images of those of its half in $\tilde Y$, and the $(i,j)$ with $i,j$ below the diagonal index.

\begin{lemma}[Paths and turns]\label{lem:paths}
Every path other than the last has a turn; a turn at $(i,j)$ has $i,j<m$; for $i<j$ it takes place in the half in grid $Y$, for $j<i$ in the half in grid $\tilde Y$, and for $i=j$ on the diagonal. A
property that holds for the last path and the empty set, and passes from $\Gamma'$ and $T$ to $\Gamma$ and $T\cup\{s\}$ for every turn at $s\notin T$ from $\Gamma$ to $\Gamma'$, holds for the first path and the set of
all $(i,j)$ with $i,j<m$. Period transfers compose, the bounds and constants multiplying.
\end{lemma}

\begin{proof}
\emph{Monotone paths.} Along a monotone path the first index does not fall and the second does not grow, and the only path from $(0,m)$ to $(a,m)$ is the one along the row $m$, which has no squares. The squares
of a concatenation are the union of those of the parts, and a square of a path from $(a_0,b_0)$ to $(a,b)$ lies left of the column $a$ and between the rows $b$ and $b_0$. If a path comes down to $(i,j)$ and leaves
to the right, the square at $(i,j)$ is not among its squares; if it passes through $(i+1,j+1)$ instead of $(i,j)$, its squares gain exactly that square. Every monotone path has a corner $(i,j)$ (down then right),
or ends with a step down, or has no step down.

\emph{Existence of a turn.} Let $\Gamma$ be a path other than the last, with diagonal index $l$. If one of its halves has a corner $(a,b)$ with $b>a$ in grid $Y$, or the mirror image of one in grid $\tilde Y$, that corner
is a turn off the diagonal. Otherwise both halves have no corners; below the last row (that is, if $l<m$) both end with a step down to $(l,l)$, and replacing these two steps by the steps right to $(l+1,l+1)$ is a
turn on the diagonal. If $l=m$, both halves run along the row $m$, and $\Gamma$ is the last path.

\emph{Location and bounds.} By the description of the squares, a turn at $(i,j)$ adds the square at $(i,j)$, which lies between the first and the last path, so $i,j<m$. A turn at a corner $(a,b)$ of the half in $Y$
has $a<b$, the half staying above the diagonal; a turn in the half in $\tilde Y$ is recorded with exchanged indices, so it has $j<i$; and a turn on the diagonal replaces $(j,j)$ by $(j+1,j+1)$.

\emph{Induction.} The first path has no squares and the last has all $m^2$ squares $(i,j)$, $i,j<m$. For a turn at $s$ from $\Gamma$ to $\Gamma'$, $s$ is not a square of $\Gamma$ and the squares of $\Gamma'$ are those of $\Gamma$
together with $s$. Induct on the number of squares between $\Gamma$ and the last path, carrying along the set $T$ of squares of $\Gamma'$ not in the first path: for the last path this set is empty, and each turn
backwards adds its square. At the first path the set is all of $\{0,\dots,m-1\}^2$.

\emph{Transitivity.} If $(\Gamma'',\Gamma')$ transfers with bound $k'$ and constants $c'$ and $(\Gamma',\Gamma)$ with $k$ and $c$, then path data on $\Gamma''$ give data on $\Gamma'$ and then on $\Gamma$ with the bound multiplied by $k'k$,
and $\Psi\propto\Xi$ gives $\Psi'\propto\Xi/c$ and then $\Psi''\propto\Xi/(cc')$. A transfer with bound $k$ is one with every larger bound, by \cref{lem:tuples}(a).
\end{proof}

\subsection{The first path}\label{ss:first-path}
The \emph{flat chain} $\Theta^\flat$ is the composite of the $m$ transposed point lifts in grid $\tilde Y$ from $\tilde Y^m_0$ to $\tilde Y^0_0=Y_0\oplus E\tilde e_0$, at the trivial twist. A \emph{flat restriction} at a real point $g$ of
$\U(\tilde Y^0_0)$ is a linear map $r$ from the forms of level $\mathfrak b$ on $\tilde Y^m_0$ to forms on $Y_0$ such that every form $y$ on $Y_0$ of level $\varpi Q$ has the same Petersson product with $r\varphi$ as with
$h\mapsto(\Theta^\flat\varphi)(hg)$.
\lean{New.Data.abs_targetParameter_sub_lowestKType_le_and_eq, New.Data.exists_isSteep, New.Space.hasSum_integral_translates, New.Exchange.translatedCoeff, New.Exchange.sliceConst, New.Exchange.norm_dsCoeff_translate_le, New.Exchange.integrable_translatedCoeff_and_integral_norm_le, New.G.inlLine, New.G.inlLine_snd_mem_principalLevel_iff, New.Space.IsLastColumn, New.Space.exists_isLastColumn, New.Space.IsLastColumn.inv_mul_mem_range, New.Space.IsLastColumn.le_norm_archCoords_sub, New.Space.IsLastColumn.norm_archCoords_one_le, New.Space.IsLastColumn.norm_archCoords_le, New.Space.tsum_eq_tsum_cosets, New.Space.hasSum_integral_of_summable_integral_norm, New.Exchange.integrable_mul_indicator, New.Exchange.integral_norm_mul_indicator, New.Exchange.integral_mul_indicator_mul_eq_smul_realConv, New.Exchange.poincareKernel, New.Exchange.poincareKernel_mul_inlLine, New.Exchange.integral_norm_poincareKernel_le, New.Exchange.tsum_div_norm_pow_le_of_separated, New.Exchange.norm_poincare_period_sub_le}
\lean{New.Exchange.norm_prod_conj_dsCoeff_inv_mul_sub_le, New.Exchange.HasDeepLevelSizes, New.Exchange.HasDeepLevelSizes.sixteen_le, New.Exchange.HasDeepLevelSizes.beta_le_m, New.Exchange.HasDeepLevelSizes.pow_places_le_div, New.Exchange.HasDeepLevelSizes.sq_le_pow_mul_firstMinimum, New.Exchange.typeKernelMajorant, New.Exchange.integral_typeKernelMajorant_le, New.Exchange.norm_typeKernel_inv_mul_sub_le, New.Exchange.norm_le_half_of_firstMinimum_lt, New.Exchange.poincare_period_translatedCoeff_eq_zero, New.Exchange.norm_realConv_translatedCoeff_le, New.Exchange.norm_dsKernel_mul_pow_le, New.Exchange.integral_translatedCoeff_mul_eq_prod, New.Exchange.realConv_translatedCoeff_mul, New.Exchange.norm_le_half_of_le_firstMinimum, New.Exchange.eq_zero_of_petersson_translate_eq_zero, New.Exchange.exists_forall_eq_zero_of_petersson_restrict_eq_zero, New.Data.norm_gridLevelGen, New.Data.exists_eq_zero_of_orthogonal_gridLevelForms}

The deep level argument concerns a hermitian space $V$ of rank $n$ and the space $V\oplus\langle1\rangle$, with parameters $l$ on $V$ and $l'$ on $V\oplus\langle1\rangle$. A rational point $\gamma$ of $V\oplus\langle1\rangle$ has a \emph{last
column}, the rational vector $\gamma\tilde e$ for the last basis vector $\tilde e$; the \emph{Poincar\'e kernel} of a function $\varphi$ on the real group and a level $K$ is $\varphi$ at the real part times the indicator of $K$ at
the finite part, and the \emph{translated coefficient} $c_{l',\alpha,\omega}(g)=\prod_w\overline{c_{l'_w}(\alpha_w^{-1}g_w\omega_w)}$ is a product of conjugate discrete series coefficients. The \emph{real convolution} of $\psi$ and $F$ at $x$ is
$\int\psi(r)F(x(r,1))\,dr$ over the real group. The \emph{size conditions} $(A,L,N,\beta,R)$ ask: $8(n+1)^2<A$, $N<A$, $A$ exceeds by $2$ the real dimension of a space of rank $n+1$, $\beta$ bounds the cusp constant times the
level, a polynomial in the rank and the bound $L$ of the parameters, and the number of infinite places; $R\ge\beta^{20A(\#\Phi+1)}$; and the generator of the deep level has modulus at least $R^{3n+2}$ at every infinite place.

\begin{lemma}[Poincar\'e series of deep level]\label{lem:deep-poincare}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $l'_w$ have a large gap for $2A$. Then the translated coefficient decays: its slice $r\mapsto c(g(r\oplus1))$ is integrable over the real group of $V$ with $L^1$ norm at most $\mathrm{sc}(A,\alpha,\omega)\,t^{-A}$, where $t$ bounds below
the products of the operator norms of $g(r\oplus1)$ and $\mathrm{sc}=16^A\vol\prod_w(2(\norm{\alpha_w}\norm{\omega_w})^2)^A$.
\item Two rational points with the same last column differ by an element of the image of $\U(V)$. If $y\ne y'$ are the last columns of $\gamma$, $\gamma'$ and the corresponding translates have finite part of level $a$ with
$\abs a\ge R$ at all infinite places, the distance of $y$ and $y'$ at the point $x\oplus1$ is at least $R$ times the first minimum of $V$ at $x$; the last column of $1$ has length at most $\#\Phi$ there.
\item (Packing.) Points of a real normed space of dimension at most $A-2$ with mutual distances at least $d^2$, $d\ge10$, one of them of norm at most $d$, have $\sum_{i\ne\mathrm{base}}(d/\norm{x_i})^A\le10/d$.
\item (Main term.) Let $F$ be automorphic on $V$ of level $a\ne0$ and bounded by $S$, let $\abs a\ge R$, $d^2\le R\lambda$ with $\lambda$ the first minimum at $x$, $d\ge\max(10,\#\Phi)$ and $A\ge2\#\Phi(n+1)+2$. Then the period against $F$ of
the Poincar\'e series with centre $x\oplus1$ of the translated coefficient differs from $\vol(K_a)$ times the real convolution of $\psi(r)=c(r\oplus1)$ with $F$ at $x$ by at most $\vol(K_a)\,\mathrm{sc}\,S\,(10/d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Writing $x=\alpha(\alpha^{-1}x\omega)\omega^{-1}$ bounds $\norm{\alpha^{-1}x\omega}$ below by $\norm x/(\norm\alpha\norm\omega)$, and the coefficient of a parameter with a large gap for $2A$ decays like the power $-2A$ of the norm
(\cref{prop:A-decay}); one half of the decay gives $t^{-A}$, the other half is integrable over the real group with the stated constant, $A>8(n+1)^2$ exceeding the growth of the Haar measure. (b) Both points send the
last basis vector to the coordinates of the column, so $\gamma^{-1}\gamma'$ fixes it and is block diagonal $\mathrm{diag}(h,1)$. Both columns are congruent to the last basis vector modulo $a$, so their difference is $a$ times a lattice
vector, nonzero; a nonzero lattice vector has length at least the first minimum (the definite summand $\langle1\rangle$ has no short vector and does not lower it), and $a$ stretches the coordinates at each place by at least $R$. The
last column of $1$ is $\tilde e$, of length $1$ at each place. (c) Away from the base point, norms and mutual distances are at least $\rho=d^2/2$, since $\norm{x_{\rm base}}\le d\le d^2/2$. For points of a space of dimension at most $A-2$ whose norms and mutual distances
are at least $\rho$, the packing estimate $\sum_i\norm{x_i}^{-A}\le(5/\rho)^A$ holds, by comparing the disjoint balls of radius $\rho/2$ about the points with balls about $0$. Hence the sum is at most
$d^A(10/d^2)^A=(10/d)^A\le10/d$, as $d\ge10$. (d) Unfold the period over the cosets $\gamma\U(V)(E)$ of the rational points of
$V\oplus\langle1\rangle$, which the last columns index (\cref{lem:deep-poincare}(b)); only the cosets meeting the level condition contribute, and the unfolding is the identity
$\sum_\gamma\int_{[\U(V)]}=\int_{\U(V)(\Ad)}$ for an integrable function, valid because the $L^1$ norms of the terms are summable. The coset of $1$ gives, after translating by $x$ and using the level of $F$, $\vol(K_a)$ times the
real convolution. For the other cosets, the product of the local operator norms of the translate is at least $\norm{\mathrm{col}(\gamma)}/d$, so by (a) the term of $\gamma$ is at most $\vol(K_a)\,\mathrm{sc}\,S\,(d/\norm{\mathrm{col}(\gamma)})^A$; the
columns are $d^2$-separated by (b) since $d^2\le R\lambda$, and the base column has norm at most $\#\Phi\le d$, so (c) bounds the sum by $10/d$.
\end{proof}

\begin{lemma}[Halving]\label{lem:deep-halving}
Assume the size conditions, large gaps for $4A$ of $l_w$ and for $2A$ of $l'_w$, $\abs{l_w(i)}\le L$, a real point $\omega$ with $\norm\omega^2\le\beta$, and the lower bound $\beta^{-N}\vol\le\abs{\int c_{l}(g)\overline{c_{l'}(\omega^{-1}(g\oplus1)\omega)}\,dg}$ for the
local pairings at every infinite place. Let $y$ be a form on $V$ of type $l$ and the deep level, bounded by $S$, and orthogonal to $x\mapsto\varphi((x\oplus1)\omega)$ for all forms $\varphi$ of type $l'$ and deep level on
$V\oplus\langle1\rangle$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The majorant $u\mapsto\prod_w\deg(l_w)(2/\norm{u_w})^{2A}$ of the type kernel is integrable with integral at most $R/(16\beta)\cdot(\beta^N(2\beta)^{3A})^{-\#\Phi}$, and for $u$ within $R^{-2}$ of $1$ the type kernel at $u^{-1}z$ and at $z$ differ by
at most $\beta/R$ times the sum of the majorants there.
\item Where the first minimum of $V$ at $x$ is below the threshold of \cref{thm:B-cusp}(c) for $\delta=R^{-2}$, $\norm{y(x)}\le S/2$.
\item The Poincar\'e series of the translated coefficient for $l'$ and the deep level has period $0$ against $y$.
\item Where the first minimum is at least that threshold, the real convolution at $x$ of the translated coefficient with $y$ is at most $10S/R$ times $\mathrm{sc}(A,\alpha,\omega)$, and $\norm{y(x)}\le S/2$.
\item Hence $y=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The integral of the majorant is a product of local integrals, each finite for a gap $4A$; the size conditions $\beta\ge2000(n+L+1)^6$ and $\beta^{20A(\#\Phi+1)}\le R$ make the product small against $R$. The coefficients are
Lipschitz under left translation with constant at most $\beta$, there are at most $\beta$ factors, each of norm at most $1$, and the product of numbers of modulus at most one is Lipschitz with the sum of the constants;
this gives the variation bound. (b) By \cref{thm:B-cusp}(c), with $\delta=R^{-2}$, it suffices to bound $\norm{y(x(u,1))-y(x)}$ by $S/2$ for real $u$ within $R^{-2}$ of $1$. Write both values as convolutions of $y$ with its type
kernel; by (a) the difference is at most $S\beta/R$ times twice the integral of the majorant, which is at most $S/2$. (c) The Poincar\'e series, up to the nonzero formal degrees, is the conjugate of the value at
$(h\oplus1)\omega$ of a form of type $l'$ and deep level on $V\oplus\langle1\rangle$: the series converges to such a form by the decay (\cref{lem:deep-poincare}(a)), and it is fixed by the type kernel because each term is.
The orthogonality hypothesis gives period $0$. (d) Above the threshold, $\lambda\ge(R^{-2}/(M\kappa^2))^n\ge R^{-3n}$ because $M\kappa^2\le\beta\le R$, so $R^2\le R^{3n+2}\lambda$. Apply \cref{lem:deep-poincare}(d) with $d=R$ and
the generator of the deep level, of modulus at least $R^{3n+2}$ at every place, in the role of $a$: then $d^2\le R^{3n+2}\lambda$, and with (c) it bounds $\vol(K)$ times the convolution by $\vol(K)\,\mathrm{sc}\,S\,(10/R)$; the positive volume cancels. \emph{Undoing the smoothing.} Average the convolution of (d) over the type kernel of
$y$: by Fubini and the rank one formula for the real convolution of coefficients, the result is $\eta\,y(x)$, where $\eta$ is the product over the places of the local pairings normalised by the values of the kernels at
$1$; by the lower bound, $\abs\eta\ge(\beta^{-N}\vol)^{\#\Phi}$. The integrand is bounded by the majorant of (a) times the bound of (d), and the constants cancel to give $\norm{y(x)}\le S/2$. (e) Every bound $S$ of $\norm y$ is
halved by (b) and (d), so $\norm y=0$.
\end{proof}

\begin{proposition}[Deep level detects forms]\label{prop:deep-level}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The parameter of $Y_0$ and minus that of $\tilde Y^0_0$ are \emph{steep}: for one numbering, at every infinite place the sign is $+$ and the lowest $K$-type has weight $0$ on the base indices of $X_0$
other than the last, and on the other indices the signs alternate and the weight decreases strictly within $[-3B,-B]$, $B=\kappa+\Delta/2$.
\item (Poincar\'e series of deep level.) Let $F$ be automorphic on $V$ of level $\alpha\ne0$, bounded by $S$, and $\varphi$ a translated product of discrete series coefficients for parameters of $V\oplus\langle1\rangle$ with a large
gap. If $\abs\alpha_v\ge R$ at all infinite places and $d^2\le R\lambda$ for the first minimum $\lambda$ of the lattice at the point $x$, the period against $F$ of the Poincar\'e series with centre $x\oplus1$ is the volume of the
principal level times the real convolution of $\varphi$ with $F$ at $x$, up to that volume times $(10/d)$ times explicit constants and $S$.
\item There is a real point $g$ of $\U(\tilde Y^0_0)$ such that a form $y$ of level $J_M$ on $Y_0$ vanishes as soon as it is Petersson orthogonal to $x\mapsto\varphi((x\oplus1)g)$ for all forms $\varphi$ on $\tilde Y^0_0$ of
level $\mathfrak b$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Number the indices of the node $(0,0)$ by $\nu$, so that the doubled parameter at $y$ is $2\lambda_\tau(\nu y)+z$, where $\lambda_\tau$ is the target parameter (\cref{prop:grids}(b)) and $z\in\{0,1\}$ the flag. The sign is $+$ on the
first $k-1$ entries (the \emph{near} entries) and alternates on the others. Twice the lowest $K$-type is the doubled parameter minus a signed count $L$ of the entries below and above (\cref{ss:A-coefficients}): $L$ counts the
entries below entry $\nu y$ minus those above, with the opposite count for the entries of the opposite sign. By induction on the number $N=r+z$ of indices, $\abs L\le N$, and at a near entry
$L+N=N+\min(N,k)-1-2i-((N-k)\bmod2)$, because a far entry lies below every near one ($\kappa_0$ being large against the gap) and the far signs alternate. On the near entries this cancels the doubled parameter, so the
lowest $K$-type vanishes there. The far entries of $\lambda_\tau$ are $\Delta/2-\kappa_j$ with $\kappa_j$ between $B=\kappa_0$ and $\kappa_\Delta\le2B$, and $\abs L\le N$ is small against the gaps, so on the far entries the lowest $K$-type
decreases strictly and lies in $[-3B,-B]$.

(b) is \cref{lem:deep-poincare}(d).

(c) At each infinite place, steepness of the two parameters (a) gives, by the restriction theorem for discrete series with a large gap (\cref{thm:A-restriction}), a point $\omega_w$ with $\norm{\omega_w}^2\le\beta$ at which the local
pairing of the coefficients of $Y_0$ and of $\tilde Y^0_0$ is bounded below by $\beta^{-20(2r+1)^2}$ times a volume. The size conditions hold for the data, the generator $\varpi^{\lceil b\rceil}$ of the deep level having modulus
$\sqrt M^{\lceil b\rceil}$ at every infinite place, which is large against all the constants by the choice of $b$; the gap conditions hold by the construction of the grids. \Cref{lem:deep-halving}(e) with $g=\omega$ applies to every
form of level $J_M$, which is of the deep level since $J_M$ contains it.
\end{proof}

\lean{New.Data.gridChar_detFin_eq_one, New.Data.pairWeil_gridChar_modDatum_eq_self, New.Data.formRep_transposedChain_eq_self, New.Data.triangleRep_weightedChain_eq_self, New.Data.integral_transposedChain_mul_weightedChain, New.Data.eq_zero_of_weightedChain_triangleLift_eq_zero, New.Data.map_transposedChain_le_gridLevelForms, New.Data.gridLevelForms_eq_map_transposedChain, New.Data.exists_forall_diagonalPeriodForm_ne_zero, New.Data.IsFlatRestriction, New.Data.exists_isFlatRestriction, New.Data.exists_isFlatRestriction_range_eq_top, New.Data.IsFlatRestriction.integral_lowerChainUpTo, New.Data.exists_isPathDatum_integral_eq, New.Data.exists_isPathDatum_first}
\lean{New.Data.finMean_isUnit_indicator, New.Data.disjoint_edges_column, New.Data.exists_triangleGLCard_eq_mul_levelIndex, New.Data.diagonalPeriodForm_formRep, New.Data.formRep_block_one_eq_self, New.Data.gridKernel_zero_true_eq_star, New.Data.exists_petersson_eq_diagonalPeriodForm, New.Data.formRep_formMap_column_tupleAction, New.Data.diagonalPeriodForm_tupleAction, New.Data.sum_tuplesOn_union, New.Data.edges_column, New.Data.mem_edges_first, New.Data.edgePointDatum, New.Data.columnPointDatum, New.Data.firstPointDatum, New.Data.columnPointDatum_congr, New.Data.isSumOfRootsOfUnity_firstPointDatum, New.Data.hasLeftInv_of_edgePointDatum_ne_zero, New.Data.pointTransposedLift_eq_sum, New.Data.transposedChain_eq_sum, New.Data.transposedChain_one_true_eq_transposedChain, New.Data.pairing_transposedChain_eq_sum, New.Data.map_eq_one_and_edgeChar_eq_one_of_mem_nodeLevel, New.Data.firstPointDatum_invariant, New.Data.fintypeQuotientNodeLevel, New.Data.LevelCosets, New.Data.LevelCosets.out, New.Data.LevelCosets.family, New.Data.firstPathDatum, New.Data.firstPathDatum_invariant, New.Data.card_levelCosets_le, New.Data.isPathDatum_firstPathDatum, New.Data.sum_firstPathDatum_mul, New.Data.card_levelCosets_eq, New.Data.exists_diagonalPeriodForm_transposedChain_eq, New.Data.exists_isPathDatum_diagonalPeriodForm_eq}

\begin{lemma}[The flat chain]\label{lem:flat-chain}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The character of an edge of a first column is trivial on the determinants of the finite integral points trivial modulo the triangle modulus, and such pairs of points fix the data of the edge; so they fix the
images of forms under the transposed chain and under the weighted chain of lifts along the column.
\item For $i\le m$, $\int T_i\varphi\cdot U=\int T_0\varphi\cdot y$, where $U$ is the weighted chain of $i$ lifts of $y$ and $T_b$ the transposed chain from $m$ to $b$.
\item In grid $\tilde Y$, the weighted chain of lifts from $\tilde Y^0_0$ to $\tilde Y^m_0$ at the trivial twist is injective on the forms of level $\mathfrak b$, and $\Theta^\flat$ maps the forms of level $\mathfrak b$ on $\tilde Y^m_0$ onto those on
$\tilde Y^0_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The tame part of the character is trivial outside the places of the triangle modulus (the chosen places and the places of the twist in grid $Y$; the chosen places in grid $\tilde Y$, where the characters are
untwisted), so its value at the determinant of an integral point depends only on the point modulo the triangle modulus. A pair $(u,u')$ of such points acts on the datum through its reduction, which is trivial, and
through the two characters, which are $1$. The last transposed lift has a datum fixed by $(u,1)$, so $u$ fixes every transposed lift and the chain; likewise for the lifts and $(1,u)$. (b) By induction on $i$: across the edge
from $i$ to $i+1$, the lift and the transposed lift carry the same weight, and moving the weight inside the lift, transposing and regrouping it with the transposed lift gives the step. (c) The triangle of grid $\tilde Y$ is a
triangle in the sense of \cref{ss:triangles} (\cref{prop:theta-triangle}(c) for $z$ true), so the weighted chain is injective on the base (\cref{thm:triangle-chains}(a)). The image of $\Theta^\flat$ lies in the forms of level $\mathfrak b$
by (a). If a form $\zeta$ of level $\mathfrak b$ on $\tilde Y^0_0$ is orthogonal to the image, let $U$ be the chain of lifts of $\bar\zeta$; by (b) at $\varphi=\bar U$, $\norm U^2=\langle\zeta,\Theta^\flat\bar U\rangle=0$, so $U=0$ and $\zeta=0$ by
injectivity. The space being finite dimensional, the image is everything.
\end{proof}

\begin{lemma}[Point data on the first path]\label{lem:first-point-data}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The diagonal period at $(0,0)$ is unchanged when $y$ is translated by a finite point $u$ and $\varphi$ by $\mathrm{diag}(u,1)$; forms of level $\mathfrak b$ on $\tilde Y^0_0$ are fixed by $\mathrm{diag}(u,1)$ for $u$ of level $\mathfrak b$
on $Y_0$. The period with a form $\varphi$ on $\tilde Y^0_0$, as a functional of the forms $y$ of level $\varpi Q$ on $Y_0$, is the Petersson product with a form of level $J_M$, linear in $\varphi$.
\item The transposed point lift of an edge of a first column is the order of the general linear group of the smaller node modulo the triangle modulus times the sum, over the matrices modulo $\mathfrak m$ that reduce to
the inclusion modulo the triangle modulus, of the transposed moves by these matrices. Hence the pairing of the images of $y'$ and $\varphi$ under the two transposed chains is the product of these orders over the
nodes of both columns times $\sum_S\Psi^1(S)$ times the pairing of the images along the first path by $S$, with $\Psi^1(S)$ the product of the point data of the edges.
\item $\Psi^1$ takes the values $0$ and $1$, and where it is nonzero the matrices of the vertical edges are left invertible modulo $\mathfrak m$, the two moduli having the same primes.
\item A node family on the first path whose members lie in the levels of the nodes fixes $\Psi^1$ up to the edge characters, which are $1$ there.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both periods are integrals of a function invariant under the rational points, the second translated by $u$, and the block sum of a rational point with $1$ is rational. A form of level $\mathfrak b$ is fixed by a point of the
principal level $\mathfrak b$, and $\mathrm{diag}(u,1)$ is one. For the Petersson product, the conjugate of the period is a linear functional on the finite-dimensional space of forms of level $J_M$, represented by a form; for $y$ of
level $\varpi Q$ one may replace $y$ by its mean over $J_M$, because translation by $J_M$ changes neither the period (take $v$ supported on the places of $\mathfrak b$ and their conjugates, with $uv$ of level $\mathfrak b$, so that $v\in J_M$ is
trivial at the places of $Q$ and fixes $y$, and $(uv,1)$ fixes $\varphi$) nor the Petersson product. (b) Pull the datum back along the reduction from $\mathfrak m$ to the triangle modulus and expand it in indicator functions; the
pull-back is the point datum of the edge and each summand is a transposed move. Iterating along the column and gluing the tuples of the two columns, which have disjoint edges, gives the formula. (c) The value is a product of
indicators. If a matrix reduces to the standard inclusion modulo $\mathfrak m_0$, the transposed inclusion times the matrix reduces to $1$, so it is invertible modulo $\mathfrak m$, which has the same primes. (d) A member of the level
reduces to $1$ modulo the triangle modulus, so it fixes the inclusion, and the characters are trivial on it by \cref{lem:flat-chain}(a).
\end{proof}

\begin{proposition}[The first path]\label{prop:first-path}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The chain of the $m$ lifts of grid $\tilde Y$ from $\tilde Y^0_0$ is injective on level $\mathfrak b$, and $\Theta^\flat$ maps the forms of level $\mathfrak b$ on $\tilde Y^m_0$ onto those on $\tilde Y^0_0$.
\item There are a real point $g$ and a surjective flat restriction $r$ at $g$ onto the forms of level $J_M$ on $Y_0$.
\item There are path data $\Psi_\vartheta$ on the first path, with values sums of at most $N^{2m}$ roots of unity ($N$ the number of matrices modulo $\mathfrak m$ between two nodes), and a constant $\alpha$ such that for every
flat restriction $r$ at $g$ the pairing of a conjugate form $y'$ on $Y_m$ with $\Theta_\vartheta(r\varphi)$ is $\alpha$ times the period of $\Psi_\vartheta$ on the first path.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) is \cref{lem:flat-chain}(c).

(b) Let $g$ be the point of \cref{prop:deep-level}(c). For $\varphi$ of level $\mathfrak b$ on $\tilde Y^m_0$, $\Theta^\flat\varphi$ is of level $\mathfrak b$ on $\tilde Y^0_0$, and by \cref{lem:first-point-data}(a) there is a form $r\varphi$ of level $J_M$ with
$\langle y,r\varphi\rangle$ equal to the period of $\bar y$ and $\Theta^\flat\varphi$ at $g$ for every $y$ of level $\varpi Q$; $r$ is linear. This is a flat restriction. If $y\ne0$ of level $J_M$ were orthogonal to the range of $r$, it would be
orthogonal to the restrictions of all $\Theta^\flat\varphi$, that is, by (a), of all forms of level $\mathfrak b$ on $\tilde Y^0_0$, and \cref{prop:deep-level}(c) gives $y=0$; the forms of level $J_M$ form a finite-dimensional space, so $r$ is
onto.

(c) \emph{Transposition.} The chain $\Theta_\vartheta$ is the weighted chain of lifts with the weights the orders of the general linear groups (the indices of the principal levels); by \cref{lem:flat-chain}(b) the pairing of $y'$ with
$\Theta_\vartheta(r\varphi)$ is $\int y'_0\cdot r\varphi$, with $y'_0$ the transposed chain of $y'$ down to $Y_0$, which has level $\varpi Q$ by \cref{lem:flat-chain}(a); by the definition of a flat restriction this is the diagonal period
at $g$ of $y'_0$ and $\Theta^\flat\varphi$. \emph{Point data.} By \cref{lem:first-point-data}(b) this period is a product of orders times $\sum_S\Psi^1(S)$ times the period along the first path by $S$. \emph{Symmetrisation.} Let $\Psi^0$
be the sum over the families of coset representatives of the levels at the nodes $Y_i$ and $\tilde Y^i_0$, $i<m$, of the translates of $\Psi^1$, each weighted by the edge characters; the member at $\tilde Y^0_0$ moves with that at $Y^0_0$,
so each translate is counted a constant number of times. An admissible family permutes these cosets, and the difference of the two families is a family in the levels, which fixes $\Psi^1$ by \cref{lem:first-point-data}(d);
so $\Psi^0$ is fixed by admissible families up to the edge characters. Where $\Psi^0\ne0$ some translate of $\Psi^1$ is nonzero, and translation keeps left invertibility, so the vertical matrices are left invertible
(\cref{lem:first-point-data}(c)). The values are sums of at most the number of coset families of roots of unity, and this number is at most $N^{2m}$, each of the at most $2m$ nodes contributing at most $N$ cosets. Every
translate of $\Psi^1$ gives the same sum against the period, by the invariance of the period (\cref{lem:first-point-data}(a)) and \cref{lem:tuples}(b), so the sum against $\Psi^0$ is the number of coset families times that
against $\Psi^1$. \emph{The constant.} The number of coset families is the product of the indices of the levels at the nodes $Y_i$ and of the orders at $\tilde Y^i_0$; the orders of $\GL(Y_i)$ modulo $\varpi Q$ are constants
independent of $\vartheta$ times the indices modulo $\mathfrak m$ (both count invertible matrices, the reduction is onto and local, and in the ratio the factors from the places of $Q$ cancel). Hence $\alpha$, the quotient of the
products of orders by the number of families, does not depend on $\vartheta$; put $\Psi_\vartheta=\Psi^0$.
\end{proof}

\subsection{Turns}\label{ss:turns}
The \emph{ratio of the turn} at $(i,j)$ is $\varrho^{\rm turn}_{i,j}(\vartheta)=\varrho_t\bigl(\mu_{i+1}\mu_{j+1};\vartheta^{j+1}\bigr)$, the product over $1\le s\le t$ of the ratios of Hecke values of the product of the untwisted characters of
lifts $i+1$ and $j+1$ at the twist $\vartheta^{j+1}$.
\lean{New.Data.Corner, New.Data.Corner.oldEdges, New.Data.Corner.newEdges, New.Data.Corner.char, New.Data.Corner.IsTurn, New.Data.Corner.oldMatrix, New.Data.Corner.oldColumn, New.Data.Corner.newMatrix, New.Data.Corner.newRow, New.Data.Corner.oldTuple, New.Data.Corner.newTuple, New.Data.Corner.columnFourier, New.Data.Corner.turned, New.Data.Corner.sndGL, New.Data.Corner.sumGL, New.Data.Corner.oldColumn_oldTuple, New.Data.Corner.newRow_newTuple, New.Data.Corner.IsTurn.low_notMem, New.Data.Corner.IsTurn.lowExt_notMem, New.Data.Corner.IsTurn.high_notMem, New.Data.Corner.IsTurn.highExt_notMem, New.Data.Corner.IsTurn.oldTuple_apply_of_mem, New.Data.Corner.IsTurn.newTuple_apply_of_mem, New.Data.Corner.IsTurn.oldTuple_low, New.Data.Corner.IsTurn.newTuple_fst, New.Data.Corner.IsTurn.oldMatrix_oldTuple, New.Data.Corner.IsTurn.newMatrix_newTuple, New.Data.Corner.IsTurn.sum_tuplesOn_oldEdges, New.Data.Corner.IsTurn.sum_tuplesOn_newEdges, New.Data.Corner.IsTurn.columnFourier_congr, New.Data.Corner.IsTurn.columnFourier_tupleAction, New.Data.Corner.IsTurn.hasLeftInv_of_columnFourier_ne_zero, New.Data.Corner.IsTurn.newRow_tupleAction, New.Data.Corner.IsTurn.newMatrix_tupleAction, New.Data.Corner.IsTurn.areMatched_columnFourier, New.Data.Corner.IsTurn.turned_tupleAction, New.Data.Corner.IsTurn.exists_turned_eq, New.Data.Corner.IsTurn.hasLeftInv_of_turned_ne_zero, New.Data.Corner.IsTurn.isSumOfRootsOfUnity_turned, New.Data.Corner.IsTurn.exists_isPathDatum, New.Data.Corner.IsTurn.sum_eq_of_squareLaw, New.Data.turnRatio, New.Data.squarePair, New.Data.isRamified_squarePair, New.Data.isRamifiedRatio_turnRatio, New.Data.isRamifiedRatio_turnRatio_of_mem, New.Data.card_gridIndex_square, New.Data.charOfTamePart_gridModulus_mul, New.Data.edgeChar_columnEdge_mul_rowEdge, New.Data.gridChar_mul_gridChar_eq_rankTwist, New.Data.card_gridIndex_square_le, New.Data.exists_squareLaw_grid_hasAbsUpToNormPower, New.Data.TransfersPeriods, New.Data.TransfersPeriods.refl, New.Data.TransfersPeriods.mono, New.Data.TransfersPeriods.trans, New.Data.innerCorner, New.Data.isTurn_innerCorner, New.Data.edges_eq_oldEdges_innerCorner, New.Data.edges_update_eq_newEdges_innerCorner, New.Data.sum_formMap_eq_of_squareLaw, New.Data.exists_transfersPeriods_off_diagonal}
\lean{New.Data.subdiagEquiv, New.Data.gridSigns_subdiagEquiv, New.Data.gridSpace_subdiagEquiv, New.Data.subdiagMap, New.Data.reindex_subdiagMap, New.Data.height_subdiagMap, New.Data.subdiagWeight, New.Data.columnLineKernel, New.Data.columnLineKernel_weightFn, New.Data.rowLineKernel, New.Data.rowLineKernel_weightFn, New.Data.diagonalCorner, New.Data.downPath, New.Data.rightPath, New.Data.edges_downPath, New.Data.edges_rightPath, New.Data.columnPeriod, New.Data.rowPeriod, New.Data.gridChar_subdiag, New.Data.modKernel_eq_columnLineKernel_mul, New.Data.rowLineKernel_mul_modKernel, New.Data.isProportional_of_columnPeriod, New.Data.IsProportional.exists_rowPeriod_eq_mul, New.Data.modKernel_eq_sum_single, New.Data.exists_columnLineKernel_eq, New.Data.isTurn_diagonalCorner, New.Data.char_diagonalCorner, New.Data.card_column_le_vectorCountBound, New.Data.periodPairing_columnLineKernel_eq, New.Data.columnPeriod_eq_mul_rowPeriod, New.Data.exists_transfersPeriods_diagonal, New.Data.exists_transfersPeriods_of_turn, New.Data.exists_transfersPeriods_first_last}

A turn replaces two sides of a square by the two other sides. Its \emph{corner} consists of six nodes: the node $V'$ that the turn removes and $\tilde V'=V'\oplus T$, the nodes $W_1$, $W_2$ that it keeps, and the node $V$ that it adds
and $\tilde V=V\oplus T$; off the diagonal $T$ is empty, on the diagonal it indexes one line. The old path has the edges $V'\to W_1$ and $\tilde V'\to W_2$, the new one $W_1\to V$ and $W_2\to\tilde V$. On the old edges a tuple carries a matrix
$y\colon V'\to W_1\oplus W_2$ and a column $v\colon T\to W_2$; on the new edges a matrix $x\colon W_1\oplus W_2\to V$ and a row $v'\colon W_2\to T$. The \emph{character of the corner} is the inverse of the product of the characters of the two
old edges. The corner is a \emph{turn of a path with the other edges $w$} if the kept nodes differ, the removed nodes are not on the new edges and the other edges avoid them and do not end at the added ones, one
old edge is vertical and the new edge at the same kept node is not, opposite edges have the same character, only the group of $V$ acts at $\tilde V$, and any element $k$ may act at $V'$, through $k\oplus1$ at $\tilde V'$.

For a path datum $\Psi'$ on the old path, its \emph{column Fourier transform} is $\hat\Psi'(S;y,v')=\sum_v\psi(\tr(v'v))\Psi'(S;y,v)$, and the \emph{turned datum} $\Psi(S)$ is the match (\cref{lem:finite-matching}(b)) of $y\mapsto\hat\Psi'(S;y,v')$
for the character of the corner, taken at the matrix $x$ and the row $v'$ read on the new edges of $S$, through a bijection $\varepsilon$ identifying the indices of $V'$ and $V$ with those of $W_1\oplus W_2$.

\begin{lemma}[Turning a path datum]\label{lem:turn-datum}
Let the corner be a turn of a path with the other edges $w$, and $\Psi'$ a path datum on the old path whose values are sums of at most $N$ roots of unity.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A sum over the tuples on the old edges is a sum over the tuples $S$ on $w$, the matrices $y$ and the columns $v$; likewise on the new edges with $x$ and $v'$. The column Fourier transform depends on $S$ only through the
matrices on $w$.
\item Moving $S$ by an admissible family $g$, $v'$ by the member of $g$ at $W_2$ and $y$ by $(g_{W_1\oplus W_2})^{-1}\,y\,k$ for an invertible $k$ at $V'$ changes the column Fourier transform only by the characters of the edges at the
determinants. Where the transform is nonzero, the blocks of $y$ on vertical edges and the matrices of $S$ on the vertical edges of $w$ are left invertible.
\item $y\mapsto\hat\Psi'(S;y,v')$ is matched with its match for the character of the corner, and the turned datum is fixed by admissible families up to the edge character product of the new path.
\item Where the turned datum is nonzero, $x=x_\gamma$ for an invertible $\gamma$ and its value is $\chi(\det\gamma)$ times the transform at $y_\gamma$; the matrices of the vertical edges of the new path are then left invertible.
\item The turned datum is a path datum on the new path, with values sums of at most $N$ times the number of columns $v$ of roots of unity.
\item (Exchange.) If for each index the functions $L$, $L'$ of the two composites around the square satisfy the square law with constant $C$, then the sum over the tuples on the old path against $\Psi'$ is $C$ times the sum over the
tuples on the new path against the turned datum.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A matrix at $\tilde V'\to W_2$ has the columns $y_2$ and $v$, and $y$ has the rows $y_1$, $y_2$; gluing gives a bijection of the tuples. Likewise $x$ has the columns $x_1$, $x_2$ and the matrix at $W_2\to\tilde V$ has the rows $x_2$ and $v'$.
The tuples built from $(S,y,v)$ and $(S',y,v)$ agree on every old edge when $S$ and $S'$ agree on $w$. (b) Let $g'$ be $k$ at $V'$, $k\oplus1$ at $\tilde V'$ and $g$ elsewhere; it is admissible because $V'$ is an inner node. By invariance $\Psi'$ at a
tuple moved by $g'$ is its value divided by the characters, and moving the tuple of $(S,y,v)$ by $g'$ moves $S$, $y$ and $v$ separately; the sum over $v$ is reindexed by $v\mapsto g^{-1}v$, which turns $\psi(\tr(v'v))$ into the
character at the moved row. Where the transform is nonzero, some $\Psi'(S;y,v)\ne0$, and the path datum property gives left invertibility. (c) By (b) with $g=1$, replacing $y$ by $yk$ multiplies the transform by the value at $\det k$ of the product of the characters of the two old edges at $V'$, the inverse of the character $\chi$ of the
corner; so $\chi(\det k)\hat\Psi'(S;yk,v')=\hat\Psi'(S;y,v')$. Where the transform is nonzero the block of $y$ on the vertical old edge is left invertible by (b), so $y$ is a block $y_\gamma$ of an invertible
matrix (\cref{lem:finite-matching}(d)). Hence \cref{lem:finite-matching}(b) applies. The match commutes with the action at $W_1\oplus W_2$ and transforms by $\chi^{-1}$ at $V$, and opposite edges have the same
character, so the turned datum is fixed by $g$ up to the characters of the new edges. (d) The match vanishes off the blocks $x_\gamma$ and there equals $\chi(\det\gamma)$ times the function at $y_\gamma$. A vertical new edge is opposite
to a vertical old edge, and the corresponding blocks of $x_\gamma$ and $y_\gamma$ are left invertible together (\cref{lem:finite-matching}(d)). (e) collects (c), (d) and \cref{lem:tuples}(a): each value of the match is one value of
the transform, a sum over the columns $v$ of values of $\Psi'$ times roots of unity. (f) Expand both sums by (a); the index of the functions does not see the matrices on the sides of the square, so for fixed $S$ and $v'$ the sum
over $y$ weighted by the transform and the sum over $x$ weighted by its match are the two sides of the square law, and the sums over $S$ and $v'$ pass through.
\end{proof}

\begin{lemma}[Characters of a square]\label{lem:square-chars}
Let $a,b<m$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The pair of the square, $\nu=\mu_{a+1}\mu_{b+1}$ with $z=t$, is a ramified critical pair, and $\varrho^{\rm turn}_{a,b}$ is a ramified ratio.
\item The two pairs of opposite corners of the square have the same sum of ranks; the character of the lifts of the square times that of its transposed lifts is the rank twist of $\nu\vartheta^n$ in this rank, with $n=a+1$
in grid $\tilde Y$ and $n=b+1$ in grid $Y$; and the characters of the two edges at the corner $(a,b)$ multiply to the character with tame part that of the pair times that of $\vartheta^n$.
\item For the sum $W$ of the corners $(a,b+1)$ and $(a+1,b)$, half the rank of $W$ minus its number of negative signs is at most minus the weight of the pair, and the two kept corners together have at least two more positive than
negative signs.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The weights add and the tame parts multiply; the tame part of $\mu_{a+1}\mu_{b+1}$ is $\omega^{a+b+2}$, nontrivial exactly at the chosen places, and minus the weight, $\kappa_{a+1}+\kappa_{b+1}$, lies between $t$ and $4b$
(\cref{def:critical-pair}). The ratio of the turn is $\varrho_t$ of this pair at $\vartheta^{j+1}$, a ramified ratio. (b) The ranks along a row and along a column of a grid form arithmetic progressions, so the sums agree. The
product of the characters compares exponents of each basic character; the sum of the ranks is even, so the rounded halves of the two ranks add up to half the sum. One of the two tame parts carries a power of the twist and
the other the trivial twist. (c) Both ranks are at most $2n_m\le2h$ with $h$ half the gap, and both weights are at least $h$; the count of signs follows from the shape of the grid signs (\cref{prop:grids}).
\end{proof}

\begin{theorem}[Turns transfer periods]\label{thm:turns}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (A square.) For $a,b<m$ there are $\kappa$, possibly $0$, a bijection $\sigma$ between the indices of opposite corners, and numbers $c(\vartheta)\ne0$ of modulus $\varrho^{\rm turn}$ up to a constant and a power of $\Nm Q$, such
that the values of a functional at the images of a form at $(a,b+1)$ through $(a+1,b+1)$ and through $(a,b)$ satisfy the square law with constant $\kappa/c(\vartheta)$.
\item (Off the diagonal.) For $a<b<m$ a turn at the corner $(a,b)$ of one half transfers periods with bound $1$ and constants of modulus $\varrho^{\rm turn}$ up to a constant and a power of $\Nm Q$.
\item (On the diagonal.) A turn at $(j,j)$ transfers periods with bound $(\Nm\mathfrak m)^{2n_m}$ and constants of the same kind: a seesaw moves the period to $S=Y^{j+1}_j=\tilde Y^{j+1}_j$, common to both paths, where
the line $E\tilde e_j$ contributes a theta kernel; there the line is reversed, the kernel to $E\tilde e_j$ being, up to a factor of squared modulus $(\Nm\mathfrak m)^{-\operatorname{rk}S}$, the Fourier transform of the kernels to
$E\tilde e_{j+1}$, and a second seesaw moves the period on.
\item There are $c(\vartheta)\ne0$, of modulus $\prod_{i,j<m}\varrho^{\rm turn}_{i,j}(\vartheta)$ up to a constant and a power of $\Nm Q$, such that the first and the last path transfer periods with bound $(\Nm\mathfrak m)^{2n_mm^2}$ and
constants $c(\vartheta)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of \cref{thm:turns}(a)]
The square has the edges of the lifts with the characters of grid $z$ at index $a$ and the transposed lifts with those at index $b$. By \cref{lem:square-chars}(b), (c) the hypotheses of \cref{cor:one-square} hold with $U_1$, $U_2$
the kept corners, $A$, $A'$ the other two, the family of twists indexed by $\vartheta$, and the character $(\nu\vartheta^n)^{-1}$, which is tame for $\mathfrak m$ by \cref{prop:moduli}(b) applied to the pair of \cref{lem:square-chars}(a). The
corollary gives the square law with constant $\kappa/c$, where $\abs c^2$ is a constant times $L_*$ of this character up to $t$; by \cref{prop:moduli}(b) this is a constant times a power of $\Nm Q$ times
$\varrho_t(\nu;\vartheta^n)^2=(\varrho^{\rm turn})^2$. The character of the law is the inverse of the product of the characters of the two edges at $(a,b)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:turns}(b)]
\emph{The corner.} If the other edges $w$ avoid the node $(z,a,b)$ and do not end at $(z,a+1,b+1)$, the corner at $(z,a,b)$ is a turn: an admissible family is free at $(z,a,b)$, which is neither an end nor on the diagonal, the line $T$ is
empty, and the conditions on the characters are those of \cref{lem:square-chars}(b). The edges of the old path are the two sides through $(a,b)$ and the edges of the rest, and those of the new path the two sides through $(a+1,b+1)$ and
the same rest. \emph{Data.} By \cref{lem:turn-datum}(e) a path datum $\Psi'$ on the old path gives the turned datum $\Psi$ on the new one, with the same bound, the line being empty (one column). \emph{Periods.} Carry the form that
starts in grid $z$ along the half to $(a,b+1)$, and read the other half as a functional at $(a+1,b)$; both depend on the tuple only through the matrices off the square. By (a) the two composites around the square satisfy the
square law with constant $\kappa/c(\vartheta)$, and \cref{lem:turn-datum}(f) gives: the period of $\Psi'$ on the old path is $\kappa/c(\vartheta)$ times that of $\Psi$ on the new path. If $\Psi\propto\Xi$, with factor $\beta$ at a real point,
then the period of $\Psi'$ is $\kappa\beta\,\Xi/c(\vartheta)$, so $\Psi'\propto\Xi/c$ with factor $\kappa\beta$, independent of the twist and the forms.
\end{proof}

For the turn on the diagonal at $(j,j)$, the corner removes $Y^j_j$ and $\tilde Y^j_j=Y^j_j\oplus E\tilde e_j$, keeps $Y^j_{j+1}$ and $\tilde Y^{j+1}_j$, and adds $Y^{j+1}_{j+1}$ and $\tilde Y^{j+1}_{j+1}$; the type $T$ indexes the line. The spaces $\tilde Y^{j+1}_j$ and
$Y^{j+1}_j$ are equal up to a renumbering of the bases that keeps the signs, which identifies their groups and preserves heights; call this space $S$. The \emph{line kernels} are the theta kernel from the line $E\tilde e_j$ to $S$
for the point mass at a column $v$ and a polynomial $p$, at $u^j$ on the line, with the character of the horizontal edge from $Y^j_j$ on $S$ and the character $\upsilon^{-1}$ on the line; and the kernel from $S$ to the line $E\tilde e_{j+1}$
for the point mass at a row $v'$, at $u^{j+1}$, with the character of the vertical edge to $\tilde Y^{j+1}_{j+1}$ and $\upsilon$ on the line. The \emph{column period} and the \emph{row period} are the integrals over $[\U(S)]$ of the line kernel
times the form reaching $S$ in grid $\tilde Y$ times the conjugate form reaching it in grid $Y$, through $Y^j_j$, respectively through $Y^{j+1}_{j+1}$, summed against $\Psi$ over the tuples.

\begin{lemma}[The diagonal turn]\label{lem:diagonal-turn}
Let $j<m$ and let $q$ be a pair of monotone paths from $(0,m)$ to $(j,j+1)$, one in each grid.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The kernel of the edge from $\tilde Y^j_j$ to $\tilde Y^{j+1}_j$ at $h\oplus u^j$ and $g$ is the product of the line kernel at $g$ and the kernel of the edge from $Y^j_j$ to $S$ at $h$ and $g$, the matrix being cut into columns and the polynomial
being a product of a polynomial in the variables of $Y^j_j$ and one in those of the line; and symmetrically for the edge from $\tilde Y^{j+1}_j$ to $\tilde Y^{j+1}_{j+1}$ with the rows.
\item (Seesaws.) If all column periods of $\Psi$ are multiples of $\Xi$ by constants independent of the twist and the forms, so are the periods of $\Psi$ on the path through $(j,j)$. If the periods of $\Psi$ on the path through $(j+1,j+1)$
are proportional to $\Xi$, then every row period is a multiple of $\Xi$.
\item (Reversing the line.) There is a map $\tau$ of polynomials, independent of the twist, such that the line kernel from $E\tilde e_j$ with column $v$ and polynomial $p$ is $c$ times $\sum_{v'}\psi(\tr(v'v))$ times the line kernel to $E\tilde e_{j+1}$ with
row $v'$ and polynomial $\tau p$, with $\abs c^2=(\Nm\mathfrak m)^{-\operatorname{rk}S}$; the same holds for the periods.
\item The corner on the diagonal is a turn of a path whose other edges are those of $q$, and the character of the corner is the inverse product of the characters of the edges $Y^j_j\to Y^j_{j+1}$ and $Y^j_j\to Y^{j+1}_j$. The number of columns
modulo $\mathfrak m$ of $S$ is at most $(\Nm\mathfrak m)^{2n_m}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The point mass at a matrix is the product of the point masses at its two blocks of columns (or rows); the Weil representation of an orthogonal sum is the tensor product, so the theta kernel of the sum is the product of the
kernels; the characters agree because the ranks have the right parities, $t$ being odd. (b) By the seesaw identity for the periods (the integral over $[\U(S)]$ of a kernel that splits into a weight with proportional periods and a
kernel on an edge), it suffices that the polynomials whose kernels split in this way span all polynomials; by (a) the variables split into two blocks of columns, and the products $AB$ span. The edge from $Y^j_j$ to $S$ is a lift and
that from $\tilde Y^j_j$ to $S$ a transposed lift; a product $AB$ qualifies, with $A$ on the edge from $Y^j_j$ and $B$ in the weight on $S$, the weight of the period on the path being the constant $1$. For the second statement fix $p$: every
polynomial $A$ on the edge to $Y^{j+1}_{j+1}$ qualifies, with $Ap$ on the edge to $\tilde Y^{j+1}_{j+1}$, because the periods on the path are proportional by hypothesis. (c) The theta kernel is linear in the finite datum, a sum of the kernels of
point masses (\cref{lem:mod-lifts}(b)); the Fourier transform of the point mass at $v$ takes the value $\psi(\tr(v'v))$ at $v'$, and the kernel of the line from one side is, by the Weil representation of the line (a rank one space), the
Fourier transform of the kernel from the other side, up to the Gauss sum constant of squared modulus $(\Nm\mathfrak m)^{-\operatorname{rk}S}$ and the translation by the flip scalar. The integral against the two forms is linear, which gives
the statement for the periods. (d) The edges of the halves lie in the rectangle spanned by $(0,m)$ and $(j,j+1)$, so they avoid the removed nodes and do not end at the added ones; at the kept node $Y^j_{j+1}$ the old edge is vertical and the
new one is not; an admissible family has at $\tilde Y^{j+1}_{j+1}$ its member at $Y^{j+1}_{j+1}$ extended by $1$ on the line and stays admissible with any $k$ at $Y^j_j$ and $k\oplus1$ at $\tilde Y^j_j$. The edge from $\tilde Y^j_j$ to $\tilde Y^{j+1}_j$ has the
character of $Y^j_j\to Y^{j+1}_j$. The rank of $S$ is at most $2n_m$, which bounds the number of columns.
\end{proof}

\begin{proof}[Proof of \cref{thm:turns}(c), (d)]
(c) Let $\Psi'$ be a path datum on the path through $(j,j)$. By \cref{lem:diagonal-turn}(d) and \cref{lem:turn-datum}(e), the turned datum $\Psi$ (with the column Fourier transform in the column of the line) is a path datum on the path through
$(j+1,j+1)$, with the bound multiplied by the number of columns, at most $(\Nm\mathfrak m)^{2n_m}$. Suppose $\Psi\propto\Xi$. By the second seesaw (\cref{lem:diagonal-turn}(b)), each row period of $\Psi$ for a polynomial $p'$ is $\beta\,\Xi$. Reverse the
line by \cref{lem:diagonal-turn}(c) and cross the square $(j,j)$ by (a): the column period of $\Psi'$ for $p$ is $c\,C$ times the row period of $\Psi$ for $p'=\tau p$, where $C=\kappa/c(\vartheta)$ is the constant of the square law and $\Psi$
corresponds under the bijection of the square to the Fourier transform of $\Psi'$ in the column of the line (\cref{lem:turn-datum}(f)). Hence all column periods of $\Psi'$ are multiples of $\Xi/c(\vartheta)$ by numbers independent of the twist and
the forms, and the first seesaw gives $\Psi'\propto\Xi/c(\vartheta)$. The constant has the modulus of (a) up to the factor $c$ of the line, whose squared modulus is a power of $\Nm\mathfrak m$, that is a constant times a power of $\Nm Q$.

(d) Each turn at $(i,j)$, $i,j<m$, transfers periods with bound at most $(\Nm\mathfrak m)^{2n_m}$ and constants $c_{i,j}(\vartheta)\ne0$ of modulus $\varrho^{\rm turn}_{i,j}$ up to a constant and a norm power, by (b) (for $i<j$ in the half in $Y$, for
$j<i$ in the half in $\tilde Y$, with the indices exchanged) and (c). Apply \cref{lem:paths} to the property that $(\Gamma,\text{last})$ transfers periods with bound $(\Nm\mathfrak m)^{2n_m\#T}$ and constants $\prod_{s\in T}c_s$: it holds for the last path
and $T=\emptyset$ by reflexivity, and passes backwards along each turn by transitivity. At the first path, $T$ is all $m^2$ pairs. The product of the constants has the modulus $\prod\varrho^{\rm turn}_{i,j}$ up to a norm power by
\cref{prop:moduli}(a).
\end{proof}

\subsection{The last path}\label{ss:last-path}
On the last path all spaces are definite, forms are algebraic forms on the standard spaces, and the lifts are algebraic. A \emph{branching pairing} for weights $(\kappa,e)$ of $\GL_{n+1}$ and $(\kappa',e')$ of
$\GL_n$ with interlacing doubled parameters is an integer matrix $B$ such that $v'\mapsto v'\cdot Bv$ is equivariant for block matrices, bounded in the Gram norms, and computes the period of two algebraic forms over the
smaller definite group as a constant times the integral over the finite points of the pairing of their values. The \emph{last path sum} $\Xi=\Xi(\Psi;y',\varphi)$ is the sum over the tuples $S$ on the last path of $\Psi(S)$
times the integral over the finite points of $Y^m_m$ of the pairing of the lifts of $y'$ and $\varphi$ along the two halves.
\lean{New.Exchange.diagramWeight_eq_add_succ, New.Exchange.diagramWeight_eq_zero_of_le_succ, New.Exchange.add_diagramWeight_mem_Icc_of_interlace, New.Exchange.boxes_le_boxes_of_interlace, New.Exchange.exists_add_eq_of_interlace, New.Exchange.norm_dotProduct_mulVec_le_of_isDualPairing, New.Exchange.IsBranchingPairing, New.Exchange.exists_isBranchingPairing, New.Exchange.le_div_two_add_of_paramsCorrespond, New.Data.LastPathIndex, New.Data.exists_isLiftWeight_isHCParam, New.Data.lastPathColumns, New.Data.lastPathDetExp, New.Data.isLiftWeight_lastPathColumns, New.Data.gridWeight_eq_lastPathDetExp, New.Data.isHCParam_lastPathColumns, New.Data.LastPathVector, New.Data.LastPathForm, New.Data.LastPathFiniteDatum, New.Data.lastPathBranching, New.Data.isBranchingPairing_lastPathBranching, New.Data.lastPathPairing, New.Data.exists_lastPathBranching_equivariant, New.Data.norm_dotProduct_lastPathBranching_mulVec_le, New.Data.exists_integral_eq_lastPathPairing, New.Data.isStd_gridSpace_last, New.Data.lastPathToAlgForm, New.Data.card_lastPathIndex_le, New.Data.natAbs_lastPathDetExp_le, New.Data.boxes_lastPathColumns_le_natB_mul, New.Data.lastPathLevel, New.Data.lastPathLevel_le_principalLevel, New.Data.gridChar_hasWeight_lastPathDetExp, New.Data.lastPathKernel, New.Data.lastPathBlockPoint, New.Data.FixedByOuterLevels, New.Data.lastPathEdgeDatum, New.Data.lastPathChain, New.Data.lastPathPeriod, New.Data.edges_last, New.Data.edgeCharProd_last, New.Data.lastPathKernel_omega_lastPathEdgeDatum, New.Data.IsPathDatum.sum_lastPathPairing_omega_invariant, New.Data.lastPathPairing_lastPathChain_mem_smoothInvariants, New.Data.IsPathDatum.sum_lastPathPairing_mul_level, New.Data.exists_lastPathPeriod_mem_smul_norm_le, New.Data.exists_gridPathMap_eq_ofAlgForm_smul_lastPathChain, New.Data.isProportional_lastPathPeriod}
\lean{New.Exchange.abs_hcParameter_le_of_isHCParam, New.Exchange.hcParameter_sub_one, New.Exchange.boxes_le_card_mul_of_isHCParam, New.Exchange.natAbs_le_of_isHCParam, New.Exchange.exists_eq_add_card_add_sum_Ioc, New.Exchange.exists_isHCParam_of_le, New.Exchange.exists_isHCParam_of_hasGap}

A \emph{weight} is a pair $(\kappa,e)$: $\kappa_w(h)$ columns of height $h$ at the place $w$ and the power $e_w$ of the determinant; $l$ is \emph{twice its Harish-Chandra parameter} if $l_w$ lists, in some order, the entries
$2(e_w+\sum_{h>p}\kappa_w(h))+n-1-2p$, $0\le p<n$, where only the columns of height below $n$ count. The number of \emph{boxes} is $\sum_w\sum_{h<n}h\kappa_w(h)$. A doubled parameter has \emph{gap $c$} if its entries are distinct, of the
parity of $n-1$, and entries of different signs are at least $c$ apart.

\begin{lemma}[Regular parameters]\label{lem:regular-weights}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $l$ is twice the parameter of $(\kappa,e)$ and $\abs{l_w(i)}\le\beta$, then each entry of the parameter is at most $\beta$ in absolute value, its last entry is $2e_w+1-n$, $\kappa$ has at most $\#\Phi\cdot n\beta$ boxes, and $\abs{e_w}\le\beta$ for
nonempty $n$.
\item If every $l_w$ has a gap, then $l$ is twice the parameter of some weight; if moreover $e_w\le l_w(i)/2+n/2$ for all $i$ (integer division), the weight may be chosen with any prescribed columns $f$ of height at least $n$ and determinant
power $e_w+f_w(n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A row length is half the difference between an entry of $l_w$ and the smallest entry $2e_w+1-n$, so at most $\beta$; the boxes are counted by rows. The largest entry is at least $2e_w+n-1$ and the smallest is $2e_w+1-n$, which bounds
$\abs{e_w}$. (b) By parity an entry of $l_w$ is determined by its half, so the halves are distinct integers. Sort them; the numbers $\kappa(1),\dots,\kappa(n-1)$ are the gaps between consecutive halves less one, and $\kappa(n)$ is the gap
between the smallest half and the bound $g$; with $g$ chosen from $e_w$ this gives the weight, the columns above $n$ being free because the parameter does not see them.
\end{proof}

\begin{lemma}[Branching pairings]\label{lem:branching-pairing}
Let $(\kappa,e)$ be a weight of $\GL_{n+1}$ with doubled parameter $l'$ and $(\kappa',e')$ one of $\GL_n$ with doubled parameter $-l$, with $l$ and $l'$ interlacing, and all signs $1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $l$, $l'$ interlace, the highest weights interlace: entry $q$ of the highest weight of $(\kappa_0,e_0)$, the weight of parameter $l$, lies between the entries $q+1$ and $q$ of that of $(\kappa,e)$; so $\kappa_0$ arises from $\kappa$ by
removing a horizontal strip, and has at most as many boxes below height $n$ as $\kappa$ has below height $n+1$.
\item A duality $A$ between $(\kappa',e')$ and $(\kappa_0,e_0)$ satisfies $\abs{v'\cdot Av}\le\norm{v'}\norm v$ in the Gram norms.
\item A branching pairing exists: the composite of the branching matrix from $\kappa$ to $\kappa_0$ and the duality $A$. Its pairing is invariant under $g$ on the left and $\mathrm{diag}(g,u)$ on the right up to $\prod_\tau\det u_\tau^{N_\tau}$ with
$\abs{N_\tau}$ at most the number of boxes plus $\abs{e_\tau}$; if $M$ bounds the number of boxes, it is at most $(M^M)^3$ times the product of the Gram norms; and for each real point $g$ there is $c$ with
\[
  \int_{[\U(V)]}\eta(x)\varphi(\mathrm{diag}(x,u)g)\,dx=\frac c{[K_0:K\cap K_0]}\sum_{h}\frac{\eta(h)\cdot B\,\varphi(\mathrm{diag}(h,u))}{\#\mathrm{Aut}(h)}
\]
for algebraic forms $\eta$, $\varphi$ of level $K$, read as functions, the sum over the classes of finite points.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Take the index $i$ at position $q$ of $l_w$ and $j$, $j'$ at positions $q$, $q+1$ of $l'_w$: more than $q$ entries of $l_w$ but only $q$ of $l'_w$ would exceed $l'_w(j)$, and more than $q+1$ of $l'_w$ but only $q$ of $l_w$ would exceed $l_w(i)$.
The entry of a highest weight is the determinant power plus a row length, which turns the inequalities of parameters into those of rows; the difference $d_q$ of entry $q$ of $(\kappa_0,e_0)$ and entry $q+1$ of $(\kappa,e)$ is the
number of the columns of height $q+1$ that keep their box, so the removed boxes form a horizontal strip. Each row of $\kappa_0$ is at most the row of $\kappa$ with the same number, and no height lies strictly between $n$
and $n+1$, which compares the boxes. (b) The pairing with $v$ is the hermitian product with a vector of the same Gram norm, and Cauchy--Schwarz applies. (c) By (a), the branching matrix $b$ from $\kappa$ to $\kappa_0$ exists
(\cref{prop:branching}, the Pieri rule for a horizontal strip), is equivariant for $\mathrm{diag}(g,u)$ up to a power of $u$, has bounded norm and satisfies multiplicity one; compose it with $A$. The bound on $\abs{N_\tau}$ is that on the power of
$u$. By multiplicity one, the integral over the real points of the pairing of the real parts is a multiple of the pairing of the values, and for definite groups the integral over the quotient is the class sum of the
finite parts weighted by the inverse orders of the stabilisers, divided by the index of the level.
\end{proof}

\begin{lemma}[Weights and bounds on the last path]\label{lem:last-weights}
Fix a half $z$ of the last path, through the nodes $(z,i,m)$, $i\le m$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are columns $\kappa$ and exponents $e_i$ such that the rank grows from $i$ to $i+1$ with no column of height strictly between the two ranks, $e_i$ is the weight at the upper end of the edge character plus the number of
columns whose height is the rank at $i$, the weight at the lower end is $e_{i+1}$, and $(\kappa,e_i)$ has doubled parameter $-$ the parameter of the forms moved along the half.
\item The spaces of the last path are standard definite spaces; their ranks are at most $2n_m$, the exponents are at most $\lceil20b\rceil$ in absolute value, and the weights have at most $\lceil b\rceil r^4$ boxes.
\item The level of the node $(z,j,m)$, the integral points whose reduction modulo $\mathfrak m$ lies in the level of the node, lies in the principal level $J(\mathfrak b)$; it is $J(\mathfrak m)$ on $Y_m$ and $J(\mathfrak b)$ elsewhere.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose $\kappa$ to fit the parameter at $j=0$, with $\Delta-t-z$ columns of each height $\operatorname{rk}(j)$, $j\ge1$, and no other columns higher than $\operatorname{rk}(0)$. The parameters at larger $j$ follow by induction: across an edge where
the weight lifts, the parameters correspond exactly when the second is that of the new weight (\cref{thm:B-theta-ds}), the lift weight growing by $\Delta$ from $j+1$ to $j+2$ and half the rank by $t+z$ in two steps. (b) At $z$ false,
$i=0$ the space is $Y_m$, which is standard; the other nodes are diagonal with all signs $1$ (\cref{prop:grids}). The ranks are $n_j=k+j(t+1)$ up to the line; the exponents and the boxes are bounded by \cref{lem:regular-weights}(a) with
the bound $\beta$ on the parameters, compared with $b$ and $r$ by the choice of the data. (c) The level of a node is trivial or the kernel of the reduction modulo $\mathfrak b$, and reducing in two steps is reducing modulo $\mathfrak b$.
\end{proof}

\begin{lemma}[Class sums on the last path]\label{lem:last-classes}
Let $\Psi$ be a path datum on the last path and let the forms $y'$, $\varphi$ have the levels at the outer ends of the two halves.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $g$ be a node family and $u$, $u'$ integral points reducing to the members of $g$ at the ends of an edge of the last path. The Weil representation of $(u,u')$ for the kernel of the edge takes the datum of $gS$ on this edge to that of $S$
times the character of the edge at the determinants.
\item Moving the data of all lifts by a family $a$ of elements of the levels along the last path, with $a$ at $\tilde Y^m_m$ equal to $\mathrm{diag}(a_{Y^m_m},1)$, does not change the sum against $\Psi$ of the pairings of linear images of the
tensors of the data; consequently the sum over $S$ of $\Psi(S)$ times the branching pairing of the lifts at $h$ and at $\mathrm{diag}(h,u^m)$ is right invariant under the level of $Y^m_m$, and it is smooth and left invariant under the rational
points.
\item If a property of vectors at points holds at $j=0$ for the values of the two forms and is preserved by the kernels, and $\norm{\sigma(Ma)}\le R$ for each pairing $a$ of vectors with the property at corresponding points of $Y^m_m$ and
$\tilde Y^m_m$, then $\Xi$ is a sum of at most $L$ times the product of the class numbers of the $2m+1$ levels numbers with this bound, with $L\le N\cdot N_{\mathfrak m}^{2m}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) What remains after the substitution is the action of the Weil representation on the indicator of the matrix of the edge, which is translation of the matrix by the two members and the character of the edge. (b) The residues of
$a$ form an admissible family, and $\Psi$ is fixed by such families up to the characters of the edges; by (a) acting by the members on the data of $gS$ gives those of $S$ times the same characters, which cancel. For the level of
$Y^m_m$, act by $u$ and $\mathrm{diag}(u,1)$ at the node $(m,m)$ of the two grids and by $1$ elsewhere; the residue of the second is $\mathrm{diag}(r,1)$ with $r$ that of $u$, in the level. The values of the two chains at $h$ and at the block point are
linear images of the tensors of their data. Each lift is an algebraic form, with an open stabiliser and automorphic, and the second is pulled back along $h\mapsto\mathrm{diag}(h,1)$; so the integrand is smooth and left invariant. (c) By (b)
the integrand of $\Xi$ is invariant under the levels in each variable, so the last integral and both chains of lifts are plain sums over classes: the chain in grid $\tilde Y$ is a sum over classes using the family that is $a$ in this
grid and $1$ in the other, and likewise the chain in grid $Y$. Each term is a sum over the tuples $S$ of pairings of reached vectors with coefficients $\Psi(S)$, and $\Psi(S)$ is a sum of at most $N$ roots of unity; there are at most
$N_{\mathfrak m}^{2m}$ tuples (\cref{lem:tuples}(c)). The integrals commute with the sum, the integrands being smooth and invariant.
\end{proof}

\begin{proposition}[The last path]\label{prop:last-path}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every regular doubled parameter is twice the Harish-Chandra parameter of a weight, and a bound $\beta$ on its entries bounds the number of boxes by $\#\Phi\cdot n\beta$ and the determinant power.
\item Branching pairings exist.
\item At every real point $g$ there is $\beta$ such that for every twist, $y'$ and $\varphi$, the period of $\Psi$ on the last path at $g$ is $\beta\,\Xi(\Psi_\vartheta;y',\varphi)/N_{\varpi Q}$, where $N_{\varpi Q}$ is the order of the general linear group
of $Y_m$ modulo $\varpi Q$.
\item For a path datum whose values are sums of at most $N$ roots of unity, $\Xi$ is a sum of at most $N\cdot N_{\mathfrak m}^{2m}$ times the product of the class numbers of the $2m+1$ levels that occur, of pairings of vectors
reached by the lifts.
\item (Denominators.) There is $0<N_0\le\exp(x^{99}b^2)$ such that for every twist, path datum, pair of forms of gauge at most $1$ and prime $p\nmid\Nm Q$, $N_0\Xi$ is $p$-integral.
\item (Size.) At the trivial twist, if the conjugates of the values of the two forms have squared norms at most $B_0$, $B_1$, then $\abs{\sigma\Xi}\le\exp(x^{200}b^2)\sqrt{B_0B_1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) is \cref{lem:regular-weights}. (b) is \cref{lem:branching-pairing}(c), applied to the weights of \cref{lem:last-weights}(a) at the two nodes $(m,m)$; their parameters interlace by
\cref{prop:grids}(c).

(c) \emph{Lifts along the last path are algebraic.} For each half and $j\le m$ there is a constant $c_j$ such that for every twist and tuple $S$ the image of a form $F$ at $(z,0,m)$ along the first $j$ edges is, read as a function, $c_j$
times the ratio of the indices of the levels at the two ends times the algebraic chain of lifts of $F$ with the data of $S$. By induction on $j$: no lift is made at $j=0$, and $F$ is recovered from its algebraic form; each edge is a
theta lift between standard definite spaces (\cref{lem:last-weights}(b)) with the datum the indicator of a matrix times a power of the vacuum scale, so it is a constant over the index of the level at its lower end times the
algebraic lift, and the index at its upper end does not depend on the twist. \emph{The period.} The period along the last path is the diagonal period at $(m,m)$; insert the two chains and apply \cref{lem:branching-pairing}(c) at the
real point $g$. For each $S$ the term of the period is a constant times the term of $\Xi$ without the factor $\Psi(S)$, divided by the index of the level at $Y_m$; the index at $Y^m_m$ cancels and those in grid $\tilde Y$ do not depend
on the twist. The index of the level $J(\mathfrak m)$ on $Y_m$ and the order $N_{\varpi Q}$ differ by a constant factor, as in the proof of \cref{prop:first-path}(c).

(d) is \cref{lem:last-classes}(c) with the property of being reached by the lifts.

(e) \emph{One lift.} Let $d$ be the product of powers of $M$ and the prime $d_0$ of the data that takes the datum of an edge to standard data and pays for the boxes of the diagram (the ranks being at most $2n_m$ and the boxes at most
$\lceil b\rceil r^4$). For $p\nmid\Nm Q$ and an embedding of $\C$ into $\C_p$, $d$ times the datum of each edge of the last path raises $p$-adic gauges by at most $1$ (\cref{thm:one-lift-gauge}(b), (c)). \emph{The flip scalar.} The flip scalar
$u=\overline{t\alpha}/(t\alpha)$ becomes integral after multiplication by $\Nm Q\cdot M^{\lceil b\rceil}q_1$, because $t$, $q_1\alpha$ and $\alpha^{-1}$ are integral and $t$ divides $\Nm Q\cdot M^{\lceil b\rceil}$; as $\Nm Q$ is a $p$-adic unit,
$(M^{\lceil b\rceil}q_1)^{m\abs l}\det(u^m)^{-l}$ has $p$-adic absolute value at most $1$ for every integer $l$. \emph{The pairing.} By the equivariance of \cref{lem:branching-pairing}(c), the pairing of $v'$ at $h$ and $v$ at $\mathrm{diag}(h,u^m)$ is the
inverse of $\prod_\tau\det u'^{N_\tau}$ at $u'=(u^m)^{-1}$ times the pairing of the translated vectors, which have integral entries when the gauges are at most $1$; the product $N_1$ of the numbers $(M^{\lceil b\rceil}q_1)^{m\abs{N_\tau}}$ clears the
character, and elements of absolute value at most $1$ form a ring. \emph{The sum.} By (d), $\Xi$ is a sum of branching pairings of vectors obtained from the forms by $m$ lifts each; after $j$ lifts, $d^j$ times the vector has gauge at most
$1$. Put $N_0=N_1d^{2m}$; the $p$-integral numbers form an additive group, which contains $N_0\Xi$. The bound $\log N_0\le x^{99}b^2$ is a comparison of the logarithms of the constants of the data.

(f) At the trivial twist the class numbers of the levels along the last path are at most $\exp(x^{99}b^2)$. The operator by which the datum of an edge carries a value at one point to a value at another multiplies the Gram norm of
every conjugate by at most $\exp(x^{99}b^2)$: the datum is the indicator of one matrix, so the size bound for jets applies with size $1$ (\cref{thm:jet-size}), each row length being at most the number of boxes. After $j$ lifts the norm
is at most $\exp(jx^{99}b^2)$ times its bound at the start; the branching pairing is at most $(M^M)^3$ times the product of the norms by \cref{lem:branching-pairing}(c) with $M=\lceil b\rceil r^4$; and the number of terms is $L$ times the
$2m+1$ class numbers (\cref{lem:last-classes}(c)). Multiplying, with $N$ and $N_{\mathfrak m}$ fixed at the trivial twist, gives $\abs{\sigma\Xi}\le\exp(x^{200}b^2)\sqrt{B_0B_1}$.
\end{proof}

\subsection{The auxiliary forms}\label{ss:auxiliary-theorem}
A target form $y$ is \emph{auxiliary} for scalars $\gamma(\vartheta)$, one for each $m$-fold twist, if $\gamma(\vartheta)\Theta_\vartheta y$ is integral at every prime not dividing $\Nm Q(\vartheta)$ and every conjugate of $\Theta_1y$ has
squared norm at most $\exp(2x_1^2b^2)$.
\lean{New.Data.lastPathBound, New.Data.liftDenominator, New.Data.liftDenominator_smul_lastPathEdgeDatum_mem_raises, New.Data.generator_inv_mul_normQ_mul_star_mem, New.Data.norm_mul_det_flipScalar_zpow_le_one, New.Data.exists_norm_mul_lastPathPairing_le_one, New.Data.exists_mul_lastPathPeriod_mem_embValRing, New.Data.card_stdClasses_lastPathLevel_le, New.Data.sqrt_weylNormSq_lastPathKernel_le, New.Data.norm_lastPathPeriod_le, New.Data.exists_integral_lowerChainUpTo_eq_lastPathPeriod, New.Data.DualVector, New.Data.dualPairing, New.Data.isDualPairing_dualPairing, New.Data.dualHook, New.Data.dualHook_mul_exp_le, New.Data.mem_embValRing_of_dualPairing_eq_dualHook_mul, New.Data.weylNormSq_le_of_dualPairing, New.Data.lastPathDelta, New.Data.lastPathConjDelta, New.Data.lastPathToAlgForm_lastPathConjDelta, New.Data.fixedByOuterLevels_lastPathConjDelta, New.Data.integral_lastPathConjDelta_mul, New.Data.weylGauge_lastPathConjDelta_le_one, New.Data.weylNormSq_lastPathConjDelta_le, New.Data.exists_dualPairing_eq_mul_lastPathPeriod, New.Data.exists_lowerChain_integral_and_weylNormSq_le, New.Data.span_isShort_eq_top_gridLevelForms, New.Data.exists_span_short_lifts_eq_top}

The values of the chain are read through \emph{delta forms}. Let $A$ be the integer matrix of the invariant pairing of the dual weight on $Y_m$, that of the conjugate forms, with the weight of $Y_m$, normalised at the highest
vector; its \emph{hook number} $h_A$ is the square norm of the highest weight polynomial for the pairing by differentiation, a positive integer. For a finite point $x$ of $Y_m$ and a vector $v$ of the dual weight, the delta form
$\delta_x(v)$ is the algebraic form of the dual weight and level $J(\varpi Q)$ supported on the class of $x$ with value $v$ there.

\begin{lemma}[Delta forms]\label{lem:delta-forms}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The pair $(\delta_x(v),\varphi)$, $\varphi$ of level $\mathfrak b$ on $\tilde Y^m_0$, has the levels at the outer ends of the last path.
\item The index of the level times the integral of $\delta_x(v)$ against $\Theta_\vartheta y$ is the pairing of $v$ with the value at $x$ of the algebraic chain of $y$, divided by the dimension of the weight.
\item If $x$ is integral above $p$ and $v$ an integer vector, $\delta_x(v)$ has $p$-adic gauge at most $1$; the conjugates of its values are no longer than those of $v$.
\item If the pairing of a vector $\zeta$ of the weight of $Y_m$ with every integer vector of the dual weight is $h_A$ times a $p$-integral number, then $\zeta$ is $p$-integral. If $\abs{\sigma(v\cdot A\zeta)}\le K\norm{\sigma v}$ for every $v$, then
$\norm{\sigma\zeta}^2\le K^2$.
\item $h_A\exp(x^{99}b^2)\exp(x^{200}b^2)\le\exp(x^{201}b^2)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The level of the delta form contains the principal level of $\mathfrak m$, which is the level at the outer end of the half in $Y$; reduction modulo a place of $\varpi Q$ factors through reduction modulo $\mathfrak m$. (b) The integral is a
class sum, which the delta form reduces to its term at $x$; the division by the dimension is the factor of Schur's orthogonality relations for the weight paired with its dual. (c) The gauge of an integer vector at an integral
point is at most $1$; the level $J(\varpi Q)$ reduces to $1$ at the chosen places, so the stabilisers are trivial (\cref{prop:free-levels}) and the values of $\delta_x(v)$ are
$v$ on the class of $x$ and $0$ elsewhere. (d) There is an integer matrix $C$ with $CA=h_A\cdot1$, since $A$ is a duality normalised at the highest vector; so $h_A\zeta_i$ is the pairing of $\zeta$ with the
$i$-th row of $C$, an integer combination of pairings with integer vectors, hence $h_A$ times a $p$-integral number, and $\zeta_i$ is $p$-integral. For the norm, the squared norm of $\sigma\zeta$ is its pairing with a vector of the
same norm. (e) compares the logarithm of the hook number, a product of hook lengths of a diagram with at most $\lceil b\rceil r^4$ boxes, with $x^{201}b^2$.
\end{proof}

\begin{theorem}[Auxiliary forms]\label{thm:auxiliary-forms}
There are an integer $e$ and numbers $\gamma(\vartheta)\ne0$ with $\gamma(1)=1$ and
\[
  \abs{\gamma(\vartheta)}=(\Nm Q)^{e/2}\prod_{0\le i,j<m}\varrho^{\rm turn}_{i,j}(\vartheta),
\]
such that the target $\mathcal T$ is spanned by forms that are auxiliary for $\gamma$. If a family of twists $\xi_\iota$ has small ratios, the inverses of the $\abs{\gamma(\xi_\iota)}$ form a family of height at most $m^2tx_1$.
\end{theorem}
\lean{New.Data.IsAuxiliaryForm, New.Data.IsAuxiliaryForm.smul_lift_mem_integralForms, New.Data.IsAuxiliaryForm.normSqAt_lift_le, New.Data.exists_span_isAuxiliaryForm_eq_top, New.Data.HasSmallRatios.heightLe_inv_rpow_mul_prod_turnRatio}

\begin{proof}
\emph{Back through the turns.} Let $\Psi^{\rm first}_\vartheta$ be the path data of \cref{prop:first-path}(c), with the constant $\alpha$ and the flat restriction $r$ at $g$ of \cref{prop:first-path}(b), and let $c(\vartheta)$ be the constants of
\cref{thm:turns}(d), with $\Psi_\vartheta$ the path data on the last path that the transfer gives from $\Psi^{\rm first}_\vartheta$. By \cref{prop:last-path}(c), $\Psi_\vartheta\propto\Xi/N_{\varpi Q}$; by the transfer, $\Psi^{\rm first}_\vartheta\propto\Xi/(N_{\varpi Q}c(\vartheta))$. Hence, by
\cref{prop:first-path}(c), the index of the last level times the pairing of $y'$ with $\Theta_\vartheta(r\varphi)$ is $\beta\,\Xi(\Psi_\vartheta;y',\varphi)/c(\vartheta)$, with one constant $\beta$ for all twists and forms, the index and $N_{\varpi Q}$ differing by a constant.

\emph{Values.} Take $y'=\delta_x(v)$, admissible by \cref{lem:delta-forms}(a). Put $u_\vartheta=(c(\vartheta)/c(1))\Theta_\vartheta(r\varphi)$. By \cref{lem:delta-forms}(b) the pairing of $v$ with the value of
$u_\vartheta$ at $x$ is $\beta'\,\Xi(\Psi_\vartheta;\delta_x(v),\varphi)$, with $\beta'$ independent of $\vartheta$, $x$, $v$ and $\varphi$. In case $\beta'=0$ these pairings vanish, the forms $\Theta_\vartheta(r\varphi)$ are $0$, and the choice $s=1$ below serves; otherwise choose $s\ne0$ with $s\beta'=h_AN_0$.
\emph{Integrality.} Let $\varphi$ have $p$-integral values at a prime $p\nmid\Nm Q$ (gauge at most $1$). By \cref{lem:delta-forms}(c) and \cref{prop:last-path}(e), $N_0\Xi$ is $p$-integral for integer $v$, so the pairing of every integer $v$ with the
value of $(c(\vartheta)/c(1))\Theta_\vartheta(s\,r\varphi)$ at an integral $x$ is $h_A$ times a $p$-integral number, and by \cref{lem:delta-forms}(d) the values are $p$-integral, every class having a representative integral above $p$. \emph{Size.} At the trivial twist, if the
conjugates of the values of $\varphi$ have squared norm at most $B$, then by \cref{prop:last-path}(f) and \cref{lem:delta-forms}(c) the conjugate of the pairing is at most $h_AN_0\exp(x^{200}b^2)\sqrt B\norm{\sigma v}$, and by \cref{lem:delta-forms}(d), (e)
the conjugates of the values of $\Theta_1(s\,r\varphi)$ have squared norm at most $\exp(2x^{201}b^2)B$.

\emph{Spanning.} The forms of level $\mathfrak b$ on $\tilde Y^m_0$ are spanned by forms whose algebraic forms are \emph{short}: values integral at every prime and conjugates of squared norm at most $\exp(x^{99}b^2)$ (transport along the
isomorphism between algebraic forms and forms of level $\mathfrak b$, and use an integral basis of the lattice of integral algebraic forms, whose conjugates are bounded by the class numbers and the Weyl module). Since $r$ is onto
(\cref{prop:first-path}(b)), the forms $s\,r\varphi$ for short $\varphi$ span the forms of level $J_M$ on $Y_0$; for them the lifts are integral as above and the conjugates of $\Theta_1$ have squared norm at most
$\exp(2x^{201}b^2+x^{99}b^2)\le\exp(x^{202}b^2)$. Apply an integral multiple of the projection to the target, an element of the group algebra of $\bar G$ that
commutes with the lifts (\cref{prop:lower-chain}(b)): it is onto the target, so it maps a spanning set to a spanning set, the lifts stay integral, and the logarithms of the squared norms of the conjugates
become at most $x^{99}+x^{202}b^2\le2x_1^2b^2$. Put $\gamma(\vartheta)=c(\vartheta)/c(1)$, so that $\gamma(1)=1$. The modulus of $\gamma$ is that of $c$ up to a norm power by
\cref{prop:moduli}(a), with $f=\prod\varrho^{\rm turn}_{i,j}\ge0$ and $f(1)=1$.

\emph{The height bound.} The norm power is prime to the prime of $\iota$, so it does not raise the height, and each of the $m^2$ turn ratios is a ramified ratio (\cref{lem:square-chars}(a)), a product of $t$ inverse ratios of $L$-values of a
ramified pair at a power of $\xi_\iota$, each of height at most $x_1$ for a family with small ratios (\cref{def:small-ratios}).
\end{proof}

\section{The comparison operator}\label{sec:comparison}

The factorisation of \cref{thm:factorisation} reduces the height of $Z(1)/Z(\xi_\iota)$ to that of the ratios $Z_j(1)/Z_j(\xi^j_\iota)$ of single lifts. To bound the latter, the
twisted lift $\Theta_{j,\vartheta}$ is compared with a twist-free map through an operator $U_\vartheta$ on the forms on $V_j$ (\cref{thm:comparison-operator}):
$\langle\Theta_\vartheta y',U_\vartheta\Theta_\vartheta y\rangle$ is a ratio of Hecke values times a fixed positive form, $U_\vartheta$ keeps integrality away from $Q$, takes lifts to forms orthogonal to the
false lifts, and $U_1$ is short. The operator is $U_\vartheta=n_{\rm Aut}h_k^2\,\mathrm{glue}_\vartheta\,\mathrm{glue}_\vartheta^*$, where $\mathrm{glue}_\vartheta$ builds forms on $V_j=V''\oplus V^\circ$ from tuples of forms on a
smaller definite space $V^\circ$ across a change of lattice, using \emph{first factors} on $V''$ obtained from three applications of the exchange identity, after which only a
number is left of the twist.

The section is organised as follows. The three exchanges turn a twisted theta series on $\U(W_j)$ into the twist-free functions $\mathsf F_i$, the first two by producing a fixed form, the carrier, on a space of
signature $(2m,m)$ (\cref{ss:three-exchanges}). The first factors and the gluing are defined and their integrality and sizes bounded in \cref{ss:gluing}. That the resulting map $\Theta^\circ$ is injective is a spanning
statement for products of theta series, proved by an isolation argument at the peaks of a form (\cref{ss:products-span}). The comparison operator is assembled from a tight frame in \cref{ss:comparison-operator}.

\subsection{The three exchanges}\label{ss:three-exchanges}
Fix $1\le j\le m$. Let $S$ be the space of signature $(2m,m)$, $I_n$ the standard definite space of rank $n$, $W^\flat=I_{6m+1}$, $V''$ the definite space on the indices of $W_j$, $(I_j)^-$,
$I_{3m-j}$ and $W^\flat$, and $V^\circ$ the definite space on the $r$ indices of $W_j$ and $t-9m-1-r$ further ones. The \emph{carrier} $\varphi^\circ$ is the theta lift of the constant function $1$ from the
unitary group of the negative definite $I_m^-$ to $\U(S)$, with the polynomial $\prod_\tau\det(y^-_\tau)^{2m}$; the \emph{carrier coefficients} $\mathsf a(h)c(\det h)$ are class sums over $\U(I_m)$ of theta kernels with
characters $c$, $1$. A \emph{choice} $i$ is a $3m\times\operatorname{rk}V''$ matrix $\Lambda$ modulo $\varpi^2$ with a class of $\U(W^\flat)$ at level $\varpi^2$ and a selection of rows; the function $\mathsf F_i$ on $\U(W_j)$ is the
integral over $[\U(S)]$ of the carrier against the theta kernel of $(S,W_j\oplus\mathrm{padding}\oplus W^\flat)$ with the trace character of $\Lambda$ as finite datum and a padded product of minors as
polynomial. The \emph{exchange pairs} of $j$ are three critical pairs: $(\mu^0_j\upsilon^n,z_*)$ with $n=j+(t-11m-1)/2$ and the main point $z_*$, and $(\upsilon^{-z_\pm}\chi^{\pm j},z_\pm)$ for the two signs. The
\emph{Hecke value product} $\Gamma_j(\vartheta)$ is the product over the three pairs of $L_*$ at the inverse characters twisted by $\vartheta$ or $\vartheta^{\pm1}$, for the chosen places and $Q$.
\lean{New.Rows.span_piM, New.Rows.stackedDet, New.Rows.unitModulus, New.Rows.carrierForm, New.Rows.carrierCoeff, New.Data.untwistedModulus, New.Data.ideal_untwistedModulus_eq_span, New.Data.CarrierIndex, New.Data.FlatIndex, New.Data.SecondFactorIndex, New.Data.SecondFactorClasses, New.Data.rowIndexOfNumber, New.Data.RowChoice, New.Data.shortRows, New.Data.twistedChiMPow, New.Data.twistedChiMPow_hasWeight, New.Data.PadIndex, New.Data.FirstFactorIndex, New.Data.padSigns, New.Data.negIndex, New.Data.posRowIndex, New.Data.untwistedDescentPair, New.Data.DetIndex, New.Data.paddedMinorProd, New.Data.firstFactorCharExp, New.Data.carrierChar, New.Data.carrierChar_hasWeight, New.Data.firstFactorChar, New.Data.ChoiceIndex, New.Data.choiceFn, New.Data.card_detIndex_add_firstFactorCharExp, New.Data.nStar, New.Data.two_mul_r_le_b, New.Data.mul_nStar_add_t_le_halfGap, New.Data.nStar_pos, New.staircaseWeight_of_eq_one, New.staircaseWeight_of_eq_neg_one, New.Data.orderW, New.Data.conjHolomorphicWeight, New.Data.kernelWeight, New.Data.kernelWeight_of_eq_one, New.Data.kernelWeight_of_eq_neg_one, New.Data.six_mul_r_le_n, New.Data.hundred_mul_m_add_nine_lt_k, New.Data.t_eq_five_mul_r, New.Data.card_firstFactorIndex, New.Data.two_mul_card_detIndex_add_le, New.Data.conjHolomorphicWeight_eq_add_kernelWeight, New.Data.conjHolomorphicWeight_of_eq_one, New.Data.conjHolomorphicWeight_of_eq_neg_one, New.Data.mul_nStar_le_sum_colsMinus, New.Data.abs_conjHolomorphicWeight_le, New.Data.isKDominant_kernelWeight, New.Data.isKDominant_conjHolomorphicWeight, New.Data.hasHolGap_kernelWeight, New.Data.hasHolGap_conjHolomorphicWeight, New.Data.isPosFirstOrder_orderW, New.Data.paramW_lt_of_orderW_lt, New.Data.fact_piM_pow_ne_zero, New.Data.places_twistModulus, New.Data.isTameFor_of_hasWeight, New.Data.isTameFor_twistedChiMPow, New.toPoly_coeff_nablaBasis, New.schur_mulVec_coeff_nablaBasis, New.Rows.exists_int_weylRep_invariant_fockPoly_eq_smul_monomial}
\lean{New.Data.signPoint, New.Data.mainPairPoint, New.Data.k_add_six_le_t, New.Data.signPoint_mem_Icc, New.Data.mainPairPoint_mem_Icc, New.Data.k_add_t_add_one_le_liftWeight, New.Data.liftWeight_le_four_mul_b, New.Data.exponent_add_mainPairPoint_le_liftWeight, New.Data.chiMLocal_zpow_eq_one_of_not_isChosen, New.Data.exchangePair, New.Data.heckeValueProd, New.Rows.exists_mul_stdClassSum_modKernelStdSpace_eq_one, New.Rows.exists_stdClassSum_modKernelStdSpace_neg_eq_one, New.Rows.exists_mul_stdClassSum_eq_carrierForm, New.Rows.carrierForm_mem_rapidOfLevel_and_isAdelicHol, New.Rows.fockInner_realPairWeil_variableMinor_pow_eq_self, New.Rows.carrierForm_ne_zero, New.Data.enlargedSpace, New.Data.enlargedPoint, New.Data.signOrder, New.Data.signs_eq_blockSigns_signOrder, New.Data.invariantTraceChar, New.Data.invariantTraceChar_mul, New.Data.twistedChiMod, New.Data.thirdExchangeKernel, New.Data.thirdExchangeLeftSide, New.Data.firstFactorChar_mul_upsilonU1_pow, New.Data.isTameFor_twistedChiMPow_mul_carrierChar, New.Data.matchedPoly_constantRows, New.Data.integral_carrierForm_mul_eq_card_mul_choiceFn, New.Data.exists_mul_thirdExchangeLeftSide_eq_choiceFn, New.Data.productDatum, New.Data.stdClassSum_thirdExchangeKernel_productDatum, New.Data.stdClassSum_thirdExchangeKernel_eq_productDatum, New.Data.thirdExchangeLeftSide_eq_kernelClassSum, New.Data.goodForms_mem_rapidOfLevel, New.Data.polyVector_letterPoly_mem_holomorphicData, New.Data.exists_choiceFn_eq_mul_kernelClassSum, New.Data.mul_choiceFn_mem_rapidOfLevel, New.Data.isAdelicHol_choiceFn}
\lean{New.Rows.FixesColsOff, New.Rows.rowStabilizer, New.Rows.columnDatum, New.Rows.columnDatum_mul_ite_eq_ite_mem_rowStabilizer, New.Rows.isRapid_modKernel, New.Rows.hasLeftInv_of_isUnit_det_toRows₁, New.Rows.areMatched_det_mul, New.Rows.integrable_and_mul_stdClassSum_eq_integral_mul, New.Rows.mul_stdClassSum_eq_integral_mul_modKernel, New.Rows.integral_mul_modKernel_sum_translates, New.Rows.stdClassSum_tower, New.Rows.signedRowSubst, New.Rows.realPairWeil_ratEmbed_inv_polyVector, New.Rows.modKernelStdSpace_stdEmbFin_mul, New.Rows.fixesLeft_modKernelStdSpace, New.Rows.stdClassSum_rowStabilizer_eq}

Here the numbers of the data are: the rank $r$ of $W_j$, $k=r+1-m$, $t=5r$, the gap $\Delta=2r^8$, $\Delta'=\Delta/2-(t+1)/2$, $r_+=k+j-1$ the number of positive signs of $W_j$; the points are $z_+=m$, $z_-=m/2$ and
$z_*=7(m/2)+k/2$. The \emph{characters} are $\chi'=\chi^j\vartheta$, $\nu''=\mu^0_j\vartheta\,\upsilon^{j+\lfloor(t+k-1)/2\rfloor}$, the character of the $j$-th lift times a power of $\upsilon$, and the \emph{carrier character}
$\nu^\flat\upsilon^m=\nu''\upsilon^m/\chi'$, which is free of the twist and has trivial tame part. The \emph{padded polynomial} is $P=\prod_\tau\det(y^-_\tau)^{e'(\tau)}\prod_{h<r_+}\det(y_{\tau,h})^{k^+(\tau,h)}$ on $(S,W_j\oplus I_j^-\oplus I_{3m-j})$, with
$y^-_\tau$ the $m\times m$ block in the $m$ chosen negative rows and $y_{\tau,h}$ the $2m\times2m$ block in the $2m$ rows starting at the basis vector of number $h$ of $W_j$, and $k^+$ the column counts of the diagram
$\mu^+$ of the $j$-th lift; on $W^\flat$ the polynomial is the product of determinants pairing the chosen rows of a short basis of the class with the positive variables. The index set $\mathrm{Det}_\tau$ has one
element for each column of $\mu^+$ at $\tau$: $k^+(\tau,h)$ for each height $h<r_+$ and $\Delta'$ of height $r_+$.

\begin{lemma}[Numerics of the exchanges]\label{lem:exchange-numerics}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\#\mathrm{Det}_\tau+j+\lfloor(t+k-1)/2\rfloor=\kappa_j(\tau)$; $\#V''=r+9m+1$; $6r\le n_m$, $100m+9<k$, $k+6\le t$, $2r\le b$, and $2(\#\mathrm{Det}_\tau+\#V''+m)\le5b$.
\item $z_\pm,z_*\in[1,t]$; $k+t+1\le\kappa_j\le4b$; and $n+z_*\le\kappa_j$ for $n=j+(t-11m-1)/2$. Hence the three exchange pairs are critical pairs, ramified at the chosen places.
\item With $n_*=2ft^3$, $300n_*+t\le r^8$.
\item For $c\ne0$ and a twist $\vartheta$, a character of weight $\gamma$ with tame part $\psi\cdot\mathrm{tame}(\vartheta)$, $\psi$ nontrivial exactly at the chosen places, is tame for $\varpi^cQ$; in particular so is $\chi'$, and so is $\chi'\nu^\flat\upsilon^m$, of
weight $m-\#\mathrm{Det}_\tau$, with the residue character of $\chi'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $h<r_+$ the number of columns of height $h$ is the successive difference of the shifted target parameter minus one, so the sum telescopes, and $k$ is even and positive; the other statements compare the numbers of
the data. (b) The first two are comparisons of the data, the weights $\kappa_j=\kappa_0+j\Delta$ growing by the gap; the third is the same comparison with the explicit values. The weights of the pairs are $-(\kappa_j-n)$ and $-z_\pm$,
between their points and $4b$, and their tame parts $\omega^j$, $\omega^{\pm j}$ are nontrivial exactly at the chosen places, $\omega$ having order greater than $8m$ there. (c) is a comparison of powers of $r$. (d) The tame part of $\psi$ is
nontrivial exactly at the chosen places and that of $\vartheta$ exactly at $Q$; the two sets are disjoint and their union is the set of places of $\varpi^cQ$. The weight of $\chi'\nu^\flat\upsilon^m$ is that of $\nu''\upsilon^m$ minus $0$, which is
$m+j+\lfloor(t+k-1)/2\rfloor-\kappa_j=m-\#\mathrm{Det}_\tau$ by (a).
\end{proof}

For the one exchange, let $W=I_b\oplus W'$, $\mathfrak m\ne(1)$, $\chi$ a character of $\OO_E/\mathfrak m$, $e\colon r\hookrightarrow N$ and $w$ a family of rows modulo a quotient of the residue ring. The \emph{row stabiliser} $H$ is the group of invertible $A$
whose columns outside $e$ are those of $1$ and with $w\,\phi(A)=w$; the \emph{column datum} of $\sigma$ is $\chi$ of the determinant of the rows $e$ of $\sigma$ if $w\phi(\sigma)=w\phi(\iota_e)$, and $0$ otherwise.

\begin{lemma}[One exchange and the row stabiliser]\label{lem:one-exchange}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $F$ is left invariant under $H$, then the column datum of the columns $e$ of $z$, times $F(y)$ when $z$ has the columns of $1$ off $e$ and $0$ otherwise, equals $\chi(\det z)F(z^{-1}y)$ for $z\in H$ and $0$ for the other $z$.
\item If $\Psi'$ is invariant under right multiplication by invertible matrices, then $\Phi(x'\ x'')=\chi(\det x'')\Psi'(x''^{-1}x')$ and $\Psi\binom{y'}{y''}=\chi(\det y')\Psi'(y'')$ are matched for $\chi^{-1}$.
\item A theta kernel whose finite datum lives on left invertible matrices decays rapidly in the adelic point.
\item (One exchange.) If $c$ times the class sum of a kernel family $K\Phi$ is the integral over $[\U(V')]$ of the kernel of $(V',W)$ with datum $\Psi$ and polynomial $P$ on $W'$ for all matched $\Phi$, $\Psi$, then for $\Psi'$ as in (b) the
product of the kernel of $(V',I_b)$ at $h'$ with datum $\chi\circ\det$ and the kernel of $(V',W')$ at $g$ with datum $\Psi'$ is integrable, with integral $c$ times the class sum of $K\Phi$ for $\Phi$ as in (b); the same summed over the classes of
$\U(I_b)$ against coefficients.
\item (Tower.) If $f_0$ is left invariant under the rational points and right invariant under the integral points reducing into $H$, and $f$ is the sum of the right translates of $f_0$ by lifts of coset representatives of $H$, then
the class sum of $f_0$ at the level of $H$ is the class sum of $f$ at full level.
\item Rational points of $\U(I_b)$ act on a kernel of $(W,I_b)$ by a substitution of the polynomial times a power of the determinant; if the Fock vector of $P$ is fixed by the real group of $I_b$, the kernel is left invariant
under the rational points. Under these hypotheses the class sum at full level of the kernel with datum $\chi(\det x'')F(x''^{-1}x')$ equals the class sum at the level of $H$ of the kernel with the restricted datum, the column datum
of $\sigma$ times $F(x')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) On a matrix with the columns of $1$ off $e$, the column datum can be read on the whole matrix: for $z=1+u\iota_e^{\mathsf T}$ the columns $e$ are $\iota_e+u$ and their minor on the rows $e$ is $\det z$; both conditions on $w$ say
$w\phi(u)=0$. For $z\in H$ the invariance of $F$ gives $F(z^{-1}y)=F(y)$. (b) The block determinant functions of \cref{prop:matched}(a) for the function $f=\Psi'$ give the match $\chi(\det y')\Psi'(-y''y'^{-1})$, and the invariance of $\Psi'$ removes
the factor $-y'^{-1}$. (c) The datum vanishes on the matrices that are not left invertible modulo $\mathfrak m$, so in the theta series only vectors of full rank occur; high in a cusp of the first space these
are long, and the kernel is at most a constant times a Fock moment times $\mathrm{ht}(h)^B\mathrm{ht}(g)^{-M}$, for every $M$. (d) The function matched with
$\chi(\det x'')\Psi'(x''^{-1}x')$ is the product $\chi(\det y')\Psi'(y'')$ by (b), so its kernel factors along $I_b\oplus W'$; the integral converges because $y'$ is invertible on the support, by (c). The class sum is finite, so it commutes
with the integral. (e) The number of cosets cancels the index of the level. (f) The kernel is invariant under the rational point $\delta^{-1}$, which cancels the finite translation and leaves the real part of $\delta^{-1}$, acting on the
Fock vector by the substitution $x_\tau\mapsto(\delta^{-1})^{\mathsf T}x_\tau$ in the positive columns and $x_\tau\mapsto\delta x_\tau$ in the negative ones, times $\prod_\tau\det\delta^{q-\gamma_\tau}$. For the last claim, the datum $\Phi_0$ is $\Phi$ cut down to
$x''\in H$, by (a); the twisted translates of $\Phi_0$ by coset representatives of $H$ add up to $\Phi$, an invertible $x''$ lying in exactly one coset, and their kernels are right translates of the kernel of $\Phi_0$, the twist cancelling the
factor that the translation adds to $\chi(\det x'')$. (e) concludes.
\end{proof}

\begin{lemma}[The carrier]\label{lem:carrier}
Let $m=2e>0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (First exchange.) For exponents $k_\tau$ there is $C$ such that each $\alpha$ of weight $-k$ tame for $(\mathfrak m,\chi)$ has $\gamma$ with $\abs\gamma^2=C/L_*(\alpha^{-1}\upsilon^e,e)$ and $\gamma\sum_h\theta_{\alpha,\alpha}[\chi\circ\det,\prod_\tau\det(y_\tau)^{k_\tau}](g,h)=1$ on
$\U(I_m)$, the class sum at the stabiliser of the standard lattice.
\item (Conjugation.) There is $n$ of modulus one such that if $\gamma$ times the class sum on $I_m$ of the kernel of $(I_m,I_m)$ with characters $c^{-1}$, $c^{-1}$ and datum $\chi^{-1}\circ\det$ is $1$, then so is the conjugate of $\gamma$ times
$n/\chi(\eta)^m$ times the class sum of the kernel of $(I_m^-,I_m)$ with characters $c\upsilon^m$ and datum $\chi\circ\det$, $\eta$ the reduction of an element of norm $-1$.
\item The vector of $\prod_\tau\det(y^-_\tau)^{2m}$ in the Fock space of $(I_m^-,S)$ is fixed in the matrix coefficient: $\langle v,\Omega(u,1)v\rangle=\langle v,v\rangle$ for $u$ in the compact real group of $I_m^-$; hence the carrier is not zero, for every $m>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply \cref{cor:explicit-exchange} with $W=I_m$ and $V'=0$: the data $\chi\circ\det$ and $1$ are matched (the block determinant functions for the constant $1$), the integral over the trivial group is $1$, the polynomial of the
empty matrix is $1$, and with no rows to add the stacked determinant product is the product of powers of determinants; up to the factor $\alpha(\det x)^{-1}$ the kernel with the zero space has the standard characters.
(b) Conjugating the kernel replaces the space by its opposite and the datum by its conjugate; it scales $\chi\circ\det$ by $(\chi(\eta)^m)^{-1}$, and kernels are linear in the datum. (c) Every variable of a minor in the negative rows has sign
$1$, each $u$ scales the polynomial by the $2m$-th powers of its determinants, and these are products of powers of determinants of unitary matrices, of modulus one; the coefficient is the constant $\langle v,v\rangle$. If the lift
vanished, the real convolution of the coefficient would vanish (Rallis' injectivity argument, \cref{thm:B-rallis}(c), the finite part being the vacuum, which is sharp), but the integral of a nonzero constant over the compact group
is not zero.
\end{proof}

\begin{proposition}[The carrier and the three exchanges]\label{prop:three-exchanges}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $m$ be even and let a tame character of weight $0$ exist. Then the carrier is continuous, left invariant under the rational points and of every principal level; it is rapidly decreasing; and
it is holomorphic for an ordering of the basis with the positive vectors first.
\item (First two exchanges.) Let $m=2e$. There is $C$ such that for each character $c$ of weight $0$ tame for $(\mathfrak m,\chi)$ some $\gamma$ with
\[
  \abs\gamma^2=\frac{C}{L_*(c^{-1}\upsilon^m,m)\,L_*(c\upsilon^e,e)}
\]
satisfies
$\gamma\sum_h\mathsf a(h)c(\det h)\,\theta_{\upsilon^m,c}[\chi\circ\det,1](x,h)=\varphi^\circ(x)$.
\item (Third exchange.) There are $C$ and numbers $c(\vartheta)$ with $\abs{c(\vartheta)}^2=C/\Gamma_j(\vartheta)$ such that $c(\vartheta)$ times the left side of the third exchange, a theta series on $\U(W_j)$ (a class sum of kernels
of $(W_j,V'')$ with the vectors $\Upsilon_{\vartheta,i}(h)$), is $\mathsf F_i$ for every choice $i$.
\item (One exchange.) For $W=I_b\oplus W'$ and a datum invariant under a row stabiliser, $c$ times the class sum of the kernel with datum $\chi(\det x'')\Psi'(x''^{-1}x')$ is the integral of the kernel of
$(V',I_b)$ with datum $\chi\circ\det$ times the kernel of $(V',W')$ with datum $\Psi'$; a class sum at full level equals a class sum at the level of the row stabiliser.
\end{enumerate}
\end{proposition}

\begin{proof}
(b) Chain two exchanges by \cref{lem:one-exchange}(d). The first is \cref{lem:carrier}(a) for $c^{-1}$, conjugated by \cref{lem:carrier}(b) so that it lives on $I_m^-$: the class sum on $I_m$ of kernels of $(I_m^-,I_m)$ is constant on $\U(I_m^-)$.
The second is \cref{cor:explicit-exchange} with $W=I_m\oplus S$, $V'=I_m^-$ and $V=I_{3m}$, the datum $\Psi'=1$, summed over the classes of $I_m$: a multiple of a double class sum of kernels of $(W,I_{3m})$ is the integral of the kernel of
$(I_m^-,S)$ with datum $1$, which is the carrier. The character of the second exchange is $(c\upsilon^m)^{-1}\upsilon^{2m}=c^{-1}\upsilon^m$. The kernel on $I_m\oplus S$ splits into the summand of the carrier coefficient and the kernel on $S$, and both sides
are the claim times $c(\det x)$. The constants $n$ and $\chi(\eta)$ have modulus one, so the squared moduli of the two constants multiply to the stated value.

(a) By (b), applied to the tame character of weight $0$, the carrier is a finite combination of theta kernels with polynomial $1$; level, rapid decay and holomorphy are read off from these kernels. Level one: on the stabiliser of the
standard lattice the factor $c(\det k)^{-1}$ cancels against $\chi(\det k)$. Rapid decay: $\chi(\det y)\ne0$ makes $y$ invertible, so \cref{lem:one-exchange}(c) applies. A theta kernel is continuous and invariant under the rational points.
For holomorphy, order the basis with the positive indices first; the polynomial $1$ is a product of zeroth powers of minors, so its Fock vector is holomorphic, and so is every kernel with it.

(c) \emph{The exchange.} Apply \cref{cor:explicit-exchange} to $W=I_{3m}\oplus W'$, where $W'=W_j\oplus I_j^-\oplus I_{3m-j}\oplus W^\flat$ has the index set of $V''$, to $V''$ and to the space $S$ (as $V'$), and sum it over the classes of $I_{3m}$ by
\cref{lem:one-exchange}(d); by (b) the square kernel of $S$ becomes the carrier. The basis of $W$ is listed with the positive vectors first, the $m$ negative ones forming the second block, so the signs are those of a block
decomposition. For the constant rows of a choice $i$, the matched polynomial of \cref{cor:explicit-exchange} involves only the rows of $W'$: it is the padded product $P$ times the determinants on $W^\flat$ formed with the rows of $i$, by
comparing the exponent of the negative minor, the positive minors and the determinants on $W^\flat$ entry by entry. \emph{The datum.} The left side carries the datum $(x'\ x'')\mapsto\chi'(\det x'')\psi^{\rm inv}_\Lambda(x''^{-1}x')$, where
$\psi^{\rm inv}_\Lambda$ is the sum over $\GL_{3m}(\OO_E/\varpi^2)$ of the translates of the trace character of $\Lambda$; it is invariant under right multiplication, as \cref{lem:one-exchange}(b) requires. The carrier has full level, so every translate
gives the same integral, and the integral of the carrier against the kernel with $\psi^{\rm inv}_\Lambda$ is $\#\GL_{3m}(\OO_E/\varpi^2)$ times $\mathsf F_i$. \emph{The characters.} By \cref{lem:exchange-numerics}(d) and the identities
\[
  \frac{(\nu^\flat\upsilon^m)^{-1}}{\chi'}\upsilon^{3m+z_*}=\frac{\vartheta^{-1}}{\mu^0_j\upsilon^n},\qquad\chi'^{-1}\upsilon^m=\frac{\vartheta^{-1}}{\upsilon^{-m}\chi^j},\qquad\chi'\upsilon^{m/2}=\frac{\vartheta}{\upsilon^{-m/2}\chi^{-j}},
\]
obtained by comparing exponents, the characters of the three exchanges are the inverses of those of the three pairs twisted by $\vartheta$ or $\vartheta^{\pm1}$, so the squared moduli of the three constants multiply to a constant over
$\Gamma_j(\vartheta)$. \emph{The theta series.} If the rows of $\Lambda$ are combinations of rows $w$ modulo $\varpi^2$, $\psi^{\rm inv}_\Lambda$ is invariant under the matrices fixing $w$, and the real group of $V''$ fixes the polynomial of the kernel;
by \cref{lem:one-exchange}(f) the class sum at full level equals the class sum at the level cut out by $w$ of the kernel with the product datum, the column datum of $w$ times $\psi^{\rm inv}_\Lambda(x')$. Expanding the series $\Upsilon$ in
coordinates, each term is one kernel on the index set of $W_j\oplus I_j^-\oplus W^{\rm add}$, with $W^{\rm add}=I_{3m-j}\oplus W^\flat\oplus I_{3m}$, and relabelling matches the left side; so the left side is the class sum over $\U(V'')$ of kernels of
$(W_j,V'')$ with the characters of the descent pair and $\nu''$, the column datum, and the polynomials of the vectors $\Upsilon_{\vartheta,i}(h)$.

(d) is \cref{lem:one-exchange}(d), (f).
\end{proof}

\subsection{First factors and gluing}\label{ss:gluing}
The \emph{series} $\Upsilon_{\vartheta,i}$ on the finite points of $\U(V'')$ is built from theta kernels of definite spaces and the datum $\Psi^{\rm add}$ on $W^{\rm add}=I_{3m-j}\oplus W^\flat\oplus I_{3m}$; the \emph{first factor}
$\varphi''_{\vartheta,i}$ is the complex conjugate of $c''\Upsilon_{\vartheta,i}$ for a constant $c''\ne0$, and $\Xi_{\vartheta,i}(g)=\langle\varphi''_{\vartheta,i},\theta''_{\vartheta,\Lambda}(g,\cdot)\rangle$. A form is \emph{integral and small} if its values are integral away from the places of
$Q$ and, if $Q$ is empty, their conjugates have squared norm at most $\exp(fmb\log^2b)$. The \emph{gluing} $\mathrm{glue}_\vartheta$ takes a tuple $\zeta$ of forms on $V^\circ$ (one copy for each choice, given by values at
the classes of level $\varpi^2$) to the form on $V_j=V''\oplus V^\circ$ supported, choice by choice, on the classes of $(h,h^\circ)\mathsf g$ for a lattice $\mathsf g$ glued for $\Lambda$, with values the Cartan products of
$\varphi''_{\vartheta,i}(h)$ and $\zeta(i,c)$. Write $\Theta^\circ=c'_1\mathrm{glue}_1^*\Theta_{j,1}$ on good forms.
\lean{New.HasWeightNormSqLe, New.HasWeightNormSqLe.nonneg, New.HasWeightNormSqLe.one, New.HasWeightNormSqLe.mul, New.HasWeightNormSqLe.prod, New.HasWeightNormSqLeIf, New.hasWeightNormSqLeIf_iff, New.HasWeightNormSqLeIf.prod, New.eval_weylKernel_single_eq_det, New.exists_toPoly_single_eq, New.exists_toPoly_eq_det_and_weylNormSq_le, New.Data.RowChoice.classRep, New.Data.RowChoice.rows, New.Data.ChoiceIndex.matrix, New.Data.ChoiceIndex.rowChoice, New.Data.AddedIndex, New.Data.regroupEquiv, New.Data.posEquiv, New.Data.constantRows, New.Data.stackedDetProdCoords, New.Data.forgetTwist, New.Data.addedDatum, New.Data.leftSideSeries, New.Data.card_detIndex_eq_sum, New.Data.card_detIndex_le, New.Data.card_detIndex, New.Data.prod_sum_norm_sq_le_M_pow, New.Data.IsSmallSpecialization, New.Data.hasWeightNormSqLeIf_stackedDet, New.Data.hasWeightNormSqLeIf_stackedDetProd, New.Data.comp_eval_stackedDetProdCoords_eq_of_toPoly_eq, New.Data.toPoly_comp_eval_stackedDetProdCoords, New.Data.weylNormSq_comp_eval_stackedDetProdCoords_le, New.Data.weylNormSq_stackedDetProdCoords_le, New.Data.toPoly_stackedDetProdCoords, New.Data.aeval_smul_X_stackedDetProdCoords, New.Data.inFirstCols_stackedDetProd_mem_range, New.Data.IsHomogeneousOverEntries, New.Data.exists_isHomogeneousOverEntries_smul_stackedDetProdCoords}
\lean{New.Data.renameRowsCols_stackedDetProd_eq_sum, New.Data.normQ_mul_M_pow_mem_modulus, New.Data.constantRows_mul_transpose_eq_mul_fromBlocks, New.Data.firstFactorSize_sq_le_exp, New.Data.modKernelBilin_stackedDetProdCoords_equivariant, New.Data.norm_shortRows_mul_transpose_le_one, New.Data.weylGauge_modKernelBilin_stackedDetProdCoords_le_one, New.Data.addedDatum_mem_integralAway, New.Data.norm_map_addedDatum_le, New.Data.card_le_gap, New.Data.sqrt_weylNormSq_smul_eval_stackedDetProdCoords_le, New.Data.sqrt_weylNormSq_comp_le_of_eval_le, New.Data.weylGauge_stdClassSum_stdClassSum_le_one, New.Data.weylNormSq_stdClassSum_stdClassSum_le, New.Data.IsIntegralAndSmall, New.Data.norm_mul_modKernelStdSpace_twistedChiMPow_le_one, New.Data.norm_mul_modKernelStdSpace_one_le_one, New.Data.exists_star_leftSideSeries_eq_classSum, New.Data.exists_isIntegralAndSmall_leftSideSeries}
\lean{New.exists_det_fromCols_eq_mul_det, New.Rows.twoSidedSubst, New.Rows.inFirstCols, New.Rows.stackedDetProd, New.Rows.twoSidedSubst_stackedDetProd, New.Rows.firstColsCoord, New.Rows.twoSidedSubst_firstColsCoord}
\lean{New.LevelPlaces.chosenModulusSq, New.Rows.map_block_eq_blockGL, New.Rows.levelModulus_ideal_le, New.Rows.places_levelModulus_false, New.Rows.reduceToChosenModulusSq, New.Rows.liftMod_mem_supportedOn, New.Rows.atPlace_twistPlace_eq_one, New.Rows.DividedSplitting, New.DescentPair.genIdele, New.DescentPair.genIntAdele, New.Rows.genIdele_apply_of_notMem, New.Rows.reduction_levelModulus_eq_zero_iff, New.Rows.DividedSplitting.genResidue, New.Rows.DividedSplitting.genResidue_smul_eq_inclMatrix_iff, New.Rows.kernelVector, New.Rows.rowFixingLevel, New.Rows.kernelClassSum, New.Rows.DividedLattice, New.Rows.DividedLattice.reducedInverse, New.Rows.DividedLattice.weilScalar, New.Rows.DividedLattice.reduceAt_conj_eq_one, New.Rows.DividedLattice.exists_reducedInverse_eq, New.Rows.DividedSplitting.stackOverGenScalar, New.Rows.rowFixingLevel_le_levelOf, New.Rows.DividedSplitting.congruenceGroup, New.Rows.DividedSplitting.mem_congruenceGroup_iff, New.Rows.DividedSplitting.reduceAt_liftMod_congruenceGroup, New.Rows.DividedSplitting.IsBlockNormalised, New.Rows.DividedSplitting.IsGlued, New.Rows.DividedSplitting.IsGlued.indicator_eq_sum, New.Rows.DividedSplitting.productForm, New.Rows.DividedSplitting.exists_congruenceGroup_inv_eq_one_sub, New.Rows.DividedSplitting.glueMatrix, New.Rows.DividedSplitting.isBlockNormalised_iff, New.Rows.DividedSplitting.reducedInverse_mul_eq_iff, New.Rows.DividedSplitting.mul_congruenceGroup_eq_smul_iff, New.Rows.DividedSplitting.isBlockNormalised_mul_iff, New.Rows.DividedSplitting.exists_divisor_assoc_stackOverGenScalar, New.Rows.DividedSplitting.exists_genResidue_mul_stackOverGenScalar_eq_zero, New.Rows.DividedSplitting.exists_mul_glueMatrix_eq, New.Rows.DividedSplitting.exists_isGlued}
\lean{New.Rows.kernelClassSum_smul, New.Rows.letterPoly_schur_inclMatrix_mulVec, New.Rows.fockPoly_cartanProduct, New.Rows.DividedSplitting.idem_mul_mem_of_inv_mul_mem, New.Rows.DividedSplitting.liftFn_datum_point_inv_mul, New.Rows.DividedSplitting.normalizedDescent_classForm_mul, New.Rows.DividedSplitting.prod_twist_det_eq_inv_mul_charOfTamePart, New.Rows.DividedSplitting.normalizedDescent_productForm, New.Rows.DividedSplitting.normalizedDescent_stdClassSum_productForm, New.Rows.DividedSplitting.denominatorExponent, New.Rows.DividedSplitting.norm_schur_diagonal_piecewise_inv_le, New.Rows.DividedSplitting.norm_schur_inv_cols_le_weylGauge, New.Rows.DividedSplitting.weylGauge_cartanProduct_le}

The \emph{constant rows} of a choice $i$ form, for each column of $\mu^+$ at $\tau$, a matrix $\mathsf c$ with $2m$ rows and with columns the $r_+$ positive indices of $W_j$ and the indices of $W^{\rm add}$: for a column of height $h<r_+$, row $a$ is the
basis vector of $W_j$ of number $h+a$ if $h+a<r_+$ and the basis vector number $a$ of $I_{3m-j}$ otherwise; for the $l$-th column of height $r_+$ the rows are the chosen rows of $\tau(Y)$, for a short basis $Y$ of the class of $i$,
placed in the columns of $W^\flat$. The polynomial $P_V$ is the product of the determinants $\det(\mathsf c;Xz)$ of the constant rows stacked over the rows of variables indexed by $V''$, with $X$ the variables in the positive columns of
$W_j$ and $z$ those in $W^{\rm add}$. The datum $\Psi^{\rm add}$ on matrices $z$ modulo $\varpi^2Q$ is $0$ unless the columns on $I_{3m-j}$ and $W^\flat$ are those of $1$, and then is $\psi^{\rm inv}_\Lambda(z')$ for the columns $z'$ on $I_{3m}$. A
polynomial $F$ \emph{has weight $\kappa$ and squared norm at most $b$} if it is the polynomial $\sum_i(G\xi)_ib_i$ of a vector $\xi$ of the Weyl module of $\kappa$ (with $G$ the Gram matrix and $b_i$ the products of minors of the standard
fillings) with $\xi^*G\xi\le b$.

\begin{lemma}[Weights and norms of determinants]\label{lem:det-weights}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Under products the weights add and the bounds on the squared norms multiply, and the same holds for bounds valid under a condition.
\item For the weight of one column of height $h$ at $\tau$, a function of $h$ columns that is the sum over the $h$-subsets of the minor on the subset times its value at the unit columns is the polynomial of a vector whose squared norm is
the sum of the squared moduli of these values; and $\det((0;X)\mid Z)$ is the polynomial of a vector of squared norm at most the product of the squared lengths of the columns of $Z$.
\item There is $Y$ with $\det(X\mid Z)=\gamma\det(YX)^{\mathsf T}$ for all $X$. The substitution $x_\tau\mapsto c_\tau^{\mathsf T}x_\tau g_\tau^{\mathsf T}$ sends the stacked determinant product for the matrices $M_{\tau,k}g_\tau^{\mathsf T}$ to that for $M_{\tau,k}$ with each factor
multiplied by $\det c_\tau\det g_\tau$; and if it fixes the first $p$ columns and sends $F'$ to $sF$, the coordinates of $F'$ in the first $p$ columns, combined by the Schur matrix, go to $s$ times those of $F$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The product of two semi-invariants is a semi-invariant of the sum of the weights, and the Gram norm of the product vector is at most the product of the norms. (b) Evaluation at the unit columns on a subset has the minor on the
subset as polynomial, and the pairing of $\xi$ with this evaluation is the value; for the determinant, expand along the first $h$ columns: up to sign the coordinates are the complementary minors of $Z$, and the Cauchy--Binet formula with
Hadamard's inequality bounds the sum of their squared moduli. (c) Choose an invertible $(U_1\mid U_2)$ with $U_1^*Z=0$ and put $Y=U_1^*$; then $(U_1\mid U_2)^*(X\mid Z)$ is block triangular, and comparing determinants gives the first claim. For one factor
of the product with matrix $A$ on the right, the matrix on the left is $\mathrm{diag}(1,c)^{\mathsf T}Ag^{\mathsf T}$, which gives the second. For the third, read the polynomials in the first columns: the substitution by $(c,\mathrm{diag}(1,g))$ splits into the
substitution on the coefficients and the row substitution by $c^{\mathsf T}$ on the first columns, whose adjoint for the Fock pairing is the row substitution by $c$ (\cref{ss:B-schur}), acting on the basis by the Schur matrix.
\end{proof}

\begin{proposition}[First factors]\label{prop:first-factors}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $P_V$ be the product of the determinants $\det(\mathsf c;Xz)$, one for each column of $\mu^+$. Then $P_V=P_{\zeta(z)}(X)$ for a polynomial map $\zeta$ to the Weyl module of $\mu^+$. The map $\zeta$ is
homogeneous of one degree $d$, one integer $H\le(d^d)^3$ clears its denominators, and its squared norm is bounded when the entries are small.
\item For one $c''\ne0$, independent of $i$, $\vartheta$ and $h$, every first factor is integral and small.
\item There are $C$ and $c'(\vartheta)$ with $\abs{c'(\vartheta)}^2=C/\Gamma_j(\vartheta)$ and $c'(\vartheta)\Xi_{\vartheta,i}=c''\mathsf F_i$ for all choices.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) \emph{The map.} Let $\zeta$ be the vector of coordinates of $P_V$ in the first $r_+$ columns $X$: read $P_V$ as a polynomial in $X$ with coefficients in the polynomials in $z$, and take its coordinates in the basis of products of
minors of weight $\mu^+$. By \cref{lem:det-weights}(b) and (a), each factor $\det(\mathsf c;Xz)$, specialised in $z$, is the polynomial of a vector of the weight of one column of its height, so the product is the polynomial of a vector of
weight $\mu^+$: below $r_+$ each height occurs once for each column of $\mu^+$, and at $r_+$ it occurs $\Delta'$ times, which is the column count of the descent pair there. Coordinates commute with specialisation, so $P_V=P_{\zeta(z)}(X)$, and,
comparing coefficients at every point, $P_V$ is the polynomial of $\zeta$ identically. \emph{Degree and denominator.} Scaling the variables by $c$ multiplies the product of determinants by $c^{N\sum\kappa(h)}$, with $N=\#V''$, while the
Schur matrix of $c\cdot1$ is the scalar $c^{\sum h\kappa(h)}$; so each coordinate is homogeneous of degree $d=\sum(N-h)\kappa(h)$, and $N-h\le10m+1$ whenever $\kappa(h)\ne0$. The coefficients of $P_V$ in the first columns lie in every subring of $\C$
containing the conjugates of the entries of $Y$; the coordinates are obtained from them by the inverse Gram matrix, which $H$ clears, with $H$ the hook number of the complementary diagram $h\mapsto\kappa(N-h)$, which has at most $d$ boxes,
so $H\le(d^d)^3$. \emph{Norm.} If the conjugates of the entries of $Y$ and of the values of $z$ are at most $M^4$, each column of a determinant has squared length at most $(r+11m+1)M^8\le M^9$, at most $12m+1$ columns occur, and by
\cref{lem:det-weights}(b), (a) the squared norm of $\zeta(z)$ is at most $(M^9)^{(12m+1)N_{\rm det}}$ with $N_{\rm det}$ the total number of determinants, at most $\#\Phi(\lceil b\rceil+w_{\rm off}+\Delta+m\Delta)$ by \cref{lem:exchange-numerics}(a).

(b) \emph{The series as a class sum.} By the definition of the carrier coefficients, there is $c$ of modulus one, depending only on $j$, such that the conjugate of a multiple of $\Upsilon_{\vartheta,i}(h)$ is $n_{\rm Aut}^2$ times a double class sum
over $\U(I_{3m})$ and $\U(I_m)$ of conjugates of products of three theta kernels of definite spaces: $k_0$ of $(I_m,I_{3m})$ with characters $\chi'$ and $1$; the conjugate of $k_1$ of $(I_j,V'')$, whose datum is the conjugate, at an element of norm
$-1$, of the indicator of the inclusion matrix; and the kernel of $(W^{\rm add},V'')$ at the polynomial vector $H\zeta$, with datum $\Psi^{\rm add}$, both last kernels of modulus $\varpi^2Q$. \emph{Constants.} Each of the three kernels is made
integral, at points integral above $p\nmid\Nm Q$, by a constant (\cref{prop:mod-kernel}), the data being integral away from $\Nm Q$: the values of $\Psi^{\rm add}$ are $0$ or sums over $\GL_{3m}(\OO_E/\varpi^2)$ of values of an additive character, roots of
unity, and their conjugates are at most $\#\GL_{3m}(\OO_E/\varpi^2)$; $\Nm Q\cdot M^c$ lies in the ideal of $\varpi^cQ$. For $k_0$ and $k_1$ move the points into the integral points, the polynomials and the characters of weight $0$ not changing
the kernel. \emph{Integrality.} By weak approximation, rational points move the classes and $h$ into the integral points; by equivariance under rational points (the Schur matrix of $\gamma'^{-1}$ mixing the coordinates of $\zeta$ for a translated
short basis and the powers of the determinants cancelling against the change of the characters), the gauge at $h$ is that at an integral point, where the entries of $Y\gamma^{\mathsf T}$ are integral; each class sum takes one factor $n_{\rm Aut}$,
a common multiple of the orders of the stabilisers. \emph{Size.} For $Q$ empty, bound each term by duality: if the conjugates of the values of a vector of polynomials on a set are at most $B$ and a linear form $\theta$ has
$\abs{\sigma\theta(Q)}\le C$ for every homogeneous $Q$ small on the set, then the conjugate of $\theta$ composed with the vector is at most $C$; apply it to the third kernel with the bound of (a), multiply the three kernel bounds
$\exp(x_1)$ and count the classes, at most $\exp(x^{30})$ each. With $d\le(10m+1)N_{\rm det}\le M$ and $H\le d^{3d}\le M^{3d}$, the logarithm of the square of the product is at most $fmb\log^2b$ by the comparison of the sizes of the data.

(c) is \cref{prop:three-exchanges}(c), with $\Xi_{\vartheta,i}=c''$ times the left side of the third exchange: both are the class sum $\sum_h$ of kernels of $(W_j,V'')$ at the level $J_\Lambda$ with the datum given by the rows of $\Lambda$ stacked over
$\varpi\cdot1$ and polynomial $\varphi''_{\vartheta,i}(h)$. Put $c'(\vartheta)=c(\vartheta)$ of that proposition.
\end{proof}

The gluing works on a \emph{divided splitting} of $V=V''\oplus V^\circ$: the indices split as $N\sqcup m$, with $r$ indices of $W$ in $V''$ (the fixed embedding $e$), $r$ marked indices $z$ of $V^\circ$, and a copy of an index set $a$ in $N$; the diagrams $\mu^+$ and
$\mu^-$ have no columns of heights between the ranks of the summands and that of $V$. Let $\varpi$ be the idele generating the product of the chosen places. A \emph{divided lattice} is a point $\gamma$ of the finite unitary group, supported on the
chosen places, with $\varpi\gamma^{-1}$ integral (so $\varpi\OO^n\subseteq\gamma\OO^n\subseteq\OO^n$ there); its \emph{scalar} is $c_\gamma=\chi(\delta)/\sqrt{\abs\delta}^{\,r}$ with $\delta$ the determinant of $\gamma$ at the chosen places. The \emph{congruence group}
$\bar J^1$ consists of the invertible $r\times r$ matrices modulo $\varpi^2$ that are $1$ modulo $\varpi$. For a matrix $s$ modulo $\varpi^2$ with rows indexed by $a$, a matrix $x$ is \emph{block normalised} if its rows in $m$ form the inclusion of $z$ modulo
$\varpi^2$ and its rows $u$ in $N$ satisfy $su\equiv s\iota_e$ modulo $\varpi^2$ and $u\equiv\iota_e$ modulo $\varpi$; the lattice is \emph{glued for $s$} if $\gamma^{-1}x\equiv(1;0)$ modulo $\varpi$ holds exactly when $xY$ is block normalised for some $Y\in\bar J^1$, then
unique, and after a column operation the columns of $\varpi\gamma^{-1}$ in $V''$ vanish modulo $\varpi$ outside the copy of $a$.

\begin{lemma}[Glued lattices]\label{lem:glued-lattices}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $Y$ modulo $\varpi^2$ has $\varpi Y=0$, then $1-Y$ is the inverse of an element of $\bar J^1$. Lifts of elements of $\bar J^1$ reduce to $1$ at every chosen place; if an integral point $j$ is $1$ modulo $\varpi^2$, then $\gamma^{-1}j\gamma$ is integral and
reduces to $1$ at every chosen place.
\item If integral $C$, $G$ satisfy $CG=\varpi\cdot1$, some divided lattice has $\varpi\gamma^{-1}\equiv G$ modulo $\varpi^2$.
\item For every $s$ there is a lattice glued for $s$; for a glued lattice the indicator of $(\varpi\gamma^{-1})x\equiv\varpi(1;0)$ is the sum over $Y\in\bar J^1$ of the indicators that $xY$ is block normalised.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\varpi Y\equiv0$ says that every entry of $Y$ is divisible by $\varpi$, so $Y^2=0$ modulo $\varpi^2$ and $1-Y$ is a unit fixing $\varpi\cdot1$. A lift of $Y\in\bar J^1$ is $1$ modulo each chosen place by the equation $\varpi Y=\varpi$. For the conjugate, write
$\gamma^{-1}j\gamma-1=\gamma^{-1}(j-1)\gamma$; at a chosen place $\gamma$ and $\varpi\gamma^{-1}$ are integral and $j-1$ is divisible by $\varpi^2$; at the conjugate places use that $\varpi\gamma^{-1}$ and $\bar\varpi\gamma$ are integral everywhere and that $j-1$ is divisible
by $\varpi^2\bar\varpi$, because $j^{-1}=j^*$ is also $1$ modulo $\varpi$; at each place one of $\varpi$, $\bar\varpi$ is $1$. (b) No chosen place is conjugate to a chosen place, so $C$ and $C^*$ commute where needed; put $\varpi\gamma^{-1}$ equal to $G$ at the chosen places,
$\varpi C^*$ at their conjugates and $\varpi$ elsewhere; then $\gamma$ is unitary, by the relation $e\bar e=0$ for the idempotent $e$ of the chosen places. (c) Lift $s$ to an integral $t$, take a Hermite form of $t$ stacked over $\varpi\cdot1$, and reduce:
there are integral $B$, $D$ with $BD=\varpi\cdot1$ such that modulo $\varpi^2$ each of $D$ and the stacked matrix $w$ is a left multiple of the other. The \emph{glue matrix} has the blocks $D$, $-D\iota_e\iota_z^{\mathsf T}$, $0$ and the diagonal matrix that is $\varpi$ on
the range of $z$ and $1$ elsewhere; reading the equation by blocks, $x$ is block normalised exactly when its rows $z$ in $m$ form $1$ and the glue matrix takes $x$ to $\varpi\iota_{z}$. The matrix $C$ with blocks $B$, $\iota_e\iota_z^{\mathsf T}$, $0$ and the diagonal
matrix with $\varpi$ off the range of $z$ satisfies $C\cdot\mathrm{glue}=\varpi\cdot1$ (only the top right block needs an argument, the rows $z$ of the diagonal block being $\varpi$ times those of $1$), so (b) gives a divided lattice with
$\varpi\gamma^{-1}\equiv\mathrm{glue}$, after reordering the basis so that $z$ goes to the indices of $W$. Right multiplication by $Y\in\bar J^1$ fixes $\varpi\cdot1$ and does not change the congruence, and the rows $z$ of $x$ form $Y^{-1}$ exactly when those of $xY$ form
$1$; so $xY$ is block normalised exactly when the rows $z$ of $x$ form $Y^{-1}$ and $(\varpi\gamma^{-1})x\equiv\varpi(1;0)$, which gives existence and uniqueness of $Y$. An invertible $K$ clears the columns of $s$ outside the copy of $a$, and $\varpi$ kills the rows
$\varpi K$, which gives the last condition. The indicator identity is the existence and uniqueness of $Y$.
\end{proof}

\begin{lemma}[Descent of product forms]\label{lem:product-descent}
Let the lattice $\gamma$ be glued for $s$ and let the characters $b$, $b'$ of the two summands have product the character of $V$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The descent to $W$ of the form supported on the class of $h\gamma$ with value $v$ is, at $g$, the conjugate of $c_\gamma$ times the theta kernel at $(g,h)$ with polynomial the Fock polynomial of $\bar v$ and finite datum the function that is $0$ unless
$(\varpi\gamma^{-1})S\equiv\varpi\iota$ modulo $\varpi^2$ and is then the product over the places of $Q$ of the residue characters at the determinant of the rows of $W$ of $S$.
\item The Fock polynomial of the Cartan product of $y$ (weight $\mu^+$ on $V''$) and $\eta$ (weight $\mu^-$ on $V^\circ$) is the product of the polynomial of $y$ in the positive variables on the rows of $V''$ and that of $\eta$ in the negative variables on the rows of
$V^\circ$.
\item The descent of the product form on the class of $\mathrm{diag}(h,h')\gamma$ is, at $g$, the conjugate of $c_\gamma$ times $\sum_{Y\in\bar J^1}$ of the product of the kernel of $(W,V'')$ at $(g\,\mathrm{lift}(Y),h)$, with the column datum of the rows $w$ and the polynomial of $\bar y$,
and the kernel of $(W,V^\circ)$ at $(g\,\mathrm{lift}(Y),h')$, with the indicator of the inclusion of $z$ and the polynomial of $\bar\eta$; and the same summed over the classes $h$ of the row-fixing level.
\item For a prime $p$, an embedding into $\C_p$ and $M\ne0$ divisible by $\varpi$, the gauge of the Cartan product at $\mathrm{diag}(h,h')\gamma$ is at most $\norm M^{-l_1}$ times the gauge of $y$ at $h$ and that of $\bar\eta$ at $h'$, where the
\emph{denominator exponent} $l_1$ is $\sum_\tau(\#a\cdot\#\{\text{columns of }\mu^+_\tau\text{ below }\#N\}+\#m\cdot\#\{\text{columns of }\mu^-_\tau\text{ below }\#m\})$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Split off $\gamma$ from the point $(g,h\gamma)$. Supported on the chosen places, it acts on the finite datum by the scalar $c_\gamma$ and the substitution $y\mapsto\gamma^{-1}y$. The extension of a function on matrices modulo $\varpi^2Q$ to adelic vectors (by $0$
off the integral ones at the places of $\varpi^2Q$) at $\gamma^{-1}x$ equals the extension of the function with support $(\varpi\gamma^{-1})T\equiv\varpi\iota$ at $x$: each side is $0$ unless its vector is integral on the level, and since the square of the class of $\varpi$
vanishes modulo $\varpi^2$, the entries of $\varpi^2\gamma^{-1}x$ vanish, which forces integrality of $\gamma^{-1}x$; by unitarity the conjugate of $\varpi\gamma^{-1}$ is $\bar\varpi\gamma^{\mathsf T}$, integral, as $\bar\varpi$ is $1$ at a place of the level. The point $\gamma$ is
$1$ at the places of $Q$, which do not change $\det\gamma$. (b) The product is read on the image of the mixed Cartan map, the tensor of the included vectors; the Schur matrix of an inclusion matrix acts on polynomials by renaming the rows of
the variables, with no determinant factor, when the diagram has no column of a height between the two ranks. (c) Apply (a) on the left. On the right, join the two kernels by the rule for orthogonal sums and move the lift of $Y$ into the finite
datum; both sides are values of the bilinear form of the kernel, and the finite data and the polynomials agree by (b), \cref{lem:glued-lattices}(c), and the computation of the residue characters: if the rows $S$ of $xY$ in $N$ satisfy
$wS=w\iota$ modulo $\varpi^2$, then at the chosen places the rows $e$ of $S$ have determinant $1$, and at the places of $Q$ the lift of $Y$ reduces to $1$, so the product of the residue characters at the determinant of the rows of $W$ of $x$ is the
character modulo $\varpi^2Q$ of the determinant of the same rows of $x\,\mathrm{lift}(Y)$ divided by the residue characters at $\det\mathrm{lift}(Y)$. Summing over the classes is linear. (d) The Cartan product is an integral matrix applied to the tensor of two Schur
images, one for each block, so its gauge is at most the product of theirs. For each block, lift the relevant change of columns to an integral $k$ and write $h=h'k^{-1}$; the columns of $(g\gamma)^{-1}$ factor as $A\Delta h^{-1}$ with $A$ integral and $\Delta$ diagonal, $M^{-1}$ on a
set $S$ of columns and $1$ elsewhere: $A$ is integral because $\varpi A$ vanishes modulo the chosen places, the columns in $S$ being multiples of $M$ and $\varpi$ times the others vanishing modulo $\varpi^2$. The Schur matrix of $A$ does not increase norms;
that of $\Delta$ is diagonal with entries $M^{-1}$ to the number of entries of a filling in $S$, at most $\#S$ times the number of columns below the height. On $V''$ only the columns in the copy of $a$ cost a power of $M$; on $V^\circ$, read through the
conjugate embedding, every column may.
\end{proof}

\lean{New.Rows.hookNumberMinus, New.Data.FormTuples, New.Rows.IsIntegralFormTuple, New.Rows.formTupleNormSq, New.Rows.card_firstFactorIndex_le_two_mul_n, New.Rows.card_rowIndex_sum_fin_le_two_mul_n, New.Rows.nonempty_carrierIndex_embedding_firstFactorIndex, New.Rows.hasColumnsBelow_of_eq_zero, New.Rows.card_padIndex_sum_flatIndex_sum_secondFactorIndex, New.Rows.hasColumnsBelow_colsPlus, New.Rows.hasColumnsBelow_colsMinus, New.Rows.splittingV, New.Rows.gluingLevel, New.Rows.classAut_gluingLevel_eq_bot, New.Rows.glueLattice, New.Rows.isGlued_splittingV_of_isGlued, New.Rows.isGlued_glueLattice, New.Rows.weilScalar_glueLattice, New.Rows.firstFactorScale, New.Rows.firstFactorScale_ne_zero, New.Rows.firstFactor, New.Rows.firstFactorPairing, New.Rows.firstFactorPairing_eq_mul_thirdExchangeLeftSide, New.Rows.mul_firstFactorPairing_mem_rapidFunctions, New.Rows.exists_mul_firstFactorPairing_eq, New.Rows.twistFactor, New.Rows.exists_norm_twistFactor_sq_eq, New.Rows.twistFactor_mul_firstFactorPairing, New.Rows.isIntegralAndSmall_firstFactor, New.Rows.weylGauge_firstFactor_le_one, New.Rows.weylNormSq_firstFactor_le, New.Rows.inner_adjoint_glue, New.Rows.firstFactorChar_mul_upsilonU1_zpow, New.Rows.goodForm_mul_liftMod_congruenceGroup, New.Rows.conj_normalizedDescent_glue, New.Rows.inner_adjoint_glue_goodLift_eq_integral, New.Rows.mul_mul_thetaKernelPairing_mem_rapidFunctions, New.Rows.inner_adjoint_glue_goodLift_eq_sum_integral, New.Rows.glue_mem_integralForms, New.Rows.colsMinus_le, New.Rows.card_secondFactorIndex_le, New.Rows.sum_mul_colsMinus_le, New.Rows.hookNumberMinus_le, New.Rows.card_columnFilling_colsMinus_le, New.Rows.card_stdClasses_le_exp_of_le, New.Rows.principalLevel_le_gluingLevel, New.Rows.M_pow_denominatorExponent_sq_mul_le_exp, New.Rows.weylNormSq_evalForm_productForm_le, New.Rows.piM_sq_mem_placeAt_descentPair_one, New.Rows.normSqAt_glue_le, New.Rows.hyperplaneSum_apply_eq_zero, New.Rows.normalizedDescent_eq_zero_of_mem_orthogonal, New.Rows.tamePart_twistPlace_ne_one, New.Rows.stdClassSum_gramForm_eq_zero_of_mem_falseLiftsAt, New.Rows.sum_slice_eq_zero_of_mem_falseLiftsAt, New.Rows.thetaKernelPairing_adjoint_glue_eq_zero, New.Rows.glueFactor, New.Rows.glueFactor_ne_zero, New.Rows.twistFactor_mul_inner_adjoint_glue, New.Rows.periodLift, New.Rows.inner_periodLift, New.Rows.twistFactor_smul_adjoint_glue_comp, New.Rows.isOrthogonalToFalseLifts_glue_periodLift, New.Rows.periodLift_injective, New.Rows.twistFactor_ne_zero}

\begin{theorem}[Gluing]\label{thm:gluing}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Seesaw.) $c'(\vartheta)\,\mathrm{glue}_\vartheta^*\Theta_{j,\vartheta}=\Theta^\circ$ on good forms, and $\langle\Theta^\circ y,\zeta\rangle=\sum_ic^\circ_i\int y\,\mathsf F_i\,\langle\zeta_i,\theta^\circ(g,\cdot)\rangle\,dg$, with $\theta^\circ$ the theta kernel of $(W_j,V^\circ)$.
\item $\Theta^\circ$ is injective.
\item $\mathrm{glue}_\vartheta$ keeps integrality at every prime not dividing $\Nm Q$, and $\norm{\mathrm{glue}_1\zeta}_\sigma^2\le\exp(2fmb\log^2b)\norm\zeta_\sigma^2$.
\item The adjoint of the gluing takes a false lift to a tuple whose pairing with $\theta^\circ(g,\cdot)$ vanishes for every $g$; and $\mathrm{glue}_\vartheta(\Theta^\circ y)$ is orthogonal to the false lifts.
\end{enumerate}
\end{theorem}

Here $\mathrm{glue}_\vartheta\zeta$, for $\zeta$ in the copy $i$, is $M^{l_1}$ times the sum over the classes $h$ of level $J_\Lambda$ and $h^\circ$ of level $J(\varpi^2)$ of the product forms on the classes of $(h,h^\circ)\mathsf g$, and $c^\circ_i=M^{l_1}c_{\mathsf g}\#\bar J^1c''$.
The level $J(\varpi^2)$ on $V^\circ$ and the level $J_\Lambda$ on $V''$ (the integral points that are $1$ modulo $\varpi$, fix $\Lambda$ modulo $\varpi^2$, and modulo $\varpi^2Q$ have the columns of $1$ off $W_j$) are free: all stabilisers of classes are trivial
(\cref{prop:free-levels}); so a tuple is the table of its values at representatives and inner products are plain sums. The lattice $\mathsf g$ is chosen once, at the trivial twist; the conditions on a glued lattice do not involve the twist, and its
scalar does not depend on it.

\begin{proof}
(a) \emph{The period as a sum of slices.} By the definition of the gluing, $\langle\zeta,\mathrm{glue}_\vartheta^*\varphi\rangle$ is $M^{l_1}$ times the sum over the choices $i$, the classes $c$ of $\U(V^\circ)$ with representatives $h^\circ$, and the classes $h$ of level $J_\Lambda$ of the
pairing of $\varphi''_{\vartheta,i}(h)\cdot\zeta(i,c)$ with $\varphi((h,h^\circ)\mathsf g)$. \emph{On a lift.} Let $\varphi=\Theta_{j,\vartheta}y$. The lift is $\int y(g)\theta(g,\cdot)\,dg$, and $\langle\theta(g,\cdot),\mathrm{glue}\,\zeta\rangle$ is the descent of $\mathrm{glue}\,\zeta$ (\cref{lem:vector-kernel}(c)),
so the pairing is the integral of $y$ against the conjugate of the descent. By \cref{lem:product-descent}(c) the conjugate of the descent at $g$ is the sum over $i$ and $u\in\bar J^1$ of $M^{l_1}c_{\mathsf g}\,\Xi_{\vartheta,i}(gu)\langle\zeta_i,\theta^\circ(gu,\cdot)\rangle$: the
characters satisfy $\nu''\cdot\upsilon^{m/2-j}=$ the character of $V_j$, because $m$ is even and $k-1=r-m$. A good form is invariant under the lifts of the elements of $\bar J^1$, which lie in the level $J(\varpi)$; the measure is right
invariant, so all $u$ give the same integral, and the products are rapidly decreasing (finite combinations of kernels times a form). Hence
\[
  \langle\zeta,\mathrm{glue}_\vartheta^*\Theta_{j,\vartheta}y\rangle=\sum_iM^{l_1}c_{\mathsf g}\#\bar J^1\int y\,\Xi_{\vartheta,i}\,\overline{\langle\zeta_i,\theta^\circ(g,\cdot)\rangle}\,dg.
\]
Multiply by $c'(\vartheta)$ and use \cref{prop:first-factors}(c): $c'(\vartheta)\Xi_{\vartheta,i}=c''\mathsf F_i$, free of the twist. The right side is then $\langle\zeta,\Theta^\circ y\rangle$ with $\Theta^\circ$ defined at the trivial twist, which proves both claims.

(b) If $\Theta^\circ y=0$, test against the tuple that is $\zeta$ in the copy $i$ and $0$ elsewhere: the copies other than $i$ contribute nothing, and what is left is $c^\circ_i\ne0$ times $\int y\,\mathsf F_i\,\langle\zeta,\theta^\circ(g,\cdot)\rangle\,dg$, which is therefore $0$ for all
$i$ and $\zeta$. \Cref{thm:products-span} gives $y=0$. As a nonzero good form exists, $c'(\vartheta)\ne0$.

(c) \emph{Integrality.} All stabilisers are trivial, so $\mathrm{glue}\,\zeta$ is $M^{l_1}$ times a plain sum of forms supported on one class, and the gauge of such a form is that of its vector $\varphi''(h)\cdot\zeta(h^\circ)$; by \cref{lem:product-descent}(d) this is at most
$\norm M^{-l_1}$ times the gauges of the two factors, which are integral by \cref{prop:first-factors}(b) and the hypothesis. \emph{Norm.} At the trivial twist the level $J_\Lambda$ contains $J(\varpi^2)$, so the numbers of classes of $\U(V_j)$ and $\U(V'')$ are at
most $\exp b$ (levels containing $J(\varpi^2)$ in rank at most $2n_m$). A form supported on one class costs the order of a stabiliser, at most $n_{\rm Aut}$, and the norm of the product vector is the product of the norms, the first at most $\exp(fmb\log^2b)$.
The norm of a sum is at most the number of terms times the bound, and $(M^{l_1})^2\exp(b)(n\exp(b)n_{\rm Aut})^2\le\exp(fmb\log^2b)$, where $n$ counts the pairs of a choice and a class, by a comparison of the sizes of the data, in which $l_1$ is $3m$ times the
number of columns of $\mu^+$ plus $\operatorname{rk}V^\circ$ times the number of columns of $\mu^-$, summed over the places, and the numbers of matrices, classes and selections of rows are counted.

(d) \emph{Periods of false lifts.} Let $\Xi$ be a false lift: in the image of $e_0$, killed by the Hecke polynomial operator at a split place off the level, and orthogonal to the lifts of good forms. Its descent vanishes: for every $y$,
$\langle\Theta y,\Xi\rangle=\langle\Theta y,e_0\Xi\rangle=\langle e_0\Theta y,\Xi\rangle=0$, as $e_0\Theta y$ is the lift of a good form. By \cref{thm:false-lift-periods}, the class sum of the pairing of $C(k(h))$ with $\Xi((h_1,h)x)$ vanishes for every conjugate-linear equivariant $C$
and every function $k$ whose coordinates are multiples of conjugate theta kernels of $(W_j,V^\circ)$; take $C(\eta)=y\cdot\eta$ for $y$ of weight $\mu^+$, the point $(h,h^\circ)\mathsf g$, and the level $J(\varpi^2)$, which fixes the pairing because its conjugate by $\mathsf g$ fixes
$\Xi$ (\cref{lem:glued-lattices}(a)); the level is free, so the class sum is a plain sum, and the inner product with a form supported on one class is the pairing with the value there. Hence the slices of $\Xi$ vanish, and the conjugate of the
value of $\mathrm{glue}^*\Xi$, paired with the tuple of values of $\theta^\circ(g,\cdot)$, is a sum of slices: the kernel is linear in its polynomial, so expanding both in the basis of weight $\mu^-$ gives $0$. \emph{Orthogonality.} For a false lift $\Xi$,
$\langle\Xi,\mathrm{glue}\,\Theta^\circ y\rangle=\langle\mathrm{glue}^*\Xi,\Theta^\circ y\rangle$, which by (a) is an integral against the products of the pairings of $\mathrm{glue}^*\Xi$ with the kernels $\theta^\circ(g,\cdot)$, and these vanish.
\end{proof}

\subsection{Products span}\label{ss:products-span}
For a real point $h$ let $\abs h$ be its largest operator norm and $\lambda_1(g)$ the first minimum of the lattice at $g$, cut off at $1$. A \emph{peak} of a bounded function is a point where its modulus exceeds half the
supremum.
\lean{New.Data.negIndex_posRowIndex_injective_and_padSigns, New.Data.exists_datum_norm_modKernel_sub_polyMatrixCoeff_le, New.Data.paddedMinorProd_mem_supported, New.Data.maxOpNorm_sum_one_le, New.Data.polyMatrixCoeff_paddedMinorProd_ne_zero_and_bounded, New.Data.exists_eval_smul_paddedMinorProd, New.Data.flatKernelWeight, New.Data.holomorphicWeight, New.Data.antiholomorphicWeight, New.Data.polyMatrixCoeff_paddedMinorProd, New.Data.flatKernelWeight_antiholomorphicWeight_bounds, New.Data.carrierChar_hasWeight_sub_card, New.Data.exists_isPeak_carrierForm, New.Data.paddedSpace, New.Data.firstMinimum_le_paddedSpace, New.Data.exists_sum_choiceFn_eq_integral, New.Data.inv_pow_twenty_mul_pow_nStar, New.Data.inv_pow_le_firstMinimum_mul, New.Data.card_carrierIndex_le_and_card_sum_padIndex_le, New.Data.integral_mul_polyMatrixCoeff_paddedMinorProd, New.Data.exists_choiceFn_approx, New.Data.thetaKernelPairing, New.Data.isAdelicHol_star_goodForms, New.Data.integral_mul_sum_choiceFn_eq_zero, New.Data.eq_zero_of_integral_choiceFn_thetaKernelPairing}
\lean{New.Fock.norm_sq_le_norm_sq_add_norm_mulVec_add_sq, New.Fock.norm_fockInner_realHeisenbergOp_le, New.Rows.firstMinimum_mul_le_hom, New.Rows.dataInner_traceChar, New.Rows.norm_pairHomInf_le_mul, New.Rows.le_norm_realCoord, New.Rows.le_norm_realCoord_sub, New.Rows.tsum_inv_norm_realCoord_pow_le, New.Rows.sum_dataInner_traceChar_div_card, New.Rows.modKernel_expect_traceChar, New.Rows.exists_norm_modKernel_sub_fockInner_le, New.Data.eight_mul_pow_mul_two_pow_le, New.Data.two_pow_mul_pow_f_le_b_pow_nStar, New.Data.two_mul_card_pow_three_le_nStar, New.Data.eight_mul_card_sq_lt, New.Data.hasLargeGap_and_dsCoeff_eq_holMinors, New.Data.integrable_tail_and_integral_le, New.Data.norm_holMinorsPi_mul_pow_le, New.Data.integrable_norm_holMinorsPi_mul_pow, New.Data.integral_norm_holMinorsPi_sq_eq_inv_prod, New.Data.integral_norm_holMinorsPi_sq_pos, New.Data.integral_norm_holMinorsPi_mul_pow_le, New.Data.integrable_mul_holMinorsPi, New.Data.integrable_holMinorsPi, New.Data.norm_integral_mul_holMinorsPi_mul_le, New.Data.integral_mul_norm_apply_one_mul_le, New.Data.norm_apply_one_le_of_forall_isPeak}

The archimedean tools concern the groups $\U(\mathrm{diag}\,s)$ of rank $1\le n\le t$, the \emph{basic holomorphic function} $m_u$ of a weight $u$ (a product of quotients of principal minors, one factor for each place), and orders $o$ of the indices that put the
signs $+1$ first. A weight is \emph{$K$-dominant} for $o$ if it decreases weakly along $o$ within each sign, and has \emph{gap} $g$ if its entries at the signs $-1$ exceed those at the signs $+1$ by at least $g$. A function on the real group is
\emph{holomorphic of weight $u$} if it extends analytically to products with $o$-triangular matrices, on which it transforms by the character $u$.

\begin{lemma}[Fock coefficients and sparse sums]\label{lem:sparse-sums}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $P$ be a homogeneous polynomial of degree $d$ with Fock vector $v$, let $\sigma$ be unitary, $y\ne0$, and let $A\ge d+\#\iota$ and $n$ be natural numbers. Then
\[
  \abs{\langle v,\varrho(y)\omega(\sigma)v\rangle}\le(4(A+n))^n\abs y^{-2n}\norm\sigma^{\#\iota+2n}\langle v,v\rangle.
\]
\item If $N\ne0$ lies in the different of $E$, then $\lambda(S)\lambda(T)/(C\#n'\#n)\le\lambda(\Hom(S,T))$ with $C=6N(f\#n)^2$.
\item Let $c\ne0$ and $m>0$ satisfy $m\abs{c}_w\le\sqrt{2\pi\im\jmath_w}\,\lambda$ at every infinite place. If $y\ne0$ and $cy$ is a lattice vector, the Fock coordinates of $y$ have norm at least $m$; distinct such vectors are at
distance at least $m$; and for $q$ above the number of coordinates, $\sum\abs y^{-2q}\le(5/m)^{2q}$.
\item (Sparse sums.) Let $V$, $V'$ have ranks at most $t$, $Q$ homogeneous of degree $d\le b^{3/2}$, and $\lambda_1(g)\lambda_1(g')\ge b^{-13}$. Then for some datum $\Psi$ modulo $\varpi^2$ the theta kernel with $\Psi$, $Q$ at $(gh,g'h')$ differs from the Fock
coefficient $c_Q(h,h')$ by at most $b^{-20n_*}(\abs h\abs{h'})^{6n_*}\abs{c_Q(1,1)}$, for all real $h$, $h'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The coefficient is at most $\norm\sigma^{\#\iota}\int\norm{v(x)}\norm{v(\sigma x+y)}\,dx$. Since $\abs y^2\le2\norm\sigma^2(\abs x^2+\abs{\sigma x+y}^2)$, the points $x$ and $\sigma x+y$ are not both small. Dilating by $c=\sqrt{n/A+1}$ takes a Gaussian factor out
of $v$, which is small at $x$ or at $\sigma x+y$; by homogeneity of $P$, $1-c^{-2}=n/(n+A)$, and undoing the dilation costs $c^{2(d+\#\iota)}\le e^n$. The rest is bounded by $2ab\le a^2+b^2$, both terms having the same integral, as $x\mapsto\sigma x+y$
preserves the measure; by the reproducing property of the vacuum the integrand has the norm bounded. (b) Read a nonzero lattice vector $z$ of $\Hom(S,T)$ as a matrix and apply it to a short basis of the lattice of $S$ (\cref{lem:deep-poincare}
uses the same comparison): some image is a nonzero lattice vector of $T$, of length at least $\lambda(T)$ and at most $\#n'\#n\norm z$ times the length of the basis vector. (c) $cy$ is a nonzero lattice vector, of length at least the first minimum;
compare coordinates; for distinct vectors apply this to the difference; the sum is the packing estimate of \cref{lem:deep-poincare}(c) with exponent $2q$ above the real dimension by at least $2$. (d) Take for $\Psi$ the mean of the trace characters
$\psi_t=\psi(\tr(\cdot\,t))$ weighted by the conjugates of their theta kernels at $(g,h)$; the unit scalars of the characters cancel against their conjugates, and the real points act on the Fock vector by the real Weil representation. The
kernel of $\Psi$ at $(gu,hu')$ is then the mean over $t$ of products of thetas, which by the computation of the pairing of trace data (the finite part of the datum of $\psi_t$ is the vacuum translated by a finite vector; moving
Heisenberg operators past it costs a phase, and the sum over $t$ is the indicator that the finite coordinates vanish modulo the modulus) is a sum over rational vectors $y$ of the lattice scaled by $c=q_1/\varpi^2$ of terms
$\langle v,\varrho(\xi_y)\Omega(u,u')v\rangle$ times a phase. The term $y=0$ is the Fock coefficient. The scaled lattice points are $b^6$-separated: the first minimum of $\Hom(S,T)$ is at least $\lambda_1(g)\lambda_1(g')$ over a constant by (b), and $\abs c$
is small. Each other term decays by (a), with $n=2n_*$; summing by (c) and collecting the constants ($100=4\cdot5^2$) gives $(100(d+2q)/m^2)^q(\abs u\abs{u'})^{3q}\abs{\langle v,v\rangle}$, which is at most the stated bound for the sizes of the data.
\end{proof}

\begin{lemma}[Holomorphic coefficients]\label{lem:holomorphic-integrals}
Let $1\le n\le t$, $o$ put the signs $+1$ first, and $u$, $u'$ be dominant with gap $300n_*$, $u$ with entries at most $5b$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $l=2v+2\rho$ (with $2\rho$ the signed count for $-o$) is a doubled parameter of gap $500n^3+8n_*$, and its discrete series coefficient is the quotient $m_{v+c}/m_c$ of products of principal minors, $c_i=2\sum\abs{v_j}$ at a sign $+1$ and $0$
otherwise.
\item $\int\abs{m_u}^2$ is the inverse of the product of the formal degrees, hence positive; $\abs{m_{u'}(h)}\abs h^{6n_*}\le2^{6n_*}\prod_\tau(2/\norm{h_\tau})^{10n^3}$, which is integrable with integral at most $b^{n_*}\int\abs{m_u}^2$; and $m_u$ is integrable.
\item If $A$ is continuous with $\abs{A(h)}\le C\abs h^{6n_*}$, then $\abs{\int Am_{u'}}\le Cb^{n_*}\int\abs{m_u}^2$. If $W$ is bounded by $M$, and $K$, $K'$ are within $\delta\abs h^{6n_*}$ of $K_0$ with $\int WK'm_{u'}=0$, then
$\abs{\int Km_{u'}W}\le2\delta Mb^{n_*}\int\abs{m_u}^2$.
\item (Isolation.) Let $F$ on the adelic group be continuous, holomorphic of weight $u$ in the real variable, with a peak, and $K_0$ bounded. If at every peak $x$, $\int\overline{F(xh)}K(h)m_{u'}(h)\,dh=0$ for some $K$ holomorphic of weight $u-u'$ with
$\abs{K-K_0}\le\delta\abs h^{6n_*}$, then $\abs{K_0(1)}\le(4b^{n_*}+1)\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Dominance within the blocks and the gap make the entries of $l$ distinct with the right parity and the stated gap; the coefficient of the holomorphic discrete series is then the quotient of minors (\cref{ss:A-coefficients}). (b) At each
place the factors of $m_u$ and $m_{u'}$ are discrete series coefficients, so $\int\abs{m_u}^2$ is the inverse product of formal degrees by Schur orthogonality. For the bound, use $6n_*$ more powers of decay at a place of largest norm: the tail
$\deg(l)(2/\norm g)^{10n^3}$ is integrable on $\U(\mathrm{diag}\,s)$ with integral at most $2^{13t^3}b^{14t^2}$, as $10n^3>8n^2$ is above the threshold for integrability and the constant of the tail bound is at most this for $L\le10b+t$; and
$2^{6n_*}(2^{13t^3}b^{14t^2})^f\le b^{n_*}$, with the formal degrees those of $u$. (c) The first is (b); for the second, orthogonality lets one replace $K$ by the small function $K-K'$. (d) Rotate the peak $z$ by a circle $\mathrm{rot}(\theta)$: all $z\,\mathrm{rot}(\theta)$
are peaks, so the hypothesis gives functions $K_\theta$, all within $\delta\abs h^{6n_*}$ of $K_0$. Replacing $K_\theta$ by the function $K_{(0)}$ of the angle $0$ costs, by the second part of (c), at
most $2\delta\sup\abs F\,b^{n_*}\int\abs{m_u}^2$ in each integral. Let $W_\theta$ be the conjugate of the quotient of the rotated translate of $F$ by the character; as $h\mapsto F(zh)$ is
holomorphic of weight $u$, the circle mean of $W_\theta$ is $\overline{F(z)m_u}$. Exchanging the integrals over $\theta$ and $h$ and using the reproducing formula for the holomorphic function $K_{(0)}m_{u'}$ of weight $u$, whose value at $1$ is $K_{(0)}(1)$, gives
$\int\abs{m_u}^2\abs{F(z)}\abs{K_{(0)}(1)}\le2\delta\sup\abs F\,b^{n_*}\int\abs{m_u}^2$. As $\sup\abs F<2\abs{F(z)}$, $\abs{K_{(0)}(1)}\le4b^{n_*}\delta$, and $\abs{K_{(0)}(1)-K_0(1)}\le\delta$.
\end{proof}

\begin{lemma}[Weights on $W_j$ and the carrier]\label{lem:weights-Wj}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The weight $u$ of the conjugates of good forms (the highest weight of the lowest $K$-type of $-2\varsigma$, for the target parameter $\varsigma$ of \cref{ss:grids}) is the sum of two staircase weights: one on $V''$ with the columns of $\mu^+$ in sign $+1$ and shift $\kappa_j-j-\lfloor(t+k-1)/2\rfloor$, and the
\emph{kernel weight} $u^\circ$ on $V^\circ$ with the columns of $\mu^-$ in sign $-1$ and shift $j-\lfloor m/2\rfloor$. Both $u$ and $u^\circ$ are $K$-dominant for the order $o_W$ that lists the positive vectors first, in reversed order, and have gap $300n_*$; the
entries of $u$ are at most $5b$.
\item The functions $\mathsf F_i$ are holomorphic of weight $u-u^\circ$; good forms have full level at every multiple of $\varpi$ and are rapidly decreasing; the conjugate of a good form is holomorphic of weight $u$; and $\mathsf F_i$ is a multiple of the
theta series of $(W_j,V'')$ at the trivial twist, so $y\mathsf F_i$ is rapidly decreasing of level $\varpi^2$.
\item The matrix coefficient $c_P$ of the Fock vector of the padded polynomial on $(S,\tilde W)$ satisfies $c_P(h,1)=c_P(1,1)m_2(h)\overline{m_3(h)}$, with $m_2$, $m_3$ the basic functions of $(\Delta';\#\mathrm{Det}+r+2m)$ and $(0;\#\mathrm{Det}+r+11m+1)$; $c_P(1,1)\ne0$ and $c_P$ is bounded;
$P$ is a polynomial in the variables of sign $1$ of degree at most $b^{3/2}$. The flat weight $u_1=(-\Delta';6m+1)$ and $u_3$ are dominant with gap $300n_*$ for every order, $u_3$ with entries at most $5b$.
\item The carrier has a peak $g_1$ with $\lambda_1(g_1)\ge(5b\sqrt b)^{-1/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the formula for the lowest $K$-type as a staircase weight, $u$ is one staircase weight for $V_j=I_{r+t}$, whose sum runs up to $r+t=6r$; the sums on the right stop at the ranks of $V''$ and $V^\circ$, and the missing terms vanish. On
positive vectors $u$ is a constant minus a staircase sum and on negative vectors a constant plus $u^\circ$; each staircase sum decreases as its starting point grows, which gives dominance. At a negative vector the sum of the columns of
$\mu^-$ above its number is at least $300n_*$ (the columns of $\mu^-$ are at most $\Delta$ in each height and the heights fill the range), and the difference $u-u^\circ$ is larger at negative than at positive vectors; the bound on the entries is the
bound on the parameter plus $r$. (b) $\mathsf F_i$ is a finite combination of kernels of $(W_j,V'')$ with polynomials in the positive letters (\cref{prop:three-exchanges}(c) at the trivial twist), the definite group acts on these polynomials by a
linear substitution, and the Fock vector of the highest vector is holomorphic of weight $u-u^\circ$, so all are. A good form is a descent (the lift is injective, so its adjoint composed with it is onto in finite dimension), the polynomial of the
highest vector is a product of joint harmonics, hence holomorphic, and by equivariance so is the polynomial of every vector; the conjugate of the descent is a finite combination of theta kernels with such polynomials. The tame part of the
characters is trivial off the modulus. (c) Each minor of $P$ uses all the columns of one sign, so a substitution multiplies it by a principal minor; entry by entry, the weights are as stated, the character of the kernel having weight
$m-\#\mathrm{Det}$ (\cref{lem:exchange-numerics}(d)). The Fock representation is unitary, so $c_P$ is bounded, and $c_P(1,1)=\langle v,v\rangle\ne0$. Each variable of $P$ has row and column of the same sign. (d) The carrier is automorphic of every
level, rapidly decreasing and holomorphic (\cref{prop:three-exchanges}(a)); at the level $\sqrt{-d}$, of norm $\sqrt d\le\sqrt b$, the cusp estimate (\cref{thm:B-cusp}(c)) bounds a form high in a cusp by half its supremum, so a peak has first minimum at
least the stated threshold.
\end{proof}

\begin{theorem}[Products span]\label{thm:products-span}
A good form $y$ on $W_j$ with $\int y(g)\mathsf F_i(g)\theta^\circ(g,\cdot)\allowbreak\,dg=\nobreak0$ for all choices $i$ is zero.
\end{theorem}

\begin{proof}
Suppose $y\ne0$, and write $\tilde W=W_j\oplus I_j^-\oplus I_{3m-j}$.

\emph{Step 1: integrals of the carrier are combinations of the $\mathsf F_i$.} Let $g_1$ be a point of $\U(S)$, $\Psi$ a function modulo $\varpi^2$ and $\theta[\Psi,P]$ the kernel of $(S,\tilde W)$ with the characters $\upsilon^m$ and $\nu^\flat\upsilon^m$. As a
function of $g\in\U(W_j)$, the integral of $\varphi^\circ(g_1h)\theta[\Psi,P](g_1h,(g,1))m_{u_1}(h)$ over the real points $h$ is a combination of the $\mathsf F_i$. Indeed, the reproducing formula on $(S,W^\flat)$ turns the real integral against $m_{u_1}$ into pairings
with kernels of $(S,W^\flat)$: the translates of the power of one minor lie in the span of the products of determinants formed with the short bases of the classes. The product of $\theta[\Psi,P]$ with a kernel of $(S,W^\flat)$ is a kernel of
$(S,\tilde W\oplus W^\flat)$, linear in its datum, and the product of $\Psi$ with the datum is a combination of additive characters, which are the data defining $\mathsf F_i$; the products with $\varphi^\circ$ are rapidly decreasing of level $\varpi^2$.

\emph{Step 2: the hypothesis on the real group.} For every combination $\sum c_i\mathsf F_i$ and every adelic $g$, $\int y(gh)\sum_ic_i\mathsf F_i(gh)\,m_{u^\circ}(h)\,dh=0$. By the reproducing formula on $(W_j,V^\circ)$ for the basis polynomials $Q$ in the negative letters,
whose span holds the translates of the highest vector, the real integral against $m_{u^\circ}$ is a combination of pairings with kernels; the pairing of $y\sum c_i\mathsf F_i$ with a kernel is a combination of the pairings of the $y\mathsf F_i$, and each of these is a
case of the hypothesis for a tuple supported at one class whose value there is the conjugate of a vector with the basis polynomial.

\emph{Step 3: approximation away from the cusps.} Let $g_1$ be the peak of \cref{lem:weights-Wj}(d) and put $F_0(h)=\int\varphi^\circ(g_1h')c_P(h',h)m_{u_1}(h')\,dh'$, a bounded function on the real group of $W_j$. By \cref{lem:weights-Wj}(c), the holomorphic factor of $c_P(\cdot,1)$ times
$h\mapsto\varphi^\circ(g_1h)m_{u_1}(h)$ is holomorphic of the weight of $m_3$, and the reproducing formula gives $F_0(1)=c_P(1,1)\varphi^\circ(g_1)J$ with $J=\int\abs{m_{u_3}}^2>0$ (\cref{lem:holomorphic-integrals}(b)), so $F_0(1)\ne0$. If $\lambda_1(g)\ge(5b^{24})^{-1/2}$, then $\lambda_1(g_1)\lambda_1(g)\ge b^{-13}$ (extending $g$ by $1$ to the padding does not lower the first minimum, both summands being
definite), so by \cref{lem:sparse-sums}(d) some kernel $\theta[\Psi,P]$ is within $b^{-20n_*}(\abs{h'}\abs h)^{6n_*}\abs{c_P(1,1)}$ of $c_P$. By Step 1 the same integral with this kernel is a combination $\mathsf F$ of the $\mathsf F_i$, and by \cref{lem:holomorphic-integrals}(c) the
difference has the same factors $\abs{\varphi^\circ(g_1)}$ and $J$, so
\[
  \abs{\mathsf F(gh)-F_0(h)}\le2b^{-19n_*}\abs{F_0(1)}\abs h^{6n_*},
\]
using $b^{-20n_*}b^{n_*}=b^{-19n_*}$.

\emph{Step 4: isolation.} The conjugate $\bar y$ is holomorphic of weight $u$ (\cref{lem:weights-Wj}(b)) and has level $M\sqrt{-d}$, so by the cusp estimate its peaks have $\lambda_1\ge(5b^{24})^{-1/2}$. At every peak $x$, Step 3 gives a combination
$\mathsf F$, holomorphic of weight $u-u^\circ$, with $h\mapsto\mathsf F(xh)$ within $\delta\abs h^{6n_*}$ of $F_0$, $\delta=2b^{-19n_*}\abs{F_0(1)}$, and Step 2 gives $\int y(xh)\mathsf F(xh)m_{u^\circ}(h)\,dh=0$. By \cref{lem:holomorphic-integrals}(d) for $\bar y$, with $u'=u^\circ$,
$\abs{F_0(1)}\le(4b^{n_*}+1)2b^{-19n_*}\abs{F_0(1)}$. With $B=b^{n_*}>10$, $(4B+1)2<B^2\le B^{19}$, so $\abs{F_0(1)}<\abs{F_0(1)}$, which is absurd.
\end{proof}

\subsection{The comparison operator}\label{ss:comparison-operator}
Let $n_{\rm Aut}$ be a common multiple of the orders of all stabilisers in the class sums and $h_k$ the hook number of the diagram $\mu^-$ of the forms on $V^\circ$.

\begin{theorem}[Comparison operator]\label{thm:comparison-operator}
For $1\le j\le m$ the operators $U_\vartheta=n_{\rm Aut}h_k^2\,\mathrm{glue}_\vartheta\mathrm{glue}_\vartheta^*$ on the forms on $V_j$, one for each twist, satisfy:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\langle\Theta_\vartheta y',U_\vartheta\Theta_\vartheta y\rangle=\rho_\vartheta\langle y',U^\circ y\rangle$ on good forms, with $\rho_\vartheta=\Gamma_j(\vartheta)/\Gamma_j(1)\ne0$ and $U^\circ$ positive definite and independent of $\vartheta$;
\item $U_\vartheta$ takes lifts to forms orthogonal to the false lifts;
\item $U_\vartheta$ keeps integrality above every prime not dividing $\Nm Q$;
\item at every automorphism $\sigma$ of $\C$, $U_1$ multiplies squared norms by at most $\exp(6fmb\log^2b)$.
\end{enumerate}
\end{theorem}
\lean{New.Data.normDet_sq_mul_det_compression, New.Data.norm_map_det_le_pow, New.LevelPlaces.LevelForm.normSqAt_smul, New.LevelPlaces.LevelForm.normSqAt_nonneg, New.LevelPlaces.LevelForm.normSqAt_pos, New.DescentPair.exists_smul_mem_integralForms_maximal, New.Data.IsComparisonOperator, New.Data.comparisonOp, New.Data.heckeValueProd_div_eq, New.Data.adjoint_glue_goodLift, New.Data.inner_goodLift_comparisonOp, New.Data.isOrthogonalToFalseLifts_comparisonOp, New.Data.TightFrameIndex, New.Data.exists_frame_weightRep_eq_intCast, New.Data.exists_tight_frame_formTuples, New.Data.comparisonOp_eq_sum, New.Data.comparisonOp_mem_integralForms, New.Data.card_prod_mul_card_tightFrameIndex_mul_sq_le, New.Data.normSqAt_comparisonOp_le, New.Data.isComparisonOperator_comparisonOp, New.Data.finrank_range_goodLift, New.Data.range_goodLift_le_range_inf_ker, New.Data.normSqAt_starProjection_range_goodLift_le, New.Data.liftCompression, New.Data.IsComparisonOperator.exists_normDet_sq_mul_det_eq, New.Data.IsComparisonOperator.norm_padic_det_liftCompression_le, New.Data.IsComparisonOperator.norm_map_det_liftCompression_le, New.Data.mFoldTwist_one_pow, New.Data.heightLe_liftDeterminant_ratio}

\begin{lemma}[Tight frames]\label{lem:tight-frame}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For each rational unitary $\gamma$ of $V^\circ$ there is a frame of vectors $\eta_T$ of weight $\mu^-$, one for each filling $T$ with increasing columns, with $\sum_T\langle\eta_T,\xi\rangle\eta_T=h_k^2\xi$ for all $\xi$, $\gamma$ taking the conjugate of each $\eta_T$ to an integer
vector, and each of squared norm at most $h_k^2$ after every automorphism of $\C$.
\item For rational points $\delta_c$, one for each class, there are tuples $f_a$, indexed by a choice, a class and a filling, with $\sum_a\langle f_a,\zeta\rangle f_a=h_k^2\zeta$, $\delta_c$ taking the conjugate of the value of $f_a$ at $(i,c)$ to an integer vector, and squared norm
at most $h_k^2$ at every automorphism.
\item $U_\vartheta\varphi=\sum_an_{\rm Aut}\langle\varphi'_a,\varphi\rangle\varphi'_a$ with $\varphi'_a=\mathrm{glue}_\vartheta f_a$; and the number of pairs of a choice and a class times $(\#\text{frame}\cdot n_{\rm Aut}h_k^2)^2$ is at most $\exp(2fmb\log^2b)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Move an integral tight frame of the Weyl module of $\mu^-$ (vectors $\eta^0_T$ indexed by the fillings with increasing columns, with $\sum_T\langle\eta^0_T,\xi\rangle\eta^0_T=h_k^2\xi$,
integer coordinates and squared norms at most $h_k^2$) by the unitary map $\xi\mapsto\overline{\gamma^{-1}\bar\xi}$. (b)
Put $f_{(b,T)}$ equal to the vector $\eta_{b,T}$ of the frame moved by $\delta_c$ at $b=(i,c)$ and $0$ elsewhere; the metric on the values is the form of the Gram matrix, and the level is free, so inner products are sums over the pairs.
(c) $\mathrm{glue}\,\mathrm{glue}^*\varphi=h_k^{-2}\sum_a\langle\mathrm{glue}f_a,\varphi\rangle\mathrm{glue}f_a$ by the frame identity applied to $\zeta=\mathrm{glue}^*\varphi$. The count is \cref{thm:gluing}(c) with the further factors, all at least $1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:comparison-operator}]
(a) By \cref{thm:gluing}(a), $\mathrm{glue}_\vartheta^*\Theta_\vartheta y=c'(\vartheta)^{-1}\Theta^\circ y$, so
\[
  \langle\Theta_\vartheta y',U_\vartheta\Theta_\vartheta y\rangle=n_{\rm Aut}h_k^2\abs{c'(\vartheta)}^{-2}\langle\Theta^\circ y',\Theta^\circ y\rangle.
\]
By \cref{prop:first-factors}(c), $\abs{c'(\vartheta)}^2=C/\Gamma_j(\vartheta)$ with $C\ne0$, as $c'(\vartheta)\ne0$; hence
\[
  \abs{c'(1)}^2/\abs{c'(\vartheta)}^2=\Gamma_j(\vartheta)/\Gamma_j(1)\ne0.
\] Put $U^\circ=n_{\rm Aut}h_k^2\abs{c'(1)}^{-2}\Theta^{\circ*}\Theta^\circ$; it is independent of $\vartheta$ and positive definite,
$\Theta^\circ$ being injective (\cref{thm:gluing}(b)).

(b) A lift is $\Theta_\vartheta y$, and $U_\vartheta\Theta_\vartheta y$ is a positive multiple of $\mathrm{glue}_\vartheta(\Theta^\circ y)$, which is orthogonal to the false lifts by \cref{thm:gluing}(d).

(c) Take the frame of \cref{lem:tight-frame}(b) at representatives integral above the prime $\ell$. The forms $\varphi'_a=\mathrm{glue}_\vartheta f_a$ are integral at $\iota$ and at its conjugate (\cref{thm:gluing}(c)), the gauge at a rational translate being the gauge
of the translated vector. For an integral $\varphi$ the coefficients $n_{\rm Aut}\langle\varphi'_a,\varphi\rangle$ are integral, the inner product at a free level being a sum over the classes of pairings of integral vectors and $n_{\rm Aut}$ clearing the
orders of the stabilisers. By \cref{lem:tight-frame}(c), $U_\vartheta\varphi$ is a sum of integral multiples of integral forms.

(d) $U_1\varphi$ is glued from the tuple $\sum_ac_af_a$ with $c_a=n_{\rm Aut}\langle\mathrm{glue}\,f_a,\varphi\rangle$. By Cauchy--Schwarz,
\[
  \abs{\sigma c_a}^2\le n_{\rm Aut}^2\norm{\mathrm{glue}\,f_a}_\sigma^2\norm\varphi_\sigma^2\le n_{\rm Aut}^2\exp(2fmb\log^2b)h_k^2\norm\varphi_\sigma^2,
\]
and the tuple
$\sum c_af_a$ has squared norm at most $(\#\text{frame})^2\max\abs{\sigma c_a}^2h_k^2$; gluing multiplies by at most $\exp(2fmb\log^2b)$. With \cref{lem:tight-frame}(c) the product of these factors is at most $\exp(6fmb\log^2b)$.
\end{proof}

The comparison operator bounds the cost of one lift. Let $\mathrm{pr}$ be the orthogonal projection to the lifts and $\mathrm{pr}\,U_\vartheta$ the compression. Then $\det(\Theta_\vartheta^*\Theta_\vartheta)\det(\mathrm{pr}\,U_\vartheta)=C\rho_\vartheta^d$ with $C\ne0$ independent of $\vartheta$ and $d$
the dimension of the good forms: for an injective $u$ and an operator $T$, $\det(\mathrm{pr}\,T)$ on the range of $u$ times $\det(u^*u)$ is $\det(u^*Tu)$, because $u^*$ kills the orthogonal complement of the range, and $u^*U_\vartheta u=\rho_\vartheta U^\circ$ by (a).
The lifts lie in the image of $e_0$ and are killed by the Hecke polynomial at the root of every split place off the level (\cref{thm:norm-one-lift}(d)), the lift is injective, and for a form orthogonal to the false lifts the projection to the
lifts does not raise its norm at any $\sigma$. A determinant is the product of the eigenvalues; if an operator $\Lambda$ on the lifts with $\abs{\iota(\det\Lambda)}\ge\exp(-dr\beta)$ makes $\Lambda\,\mathrm{pr}\,y$ integral for every integral $y$ orthogonal to the false lifts, then
$\Lambda\,\mathrm{pr}\,U_\vartheta$ keeps the integral lifts by (b), (c), its eigenvalues are integral, and $\abs{\iota\det(\mathrm{pr}\,U_\vartheta)}\le\exp(dr\beta)$; at the trivial twist the conjugates of $\det(\mathrm{pr}\,U_1)$ are at most $\exp(3dfmb\log^2b)$ by (d). These
bounds give the height of $Z_j(1)/Z_j(\xi^j_\iota)$, which is $\det(\mathrm{pr}\,U_\xi)/\det(\mathrm{pr}\,U_1)$ times the $d$-th power of the inverse ratio of Hecke values; this is used in \cref{sec:theorem-C}.

\section{False lifts and Hecke values}\label{sec:false-lifts}

Two further inputs enter the cost of one lift. The first is that the comparison operator takes lifts to forms orthogonal to the \emph{false lifts}, the forms that look
like lifts locally (they lie in the image of $e_0$ and satisfy the Hecke equation of a lift at one split place) but are orthogonal to the lifts: their periods over a
complementary block vanish, by a tower of theta descents (\cref{thm:false-lift-periods}). The second is that the squared norms of theta lifts of characters from
$\U(1)$ are Hecke $L$-values; this turns the ratio $\rho_\vartheta$ of \cref{thm:comparison-operator} into ratios of $L$-values and bounds the heights of their inverses through
test forms (\cref{thm:twisted-value-heights}).

\subsection{Point forms and false lifts}\label{ss:false-lifts}
Let $O$ be a descent pair with spaces $W$ of rank $r$ and $V=I_n$. For a split place $w$ off the level, $H_w(X)=\sum_i(-X)^iq^{i(i-1)/2}T_{w,i}$ and $X_*$ is the root of \cref{thm:norm-one-lift}(d). For a central
idempotent $e$ of the group algebra of $\prod_{v\in M}\GL_r(\F_v)$ and a space $Z$ of forms, the \emph{false lifts} at $w$ are the forms in $eZ$ killed by $H_w(X_*)$; a form is \emph{orthogonal to the false lifts} if it is so
for every split $w$ off the level. A \emph{test form} at a prime $\ell$ is a form integral above $\ell$ and orthogonal to the false lifts, for $e$ the idempotent of the labels $X-1$ and $Z$ the kernel of the
descent. A \emph{point form} $\delta_{hA}(v)$ is supported on the class of $hA$ with value $v$, for an element $A$ of the integral level with prescribed columns at $M$ and rows at $Q$. The projection to $Z$ \emph{has
denominator at most $e^\beta$} at $\iota$ if an operator $\Lambda$ on $Z$ with $\log\abs{\iota(\det\Lambda)}\ge-\dim Z\cdot r\beta$ makes $\Lambda(\mathrm{pr}\,y)$ integral at $\iota$ for every integral $y$ orthogonal to the false lifts, with
inner products of absolute value at most $1$ against integral forms.
\lean{New.Rows.IsPointLift, New.Rows.exists_isPointLift, New.Rows.classForm, New.Rows.inner_eq_stdClassSum_gramForm, New.Rows.inner_classForm, New.Rows.normalizedDescent_classForm, New.Rows.pointLift, New.Rows.isPointLift_pointLift, New.Rows.pointForm, New.Rows.inner_pointForm, New.Rows.pointFormDatum, New.Rows.residueBlockDatum_inv_pointLift_mul, New.Rows.normalizedDescent_pointForm, New.DescentPair.exists_invariant_pairing_eq_innerAt, New.LevelPlaces.LevelForm.innerAt_heckePolyOnForms, New.DescentPair.groupAlgAction, New.DescentPair.falseLiftsAt, New.DescentPair.IsOrthogonalToFalseLifts, New.DescentPair.IsTestForm, New.PadicPlace.ofIso, New.PadicPlace.ιₚ_ofIso, New.Selmer.DenominatorLe, New.DescentPair.isOfFinOrder_prod_tamePart_det, New.DescentPair.innerAt_formAction, New.DescentPair.range_groupAlgAction_mem_invtSubmodule, New.DescentPair.heckePolyOnForms_comm, New.DescentPair.innerAt_groupAlgAction, New.DescentPair.exists_adjoint_heckePolyOnForms_comm, New.DescentPair.innerAt_heckePolyOnForms_eq_zero, New.DescentPair.orthogonal_range_heckePolyOnForms_le_ker, New.DescentPair.normSqAt_eq_re_innerAt, New.DescentPair.normSqAt_le_add_of_innerAt_eq_zero, New.DescentPair.mem_sup_ker_sup_range_of_isOrthogonalToFalseLifts, New.DescentPair.normSqAt_starProjection_le}

We make these notions precise. Let $K$ be the level of $O$ on $V$, $c$ its character (\cref{lem:vector-kernel}(b)), $\rho$ the representation of the weight of $O$ and $\Gamma$ the rational points of $\U(V)$.
The inner product of two forms is the class sum
\[
  \langle\varphi,\varphi'\rangle=\sum_h\frac{\langle\varphi(h),\varphi'(h)\rangle}{\#(\Gamma\cap hKh^{-1})}
\]
over representatives $h$ of $\Gamma\backslash\U(V)(\Ad_{\rm f})/K$ of the Gram pairings of the values, conjugate linear in the first argument; the Gram matrix is integral in the basis of standard fillings. For an
automorphism $\sigma$ of $\C$ let $\sigma\varphi(h)$ be the vector of the $\sigma$-images of the coordinates of $\varphi(h)$, and put
\[
  \langle\varphi,\varphi'\rangle_\sigma=\sigma^{-1}\Bigl(\sum_h\frac{\langle\sigma\varphi(h),\sigma\varphi'(h)\rangle}{\#(\Gamma\cap hKh^{-1})}\Bigr),\qquad
  \norm\varphi_\sigma^2=\sum_h\frac{\norm{\sigma\varphi(h)}^2}{\#(\Gamma\cap hKh^{-1})};
\]
the pairing is semilinear for $\tau_\sigma=\sigma^{-1}\circ\mathrm{conj}\circ\sigma$ in its first argument, and for $\sigma=1$ these are the inner product and the squared norm. The \emph{class form} $\delta_h(v)$ of a
finite point $h$ and a vector $v$ of the weight is the form whose value at $y$ is the sum of $c(h^{-1}\gamma y)\rho(\gamma)^{-1}v$ over the rational $\gamma$ with $h^{-1}\gamma y\in K$; it is supported on the
class of $h$. A \emph{point lift} of matrices $Y_i$ of full column rank over the residue fields at the chosen places and of $r$ distinct rows $e$ is an integral point $A$ of $\U(V)(\Ad_{\rm f})$ with
component $1$ off the places of $M\cup Q$ and their conjugates, whose reduction at each chosen place has the columns $Y_i$ at the embedded indices and whose reduction at each place of $Q$ has, in
the rows $e$, the unit vectors of the embedded indices; the point form is $\delta_{hA}(v)$. Its \emph{point datum} is the function of families $X$ of matrices at the places of $O$ that is
$\prod_{w\in Q}\psi_w(\det X_{w,e})$, with $X_{w,e}$ the rows $e$ of $X_w$, if $X$ equals $Y$ at every chosen place, and $0$ otherwise. In (c) of \cref{prop:point-forms} and in the definition of the
denominator, the false lifts are formed with the space $Z^\perp$.

\begin{lemma}[Point lifts and class forms]\label{lem:point-lifts}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Point lifts exist for all $Y$ and $e$ as above.
\item For every form $\varphi$, $\langle\delta_h(v),\varphi\rangle=\langle v,\varphi(h)\rangle$.
\item The normalised descent of $\delta_h(v)$ at $g\in\U(W)(\Ad)$ is the complex conjugate of the theta kernel at $(g,h)$ of the datum $v_{P_{\bar v}}\otimes\Psi_{\rm bl}\otimes\mathrm{vac}$, twisted by the characters of $O$.
\item For a point lift $A$ the block datum read at $A^{-1}X$ is the point datum at $X$. Hence the normalised descent of the point form $\delta_{hA}(v)$ at $g$ is the conjugate of the theta kernel at $(g,h)$ of
the datum with the Fock vector of $P_{\bar v}$ and the point datum read on the reductions at the places of $O$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At a chosen place complete the $r$ columns $Y_i$ to an invertible matrix $A_i$ with these columns at the embedded indices. At a place of $Q$ the rows $e$ are distinct, so a permutation matrix
$B_i$ has the unit vectors of the embedded indices as its columns $e$; put $A_i=B_i^{\mathsf T}$, whose rows $e$ are these unit vectors. At a split place the integral points of $\U(V)$ are $\GL_n$ of the local
integers, which maps onto $\GL_n$ of the residue field, and a point of $\U(V)$ at the pair $\{w,\bar w\}$ is determined by its component at $w$. No place of $O$ is conjugate to itself or to another place of $O$,
so the family $(A_i)$ is the reduction of an integral point that is $1$ at all other places.

(b) The function $y\mapsto\langle\delta_h(v)(y),\varphi(y)\rangle$ is left invariant under $\Gamma$ and right invariant under $K$, because both forms transform under $K$ by the character $c$ of modulus one and the
Gram form is invariant under $\rho$. It vanishes off the class of $h$, so the inner product is its value at $h$ divided by $\#(\Gamma\cap hKh^{-1})$. At $y=h$ the sum runs over $\gamma\in\Gamma\cap hKh^{-1}$; with
$k=h^{-1}\gamma h\in K$ one has $\rho(\gamma)\varphi(h)=\varphi(\gamma h)=\varphi(hk)=c(k)\varphi(h)$, so each term is
\[
  \langle c(k)\rho(\gamma)^{-1}v,\varphi(h)\rangle=\overline{c(k)}\,\langle v,\rho(\gamma)\varphi(h)\rangle=\abs{c(k)}^2\langle v,\varphi(h)\rangle=\langle v,\varphi(h)\rangle.
\]
There are $\#(\Gamma\cap hKh^{-1})$ terms, which gives the claim.

(c) By \cref{lem:vector-kernel}(c) the descent at $g$ is $\langle\theta_W(g,\cdot),\delta_h(v)\rangle=\overline{\langle\delta_h(v),\theta_W(g,\cdot)\rangle}$, and by (b) this is $\overline{\langle v,\theta_W(g,h)\rangle}=\langle\theta_W(g,h),v\rangle$, which by
\cref{lem:vector-kernel}(a) is the conjugate of the theta kernel of $\varphi_W(\bar v)$ at $(g,h)$.

(d) At a chosen place the columns of $A_i$ at the embedded indices are $Y_i$, so $A_i^{-1}X_i$ is the inclusion matrix exactly when $X_i=Y_i$. At $w\in Q$ the row $e(j)$ of $A_w$ is the unit vector of the
embedded index $\iota(j)$, that is $e_{e(j)}^{\mathsf T}A_w=e_{\iota(j)}^{\mathsf T}$, hence $e_{\iota(j)}^{\mathsf T}A_w^{-1}=e_{e(j)}^{\mathsf T}$: the embedded rows of $A_w^{-1}X_w$ are the rows $e$ of $X_w$. Hence the block datum at $A^{-1}X$ is the point
datum at $X$. The kernel at $(g,hA)$ of a datum $f$ is the kernel at $(g,h)$ of $\omega(1,A)f$, and the finite point $A$, integral and supported on the places of $O$, acts on the finite part of the datum by
$X\mapsto f(A^{-1}X)$ times the value of the character of $O$ on the side of $W$ at $\det A$, which is $1$ since that character has trivial tame part. With (c) this is the claim.
\end{proof}

\begin{lemma}[Pairings, central idempotents and Hecke polynomials]\label{lem:hecke-adjoint}
Let $\sigma$ be an automorphism of $\C$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\langle\cdot,\cdot\rangle_\sigma$ is the restriction to the forms of level $K$ of a pairing of smooth forms of the weight that is invariant under right translation by $\U(V)(\Ad_{\rm f})$.
\item The action of $\prod_{v\in M}\GL_r(\F_v)$ on forms (\cref{prop:lift-descent}(a)) preserves $\langle\cdot,\cdot\rangle_\sigma$. A central idempotent $e$ of its group algebra is self-adjoint for $\langle\cdot,\cdot\rangle_\sigma$, and an operator that
commutes with the action preserves the image of $e$.
\item The operators $H_w(X)$ and $H_u(Y)$ at split places $w$, $u$ off the level commute, also when $u=w$ or $u=\bar w$.
\item $\norm\varphi_\sigma^2=\re\sigma(\langle\varphi,\varphi\rangle_\sigma)$; in particular $\langle\varphi,\varphi\rangle_\sigma=0$ only for $\varphi=0$. If $\langle x,z\rangle_\sigma=0$, then $\norm z_\sigma^2\le\norm{z+x}_\sigma^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $G_\sigma$ be the Gram form transported by $\sigma$: $G_\sigma(u,u')=\sigma^{-1}\langle\sigma u,\sigma u'\rangle$. It is invariant under the rational points acting through $\rho$, because the Gram form is invariant
under the $\sigma$-conjugates of the rational points, which act on the coordinates by matrices over the field generated by the entries of $\rho(\gamma)$. The pairing of smooth forms of the weight given by the
integral of $G_\sigma$ of the values over $[\U(V)]$, times the index of $K$, restricts to $\langle\cdot,\cdot\rangle_\sigma$ by the passage from class sums to integrals over the quotient, and it is invariant under right translation.

(b) An element $s$ acts as the root of unity $\prod_w\psi_w(\det s_w)$ times right translation by an integral point. Right translation preserves the pairing by (a), and a root of unity $\zeta$ satisfies
$\tau_\sigma(\zeta)\zeta=\sigma^{-1}(\overline{\sigma\zeta}\,\sigma\zeta)=1$; so the action is unitary for $\langle\cdot,\cdot\rangle_\sigma$, and the adjoint of $s$ is $s^{-1}$. A central idempotent of the group algebra of a finite group is a sum of the minimal ones
$e_\chi=\frac{\chi(1)}{\#G}\sum_g\chi(g^{-1})g$ for irreducible characters $\chi$, whose values are sums of roots of unity; $\tau_\sigma$ inverts roots of unity, so $\tau_\sigma(\chi(g^{-1}))=\chi(g)$, and the adjoint
$\sum_g\tau_\sigma(c_g)\,g^{-1}$ of $e=\sum_gc_gg$ is $e$ again. Finally $e$ is a combination of the operators of the action, so an operator commuting with them commutes with $e$ and preserves its image.

(c) The forms of level $K$ are spherical at $w$ and at $u$, and on spherical vectors the Hecke operators at two split places off the level commute: at distinct pairs of places they are translations at
different components, and at one pair $\{w,\bar w\}$ the spherical Hecke algebra of $\GL_n$ over the local field is commutative (\cref{ss:B-hecke-transfer}). The operators $H$ are polynomials in them.

(d) The first statement is the definition: $\sigma\langle\varphi,\varphi\rangle_\sigma$ is the class sum of the squared norms $\langle\sigma\varphi(h),\sigma\varphi(h)\rangle$, a positive real number unless $\varphi=0$. If $\langle x,z\rangle_\sigma=0$, then
$\langle z,x\rangle_\sigma=\tau_\sigma\langle x,z\rangle_\sigma=0$, and applying $\sigma$ to $\langle z+x,z+x\rangle_\sigma$ gives $\norm{z+x}_\sigma^2=\norm z_\sigma^2+\norm x_\sigma^2\ge\norm z_\sigma^2$.
\end{proof}

\begin{proposition}[Point forms and projections]\label{prop:point-forms}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\varphi$ be a form. Its inner product with the point form $\delta_{hA}(v)$ is the Gram pairing of $v$ with the value $\varphi(hA)$. The finite datum of the descent of a point form is the indicator of $T=Y$ at the
chosen places times the product of the characters $\psi_w(\det T_e)$ over $w\in Q$.
\item The adjoint of $H_w(X)$ for the $\sigma$-conjugate pairing is $H_{\bar w}(X')$, $X'=\sigma^{-1}(\overline{\sigma X})$; the image of $H_w(X)$ is orthogonal to its kernel.
\item If $Z$ lies in the image of a central idempotent and is killed by $H_w(X_*)$, then on forms orthogonal to the false lifts the orthogonal projection to $Z$ does not increase the squared norm at any $\sigma$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) is \cref{lem:point-lifts}(b) for the point $hA$, and \cref{lem:point-lifts}(d).

(b) \emph{The adjoint.} By \cref{lem:hecke-adjoint}(a) the pairing is the restriction of a pairing $B$ of smooth forms invariant under right translation, semilinear for $\tau_\sigma$ in the first argument. The operator
$T_{w,i}$ is the sum of the right translations by representatives $t$ of the cosets in $K_wt_{w,i}K_w$, $t_{w,i}=\mathrm{diag}(\varpi_w1_i,1)$ at $w$. For an invariant pairing, $B(\varphi t,\varphi')=B(\varphi,\varphi't^{-1})$, and the inverses of
the representatives represent the cosets of $K_wt_{w,i}^{-1}K_w$. A point of $\U(V)$ at the pair $\{w,\bar w\}$ is determined by its component at $w$, its component at $\bar w$ being the inverse of the conjugate
transpose; so $t_{w,i}^{-1}$, read at $\bar w$, is $\mathrm{diag}(\bar\varpi_w1_i,1)$, and $K_wt_{w,i}^{-1}K_w$ is the double coset of $T_{\bar w,i}$. Hence $B(T_{w,i}\varphi,\varphi')=B(\varphi,T_{\bar w,i}\varphi')$ on spherical forms. The
coefficient $(-X)^iq^{i(i-1)/2}$ in the first argument becomes $\tau_\sigma$ of it in the second, which is $(-X')^iq^{i(i-1)/2}$ since $q$ is an integer. Hence the adjoint of $H_w(X)$ is $H_{\bar w}(X')$.
\emph{Orthogonality.} Write $A=H_w(X)$ and $A'=H_{\bar w}(X')$. Since $\tau_\sigma$ is an involution, the adjoint of $A'$ is $A$, and by \cref{lem:hecke-adjoint}(c) the two commute. If $Az=0$, then
\[
  \langle A'z,A'z\rangle_\sigma=\langle z,AA'z\rangle_\sigma=\langle z,A'Az\rangle_\sigma=0,
\]
so $A'z=0$ by \cref{lem:hecke-adjoint}(d), and $\langle Av,z\rangle_\sigma=\langle v,A'z\rangle_\sigma=0$ for every $v$.

(c) Let $e$ be the central idempotent, $A=H_w(X_*)$, and let the false lifts be formed with $Z^\perp$. \emph{Decomposition.} For $\sigma=1$ the orthogonal complement of $\ker e+\operatorname{im}A$ is $\operatorname{im}e\cap\ker A$: by
\cref{lem:hecke-adjoint}(b) $e$ is self-adjoint, so $(\ker e)^\perp=\operatorname{im}e$, and by (b) $(\operatorname{im}A)^\perp=\ker A'=\ker A$. A form orthogonal to $Z+\ker e+\operatorname{im}A$ is therefore in $Z^\perp\cap\operatorname{im}e\cap\ker A$, a false lift
at $w$. If $y$ is orthogonal to the false lifts, it is orthogonal to the orthogonal complement of $Z+\ker e+\operatorname{im}A$, so, the space of forms being finite dimensional, $y=z+x$ with $z\in Z$ and $x\in\ker e+\operatorname{im}A$.
\emph{Orthogonality at every $\sigma$.} The space $Z$ lies in $\operatorname{im}e\cap\ker A$. The kernel of $e$ is orthogonal to its image for $\langle\cdot,\cdot\rangle_\sigma$, by self-adjointness; and the image of $A$ is orthogonal to its kernel
for $\langle\cdot,\cdot\rangle_\sigma$, by (b). Hence $\langle x,z\rangle_\sigma=0$ for every $\sigma$. For $\sigma=1$ this says that $z$ is the orthogonal projection of $y$ to $Z$, and \cref{lem:hecke-adjoint}(d) gives $\norm z_\sigma^2\le\norm y_\sigma^2$
for every $\sigma$.
\end{proof}

\subsection{The tower of descents}\label{ss:descent-tower}
Theta descents of a function $Y$ on $\U(V)(\Ad)$ to $\U(W)(\Ad)$ \emph{vanish} for a character $a$ and a set $S$ of places if they vanish for all data that are the vacuum at the places of $S$ and their conjugates. The
\emph{hyperplane sums} at a chosen place are $\sum\chi_w(\det s)^{-1}s$ over the invertible $s=1+u\lambda_w$. A matrix $x$ has an \emph{integral block ratio} if its rows on the embedded indices form an invertible block $x'$
with $x''x'^{-1}$ integral, and $\equiv0$ at the chosen places.
\lean{New.submatrix_inclMatrix, New.inclMatrix_apply_of_notMem_range, New.inclMatrix_mulVec_apply_embedding, New.inclMatrix_mulVec_apply_of_notMem_range, New.inclMatrix_mulVec_vecMul, New.completeColumns, New.completeColumns_mul_inclMatrix, New.det_completeColumns, New.completeColumns_apply_of_notMem, New.map_completeColumns, New.vecMul_inclMatrix, New.rowShear, New.rowShear_mul_eq_self_of_vecMul_eq_zero, New.rowShear_mul_inclMatrix, New.transpose_rowShear_mul_inclMatrix, New.det_rowShear, New.map_rowShear, New.submatrix_eq_of_transpose_mul_inclMatrix, New.apply_eq_zero_of_transpose_mul_inclMatrix, New.hyperplaneGroup, New.mem_hyperplaneGroup, New.sum_inv_det_hyperplaneGroup_eq_zero, New.coeff_hyperplaneSum_eq_ite, New.hyperplaneSum_zero, New.asAlgebraHom_hyperplaneSum, New.HasIntegralBlockRatio, New.IsAnnihilatingRow, New.exists_isAnnihilatingRow_of_max, New.exists_isAnnihilatingRow_of_det_eq_zero, New.exists_isAnnihilatingRow_of_one_le, New.exists_isAnnihilatingRow_of_not_hasIntegralBlockRatio, New.mem_of_nested_cosets, New.exists_fixed_forall_linearMap_eq_of_finite, New.factorialIdele, New.val_factorialIdele, New.factorialBox, New.mem_factorialBox, New.mem_factorialBox_iff_exists, New.isOpen_factorialBox, New.cosetIndicator_factorialIdele, New.isLocallyConstant_cosetIndicator_factorialIdele, New.antitone_factorialBox, New.IsSchwartzBruhat.eventually_const, New.IsSchwartzBruhat.mem_of_eventually_coset, New.DescentPair.matrixAt, New.DescentPair.matrixAt_apply, New.DescentPair.matrixAt_mul, New.DescentPair.matrixAt_inclMatrix_mul, New.DescentPair.leftMul, New.DescentPair.leftMul_apply, New.DescentPair.matrixAt_leftMul, New.DescentPair.leftMul_mem_integralBox_iff, New.DescentPair.cosetIndicator_leftMul_inv, New.DescentPair.cosetIndicator_leftMul_inv_of_fixed, New.DescentPair.exists_atPlace_eq, New.DescentPair.exists_stdLevel_atPlace_eq, New.DescentPair.mem_levelGroup_of_reduceAt, New.DescentPair.translatedBlockFn, New.DescentPair.isSchwartzBruhat_residueDatum_residueBlockDatum, New.DescentPair.residueBlockDatum_mul, New.DescentPair.residueDatum_of_eq_map, New.DescentPair.idem_smul_eq_of_matrixAt_eq, New.DescentPair.exists_eq_map_of_mem_integralBox, New.DescentPair.residueDatum_of_notMem, New.DescentPair.translatedBlockFn_leftMul, New.DescentPair.exists_leftMul_eq_of_translatedBlockFn_ne_zero, New.DescentPair.levelTranslate, New.DescentPair.levelTranslate_apply, New.DescentPair.finite_range_levelTranslate, New.DescentPair.eq_smul_translatedBlockFn, New.DescentPair.translatedBlockFn_eq_one_of_hasIntegralBlockRatio, New.DescentPair.smul_chosenGLRep_eq_apply_of_triangular, New.DescentPair.isAutomorphic_star_algFormCoeff, New.DescentPair.descentPairing, New.DescentPair.descentPairing_apply, New.DescentPair.BlockDescentVanishes, New.DescentPair.isConjDisjoint_places, New.DescentPair.descentPairing_translate, New.DescentPair.descentPairing_levelTranslate, New.DescentPair.blockDatum_val, New.DescentPair.exists_pairWeil_blockDatum_eq_smul, New.DescentPair.descentPairing_translatedBlockFn_eq_zero, New.DescentPair.levelTranslate_idem_smul, New.DescentPair.eventually_descentPairing_eq_zero_of_hasIntegralBlockRatio, New.DescentPair.blockAction, New.DescentPair.HyperplaneSumsAnnihilate, New.DescentPair.sum_formAction_mulSingle_eq_zero, New.DescentPair.blockAction_mulSingle, New.DescentPair.blockAction_mulSingle_inl, New.DescentPair.blockAction_mulSingle_inr, New.DescentPair.sum_blockAction_eq_zero, New.DescentPair.exists_leftMul_eq_and_blockAction_eq, New.DescentPair.descentPairing_eq_zero_of_not_hasIntegralBlockRatio, New.DescentPair.descentsVanish_of_hyperplaneSumsAnnihilate}
\lean{New.SiegelWeil.eq_zero_of_heckePolyOp_eq_zero, New.SiegelWeil.lift_pairThetaKer_swap_apply, New.SiegelWeil.projOn_homSlice_zero, New.SiegelWeil.DescentsVanish.integral_homSlice_eq_zero, New.SiegelWeil.norm_theta_sub_zeroTerm_le, New.SiegelWeil.theta_sub_zeroTerm_rho_ratMap, New.SiegelWeil.exists_col_k_mem_latticeBall, New.SiegelWeil.subspaceMean_theta_sub_zeroTerm_eq_zero, New.SiegelWeil.exists_norm_theta_sub_zeroTerm_le, New.SiegelWeil.DescentsVanish.bddAbove_lift, New.SiegelWeil.norm_frobValue, New.SiegelWeil.qPochhammer_ne_zero, New.SiegelWeil.lift_eq_zero_of_heckePolyOp_eq_zero, New.SiegelWeil.DescentsVanish.of_isEmpty, New.SiegelWeil.descentsVanish_add_planes}
\lean{New.Rows.lift_polyVector_blockDatum_eq_zero, New.Rows.descentsVanish_hyperbolicSum, New.Rows.exists_projOn_eq_pairTheta_ne_zero, New.Rows.integral_conj_pairTheta_mul_algFormCoeff_eq_zero, New.Rows.stdClassSum_gramForm_eq_zero, New.Rows.stdClassSum_gramForm_kernelVector_eq_zero, New.Rows.coeff_labelIdem_X_sub_one, New.Rows.hyperplaneSum_mul_labelIdem_X_sub_one, New.Rows.hyperplaneSum_apply_eq_zero_of_rank_one, New.Rows.stdClassSum_gramForm_eq_zero_of_rank_one, New.Rows.algFormRep_conj_block_apply_eq_self, New.Rows.stdClassSum_period_eq_zero, New.Rows.DividedSplitting.algFormRep_conj_block_eq_self, New.Rows.DividedSplitting.stdClassSum_inner_productForm_eq_zero}

Here the descent of $Y$ to $W$ by a datum $\phi$ is the function
\[
  g\mapsto\int_{[\U(V)]}\theta(\omega(g,h)\phi)\,a(\det h)\,Y(h)\,dh,
\]
and for a form $\Xi$ on $V$ and a linear form $u$ on the weight, the descents of $\Xi$ are those of the conjugate of its
matrix coefficient $h\mapsto u(\rho(h_\infty^{-1})\Xi(h_{\rm f}))$ (\cref{ss:descent-pairs}); the set $S$ of the definition is the complement of the places of $M\cup Q$, so the data are the vacuum off the level. For an
integral row $l=(\lambda,\lambda')$ at a place $w$ of $O$, with $\lambda$ the entries at the embedded indices, the \emph{hyperplane group} is the group of the invertible $1+v\lambda$ over $\F_w$, $v$ running over the
columns. A row $l$ \emph{annihilates} $x$ at $w$ if $l$ is integral, $\lambda x'+\lambda'x''=0$, $\lambda\not\equiv0\pmod w$, and $\lambda'\equiv0\pmod w$ unless $w$ is chosen. The \emph{shear} of a column $v$ and a row $l$ is the
matrix $1+(v,0)^{\mathsf T}l$, which is block triangular with first block $1+v\lambda$ and determinant $\det(1+v\lambda)$.

\begin{lemma}[Annihilating rows and hyperplane sums]\label{lem:annihilating-rows}
Let $w$ be a place of $O$ with residue field $\F_w$ and $x$ an $n\times r$ matrix over the local field at $w$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $x$ has no integral block ratio at $w$, some row annihilates $x$ at $w$.
\item If $\lambda\ne0$ and $\chi\ne1$ is a character of $\F_w^\times$, then $\sum_s\chi(\det s)^{-1}=0$ over the hyperplane group of $\lambda$; for $\lambda=0$ the hyperplane sum is $1$.
\item If the products of the hyperplane sums of rows $\lambda_w$ at the chosen places, not all zero, kill a form $y$, then the hyperplane sum of one row $l\ne0$ at one chosen place kills $y$.
\item If $l$ annihilates $x$ at $w$ and $s=1+v\lambda$ is invertible, there is an integral point $h$, equal to the shear of a lift of $v$ and $l$ at $w$ and to $1$ at the other places of $O$, such that $hx=x$ and
the right translate of every form $y$ of level $K$ by $h$ is $\chi_w(\det s)^{-1}\bar s\,y$; here $\bar s$ is $s$, acting as in \cref{prop:lift-descent}(a), if $w$ is chosen, and $1$ if $w\in Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\abs\cdot$ be the absolute value at $w$. If $x'$ is singular, take $\lambda\ne0$ with $\lambda x'=0$ and $\lambda'=0$, and divide by an entry of $\lambda$ of largest absolute value. Otherwise $x'$ is invertible and
some entry of $x''x'^{-1}$, in a row $a$, has absolute value $>1$, or $\ge1$ if $w$ is chosen. The row $a$ of the matrix $(x''x'^{-1},-1)$ annihilates $x$, since $x''x'^{-1}x'-x''=0$; its entries in the first block include
one of absolute value at least that of the entry $-1$ in the second block, strictly larger unless $w$ is chosen. Dividing by an entry of largest absolute value, which lies in the first block, gives an integral
row with $\lambda\not\equiv0$ and, unless $w$ is chosen, $\lambda'\equiv0$.

(b) For $\lambda\ne0$ the map $s=1+v\lambda\mapsto\det s=1+\lambda v$ is a homomorphism of the hyperplane group onto $\F_w^\times$, as $\lambda v$ takes every value; so $\chi^{-1}\circ\det$ is a nontrivial character of the group,
and its sum vanishes. For $\lambda=0$ the group is $\{1\}$.

(c) Take $l$ at the given place and the zero row at the other chosen places, whose hyperplane sums are $1$ by (b).

(d) Let $\tilde v$ be an integral lift of $v$ and $h_w$ the shear of $\tilde v$ and $l$; then $h_wx=x+(\tilde v,0)^{\mathsf T}(lx)=x$. Its determinant reduces to $\det s\ne0$, so $h_w$ is integral and invertible, and there is an integral
point $h$ with component $h_w$ at $w$ and $1$ at the other places of $O$ (as in \cref{lem:point-lifts}(a)). At a chosen place $h_w$ reduces to a block upper triangular matrix with first block $s$; at a place of $Q$, where
$\lambda'\equiv0$, it reduces to a block lower triangular matrix with first block $s$. In both cases the reduction lies in the level after multiplication by $\mathrm{diag}(s,1)^{-1}$ at a chosen place and directly at
$Q$, where the level character takes the value $\chi_w(\det s)^{-1}$; with the definition of the action (\cref{prop:lift-descent}(a)) this gives the right translate.
\end{proof}

\begin{lemma}[Small Hecke roots]\label{lem:small-roots}
Let $U$ be a hermitian space of rank $m$ and $w$ a split place of norm $q$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item A bounded function $F$ on $\U(U)(\Ad)$, spherical at $w$ and killed by $H_w(X)$ with $q^{m+1}\abs X\le1$, is zero.
\item $\prod_{i<k}(1-q^iX)\ne0$ if $q^k\abs X\le1$.
\item Let $Y$ be automorphic on $\U(V)$, $\operatorname{rk}V=m+k$, spherical at $w$ and killed by $H_w(X)$; let the character $\chi$ be unramified at $\bar w$ and the datum $\phi$ on $\Hom(U,V)$ the vacuum at $\bar w$. If
$\sqrt q^{\,m+2k}\abs X\le1$, $\sqrt q^{\,2(m+1)+k}\abs X\le1$ and the descent of $Y$ to $U$ by $\phi$ is bounded, it is zero.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The relation $H_w(X)F=0$ reads $\sum_{U'}(-X)^{\dim U'}q^{\binom{\dim U'}2}F(g\,t_{U'})=0$ for all $g$, the sum over the subspaces $U'$ of $\F_w^m$ with coset representatives $t_{U'}$, the term $U'=0$ having coefficient $1$ and
$t_0=1$. By the $q$-binomial theorem the total weight is
\[
  \sum_{U'}\abs X^{\dim U'}q^{\binom{\dim U'}2}=\prod_{j<m}(1+q^j\abs X)\le\exp\Bigl(\abs X\sum_{j<m}q^j\Bigr)\le\exp\bigl(q^m\abs X\bigr)\le e^{1/2}<2,
\]
since $\sum_{j<m}q^j\le q^m$ and $q^m\abs X\le1/q\le1/2$. Isolating the term $U'=0$ at the point $g$ gives $\abs{F(g)}\le\theta\sup\abs F$ with $\theta=e^{1/2}-1<1$; taking the supremum over $g$, $\sup\abs F=0$.

(b) A vanishing factor gives $q^i\abs X=1$ with $i<k$, hence $q^k\abs X=q^{k-i}>1$.

(c) The descent $F$ is spherical at $w$, and the unramified correspondence (\cref{ss:B-hecke-transfer}), as in \cref{prop:lift-descent}(c) with the roles of the two spaces exchanged, gives
$\prod_{i<k}(1-q^iX_0)\cdot H_w(X')F=0$ with $X_0=\alpha X$ and $X'=q^k\alpha\beta^{-1}X$, where $\alpha$, $\beta$ are the Frobenius values at $\bar w$ of the characters on $U$ and on $V$. The Frobenius value in rank $j$ has absolute
value $\sqrt q^{\,j}$, so $\abs{X_0}=\sqrt q^{\,m}\abs X$ and $\abs{X'}=q^k\sqrt q^{\,m}\sqrt q^{\,-m-k}\abs X=\sqrt q^{\,k}\abs X$. The first size condition is $q^k\abs{X_0}\le1$, so the product is nonzero by (b) and $H_w(X')F=0$; the second is
$q^{m+1}\abs{X'}\le1$, so $F=0$ by (a).
\end{proof}

\begin{lemma}[The zero term and the rest of a kernel]\label{lem:zero-term}
Let $W'=W\oplus H$ split one hyperbolic plane off $W'$, with isotropic vector $k$ and a splitting whose adelic frames are orthonormal at the infinite places and integral at the finite ones, and let $\theta_0$
be the zero term of the theta functional of $\Hom(W',V)$ along the isotropic frame.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If the descents of $Y$ to $W$ for the character $a$ vanish for the data that are the vacuum at $S$, then for every such datum $\phi$ on $\Hom(W',V)$ and every $g\in\U(W')(\Ad)$ the integral of $Y$ against the zero term
of the kernel of $\phi$ at $(g,\cdot)$, twisted by $a$, is zero.
\item Let $\phi=v_P\otimes\Psi\otimes\mathrm{vac}$ with $\Psi$ Schwartz--Bruhat at a set of finite places disjoint from its conjugates. After a rational translation of $g$, the kernel of $\phi$ minus its zero term is bounded
uniformly in $g\in\U(W')(\Ad)$ and $h\in\U(V)(\Ad)$, $V$ definite.
\item Under the hypothesis of (a), for $V$ definite and $Y$ automorphic, the descent of $Y$ to $W'$ by a datum as in (b) is bounded.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the Iwasawa decomposition $g\kappa=u\,(t,g_0)$ with $\kappa$ in the maximal compact subgroup, $u$ in the unipotent radical of the parabolic of $k$ and $(t,g_0)$ in its Levi subgroup, $g_0\in\U(W)(\Ad)$. The
translate of $\phi$ by $\kappa^{-1}$ is again the vacuum at $S$, and so is its slice along the isotropic frame, a datum on $\Hom(W,V)$: the frames are integral at the finite places and the vacuum is the product of local
vacua. On the slice the unipotent element acts as the identity and the Levi element acts by a scalar $\nu(t)$ times $\omega_{W,V}(g_0,h)$. Hence the integral is $\nu(t)$ times the descent of $Y$ to $W$ at $g_0$ by the slice, which
is zero.

(b) The theta functional minus its zero term is invariant under the translations by the rational maps $zk^{\mathsf H}J$, which lie in the span of the isotropic frame of $\Hom(W',V)$, and at $\phi$ it is the mean over $b$ of
$\theta\phi-\theta(\varrho(k_{\Ad}b)\phi)$. Let the height of $g$ be the inverse of the first minimum, cut off at $1$, of $W'$ moved by $g$. If it exceeds $2$, Witt's theorem gives a rational $\gamma$ carrying a short isotropic
vector at $g$ to $k$, so that $k$ lies in the lattice of the space moved by $\gamma g$ and has length at most $2$ divided by the height there. The functional $\theta-\theta_0$ grows at most like a power of the height; along the
short vector $k$ the datum decays faster than any power, which cancels the growth. On the definite space $V$ the height is one, and a basis of $V$ in the lattice at $h$ has bounded lengths. The kernel at $\gamma g$ is the
kernel at $g$, $\gamma$ being rational.

(c) The descent at $\gamma g$ equals that at $g$. By (a) the zero term contributes nothing, so the descent is the integral of $Y$ against the kernel minus its zero term. The quotient $[\U(V)]$ is compact for definite $V$, so
the continuous function $Y$ is bounded, and by (b) the integrand is bounded uniformly in $g$.
\end{proof}

\begin{theorem}[Periods of false lifts vanish]\label{thm:false-lift-periods}
Let the parameter of $W$ fit $O$, let $\chi_w\ne1$ for $w\in Q$, and let a form $\Xi$ on $I_n$ be killed by the hyperplane sums at the chosen places, by the descent to $W$ and by $H_w(X_*)$ at a split place $w$ off the
level.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Bottom of the tower.) The descents of the matrix coefficients of $\Xi$ vanish for all data that are the vacuum off $M\cup Q$ and their conjugates.
\item (Hyperbolic planes.) Let $Y$ be automorphic on the definite $\U(V)$, $\operatorname{rk}V=n$, let $A$ be a set of finite places disjoint from its conjugates, and let the descents of $Y$ to $W$, $r=\operatorname{rk}W$,
for a character $a$ vanish for the data that are the vacuum off $A$ and its conjugates. Let $w$ be a split place of norm $q$ off these places, with $a$ unramified at $\bar w$, and let $Y$ be spherical at $w$ and
killed there by the Hecke polynomial at a point $X$ with $\abs X=q^{-(n-1-r/2)}$. If $2r+2N+3<n$, the descents of $Y$ to $W\oplus H^N$ for $a\upsilon^N$ vanish for the same data.
\item If $2r+2N+3<n$, the descents to $W\oplus H^N$ vanish; and for $I_n=I_N\oplus I_l$, a finite point $x$ supported on the places of $O$ and any function on the finite points of $\U(I_l)$ whose coordinates are
multiples of conjugate theta kernels of $(W,I_l)$ with data that are the vacuum off the level, carried to the values of $\Xi$ by a conjugate linear map equivariant for the real points, the class sum of its pairing
with $\Xi((h_1,h)x)$ vanishes at every level that fixes the pairing.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Fix $u$, a polynomial $P$ and $g$, and write $B(\Psi,y)$ for the conjugate of the value at $g$ of the descent of the matrix coefficient $u$ of $y$ by $v_P\otimes\Psi\otimes\mathrm{vac}$, $\Psi$ a Schwartz--Bruhat function of
the components at the places of $O$; it is linear in $\Psi$ and conjugate linear in $y$. Put $y=\Xi$.

\emph{All polynomials.} The normalised descent of $\Xi$ is a nonzero multiple of the conjugate of the descent $F$ by the datum of the highest vector (\cref{prop:descent-pairs}(c)), so $F=0$. The descent by $v_P\otimes\Psi_{\rm bl}\otimes\mathrm{vac}$
is $F$ convolved with a test function on the real points of $\U(W)$, the real points acting on the Fock vectors, times a character of $\det g$ coming from the character on the side of $V$. Hence $B(\Psi_{\rm bl},\Xi)=0$ for all $P$,
and, translating, $B(\Psi_{\rm bl}(\cdot A),\Xi)=0$ for every finite point $A$ of $\U(W)$ that is $1$ off the places of $O$ and their conjugates, since $\omega(A,1)$ multiplies $\Psi_{\rm bl}\otimes\mathrm{vac}$ by a nonzero
number (a character value at $\det A$ times a power of its idele norm) and replaces $\Psi_{\rm bl}$ by $\Psi_{\rm bl}(\cdot A)$.

\emph{Two rules for $B$.} For $k\in K_0$ and the right translate $y'$ of $y$ by $k$, $B(\Psi(k^{-1}\cdot),y')=B(\Psi,y)$, by equivariance of the theta kernel under $(1,k)$, which moves $\Psi$ and fixes $v_P$ and the vacuum. For
$h\in K$ this gives $B(c\Psi(h^{-1}\cdot),y)=B(\Psi,y)$ with $c$ the conjugate of $c(h)$, since $y$ transforms by $c(h)$.

\emph{Small classes.} The set of $\Psi$ with $B(\Psi,\Xi)=0$ is a subspace. Let $\mathbf 1_{x,i}$ be the indicator of the class of $x$ modulo the idele $i!$ at the places of $O$. Two such classes are nested or disjoint, and
a Schwartz--Bruhat function is constant on the class of $x$ modulo $i!$ for $i$ large (a multiple $N\hat{\OO}^{n\times r}$ of the standard lattice lies in its neighbourhood of constancy, and $N\mid i!$ for $i\ge N$). Finitely many such
classes cover the support of $\Psi$, and removing a largest class repeatedly writes $\Psi$ as a combination of their indicators. Hence it suffices to show $B(\mathbf 1_{x,i},\Xi)=0$ for all $x$ and large $i$.

\emph{Points with an integral block ratio at every place of $O$.} Let $A$ be the point of $\U(W)$ with components $x_w'^{-1}$ at the places of $O$ and $\Psi_0=\Psi_{\rm bl}(\cdot A)$. At each place of $O$ the components of $xA$ are
$(1,x''x'^{-1})^{\mathsf T}$, integral and $\equiv(1,0)^{\mathsf T}$ at the chosen places, so $\Psi_0(x)=1$; for $i$ large $\Psi_0$ is $1$ on the class $C$ of $x$. The translates $c\,\mathbf 1_C(h^{-1}\cdot)$, $h\in K$, are finitely many,
because $c$ takes finitely many values and the class of $hx$ depends locally constantly on $h$ in the compact group $K_0$; let $\Psi_1$ be their mean. By the second rule $B(\Psi_1,\Xi)=B(\mathbf 1_C,\Xi)$, and $\Psi_1$ is fixed by
the twisted translations. The support of $\Psi_0$ contains $C$ and is stable under $K$, so it contains that of $\Psi_1$; and $\Psi_0$ obeys the same rule $\Psi_0(hz)=\bar c(h)\Psi_0(z)$, by the transformation law of the block datum
under the residue level (\cref{prop:descent-pairs}(a)). If $\Psi_0(z)\ne0$, then at the places of $O$ the matrix $z$ is $h\iota A^{-1}$ for some $h\in K$ (the components of $zA$ are $\equiv(1,0)^{\mathsf T}$ at the chosen places and have
an invertible upper block at $Q$, and the point with components $\bigl(\begin{smallmatrix}u'&0\\u''&1\end{smallmatrix}\bigr)$ lies in $K$). Both functions read only the components at the places of $O$ and follow the same rule on the
orbit of $\iota A^{-1}$, which contains the support of $\Psi_0$; hence $\Psi_1=\Psi_1(x)\Psi_0$ and $B(\mathbf 1_C,\Xi)=\Psi_1(x)B(\Psi_0,\Xi)=0$.

\emph{Points without an integral block ratio at some place $w$ of $O$.} By \cref{lem:annihilating-rows}(a) some row $l$ annihilates $x$ at $w$. For each $s=1+v\lambda$ in the hyperplane group take $h_s$ as in
\cref{lem:annihilating-rows}(d). It fixes the components of $x$, so it preserves the class $C$ of $x$ modulo any idele, and by the first rule $B(\mathbf 1_C,\Xi h_s)=B(\mathbf 1_C,\Xi)$. Moreover
$\sum_s\Xi h_s=\sum_s\chi_w(\det s)^{-1}\bar s\,\Xi=0$: at a chosen place this is the hyperplane sum of $l$, which kills $\Xi$ by \cref{lem:annihilating-rows}(c), and at $w\in Q$ it is $\sum_s\chi_w(\det s)^{-1}\cdot\Xi=0$ by
\cref{lem:annihilating-rows}(b), as $\chi_w\ne1$. Since $B$ is conjugate linear in $y$, $0=B(\mathbf 1_C,\sum_s\Xi h_s)=\#\{s\}\cdot B(\mathbf 1_C,\Xi)$.

\emph{All data.} It remains to pass from the data $v_P\otimes\Psi\otimes\mathrm{vac}$ to all data that are the vacuum off the level: the descent at $g$ is a bounded linear functional of the datum, and translates of the vacuum by
finite points supported on the places of $O$ are multiples of data $\Psi\otimes\mathrm{vac}$ (\cref{thm:B-periods}(a)).

(b) Induct on $N$. For $N=0$ there is nothing to prove. Let $W'=W\oplus H^{N}$, $N=l+1$, and assume the claim for $W\oplus H^l$; it suffices to treat the data $\phi=v_P\otimes\Psi\otimes\mathrm{vac}$ (\cref{thm:B-periods}(a)), with
the character $\chi=a\upsilon^N$. \emph{Boundedness.} Split one plane off $W'$ by an adapted splitting; the descents to $W\oplus H^l$ for $a\upsilon^l$ vanish by induction, so the descent of $Y$ to $W'$ by $\phi$ is bounded by
\cref{lem:zero-term}(c). \emph{The Hecke equation.} The character $\chi$ is unramified at $\bar w$ and $\phi$ is the vacuum there, $w$ being off the level. Apply \cref{lem:small-roots}(c) with $U=W'$, $m=r+2N$ and $n=m+k$. Here
$\abs X^{-1}=\sqrt q^{\,d}$ with $d=r+2(n-r-1)=2n-r-2$, so a condition $\sqrt q^{\,j}\abs X\le1$ holds for $j\le d$. The first exponent is $m+2k=2n-r-2N\le d$. The second is $2(m+1)+k=n+r+2N+2$, and $n+r+2N+2\le2n-r-2$ is
$2r+2N+4\le n$, which is the hypothesis $2r+2N+3<n$. Hence the descent is zero.

(c) \emph{The tower.} For the highest vector $\zeta_0$, the descents of the conjugate matrix coefficient of $\Xi$ to $W$ vanish by (a), and that coefficient is spherical at $w$ and killed by the Hecke polynomial at the
conjugate of $X_*$, which has absolute value $\abs{X_*}=(\sqrt q^{\,r}q^{n-r-1})^{-1}=q^{-(n-1-r/2)}$, the Frobenius value of the character on $W$ having absolute value $\sqrt q^{\,r}$. By (b) its descents to $W\oplus H^N$ vanish. For
another vector $\zeta$: the right translate by a real point $x$ of the coefficient at $\zeta_0$ is the coefficient at $x\zeta_0$, these vectors span, the descent of a translate is the translate of the descent of the translated
datum, and the data that are the vacuum off the level are stable under the real points.

\emph{Absorbing the kernel of $W$.} Let $\varphi$ be a datum on $\Hom(W,I_l)$ that is the vacuum off the level, $b$ a character and $y_1$ the right translate by $x$ of the coefficient of $\Xi$ at $\zeta$; its descents to $W\oplus H^N$
vanish, $x$ being $1$ off the places of $O$ (\cref{thm:B-periods}(a)). Choose a datum $\varphi''$ on $\Hom(W,I_N)$, again the vacuum off the level, whose kernel does not vanish at $(g,h_1)$: a translate of the vacuum by
a real matrix does not vanish at a suitable real point. On $I_n=I_N\oplus I_l$ the kernel of $\varphi''\otimes\varphi$ at $(g,\mathrm{diag}(h_1,h_2))$ is the product of the kernels of $\varphi''$ at $(g,h_1)$ and of $\varphi$ at $(g,h_2)$. Put
$y_2(h)=\overline{\theta(\omega(g,h)(\varphi''\otimes\varphi))}\,y_1(h)$. Its descents to $H^N$ are descents of $y_1$ to $W\oplus H^N$, because kernels multiply in the sum $W\oplus H^N$; so they vanish. The level of $\U(I_n)$ off the
places of $O$ fixes $y_2$: it fixes the kernel, the character of $W$ being unramified there, and it fixes $\Xi$ and commutes with $x$. By \cref{thm:B-periods}(c) the period of $y_2$ over $[\U(I_l)]$ vanishes at $h_1$, and that
period is the nonzero kernel of $\varphi''$ at $(g,h_1)$, conjugated, times $\int_{[\U(I_l)]}\overline{\theta(\omega(g,h_2)\varphi)}\,y_1(\mathrm{diag}(h_1,h_2))\,dh_2$. Hence this integral vanishes.

\emph{Class sums.} Let $\vartheta$ be the given function and $C$ the conjugate linear map. Write each coordinate $j$ of $\vartheta$, moved by the real points, as $c_j$ times a conjugate theta kernel $F_j$, and pair it through
$C$ with the coefficient $y_j$ of $\Xi$ at the corresponding vector; by the equivariance of $C$ the sum of the $c_jF_jy_j$ restricted to the finite points is $h\mapsto\langle C(\vartheta(h)),\Xi((h_1,h)x)\rangle$, which is therefore left
invariant under the rational points. At a level fixing it, its class sum is the integral over $[\U(I_l)]$ of the corresponding function on the adelic group, the real group being compact; so it is a linear combination of the
integrals of the previous step, which vanish.
\end{proof}

\begin{corollary}[Periods against point forms and product forms]\label{cor:false-lift-periods}
Let $O$, $\Xi$ and $w$ be as in \cref{thm:false-lift-periods}, $I_n=I_N\oplus I_l$ with $2r+2N+3<n$, and let $C$ be conjugate linear from vectors of a weight $\kappa$ to vectors of the weight of $O$, equivariant for the
real points of the second block.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $x$ be supported at the chosen places and $A$ a point lift with columns $Y$ at the chosen places and rows $e'$ in the block $I_N$. If a level of $\U(I_l)$ fixes a datum $\Psi$ modulo an ideal with places in
$M\cup Q$ and, after conjugation by $x$, the matrices $Y_i$, then the class sum over that level of $h\mapsto\langle\Xi,\delta_{(h_1,h)xA}(C(\theta_\Psi(g,h)))\rangle$ is zero, $\theta_\Psi(g,h)$ being the vector of the conjugate theta kernels of
$(W,I_l)$ with datum $\Psi$, one for each basis polynomial of weight $\kappa$.
\item If $W$ is a line and $\chi_w\ne1$ at the chosen places, the hypothesis on the hyperplane sums may be replaced by: $\Xi$ lies in the image of the mean over $\prod_{v\in M}\GL_1(\F_v)$. The rank condition is then
$2N+5<n$.
\item Let the indices of $W$ and of a further set be embedded in the block $N$, let $\gamma$ be supported at the chosen places with $\varpi\OO^n\subseteq\gamma\OO^n\subseteq\OO^n$ there, and let the product form at $(x,h)\gamma$ have as
value the Cartan product of a vector $y$ of the weight $k^+$ and the conjugate of $\theta_\Psi(g,h)$, for a datum $\Psi$ modulo the square $\varpi$ of the product of the chosen places. Its class sum over $h$ at the principal
level $\varpi$ of $\U(I_l)$, paired with $\Xi$, is zero.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) By \cref{lem:point-lifts}(b) the pairing is the conjugate of
\[
  \langle C(\theta_\Psi(g,h)),\Xi((h_1,h)xA)\rangle.
\]
A real point of the second block acts on the polynomial of the datum as on the Weyl module, so the coordinates of
$\theta_\Psi(g,\cdot)$, moved by the real points, are multiples of conjugate theta kernels. It remains to see that the level fixes the pairing. It fixes the kernel, as it fixes $\Psi$. Let $k$ lie in the level and put
$c=(xA)^{-1}(1,k)(xA)$. At the chosen places the columns of $c$ at the embedded indices are those of $1$, because $x^{-1}(1,k)x$ fixes $Y$ and $A$ has the columns $Y$ there. At the places of $Q$ the point $x$ is trivial, so
$x^{-1}(1,k)x$ reduces to the block matrix $(1,k)$, which fixes the rows $e'$ in the first block, and the rows $e'$ of $A$ are the embedded rows of $1$; so the embedded rows of $c$ are those of $1$. By the computation of
\cref{lem:annihilating-rows}(d), with the first block $1$, the point $c$ fixes $\Xi$, and \cref{thm:false-lift-periods}(c) applies.

(b) In rank one the idempotent of the label $X-1$ is the mean over $\GL_1(\F_v)$, the root $1$ naming the trivial character. The hyperplane group of a row $l\ne0$ of length one is all of $\F_v^\times$, which fixes its mean,
so the hyperplane sum times the mean is $\sum_s\chi_v(s)^{-1}$ times the mean, which is $0$ by \cref{lem:annihilating-rows}(b). Hence the forms in the image of the mean are killed by every tensor product of hyperplane
sums in which one row is not $0$, and \cref{thm:false-lift-periods}(c) applies with $r=1$.

(c) Apply (a) to the conjugate linear map $\zeta\mapsto y\cdot\bar\zeta$ and the point $\gamma$. The map is equivariant for the real group of the second block: in the first block the columns of the conjugate of a real point
are those of $1$, in the second those of its inverse transpose are given by the point itself, and the representation acts through the conjugate matrix, which passes into the Cartan product and acts on the two
factors by the Schur maps of those columns. The level is fixed: the block $(1,k)$ with $k\equiv1$ modulo $\varpi$ is integral and $\equiv1$ modulo $\varpi$, its conjugate by $\gamma$ is integral and $\equiv1$ modulo the
chosen places and fixes the first block at $Q$, so it fixes every form of level $K$, as in (a) with $A=1$.
\end{proof}

\subsection{Lifts of characters and Hecke \texorpdfstring{$L$}{L}-values}\label{ss:character-lifts}
For \emph{$L$-value data} $X$ (chosen places, twist places, row lengths, and a character $\mu$ of $[\U(1)]$ of weight $-(\text{row length}+k)$ with tame part trivial off these places), the lift $\varphi_X$ is the class sum over
$\U(1)$ of the theta kernel to the definite $\U(2k)$ with the block datum; it is the theta lift of the constant $1$ times the index of the chosen level. For a pair $p=(\nu,z)$, $z\ge2$, and a tame $\vartheta$, the lift
$\varphi_{p,\vartheta}$ of $\nu\vartheta$ is $\varphi_X$ for these data, scaled by the vacuum and jet scales; its \emph{algebraic part} is $L^{\rm alg}_p(\vartheta)=\norm{\varphi_{p,\vartheta}}^2/\Nm Q^{2z-1}$, the \emph{denominator} $n_\nu=M^{4fz}(Md)^{j}$ with $j$
the sum of the row lengths, and the \emph{integral algebraic part} $n_LL^{\rm alg}$, $n_L=n_{\rm Aut}n_\nu^2$. A pair is \emph{flat} if $\nu$ has weight $-z$ at every place, and a \emph{main pair for $j$} if $m<z\le r$, the tame
part of $\nu$ is $\omega^j$, and $w_j+r-t\le c\le w_j$ for its weight $-c$.
\lean{New.LevelPlaces.LevelForm.inner_eq_petersson, New.nonempty_unit_embedding, New.arbitraryIndexEmbedding, New.LValueData, New.LValueData.descentPair, New.LValueData.descentPair_colsPlus_apply, New.LValueData.kernelValue, New.LValueData.isLiftWeight, New.LValueData.charW_hasWeight, New.LValueData.charV_hasWeight, New.LValueData.liftKernel, New.LValueData.conjWeylRep_eq_one, New.LValueData.kernelForm, New.LValueData.chosenLevel, New.LValueData.trivialLift, New.LValueData.kernelForm_invariant, New.LValueData.trivialLift_eq_stdClassSum_translate, New.LValueData.toPoly_eq_rename_fockPoly, New.LValueData.fockPoly_eq_schurCoeffPoly, New.LValueData.theta_pairThetaKernel_omega_fockDatum, New.LValueData.kernelForm_of_rowLength_eq_zero, New.LValueData.kernelForm_eq_vectorKernelForm, New.LValueData.normalizedDescent_eq_inner_kernelForm, New.LValueData.inner_trivialLift, New.LValueData.hookNumber_eq_prod_factorial, New.LValueData.schurJet_jetSeries_eq_kernelForm, New.LValueData.isHCParam_zero, New.LValueData.fitsParams_descentPair, New.DescentPair.heckePolyOnForms_liftHeckeRoot_eq_zero, New.schurJet_rename_perm, New.onHom_mul_scalarFin_inv, New.stdLineHom, New.LValueData.map_pairWeilFinite_blockDatum, New.LValueData.map_trivialLift}
\lean{New.Data.CriticalPair.HasLiftRank, New.Data.CriticalPair.HasEmptyRow, New.Data.CriticalPair.rowLengthSum, New.Data.CriticalPair.denomBound, New.Data.CriticalPair.lValueData, New.Data.CriticalPair.trivialLift, New.Data.CriticalPair.algPart, New.Data.CriticalPair.integralAlgebraicPart, New.LValueData.isForm_const_one, New.LValueData.constForm, New.LValueData.trivialLift_eq_smul_thetaLift, New.LValueData.lift_fockDatum_const_one, New.LValueData.hasLiftHeckePolynomial_trivialLift, New.LValueData.index_rangeParabolic_incl, New.LValueData.index_stabilizer_inclMatrix_col, New.fockPairing_rename_rename, New.LValueData.fockPairing_fockPoly_highestVector, New.natCard_GL_unit_resField, New.LValueData.stdLevelIndex_chosenLevel, New.LValueData.relIndex_descentResidueLevel, New.LValueData.blockMeanSquare, New.LValueData.blockMass_eq_blockMeanSquare_div, New.LValueData.isSharp_blockDatum, New.LValueData.blockMeanSquare_mul_relIndex_mul_prod_eq_pow, New.LValueData.integral_fockInner_realPairWeil, New.LValueData.inner_thetaLift_constForm_self, New.eulerProd_placeSign_ne_zero, New.LValueData.eulerProd_indicator_placeSign, New.LValueData.inner_trivialLift_self_eq_L}
\lean{New.Rows.detKernel, New.Rows.detPeriod, New.Rows.prod_range_corank_one_sub_q_pow, New.Rows.liftFn_charOfTamePart_det_eq_residueDatum, New.Rows.residueDatum_singleton_mul, New.Rows.detKernel_stdEmbFin_mul, New.Rows.detPeriod_eq_stdClassSum_sum, New.Rows.stdLevel_le_rightStabilizer_detKernel, New.Rows.sum_heckePolyCoeff_smul_modDatum_eq_modDatum, New.Rows.detPeriod_insert}

We fix the notation. Let $X$ be $L$-value data of rank $N=\#n\ge2$, with row lengths $\ell_\tau$ and character $\mu$, of weight $-(\ell_\tau+\lfloor N/2\rfloor)$ at $\tau$. Its descent pair has as source the definite line $W$ and as
target $V=I_N$, the level places of $X$, the weight with one row of length $\ell_\tau$ at $\tau$ and no power of the determinant, and on the side of $V$ the character $\chi_V=\mu\upsilon^{\lfloor N/2\rfloor}$, of weight
$-\ell_\tau$ and tame part that of $\mu$; on the side of $W$ the character is trivial. For a finite point $g$ of $\U(1)$, $\theta_X(g,\cdot)$ is the vector kernel of this pair at $g$ (\cref{lem:vector-kernel}), a form on $V$, and
$J_X\subseteq K_0^1$ is the principal level of $\U(1)$ at the chosen places, the integral points that are $\equiv1$ there; then $\varphi_X=\sum_g\theta_X(g,\cdot)/\#\mathrm{Aut}(g)$ over $\U(1)(E)\backslash\U(1)(\Ad_{\rm f})/J_X$. Write $L(s,\mu)$ for the
$L$-function of $x\mapsto\mu(x/\bar x)$ without the factors at the places of $X$ and their conjugates, $\Nm Q$ for the product of the norms of the twist places, $\mathrm{hook}$ for the squared Fock norm of the highest vector of
the weight and $\dim$ for its dimension. For a pair $p$ and a tame $\vartheta$ of modulus $Q$, $X_{p,\vartheta}$ denotes the data with the chosen places, the twist places $Q$, the row lengths $c(\tau)-z$ and the character
$\nu\vartheta$, in rank $2z$; the scale of $\varphi_{p,\vartheta}$ is $\mathsf a^{2z}(\bar\pi_M\mathsf t)^{J}$, with the vacuum scale $\mathsf a$ and the jet scale $\mathsf t$ of the field $E$ in its tower and $J=\sum_\tau(c(\tau)-z)$.
The \emph{determinant kernel} of $(I_n,I_n)$ for a character $\alpha$ of weight $-c$, a function $\Psi$ on matrices modulo $\mathfrak m$ and the polynomial $\prod_\tau\det^{c_\tau}$ is the theta kernel at $(1,h)$ of this datum, both characters
being $\alpha$; its \emph{period} is its class sum at the level $K_0$ for $\Psi=\chi\circ\det$, $\chi$ the character modulo $\mathfrak m$ made of the tame part $\psi$ of $\alpha$.

\begin{lemma}[The kernel of a character lift]\label{lem:character-kernel}
Let $X$ be $L$-value data.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $g\mapsto\theta_X(g,\cdot)$ is left invariant under $\U(1)(E)$ and right invariant under $J_X$, and $\varphi_X$ is also the class sum of $g\mapsto\theta_X(gz,\cdot)$, for every finite point $z$ of $\U(1)$.
\item The normalised descent of a form $y$ on $V$ at $(x,g)$ is $\langle\theta_X(g,\cdot),y\rangle$, for every real component $x$; and $\langle\varphi_X,y\rangle$ is the class sum over $\U(1)$, at the level $J_X$, of $g\mapsto(\theta y)(gz)$.
\item $\varphi_X=[K_0^1:J_X]\,\Theta_W1$, where $1$ is the constant function, a form of parameter $0$ on the line.
\item The hook number of the weight is $\prod_\tau\ell_\tau!$, and the Fock pairing of the Fock polynomial of the highest vector with itself is the hook number. For a scale $c$, the row sums of the Schur jet matrix of the
Taylor series at scale $c$ of $\omega(g,h)(\Psi_{\rm bl}\otimes\mathrm{vac})$ are $c^{\sum_\tau\ell_\tau}$ times the coordinates of $\theta_X(g,h)$.
\item If all $\ell_\tau$ vanish, every coordinate of $\theta_X(g,h)$ is the scalar theta kernel at $((1,g),(1,h))$ of the datum given by the polynomial $1$ and the block datum read modulo the square of the product of the chosen places
times the product of the twist places, for the characters $1$ and $\chi_V$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:vector-kernel}(b) the rational points act on the kernel through the weight, which is trivial on the line. For each $k\in J_X$ the reduction at the chosen places is $1$, so in the law of \cref{prop:lift-descent}(a)
with $s=1$ the pair $(k,1)$ fixes the datum; hence $\theta_X(gk,\cdot)=\theta_X(g,\cdot)$. The group $\U(1)(\Ad_{\rm f})$ is commutative, so conjugation by $z$ fixes $J_X$ and translation by $z$ permutes the double cosets,
with the same stabilisers; the class sum of the translated kernel is therefore the class sum of the kernel.

(b) The first statement is \cref{lem:vector-kernel}(c) for this pair, whose real points of $\U(1)$ act as the identity in the weight $0$. The inner product is additive in its first argument, so it commutes with class sums, and (a)
gives the translated form.

(c) Pair both sides with a form $y$. By adjointness (\cref{prop:lift-descent}(b)), $\langle\Theta_W1,y\rangle$ is the integral over $[\U(1)]$ of the descent $\theta y$, which by (a) and (b) is a function of the class of $g$ at the level
$J_X$; for the normalisation of measures of \cref{prop:lift-descent}(b), the integral over $[\U(1)]$ of such a function is its class sum at $J_X$ divided by $[K_0^1:J_X]$. With (b) at $z=1$ this is $\langle\varphi_X,y\rangle/[K_0^1:J_X]$.
The constant $1$ is a form of parameter $0$: it is automorphic and bounded, and it is the function attached to the constant algebraic form whose value is a unit vector.

(d) The weight has one row of length $\ell_\tau$ at $\tau$, whose hook lengths are $1,\dots,\ell_\tau$. The Fock polynomial of a coordinate vector is obtained from the polynomial of the highest weight theory by renaming the variable at
$(\tau,a)$ and the one column to the variable with row $(\tau,a)$; renaming along an injective map does not change the Fock pairing $P(\partial)Q(0)$, and the pairing of the highest weight polynomials is the hook number times the
Gram form, which is $1$ on the highest vector. The row sums are the definition of the kernel, the jets being linear in the datum and homogeneous of degree $\sum_\tau\ell_\tau$ in the scale.

(e) The coordinate $i$ is the jet along the sum of the row $i$ of the Schur matrix; in degree $0$ all basis polynomials are $1$ and each row sums to $1$, so the jet is the theta value of the datum with polynomial $1$
(\cref{prop:descent-pairs}(a) for the block datum).
\end{proof}

\begin{lemma}[Indices and masses]\label{lem:character-indices}
Let $X$ be $L$-value data of rank $N$ and $q=q_w$ the norm of a place $w$ of $X$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $[K_0^1:J_X]=\prod_{w\in M}(q_w-1)$.
\item The index of the level of the forms on $V$ in $K_0$ is the product of $q^N-1$ over the chosen places and of $1+q+\dots+q^{N-1}$ over the twist places.
\item The mean of $\abs{\Psi_{\rm bl}}^2$ over the columns modulo the places of $X$ is
\[
  \mathrm{bms}=\prod_{w\in M}q_w^{-N}\prod_{w\in Q}\frac{q_w-1}{q_w};
\]
the block datum is sharp for the level $J_X$ off the places of $X$ and their
conjugates, with mass $\mathrm{bms}/[K_0^1:J_X]$.
\item $\mathrm{bms}$ times the index in (b) times $\prod_w(1-q_w^{-N})^{-1}$ over the places of $X$ is $\Nm Q^{N-1}$.
\item For $N=2k$, $k>1$, the Euler product $\prod_w(1-\epsilon_wq_w^{-k})^{-1}$ of the place signs ($\epsilon_w=1$ at a place fixed by conjugation, $\pm1$ at the two places of a split pair) is nonzero; omitting the places of $X$ and
their conjugates multiplies it by $\prod_w(1-q_w^{-N})$ over the places of $X$.
\item The real points of $\U(1)$ fix the Fock vector $v$ of the highest vector in the real Weil representation, and $\int\langle v,\Omega(x,1)v\rangle\,dx\cdot\langle1,1\rangle=\mathrm{hook}\cdot\vol[\U(1)]$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At a split place the integral points of $\U(1)$ are the local units, which map onto $\F_w^\times=\GL_1(\F_w)$, and $J_X$ is the kernel of the reduction at the chosen places.

(b) By the Chinese remainder theorem the index is a product over the places of $X$. At a chosen place the level is the stabiliser in $\GL_N(\F_w)$ of the embedded basis vector, whose index is the number $q^N-1$ of nonzero
vectors. At a twist place it is the stabiliser of the span of the other basis vectors; the inverse transpose takes it to the stabiliser of a line, of index $(q^N-1)/(q-1)=1+q+\dots+q^{N-1}$.

(c) At a chosen place $\Psi_{\rm bl}$ is the indicator of the columns that reduce to the embedded basis vector, a proportion $q^{-N}$; at a twist place $\abs{\psi_w(x_\iota)}^2$ is $1$ if the embedded entry is a unit and $0$ otherwise,
a proportion $(q-1)/q$. Sharpness and the mass are \cref{prop:block-sharp}(b) for the line: the mass is $\sum\abs{\Psi_{\rm bl}}^2$ divided by the number of columns and by $\#\prod_{w\in M}\GL_1(\F_w)=[K_0^1:J_X]$.

(d) At a chosen place the factor is $q^{-N}(q^N-1)(1-q^{-N})^{-1}=1$; at a twist place it is $\frac{q-1}q\cdot\frac{q^N-1}{q-1}\cdot\frac{q^N}{q^N-1}=q^{N-1}$.

(e) For $k>1$ the product converges absolutely and its factors are nonzero. The places of $X$ split, so each contributes, with its conjugate, the factor $(1-q^{-k})^{-1}(1+q^{-k})^{-1}=(1-q^{-2k})^{-1}$, which is removed.

(f) In the real Weil representation $(x,y)$ acts by the Fock operator times $\prod_\tau\det(y_\tau)^{\gamma_\tau}\det(x_\tau)^{\ell_\tau}$, with $\gamma$ the power of the determinant of the weight on $V$, here $0$. The Fock operator of $x$ multiplies the
polynomial of the highest vector, homogeneous of degree $\ell_\tau$ in the variables at $\tau$, by $\det(x_\tau)^{-\ell_\tau}$, so $\Omega(x,1)v=v$, and $\langle v,v\rangle$ is the hook number by \cref{lem:character-kernel}(d). The real points form one
circle for each infinite place, and the integral times $\langle1,1\rangle$ is the volume of $[\U(1)]$ for the product measure.
\end{proof}

\begin{lemma}[The central action]\label{lem:central-action}
For a finite point $z$ of $\U(1)$ let $T_z$ be translation of forms on $V$ by the scalar matrix $\det z$ times $\chi_V(\det z)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Translation by a scalar preserves the inner product, and the adjoint of $T_z$ is $T_{z^{-1}}$.
\item $T_{z^{-1}}\theta_X(g,\cdot)=\theta_X(gz,\cdot)$, and $T_z\varphi_X=\varphi_X$.
\item $T_z$ commutes with every translation, hence with the operators $H_w(X)$ at split places off the level and with the action of $\prod_{v\in M}\GL_1(\F_v)$, whose images of group algebra elements it preserves. If $z$
is integral at the places above $\ell$, $T_{z^{-1}}$ preserves the forms integral at every embedding $\C\to\C_\ell$.
\item Let the stabilisers of the classes of $\U(1)$ at $J_X$ be trivial and $s_c$ represent the class $c$. If $y\perp\varphi_X$, the descent kills $\sum_cT_{s_c}y$.
\item Under the hypothesis of (d), if $\Xi$ is orthogonal to the false lifts formed with the kernel of the descent, then $\sum_cT_{s_c}^{-1}\Xi$ is orthogonal to those formed with $(\C\varphi_X)^\perp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The inner product is the restriction of a translation invariant pairing (\cref{lem:hecke-adjoint}(a)), and $\abs{\chi_V}=1$; so the adjoint of $T_z$ is $\overline{\chi_V(\det z)}$ times translation by the inverse scalar, which is $T_{z^{-1}}$.

(b) The pair of scalars $(\nu,\nu)$, $\nu=\det z^{-1}$, acts as the identity on $\Hom(W,V)$ and in the Weil representation on the block datum by a number, the product of the character values. Hence translating the kernel by $\nu$ on $V$
amounts to translating it by $z$ on $\U(1)$, up to the scalar $\chi_V(\nu)$, which is the first claim. Then $T_z\varphi_X$ is the class sum of $g\mapsto\theta_X(gz^{-1},\cdot)$, which is $\varphi_X$ by \cref{lem:character-kernel}(a).

(c) A scalar matrix is central in $\U(V)(\Ad_{\rm f})$, and the Hecke operators and the group action are combinations of translations, times roots of unity for the latter. If $z$ is integral above $\ell$, the scalar
$k=(\det z)^{-1}$ and its inverse are integral above $\ell$, so the gauge at $g$ of $T_{z^{-1}}\Xi(g)$ is that of $\Xi(gk)$ at $gk$, at most $1$; the character value is a unit at every embedding.

(d) By \cref{lem:character-kernel}(b) and by (a) and (b), the descent of $\sum_cT_{s_c}y$ at $g$ is
\[
  \sum_c\langle T_{s_c^{-1}}\theta_X(g,\cdot),y\rangle=\sum_c\langle\theta_X(gs_c,\cdot),y\rangle=\langle\varphi_X,y\rangle=0,
\]
since, the stabilisers being trivial, the class sum of the translated kernel is $\varphi_X$.

(e) Let $y$ be a false lift formed with $(\C\varphi_X)^\perp$: $y\perp\varphi_X$, $y$ in the image of $e$ and killed by $H_w(X_*)$. By (a), $\langle\sum_cT_{s_c}^{-1}\Xi,y\rangle=\langle\Xi,\sum_cT_{s_c}y\rangle$. By (c) the form $\sum_cT_{s_c}y$ lies in the image of $e$ and is killed
by $H_w(X_*)$, and by (d) it lies in the kernel of the descent; so it is a false lift formed with that kernel, and $\Xi$ is orthogonal to it.
\end{proof}

\begin{lemma}[Galois conjugates of the lift]\label{lem:galois-lift}
Let $\sigma\in\mathrm{Aut}(\C/K)$ and $\Omega$ the period of \cref{thm:jet-conjugation}.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sigma'=\mathrm{conj}\circ\sigma\circ\mathrm{conj}$ lies in $\mathrm{Aut}(\C/K)$ and permutes the infinite places of $E$ as $\sigma$ does; write $e$ for this permutation.
\item Let the data have no twist places and even rank $N=2m'$. There are constants $t$, $l$ with $\abs t=\Omega^{-1/2}$, $l\ne0$, and a norm-one adele $u$ such that for all data $X$ on these places the following holds. Let $Y$ be
the data on the same places with row lengths $\ell_{e^{-1}\tau}$ and a character equal to $\sigma\circ\mu$ on the finite points, and $D=\sum_\tau\ell_\tau$. Then $\sigma$ of the coordinate $i$ of $\mathsf t^D\varphi_X(h)$ is
$t^D\,l\,\chi_{V,Y}(\det u)\,(\sigma\Delta/\Delta)(h)$ times the coordinate $i\circ e^{-1}$ of $\varphi_Y(h)$, where $\Delta$ is the multiplier of the Weil representation at the finite component of $x\mapsto hx$.
\item For a pair $p$ and a tame $\vartheta$, $\varphi_{p,\vartheta}=\mathsf a^{2z}\bar\pi_M^{J}\,A$ with $A=\mathsf t^J\varphi_{X_{p,\vartheta}}$, so $\norm{\varphi_{p,\vartheta}}^2=\abs{\mathsf a^{2z}}^2M^J\langle A,A\rangle$.
\item There is $a>0$ such that for every pair $p$ of rank $2z\ge4$, with $A$ formed at $\vartheta=1$, there are data $Y$ on the same places with the row lengths $c(\tau)-z$ permuted by $e$ and $\abs{\sigma\langle A,A\rangle}=\Omega^{-J}a\norm{\varphi_Y}^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Complex conjugation preserves $K$ and $\sigma$ fixes $K$ pointwise, so $\sigma'(y)=\overline{\sigma(\bar y)}=y$ for $y\in K$. For a CM field complex conjugation commutes with every embedding, $\mathrm{conj}\circ\tau=\tau\circ c_E$ with $c_E$ the
conjugation of $E$; hence $\sigma'\circ\tau=\mathrm{conj}\circ\sigma\circ\tau\circ c_E$, which is conjugate to $\sigma\circ\tau\circ c_E=\mathrm{conj}\circ(\sigma\circ\tau)$, and so defines the same place as $\sigma\circ\tau$.

(b) Both $\varphi_X$ and $\varphi_Y$ are class sums over $\U(1)$, the second after translation by $u^{-1}$ (\cref{lem:character-kernel}(a)); compare them term by term. The kernels are jets of the data $\omega(g,h)(\Psi_{\rm bl}\otimes\mathrm{vac})$
(\cref{lem:character-kernel}(d)), and the semilinear map $L$ of \cref{thm:jet-conjugation} carries jets at scale $\mathsf t$ to conjugates of jets at scale $t$, with the places permuted, which permutes the Schur jet matrix by $e$.
It remains to compute $L$ on the datum. The action of a pair is a character times the Weil action of its image in $\U(\Hom(W,V))$. By \cref{thm:jet-conjugation}(b), $L(\Psi\otimes\mathrm{vac})=c\,\omega(u)((\sigma\circ\Psi)\otimes\mathrm{vac})$; with no twist
places the residue function of the block datum has values $0$ and $1$, which $\sigma$ fixes, so the block data of $X$ and $Y$ correspond. Moving $L$ past the Weil operators of $g$ and $h$ introduces the multiplier ratio
$\sigma\Delta/\Delta$; at the image of $g$ it is the ratio at $g^{-1}$ to the power $2m'$, whose square is $\sigma\upsilon/\upsilon$ at $\det g$, and the characters $\chi_V=\mu\upsilon^{m'}$ of $X$ and $Y$ then match, as $\sigma\circ\mu$ is the
character of $Y$ on the finite points; the characters on the side of $W$ are trivial. This gives the factor $l\,\chi_{V,Y}(\det u)(\sigma\Delta/\Delta)(h)$ and the kernel of $Y$ at $(gu^{-1},h)$.

(c) is the definition of the scaled lift, with $\abs{\bar\pi_M}^2=M$.

(d) Write $\sigma\langle A,A\rangle$ through the coordinates: since $\sigma(\bar\zeta)=\overline{\sigma'(\zeta)}$, it is the class sum of the Gram pairings of $\sigma'A(h)$ and $\sigma A(h)$. Apply (b) to $\sigma$ and to $\sigma'$; both carry $A$ to a constant times the
multiplier ratio times the lift of conjugate data with the row lengths permuted by $e$, by (a) the same permutation. The conjugate data are the same: the values of the character on the finite points are algebraic
numbers in a CM field (on the rational points they are products of powers of the embeddings $\Phi_v$, on an open subgroup values of the tame part, and the index is finite), on which complex conjugation
commutes with $\sigma$, so $\sigma'\circ\nu=\sigma\circ\nu$ there. The multiplier ratios of $\sigma$ and $\sigma'$ have modulus one and cancel in the pairing, the constants
contribute $\abs{t}^{2J}=\Omega^{-J}$ and a positive number independent of $p$, and what remains is the squared norm of the lift of the conjugate data.
\end{proof}

\begin{proposition}[Squared norms are $L$-values]\label{prop:norm-L-value}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For rank $2k$, $k>1$, $\norm{\varphi_X}^2$ is the product of $C\ne0$ (the volumes of $[\U(2k)]$ and $[\U(1)]$ over $\zeta_F(2k)$), $\prod_{w\in M}(q_w-1)$, the hook number and the dimension of the weight,
$L(k,\mu^{-1})$ and $\Nm Q^{2k-1}$.
\item $\varphi_X$ is spherical at split places off its places, with the Hecke polynomials of a lift of the trivial system; the twisted central translations fix it; its Galois conjugates are, up to simple factors,
the lifts of the conjugate characters.
\item For a pair $p$ and every tame $\vartheta$, $L^{\rm alg}_p(\vartheta)>0$ is $A_p\,L(z,\nu\vartheta)$ without the factors at the level, with $A_p$ independent of $\vartheta$; hence $\abs{L(z,(\nu\vartheta)^{-1})}/\abs{L(z,\nu^{-1})}=L^{\rm alg}_p(\vartheta)/L^{\rm alg}_p(1)$, and
$L_*$ of $(\nu\vartheta^s)^{-1}$ up to $z$ is $\Nm Q^{z^2}$ times that of $\nu^{-1}$ times the squared ratios at $1,\dots,z$.
\item (Rank two, $z=1$.) The period of the determinant theta kernel of $(I_n,I_n)$ is a class sum of kernel values, and adding a prime $v$ to the modulus multiplies it by $\prod_{l<n}(1-q^lX)$, $X$ the inverse Frobenius value.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) \emph{Rallis' formula for the constant.} Let $n=N=2k$. By \cref{lem:character-indices}(c) the block datum is sharp for $J_X$ with mass $\mathrm{bms}/[K_0^1:J_X]$, and the real vector $v$ is an edge (\cref{prop:descent-pairs}(b)). Translations fix the
constant $1$, so its Rallis series is the constant $\Sigma$, the sum of the vacuum coefficients of $\chi_V=\mu\upsilon^k$ over the finite points modulo those integral off the places of $X$ and their conjugates; and $\Omega(x,1)v=v$. Hence
\cref{thm:B-rallis}(b) and \cref{lem:character-indices}(f) give
\[
  \langle\Theta_W1,\Theta_W1\rangle_{\rm Pet}=\vol[\U(n)]\,\frac{\mathrm{bms}}{[K_0^1:J_X]}\,\mathrm{hook}\,\vol[\U(1)]\,\Sigma.
\]
\emph{Class sums.} The class sum product on $V$ is the index of the level in $K_0$ times $\dim$ times the Petersson product (\cref{prop:lift-descent}(b)), and $\varphi_X=[K_0^1:J_X]\Theta_W1$ (\cref{lem:character-kernel}(c)). Therefore
\[
  \norm{\varphi_X}^2=[K_0^1:J_X]\cdot\vol[\U(n)]\vol[\U(1)]\cdot\dim\cdot\mathrm{hook}\cdot[K_0:K]\cdot\mathrm{bms}\cdot\Sigma.
\]
\emph{The vacuum sum.} By \cref{thm:B-rallis}(e), $\Sigma=L(k,\mu^{-1})$ divided by the Euler product of the place signs at $k$ without the places of $X$ and their conjugates, which is $\zeta_F(2k)\prod_w(1-q_w^{-N})$ by
\cref{lem:character-indices}(e); here $\zeta_F(2k)$ denotes the full Euler product of the place signs, which is the value of the zeta function of $F$ at $2k$ when $E/F$ is unramified at the finite places, and is nonzero.
By \cref{lem:character-indices}(d), $[K_0:K]\,\mathrm{bms}\prod_w(1-q_w^{-N})^{-1}=\Nm Q^{N-1}$, and by (a) of that lemma $[K_0^1:J_X]=\prod_{w\in M}(q_w-1)$. Collecting, $\norm{\varphi_X}^2$ is the product of $C=\vol[\U(n)]\vol[\U(1)]/\zeta_F(2k)$, of
$\prod_{w\in M}(q_w-1)$, $\mathrm{hook}$, $\dim$, $L(k,\mu^{-1})$ and $\Nm Q^{N-1}$; $C\ne0$ as the volumes are positive.

(b) \emph{Hecke polynomials.} By \cref{lem:character-kernel}(c) it suffices to treat $\Theta_W1$. The constant is spherical at every split $w$ off the places of $X$, with Hecke polynomial $1-X$ in rank one, the double coset of
$\mathrm{diag}(\varpi_w)$ being a single coset. By \cref{prop:lift-descent}(c) with $t=N-1$ the lift has the polynomial $\prod_{l<N-1}(1-q^l\alpha X)\cdot(1-q^{N-1}\alpha\beta^{-1}X)$, $\alpha$, $\beta$ the Frobenius values of the characters of the pair, which is the
Hecke polynomial of a lift of the trivial system. \emph{Central translations} fix $\varphi_X$ by \cref{lem:central-action}(b), and the group $\prod_{w\in M}\GL_1(\F_w)$ fixes it, since it fixes the constant $1$ and commutes with the
lift (\cref{prop:lift-descent}(a)). \emph{Galois conjugates} are \cref{lem:galois-lift}(b).

(c) \emph{The value.} Apply (a) to the data $X_{p,\vartheta}$ of rank $2z$: the volumes, the chosen places, the weight and its hook number and dimension do not depend on $\vartheta$, so $\norm{\varphi_{X_{p,\vartheta}}}^2=C'\,L(z,(\nu\vartheta)^{-1})\Nm Q^{2z-1}$
with $C'\ne0$ independent of $\vartheta$ and of $Q$; here $L$ omits the chosen places, the places of $Q$ and their conjugates. The scale $\mathsf a^{2z}(\bar\pi_M\mathsf t)^J$ is nonzero and independent of $\vartheta$, so
$L^{\rm alg}_p(\vartheta)=A_pL(z,(\nu\vartheta)^{-1})$ with $A_p=C'\abs{\mathsf a^{2z}(\bar\pi_M\mathsf t)^J}^2\ne0$. Since the set of omitted places is stable under conjugation, the $L$-functions of $\nu\vartheta$ and of its inverse agree: the
Euler factor of $(\nu\vartheta)^{-1}$ at $w$ is that of $\nu\vartheta$ at $\bar w$. \emph{Positivity.} $\vartheta$ has weight $0$, so $\nu\vartheta$ has the weight $-c$ of $\nu$, which is nonzero as $1\le z\le c(v)$; the character
$x\mapsto\nu\vartheta(x/\bar x)$ is therefore not trivial, and its partial $L$-function does not vanish at real $s\ge1$ (as in \cref{thm:B-tower}(a)). Hence $\norm{\varphi_{X_{p,\vartheta}}}^2\ne0$, $\varphi_{p,\vartheta}\ne0$ and $L^{\rm alg}_p(\vartheta)>0$. \emph{The ratio.}
Dividing the values at $\vartheta$ and at $1$, where $Q=\emptyset$, the constant $A_p$ cancels; the quotient is a positive real number, so it equals its absolute value, which is
$\abs{L(z,(\nu\vartheta)^{-1})}/\abs{L(z,\nu^{-1})}$. The same holds for $n_LL^{\rm alg}_p$, $n_L$ being a nonzero integer independent of $\vartheta$; and the ratio $\varrho_p(\vartheta,s)$ is nonzero and real for both signs, its two
$L$-values being nonzero. \emph{The products.} For $1\le z'\le z$ the pair $(\nu,z')$ is again a pair, its ratio at $\vartheta^s$ is $\abs{L(z',(\nu\vartheta^s)^{-1})}/\abs{L(z',\nu^{-1})}$, and no place of $Q$ is chosen. Hence
\[
  \prod_{w\in M\cup Q}q_w^{z^2}\prod_{z'\le z}\abs{L(z',(\nu\vartheta^s)^{-1})}^2=\Nm Q^{z^2}\cdot\prod_{w\in M}q_w^{z^2}\prod_{z'\le z}\abs{L(z',\nu^{-1})}^2\cdot\prod_{z'\le z}\varrho_{(\nu,z')}(\vartheta,s)^2,
\]
the $L$-values of $\nu^{-1}$ being nonzero.

(d) \emph{Invariance.} Substituting $\gamma^{-1}$ multiplies the polynomial $\prod_\tau\det^{c_\tau}$ by $\prod_\tau(\det\gamma)^{-c_\tau}$, and translating the kernel by a rational $\gamma$ gives the factor $\prod_\tau(\det\gamma)^{c_\tau}$ through the
character $\alpha$ of weight $-c$, so the kernel is left invariant under the rational points; right translation by $k\in K_0$ replaces the datum by $y\mapsto\alpha(\det k)\chi(\det(k^{-1}y))$, which is the datum again, so
the kernel has level $K_0$. \emph{A class sum of kernel values.} The function $\chi\circ\det$ modulo $\mathfrak m$ vanishes off the image of $\GL_n(\OO/\mathfrak m)$, where the determinant is no unit, and on it is
$\sum_y\chi(\det y)\mathbf 1_y$; translation by a lift of $y$ to $K_0$ turns the indicator of the unit matrix into that of $y$, times the character, and the kernel is linear in the datum. Hence the period is the class sum of $g\mapsto\sum_y$ of the
kernel values at $g\cdot\mathrm{lift}(y)$ for the indicator of $1$. \emph{Adding a prime.} Let the primes of $\mathfrak m'$ be those of $\mathfrak m$ and a new prime $v$, split since $\mathfrak m'$ is prime to its conjugate, and
$X=\alpha(v)^{-1}$ for the Frobenius value $\alpha(v)$, the value at a uniformiser of the Hecke character of $\alpha$ in rank $n$ times $q^{n/2}$. The datum modulo $\mathfrak m$ is the vacuum at $v$. Translate it by the transposed Hecke
coset representatives $\gamma_U$ at $v$, one for each subspace $U$ of $\F_v^n$, with the coefficients $(-X)^{\dim U}q^{\binom{\dim U}2}$: at $v$ the sum puts in the function $x\mapsto\prod_{l<\mathrm{corank}\,x}(1-q^l)$, which is $1$ for invertible $x$ and $0$
otherwise, that is $\psi_v\circ\det$, $\psi_v$ being trivial; at the other places of $\mathfrak m'$ nothing changes. Hence the datum modulo $\mathfrak m'$ is $\sum_U(-X)^{\dim U}q^{\binom{\dim U}2}\omega(\gamma_U)$ applied to the datum modulo $\mathfrak m$.
Applying the theta functional, the kernels are related in the same way; they have level $K_0$, so their class sums are integrals over $[\U(n)]$, which do not see translations. Hence the period for $\mathfrak m'$ is
$\sum_U(-X)^{\dim U}q^{\binom{\dim U}2}=\prod_{l<n}(1-q^lX)$ times that for $\mathfrak m$, by the $q$-binomial theorem.
\end{proof}

\lean{New.Data.TameChar.IsIntegralMeasure, New.Data.TameChar.IsIntegralMeasure.norm_sq, New.Data.CriticalPair.pointDatum, New.Data.CriticalPair.pointKernel, New.Data.CriticalPair.smul_kernelForm_apply, New.Data.CriticalPair.trivialLift_apply, New.Data.CriticalPair.weylGauge_denomBound_smul_pointKernel_le_one, New.Data.CriticalPair.denomBound_smul_trivialLift_mem_integralForms, New.Data.CriticalPair.integralAlgebraicPart_mem_integralAway, New.Data.CriticalPair.norm_integralAlgebraicPart_one_le_one, New.Data.CriticalPair.TrivialLiftIndex, New.Data.CriticalPair.liftPoint, New.Data.CriticalPair.trivialLift_apply_eq_sum_smul, New.Data.CriticalPair.kernelPairing, New.Data.CriticalPair.norm_sq_trivialLift_eq_sum, New.Data.CriticalPair.mul_kernelPairing_mem_embValRing, New.Data.CriticalPair.isIntegralMeasure_integralAlgebraicPart}
\lean{New.Data.CriticalPair.sqrt_weylNormSq_pointKernel_le, New.Data.CriticalPair.normSqAt_trivialLift_le, New.Data.CriticalPair.chosenGroupOrder_mul_denomBound_sq_le, New.Data.CriticalPair.norm_map_integralAlgebraicPart_le, New.Parameters.exists_eq_star_map_star_and_placePerm_eq, New.Data.CriticalPair.norm_trivialLift_sq_eq_mul_inner, New.Data.CriticalPair.exists_norm_map_inner_trivialLift_eq_mul, New.Data.exists_log_norm_inner_trivialLift_eq, New.Data.CriticalPair.exists_log_norm_map_norm_sq_trivialLift_eq_add_sum_jetSize, New.Data.exists_hasEmptyRow, New.Data.CriticalPair.HasEmptyRow.hasLiftRank, New.Data.CriticalPair.IsMainPair.negWeight_sub_z_mem_Icc, New.Data.heightLe_norm_trivialLift_sq}
\lean{New.LValueData.centralRep, New.LValueData.normalizedCentralOp, New.LValueData.coe_centralRep_apply, New.LValueData.inner_centralRep_centralRep, New.LValueData.inner_normalizedCentralOp, New.LValueData.normalizedCentralOp_kernelForm, New.LValueData.normalizedCentralOp_trivialLift, New.LValueData.commute_algFormRep_scalarFin, New.LValueData.algFormRep_scalarFin_apply_comm, New.LValueData.centralRep_mem_range_groupAlgAction, New.LValueData.centralRep_heckePolyOnForms, New.LValueData.normalizedCentralOp_inv_mem_integralForms, New.LValueData.sum_normalizedCentralOp_mem_ker_normalizedDescent, New.LValueData.isOrthogonalToFalseLifts_sum_normalizedCentralOp_inv, New.Selmer.DenominatorLe.norm_card_mul_inner_starProjection_le, New.Selmer.DenominatorLe.norm_inner_starProjection_le}
\lean{New.Data.CriticalPair.exists_norm_sq_trivialLift_eq_mul_L, New.Data.CriticalPair.cast_chosenGroupOrder_mul_denomBound_sq_ne_zero, New.Data.CriticalPair.vacuumScale_pow_mul_pow_rowLengthSum_ne_zero, New.Data.CriticalPair.L_inv_mul, New.Data.CriticalPair.one_le_cast_z, New.Data.CriticalPair.neg_negWeight_ne_zero, New.Data.CriticalPair.L_mul_ne_zero, New.Data.CriticalPair.trivialLift_ne_zero, New.Data.CriticalPair.algPart_pos, New.Data.CriticalPair.exists_ne_zero_algPart_eq_mul_L, New.Data.CriticalPair.exists_algPart_eq_mul_L, New.Data.CriticalPair.ratio_eq_algPart_div, New.Data.CriticalPair.integralAlgebraicPart_ne_zero, New.Data.CriticalPair.exists_integralAlgebraicPart_eq_mul_L, New.Data.CriticalPair.ratio_eq_integralAlgebraicPart_div, New.Data.CriticalPair.ratio_ne_zero, New.Data.CriticalPair.star_ratio, New.Data.CriticalPair.ratio_ne_zero_and_real, New.LValueData.formAction_trivialLift, New.Data.CriticalPair.formAction_trivialLift, New.Data.CriticalPair.exists_ofAlgForm_trivialLift_eq_smul_lift, New.Data.IsRegularFamily.heightLe_of_eq_zpow_mul, New.Data.CriticalPair.lowerPoint, New.Data.TameChar.disjoint_isChosen_Q, New.Data.CriticalPair.ratio_lowerPoint, New.Data.CriticalPair.lValueProd_eq_mul_prod_ratio_sq}

A function $F$ of the tame characters is an \emph{integral measure} at the modulus $Q$ if there are finitely many points $u_a$ of $\U(1)(\Ad)$ and numbers $c_a$ such that $\norm{j(c_a)}\le1$ for every prime $l$ prime to $\Nm Q$ and every ring map
$j\colon\C\to\C_l$, and $F(\vartheta')=\sum_ac_a\vartheta'(u_a)$ for all tame $\vartheta'$ of modulus $Q$. The \emph{point kernel} of $p$ twisted by $\vartheta$ is the kernel of the data $X_{p,\vartheta}$ at the datum that is $\mathsf a^{2z}$ times the
indicator of the columns that reduce to the embedded basis vector at the chosen places and have the entry $1$ in that position at the places of $Q$, with the variables scaled by $\bar\pi_M\mathsf t$.

\begin{lemma}[Values and squared norms of the lift]\label{lem:lift-values}
Let $p=(\nu,z)$ be a pair with $z\ge2$ and $\vartheta$ tame of modulus $Q$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\varphi_{p,\vartheta}(h)$ is the sum of the point kernels at $(g_c\,\lambda(A),h)$ over the classes $c$ of $\U(1)$ at $J_X$, with representatives $g_c$, and the families $A$ of units of the residue fields at $Q$, $\lambda(A)$ an integral
lift of $A^{-1}$.
\item For a prime $l\nmid\Nm Q$ and $j\colon\C\to\C_l$, $n_\nu$ times a point kernel value at $(g,h)$ has gauge at most $1$ at $h$.
\item For tame $\vartheta'$ of the same modulus, $\varphi_{p,\vartheta'}(h)=\sum_a\vartheta'(\det(1,g_a))^{-1}\theta^Q(g_a,h)$, with $g_a$ the point attached to the index $a=(c,A)$ in (a) and $\theta^Q$ the point kernel for the trivial
character regarded as tame of modulus $Q$. Hence $\norm{\varphi_{p,\vartheta'}}^2=\sum_{a,b}\vartheta'(\det(g_b/g_a))\,\kappa_{ab}$ with numbers $\kappa_{ab}$ that depend on $Q$ only, and $n_{\rm Aut}n_\nu^2\kappa_{ab}$ is integral at every $j$ as in (b).
\item If $F$ is an integral measure at $Q$, so is $\vartheta'\mapsto\abs{F(\vartheta')}^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{prop:descent-pairs}(a) the block datum is the sum over $A$ of the translates, by lifts of $A^{-1}$, of the indicator datum, and the scales of the point kernel come out of the datum and of the jets as the powers
$\mathsf a^{2z}$ and $(\bar\pi_M\mathsf t)^J$ (\cref{lem:character-kernel}(d)). The classes of $\U(1)$ at the level $J_X$ have no automorphisms, so the class sum is a plain sum.

(b) With $\delta=M^{2f\cdot2z}=M^{4fz}$ the datum $\delta$ times the point datum is standard of level $M$ at every $l\nmid\Nm Q$ (\cref{prop:mod-datum}; the indicator has values $0$ and $1$, and the factor $\mathsf a^{2z}$ is part of the
point datum). The weight has $J$ boxes and $\delta(Md)^J=n_\nu$, so by \cref{thm:one-lift-gauge}(e) the kernel of $n_\nu$ times the point datum does not increase gauges. The jet at $(g,h)$ applied to the vector $1$ of the trivial weight of $\U(1)$, which has gauge one, is the
kernel value.

(c) The character $\vartheta'$ is a scalar factor of the Weil action, and the point datum and the points $g_a$ depend on the modulus only; this gives the first formula. Expanding both arguments of the sesquilinear class sum,
$\norm{\varphi_{p,\vartheta'}}^2=\sum_{a,b}\overline{\vartheta'(\det g_a)^{-1}}\vartheta'(\det g_b)^{-1}\kappa'_{ab}$, with $\kappa'_{ab}$ the class sum at the level of the lift of the Gram pairings of $\theta^Q(g_a,\cdot)$ and $\theta^Q(g_b,\cdot)$, taken at fixed
representatives; as $\abs{\vartheta'}=1$, the coefficient is $\vartheta'(\det(g_a/g_b))$, and renaming gives the formula. Each Gram pairing of two vectors of gauge at most one at $h$ is integral, the Gram matrix being integral and invariant, so
$n_\nu^2$ times the pairing is integral by (b), and $n_{\rm Aut}$, a common multiple of the orders of the stabilisers, clears the weights of the class sum.

(d) $\abs{F(\vartheta')}^2=F(\vartheta')\overline{F(\vartheta')}$ is the double sum of $c_a\bar c_b\vartheta'(u_au_b^{-1})$, since $\overline{\vartheta'(u)}=\vartheta'(u^{-1})$; and $\bar c_b$ is integral at $j$ because $c_b$ is integral at $j\circ\mathrm{conj}$.
\end{proof}

\begin{proposition}[Algebraic parts]\label{prop:algebraic-parts}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $n_\nu$ times each kernel value is integral at primes prime to $\Nm Q$; so $n_\nu\varphi_{p,\vartheta}$ is an integral form and $n_LL^{\rm alg}_p(\vartheta)$ is integral away from $Q$; it is given, on the tame characters with set $Q$,
by one element of the group ring of $\U(1)(\Ad)$ integral away from $Q$.
\item For a flat pair, $n_L\le\exp(x^{33})$ and every conjugate of $n_LL^{\rm alg}_p(1)$ is at most $\exp(x^{34})$; flat pairs with prescribed tame part exist in every even rank between $4$ and $t$.
\item Let $\mathrm{budget}=fa\log^3b/(mk)$, and recall the size $\sinf(i)=\log i!+i\log(M/\Omega)$ of \eqref{eq:sinf}. For a main pair $p$ for $j$, the constant family $\norm{\varphi_{p,1}}^2$ has height at most
\[
  \mathrm{budget}-\sum_\tau\sinf(\kappa(\tau)).
\]
\item A bound for the denominator of the projection to the line of $\varphi_{p,\vartheta}$ bounds that of the product of the projections of two test forms, at the cost of the class number of $\U(1)$ at the chosen level.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The first claim is \cref{lem:lift-values}(b). By \cref{lem:lift-values}(a) a value of $n_\nu\varphi_{p,\vartheta}$ is a sum of vectors of gauge at most one, and the gauge is ultrametric, so $n_\nu\varphi_{p,\vartheta}$ is integral at every $j$ over
$l\nmid\Nm Q$. The squared norm is the class sum of the Gram pairings of the values; $n_\nu^2$ makes each pairing integral and $n_{\rm Aut}$ clears the weights; and $\Nm Q$ is a unit at $l$, so $n_LL^{\rm alg}_p(\vartheta)$ is
integral. For $\vartheta=1$ the modulus is empty and every prime is allowed. By \cref{lem:lift-values}(c) the function $\vartheta'\mapsto n_LL^{\rm alg}_p(\vartheta')$ on the tame characters of modulus $Q$ is $\sum_{a,b}c_{ab}\vartheta'(u_{ab})$ with
$u_{ab}=\det(g_b/g_a)$ and $c_{ab}=n_{\rm Aut}n_\nu^2\kappa_{ab}/\Nm Q^{2z-1}$, integral at every $j$ over $l\nmid\Nm Q$.

(b) \emph{The integer.} For a flat pair the row lengths vanish, so $n_\nu=M^{4fz}$ and $\log(n_{\rm Aut}M^{8fz})\le x^{33}$ by the comparison of sizes (\cref{rem:magnitudes}). \emph{One kernel value.} The weight is $0$, the test vector has
norm $1$, and the datum is that of the indicator, a function modulo an ideal of norm $M^f$ with values $0$ and $1$; by \cref{thm:jet-conjugation}(c) and \cref{prop:mod-datum} the $\sigma$-conjugate of a kernel value has norm at most
$C=(M^f)^{2z}\exp(C_0(q_1\cdot2z+1)^2+2fz\log4)$. \emph{The class sums.} Both class numbers, of $\U(1)$ at $J_X$ and of $\U(2z)$ at the level of the lift, are at most $\exp(x^{30})$ by \cref{prop:sizes}, and a value of $\varphi=\varphi_{p,1}$ is a
sum of kernel values over the classes of $\U(1)$, there being no twist places. Hence $\norm{\sigma\varphi(h)}\le\exp(x^{30})C$ and $\norm\varphi_\sigma^2\le\exp(x^{30})(\exp(x^{30})C)^2$. \emph{Conjugates.} By Cauchy--Schwarz in the class sum,
$\abs{\sigma\norm\varphi^2}\le\norm\varphi_{\sigma}\norm\varphi_{\sigma'}$, because $\sigma\langle\varphi(h),\varphi(h)\rangle$ is the Gram pairing of $\sigma'\varphi(h)$ and $\sigma\varphi(h)$. Hence
$\abs{\sigma(n_LL^{\rm alg}_p(1))}\le\exp(x^{33})\exp(x^{30})(\exp(x^{30})C)^2\le\exp(x^{34})$, every term of the logarithm being small against $x^{34}$. \emph{Existence.} Let $n$ be even with $4\le n\le t$, $z=n/2$, and $\mu$ a
character of weight $0$ with tame part $\psi$ trivial off the chosen places. The pair $(\mu\upsilon^{-z},z)$ with constant weight $-z$ is flat on $n$, has tame part $\psi$ (the character $\upsilon$ being unramified at the finite
places), and $\nu\upsilon^z=\mu$; the conditions $1\le z\le t$ and $z\le c=z\le4b$ hold.

(c) \emph{The degrees.} For a main pair, $c(\tau)\in[w_j+r-t,w_j]$ and $z\le r$, so $c(\tau)-z\in[w_j-t,w_j]$; with $\kappa(\tau)+t\le w_j\le\kappa(\tau)+x^{42}$ this gives $\kappa(\tau)\le c(\tau)-z\le\kappa(\tau)+x^{42}$. \emph{A comparison pair.} Let
$q=(\upsilon^{-z},z)$ be the flat pair of the same rank, which exists by (b) as $2z\le2r\le t$, and $\varphi_q=\varphi_{q,1}$. Put $H=n_L(q)\norm{\varphi_q}^2/\norm{\varphi_{p,1}}^2$. \emph{At the primes.} $H\norm{\varphi_{p,1}}^2=n_L(q)L^{\rm alg}_q(1)$ is integral at
every prime by (a), so $h_\ell=0$ for all $\ell$. \emph{At infinity.} Let $\sigma\in\mathrm{Aut}(\C/K)$. By \cref{lem:galois-lift}(c), (d) and \cref{lem:character-kernel,lem:character-indices}, as in \cref{prop:norm-L-value}(a) for the data $Y$, there are a
constant $c_\sigma$, the same for all pairs of rank $2z$, and reals $r$, $r_0\ge-4f$ with
\[
  \log\abs{\sigma\norm{\varphi_{p,1}}^2}=c_\sigma+r+\sum_\tau\sinf(c(\tau)-z),\qquad\log\abs{\sigma\norm{\varphi_q}^2}=c_\sigma+r_0,\quad r_0\le4f.
\]
Here $r$ is the logarithm of the dimension times the $L$-value at $z\ge2$, where the Euler product is bounded by $e^{\pm4f}$, the dimension being at least $1$ and equal to $1$ for a flat pair; the factorials of the row lengths come
from the hook number and $\Omega^{-J}M^J$ from (c), (d) of \cref{lem:galois-lift}, which together give $\sinf$. The constant $c_\sigma$ cancels in $\log\abs{\sigma H}$, and $\sinf$ is nondecreasing, as $M\ge\Omega$; so
\[
  \log\abs{\sigma H}\le x^{33}+8f-\sum_\tau\sinf(\kappa(\tau))\le\mathrm{budget}-\sum_\tau\sinf(\kappa(\tau)),
\]
by (b) and $x^{33}+8f\le\mathrm{budget}$. An automorphism of $\C$ not over $K$ has the same absolute values as one over $K$, composed with complex conjugation. By \cref{def:height} the constant family has the stated height.

(d) Let $\varphi=\varphi_{X}$ for the data of $\varphi_{p,\vartheta}$, which spans the same line, and let $\Lambda$ be the operator of the denominator bound at $\iota$ over $\ell$; on the line it is a number $\mu$ with $\abs{\iota\mu}\ge e^{-\beta}$.
Let $\Xi$, $\Xi'$ be test forms. The classes of $\U(1)$ at $J_X$ have representatives $s_c$ integral above $\ell$ (a rational point moves any representative into the integral points above $\ell$), and their stabilisers are
trivial. Put $\Xi''=\sum_cT_{s_c}^{-1}\Xi'$. By \cref{lem:central-action}(c) it is integral above $\ell$, and by \cref{lem:central-action}(e) it is orthogonal to the false lifts formed with $(\C\varphi)^\perp$. Since $T_{s_c}$ fixes $\varphi$ and
its adjoint is $T_{s_c}^{-1}$, the projection of $\Xi''$ to the line is $N$ times that of $\Xi'$, $N$ the class number of $\U(1)$ at $J_X$. The definition of the denominator gives $\abs{\iota(\mu\langle\Xi,\mathrm{pr}\,\Xi''\rangle)}\le1$, so
$\abs{\iota(N\langle\Xi,\mathrm{pr}\,\Xi'\rangle)}\le e^\beta$. Finally $\langle\mathrm{pr}\,\Xi,\mathrm{pr}\,\Xi'\rangle=\langle\Xi,\mathrm{pr}\,\Xi'\rangle$ and $\abs{\iota N}=\ell^{-v_\ell(N)}$, so the product of the projections has norm at most $e^{\beta+v_\ell(N)\log\ell}$ at $\iota$.
\end{proof}

\subsection{Heights of ratios of Hecke values}\label{ss:hecke-value-heights}
\lean{New.rationalU1_sup_integralU1_le_comap, New.exists_norm_le_norm_twisted_classSum, New.Data.exists_mul_eq_norm_map_le_norm_map_mul, New.Data.pointForm_mem_integralForms, New.Data.CriticalPair.trivialLiftClassSum, New.Data.CriticalPair.trivialLiftClassSum_mem, New.Data.CriticalPair.smul_apply_trivialLiftClassSum, New.Data.CriticalPair.kernelForm_eq_modKernelStdSpace_of_hasEmptyRow, New.Data.twistRow, New.Data.testColumn, New.Data.testColumn_injective, New.Data.inner_pointForm_kernelForm, New.Data.isTestForm_trivialLiftClassSum_pointForm, New.Data.exists_isTestForm_inner_kernelForm_eq, New.Data.modKernel_div_apply, New.Data.norm_map_mul_le_iff_le_div, New.Data.exists_root_prod_integralAlgebraicPart, New.Data.exists_isTestForm_le_norm_inner_trivialLift, New.Data.heightLe_inv_ratio, New.Data.isMainPair_lowerPoint_exchangePair_none, New.Data.isRamified_lowerPoint_exchangePair, New.Data.heckeValueProd_eq_mul_prod_ratio_sq, New.Data.exists_heckeValueProd_eq_mul_prod_ratio, New.Data.heightLe_inv_heckeValueProd_div}

The test forms are built on four blocks of indices. For a main pair $p$ with point $z$ the $2z$ indices of $\U(2z)$ form blocks of sizes $12$, $4$, $4$ and $2z-20$; this is possible since $z>m\ge10^4$. The \emph{test column}
at a chosen place is the column with rows in the four blocks made of the residue of a point $x_0$ on the first block and of a standard basis vector on each of the other three; it is injective as a linear map, its last
block being a basis vector. The \emph{twist row} is a fixed row of the second block. For a flat pair $q$ on a block of rank $n'$ with lift $\Xi_q$ at a tame $\vartheta$, $d=n_\nu(q)$ and a function $F$ on the finite points of $\U(n')$
with values in forms on $\U(2z)$, the \emph{lift class sum} is
\[
  \Sigma_{q,\vartheta}F=n_{\rm Aut}\sum_h\frac1{\#\mathrm{Aut}(h)}\,\frac d{\Nm Q^{\,n'-1}}\,\langle1,d\,\Xi_q(h)\rangle\,F(h),
\]
the class sum over $\U(n')$ at the level of $\Xi_q$, $\langle\cdot,\cdot\rangle$ the Gram pairing of the trivial weight. A character of the classes of $\U(1)$ at $J_X$ is a \emph{tame class character}.

\begin{lemma}[Averaging over the classes of $\U(1)$]\label{lem:class-averaging}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\Gamma$ contain the rational points of $\U(1)(\Ad_{\rm f})$ and $K$ the principal level at a set $S$ of places, $K$ compact open with finitely many classes $\Gamma\backslash\U(1)(\Ad_{\rm f})/K$, all with trivial stabilisers.
For a prime $l$, an embedding $\iota\colon\C\to\C_l$ and every function $s$ there are a point $z$ and a character $\chi$ of weight $0$ with tame part trivial off $S$ such that the class sum of $g\mapsto\chi(\det(gz))s(gz)$, divided
by the class sum of $1$, has norm at least $\norm{\iota s(1)}$ under $\iota$.
\item Let $G$ be a finite abelian group, $V^{\#G}=\prod_{\chi\in G}a(\chi)b(\chi)$ and $\iota$ a ring map into a normed field. Every $\psi\in G$ factors as $\psi=\phi\chi$ with $\norm{\iota V}\le\norm{\iota(a(\phi)b(\chi))}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The group is commutative, so the double cosets are the cosets of $\Gamma K$. The finite part of a norm-one adele that is rational, or integral and $\equiv1$ at $S$, lies in $\Gamma K$; so every character of the finite group
of classes comes from a character of $[\U(1)]$ of weight $0$ with tame part trivial off $S$ (\cref{thm:B-characters-of-weight}). Translate by $z$ so that the representative of the trivial class becomes $1$. By orthogonality of the
characters of the class group, the normalised twisted class sums add up, over all characters, to $s(1)$, and the norm of a sum is at most the largest norm of its terms.

(b) Choose $\chi$ with $\norm{\iota(a(\psi/\chi)b(\chi))}$ largest. As $\chi\mapsto\psi/\chi$ permutes $G$, the product of these norms over $\chi$ is $\norm{\iota V}^{\#G}$, so the largest is at least $\norm{\iota V}$; put $\phi=\psi/\chi$.
\end{proof}

\begin{lemma}[A test form and its pairing]\label{lem:seesaw-test}
Let $p$ be a main pair for $j$ with point $z$, $X=X_{p,\vartheta}$, $l$ a prime with an embedding $\C\to\C_l$ and $l\nmid\Nm Q$. Let $q$, $q_2$, $q_3$ be flat pairs on the blocks of sizes $2z-20$, $4$, $4$, the first and third at the trivial
character, the second at $\vartheta$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $F$ takes values in an $\OO$-module $\mathcal N$ of forms, $\OO$ the valuation ring of the embedding, then $\Sigma_{q,1}F\in\mathcal N$. If a conjugate linear form $\Lambda$ takes at $F(h)$ the value $B\cdot A\,\theta_{X_{q,1}}(g,h)_i$ for every $h$
and every coordinate $i$, then $N\mathsf a^{n'}\Lambda(\Sigma_{q,1}F)=B\cdot n_L(q)L^{\rm alg}_q(1)\cdot A$, with $N$ the class number of $\U(1)$ at $J_X$.
\item For a flat pair every coordinate of its kernel at $(g,h)$ is the scalar kernel of the residue block datum, read modulo any multiple of the square of the chosen places times the twist places, with polynomial $1$ and
character $\chi_V$.
\item Let the point form at the block diagonal point $\mathrm{diag}(1,h_2,h_3,h_1)$ have the test column at the chosen places, the twist row of the second block at $Q$, and an integer vector $c$ whose polynomial is $a$ times a
monomial $\alpha$ in the first block, of degree $\ell_\tau$ at $\tau$. If $\chi$ and the characters of the last three blocks multiply to the character of $X$, its inner product with $\theta_X(g,\cdot)$ is $a$ times the product of the
four kernels at $g$, the first of which is the kernel of $\chi$, the indicator of $x_0$ and the monomial $\alpha$.
\item If $c$ is fixed by the representation of the weight at every point whose columns in the first block are those of $1$, the class sum $\Sigma_{q,1}$ over $h_1$ of these point forms is a test form at $l$.
\item There is a test form $\Xi$ on $\U(2z)$ at $l$ with
\[
  \langle\Xi,\theta_X(g,\cdot)\rangle\,N^3\mathsf a^{2z-12}=\frac{\prod_\tau\ell_\tau!}{\alpha!}\,n_LL^{\rm alg}_q(1)\,n_LL^{\rm alg}_{q_3}(1)\,n_LL^{\rm alg}_{q_2}(\vartheta)\,\theta_{\chi,x_0,\alpha}(g)
\]
for all $g$, where $\theta_{\chi,x_0,\alpha}$ is the kernel of the first block in (c).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{Integrality.} $n_{\rm Aut}$ clears the stabilisers in the class sum, so it suffices that each summand lies in $\mathcal N$: its scalar is the product of $d/\Nm Q^{n'-1}$, integral as $l\nmid\Nm Q$, and of $\langle1,d\,\Xi_q(h)\rangle$, integral because
$d\,\Xi_q(h)$ has gauge at most one (\cref{prop:algebraic-parts}(a)) and in weight $0$ the group acts as the identity, so the vector $1$ has gauge one. \emph{The value.} By adjointness, $\norm{\Xi_q}^2$ is the class sum over $\U(1)$ of the
pairings of $\Xi_q$ with the kernel at $g$ (\cref{lem:character-kernel}(b)), and this pairing does not depend on the point $g$ of $\U(1)$, since the twisted central translations fix the lift and carry the kernel at $g$ to the
kernel at $gz$ (\cref{lem:central-action}(b)). Unfolding both sides into double class sums of double sums over coordinates, they agree term by term by the hypothesis on $\Lambda$; the scale $\mathsf a^{n'}$ of the lift and the
class number $N$ account for the factor.

(b) is \cref{lem:character-kernel}(e), the block datum being a function of the residues that can be read modulo any multiple of the modulus.

(c) Read the data of the four blocks modulo the same ideal. The datum of the point form is the product of the data of the four blocks: at the chosen places the test column restricts to $x_0$ and to the basis vectors, and
at $Q$ the twist row lies in the second block, where the twisted character sits; on both sides this is the same product over the twist places under the same condition. The polynomial is $a$ times the monomial $\alpha$
in the first block and $1$ in the others. By the seesaw identity for orthogonal sums of spaces the kernel of the product datum at the block diagonal point is the product of the kernels of the blocks, and the product
of the characters is the character of $X$. With \cref{lem:point-lifts}(b) this is the claim.

(d) \emph{Integrality.} The point has the component $1$ on the first block, so it fixes the integral vector $c$, whose coordinates are rational integers; hence the point form is integral (\cref{lem:point-lifts}(b) and the gauge at the point), and (a)
keeps integrality. \emph{Orthogonality.} Let $y$ be in the image of the mean over $\prod_{v\in M}\GL_1(\F_v)$, killed by $H_w(X_*)$ and by the descent. The main pair is ramified at the chosen places, so its tame part
$\chi_v$ is nontrivial there, and $y$ is killed by the hyperplane sums (\cref{cor:false-lift-periods}(b)). Expanding the lift $\Xi_q$ of the last block over $\U(1)$, the pairing of $y$ with the class sum is a sum, over the
classes of $\U(1)$, of periods of $y$ against conjugate theta kernels of $(W,I_{2z-20})$ at the points $(1,h_2,h_3)$, with data that are the vacuum off the level. These vanish by \cref{cor:false-lift-periods}(a), applied with
$I_N$ the first three blocks, $N=20$, and the rank condition $2\cdot1+2\cdot20+3<2z$; the hypotheses hold: the level fixes the unit column at the chosen places, hence both data, and in weight $0$ every coordinate of the
kernel is the same theta constant by (b). Exchanging the two class sums and pulling out the scalars gives $0$.

(e) Let $c$ be the integer vector of the weight of $X$ that is fixed by the points whose columns in the first block are those of $1$ and whose polynomial is $a$ times the monomial $\alpha$, $a=\prod_\tau\ell_\tau!/\alpha!$ (it exists by the
theory of Schur modules, \cref{ss:B-schur}). Put $\Xi=\Sigma_{q_2,\vartheta}\bigl(h_2\mapsto\Sigma_{q_3,1}(h_3\mapsto\Sigma_{q,1}(h_1\mapsto F(h_1,h_2,h_3)))\bigr)$ with $F$ the point form of (c). By (d) the inner class sum is a test form, and the two outer class sums
keep integrality, by (a), and orthogonality to the false lifts, by linearity. By (c) the pairing of $F$ with the kernel of $X$ factors over the four blocks, and three applications of (a), summing out the three blocks one after the
other, give the formula; the scales $\mathsf a^{2z-20}$, $\mathsf a^4$, $\mathsf a^4$ give $\mathsf a^{2z-12}$.
\end{proof}

\begin{lemma}[A geometric mean of untwisted values]\label{lem:geometric-mean}
Let $q_1(\chi)$ and $q_3(\chi)$ be flat pairs on $n$ and on four indices, for every tame class character $\chi$. There is $\mathcal L\ne0$ with $\mathcal L^{\#G}=\prod_\chi n_LL^{\rm alg}_{q_3(\chi)}(1)\cdot n_LL^{\rm alg}_{q_1(\chi)}(1)$, $G$ the group of these
characters, and $\abs{\sigma\mathcal L}\le\exp(x^{34})^2$ for every $\sigma\in\mathrm{Aut}(\C)$.
\end{lemma}

\begin{proof}
Take a root $\mathcal L$ of the product, which is nonzero by \cref{prop:norm-L-value}(c). For $\sigma$, \cref{lem:class-averaging}(b) with $\iota=\sigma$, $a=n_LL^{\rm alg}_{q_3}$ and $b=n_LL^{\rm alg}_{q_1}$ bounds $\abs{\sigma\mathcal L}$ by a product of two values at
characters, each at most $\exp(x^{34})$ by \cref{prop:algebraic-parts}(b).
\end{proof}

\begin{theorem}[Twisted value heights]\label{thm:twisted-value-heights}
Let $\xi_\iota$ be a regular family of $m$-fold twists (\cref{def:regular-family}).
\begin{enumerate}[label=\textup{(\alph*)}]
\item (A form with small pairing.) For a main pair $p$ for $j$ and a pair $q_2=(\nu_2,2)$ with empty row on four indices there is $c_0\ne0$, with conjugates at most $\exp(fmb/k+3x^{34})$, such that for every prime $\ell$,
$\iota$ and twist $\vartheta$ with modulus prime to $\ell$ some test form $\Xi$ on $\U(2z)$ has $v(\langle\Xi,\varphi_{p,\vartheta}\rangle)\le v(c_0\varrho_{q_2}(\vartheta))+\sum_\tau s_\ell(\kappa(\tau))$, the last term being the exponent of $\ell$ forced on
derivatives of order $\kappa$.
\item For a main pair $p$ for $j$, the inverse ratios $\abs{L(z,\nu^{-1})}/\abs{L(z,(\nu\xi_\iota^j)^{-1})}$ have height at most $6\,\mathrm{budget}-\hdir$.
\item $\Gamma_j(\vartheta)/\Gamma_j(1)$ is a power of $\Nm Q$ times the square of a product of $k/2$ ratios of main pairs and $5m$ ratios of ramified pairs, with fixed signs; the inverses of
$\Gamma_j(\xi^j_\iota)/\Gamma_j(1)$ have height at most $10mx_1+k(6\,\mathrm{budget}-\hdir)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) \emph{The blocks and the constant.} Split the $2z$ indices into the blocks of sizes $12$ (the derivative), $4$ (the twist), $4$ and $2z-20$ (the two factors of a tame class character $\psi$); here $2z-20\le t$ and $4\le t$. For each
tame class character $\chi$ take flat pairs $q_1(\chi)$ on the last block and $q_3(\chi)$ on the third with tame parts given by $\chi$ (\cref{prop:algebraic-parts}(b)), and let $\mathcal L$ be their geometric mean (\cref{lem:geometric-mean}). The
degrees $\ell_\tau=c(\tau)-z$ lie in $[\kappa(\tau),\kappa(\tau)+x^{42}]$ (proof of \cref{prop:algebraic-parts}(c)), so \cref{thm:sharpness} applies and gives $t$ with $\abs{\sigma t}\le\exp(fmb/k)$. Put
\[
  c_0=t\cdot L_{\rm tw}\cdot\mathcal L,\qquad L_{\rm tw}=n_LL^{\rm alg}_{q_2}(1);
\]
then $c_0\ne0$ and $\abs{\sigma c_0}\le\exp(fmb/k)\exp(x^{34})\exp(x^{34})^2=\exp(fmb/k+3x^{34})$.
\emph{The first block.} Fix $\ell$, $\iota$ and $\vartheta$ with $\ell\nmid\Nm Q$. \Cref{thm:sharpness} at $\ell$ gives a class $x_0$ modulo $\pi_M$ and a monomial $\alpha$ of degrees $\ell_\tau$ such that, for the kernel $s(g)$ of the first block with the
indicator of $x_0$ and the monomial $\alpha$ and a character $\chi_0$, and the scalar $c=\mathsf a^{12}t^{-1}\frac{\prod_\tau\ell_\tau!}{\alpha!}(\bar\pi_M\mathsf t)^J$,
\[
  \ell^{-\sum_\tau s_\ell(\kappa(\tau))}\le\norm{\iota c}\,\norm{\iota s(1)}.
\]
\emph{Averaging.} By \cref{lem:class-averaging}(a) at the chosen places there are $z_0$ and a tame class character $\psi$ such that the normalised twisted class sum $\mathcal A$ of $g\mapsto\psi(\det(gz_0))s(gz_0)$ has $\norm{\iota\mathcal A}\ge\norm{\iota s(1)}$; by
\cref{lem:class-averaging}(b) there is a factorisation $\psi=\psi_3\psi_1$ with $\norm{\iota\mathcal L}\le\norm{\iota W}$, $W=n_LL^{\rm alg}_{q_3(\psi_3)}(1)\,n_LL^{\rm alg}_{q_1(\psi_1)}(1)$. The characters of the four blocks, $\chi_0\psi$ on the first, $\nu_2\vartheta$ on the second and
those of $q_3(\psi_3)$, $q_1(\psi_1)$, multiply to the character of $X_{p,\vartheta}$, as $\psi=\psi_3\psi_1$.
\emph{The pairing.} Let $\Xi$ be the test form of \cref{lem:seesaw-test}(e) for these pairs. By adjointness the pairing of $\Xi$ with $\varphi_{X}$ is the class sum over $\U(1)$ of its pairings with $\theta_X(g,\cdot)$
(\cref{lem:character-kernel}(b)), whose first block kernels are $\psi(\det g)$ times $s$; summing over the classes, the class sum of $\psi s$ is $N\mathcal A$, and with $\varphi_{p,\vartheta}=\mathsf a^{2z}(\bar\pi_M\mathsf t)^J\varphi_X$ and the definition of $c$ we get
\[
  N^2\langle\Xi,\varphi_{p,\vartheta}\rangle/\varrho_{q_2}(\vartheta)=t\,L_{\rm tw}\,W\,c\,\mathcal A,
\]
where $n_LL^{\rm alg}_{q_2}(\vartheta)=\varrho_{q_2}(\vartheta)L_{\rm tw}$ by \cref{prop:norm-L-value}(c). Hence
\begin{align*}
  \norm{\iota(c_0)}\,\ell^{-\sum_\tau s_\ell(\kappa(\tau))}&\le\norm{\iota t}\norm{\iota L_{\rm tw}}\norm{\iota W}\norm{\iota c}\norm{\iota\mathcal A}
  =\norm{\iota(N^2\langle\Xi,\varphi_{p,\vartheta}\rangle/\varrho_{q_2}(\vartheta))}\\
  &\le\norm{\iota(\langle\Xi,\varphi_{p,\vartheta}\rangle/\varrho_{q_2}(\vartheta))},
\end{align*}
the class number $N$ being an integer; written with valuations, this is the claim.

(b) \emph{The ratio $\rho$.} Let $q_2$ be the flat pair on four indices with tame part $\omega$ (\cref{prop:algebraic-parts}(b)); it is ramified, so by the small ratios (\cref{def:small-ratios}) the family $\rho_\iota^{-1}$, $\rho_\iota=\varrho_{q_2}(\xi_\iota^j)$, has
height at most $x_1$. Let $c_0$ be as in (a); since $fmb/k+3x^{34}\le\mathrm{budget}$, $\abs{\sigma c_0}\le e^{\mathrm{budget}}$. \emph{Test forms.} At $\iota$ and at its conjugate $\bar\iota$, (a) gives test forms $\Xi_\iota$, $\Xi'_\iota$ for the twist
$\vartheta=\xi^j_\iota$, whose modulus is prime to $\ell$. Let $\varphi=\varphi_{p,\vartheta}$ and $\varphi_1=\varphi_{p,1}$. Since $\rho$ is real, the two bounds multiply to
\[
  \norm{\iota(c_0\bar c_0\rho_\iota^2)}\,\ell^{-2\sum_\tau s_\ell(\kappa(\tau))}\le\norm{\iota(\langle\Xi_\iota,\varphi\rangle\langle\varphi,\Xi'_\iota\rangle)},
\]
and the right side is nonzero. \emph{Four factors.} With $\mathrm{pr}$ the orthogonal projection to $\C\varphi$, $\langle\mathrm{pr}\,\Xi,\mathrm{pr}\,\Xi'\rangle=\langle\Xi,\varphi\rangle\langle\varphi,\Xi'\rangle/\norm\varphi^2$. By \cref{prop:norm-L-value}(c), up to the integer power $\Nm Q^{2z-1}$, the
inverse ratio is $\norm{\varphi_1}^2/\norm\varphi^2$, so
\[
  \frac{\Nm Q^{2z-1}}{\varrho_p(\vartheta)}=\norm{\varphi_1}^2\cdot\langle\mathrm{pr}\,\Xi_\iota,\mathrm{pr}\,\Xi'_\iota\rangle\cdot\rho_\iota^{-2}\cdot\frac{\rho_\iota^2}{\langle\Xi_\iota,\varphi\rangle\langle\varphi,\Xi'_\iota\rangle}.
\]
The power of $\Nm Q$ is an integer, of norm at most one at $\iota$, so it suffices to bound the height of the right side, and heights add (\cref{lem:height-calculus}(b)). The first factor has height at most $\mathrm{budget}-\sum_\tau\sinf(\kappa(\tau))$
by \cref{prop:algebraic-parts}(c). The second has height at most $\mathrm{budget}$: by the regularity of the family there are $\beta_\ell$ with $\sum_{\ell\in T}\beta_\ell\le\mathrm{budget}$ such that the product of the projections of two test forms to the line of $\varphi$,
which is the line of the lift for the data of $\varphi$, has norm at most $e^{\beta_\ell}$ at $\iota$ (\cref{def:regular-family}; this is the condition that \cref{prop:algebraic-parts}(d) reduces to the denominator of the line), and
\cref{lem:height-calculus}(d) applies with the multiplier $1$. The third has height at most $2x_1$. For the fourth take the
multiplier $c_0\bar c_0$, with $\abs{\sigma(c_0\bar c_0)}\le e^{2\,\mathrm{budget}}$, and the exponents $2\sum_\tau s_\ell(\kappa(\tau))\log\ell$ from the displayed bound; since $\sum_{\ell\in T}2\sum_\tau s_\ell(\kappa(\tau))\log\ell\le\sum_\tau\sfin(\kappa(\tau),\tau)$ for every finite set
$T$ of primes (\cref{prop:gains}(b)), it has height at most $2\,\mathrm{budget}+\sum_\tau\sfin(\kappa(\tau),\tau)$ by \cref{lem:height-calculus}(d). The sum is
\[
  4\,\mathrm{budget}+2x_1-\sum_\tau\bigl(\sinf(\kappa(\tau))-\sfin(\kappa(\tau),\tau)\bigr)\le6\,\mathrm{budget}-\hdir,
\]
as $x_1\le\mathrm{budget}$.

(c) \emph{The expansion.} $\Gamma_j(\vartheta)$ is the product over the three exchange pairs $(\nu_i,z_i)$, $i=\mathrm{none},+1,-1$, of $\prod_{w\in M\cup Q}q_w^{z_i^2}\prod_{z'\le z_i}\abs{L(z',(\nu_i\vartheta^{s_i})^{-1})}^2$ with $s_i=\pm1$ (\cref{ss:three-exchanges}). By the last identity of
\cref{prop:norm-L-value}(c) for each of them, $\Gamma_j(\vartheta)=\Gamma_j(1)\Nm Q^{\sum_iz_i^2}\bigl(\prod_i\prod_{z'\le z_i}\varrho_{(\nu_i,z')}(\vartheta,s_i)\bigr)^2$. \emph{The pairs.} The pair $(\nu_j,z_*)$ of the $j$-th lift has the point
$z_*=7(m/2)+k/2$, and for $7(m/2)<z'\le z_*$ the pair $(\nu_j,z')$ is a main pair for $j$: these are $k/2$ ratios with $s=1$. All the pairs $(\nu_i,z')$ are ramified, their tame parts being nontrivial exactly at the chosen
places; the remaining factors are the $7m/2$ ratios of $(\nu_j,z')$ with $z'\le7(m/2)$ and those of the two flat pairs at the points $m$ and $m/2$, together $5m$. The exponent, the pairs and the signs do not depend on $\vartheta$.
\emph{The height.} The inverse of $\Gamma_j(\xi^j_\iota)/\Gamma_j(1)$ is $\Nm Q^{-e}$ times the inverse squares of these ratios. A main ratio has inverse of height at most $6\,\mathrm{budget}-\hdir$ by (b), and a ramified one at most $x_1$ by the
small ratios; the squares of the products have height at most $2\bigl(\frac k2(6\,\mathrm{budget}-\hdir)+5mx_1\bigr)=10mx_1+k(6\,\mathrm{budget}-\hdir)$ (\cref{lem:height-calculus}(b)). Multiplying by an integer power of $\Nm Q$, which is prime to the
prime of $\iota$, keeps the bound (\cref{lem:height-calculus}(c)).
\end{proof}

\section{The cost of one lift and the proof of Theorem C}\label{sec:theorem-C}

This section assembles the lower bound. The cost of one lift, the height of $Z_j(1)/Z_j(\xi^j_\iota)$, is bounded through the comparison operator for a family of twists
with few congruences (\cref{thm:cost-one-lift}); the existence of such a family is the subject of \cref{part:congruences}. With the factorisation of the chain volume, the
auxiliary forms and \cref{thm:twist-for-each-prime}, this proves Theorem~\ref{thm:C}.

\subsection{Families of twists}\label{ss:twist-families}
A family of twists indexed by the prime places $\iota\colon\C\simeq\bar\Q_\ell$ (\cref{def:prime-iso}) assigns an $m$-fold twist $\xi_\iota$ to each $\iota$. For a pair $p=(\nu,z)$, a tame $\vartheta$ and a sign $s$, write
$\varrho_p(\vartheta,s)=\abs{L(z,(\nu\vartheta^s)^{-1})}/\abs{L(z,\nu^{-1})}$, both $L$-functions without the factors at the chosen places and their conjugates, the numerator also without $Q$. Numbers $e_\ell\ge0$ are \emph{negligible with
exponent $C$} if $\sum_{\ell\in T}e_\ell\log\ell\le x^C$ for every finite set of primes. The \emph{denominator budget} is $\mathrm{budget}=fa\log^3b/(mk)$.
\lean{New.Data.Twist.toAutChar_one, New.Data.Twist.Q_one, New.Data.MFoldTwist.toTwist_one, New.Data.toAutChar_one_and_toTwist_one_and_Q_one, New.Data.CriticalPair.ratio, New.Data.RankOneIndex, New.Data.goodLift, New.Data.CriticalPair.IsRamified, New.Data.CriticalPair.IsMainPair, New.Data.CriticalPair.IsMainPair.isRamified, New.Data.denominatorBudget, New.Data.ClearsProjection, New.Data.HasDenominatorsLe, New.Data.IsDenominatorBound, New.Data.IsNegligible, New.Data.HasSmallRatios, New.Data.IsRegularFamily}

\begin{definition}[Small ratios, regular families]\label{def:small-ratios}\label{def:regular-family}
A family $\xi_\iota$ \emph{has small ratios} if $\Nm Q(\xi_\iota)$ is prime to the prime of $\iota$ and, for $1\le j\le m$, every ramified pair $p$ and $s=\pm1$, the family of the inverse ratios $\varrho_p(\xi^j_\iota,s)^{-1}$ has height at
most $x_1$. It is \emph{regular} if moreover, for $1\le j\le m$, there are reals $\beta_\ell$ with $\sum_{\ell\in T}\beta_\ell\le\mathrm{budget}$ for every finite set of primes such that at every $\iota$ over $\ell$ the projection to the space of
lifts for $\xi^j_\iota$ has denominator at most $e^{\beta_\ell}$ and, for every main pair $p$ for $j$, the inner product of the projections of two test forms to the line of $\varphi_{p,\xi^j_\iota}$ has norm at most $e^{\beta_\ell}$ at $\iota$
(\cref{ss:false-lifts}).
\end{definition}

\begin{theorem}[Twists with few congruences]\label{thm:regular-family}
Every admissible datum has a regular family of $m$-fold twists.
\end{theorem}
\lean{New.exists_isRegularFamily, New.Selmer.exists_mFoldTwist_hasDenominatorsLe}

\begin{proof}
This is proved in \cref{part:congruences}, at the end of \cref{sec:fit}: for each $\ell$ and $\iota$ a Selmer group argument produces an $m$-fold twist whose first $m$ powers have
few congruences, and the denominators summed over $\ell$ stay within the budget.
\end{proof}

\subsection{The cost of one lift}\label{ss:cost-one-lift}
Fix $1\le j\le m$. For a twist $\vartheta$ let $\Theta_\vartheta$ be the lift of the good forms on $W_j$ (\cref{ss:norm-one-lift}), $Z_j(\vartheta)=\det(\Theta_\vartheta^*\Theta_\vartheta)$ its Gram determinant, $\mathcal Z_\vartheta$ its range, the space of lifts, and
$\mathrm{pr}$ the orthogonal projection to $\mathcal Z_\vartheta$. For the comparison operators $U_\vartheta$ of \cref{thm:comparison-operator} put $\Delta(\vartheta)=\det(\mathrm{pr}\,U_\vartheta|_{\mathcal Z_\vartheta})$ and $A=fmb\log^2b$. The $j$-th power of the trivial
$m$-fold twist is the trivial tame character, so $Z_j(1)$ is the untwisted determinant.

\begin{lemma}[Compressions of the comparison operator]\label{lem:compression}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For an injective linear map $u$ of finite-dimensional inner product spaces, the projection $\mathrm{pr}$ to its range and an operator $T$, $\det(\mathrm{pr}\,T|_{\operatorname{im}u})\det(u^*u)=\det(u^*Tu)$.
\item $\Theta_\vartheta$ is injective, $\dim\mathcal Z_\vartheta=\dimT$, and $Z_j(\vartheta)\Delta(\vartheta)=C\rho_\vartheta^{\dimT}$ with $C\ne0$ independent of $\vartheta$; in particular $\Delta(\vartheta)\ne0$.
\item $\abs{\sigma\Delta(1)}\le e^{3A\dimT}$ for every automorphism $\sigma$ of $\C$.
\item Let $\iota$ lie over $\ell\nmid\Nm Q(\vartheta)$, and let an operator $\Lambda$ on $\mathcal Z_\vartheta$ with $\abs{\iota\det\Lambda}\ge e^{-\dimT r\beta}$ make $\Lambda(\mathrm{pr}\,y)$ integral at $\iota$ for every integral $y$ orthogonal to the false lifts.
Then $\abs{\iota\Delta(\vartheta)}\le e^{\dimT r\beta}$.
\end{enumerate}
\end{lemma}
\lean{New.Data.mFoldTwist_one_pow}

\begin{proof}
(a) $u^*$ kills the orthogonal complement of the range, so $u^*\mathrm{pr}=u^*$ and $u^*u\,(u^{-1}\mathrm{pr}\,Tu)=u^*Tu$, where $u^{-1}$ is the inverse of $u$ onto its range; take determinants.

(b) Injectivity is \cref{thm:norm-one-lift}(a), and the good forms have dimension $\dimT$ (\cref{thm:equal-multiplicities}). By (a) with $u=\Theta_\vartheta$ and $T=U_\vartheta$, and by \cref{thm:comparison-operator}(a),
$Z_j(\vartheta)\Delta(\vartheta)=\det(\Theta_\vartheta^*U_\vartheta\Theta_\vartheta)=\det(\rho_\vartheta U^\circ)=\rho_\vartheta^{\dimT}\det U^\circ$, and $C=\det U^\circ>0$ as $U^\circ$ is positive definite and independent of $\vartheta$. Since $\rho_\vartheta\ne0$ and $Z_j(\vartheta)>0$, $\Delta(\vartheta)\ne0$.

(c) The lifts lie in the image of the idempotent $e_0$ of the good forms and are killed by $H_w(X_*)$ at every split $w$ off the level (\cref{thm:norm-one-lift}(d)), so \cref{prop:point-forms}(c) applies to $Z=\mathcal Z_1$. Let $z\ne0$ be an eigenvector
of $\mathrm{pr}\,U_1$ on $\mathcal Z_1$ with eigenvalue $\lambda$. The form $U_1z$ is orthogonal to the false lifts (\cref{thm:comparison-operator}(b)), so at every $\sigma$
\[
  \abs{\sigma\lambda}^2\norm z_\sigma^2=\norm{\mathrm{pr}\,U_1z}_\sigma^2\le\norm{U_1z}_\sigma^2\le e^{6A}\norm z_\sigma^2,
\]
the last step by \cref{thm:comparison-operator}(d), where $U_1$ multiplies squared norms by at most $e^{6A}$. As $\norm z_\sigma>0$ (\cref{lem:hecke-adjoint}(d)), $\abs{\sigma\lambda}\le e^{3A}$, and $\sigma\Delta(1)$ is the product of the $\dimT$ numbers $\sigma\lambda$, eigenvalues counted with
multiplicity.

(d) The operator $\Lambda\,\mathrm{pr}\,U_\vartheta$ maps the integral lifts to integral lifts: for an integral lift $z$, $U_\vartheta z$ is integral (\cref{thm:comparison-operator}(c), as $\ell\nmid\Nm Q$) and orthogonal to the false lifts. Let $z$ be an
eigenvector with eigenvalue $\mu$, scaled to valuation $0$ at $\iota$: $z$ is integral and $\alpha z$ is integral only if $\abs{\iota\alpha}\le1$ (divide by a coordinate of least valuation at representatives integral above $\ell$). Then
$\mu z$ is integral, so $\abs{\iota\mu}\le1$, and $\abs{\iota\det(\Lambda\,\mathrm{pr}\,U_\vartheta)}\le1$. Dividing by $\abs{\iota\det\Lambda}\ge e^{-\dimT r\beta}$ gives the claim.
\end{proof}

\begin{theorem}[The cost of one lift]\label{thm:cost-one-lift}
Let $\xi_\iota$ be a regular family and $1\le j\le m$. The family $Z_j(1)/Z_j(\xi^j_\iota)$ has height at most $\dimT\,k(\log b\cdot\mathrm{budget}-\hdir)=\dimT\bigl(fa\log^4b/m-k\,\hdir\bigr)$.
\end{theorem}
\lean{New.Data.exists_hasSmallRatios_heightLe_liftDeterminant_div}

\begin{proof}
\emph{The factorisation.} By \cref{lem:compression}(b) at $\vartheta$ and at $1$, where $\rho_1=1$,
\[
  \frac{Z_j(1)}{Z_j(\vartheta)}=\frac{\Delta(\vartheta)}{\Delta(1)}\,\rho_\vartheta^{-\dimT}.
\]
\emph{The first factor.} Let $\vartheta=\xi^j_\iota$ and let $\beta_\ell$ be the reals of the regular family, $\sum_{\ell\in T}\beta_\ell\le\mathrm{budget}$ for every finite set $T$ of primes. The modulus of $\xi_\iota$ is prime to the prime $\ell$ of $\iota$, and
the projection to the lifts for $\xi^j_\iota$ has denominator at most $e^{\beta_\ell}$ at $\iota$; by \cref{lem:compression}(d), $\abs{\iota\Delta(\xi^j_\iota)}\le e^{\dimT r\beta_\ell}$. Take $H=\Delta(1)\ne0$ as a common multiplier: by \cref{lem:compression}(c)
$\abs{\sigma H}\le e^{3A\dimT}$, and $\norm{H\cdot\Delta(\xi^j_\iota)/\Delta(1)}_\iota=\abs{\iota\Delta(\xi^j_\iota)}\le e^{\dimT r\beta_\ell}$. By \cref{lem:height-calculus}(d) the family $\Delta(\xi^j_\iota)/\Delta(1)$ has height at most $\dimT(3A+r\,\mathrm{budget})$.
\emph{The second factor.} By \cref{thm:twisted-value-heights}(c) the family $\rho_{\xi^j_\iota}^{-1}=\Gamma_j(1)/\Gamma_j(\xi^j_\iota)$ has height at most $10mx_1+k(6\,\mathrm{budget}-\hdir)$, so its $\dimT$-th power has height at most $\dimT(10mx_1+k(6\,\mathrm{budget}-\hdir))$
(\cref{lem:height-calculus}(b)).
\emph{The sum.} Heights add, so $Z_j(1)/Z_j(\xi^j_\iota)$ has height at most $\dimT(3A+r\,\mathrm{budget}+10mx_1+6k\,\mathrm{budget}-k\,\hdir)$. By the sizes of the data (\cref{prop:sizes,rem:magnitudes}),
\[
  3A+r\,\mathrm{budget}+10mx_1+6k\,\mathrm{budget}\le k\log b\cdot\mathrm{budget}=fa\log^4b/m:
\]
indeed $r\le2k$, so $r\,\mathrm{budget}+6k\,\mathrm{budget}\le8k\,\mathrm{budget}$, which is small against $k\log b\cdot\mathrm{budget}$; $3A=3fmb\log^2b$ is small against $fa\log^4b/m=fxb\log^4b/m$ because $m^2\le4x$; and $10mx_1$ is small against
$fa\log^4b/m$ because $a/x_1\ge x^{999}$.
\end{proof}

\subsection{The chain volume}\label{ss:chain-volume}

\begin{proposition}[The inverse ratio]\label{prop:inverse-ratio}
Let $\xi_\iota$ have small ratios, and let each family $Z_j(1)/Z_j(\xi^j_\iota)$, $1\le j\le m$, have height at most $\dimT(fa\log^4b/m-k\,\hdir)$. Then $Z(1)/Z(\xi_\iota)$ has height at most
$\dimT(b+fa\log^4b-\hmain)$.
\end{proposition}
\lean{New.Data.exists_chainDeterminant_one_div_eq, New.Data.heightLe_chainDeterminant_one_div}

\begin{proof}
By \cref{thm:factorisation}, inverted,
\[
  \frac{Z(1)}{Z(\xi_\iota)}=s(\xi_\iota)^{-\dimT}\prod_{j=1}^m\frac{Z_j(1)}{Z_j(\xi^j_\iota)},\qquad s(\vartheta)=(\Nm Q)^{e/2}\prod_{1\le i<j\le m}\varrho_{i,j}(\vartheta),
\]
with $e$ independent of $\vartheta$. Each $\varrho_{i,j}$ is a product of $t$ ratios of Hecke values of a ramified pair (\cref{prop:moduli}(c)), whose inverses have height at most $x_1$ by the small ratios, and the power of $\Nm Q$,
prime to the prime of $\iota$, costs nothing (\cref{lem:height-calculus}(c)); so $s(\xi_\iota)^{-1}$ has height at most $m^2tx_1$ (\cref{thm:factorisation}), and $m^2tx_1\le b$ by \cref{prop:sizes}. Its $\dimT$-th power has height at most $\dimT b$. The $m$
bounds for the single lifts add up to $\dimT(fa\log^4b-mk\,\hdir)$, and $mk\,\hdir=\hmain$. Heights add under products (\cref{lem:height-calculus}(b)).
\end{proof}

\subsection{Proof of Theorem C}\label{ss:proof-C}

\begin{lemma}[The cost of the completion]\label{lem:completion-cost}
If $n\ge(1-4/b^2)\dimT$ and $\dimT=n+n'$, then $n'(2x_1^2b^2+b)\le\dimT b$.
\end{lemma}
\lean{New.Data.mul_completion_cost_le}

\begin{proof}
$n'\le4\dimT/b^2$, so $n'(2x_1^2b^2+b)\le4\dimT(2x_1^2+b^{-1})\le\dimT b$, because $4(2x_1^2+b^{-1})\le b$: by \cref{prop:sizes}, $\log x_1\le(\log b)^{1/6}$, so $x_1^2$ is small against $b$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:C}}]
Let $y_1,\dots,y_n$ be independent target forms with $n\ge(1-4/b^2)\dimT$, of index at most $\delta$ and covolume at most $c$ in the twisted lattice $L_{\mathcal T}$ (\cref{def:twisted-lattice}).

\emph{The twists.} By \cref{thm:regular-family} there is a regular family $\xi_\iota$; it has small ratios, and the modulus of $\xi_\iota$ is prime to the prime of $\iota$, so $\xi_\iota$ is allowed at that prime. By \cref{thm:cost-one-lift} each family
$Z_j(1)/Z_j(\xi^j_\iota)$ has height at most $\dimT(fa\log^4b/m-k\,\hdir)$, and by \cref{prop:inverse-ratio} the family $Z(1)/Z(\xi_\iota)$ has height at most $b_{\rm vol}=\dimT(b+fa\log^4b-\hmain)$.

\emph{The completion.} By \cref{thm:auxiliary-forms} the target is spanned by forms auxiliary for scalars $\gamma(\vartheta)\ne0$; since $y$ is independent, it can be completed to a basis by auxiliary forms $z_1,\dots,z_{n'}$, $n+n'=\dimT$. By the definition of
auxiliary forms, $\gamma(\vartheta)\Theta_\vartheta z_i$ is integral at every $\iota$ over a prime not dividing $\Nm Q(\vartheta)$, which is condition (ii) of \cref{thm:twist-for-each-prime}, and every conjugate of $\Theta_1z_i$ has squared norm at most
$e^{b_{\rm short}}$, $b_{\rm short}=2x_1^2b^2$, which is (iii). By \cref{thm:auxiliary-forms} the family $\abs{\gamma(\xi_\iota)}^{-1}$ has height at most $m^2tx_1$, so $\abs{\gamma(\xi_\iota)}^{-2}$ has height at most $b_{\rm den}=2m^2tx_1\le b$.

\emph{The lattice.} The maps $\Theta_\vartheta$ are injective (\cref{prop:theta-triangle}(d)). \Cref{thm:twist-for-each-prime} with the twists $\xi_\iota$ gives
\[
  c+2\delta+n'(2x_1^2b^2+b)+\dimT(b+fa\log^4b-\hmain)\ge0.
\]
By \cref{lem:completion-cost} the completion costs at most $\dimT b$, and $b\le fa\log^4b$. Hence $c+2\delta\ge\dimT(\hmain-fa\log^4b-2b)\ge\dimT(\hmain-3fa\log^4b)$.
\end{proof}

\RPpart{part:congruences}{The lower bound: congruences}
\section{Galois representations of lifts}\label{sec:galois-lifts}

Part~\ref{part:lower} reduced Theorem~\ref{thm:C} to the existence of a regular family of twists (\cref{thm:regular-family}): for each prime place $\iota$ over $\ell$, an $m$-fold twist
$\xi_\iota$ whose powers have few congruences, in the sense that the denominators of the projections to the lifts are small, and whose inverse ratios of Hecke values are
barely divisible by $\ell$. This part constructs such twists. Congruences between a lift and forms orthogonal to the lifts produce, by Ribet's method, Selmer classes
in the Galois representations attached to the lifts (\cref{sec:ribet,sec:denominators}); the local conditions above $\ell$ cost a bounded loss
(\cref{sec:local-loss,sec:crystalline}); and a twist ramified at new auxiliary primes makes all these Selmer groups short and keeps the ratios of Hecke values
barely divisible (\cref{sec:selmer,sec:twisting}). \Cref{sec:fit} assembles the pieces. That denominators of projections to theta lifts give Selmer classes, and that twisting lowers Selmer ranks, is known in other settings \cite{Prasanna2006,Klosin2009,MazurRubin2010}; here the bounds are needed for all primes $\ell$ at once, summed with weights $\log\ell$.

This section describes the Galois representations that occur: those attached to the eigenforms in a space of lifts are, on traces, a twisted \emph{main summand},
independent of the twist, plus a string of powers of the inverse cyclotomic character.

\subsection{Conjugate self-dual representations}\label{ss:conj-self-dual}
Fix a prime $\ell$ and an isomorphism $\iota\colon\C\simeq\bar\Q_\ell$. Let $G=\Gal(\Omega/E)$ for the field $E$ of the data, $c$ the complex conjugation, $g^c=cgc$, and $\mathrm{cyc}$ the $\ell$-adic cyclotomic
character. The \emph{bad places} are the places of $E$ dividing $\ell p_0p_1N$. The \emph{avatar} $\vartheta^{-1}_\ell$ of a tame character $\vartheta$ is the $\ell$-adic Galois character of the base change of $\vartheta^{-1}$ to $E$,
through $\iota$. A continuous representation $R\colon G\to\GL_n(\bar\Q_\ell)$ is \emph{conjugate self-dual of twist $1-t$} if its trace form on the span of its image is nondegenerate and
$\operatorname{tr}R(g^c)=\mathrm{cyc}(g)^{1-t}\operatorname{tr}R(g^{-1})$ for all $g$; it is \emph{of level $S$} with jumps $J$ if moreover, at every place $v$ outside $S$ or above $\ell p_0p_1$, it is trivial on inertia near $1$
(potentially crystalline above $\ell$), has the Hodge--Tate jumps $J(\sigma)$ at the embeddings $\sigma$ over $v$, and is unramified (crystalline above $\ell$) if $v\nmid p_0p_1$.
\lean{New.Data.algebraMap_mem_cycloField, New.Selmer.AbsGal, New.Selmer.placesAboveM, New.Selmer.badPlaces, New.Selmer.placesDividing_union_subset_badPlaces, New.Data.IsChosen.mem_placesAboveM, New.Selmer.star_mem_placesAboveM, New.Selmer.norm_natCast_le_norm_sub_of_pow_eq_one, New.Selmer.continuous_cyclotomicInv, New.Selmer.cyclotomicInv_frob, New.Data.TameChar.invAvatar, New.Selmer.avatar_conjGal_mul_frob, New.Selmer.avatar_conjGal_mul_avatar, New.Selmer.isLabelledAt_avatar, New.Data.TameChar.tamePart_eq_one_of_isChosen, New.Data.isChosen_levelPlaces_chosenPlace, New.Selmer.isChosen_chosenPlace, New.Selmer.IsConjSelfDual, New.Selmer.twistError, New.Selmer.selmerCocycles, New.Selmer.IsTwistedLattice, New.Selmer.IsTwistedLattice.cyclotomicChar_eq_one, New.Selmer.HasTwistedLattice, New.Selmer.crystallineSelmerLength, New.Selmer.HasDivisibleSelmerLengthLe, New.Selmer.length_selmerCocycles_le_crystallineSelmerLength, New.Selmer.HasDivisibleSelmerLengthLe.hasTwistedLattice, New.Selmer.HasDivisibleSelmerLengthLe.mono, New.Selmer.IsConjSelfDualOfLevel, New.Selmer.IsMainSummandLike, New.Selmer.IsMainSummandLike.eventually_span_eq_top_and_exists_eq_smul_one, New.Selmer.IsMainSummandLike.eventually_eq_bot_or_eq_top, New.Selmer.IsMainSummandLike.eventually_lattice_unique, New.Selmer.normalizingAvatar, New.Selmer.normalizingAvatar_eq_of_isFrob_inv, New.Selmer.normalisedRep, New.Selmer.scaledTypePoly, New.Selmer.IsLiftSetting, New.Selmer.typeProjection, New.Selmer.HasLiftTrace, New.Selmer.IsMainSummand, New.Selmer.IsRepOfType, New.Selmer.IsLiftSetting.card_le, New.Selmer.IsLiftSetting.isChosen_chosenPlace, New.Selmer.IsLiftSetting.isSymmetric_typeProjection, New.Selmer.IsLiftSetting.typeProjection_eq_self_of_mem_range, New.Selmer.IsLiftSetting.range_typeProjection_mem_invtSubmodule, New.Selmer.frequently_isSplit_notMem_places}
We record the elementary facts about these notions that the later sections use. For a character $a$ of $[\U(1)]$ of weight $e$ and tame part $\psi$ trivial off the chosen places, and integers $k$, $j$, the
\emph{avatar} of the algebraic Hecke character $y\mapsto a(y/\bar y)\upsilon(y)^{-k}\abs y^{j-k/2}$ is its $\ell$-adic Galois character through $\iota$ (\cref{thm:B-galois}(a) in rank one); $\upsilon$ is the splitting character
(\cref{thm:B-splitting-character}). A matrix representation $u$ over the ring of integers $\OO$ of a finite extension of $\Q_\ell$ is a \emph{lattice} in $R$ if $R$ is conjugate over $\bar\Q_\ell$ to $u$ read in $\bar\Q_\ell$. A
\emph{coefficient ring} is the ring of integers of a finite Galois extension of $\Q_\ell$, and \emph{all large} coefficient rings are those containing a given one.

\begin{lemma}[Bad places, avatars and lattices]\label{lem:avatars}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The places above $\ell$ and above $p_0p_1$ are bad. A chosen place lies above $p_0$ or $p_1$, and so does its conjugate; the tame part of a tame character is trivial at the chosen places. Every set of places
above $p_0p_1$ has at most $4f$ elements, and some chosen place not above $\ell$ has residue field of order $p_0$ or $p_1$.
\item At a Frobenius element $g$ at a place $w\nmid\ell$ the inverse cyclotomic character takes the value $q_w$. Two distinct $N$-th roots of unity in $\bar\Q_\ell$ have distance at least $\abs N_\ell$.
\item The avatar $\mu$ of $a(y/\bar y)\upsilon(y)^{-k}\abs y^{j-k/2}$ satisfies $\mu(g^c)\mu(g)=\mathrm{cyc}(g)^{2j-k}$ for all $g$. At a split place $w$ where $\psi$ is trivial at $\bar w$, inertia acts on $\mu$ through the element of the
residue field that names $\psi_w$: an element of tame exponent $i$ is killed by $X-\iota(T^i(\text{name}))$, $T$ the faithful character of the algebraic closure of the residue field.
\item A lattice $u$ in $R$ has the traces and determinants of $R$, is continuous if $R$ is, and is trivial where $R$ is.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A prime ideal containing one factor of $\ell p_0p_1N$ contains the product. The chosen places divide $\pi_M$, an integer of $K$ with $\pi_M\bar\pi_M=p_0p_1$, so they lie above $p_0$ or $p_1$; the conjugates of places
above $p_i$ lie above $p_i$. The places of the modulus of a tame character are not chosen, and its tame part is trivial off its modulus. Over each $p_i$ there are $f$ chosen places, and a place above $p_i$ is chosen or the
conjugate of a chosen one, so there are at most $2\cdot2f$ places above $p_0p_1$. A place above both primes would have residue fields of two characteristics; so for $p_i\ne\ell$ a chosen place above $p_i$ is not above $\ell$,
and its residue field has $p_i$ elements: $q_1d\mid p_i-1$ (\cref{prop:sizes}) and $E\subseteq\Q(\zeta_{q_1d})$ (\cref{prop:field-E}(a)), so $p_i$ splits completely in $E$.

(b) The cyclotomic character at a geometric Frobenius at $w\nmid\ell$ is $q_w^{-1}$. If $\zeta\ne\zeta'$ are $N$-th roots of unity, $\prod_{\eta\ne1}(1-\eta)=N$ over the $N$-th roots of unity $\eta$, and every factor has absolute value at
most $1$, so $\abs{1-\zeta'/\zeta}\ge\abs N$.

(c) Both sides are continuous characters, so by Chebotarev density (\cref{thm:B-classfield}(d)) it suffices to check them at Frobenius elements at places $w\nmid\ell$ where $\psi$ is trivial at $w$ and $\bar w$. There
$g^c$ is a Frobenius element at $\bar w$, the avatar at a Frobenius element is $\iota$ of the value of the Hecke character at a uniformiser, and in the product of the values at $\bar w$ and at $w$ the factors of the base
change of $a$ and of $\upsilon$ cancel ($a$ is a character of $\U(1)$ and $\upsilon(\bar y)=\upsilon(y)^{-1}$), leaving $\abs{\varpi_w\bar\varpi_w}^{j-k/2}$ at the two places, which is $q_w^{-(2j-k)}=\mathrm{cyc}(g)^{2j-k}$ by (b). For the
inertia statement, an element $s$ of tame exponent $y$ is the Artin image of a local unit $x$ (local class field theory with the roots of unity of order $5040$ in $E$, \cref{thm:B-classfield}), so it acts by the value of the
character at $x$, which is $\psi_w$ at the residue of $x$; this value is $T^y$ of the name of $\psi_w$.

(d) Some injective $\OO$-algebra map from the matrices over $\OO$ to the matrices over $\bar\Q_\ell$, an inclusion of the entries followed by a conjugation, carries $u(g)$ to $R(g)$ and preserves traces and determinants; it is
continuous and injective.
\end{proof}

\begin{definition}[Main summand]\label{def:main-summand}
Let $1\le r\le\mathrm{r}$ (the rank of the data) and $t\le\mathrm t=5\mathrm r$. Jumps $J(\sigma)$, multisets of integers indexed by the complex embeddings, are \emph{main summand weights} for $(r,t)$ if, for one $j\le m$, every jump $u$
at $\sigma$ is \emph{low}, $\Delta/4\le\abs u\le2m\Delta$, or \emph{high}, $\abs{\epsilon_\sigma u+w_j(\sigma)}\le\mathrm t$ with $\epsilon_\sigma=\pm1$ the sign of $\sigma$ relative to the CM type and $w_j$ the weight of the $j$-th lift; at
most $rm/k$ jumps at $\sigma$ have $\abs u\le2(\Delta/2)^2$; and at most $r$ jumps at $\sigma$ and $\bar\sigma$ together are negative. A representation $R$ of rank $r$ is \emph{like a main summand} if it is conjugate self-dual of
level $\emptyset$ with main summand weights and, in addition: at the places above $p_0p_1$ prime to $\ell$ a power prime to the place kills the image of inertia, and for one inertia element $\gamma$ the determinants
$\det(R\gamma-1)$ and $\det(R(\gamma^c)^{-1}-1)$ have valuation at most $r\,v_\ell(n_{\rm ch})$, $n_{\rm ch}$ the order of $\prod_w\GL_{\mathrm r\mathrm t}(\F_w)$ over the chosen places; over all large coefficient rings the image of a
lattice spans all matrices and contains a scalar at an element of cyclotomic character $p_i^r$; and some inertia element above $p_0p_1$ acts by a scalar $y$ with $y^{\ell^aj}-1$ a unit for all $a$ and $1\le j\le4r+2$.
\end{definition}

\begin{proposition}[Main summands]\label{prop:main-summands}
A representation like a main summand is residually absolutely irreducible over all large coefficient rings, and its stable lattice is unique up to scalars.
\end{proposition}

\begin{proof}
\emph{Irreducibility.} Let $\OO$ be large, $u$ a lattice in $R$ over $\OO$ and $f\colon\OO\to k$ a ring map to a field. The image of $u$ spans all matrices over $\OO$ (\cref{def:main-summand}), so the images $f(u(g))$ span all matrices
over $k$, and a subspace of $k^n$ stable under them is stable under all matrices, hence $0$ or $k^n$. \emph{Uniqueness of the lattice.} Let $u$, $u'$ be the matrices of $R$ over $\OO$ in the bases $Q$, $Q'$, and $B=Q^{-1}Q'$, so that
$Bu'(g)B^{-1}=u(g)$. Multiply $B$ by a scalar so that $L=B\OO^n\subseteq\OO^n$ and $L\not\subseteq\varpi\OO^n$, $\varpi$ a uniformiser. Then $L$ is stable under the $u(g)$, so its image in $(\OO/\varpi)^n$ is a nonzero stable subspace,
which by irreducibility is everything; by Nakayama's lemma $L=\OO^n$, so the scaled $B$ lies in $\GL_n(\OO)$: $Q'=\alpha Qk$ with a scalar $\alpha$ and $k\in\GL_n(\OO)$.
\end{proof}

\subsection{Representations of a type}\label{ss:rep-type}
A descent pair $O$ with labels $c=(c_i)$ at its chosen places is a \emph{lift setting} for a twist $\vartheta$ if its places are those of the data and of $\vartheta$, its tame part is $\omega^j\vartheta$ with $1\le j\le m$, the
rank $r_O$ and the difference of ranks $t_O$ are odd with $r_O\le\mathrm r$, $t_O\le\mathrm t$, each $c_i$ is a label of degree $r_O$ whose \emph{scaled} polynomial (roots multiplied by the name of $\psi_w^{-1}$) does not have the root
$1$, and over each prime $p_k$ one label is primitive with $r_O=\mathrm r$, or is $X-1$ with $r_O=1$. A representation is \emph{of type $c$} if it is conjugate self-dual of a given twist, jumps and level, and inertia at
the chosen places acts through the roots of the scaled labels. The \emph{normalised representation} of $R$ is its twist by the avatar of the inverse of the character of $W$, of weight $-r_O$.
\lean{New.Selmer.not_isRoot_one_scaleRoots_inv, New.Selmer.isLiftSetting_descentPair, New.Selmer.isLiftSetting_mainPair, New.Selmer.trivialLift_mem_range_typeProjection, New.Selmer.levelPrime_pow_sub_one_dvd_chosenGroupOrder, New.Selmer.ellVal_levelPrime_pow_sub_one_le, New.Selmer.card_le_of_subset_placesAboveM, New.Selmer.exists_chosen_notMem_placesDividing, New.Selmer.IsLatticeIn.exists_algHom, New.Selmer.IsLatticeIn.continuous, New.Selmer.IsLatticeIn.eq_one, New.Selmer.IsLatticeIn.trace_eq, New.Selmer.coeff_zero_mul_coeff_star, New.Selmer.isConjSelfDual_of_attached, New.Selmer.isTraceNondeg_transpose_inv, New.Selmer.count_jumps_comp_star, New.Selmer.isFiniteTypeAt_and_hasJumpsAt_of_conjPlace, New.Selmer.prod_aroots_dvd_prod_aroots_scaleRoots_comp, New.Selmer.IsRepOfType.twist_avatar, New.Selmer.isRepOfType_of_hasProductLabel}
\lean{New.Selmer.hasParahoricType_chosenGLRep, New.Selmer.coe_asAlgebraHom_chosenGLRep_apply, New.Selmer.componentOn_places_eq_self, New.Selmer.toSmoothForm_mem_levelSpace_componentOn, New.Selmer.toSmoothForm_typeProjection, New.Selmer.chosenGroupOrder_nsmul_typeProjection_mem_ellIntegralForms, New.Selmer.notMem_and_star_notMem_range_union_places, New.Selmer.normalisedJumps, New.Selmer.normalisedJumps_eq_map_hcParameter, New.Selmer.normalisedJumps_eq_range_add_map, New.Selmer.apply_ofSplitPlace_eq_formTranslation, New.Selmer.hasProductLabel_of_tupleIdem_apply_ne_zero, New.Selmer.hasTwistParahoricType_levelSpace, New.Selmer.toSmoothForm_mem_levelSpace_repOff, New.Selmer.exists_mem_levelSpace_chosenGLRep_map_eq, New.Selmer.translationAtPlaces, New.Selmer.IsFormOfType, New.Selmer.IsFormOfType.isRepOfType_normalisedRep, New.Selmer.exists_baseLevel, New.Selmer.isRepOfType_normalisedRep, New.Selmer.IsFormOfType.isRepOfType_normalisedRep}
We use three facts about lift settings and types. A \emph{good tuple} of labels at the chosen places is a family of labels of degree $\mathrm r$ (monic, squarefree, nonzero at $0$) vanishing at no $q_2$-th root of unity, $q_2$ the
order of the residue characters $\omega$ at the chosen places, with one primitive label over each of $p_0$, $p_1$. The \emph{type projection} $e_c$ is the action on forms of the idempotent of the tuple $c$ in the group algebra of
$\prod_{w\in M}\GL_{r_O}(\F_w)$. The normalised jumps of $O$ are the jumps of the weight of the forms on $V$ minus the infinity type of the normalising character.

\begin{lemma}[Lift settings]\label{lem:lift-settings}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A good tuple $c$ forms a lift setting with the $j$-th descent pair, for every twist $\vartheta$ and $1\le j\le m$. For a main pair $p$ for $j$, the descent pair of the lift of $\nu\vartheta$ from $\U(1)$, with every label $X-1$, is a
lift setting for $\vartheta$, and the lift $\varphi_{X_{p,\vartheta}}$ lies in the range of its type projection.
\item For $1\le d\le\mathrm r\mathrm t$, $p_i^d-1$ divides $n_{\rm ch}$, so $v_\ell(p_i^d-1)\le v_\ell(n_{\rm ch})$.
\item For a lift setting, $e_c$ is self-adjoint and fixes its range, which is stable under the Hecke polynomials at the split places off the level; infinitely many split places are, with their conjugates, off the level.
\item Let $f$ be an eigenform of weight $\kappa$ on the definite unitary group of rank $n'$, $R$ attached to it, and let $f$ be spherical at the places off $S$, above $\ell$ or above $p_0p_1$, except the chosen places and their
conjugates, with a type at each chosen place induced from the label $c_i$ of degree $r$ and trivial characters on blocks. Then $R$ is of a type: conjugate self-dual of twist $1-n'$ and level $S$ with the jumps of $\kappa$, and
inertia at the chosen places acts through the roots of $c_i(X-1)^{n'-r}$.
\item Twisting a representation of a type by the avatar of $a(y/\bar y)\upsilon(y)^{-k'}\abs y^{j'-k'/2}$, with the tame part of $a$ trivial off the chosen places, gives a representation of a type of the same level, with twist
shifted by $2j'-k'$, jumps lowered by the infinity type, and the roots of the labels multiplied by the element naming the tame part of $a$ at the chosen place.
\item If $n'$ is even and $l=2\lambda$ fits $O$, the normalised jumps at $\sigma$ are $0,1,\dots,t_O-1$ and $\frac{t_O-1}2\mp(\lambda_c+\kappa')$, $c$ running over the basis of $W$, with the upper sign on the CM type; $-\kappa'$ is the weight of
the character of $O$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{Descent pairs.} The places of the $j$-th descent pair are those of the data and of $\vartheta$, its tame part is $\omega^j\vartheta$, and its ranks $\mathrm r$ and $\mathrm t$ are odd (\cref{prop:sizes}). The scaled label at $w$ has
the root $1$ only if a root of $c_w$ names $\omega^j$ at $w$, a root of unity of order dividing $q_2$, which a good label does not have; if $y$ is a unit that is not a root of $c$, then $1$ is not a root of $c$ with its roots
multiplied by $y^{-1}$. \emph{The lift from $\U(1)$.} There $W$ has rank $1$ and the difference of ranks is $2z-1$, both odd, and $1\le\mathrm r$, $2z-1\le\mathrm t$. The scaled label of $X-1$ has the root $1$ only if the tame part of $\nu$
is trivial at the place, and a main pair is ramified (\cref{def:critical-pair}, \cref{ss:twist-families}). The label $X-1$ belongs to the trivial character of $\GL_1$, so the type projection is the mean over
$\prod_{w\in M}\GL_1(\F_w)$, which fixes $\varphi_{X_{p,\vartheta}}$ (\cref{prop:norm-L-value}(b)).

(b) $p_i^d-1$ is the first factor of $\#\GL_d(\F_{p_i})=\prod_{e<d}(p_i^d-p_i^e)$, which divides $\#\GL_{\mathrm r\mathrm t}(\F_w)$ at a chosen place $w$ above $p_i$, and $n_{\rm ch}$ is a multiple of these orders.

(c) The idempotent is a central idempotent of the group algebra, hence self-adjoint (\cref{lem:hecke-adjoint}(b)) and the identity on its range. A group element acts by a root of unity times translation by a point that is $1$
at $w$ and $\bar w$, which commutes with the translations supported at $w$ and $\bar w$, hence with the Hecke polynomial. Places of prime norm split, there are infinitely many, and finitely many lie in the level or its conjugate.

(d) Off the chosen places this is \cref{thm:B-galois}(a) together with conjugate self-duality, proved in \cref{thm:attached}(a) below without using (d). At a place over a chosen place $w$ the type of $f$ is a product label at $w$,
so \cref{thm:B-galois}(c) gives finite type, the jumps and a polynomial built from the tame characters of the label, $c_i$ for the block of size $r$ and $X-1$ for the trivial blocks of total size $n'-r$, that kills inertia.
At the conjugate places these pass by conjugate duality: $R\circ(g\mapsto g^c)$ is conjugate to the twisted dual of $R$, both having nondegenerate trace forms and the same traces, conjugating an embedding replaces a jump $u$
by $n'-1-u$, and a polynomial killing $s$ at $\bar A$ kills $(s^c)^{-1}$ at $A$.

(e) Each local clause passes to the twist from the clause for $R$ and that for the character. The avatar is of finite type with the single jump minus the infinity type; off $p_0p_1$ the character is unramified,
neither the place nor its conjugate being chosen; and an inertia element $s$ acts on the avatar by $\varphi(u)$, $u$ the name of the tame part, and on $R$ through the values of $\varphi$ at the roots of $c_i$, so on the twist
through these values times $\varphi(u)$, as $\varphi(u)X-\varphi(ux)=\varphi(u)(X-\varphi(x))$. The twist of the cyclotomic exponent is \cref{lem:avatars}(c).

(f) The normalising character has exponent $r_O-r_-$ on the CM type and $r_-$ off it, $r_-$ the number of minus signs of $W$, and entry $p$ of twice the Harish-Chandra parameter is $2\mu_p+n'-1-2p$ for the highest weight
$\mu$. Hence the normalised jumps are $(t_O-1\mp(a_p-2r_-+r_O))/2$, $p<n'$, $a$ the doubled parameter. By the block rule (\cref{prop:descent-pairs}(b)) each entry of $a$ is a shifted entry of $l$ or a member of the doubled block of
length $t_O$, which gives the stated values; both sides are sets of $n'$ distinct integers, so the inclusion is an equality.
\end{proof}

\begin{theorem}[Attached representations]\label{thm:attached}
Let $O$, $c$ be a lift setting for $\vartheta$ with $Q(\vartheta)$ auxiliary (its places of prime norm and, with their conjugates, not bad).
\begin{enumerate}[label=\textup{(\alph*)}]
\item A Galois representation attached to an eigenform on a definite unitary group of rank $n$ is conjugate self-dual of twist $1-n$.
\item For an eigenform $f$ of type $c$ on the larger space of $O$, with the level of $O$ off a set $S$ of places outside the bad places, the normalised representation of an attached $R$ is of type $c$: conjugate
self-dual with the jumps $0,1,\dots,t_O-1$ and $\frac{t_O-1}2\mp(\lambda_c+\kappa')$ (the upper sign on the CM type, $\lambda$ the parameter on $W$ and $-\kappa'$ the weight of the character of $O$), of level $Q$, $S$
and their conjugates, with inertia at the chosen places acting through the roots of the scaled labels times $(X-1)^{t_O}$.
\item There are base data whose forms contain the images of the type projection $e_c$ of the forms of $O$; $n_{\rm ch}e_c$ keeps integral forms; and the normalised representations of their eigensystems
of auxiliary level are of type $c$, with $(u(g)-\vartheta_\ell^{-1}(g))(u(g)-1)=0$ for $g$ in inertia above $Q$ and its conjugates.
\end{enumerate}
\end{theorem}
\lean{New.Selmer.norm_pow_sub_pow_eq_one, New.Selmer.ellVal_det_sub_one_le_card_mul, New.Selmer.not_q₂_dvd_mul_pow_mul, New.Selmer.IsInertiaSpectrum, New.Selmer.IsInertiaSpectrum.of_conjPlace, New.Selmer.exists_isInertiaSpectrum_chosenPlace, New.Selmer.exists_inertiaGroup_isInertiaSpectrum, New.Selmer.IsRepOfType.exists_map_pow_eq_one_and_ellVal_det_le, New.Selmer.IsCommonRootPower, New.Selmer.IsLiftSetting.exists_isCommonRootPower_of_isPrimitivePolynomial, New.Selmer.IsLiftSetting.exists_isCommonRootPower_of_eq_X_sub_one, New.Selmer.IsLiftSetting.exists_isCommonRootPower, New.Selmer.IsRepOfType.exists_inertia_isRoot_charpoly, New.Selmer.eventually_span_eq_top_and_exists_scalar_of_tame_pair, New.Selmer.IsRepOfType.isMainSummandLike, New.Selmer.invAvatar_eq_of_isTameExponent, New.Selmer.isSplit_twistPlace, New.Selmer.HasTwistParahoricType, New.Selmer.natCast_notMem_of_mem_conjClosure, New.Selmer.isFiniteTypeAt_and_polyKillsAt_of_mem_conjClosure, New.Selmer.normalisedRep_quadratic_on_inertia}

\begin{proof}
(a) \emph{A coefficient identity.} Let $f\ne0$ in rank $n=k+1$ be spherical at a split $w$ and at $\bar w$, with eigenvalues $s_i$ and $u_i$ of the $i$-th Hecke operators there, so that its Hecke polynomials are
$Q_w=\sum_i(-1)^iq^{i(i-1)/2}s_iX^{n-i}$ and $Q_{\bar w}$ likewise (\cref{ss:B-galois}). For $i+i'=n$ the $i$-th operator at $\bar w$ followed by the scalar matrix of a uniformiser at $w$ is the $i'$-th operator at $w$, a point of
$\U(V)$ at $\{w,\bar w\}$ being determined by its component at $w$ (\cref{prop:point-forms}(b)). For $i=0$ the scalar acts by $s_n$; for $i=1$ this gives $s_nu_1=s_{n-1}$, that is $c_0(Q_w)\,c_k(Q_{\bar w})=q^k\,c_1(Q_w)$ for the
coefficients $c_d$ of $X^d$. \emph{Passage to the representation.} For a matrix $A$ of size $n$ the coefficients of degree $0$, $1$ and $k$ of $\det(X-A)$ are $(-1)^n\det A$, $(-1)^{k}\det A\operatorname{tr}A^{-1}$ and $-\operatorname{tr}A$. The map
$g\mapsto g^c$ is a homeomorphism carrying Frobenius elements at $w$ to Frobenius elements at $\bar w$, so $R$ read through it is attached to the system $w\mapsto Q_{\bar w}$. For most Frobenius elements $g$ the place is prime to
$\ell$ and $\mathrm{cyc}(g)^{-1}=q_w$ (\cref{lem:avatars}(b)). Along Frobenius elements tending to an arbitrary $g$, which exist by Chebotarev density (\cref{thm:B-classfield}(d)), the coefficients of $\iota(Q_w)$ and $\iota(Q_{\bar w})$
tend to those of the characteristic polynomials of $R(g)$ and $R(g^c)$, so in the limit
\[
  (-1)^n\det R(g)\cdot\bigl(-\operatorname{tr}R(g^c)\bigr)=\mathrm{cyc}(g)^{-k}(-1)^k\det R(g)\operatorname{tr}R(g^{-1}).
\]
The signs agree and $\det R(g)\ne0$, so $\operatorname{tr}R(g^c)=\mathrm{cyc}(g)^{1-n}\operatorname{tr}R(g^{-1})$ for all $g$.
Continuity and the nondegenerate trace form are part of the definition of an attached representation.

(b) Let $f$ be an eigenform of type $c$ with the level of $O$ off $S$. The type projection fixes $f\ne0$, so the idempotent of each label does not kill it, and at each chosen place $f$ has a product label with two blocks: the block
of size $r_O$ carries the class function of the scaled label, the other block the trivial character (the trivial character is named by $1$, which is not a root of the scaled label). A place that is neither chosen nor in $Q$, $S$
or their conjugates is a place of maximal level, because $Q$ and $S$ avoid the bad places. By \cref{lem:lift-settings}(d) the attached $R$ is of a type, with inertia at the chosen places acting through the roots of the scaled
labels times $(X-1)^{t_O}$ (the tame part of the normalising twist is trivial, so the roots are not scaled again); its normalisation by the avatar of the inverse of the character of $W$ is of a type by
\cref{lem:lift-settings}(e), with the normalised jumps of \cref{lem:lift-settings}(f), the rank $r_O+t_O$ being even.

(c) Let $\pi$ act on forms through the components at the places of $O$ only, and let $\mathcal Y$ be the forms with the level and character of $O$ under $\pi$ that the idempotent of $c$ fixes. These are forms of base data of the weight of
$O$ with no extra level: the components of a point at the places of $O$ and their conjugates change neither the reductions there nor the level character, and the maximal level off these places fixes the forms of $O$.
An operator commuting with $\pi$ on the maximal level commutes with the idempotent, so the Hecke operators off the level keep $\mathcal Y$. \emph{Integrality.} $e_c$ is a sum over $g\in\prod\GL_{r_O}(\F_w)$ of the coefficients of the idempotent,
which have the denominator $\#\prod\GL_{r_O}(\F_w)$, dividing $n_{\rm ch}$, times a root of unity and the translate of the form by an integral point; so $n_{\rm ch}e_c$ keeps the forms integral above $\ell$. \emph{The representations.}
For an eigensystem of $\mathcal Y$ of auxiliary level, (b) gives the type. At a place $w\in Q$ the form has the parahoric type of $O$: an integral matrix whose reduction is block triangular acts through $\psi_w^{-1}$ of the determinant of
the block on the embedded indices, $\psi_w$ being the tame part of $\vartheta$ there, as $\omega$ is trivial at $Q$. By \cref{thm:B-galois}(b), (c), inertia at $w$ acts through $1$ and the tame character of $\psi_w^{-1}$, so $R$ is of
finite type there and $(X-\vartheta_\ell^{-1}(s))(X-1)$ kills each inertia element $s$ (\cref{lem:avatars}(c) for the avatar of $\vartheta^{-1}$ on inertia); conjugate duality carries this to the conjugate places. The normalising
character is trivial on inertia away from $\ell$, so the relation holds for the normalised representation.
\end{proof}

\subsection{Main summands of the lifts}\label{ss:main-summands-lifts}
A representation $T$ of rank $r_O$ is a \emph{main summand} for a descent pair $O$ and a system of Hecke eigenvalues $z$ if it is like a main summand and, for every tame twist $\vartheta$ of $O$ and every eigenform that lifts
$z$, the normalised representation $u$ attached to the lift satisfies
\[
  \operatorname{tr}u=\vartheta^{-1}_\ell\cdot\operatorname{tr}T+\sum_{e<t_O}\mathrm{cyc}^{-e}.
\]
\lean{New.Selmer.cmSign_star, New.Selmer.abs_descentPair_weight_add_liftWeight_le, New.Selmer.le_natAbs_descentPair_jump_and_le, New.Selmer.countP_low_weights_descentPair, New.Selmer.isMainSummandWeights_descentPair, New.Selmer.abs_mainPair_weight_add_liftWeight_le, New.Selmer.isMainSummandWeights_mainPair, New.Selmer.apply_one_eq_of_heckePolyEval_eq, New.Selmer.IsRepOfType.isMainSummandLike_twistByChar, New.Selmer.neg_coeff_eq_of_hasLiftHeckePolynomial, New.Selmer.eventually_trace_frob_eq_of_hasLiftHeckePolynomial, New.Selmer.exists_isMainSummand_of_isRepOfType, New.Selmer.map_jumps_sub_eq_map_targetParameter, New.Data.isEigenform_of_hasHeckePolyAt, New.Selmer.exists_isMainSummand_descentPair}
For the jumps of the descent pairs write $u_q(\sigma)=\lfloor\mathrm t/2\rfloor-\epsilon_\sigma(\lambda_q+w_j)$, $q<\mathrm r$, with the target parameter $\lambda$ at the place of $\sigma$ (\cref{prop:descent-pair-fits}); the gap $\Delta$ and the lift weights $w_j$
are those of \cref{prop:grids}.

\begin{lemma}[The jumps of the lifts]\label{lem:lift-jumps}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $q+1<k$ the jump $u_q$ is high, $\abs{\epsilon_\sigma u_q+w_j}\le\mathrm t$; for $k\le q+1\le\mathrm r$ it is low, $\Delta/4\le\abs{u_q}\le2m\Delta$. If $2m\Delta\le B$ and $B+\mathrm t<w_j$, exactly $m$ of the $u_q(\sigma)$ have modulus at most $B$.
\item For a main pair $(\nu,z)$ for $j$, the jump $z-1-\epsilon_\sigma c$ is high.
\item Let $y\ne0$ be a form of a descent pair $V$ of ranks $r<n$ that lifts the eigensystem $b$, and $w$ split off the places of $V$ and their conjugates. Then minus the coefficient of $X^{n-1}$ in the Hecke polynomial of $y$ at
$w$ is $q^t\nu\nu'^{-1}b(w,1)+\bigl(\sum_{i<t}q^i\bigr)\nu$, with $t=n-r$ and $\nu$, $\nu'$ the Frobenius values of the characters of $V$ on $W$ and on $V$.
\item In the setting of (c), for a pair $O$ whose character $\mu$ has $V$ as a twist by a tame $\vartheta$, with $r-t=2a$: at most Frobenius elements $g$, minus that coefficient times the normalising avatar of $V$ at $g$ is
$\theta_0(g)\theta(g)b(w,1)+\sum_{e<t}\mathrm{cyc}(g)^{-e}$, where $\theta_0$, $\theta$ are the avatars of $\vartheta^{-1}(x/\bar x)$ and of $\mu^{-1}(x/\bar x)\abs x^a$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) \emph{High jumps.} $\epsilon_\sigma u_q+w_j=\epsilon_\sigma\lfloor\mathrm t/2\rfloor-\lambda_q$ and $\abs{\lambda_q}\le k/2$ for $q+1<k$, with $k\le\mathrm t$; so the modulus is at most $\mathrm t$. \emph{Low jumps.} With $i=q+2-k\in[1,m]$ the parameter is
$\lambda_q+w_j=(j-i+\frac12)\Delta$, of modulus in $[\Delta/2,m\Delta]$, and $\lfloor\mathrm t/2\rfloor\le\Delta/4$ (\cref{prop:grids}(b)); hence $\Delta/4\le\abs{u_q}\le m\Delta+\Delta/4\le2m\Delta$. \emph{Counting.} The $m$ low jumps have modulus at most $2m\Delta\le B$; a high
jump has $\abs{u_q}\ge w_j-\mathrm t>B$.

(b) $\epsilon_\sigma(z-1-\epsilon_\sigma c)+w_j=\epsilon_\sigma(z-1)+(w_j-c)$, and $0\le z-1\le\mathrm r-1$, $0\le w_j-c\le\mathrm t-\mathrm r$; the modulus is at most $\mathrm t-1$.

(c) $y$ is spherical at $w$ with Hecke eigenvalues $s_i$, and, being nonzero, has the Hecke polynomial of a lift of $b$: $\prod_{l<t}(1-q^l\nu X)$ times the Hecke polynomial of rank $r$ of $b$ at $q^t\nu\nu'^{-1}X$
(\cref{prop:lift-descent}(c)). Comparing the linear terms of $\sum_i(-X)^iq^{i(i-1)/2}s_i$ gives $s_1=q^t\nu\nu'^{-1}b(w,1)+\bigl(\sum_{i<t}q^i\bigr)\nu$, the linear term of $\prod_{l<t}(1-q^l\nu X)$ being $-\sum_{i<t}q^i\nu$ and the
constant term of the polynomial of $b$ being $1$; and minus the coefficient of $X^{n-1}$ in the Hecke polynomial $\sum_j(-1)^jq^{j(j-1)/2}s_jX^{n-j}$ of $y$ (\cref{ss:B-galois}) is $s_1$.

(d) At a Frobenius element at $w\nmid\ell$, off the finitely many places where a character is ramified, the avatars take the values of the characters at a uniformiser (\cref{thm:B-galois}(a)), and the values of $\theta_0$ and $\theta$
multiply to $q^t/\nu'$; the normalising avatar takes the value $\nu^{-1}$ (its $d$-th power for the $d$-th power of Frobenius). Hence the normalised expression of (c) is $\theta_0\theta(g)b(w,1)+\sum_{i<t}q^i$, and $q^i=\mathrm{cyc}(g)^{-i}$
by \cref{lem:avatars}(b).
\end{proof}

\begin{theorem}[Main summands exist]\label{thm:main-summands-exist}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The jumps $\lfloor\mathrm t/2\rfloor-\epsilon_\sigma(\lambda_q+w_j)$, $q<\mathrm r$, of the $j$-th descent pair are main summand weights of rank $\mathrm r$; the single jump $z-1-\epsilon_\sigma c$ of a main pair $(\nu,z)$ for $j$ is a main
summand weight of rank $1$ and string length $2z-1$.
\item A representation of type $c$ of rank $r_O$, empty level and main summand weights, twisted by the avatar of $\mu^{-1}(x/\bar x)\abs x^{a}$ with $r_O-t_O=2a$, is like a main summand.
\item For every Hecke eigensystem $z$ of a good form on $W_m$ and every $1\le j\le m$ there is a main summand for the $j$-th descent pair of the trivial twist and $z$; for every main pair there is a main summand of
rank one for its lift from $\U(1)$ and the constant system.
\item (Splitting.) The space of lifts for a twist $\vartheta$ and $j$ is spanned by forms in the image of the idempotent of a tuple of labels in lift setting, whose Hecke polynomials at the split places off the level
are those of a lift of one of finitely many eigensystems $z$ of good forms on $W_m$, independent of $\vartheta$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) \emph{Descent pairs.} By \cref{lem:lift-jumps}(a) each $u_q$ is low or high. Take $B=2(\Delta/2)^2$; then $2m\Delta\le B$ and $B+\mathrm t<w_j$ by the sizes of the data (\cref{prop:grids}), so exactly $m$ jumps at $\sigma$ are small, and
$m\le\mathrm rm/k$ as $k\le\mathrm r$. At $\sigma$ and $\bar\sigma$ the signs $\epsilon$ are opposite, so $u_q(\sigma)+u_q(\bar\sigma)=2\lfloor\mathrm t/2\rfloor\ge0$ and at most one of the two is negative: at most $\mathrm r$ negative jumps at the pair. The string length is
$\mathrm t$, as allowed. \emph{Main pairs.} By \cref{lem:lift-jumps}(b) the single jump is high, hence not small (it has modulus at least $w_j-\mathrm t>2(\Delta/2)^2$), and the jumps at $\sigma$ and $\bar\sigma$ add up to $2(z-1)\ge0$, so at most one is
negative; the string length is $2z-1\le\mathrm t$.

(b) \emph{Twisting.} The tame part of $\mu^{-1}$ is a power of $\omega$, trivial off the chosen places, so by \cref{lem:lift-settings}(e) the twist is a representation of a type whose jumps are lowered by the infinity type of the character;
these are the given main summand weights. \emph{Ramification above $p_0p_1$.} At a chosen place $w\nmid\ell$ an inertia element $s$ acts through the roots of the scaled labels raised to its tame exponent; these are roots of unity
of order dividing $p_i^{r_O!}-1$ and some $p_i^d-1$ with $d\le\mathrm r$, and $1$ is not among them for the tame generator, the scaled labels not having the root $1$. Hence the $N$-th powers of inertia act as the identity for
$N=p_i^{r_O!}-1$, a unit at $w$, and $\det(R\gamma-1)$ for the tame generator $\gamma$ is a product of $r_O$ differences $x-1$, each of valuation at most $v_\ell(p_i^d-1)\le v_\ell(n_{\rm ch})$ (\cref{lem:lift-settings}(b)). The places above
$p_0p_1$ that are not chosen are conjugates of chosen ones, and conjugate duality carries these statements there, with $(\gamma^c)^{-1}$ in place of $\gamma$. \emph{Large image.} Take a chosen place $w\nmid\ell$ with residue field of
order $q=p_i$ whose label is primitive with $r_O=\mathrm r$, or $X-1$ with $r_O=1$ (\cref{lem:avatars}(a), the lift setting). The roots $\xi$ of the scaled label have a common $e$-th power $y$ such that $y^x=1$ forces $q_2\mid jx$;
moreover $\xi^{q^{r_O}}=\xi$, and the powers $(\xi^{q^a})^{\ell^u}$, $a<r_O$, are distinct for every $u$. For $X-1$ the only root is the name of $\omega^{-j}$, of order $q_2$, and the last condition is empty. For a primitive label the
scaled label is again primitive, its roots are the Frobenius conjugates of a root $\eta$ of order $q^{\mathrm r}-1$, and $y$, their product, has order $q-1$, a multiple of $q_2^2$ by (D4) of \cref{def:data}; as $9\mid q-1$ and $\mathrm r$ is a
power of $3$, the conjugates of $\eta^{\ell^u}$ are distinct. Let $s$ be inertia of
tame exponent $1$ and $\tau$ the faithful character followed by $\iota$; then $\tau\xi$ is an eigenvalue of $R(s)$, and conjugation by a Frobenius $\phi$ raises $R(s)$ to the $q$-th power. The eigenvalues
$\tau\xi^{q^a}$ are pairwise incongruent modulo the maximal ideal, so $R(s)$ is regular semisimple residually, $R(\phi)$ permutes its eigenlines cyclically, and over all large coefficient rings the image of a lattice
spans all matrices, while $R(\phi^{r_O})$ is a scalar at an element of cyclotomic character $p_i^{r_O}$. \emph{A scalar of large order.} $X^e-\tau y$ kills $R(s)$, so $R(s^e)$ is the scalar $\tau y$. For $1\le t'\le4r_O+2$ and all $a$,
$q_2$ does not divide $j\ell^bt'$ for any $b$ (a prime $p\ne\ell$ dividing $q_0$ would give $p^s\mid jt'$, but $0<jt'<p^s$). Write the order of $y$ as $\ell^uk'$ with $\ell\nmid k'$. If $(y^{\ell^at'})^{\ell^u}=1$, then $q_2\mid j\ell^{a+u}t'$,
which is excluded; so $(y^{\ell^at'})^{\ell^u}$ and $1$ are distinct $k'$-th roots of unity, their difference has norm at least $\abs{k'}=1$ (\cref{lem:avatars}(b)), and it is an integral multiple of $y^{\ell^at'}-1$, which is therefore a
unit.

(c) \emph{Descent pairs.} Let $z\ne0$ be a good form with the system $p$. The idempotent $e_0$ fixes $z$ and is the sum of the idempotents of the good tuples, so some good tuple $c$ does not kill $z$. Its algebraic form is an
eigenform with the labels $c$: at a chosen place $\GL_{\mathrm r}$ of the local integers acts through the reduction, a parahoric type with one block. By \cref{lem:lift-settings}(a), (d), an attached $R$ is of a type for the $j$-th descent
pair of the trivial twist, and its traces are the limits of the eigenvalues $p(w,1)$ along Frobenius elements. Lower the jumps by $(\mathrm r-\mathrm t)/2-\epsilon_\sigma w_j$; by \cref{prop:descent-pair-fits} they become the $u_q(\sigma)$, main summand weights by (a).
Let $T$ be $R$ twisted by the avatar $\theta$ of $\mu^{-1}(x/\bar x)\abs x^a$; by (b) it is like a main summand. For every tame $\vartheta$ and every eigenform $y$ of a twisted pair lifting $p$, \cref{lem:lift-jumps}(d) gives the trace identity at
most Frobenius elements, $\theta_0$ being the avatar of $\vartheta^{-1}$; the trace of the normalised representation attached to $y$ is minus the coefficient of $X^{n-1}$ of its characteristic polynomial, the normalising avatar is
continuous, and the identity passes to all $g$ in the limit (\cref{thm:B-classfield}(d)). \emph{Main pairs.} The same argument for the lift from $\U(1)$, with the label $X-1$ (\cref{lem:lift-settings}(a)), the constant form, whose
system is that of the constant (\cref{prop:norm-L-value}(b)), and the jumps of (a) for main pairs.

(d) is \cref{prop:range-good-lift}, the Hecke polynomials of the lifts being those of \cref{thm:norm-one-lift}(d).
\end{proof}

\section{Ribet's method to first order}\label{sec:ribet}

Ribet's method \cite{Ribet1976,Wiles1990} turns a congruence between a lift and a non-lift into an extension of Galois representations. In the form needed here the representations of a whole
space of forms are treated at once, the auxiliary primes enter through \emph{tie parameters} $X_j$ that tie tame inertia to Frobenius, and only the coefficient of the
product $\prod_jX_j$ of a Hecke element is controlled. This section proves the algebraic statement, which does not involve Galois groups
(\cref{thm:ribet-lemma}); \cref{sec:denominators} applies it to the representations of \cref{sec:galois-lifts}.

\subsection{Ribet's method over an algebra}\label{ss:ribet-algebra}
Let $R\to L$ be rings, $\Lambda$ an $R$-algebra and $\rho\colon\Lambda\to M_\sigma(L)$ an $R$-algebra map such that the characteristic polynomials of a spanning set of $\Lambda$ have coefficients in the image of $R$.
\lean{New.blockFlattenAlgEquiv, New.amitsur_charpoly_comp_coeff_mem_range, New.Selmer.exists_adjugate_polynomial, New.Selmer.mul_aeval_eq_zero_of_adjugate, New.Selmer.exists_ribet_polynomial, New.exists_family_algHom_charpoly_mem, New.Selmer.det_comp_map_eq_mul_prod, New.Selmer.det_mem_of_coeff_mem, New.Selmer.traceIdeal, New.Selmer.mem_traceIdeal, New.Selmer.trace_mul_mem_of_mem_span, New.Selmer.trace_mul_aeval_apply, New.Selmer.exists_mul_eq_algebraMap_det, New.Selmer.map_mem_span_range, New.Selmer.map_mul_eq_zero_of_blocks, New.Selmer.exists_ribet_element_of_tied_rows}

Throughout, $R$ and $L$ are commutative, $L$ is an $R$-algebra, and an element of $L$ is said to lie \emph{in $R$} if it lies in the image of $R$. A square matrix $P=(P_{ij})$ over $\Lambda$ is read through $\rho$ as the block matrix $\Phi(P)$ with blocks
$\rho(P_{ij})$; $\Phi$ is again an $R$-algebra map. In (b) of \cref{prop:ribet-algebra}, $\rho_0$, $\rho_1\in\Lambda$ are arbitrary and $P(\rho_0)$ is the value of $P\in R[X]$ at $\rho_0$. In (c), $O$ is a ring, $u_x\colon O[G]\to M_\sigma(O)$
are $O$-algebra maps, $L$ is an $O$-algebra, $S$ is a subalgebra of the functions $Y\to L$, $I$ is the left ideal spanned by the entries of a vector $y$ over $O[G]$, a \emph{matrix of tied rows} is a square matrix $B$ with
the entries of $By$ in $\mathfrak a+I\rho_0$, and on $\mathcal X$ the elements $\rho_0$, $\rho_1$ satisfy: $\rho_1$ vanishes on the block and on the characters $\eta_e$, $e\ne0$, $\eta_0(\rho_1)=\mu_0$ and $\eta_0(\rho_0)=0$.
\lean{New.amitsur_charpoly_mem_of_span, New.exists_adjugate_of_charpoly_mem}

\begin{lemma}[Amitsur's theorem]\label{lem:amitsur}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\Lambda$ is spanned over $R$ by elements $s$ for which the characteristic polynomial of $\rho(s)$ has its coefficients in $R$, then every $\rho(w)$ has this property.
\item If moreover $\Lambda$ is replaced by $\Lambda[X]$, $R$ by $R[X]$ and $\rho$ by its extension $\rho_X$ to $\Lambda[X]\to M_\sigma(L[X])$ coefficientwise, the hypothesis of (a) holds, and for every square matrix $B$ over $\Lambda[X]$ there are $P\in R[X]$
and a square matrix $B'$ over $\Lambda[X]$ with $P(0)=\det\Phi(B|_{X=0})$ and $\Phi_X(B'B)=P\cdot1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For a matrix $A$ of size $n$ over a commutative ring, $\det(1-tA)=\sum_k(-1)^ke_k(A)t^k$, where $\pm e_k(A)$ are the coefficients of the characteristic polynomial; so the claim is that $\det(1-t\rho(w))$ has its coefficients in $R$. Fix
$e\ge1$, put $L_e=L[t]/(t^e)$, let $R_e$ be the image of $R[t]$ in $L_e$, and extend $\rho$ to $\Lambda_e=\Lambda[t]/(t^e)\to M_\sigma(L_e)$ coefficientwise. $\Lambda_e$ is spanned over $R[t]$ by the given elements $s$. For $j\ge0$ let $\mathrm C(j)$
be the claim: for every $\beta\in\Lambda_e$ with $\det(1-t\rho(\beta))\in R_e$ and every $\gamma\in\Lambda_e$, $\det(1-t\rho(\beta+t^j\gamma))\in R_e$. For $j\ge e$ this holds because $t^j=0$. Assume $\mathrm C(j+1)$. Writing $\gamma=\sum_ic_is_i$ with $c_i\in R[t]$ and
adding the terms one at a time, it suffices to show: if $\det(1-t\rho(\beta))\in R_e$, then $\det(1-t\rho(\beta+t^jcs))\in R_e$ for $c\in R[t]$ and a given $s$. Indeed
\[
  (1-t\beta)(1-t^{j+1}cs)=1-t\beta''\quad\text{with}\quad\beta''=\beta+t^jcs-t^{j+1}c\beta s,
\]
and $\det(1-t^{j+1}c\rho(s))=\sum_k(-1)^ke_k(\rho(s))(t^{j+1}c)^k\in R_e$, so $\det(1-t\rho(\beta''))\in R_e$. As $\beta+t^jcs=\beta''+t^{j+1}(c\beta s)$, $\mathrm C(j+1)$ gives the claim. Hence $\mathrm C(0)$ holds; with $\beta=0$ and $\gamma=w$ it says that the
coefficients of $\det(1-t\rho(w))$ of degree below $e$ lie in $R$. As $e$ is arbitrary, all of them do.

(b) $\Lambda[X]$ is spanned over $R[X]$ by $\Lambda$, and the characteristic polynomial of $\rho_X(w)=\rho(w)$, $w\in\Lambda$, has its coefficients in $R\subseteq R[X]$; so (a) applies to $\rho_X$. It applies also to $\Phi_X$ on the square matrices over $\Lambda[X]$:
these are spanned by the matrices $E_q(Q)$ with a single nonzero row, the row $q$ of a matrix $Q$. Let $\mathrm{col}$ be the block column $q$ of the identity matrix and $\mathrm{row}$ the block row $q$ of $\Phi_X(Q)$. Then
$\Phi_X(E_q(Q))=\mathrm{col}\cdot\mathrm{row}$ and $\mathrm{row}\cdot\mathrm{col}=\rho_X(Q_{qq})$, and for an $a\times b$ matrix $U$ and a $b\times a$ matrix $V$ one has $X^b\chi_{UV}=X^a\chi_{VU}$ (Sylvester), so the characteristic polynomial of $\Phi_X(E_q(Q))$ is a power of $X$
times that of $\rho_X(Q_{qq})$, whose coefficients lie in $R[X]$. By (a), the characteristic polynomial $\chi=\sum_ia_iT^i$ of $\Phi_X(B)$ has coefficients $a_i\in R[X]$, with $a_0=\pm\det\Phi_X(B)$. By Cayley--Hamilton,
$\det\Phi_X(B)\cdot1=\mp\sum_{i\ge1}a_i\Phi_X(B)^i=\Phi_X(B'B)$ with $B'=\mp\sum_{i\ge1}a_iB^{i-1}$, a matrix over $\Lambda[X]$ since the $a_i$ are central. Take $P=\det\Phi_X(B)\in R[X]$; its value at $X=0$ is $\det\Phi(B|_{X=0})$.
\end{proof}

\begin{proposition}[Amitsur, Ribet]\label{prop:ribet-algebra}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Amitsur's formula.) If all characteristic polynomials of the $\rho(w)$ have coefficients in the image of $R$, so do those of every square matrix over $\Lambda$, read through $\rho$ as a block matrix.
\item (Ribet's method.) Let $\mathfrak a$ be a two-sided ideal containing $\ker\rho$, $I$ the left ideal spanned by a vector $y$, and $B$ a square matrix over $\Lambda$ with $By\in\mathfrak a+I\rho_0$ entrywise. Then some polynomial $P$ over $R$
has constant term $\det B$, read through $\rho$, and $IP(\rho_0)\subseteq\mathfrak a$; the traces of $\rho(\rho_1P(\rho_0))$ lie in the image of $R$, and if $\delta\in R$ is $\rho(z)$ for some $z\in I$, then $\delta$ times such a trace is the trace of
$\rho(a)$ for some $a\in\mathfrak a$.
\item (Tied rows.) For representations $u_x$, $x\in Y$, of $O[G]$, an algebra $S$ of functions $Y\to L$ containing the constants and the coefficients of the characteristic polynomials, and an $S$-module $\mathcal J$, let
$\mathfrak a$ be spanned by the elements whose traces against every group element lie in $\mathcal J$. If $B$ is a matrix of tied rows and, on a set $\mathcal X$, $u_x$ is a block $\psi_x$ plus characters $\eta_e$, then one $f\in S$
multiplies $\det(u_x(w))$ into $\mathcal J$ for every $w\in I$, with $f(x)=\mu_0\det(\psi_xB)\prod_e\det(\eta_eB)$ on $\mathcal X$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) is the second half of the proof of \cref{lem:amitsur}(b) without the variable $X$: the matrices with a single nonzero row span, and their characteristic polynomials are powers of $T$ times those of the $\rho(Q_{qq})$.

(b) \emph{The rows.} Write $(By)_i=a_i+z_i\rho_0$ with $a_i\in\mathfrak a$ and $z_i\in I$, and $z_i=\sum_jB_{1,ij}y_j$; this defines a square matrix $B_1$ over $\Lambda$. Put $B_X=B-XB_1$, a matrix over $\Lambda[X]$, and let $P$, $B'$ be as in
\cref{lem:amitsur}(b) for $B_X$; then $P(0)=\det\Phi(B)$. \emph{The module.} Let $Q=\Lambda/\mathfrak a$, a ring as $\mathfrak a$ is two-sided, and $\pi\colon\Lambda\to Q$ the quotient map. Let $\Lambda[X]$ act on $Q$ by letting $\Lambda$ act by left multiplication and $X$ by
right multiplication with $\pi(\rho_0)$; the two commute, so this is a left module. Since $\ker\rho\subseteq\mathfrak a$, the action of $p\in\Lambda[X]$ depends only on the images $\rho(p_k)$ of its coefficients. \emph{Killing.} On the vector $\pi(y)\in Q^N$,
$(B_X\pi(y))_i=\pi((By)_i)-\pi(z_i\rho_0)=\pi(a_i)=0$. Hence $0=B'B_X\pi(y)$, and as $\Phi_X(B'B_X)=P\cdot1$, the matrix $B'B_X$ acts on $\pi(y)$ as the scalar $P$, which acts by right multiplication with $\pi(P(\rho_0))$, the coefficients of
$P$ being central. Hence $y_iP(\rho_0)\in\mathfrak a$ for every $i$, and for $z=\sum_jc_jy_j\in I$, $zP(\rho_0)=\sum_jc_j\,y_jP(\rho_0)\in\mathfrak a$. \emph{Traces.} The trace of $\rho(\rho_1P(\rho_0))$ is minus a coefficient of its characteristic polynomial, which lies in $R$
by \cref{lem:amitsur}(a). If $z_0\in I$ has $\rho(z_0)=\delta$, then $a=\rho_1z_0P(\rho_0)\in\mathfrak a$, $\mathfrak a$ being two-sided, and $\rho(a)=\delta\,\rho(\rho_1P(\rho_0))$ because $\delta$ is a scalar; take traces.

(c) \emph{The lift.} Let $\kappa\colon O\to S$ send an element to the constant function, and define the $S$-algebra map $\rho\colon S[G]\to M_\sigma(\mathrm{Fun}(Y,L))$ by $\rho(\sum_gs_gg)=\sum_gs_g\,(x\mapsto u_x(g))$. It is $u_x$ at $x$ on the image of $O[G]$, and the
characteristic polynomials of the group elements have their coefficients in $S$, so by \cref{lem:amitsur}(a) those of all $\rho(w)$ do. \emph{The ideal.} Let $\mathfrak a'$ be the set of $w\in S[G]$ with $\operatorname{tr}\rho(ws)\in\mathcal J$ for all $s\in S[G]$. It is a
two-sided ideal: $\operatorname{tr}\rho(aws)=\operatorname{tr}\rho(w\,sa)$ by the cyclicity of the trace, and $\mathcal J$ is an $S$-module; it contains $\ker\rho$. If $r$ is a left combination $\sum_ic_iw_i$ of elements $w_i$ whose traces against all group elements lie in $\mathcal J$, then
$\operatorname{tr}\rho(rs)=\sum_i\operatorname{tr}\rho(w_i\,sc_i)$ and $sc_i$ is an $S$-combination of group elements, so $r\in\mathfrak a'$. Hence the image of $B$ in $S[G]$ satisfies the hypothesis of (b) with $\mathfrak a'$, $\rho_0$ and the left ideal spanned by
the image of $y$. Let $P\in S[X]$ be the polynomial of (b) and $f=\operatorname{tr}\rho(\rho_1P(\rho_0))\in S$. \emph{The multiplier.} Let $w\in I$ and $D=(x\mapsto\det u_x(w))$. By \cref{lem:amitsur}(a) the characteristic polynomial of $\rho(w)$ has
coefficients in $S$, so by Cayley--Hamilton, as in \cref{lem:amitsur}(b), $\rho(vw)=D\cdot1$ for some $v\in S[G]$, and $vw$ lies in the left ideal spanned by $y$. By (b), $Df=\operatorname{tr}\rho(a)$ for some $a\in\mathfrak a'$, and
$\operatorname{tr}\rho(a\cdot1)\in\mathcal J$. \emph{The value on $\mathcal X$.} For $x\in\mathcal X$, $u_x(\rho_1\rho_0)=0$: $\rho_1$ vanishes on $\psi_x$ and on $\eta_e$ for $e\ne0$, and $\rho_0$ on $\eta_0$. Writing $P(T)=P(0)+TP_1(T)$, the trace of
$u_x(\rho_1P(\rho_0))$ is $P(0)(x)\operatorname{tr}u_x(\rho_1)=P(0)(x)\mu_0$, and $P(0)(x)$ is the determinant of $B$ read through $u_x$, which is block diagonal: $\det(\psi_xB)\prod_e\det(\eta_eB)$.
\end{proof}

\subsection{Tie ideals, Fitting ideals and the triangle cost}\label{ss:tie-ideals}
Let $O$ be a discrete valuation ring, $R=O[X_j]_{j\in J}$, $G$ a group and $u_x$, $x\in Y$, matrix representations of $G$ over $O$ with $u_x(g)-1=\sum_iz_i(g)(u_x(\mathrm{gen}_i)-1)$ for given generators. For $p\in O$, elements
$\tau_k$, $\varphi_k$ ($k=(j,b)$, $b\in\{\pm\}$) and polynomials $\varepsilon_j$, the \emph{tie ideal} is the left ideal of $R[G]$ spanned by the elements that every $u_x$ kills, by $p$ times the augmentation ideal $I_G$, by
the \emph{ties} $\tau_k-1-X_j\varepsilon_j(\varphi_k)(\varphi_k-1)$, and by $I_G\rho_0$ for a normaliser $\rho_0$. A row $r$ is \emph{tied} if $\sum_ir_i(\mathrm{gen}_i-1)$ lies in it. An algebra $S$ of families of polynomials and an $S$-module
$\mathcal J$ form a \emph{trace ideal} if $S$ holds the variables and the coefficients of the characteristic polynomials and $\mathcal J$ holds $p$ times the traces and the traces of the ties times group elements. The
\emph{Fitting ideal} of $R^s/N$ is generated by the determinants of square matrices with rows in $N$. A module $Z$ of functions on $G$ has \emph{triangle cost $b$} along a set $I$ of indices, up to $C$, if there is
$A\subseteq G$ such that, with $Z_0$ the members vanishing on $A$: for $j\in I$ and $c\in Z_0$ agreeing at the earlier pairs $\tau_i,\tau'_i$ and (for $i\in I$) $\varphi_i,\varphi'_i$, $C$ kills $c(\tau_j)-c(\tau'_j)$; and the length of
$Z/Z_0$ plus that of any submodule of $Z_0$ vanishing at all $\tau_j,\tau'_j$ and agreeing at the $\varphi_j,\varphi'_j$, modulo $C$-torsion, is at most $b$.
\lean{New.Selmer.HasTriangleCost, New.Selmer.exists_mem_fittingIdeal_addVal_constantCoeff_le, New.Selmer.smul_X_smul_mem_of_forall_form, New.Selmer.exists_mul_prod_X_mem_fittingIdeal, New.Selmer.IsTraceIdeal, New.Selmer.ribetCocyclesVanishingOn, New.Selmer.mem_ribetCocyclesVanishingOn, New.Selmer.rankOneRep, New.Selmer.IsCharacterCocycle, New.Selmer.IsDetectedBy, New.Selmer.IsCommonRibetElement, New.Selmer.exists_common_unit_row, New.Selmer.exists_rows_det_eq_pow_mul_det, New.Selmer.exists_relations_det_eq_pow_mul_det, New.Selmer.exists_forall_eq_one_and_forall_eq_zero, New.Selmer.exists_apply_eq_ite_of_prod_dvd, New.Selmer.exists_sum_mul_det_of_mem_fittingIdeal_map, New.Selmer.nonDivisorIdeal, New.Selmer.mem_nonDivisorIdeal, New.Selmer.X_mem_colon_nonDivisorIdeal, New.Selmer.coeff_mul_prod_of_mem_colon, New.Selmer.exists_mem_span_add_mul_eq_add_mul, New.Selmer.exists_block_rows, New.Selmer.isCharacterCocycle_of_mem_formsMod, New.Selmer.exists_unit_row, New.Selmer.exists_row_apply_eq_zero}
\lean{New.Selmer.polyAction, New.Selmer.polyAction_single, New.Selmer.polyAction_aeval, New.Selmer.polyChar, New.Selmer.polyChar_single, New.Selmer.coordRows, New.Selmer.polyActionAtZero, New.Selmer.coordRows_apply, New.Selmer.polyChar_coordRows, New.Selmer.polyActionAtZero_single, New.Selmer.polyActionAtZero_X_smul, New.Selmer.polyActionAtZero_coordRows, New.Selmer.rowValue, New.Selmer.rowValue_apply, New.Selmer.evalRowAtChar, New.Selmer.evalRowAtChar_apply, New.Selmer.traceLeftIdeal, New.Selmer.mem_traceLeftIdeal_of_forall, New.Selmer.augmentationIdeal, New.Selmer.tieIdeal, New.Selmer.ker_le_tieIdeal, New.Selmer.map_augmentationIdeal_le_tieIdeal, New.Selmer.tie_mem_tieIdeal, New.Selmer.mul_mem_tieIdeal, New.Selmer.tiedRows, New.Selmer.mem_tiedRows, New.Selmer.normaliserRow, New.Selmer.tiedNormaliser, New.Selmer.C_algebraMap_trace, New.Selmer.ribetGenerators, New.Selmer.AreCoordinates, New.Selmer.polyAction_rowValue_coordRows, New.Selmer.polyAction_rowValue_coordRows_of_areCoordinates, New.Selmer.rowValue_mem_augmentationIdeal, New.Selmer.mem_tiedRows_of_forall_eq_zero, New.Selmer.coordRows_cocycle_mem_tiedRows, New.Selmer.coordRows_gen_sub_single_mem_tiedRows, New.Selmer.coordRows_linearCombination_mem_tiedRows, New.Selmer.smul_mem_tiedRows, New.Selmer.coordRows_tau_sub_mem_tiedRows, New.Selmer.polyAction_rowValue_normaliserRow, New.Selmer.sub_one_smul_normaliserRow_mem_tiedRows, New.Selmer.single_mem_tiedRows, New.Selmer.smul_one_mem_traceLeftIdeal, New.Selmer.tie_mem_traceLeftIdeal, New.Selmer.tieIdeal_le, New.Selmer.exists_mem_tiedRows_polyActionAtZero_eq, New.Selmer.coboundary_eq_zero_of_apply_eq_zero, New.Selmer.exists_tiedRows_addVal_det_le, New.Selmer.isCharacterCocycle_of_tiedRows, New.Selmer.mem_map_tiedRows_iff, New.Selmer.tie_mem_map_tiedRows, New.Selmer.exists_mem_fittingIdeal_character, New.Selmer.det_map_polyChar_tame_rows, New.Selmer.CharacterRows, New.Selmer.exists_unit_rows_mem_tiedRows, New.Selmer.exists_sum_mul_det_of_mem_fittingIdeal_evalRowAtChar, New.Selmer.nonempty_characterRows}

We first record the facts on Fitting ideals and lengths over $O$ that are used. Write $v$ for the normalised valuation of $O$, $\varpi$ for a uniformiser, $K$ for the fraction field, and $\mathrm{len}(S,T)$ for the length of
$S/(S\cap T)$. For $\Phi\colon O^n\to R^s$ an $O$-linear map, $z\colon G\to O^n$, a submodule $N\le R^s$ and $p\in O$, the module $\mathrm{forms}(\Phi,z,N,p)$ consists of the functions $\Psi\circ z$ on $G$, $\Psi\colon O^n\to O/p$ linear and vanishing on
$\Phi^{-1}N$.
\lean{New.Selmer.DivisibleQuot, New.Selmer.addVal_le_length_torsionBy, New.Selmer.divQuot, New.Selmer.divQuot_injective, New.Selmer.divQuot_mk, New.Selmer.exists_divQuot_eq, New.Selmer.exists_rows_addVal_det_le, New.Selmer.exists_rows_addVal_det_le_of_divisible, New.Selmer.exists_smul_eq_zero_divisibleQuot}
\lean{New.DVR, New.DVR.isUnit_or_isUnit_of_add_one, New.DVR.not_a_field', New.DVR.toIsDiscreteValuationRing, New.DVR.toIsDomain, New.DVR.toIsPrincipalIdealRing, New.Lift.relLength_le_of_prime_smul_mem, New.Lift.relLength_le_of_relations, New.Lift.relLength_trans, New.OddPart.length_le_of_detecting_points, New.PadicIntegerRing, New.PadicIntegerRing.ctorIdx, New.PadicIntegerRing.toAlgebra, New.PadicIntegerRing.toCharZero, New.PadicIntegerRing.toDVR, New.PadicIntegerRing.toFinite, New.PadicIntegerRing.toFree, New.PadicIntegerRing.toHasFiniteQuotients, New.QuotSpan, New.Selmer.exists_pow_smul_notMem_and_succ_mem, New.Selmer.fittingIdeal, New.Selmer.fittingIdeal.exists_addVal_le_relLength, New.Selmer.fittingIdeal.exists_ge_mul_prod_mem, New.Selmer.fittingIdeal.mul_mem_of_smul_mem, New.Selmer.fittingIdeal.sup_smul_top_le, New.Selmer.formsMod, New.Selmer.formsMod_anti, New.Selmer.map_mkQ_formsMod_lt, New.Selmer.mem_formsMod, New.Selmer.mem_of_forall_form_eq_zero, New.Selmer.mul_det_mem_fittingIdeal, New.Selmer.nsmul_quot_eq_zero, New.addVal_prod, New.cocycleRelations, New.comp_mem_obeying_iff, New.exists_matrix_addVal_det_le_length, New.length_ker_le_addVal_det, New.length_le_of_le_map, New.length_mono, New.length_obeying_relationsOn_le, New.length_quot_span_eq_addVal, New.mapRel, New.mem_obeying, New.mem_obeying_cocycleRelations, New.mkQ_mem_obeying_relationsOn, New.obeying, New.relEval, New.relEval_apply, New.relLength, New.relLength_add_length_inf, New.relLength_bot, New.relLength_comap, New.relLength_eq_length_map_mkQ, New.relLength_eq_zero, New.relLength_iInf_le, New.relLength_ker, New.relLength_le_of_mapsTo, New.relLength_mono, New.relationsOn, New.smul_quot_eq_zero_of_dvd}

\begin{lemma}[Fitting ideals and lengths]\label{lem:fitting}
Let $N\le R^s$ and $p\ne0$ with $\Phi(pO^n)\subseteq N$; $\mathrm{Fitt}(N)$ denotes the Fitting ideal of $R^s/N$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For an ideal $\mathfrak q$ of $R$, $\mathrm{Fitt}(N+\mathfrak qR^s)\subseteq\mathrm{Fitt}(N)+\mathfrak q$.
\item If $rv\in N$, then $r\,\mathrm{Fitt}(N+Rv)\subseteq\mathrm{Fitt}(N)$. If for each $j$ of a finite ordered set every $K'\ge N$ containing the $v_i$, $i<j$, contains $r_jv_j$, then some $K'\ge N$ contains all $v_j$ and $\prod_jr_j\,\mathrm{Fitt}(K')\subseteq\mathrm{Fitt}(N)$.
\item (Duality.) If every $\Psi\colon O^n\to O/p$ vanishing on $\Phi^{-1}N$ vanishes at $w$, then $\Phi(w)\in N$.
\item Let $V$ be an $O$-module of functions $G\to O/p$, and $R$ Noetherian. There are $c\in O$ and $K'\ge N$ with $v(c)\le\mathrm{len}(\mathrm{forms}(\Phi,z,N,p),V)$, $\Phi(w)\in K'$ for every $w$ killed by all $\Psi$ with $\Psi\circ z\in V$,
and $c\,\mathrm{Fitt}(K')\subseteq\mathrm{Fitt}(N)$.
\item Let $\psi\colon A\to M_d(O)$ be onto, $N_A$ an $A$-submodule of $A^\iota$, and let the vectors $w\in((K/O)^d)^\iota$ with $\sum_j\psi(t_j)w_j=0$ for all $t\in N_A$ lie in a module of length at most $b$. Then some square matrix $B$ with rows in
$N_A$ has $v(\det\psi(B))\le b$, $\psi(B)$ read as a block matrix.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write each row of a square matrix with rows in $N+\mathfrak qR^s$ as $n_i+m_i$, $n_i\in N$, $m_i\in\mathfrak qR^s$; by multilinearity its determinant is $\det(n_i)$ modulo $\mathfrak q$.

(b) Each row of a matrix with rows in $N+Rv$ is an element of $N$ plus a multiple of $v$; expanding the determinant by multilinearity, each term has rows in $N$ or equal to $v$. A term with two rows equal to $v$ vanishes; in a term
with one, $r$ times it is the determinant with that row replaced by $rv\in N$. The second claim follows by induction, adding the largest index last.

(c) $\Phi^{-1}N\supseteq pO^n$, so $Q=O^n/\Phi^{-1}N$ is a finitely generated module over $O/p=O/\varpi^m$, a sum of cyclic modules $O/\varpi^k$ with $k\le m$, each of which embeds in $O/\varpi^m$. Hence the linear forms $Q\to O/p$
separate the points of $Q$, and the image of $w$ in $Q$ is zero.

(d) Induction on the length of $\mathrm{forms}(\Phi,z,N,p)$ modulo $V$, which is finite, the module being a quotient of a submodule of the dual of a finite $O/p$-module. If $N$ already contains $\Phi(w)$ for every $w$ killed by all
$\Psi$ with $\Psi\circ z\in V$, take $K'=N$, $c=1$. Otherwise let $w$ be such a vector with $\Phi(w)\notin N$. As $p$ is a unit times $\varpi^m$ and $\Phi(pw)\in N$, there is $k$ with $x=\Phi(\varpi^kw)\notin N$ and $\varpi x\in N$. Put $N'=N+Rx$; by (b),
$\varpi\,\mathrm{Fitt}(N')\subseteq\mathrm{Fitt}(N)$. The image of $\mathrm{forms}(\Phi,z,N',p)$ modulo $V$ is strictly smaller than that of $\mathrm{forms}(\Phi,z,N,p)$: otherwise every $\Psi$ vanishing on $\Phi^{-1}N$ agrees modulo $V$ with some $\Psi'$ vanishing on
$\Phi^{-1}N'$, so $\Psi-\Psi'$ kills $\varpi^kw$ and $\Psi(\varpi^kw)=\Psi'(\varpi^kw)=0$; by (c), $x\in N$, a contradiction. The induction hypothesis for $N'$ gives $c'$ and $K'$, and $c=\varpi c'$ has $v(c)=1+v(c')$, at most the length for $N$.

(e) For $t\in N_A$ the block row $\psi(t)=(\psi(t_j))_j$ is a $d\times d\#\iota$ matrix over $O$; let $L\subseteq O^{d\iota}$ be the $O$-span of the rows of all these matrices. As $N_A$ is an $A$-module and $\psi$ is onto, the set of the $\psi(t)$ is closed under
addition and under left multiplication by $M_d(O)$, so it is the set of all $d\times d\#\iota$ matrices whose rows lie in $L$. A vector $w$ over $K/O$ is killed by $\psi(N_A)$ exactly when it is orthogonal to $L$. By the theorem on elementary
divisors there is a basis $e'_i$ of $O^{d\iota}$ with $L=\bigoplus_i\varpi^{a_i}Oe'_i$, $a_i\in\N\cup\{\infty\}$, and the orthogonal of $L$ in $(K/O)^{d\iota}$ is $\bigoplus_i\varpi^{-a_i}O/O$ in the dual basis. Its length is at most $b$, so every $a_i$ is finite and
$\sum_ia_i\le b$. A basis of $L$ has $d\#\iota$ vectors and a determinant of valuation $\sum_ia_i$; grouping it into $\#\iota$ groups of $d$, each group is the block row $\psi(t^{(i)})$ of some $t^{(i)}\in N_A$, and the matrix $B$ with the rows
$t^{(i)}$ has $v(\det\psi(B))=\sum_ia_i\le b$.
\end{proof}

The \emph{actions} of $R[G]$: a representation $u$ of $G$ over $O$ extends to an $R$-algebra map $R[G]\to M(R)$, and a character to $R[G]\to R$. A vector $m$ over $O$ is read as the row of the elements $m_i\cdot1$; the \emph{value} of a row $r$
is $\sum_ir_i(\mathrm{gen}_i-1)$. The generators are the $\delta_v$ (tame generators at the old places), a finite set $s_0$ and the finite set $s$. The normaliser is $\rho_0=e+(1-e)(a-1)$ with $e=c_1(\gamma-1)$, for elements $\gamma$, $a$ of $G$ and
$c_1\in O$; its row is $c_1z(\gamma)+(1-e)z(a)$. The $z(g)$ are \emph{coordinates} if $u_x(g)-1=\sum_iz_i(g)(u_x(\mathrm{gen}_i)-1)$ for all $g$ and $x$; such coordinates exist with a finite $s_0$, the $O$-module spanned by the families
$(u_x(g)-1)_x$ being finitely generated. A \emph{character cocycle} for a character $\chi$ is a cocycle $c\colon G\to O/p$ for $\chi$ that obeys the linear relations among the families $(u_x(g)-1)_x$, vanishes at the $\delta_v$, and has
$(\chi(g)-1)c(a)=0$ for all $g$ if $c(\gamma)=0$; a module $Z$ of functions is \emph{detected} by $s$ if only $0$ vanishes on $s$.

\begin{lemma}[Tied rows]\label{lem:tied-relations}
Let the $z(g)$ be coordinates.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The following rows are tied: the row of $z(gh)-z(g)$ minus $g$ times the row of $z(h)$; the row of $z(\mathrm{gen}_i)$ minus the unit vector $i$; the row of $\sum_g\theta_gz(g)$ whenever $\sum_g\theta_g(u_x(g)-1)=0$ for all $x$; $p$ times any
row; the row of $z(\tau_k)-X_j\varepsilon_j(\varphi_k)z(\varphi_k)$ for $k=(j,b)$; $g-1$ times the row of the normaliser; and, if $o_v(X)(X-1)$ kills every $u_x(\delta_v)$, the row with the single entry $o_v(\delta_v)$ at $v$.
\item If $\mathcal J$ holds $p$ times the traces of the $u_x(g)$ and the traces of the ties times group elements, the tie ideal lies in the sum of $I_G\rho_0$ and the left ideal of the elements whose traces against all group elements lie
in $\mathcal J$; so the value of every tied row is $b+m\rho_0$ with $b$ in that left ideal and $m$ in the left ideal of the $\mathrm{gen}_i-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $m$ be a vector over $O$. Under each $u_x$ the value of its row acts as
\[
  \textstyle\sum_im_i\bigl(u_x(\mathrm{gen}_i)-1\bigr),
\]
so the value of the row of $z(g)$ acts as $u_x(g)-1$. The first row then acts as $(gh-1)-(g-1)-g(h-1)=0$, the second as
$(\mathrm{gen}_i-1)-(\mathrm{gen}_i-1)=0$, and the third as $\sum_g\theta_g(u_x(g)-1)=0$; elements killed by every $u_x$ lie in the tie ideal. $p$ times a value lies in $pI_G$. The value of the fifth row acts as the tie
$\tau_k-1-X_j\varepsilon_j(\varphi_k)(\varphi_k-1)$, so it is the tie plus an element killed by every $u_x$. The value of the row of the normaliser acts as $\rho_0$, so $g-1$ times it is $(g-1)\rho_0\in I_G\rho_0$ up to an element killed by every
$u_x$. Finally the value of the last row is $o_v(\delta_v)(\delta_v-1)$, which every $u_x$ kills.

(b) The three kinds of generators other than $I_G\rho_0$ lie in the trace left ideal: an element killed by every $u_x$ has trace $0$ against everything; $p\,u_x(g)$ has its traces in $\mathcal J$; and so do the ties times group elements.
For the second claim, write an element $l$ of the left ideal of the $\mathrm{gen}_i-1$, under every $u_x$, as an element of that left ideal plus the scalar $\eta_0(l)$, the augmentation; as $\eta_0(m)=0$ for $m\in I_G$, the difference
$(m-m')\rho_0$ is killed by every $u_x$.
\end{proof}

\begin{proposition}[Matrices of tied rows]\label{prop:tied-rows}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Fitting ideals.) Let $\Phi\colon O^n\to R^s$, $y=\Phi\circ z$, and $N\supseteq\Phi(pO^n)$ with $y(\tau_j)\equiv X_jy(\varphi_j)$ and $y(\tau'_j)\equiv X_jy(\varphi'_j)$ modulo $N$, and with $y(g)$ congruent to the unit vector of $g$ modulo $N$ for $g\in s$; let every
$i$ below a member of $I$ lie in $I$ or have $X_iR^s\subseteq N$. If the module of functions $\Psi\circ z$, for linear
$\Psi\colon O^n\to O/p$ vanishing on $\Phi^{-1}N$, has triangle cost $b$ along $I$ up to $C$, then the Fitting ideal of $R^s/N$ contains $F\prod_{j\in I}X_j$ with $v(F(0))\le b+(\#I+\#s)v(C)$.
\item (The block.) If the matrices $\rho(g)$ span, $\gamma$ acts through $\rho$ by a scalar $y$ with $y-1$ a unit, and the cocycles of $\rho$ with values in $K/O$ that obey the linear relations among the $(u_x(g)-1)_x$ and vanish
at the $\tau_k$ and at $\gamma$ have length at most $b_0$, then some square matrix of tied rows has, through $\rho$ at $X=0$, a determinant of valuation at most $b_0$.
\item (The characters.) Let $a$ be an element such that $\prod_{k\ne e}(\xi_e(a)-\xi_k(a))$ divides $C$ for every $e$. Under the corresponding triangle cost hypotheses for each
character $\xi_e$ and the detection of character cocycles on a finite set $s$, there are matrices $B_{e,i}$ and weights $w_{e,i}$ such that
$\sum_iw_{e,i}\det B_{e,i}\equiv\Gamma_e\prod_{\mathrm{ty}(j)=e}X_j$ modulo the colon ideal of the monomials not dividing $\prod X_j$, with $v(\Gamma_e(0))\le b_e+(\#\{\mathrm{ty}(j)=e\}+\#s)v(C)$, and each choice of one $B_{e,i}$ per character comes from a
matrix of tied rows.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $A\subseteq G$ be the set of the triangle cost, $Z=\mathrm{forms}(\Phi,z,N,p)$ and $Z_0$ the members of $Z$ vanishing on $A$. \emph{First stage.} By \cref{lem:fitting}(d) with $V$ the functions vanishing on $A$ there are $e\in O$ with
$v(e)\le\mathrm{len}(Z,V)$ and $K'\ge N$ with $e\,\mathrm{Fitt}(K')\subseteq\mathrm{Fitt}(N)$ containing $\Phi(w)$ for every $w$ killed by all $\Psi$ with $\Psi\circ z\in V$; in particular $\Phi(z(g))\in K'$ for $g\in A$, so for every $T\ge K'$,
$\mathrm{forms}(\Phi,z,T,p)\subseteq Z_0$. \emph{Second stage.} Put $v_j=\Phi(z(\varphi_j)-z(\varphi'_j))$; then $\Phi(z(\tau_j)-z(\tau'_j))-X_jv_j\in N$. Let $j\in I$ and $T\ge K'$ contain the $v_i$ with $i\in I$, $i<j$. For $i<j$, $X_iv_i\in T$: if $i\in I$ because
$v_i\in T$, otherwise because $X_iR^s\subseteq N$. Hence $\Phi(z(\tau_i)-z(\tau'_i))\in T$ for $i<j$. Let $\Psi$ vanish on $\Phi^{-1}T$; then $\Psi\circ z\in Z_0$, it agrees at $\tau_i,\tau'_i$ for $i<j$ and at $\varphi_i,\varphi'_i$ for $i\in I$, $i<j$, so by the
triangle condition $C\Psi(z(\tau_j))=C\Psi(z(\tau'_j))$. By \cref{lem:fitting}(c), $\Phi(C(z(\tau_j)-z(\tau'_j)))\in T$, hence $CX_jv_j\in T$. By \cref{lem:fitting}(b) there is $T\ge K'$ containing all $v_j$, $j\in I$, with
$\prod_{j\in I}CX_j\,\mathrm{Fitt}(T)\subseteq\mathrm{Fitt}(K')$. \emph{Third stage.} Let $T_0=T+\mathfrak m_0R^s$, $\mathfrak m_0$ the polynomials without constant term, and $Z_1=\mathrm{forms}(\Phi,z,T_0,p)\subseteq Z_0$. Apply \cref{lem:fitting}(d) to $T_0$ with $V$ the
$C$-torsion: there are $f$ with $v(f)\le\mathrm{len}(Z_1,C\text{-torsion})$ and $K''\ge T_0$ with $f\,\mathrm{Fitt}(K'')\subseteq\mathrm{Fitt}(T_0)$ containing $\Phi(Cz(g))$ for all $g$. For $g\in s$ the row $Ce_g=\Phi(Cz(g))-C(\Phi(z(g))-e_g)$ lies in
$K''$, so $C^{\#s}=\det(C\cdot1)\in\mathrm{Fitt}(K'')$ and $fC^{\#s}\in\mathrm{Fitt}(T_0)\subseteq\mathrm{Fitt}(T)+\mathfrak m_0$ by \cref{lem:fitting}(a): $fC^{\#s}=d+r$ with $d\in\mathrm{Fitt}(T)$ and $r(0)=0$, so $d(0)=fC^{\#s}$. \emph{The lengths.} The members of $Z_1$ vanish
at all $\tau_j,\tau'_j$, since $y(\tau_j)\equiv X_jy(\varphi_j)$ modulo $N$ and $X_jy(\varphi_j)\in T_0$, and agree at $\varphi_j,\varphi'_j$ for $j\in I$, since $v_j\in T$. By the cost condition, $\mathrm{len}(Z,V)+\mathrm{len}(Z_1,C\text{-torsion})\le b$.
\emph{Conclusion.} $F=eC^{\#I}d$ has $F\prod_{j\in I}X_j=e\prod_{j\in I}(CX_j)\,d\in e\,\mathrm{Fitt}(K')\subseteq\mathrm{Fitt}(N)$ and $v(F(0))=v(e)+\#I\,v(C)+v(f)+\#s\,v(C)\le b+(\#I+\#s)v(C)$.

(b) At $X=0$ the tie of index $k$ is the row of $z(\tau_k)$, and with $c_1(y-1)=1$ the row of $z(\gamma)$ has the same image through $\rho$ at $X=0$ as the tied row $(g-1)$ times the normaliser row for a suitable $g$ (the normaliser
$e=c_1(\gamma-1)$ is $1$ on $\rho$). Let $N_A$ be the tied rows and $\psi_0$ the action through $\rho$ at $X=0$, which is onto the matrices because the $\rho(g)$ span. A vector $w$ over $K/O$ killed by $\psi_0(N_A)$ defines the form
$\Psi=\sum_jw_j(\cdot)_j$, and $\Psi\circ z$ is a cocycle for $\rho$ (the cocycle rows are tied), obeys the linear relations (so are those rows), takes the value $w_i$ at $\mathrm{gen}_i$, and vanishes at the $\tau_k$ and at $\gamma$. Hence the
vectors $w$ lie in the image of the module of these cocycles under evaluation at the generators, of length at most $b_0$, and \cref{lem:fitting}(e) gives the matrix.

(c) Fix $e$, and read rows on $\xi_e$ with the $\delta$-coordinates forgotten; $\xi_e$ is trivial at $\gamma$ and the $\delta_v$. \emph{Cocycles.} For a linear map $A$ and $K_e$ containing the image of the tied rows, every $\Psi$ modulo $p$ on coordinate
vectors killing the vectors sent into $K_e$ gives a character cocycle $\Psi\circ z$ for $\xi_e$: the cocycle and relation rows are tied; on $\xi_e$ the row $(g-1)$ times the normaliser is $(\xi_e(g)-1)(c_1z(\gamma)+z(a))$, as $\xi_e(\gamma)=1$, so
$c(\gamma)=0$ forces $(\xi_e(g)-1)c(a)=0$. \emph{The ties on $\xi_e$.} As $\varepsilon_j(\xi_e(\varphi_k))=1+pc$, the row of $z(\tau_k)-X_jz(\varphi_k)$ differs from a tie by $pX_jcz(\varphi_k)$, a tied row. \emph{Unit rows.} Since character cocycles are
detected by $s$, by duality (\cref{lem:fitting}(c)) the row of $z(g)$, $g\in s_0$, lies in the image of the tied rows modulo the others, and one obtains tied rows $\nu_i$ that are the unit vectors on the $s_0$-coordinates under every
character at once: if $w$ is the unit row $i$ under the characters already treated and $m_{e,j}$ are the unit rows $j$ under $\xi_e$, then $w+\sum_j(\delta_{ji}-w_j)m_{e,j}$, $w_j$ the entry of $w$ at the coordinate $j$, is the unit row $i$
under $\xi_e$, and the added sum vanishes under the earlier characters. Eliminate the $s_0$-coordinates by the $\nu_i$. \emph{The Fitting ideal.} Apply (a) to the image $K_e$ of the tied rows on $\xi_e$,
enlarged by the colon ideal $\mathfrak q_e$ of the monomials not dividing $\prod X_j$ by $\prod_{\mathrm{ty}(j)<e}X_j$, with $I=\{j:\mathrm{ty}(j)=e\}$: an earlier variable $X_i$ has type $e$ or lies in $\mathfrak q_e$ (its product with
$\prod_{\mathrm{ty}(j)<e}X_j$ is divisible by $X_i^2$), and the triangle cost is the hypothesis. This gives $\Gamma_e$ with the stated bound and $\Gamma_e\prod_{\mathrm{ty}(j)=e}X_j\in\mathrm{Fitt}(K_e+\mathfrak q_eR^s)$. \emph{The matrices.} An element of
$\mathrm{Fitt}(K_e+\mathfrak q_eR^s)$ is $\sum_iw_{e,i}\det B_{e,i}$ modulo $\mathfrak q_e$, with the rows of each $B_{e,i}$ images of tied rows that vanish on the $s_0$-coordinates under $\xi_e$. For a choice $i=(i_e)_e$, the rows $\nu_j$ and
$\sum_e\pi_e\cdot(\text{the lift of row }l\text{ of }B_{e,i_e})$, with $\pi_e\in R[G]$ equal to $C$ on $\xi_e$ and $0$ on the other characters (a multiple of $\prod_{k\ne e}(a-\xi_k(a))$, which exists as $\prod_{k\ne e}(\xi_e(a)-\xi_k(a))$ divides $C$), form a square matrix of tied rows which on each $\xi_e$ is block triangular with diagonal blocks $1$ and
$C\,B_{e,i_e}$; the rows with the single entries $o_v(\delta_v)$ complete it to a square matrix $M$ of tied rows on all coordinates, again block triangular on the characters, where $\delta_v$ is trivial, with the diagonal entries
$o_v(1)$. Hence $\det(M|_{\xi_e})=c_0\det B_{e,i_e}$ with $c_0=\prod_vo_v(1)\cdot C^{\#s}$.
\end{proof}

\subsection{Ribet's lemma}\label{ss:ribet-lemma}
\lean{New.Selmer.polyAction_eq_reindex, New.Selmer.det_polyAction_rowValue, New.Selmer.exists_mulVec_eq_add_mul_of_mem_tiedRows, New.Selmer.exists_ringHom_comp_eq_algebraMap, New.Selmer.coeff_charpoly_map_polyAction_single, New.Selmer.C_det_linearCombination_mem, New.Selmer.det_linearCombination_sub_one_eq_zero, New.Selmer.exists_traceIdeal_multiplier_eq_sum_det, New.Selmer.exists_character_projector, New.Selmer.exists_areCoordinates_ribetGenerators, New.Selmer.CharacterRows.sum_prod_coeff_mul_prod_det_tiedMatrix, New.Selmer.CharacterRows.addVal_constantCoeff_prod_le, New.Selmer.mem_ribetCocyclesIn_iff, New.Selmer.comp_mem_ribetCocyclesIn_iff, New.Selmer.exists_smul_eq_zero_of_mem_ribetCocyclesIn, New.Selmer.length_ribetCocyclesVanishingOn_divisibleQuot_le, New.Selmer.exists_isCommonRibetElement_addVal_le}

\begin{lemma}[From coefficients modulo $p^M$ to $K/O$]\label{lem:divisible-cocycles}
Let $u_x$ be a finite family of representations of $G$ over $O$, $\rho$ a representation, $T\subseteq G$ and $\gamma\in G$, and consider the cocycles of $\rho$ that vanish on $T$ and at $\gamma$ and obey the linear relations among the families
$(u_x(g)-1)_x$. Those with values in $K/O$ are torsion, and if for every $M$ those with values in $O/p^M$ form a module of length at most $b$, $p\ne0$ not a unit, so do those with values in $K/O$.
\end{lemma}

\begin{proof}
By the coordinates of the $u_x(g)-1$ in finitely many $u_x(\mathrm{gen}_i)-1$, a cocycle obeying the relations is determined by its values at the generators, each of which has a nonzero annihilator in $O$; so it is torsion. Let $a=p^{b+1}$.
Division by $a$, $O/a\to K/O$, maps the cocycles modulo $a$ onto the $a$-torsion of the module $V$ of the cocycles with values in $K/O$: an $a$-torsion cocycle is the image of a cocycle modulo $a$ with the same relations, the map being
injective. Hence the $a$-torsion has length at most $b$. If $V$ were not $a$-torsion, its $a$-torsion would contain a copy of $O/a$ (a torsion module over a discrete valuation ring with an element of order not dividing $a$ contains $O/a$),
of length $v(a)>b$. Hence $V$ is the $a$-torsion.
\end{proof}

\begin{theorem}[Ribet's lemma to first order]\label{thm:ribet-lemma}
Let $u_x$, $x\in Y$, be a finite family of matrix representations of a group $G$ over a discrete valuation ring $O$, and $S$, $\mathcal J$ a trace ideal for $p\ne0$, elements $\tau_k$, $\varphi_k$ and polynomials $\varepsilon_j$ with
$\varepsilon_j\equiv1$ modulo $p$ at the $\xi_e(\varphi_k)$. Assume:
\begin{enumerate}[label=\textup{(\roman*)}]
\item on a set $\mathcal X$, $u_x$ is a block $\rho_x$ plus characters $\xi_e$ with $\xi_0=1$, and $\rho_\pi$ spans all matrices for some $\pi\in\mathcal X$;
\item an element $\gamma_x$ acts on the block by a scalar $y_x$ with $y_x-1$ a unit and as the identity on the characters;
\item for an element $a$ the products $\prod_{k\ne e}(\xi_e(a)-\xi_k(a))$ divide $C$, and each $j$ has a type, monotone in $j$;
\item the cocycles of $\rho_\pi$ in $K/O$ obeying the relations among the $(u_x(g)-1)_x$ and vanishing at the $\tau_k$ and at $\gamma_\pi$ have length at most $b_0$;
\item elements $\delta_v$ are trivial on the characters and $o_v(X-1)$ kills every $u_x(\delta_v)$;
\item for each $e$, every module of character cocycles for $\xi_e$ has triangle cost $b_e$ along the $j$ of type $e$, and is detected on a finite set $s$.
\end{enumerate}
Then the determinants of all combinations $\sum\omega_g(u_x(g)-1)$ lie in $S$ and vanish on $\mathcal X$; one $f\in S$ multiplies them into $\mathcal J$; on $\mathcal X$, $f$ has no monomial properly dividing $\prod_jX_j$; and the coefficient of
$\prod_jX_j$ in $f(\pi)$ comes from some $c\in O$ with
\[
  v(c)\le b_0+\sum_eb_e+t\Bigl(\sum_vv(o_v(1))+2\#s\,v(C)\Bigr)+(\#J+1)v(C),
\]
$t$ being the number of characters.
\end{theorem}

\begin{proof}
\emph{The determinants.} By \cref{lem:amitsur}(a) applied to the lift of the family to $S[G]$ (proof of \cref{prop:ribet-algebra}(c)), the determinant of every element of $O[G]$, as a function of $x$, lies in $S$. On $\mathcal X$ every combination
$\sum_g\omega_g(u_x(g)-1)$ has the column of $\xi_0=1$ equal to zero, so its determinant vanishes there. \emph{Auxiliary elements.} The element $k=c\,(\gamma_x-1)$ with $c(y_x-1)=1$ is $1$ on every character and $0$ on the block $\rho_x$; multiplying over
the finitely many $x\in\mathcal X$ such elements (each is $1$ on the characters) gives one $k$ that is $1$ on every character and $0$ on every block. By (iii), for each $e$ an element $q_e$ of $R[G]$, a multiple of $\prod_{k\ne e}(a-\xi_k(a))$, is $C$ on $\xi_e$ and
$0$ on the other characters. \emph{Generators.} Take a finite $s_0$ and coordinates $z(g)$ in the generators $\delta_v$, $s_0$ and $s$ (\cref{ss:tie-ideals}), and $c_1$ with $c_1(y_\pi-1)=1$, so that $c_1(\gamma_\pi-1)$ is $1$ on $\rho_\pi$.
\emph{The block.} By (iv) and \cref{prop:tied-rows}(b) there is a square matrix $B_0$ of tied rows whose determinant on $\rho_\pi$ at $X=0$ has valuation at most $b_0$. \emph{The characters.} By (iii), (vi) and \cref{prop:tied-rows}(c) there are matrices
$B_{e,i}$ with weights $w_{e,i}$, polynomials $\Gamma_e$ and, for each choice $i=(i_e)$, a matrix $M_i$ of tied rows with $\det(M_i|_{\xi_e})=c_0\det B_{e,i_e}$, $c_0=\prod_vo_v(1)C^{\#s}$, such that $d_e=\sum_iw_{e,i}\det B_{e,i}$ satisfies
$d_e+\zeta_e=\Gamma_e\prod_{\mathrm{ty}(j)=e}X_j$ with $\zeta_e\prod_{\mathrm{ty}(j)<e}X_j$ in the ideal $\mathfrak n$ of the monomials not dividing $\prod_jX_j$.
\emph{The gluing.} For each choice $i$ the matrix $(1-k)B_0+kM_i$ has tied rows (the tied rows form a module) and is $B_0$ on the blocks and $M_i$ on the characters. Apply \cref{prop:ribet-algebra}(c) with $\rho_1=kq_0$, which vanishes on the blocks,
is $C$ on $\xi_0$ and $0$ on the other characters, and $\rho_0$ the normaliser, which is $0$ on $\xi_0$ as $\xi_0$ is trivial; by \cref{lem:tied-relations}(b) the hypothesis of (c) holds. It gives $f_i\in S$ multiplying the determinants into $\mathcal J$
with $f_i(x)=C\det(\rho_xB_0)\prod_e\det(M_i|_{\xi_e})$ on $\mathcal X$. Put $f=\sum_i\prod_ew_{e,i_e}\,f_i$. On $\mathcal X$, summing the products of the weights,
\[
  f(x)=C\det(\rho_xB_0)\,c_0^t\prod_e d_e .
\]
\emph{The coefficient.} Write $D(x)=C\,c_0^t\det(\rho_xB_0)$. As $\prod_{k<e}(d_k+\zeta_k)$ is a multiple of $\prod_{\mathrm{ty}(j)<e}X_j$, the difference $\prod_ed_e-\prod_e(d_e+\zeta_e)$ lies in $\mathfrak n$, and $\prod_e(d_e+\zeta_e)=\prod_e\Gamma_e\cdot\prod_jX_j$, the types
partitioning $J$. Hence $D(x)\prod_ed_e$ has no monomial properly dividing $\prod_jX_j$, and its coefficient of $\prod_jX_j$ is the constant term of $D(x)\prod_e\Gamma_e$. At $x=\pi$ this constant term is
$c=C\,c_0^t\,\det(\rho_\pi B_0)|_{X=0}\prod_e\Gamma_e(0)\in O$, of valuation at most
\[
  v(C)+t\Bigl(\sum_vv(o_v(1))+\#s\,v(C)\Bigr)+b_0+\sum_e\bigl(b_e+(\#\{\mathrm{ty}(j)=e\}+\#s)v(C)\bigr),
\]
which is the stated bound, as the sets $\{\mathrm{ty}(j)=e\}$ partition $J$.
\end{proof}

\subsection{Norms, logarithms and first-order deformations}\label{ss:norms-logs}
The family of Hecke operators at the auxiliary places that realises $\mathcal J$ (\cref{sec:denominators}) is built from the following algebra. A finite group $\Gamma=\prod_j\Gamma_j$ maps multiplicatively to a ring $R$, $g\mapsto g$; $\mathrm{Nm}=\sum_{g\in\Gamma}g$ and
$\mathrm{Nm}_j=\sum_{g\in\Gamma_j}g$. A congruence $a\equiv b$ is an equality $\sigma(a)=\sigma(b)$ for a ring map $\sigma$; $\sigma$ is a \emph{reduction modulo $m/k$} if it kills every $x$ with $kx\in mR$. For pairwise commuting subrings $\mathcal A_j$ with
$\mathrm{Nm}_j,\partial_j\in\mathcal A_j$, the \emph{family coefficients} are $N_S=\prod_{j\in S}\partial_j\prod_{j\notin S}\mathrm{Nm}_j$, the coefficients of $\prod_{j\in S}\alpha_j$ in $\prod_j(\mathrm{Nm}_j+\alpha_j\partial_j)$ in commuting variables $\alpha_j$. For a homomorphism
$c\colon\Gamma\to\Z/m$ and a weight $f\colon\Z/m\to\Z$, the \emph{weighted norm} is $\sum_gf(c(g))\,g$; with $f=\nu$, the lift of least absolute value, it is the \emph{logarithm} $L_c$ of $c$. For a subgroup $H$ with fixed representatives $h$ of
$\Gamma/H$, $\partial=-(\sum_hh)B(\nu)(\sum_hh^{-1})$ for an additive map $B$ on weights.
\lean{New.Patching.IsReductionMod, New.Patching.IsReductionMod.natCast_eq_zero, New.Patching.exists_isReductionMod, New.Patching.mul_sum_monoidHom, New.Patching.sum_monoidHom_mul, New.Patching.nsmul_eq_norm_mul, New.Patching.nsmul_eq_mul_norm, New.Patching.map_nsmul_eq_mul_norm, New.Patching.commutingProd, New.Patching.commutingProd_update, New.Patching.commutingProd_sum, New.Patching.familyCoeff, New.Patching.commute_familyCoeff, New.Patching.familyCoeff_empty, New.Patching.exists_familyCoeff_eq_mul, New.Patching.exists_empty_eq_sum_and_insert_eq_mul, New.Patching.coeff_mul_C_sub_X_mul_C_of_notMem, New.Patching.coeff_mul_C_sub_X_mul_C_insert, New.Patching.map_top_coeff_mul_C_sub_X_mul_C_eq_zero, New.Patching.exists_map_pow_mul_family_eq_mul_norm, New.Patching.residueLineStabilizer, New.Patching.mem_residueLineStabilizer, New.Patching.mul_apply_zero_of_mem_residueLineStabilizer, New.Patching.firstEntry, New.Patching.coe_firstEntry, New.Patching.firstEntry_conj_diagGL, New.Patching.transfer_firstEntry_diagGL, New.Patching.map_toGL_transvection_eq_one, New.Patching.transfer_firstEntry_diagGL_mulSingle, New.Patching.transfer_firstEntry, New.Patching.transfer_comp_firstEntry, New.Patching.residueUnit, New.Patching.eq_residueUnit, New.Patching.reduceGL_mem_iff_mem_residuePreimage, New.Patching.reduceGL_mem_residueLineStabilizer_iff, New.Patching.firstEntry_reduceGL, New.Patching.det_reduceGL, New.Patching.det_firstEntry_reduceGL_eq_one_of_mem_proIwahori, New.Patching.exists_residue_log, New.Patching.map_eq_of_weights_modEq, New.Patching.weightedSum, New.Patching.weightedSum_apply, New.Patching.weightedSum_one, New.Patching.mul_weightedSum, New.Patching.weightedSum_mul, New.Patching.cosetNorm, New.Patching.cosetNormInv, New.Patching.cosetDerivative, New.Patching.cosetComponent, New.Patching.cosetNorm_mul_sum_mul, New.Patching.cosetNorm_mul_norm, New.Patching.transfer_eq_prod_cosetComponent, New.Patching.map_cosetNorm_mul_weightedSum_mul_cosetNormInv, New.Patching.map_sub_one_mul_weightedSum_valMinAbs, New.Patching.exists_map_valMinAbs_mul_sub_one, New.Patching.map_valMinAbs_eq_zero_of_shift, New.Patching.exists_map_nsmul_mul_sub_one_eq_sum_mul}

\begin{lemma}[Norms and logarithms]\label{lem:norms-logs}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $j\mkern-1mu\notin\mkern-1mu S$, $N_S\mkern-1mu=\mkern-1mu N'\mathrm{Nm}_j$ and $N_{S\cup\{j\}}=N'\partial_j$ for one $N'$, and $N_\emptyset=\mathrm{Nm}$. If $t$, $r$ commute with all $\mathcal A_j$, $\mathrm{Nm}_jt=0$ and $\partial_jt\equiv\mathrm{Nm}_jr$, then the coefficient of $\prod_{i\in J}X_i$ in
$\bigl(\sum_SN_S\prod_{i\in S}X_i\bigr)\cdot G\cdot(t-X_jr)$ is $\equiv0$, for every polynomial $G$ over the commutative ring of $t$, $r$.
\item Let $\sum_gg^{-1}\Psi g=n$, $\delta=n^2\delta'$ with $\delta'$ commuting with the group and with all $N_S$, and let each $g\in\Gamma_j$ have $Z$ with $n\partial_j(g-1)\equiv\mathrm{Nm}_jZ$ and $\delta'\mathrm{Nm}\,Z=0$. Then for $i\ge\#S$ there is $Y$ with
$\delta^iN_S\equiv Y\mathrm{Nm}$, and $Y=\delta^i$ if $S=\emptyset$.
\item Over a finite field, the transfer to $\GL_N$ of the first entry on the stabiliser of the line of the first basis vector is the determinant; so is, after any homomorphism $l$, the transfer of $l\circ$(first entry).
\item Let $m=0$ in the target of $\sigma$. Then $(\sum_hh)L_a(\sum_hh^{-1})\equiv L_{\mathrm{tr}(a)}$ for $a\colon H\to\Z/m$ and its transfer; $(\gamma-1)L_c\equiv-\mathrm{Nm}$ if $c(\gamma)=1$; and if right multiplication by $p\in H$ shifts the weight of $B$ by
$a(p)$, then $B(\nu)(\sum_hh^{-1})(g-1)\equiv B(1)Q$ for some $Q$.
\item If $\sigma$ is a reduction modulo $m/(2k)$ and $C$ is an additive map on weights killing every $f(\cdot-k)-f$, then $\sigma(C(\nu))=0$.
\item In the setting of (d), let $H$ fix $B(1)$ from the left, $\sum_{p\in H}p^{-1}\Psi p=n$, $Lg=L$ for all $g$ and $L\,B(1)=0$. If $R$ has no $\#H$-torsion, then $n\partial(g-1)\equiv\mathrm{Nm}\,Z$ with $LZ=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first claim is the definition, with $N'=\prod_{i\in S}\partial_i\prod_{i\notin S\cup\{j\}}\mathrm{Nm}_i$, the factors commuting. For the second, the coefficient of $\prod_{i\in J}X_i$ in $\mathcal N P$, $\mathcal N=\sum_SN_SX^S$ of degree at most one in each variable, is
$\sum_SN_{J\setminus S}[X^S]P$. For $P=G(t-X_jr)$ and $j\notin S$, $[X^S]P=t[X^S]G$ and $[X^{S\cup j}]P=t[X^{S\cup j}]G-r[X^S]G$. Pair $S\not\ni j$ with $S\cup\{j\}$ and write $J\setminus S=T\cup\{j\}$: the two terms are
$N'\partial_j\,t[X^S]G+N'\mathrm{Nm}_j(t[X^{S\cup j}]G-r[X^S]G)=N'(\partial_jt-\mathrm{Nm}_jr)[X^S]G+N'\mathrm{Nm}_jt[X^{S\cup j}]G\equiv0$.

(b) Induction on $S$. For $S=\emptyset$, $\delta^iN_\emptyset=\delta^i\mathrm{Nm}$. Let $S\ne\emptyset$, $i=e+1$, and $\mathcal A=n\delta'\delta^eN_S$. We show $\mathcal A(g-1)\equiv0$ for $g\in\Gamma_j$, for every $j$. If $j\notin S$, then $N_S=N'\mathrm{Nm}_j$ and
$\mathrm{Nm}_jg=\mathrm{Nm}_j$, so $\mathcal A(g-1)=0$. If $j\in S$, write $N_S=N'\partial_j$ with $N'\mathrm{Nm}_j=N_{S\setminus j}$; as $N'$ lies in the subrings other than $\mathcal A_j$, $\mathcal A(g-1)=\delta'\delta^eN'\cdot n\partial_j(g-1)\equiv\delta'\delta^eN_{S\setminus j}Z$. By the induction
hypothesis, $\delta^eN_{S\setminus j}\equiv Y\mathrm{Nm}$ ($e\ge\#S-1$), and $\delta'$, which commutes with $\delta^eN_{S\setminus j}$, is moved to its right first (as $Y$ need not commute with $\delta'$): $\delta'\delta^eN_{S\setminus j}Z=\delta^eN_{S\setminus j}\delta'Z\equiv Y\,\delta'\mathrm{Nm}\,Z=0$, $\delta'$
commuting with $\mathrm{Nm}$. As the factors generate $\Gamma$, $\mathcal Ag\equiv\mathcal A$ for all $g$, and $n\mathcal A=\sum_g\mathcal Ag^{-1}\Psi g\equiv\mathcal A\Psi\mathrm{Nm}$. Finally $\delta^{e+1}N_S=n^2\delta'\delta^eN_S=n\mathcal A$, so $Y=\mathcal A\Psi$ works.

(c) The transfer of a character $\lambda$ of the stabiliser $P$ of a line, at $g$, is the product over the orbits of $g$ on the lines of $\mathbb F^N$: an orbit of length $f$ through the line of $v$ contributes the scalar by which $g^f$ multiplies $v$. For
$g=\mathrm{diag}(x,1,\dots,1)$ the line of $e_1$ contributes $x$, and every other line contains a vector with a nonzero entry that $g$ fixes, contributing $1$. Conjugating by a permutation matrix gives the same for $x$ in place $i$. A
character of $\GL_N(\mathbb F)$ with values in $\mathbb F^\times$ is trivial on transvections, since $c\mapsto\tau(\text{transvection }c)$ is a homomorphism from a group of order $q$ to one of order $q-1$. Both the transfer and $\det$ are characters
agreeing on diagonal matrices and transvections, which generate $\GL_N(\mathbb F)$. The transfer is a product over the cosets, and $l$ commutes with products.

(d) The coefficient of $g$ in $(\sum_hh)L_a(\sum_hh^{-1})$ is $\sum_{h'}\nu(a(p_{h'}))$, where $gh'=hp_{h'}$ with $p_{h'}\in H$; modulo $m$ this is $\nu(\sum_{h'}a(p_{h'}))=\nu(\mathrm{tr}(a)(g))$, the transfer being the product of these components. For the
second, $(\gamma-1)L_c=\sum_g(\nu(c(g)-1)-\nu(c(g)))g$, and $\nu(x-1)-\nu(x)\equiv-1$ modulo $m$. For the third, right multiplication by $g$ permutes the $h^{-1}$ up to factors in $H$: $(\sum_hh^{-1})g=\sum_hp_hh^{-1}$ with $p_h\in H$. By hypothesis $B(\nu)p_h=B(\nu(\cdot-k_h))$, $k_h=a(p_h)$, and $\nu(x-k)\equiv\nu(x)-\nu(k)$ modulo $m$;
as $m=0$ in the target, weights that agree modulo $m$ have the same image, so $B(\nu)(p_h-1)h^{-1}\equiv-\nu(k_h)B(1)h^{-1}$, and $Q=-\sum_h\nu(k_h)h^{-1}$.

(e) Let $f(x)=\nu(x)(\nu(x)+k)$. As $\nu(x-k)=\nu(x)-k+m\epsilon(x)$ with $\epsilon$ integral, $f(x-k)-f(x)=-2k\nu(x)+mh(x)$ with $h$ integral. Applying $C$, $0=-2kC(\nu)+mC(h)$, so $2kC(\nu)\in mR$ and $\sigma(C(\nu))=0$.

(f) By the third part of (d), $n\partial(g-1)\equiv-(\sum_hh)\,nB(1)\,Q$. As $H$ fixes $B(1)$ from the left and $\sum_pp^{-1}\Psi p=n$, $nB(1)=\sum_pp^{-1}\Psi\,pB(1)=\sum_pp^{-1}\Psi B(1)=\mathrm{Nm}_H\Psi B(1)$, and $(\sum_hh)\mathrm{Nm}_H=\mathrm{Nm}$. Hence
$n\partial(g-1)\equiv\mathrm{Nm}\,Z$ with $Z=-\Psi B(1)Q$. Moreover $\#H\cdot L\Psi B(1)=L\,\mathrm{Nm}_H\Psi B(1)=L\,nB(1)=0$, using $Lp=L$, and $R$ has no $\#H$-torsion, so $L\Psi B(1)=0$ and $LZ=0$.
\end{proof}

\section{Even classes and triangles of auxiliary places}\label{sec:triangles}

Ribet's lemma (\cref{thm:ribet-lemma}) needs, for each character $\mathrm{cyc}^{-e}$ of the string, a triangle cost for the modules of character cocycles. These are cocycles in the
Tate twists $(O/\ell^\nu)(-e)$; their \emph{even} parts are controlled by auxiliary places in triangular position, chosen with Kummer maps over the real subfield, and their
\emph{odd} parts by a class number. No bound for the even classes themselves is needed: the reciprocity laws of the Kummer maps remove them.

\subsection{Even and odd classes}\label{ss:even-classes}
Let $E\subset\Omega$ be a CM field containing a primitive $5040$th root of unity, $F$ its maximal real subfield, $O$ a coefficient ring (the integers of a finite Galois extension of $\Q_\ell$ in $\bar\Q_\ell$), and
$G_\nu\subseteq G$ the elements fixing the $\ell^\nu$th roots of unity. For a set $S$ of places, the \emph{even classes} of exponent $e$ are the cocycles $c\colon G\to(O/\ell^\nu)(-e)$, unramified outside $\ell$, $S$ and $\bar S$, with
$c(g^c)=c(g)$, vanishing on the elements of trivial cyclotomic character in the decomposition groups above $\ell$; the \emph{odd classes} are the cocycles with the same local conditions, unramified off $\ell$, that
change sign under $g\mapsto g^c$. A family of places $w_j$ off $\ell$ with the chosen tame generators $\tau_j$ and elements $\varphi_j\in G_\nu$ is a \emph{tame generator family}. A \emph{triangle of primes} for an element $a$ is such a family,
indexed by a finite linear order $J$ with monotone exponents $0<\mathrm{ty}(j)<t$, such that: a finite set $s$ of test points of trivial cyclotomic character, with $(\#J+\#s+1)h\le c$, detects together with $a$ the
cocycles unramified off $\ell$, and for each exponent and each $g\in s$ the even classes unramified off $\ell$ take at some $\varphi_j$ of that exponent twice their value at $g$; an even class of exponent $\mathrm{ty}(j)$ that kills the
earlier $\tau_i$ and the earlier $\varphi_i$ of the same exponent has its value at $\tau_j$ killed by $\ell^h$; and $a$ separates the powers $\mathrm{cyc}(a)^{-e}$, $e<t$, up to $\ell^h$.
Moreover $4(\mathrm{cyc}(a)^{-e}-1)^2$ divides $\ell^h$ for $0<e<t$. The \emph{local set} above $\ell$ is the union of the inertia groups above $\ell$ if $e=0$, and otherwise the set of the elements of trivial cyclotomic character in the
decomposition groups above $\ell$; the even and odd classes vanish on it, and so does every cocycle that obeys the crystalline relations above $\ell$ (\cref{ss:B-padic}).
\lean{New.Selmer.evenClasses, New.Selmer.IsTameGeneratorFamily, New.Selmer.withConjInv, New.Selmer.withConjInv_true, New.Selmer.withConjInv_false, New.Selmer.IsPrimeTriangle, New.Selmer.IsAuxTwist, New.Selmer.four_dvd_cyclotomicChar_sub_one, New.Selmer.tateTwist_eq_one_of_cyclotomicChar_eq_one, New.Selmer.IsTameGeneratorFamily.cyclotomicInv_withConjInv_eq_one_and_dvd, New.Selmer.IsTameGeneratorFamily.mem_selmerModule_of_tame_eq_zero, New.Selmer.eq_zero_of_forall_mem_Z1_of_mem_evenClasses}

\begin{lemma}[Even parts and tame generators]\label{lem:even-parts}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $e\ne0$ the even part $c+c\circ(g\mapsto g^c)$ of a cocycle with values in $(O/\ell^\nu)(-e)$, unramified outside $\ell$, $S$, $\bar S$ and zero on the local set above $\ell$, is an even class.
\item A cocycle unramified off $S$ and the $w_j$, $\bar w_j$ that vanishes at the $\tau_j$ and at the $(\tau_j^c)^{-1}$ is unramified off $S$.
\item An element $b$ of $O/\ell^\nu$ killed by every additive map $u$ to $\Z/\ell^\nu$ for which $u\circ c$ is a cocycle, for an even class $c$, is zero.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Conjugation $g\mapsto g^c$ is an automorphism of $G$ that fixes the cyclotomic character, $\mathrm{cyc}(cgc)=\mathrm{cyc}(g)$, so $c\circ(g\mapsto g^c)$ is again a cocycle for $\mathrm{cyc}^{-e}$: $c((gh)^c)=c(g^c)+\mathrm{cyc}(g)^{-e}c(h^c)$. It carries the inertia and decomposition groups
above a place to those above the conjugate place, which is above $\ell$, in $S\cup\bar S$, or neither, as the original one; so it keeps the ramification conditions and, the cyclotomic character being fixed, the vanishing on the
local set (for $e\ne0$ this set does not depend on $e$). The sum $c+c\circ(g\mapsto g^c)$ is invariant under the involution $g\mapsto g^c$.

(b) At a place $A$ above $w_j$, which is not above $\ell$, the cyclotomic character, hence the twist, is trivial on inertia, so the cocycle restricted to the inertia group is a homomorphism to an $\ell$-power torsion group. It factors
through the tame quotient, wild inertia being pro-$p$ with $p\ne\ell$, and the $\ell$-part of the tame quotient is procyclic and topologically generated by the image of the chosen generator $\tau_j$. Hence it vanishes on the inertia
group at $A$. For another place $sA$ over $w_j$ and $g$ in its inertia group, $z(g)=z(s\cdot s^{-1}gs\cdot s^{-1})$ is $s\cdot z(s^{-1}gs)$ up to terms that cancel because $g$ acts as the identity, so $z$ vanishes there too. At $\bar w_j$ the same holds with the tame
generator $(\tau_j^c)^{-1}$ at the conjugate place $cA$.

(c) Characters with values in $\Q/\Z$ separate the points of $O/\ell^\nu$, and on an $\ell^\nu$-torsion group each of them factors through $\Z/\ell^\nu$; so $b=0$ if every additive $u\colon O/\ell^\nu\to\Z/\ell^\nu$ kills it. For each such $u$, $u\circ c$ is a continuous
cocycle for $\mathrm{cyc}^{-e}$ modulo $\ell^\nu$, as the twist acts by integers modulo $\ell^\nu$ and $u$ is additive.
\end{proof}

\subsection{Kummer maps}\label{ss:kummer-maps}
A Frobenius datum $x$ (a prime of degree one, a place of $\Omega$ above it and a Frobenius element) is \emph{$\nu$-split} if its prime is not above $\ell$ and its Frobenius element lies in $G_\nu$. For a finite family $x$ of $\nu$-split places,
a \emph{Kummer map} of exponent $e$ off a finite set $T$ of primes of $F$ is the restriction to $G$ of a relation over $F$ for the module $\Z/\ell^\nu$ with the action of $(\mathrm{cyc}^+)^{-e}$, $\mathrm{cyc}^+$ the extension of the cyclotomic
character to $\Gal(\Omega/F)$ that is $1$ at $c$: a locally constant equivariant homomorphism $y$ from $G_\nu$ to the Cartier dual, zero on inertia off $T$, satisfying reciprocity $\sum_py(\varphi_p)(z(\gamma_p))=0$ against the
cocycles $z$ over $F$ with the local conditions above $\ell$ and below $x$, for every finite family of distinct primes $p\notin T$.
\lean{New.Selmer.IsNuSplitPlace, New.Selmer.primeBelowPlus, New.Selmer.primeBelowPlus_star, New.Selmer.q_primeBelowPlus, New.Selmer.toGalPlus, New.Selmer.conjPlus, New.Selmer.isOpenEmbedding_toGalPlus, New.Selmer.index_range_toGalPlus, New.Selmer.isComplexConj_conjPlus, New.Selmer.conjPlus_mul_self, New.Selmer.isFrob_toGalPlus_iff, New.Selmer.toGalPlus_mem_inertiaGroup_iff, New.Selmer.cyclotomicChar_toGalPlus, New.Selmer.toGalPlus_conjGal, New.Selmer.notMem_range_toGalPlus, New.Selmer.exists_toGalPlus_eq_ite, New.Selmer.ofGalPlus, New.Selmer.toGalPlus_ofGalPlus, New.Selmer.toGalPlus_ofGalPlus_of_mem, New.Selmer.toGalPlus_ofGalPlus_of_notMem, New.Selmer.continuous_ofGalPlus, New.Selmer.ofGalPlus_mul_eq_or, New.Selmer.inertiaGroup_le_range_toGalPlus, New.Selmer.ofGalPlus_mem_inertiaAbove, New.Selmer.cyclotomicPlus, New.Selmer.cyclotomicPlus_apply, New.Selmer.continuous_cyclotomicPlus, New.Selmer.cyclotomicPlus_eq_one_of_mem_inertiaAbove, New.Selmer.cyclotomicPlus_eq_one_of_isComplexConj, New.Selmer.cyclotomicKerPlus, New.Selmer.cyclotomicPlusMod, New.Selmer.cyclotomicPlusMod_apply, New.Selmer.cyclotomicKerPlus_le_ker, New.Selmer.isOpen_ker_cyclotomicPlusMod, New.Selmer.tateTwistPlus, New.Selmer.tateTwistPlus_ρ, New.Selmer.tateTwistPlus_ρ_eq_one, New.Selmer.cyclotomicPlusMod_eq_one, New.Selmer.familyPlace, New.Selmer.exists_familyPlace_eq, New.Selmer.isPlaceOver_familyPlace, New.Selmer.exists_isFrob_familyPlace, New.Selmer.familyPrimes, New.Selmer.mem_familyPrimes, New.Selmer.cyclotomicPlusMod_eq_one_of_mem_decompGroup, New.Selmer.kummerSetting, New.Selmer.IsKummerMap, New.Selmer.HasKummerType, New.Selmer.HasKummerType.map_one, New.Selmer.HasKummerType.map_inv, New.Selmer.HasKummerType.map_pow, New.Selmer.IsKummerMap.hasKummerType, New.Selmer.comp_ofGalPlus_mem_Z1, New.Selmer.two_nsmul_comp_ofGalPlus_mem_cocycles, New.Selmer.primeBelowPlus_mem_of_mem_conjClosure, New.Selmer.IsKummerMap.sum_eq_zero, New.Selmer.exists_isTameGeneratorFor_toGalPlus, New.Selmer.exists_apply_eq_nsmul_of_mem_evenClasses, New.Selmer.IsKummerMap.nsmul_apply_tameGenerator_eq_zero, New.Selmer.reductionModL, New.Selmer.kummerReductions, New.Selmer.natCast_dvd_sub_of_cast_eq, New.Selmer.exists_apply_toGalPlus_eq_ofZMod, New.Selmer.finite_kummerReductions, New.Selmer.card_reductions_le, New.Selmer.exists_card_lt_finrank_kummerReductions}

Write $G_F=\Gal(\Omega/F)\supseteq G$ and $\mathrm{cyc}^+$ for the character of $G_F$ that is $\mathrm{cyc}$ on $G$ and $1$ at $c$: the cyclotomic character times the quadratic character of $E/F$. The map $G_F\to G$ sending $g$ and $gc$ to $g$,
$g\in G$, is continuous, and multiplicative up to replacing the second factor $s$ by $s^c$. The extension $E/F$ is unramified at the finite places: otherwise an element of inertia would act on $E$ as complex conjugation, but there is an
integer $y$ of $E$ with $y-\bar y$ a unit (from the roots of unity of order $5040$ in $E$), which would lie in the prime below the place. A \emph{tame generator normalised over $F$} at a prime of degree one of $E$ is an element of inertia in $G$
that moves an $m$-th root of a uniformiser of $F$ by the fixed root of unity; such generators exist.

\begin{proposition}[Kummer maps]\label{prop:kummer-maps}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A Kummer map $\psi$ is locally constant; on $G_\nu$ it is a homomorphism negated by complex conjugation, and conjugation by $g$ multiplies it by $\mathrm{cyc}(g)^{e+1}$.
\item (Reciprocity.) For $\nu$-split places $w_j$ above distinct primes of $F$ outside $T$ and an even class $z$ of exponent $e$ for $w$ vanishing at the Frobenius elements of $x$, $\sum_j\psi(\varphi_j)\cdot2z(\gamma_j)=0$. In particular,
if $\psi$ vanishes at the Frobenius elements of $w$ except at $w_j$, every multiple of $2\psi(\varphi_j)$ kills $z(\tau_j)$.
\item If $E$ has at least four infinite places, for every finite family of $\nu$-split places above distinct primes of $F$ there is $T$ such that the reductions modulo $\ell$ of the Kummer maps span a space of dimension
larger than the number of places.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The relation $y$ of $\psi$ is a locally constant homomorphism on $G_\nu$, and $y(g)(a)=a\psi(g)/\ell^\nu$ determines $\psi$, both sides being additive in $a$ and agreeing at $1$. By the transformation law of a relation,
$y(gug^{-1})=\mathrm{cyc}(g)\cdot y(u)\circ g^{-1}$, and $g^{-1}$ acts on $\Z/\ell^\nu$ by $\mathrm{cyc}^+(g)^e$; so conjugation by $g\in G_F$ multiplies $\psi$ by $\mathrm{cyc}(g)\mathrm{cyc}^+(g)^e$. For $g\in G$ this is $\mathrm{cyc}(g)^{e+1}$, and for $g=c$ it is $\mathrm{cyc}(c)=-1$.

(b) \emph{Extension to $F$.} Replacing $z$ by $u\circ z$ for the additive maps $u$ to $\Z/\ell^\nu$ (\cref{lem:even-parts}(c)) we may assume $z$ has values in $\Z/\ell^\nu$. Put $z^+(g)=z^+(gc)=z(g)$ for $g\in G$. As $z$ is invariant under $g\mapsto g^c$, $z^+$ is a cocycle of
$G_F$ for $(\mathrm{cyc}^+)^{-e}$, and $2z^+$ lies in the cocycles of the Kummer setting for the primes $P$ below the $w_j$: it vanishes at complex conjugations; it is unramified off $S_0\cup P$, as $E/F$ is unramified at the finite places;
above $\ell$, for $g$ in the decomposition group with $\mathrm{cyc}^+(g)=1$, $2z^+(g)=z^+(g^2)$ with $g^2$ in $G$, in the decomposition group and in $\ker\mathrm{cyc}$, where $z$ vanishes; and below $x$, the decomposition group is topologically
generated by inertia and a Frobenius element and lies in $\ker\mathrm{cyc}^+$ modulo $\ell^\nu$, $x$ being $\nu$-split, so $2z^+$ restricted to it is a homomorphism vanishing at the Frobenius element (by hypothesis) and on inertia ($z$ being
unramified there). \emph{Reciprocity.} The primes of $F$ below the $w_j$ split in $E$, with the arithmetic Frobenius elements $\varphi_j^{-1}$, and the $\gamma_j$ are tame generators normalised over $F$. The reciprocity of the relation gives
$\sum_jy(\varphi_j^{-1})(2z^+(\gamma_j))=0$, that is $-\sum_j\psi(\varphi_j)\cdot2z(\gamma_j)/\ell^\nu=0$. \emph{One term.} If $\psi(\varphi_i)=0$ for $i\ne j$, then $2\psi(\varphi_j)z(\gamma_j)=0$. On the inertia group at $w_j$ the cocycle $z$ is a homomorphism
through the procyclic $\ell$-part of tame inertia (\cref{lem:even-parts}(b)), so $z(\tau_j)$ is a multiple of $z(\gamma_j)$; hence $n=2\psi(\varphi_j)a$ kills $z(\tau_j)$.

(c) Apply \cref{thm:B-relations-mod-l} over $F$ to $M=\Z/\ell^\nu$ with the action $(\mathrm{cyc}^+)^{-e}$, $U=G_\nu$, $\kappa=\mathrm{cyc}^+$ and the local conditions of the Kummer setting. The hypotheses hold: $M[\ell]$ has $\ell$ elements; $\mathrm{cyc}^+$ takes
values in $1+4\Z_\ell$, since $E$ contains the fourth roots of unity and $\mathrm{cyc}^+(c)=1$; its kernel lies in $G_\nu\cup G_\nu c$; and $F$ has as many infinite places as $E$, at least four. Hence for some $T\supseteq S_0$ the reductions of the relations
off $T$ number at least $\ell^{k+1}$, with $k$ at least the number of the given places, their primes below being distinct and off $\ell$. A relation is determined by its Kummer map, and its reduction by the reduction of the Kummer map,
so the reductions of the Kummer maps span a space with at least $\ell^{k+1}$ elements, of dimension at least $k+1$.
\end{proof}

\subsection{Triangles of primes}\label{ss:prime-triangles}
\lean{New.Selmer.mul_prod_pow_sub_pow_dvd, New.Selmer.linearIndependent_of_notMem_span_Iio, New.Selmer.surjective_of_linearIndependent_cast, New.Selmer.exists_isKummerMap_notMem_span, New.Selmer.exists_apply_eq_prod_mul, New.Selmer.exists_separating_element, New.Selmer.additive_apply_pow_mul_conj, New.Selmer.HasKummerType.eventually_eq_two_mul, New.Selmer.evenClasses_eventually_eq_two_nsmul, New.Selmer.exists_forall_of_wellFoundedLT, New.Selmer.TriangleEntry, New.Selmer.TriangleEntry.MayFollow, New.Selmer.eventually_primeBelowPlus_notMem, New.Selmer.TriangleEntry.exists_mayFollow, New.Selmer.TriangleEntry.nonempty, New.Selmer.TriangleEntry.exists_forall_mayFollow, New.Selmer.TriangleEntry.primeBelowPlus_injective_of_mayFollow, New.Selmer.TriangleEntry.isTameGeneratorFamily, New.Selmer.TriangleEntry.nsmul_tameGenerator_eq_zero_of_mayFollow, New.Selmer.IsNuSplitPlace.prime_pow_dvd_q_sub_one, New.Selmer.isConjApart_of_injective_primeBelowPlus, New.Selmer.exists_isPrimeTriangle}
\lean{New.Selmer.add_conjGal_mem_evenClasses, New.Selmer.apply_withConjInv_false_eq_neg, New.Selmer.apply_eq_zero_of_mem_obeying_crysRelations, New.Selmer.relLength_torsionBy_le_length_shaOdd, New.Selmer.hasTriangleCost_tateTwist}

\begin{lemma}[Choosing the next place]\label{lem:next-place}
Let $\nu>0$, $t+2\le y$, $\mathrm{cyc}(\gamma)^a-1\mid\ell^h$ for $0<a<t$, $4\mid\ell^{3h}$, and let $W$ contain most Frobenii near $\delta^{\ell^\nu}g'$ for some $\delta$ of trivial cyclotomic character, for every $g'$. Let finitely many places above distinct primes
of $F$ carry maps $\psi_i$ of Kummer type of exponents $\mathrm{ty}(i)$, those of exponent $e$ independent modulo $\ell$, and let $g$ have trivial cyclotomic character.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is $u\in G_\nu$ with $\psi_i(u)=0$ for all $i$ and $\psi_0(u)=\prod_{k\ne e}(\mathrm{cyc}(\gamma)^e-\mathrm{cyc}(\gamma)^k)$, for a new Kummer map $\psi_0$ of exponent $e$ for the earlier places of exponent $e$ whose reduction is outside the span of theirs.
\item There is a new place $x_0$ with Frobenius datum in $W$, above a new prime of $F$ avoiding the primes excluded by all the maps, such that the earlier maps vanish at its Frobenius element $\varphi$, $2\psi_0(\varphi)$ divides $\ell^{yh}$, and
every even class of exponent $e$ unramified off $\ell$ takes at $\varphi$ twice its value at $g$.
\item In a family of places chosen in this way along a finite linear order, an even class of exponent $\mathrm{ty}(j)$ that vanishes at the earlier $\tau_i$ and at the earlier $\varphi_i$ of the same exponent has its value at $\tau_j$ killed by
$\ell^{yh}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{prop:kummer-maps}(c) the reductions of the Kummer maps of exponent $e$ for the earlier places of exponent $e$, off a suitable $T_0$, span more dimensions than there are earlier maps, so some $\psi_0$ has its reduction outside
their span. The maps of exponent $e$ together with $\psi_0$ are homomorphisms on $G_\nu$ with independent reductions, so by Nakayama's lemma they are jointly onto: some $g_1\in G_\nu$ has $\psi_0(g_1)=1$ and $\psi_i(g_1)=0$ for $\mathrm{ty}(i)=e$. For
$c=\mathrm{cyc}(\gamma)$ and a map $\psi$ of exponent $d$, conjugation by $\gamma$ followed by the power $c^{-1}$ (an integer modulo $\ell^\nu$) multiplies $\psi$ by $c^{-1}c^{d+1}=c^d$; combining such operations as products and quotients in $G_\nu$, some $u$
has $\psi(u)=\prod_{k\ne e}(c^d-c^k)\psi(g_1)$ for every map $\psi$ of exponent $d$. This vanishes for $d\ne e$, and for $d=e$ it is the product times $\psi(g_1)$.

(b) \emph{The target.} Let $\sigma=\delta^{\ell^\nu}\,g\,g^c\,u\,(u^c)^{-1}$, with $\delta$ given by the hypothesis on $W$ for $g'=gg^cu(u^c)^{-1}$; it lies in $G_\nu$. For a map $\psi$ of Kummer type, a homomorphism on $G_\nu$ negated by complex conjugation,
$\psi(\sigma)=\ell^\nu\psi(\delta)+\psi(g)-\psi(g)+\psi(u)+\psi(u)=2\psi(u)$, as $g$, $\delta$ have trivial cyclotomic character and so lie in $G_\nu$. For an even class $z$ of exponent $e$ unramified off $\ell$, a homomorphism on $G_\nu$ with values killed by $\ell^\nu$
and invariant under $g\mapsto g^c$, $z(\sigma)=z(g)+z(g)+z(u)-z(u)=2z(g)$. These identities hold near $\sigma$: the maps are locally constant, and there are finitely many even classes unramified off $\ell$ with values in $\Z/\ell^\nu$, to
which the general ones reduce by \cref{lem:even-parts}(c). \emph{Chebotarev.} The filter of most Frobenii near $\sigma$ is proper (\cref{thm:B-classfield}(d)); so some Frobenius datum $x_0\in W$ lies near $\sigma$ and avoids the finitely many
primes above $\ell$, below the earlier places, and in the sets excluded by the maps. Its Frobenius element $\varphi$ has $\psi_i(\varphi)=2\psi_i(u)=0$, $\psi_0(\varphi)=2\psi_0(u)$ and $z(\varphi)=2z(g)$, and $x_0$ is $\nu$-split, $\varphi$ being near $\sigma\in G_\nu$. \emph{The divisibility.}
$2\psi_0(\varphi)=4\prod_{k\ne e}(c^e-c^k)$, and $c^e-c^k=c^k(c^{e-k}-1)$ or $-c^e(c^{k-e}-1)$ divides $\ell^h$; as $4\mid\ell^{3h}$ and there are $t-1$ factors, $2\psi_0(\varphi)$ divides $\ell^{3h}\ell^{(t-1)h}=\ell^{(t+2)h}$, which divides $\ell^{yh}$ as $t+2\le y$.

(c) Let $z$ be such an even class, of exponent $e=\mathrm{ty}(j)$. It vanishes at the earlier $\tau_i$, hence, being even, at the $(\tau_i^c)^{-1}$, so it is unramified at the earlier places (\cref{lem:even-parts}(b)): an even class for the places from $j$
on. The $j$-th map $\psi_j$ is a Kummer map for the earlier places of exponent $e$, at whose Frobenius elements $z$ vanishes, and it vanishes at the Frobenius elements of the later places, chosen after it; the places from $j$ on lie
above distinct primes of $F$ outside its excluded set. By \cref{prop:kummer-maps}(b), every multiple of $2\psi_j(\varphi_j)$ kills $z(\tau_j)$, and $\ell^{yh}$ is one by (b).
\end{proof}

\begin{theorem}[Triangles exist]\label{thm:triangles}
Let $E$ have at least four infinite places and lie in the cyclotomic field of level $N_E$, let $N_E+t<y$, let $\gamma$ generate $G$ modulo the kernel of $\mathrm{cyc}$, let $\mathrm{cyc}(\gamma)^a-1$ divide $\ell^h$ for $0<a<t$, let $\ell\le y^2$ or
$h=0$, and let a set $W$ of Frobenius data contain most Frobenii near $\delta^{\ell^\nu}g$ for some $\delta$ of trivial cyclotomic character, for all $\nu$ and $g$. Then there is a finite linear order $J$ with a monotone exponent map such that for
each $\nu>0$ some places of level $\ell^\nu$ indexed by $J$ have their Frobenius data in $W$ and form a triangle of primes for $\gamma^{-1}$ with $h$ replaced by $yh$ and $c=y^{22}h$.
\end{theorem}

\begin{proof}
\emph{Test points.} By \cref{thm:B-detecting}(a) for $g_0=\gamma^{-1}$ there is a finite set $s$ of elements of trivial cyclotomic character, with $\#s\le y^{20}$ when $N_E\le y$ and $\ell\le y^2$, such that a cocycle in a Tate twist modulo $\ell^n$ unramified off $\ell$
that vanishes at $\gamma^{-1}$ and on $s$ is zero. \emph{The order.} Let $J$ be the set of the pairs $(e,g)$ with $0<e<t$ and $g\in s$, ordered lexicographically with the exponent first (after well-ordering $s$), and $\mathrm{ty}(e,g)=e$, which is
monotone. \emph{The choice.} Fix $\nu>0$. Since $4\mid\mathrm{cyc}(\gamma)^e-1\mid\ell^h$ for $e>0$ (the cyclotomic character is $\equiv1$ modulo $4$ on $G$), $4(\mathrm{cyc}(\gamma)^e-1)^2$ divides $\ell^{3h}$, and $4\mid\ell^{3h}$ unless $J$ is empty. By well-founded recursion along $J$, choose at
each $j=(e,g)$ a map and a place by \cref{lem:next-place}(a), (b) with the test element $g$; by induction the earlier maps of exponent $e$ are independent modulo $\ell$, a family none of whose members lies in the span of the earlier
ones being independent. \emph{The triangle.} The places lie above distinct primes of $F$, so they are distinct from each other and from their conjugates, and are $\nu$-split, so their norms are $\equiv1$ modulo $\ell^\nu$: they are
Taylor--Wiles places of level $\ell^\nu$, with Frobenius data in $W$. The conditions of a triangle of primes for $\gamma^{-1}$, with $yh$ in place of $h$ and $c=y^{22}h$: the detection is that of the test points; at the place $(e,g)$ the even
classes unramified off $\ell$ take twice their value at $g$ (\cref{lem:next-place}(b)); the triangle condition is \cref{lem:next-place}(c); $\prod_{k\ne e}(u^e-u^k)$, $u=\mathrm{cyc}(\gamma)$, divides $\ell^{(t-1)h}\mid\ell^{yh}$, and $4(u^e-1)^2\mid\ell^{3h}\mid\ell^{yh}$;
finally $\#J+\#s+1\le t\#s+2y^{20}\le(t+2)y^{20}\le y^{21}$, so $(\#J+\#s+1)\,yh\le y^{22}h$. If $h=0$ the bounds are trivial.
\end{proof}

\begin{theorem}[Triangle cost of Tate twists]\label{thm:triangle-cost}
Let the $w_j$ form a triangle of primes for $g_0$ up to $\ell^h$, $e<t$, and $Z$ a module of cocycles with values in $(O/\ell^\nu)(-e)$, unramified off $\ell$ and the $w_j$, $\bar w_j$, such that $\mathrm{cyc}(g_0)^{-e}-1$ kills the value at
$g_0$ of each member unramified off $\ell$. Let $b$ bound the length of $Z$ modulo the functions obeying the crystalline relations above $\ell$, plus the length of the odd classes. Then $Z$ has triangle cost $b$ along the $j$
of type $e$, up to $\ell^h$.
\end{theorem}

\begin{proof}
Put $\tau'_j=(\tau_j^c)^{-1}$ and $\varphi'_j=(\varphi_j^c)^{-1}$, and take for the set of the triangle cost the local set $\Lambda$ above $\ell$. \emph{Values at the inverse conjugates.} The $\tau_j$ and $\varphi_j$ act as the identity on $(O/\ell^\nu)(-e)$
($\mathrm{cyc}(\tau_j)=1$, $\mathrm{cyc}(\varphi_j)\equiv1$ modulo $\ell^\nu$), and where the action is trivial a cocycle has $z(g^{-1})=-z(g)$; so $z(\tau'_j)=-z(\tau_j^c)$ and $z(\tau_j)=z(\tau'_j)$ exactly when the even part $z+z\circ(g\mapsto g^c)$ vanishes at
$\tau_j$, and likewise for $\varphi_j$.

(a) Let $j$ have type $e$ (so $e>0$) and let $z\in Z$ vanish on $\Lambda$ and agree at the earlier pairs. By \cref{lem:even-parts}(a) its even part is an even class of exponent $e$ for the places $w_j$; it vanishes at the earlier $\tau_i$ and
at the earlier $\varphi_i$ of exponent $e$. By the triangle, $\ell^h$ kills its value at $\tau_j$, so $\ell^hz(\tau_j)=\ell^hz(\tau'_j)$.

(b) \emph{The first term.} A cocycle obeying the crystalline relations above $\ell$ vanishes on $\Lambda$: conjugating $g\in\Lambda$ by some $s$ into the decomposition group of the chosen place above its prime, crystalline cocycles vanish at
$sgs^{-1}$, and computing $z(s^{-1}\cdot sgs^{-1})=z(gs^{-1})$ in two ways gives $z(g)=0$. Hence the length of $Z$ modulo the functions vanishing on $\Lambda$ is at most its length modulo those obeying the crystalline relations.
\emph{The second term.} Let $S'\le Z$ consist of members vanishing on $\Lambda$, at all $\tau_j$, $\tau'_j$, and agreeing at $\varphi_j$, $\varphi'_j$ for $\mathrm{ty}(j)=e$. Its members are unramified off $\ell$ (\cref{lem:even-parts}(b)). If $e=0$ there is no sign condition and $S'$
lies in the odd classes. If $e\ne0$, the map $z\mapsto z\circ(g\mapsto g^c)-z$ sends $S'$ into the odd classes. Its kernel consists of even $z$; for such $z$ the agreement at $\varphi_j$, $\varphi'_j$ gives $2z(\varphi_j)=0$, and for each test point $g$
some $j$ of exponent $e$ has $z(\varphi_j)=2z(g)$, so $4z(g)=0$. With $d=\mathrm{cyc}(g_0)^{-e}-1$, which kills $z(g_0)$, the cocycle $4dz$ vanishes at $g_0$ and at the test points, so it is zero; and $4d$ divides $4d^2$, which divides
$\ell^h$. Hence the kernel is killed by $\ell^h$, and the length of $S'$ modulo its $\ell^h$-torsion is at most the length of the odd classes. The two terms add up to at most $b$.
\end{proof}

\section{The bound for denominators}\label{sec:denominators}

This section applies Ribet's lemma to the Galois representations of the systems of Hecke eigenvalues in a space of forms and proves the bound for the denominator of the
projection to the lifts (\cref{thm:denominator-bound}). The auxiliary places of a triangle are added to the level; the tie parameters are realised by first-order
deformations of the norm maps from the deep auxiliary level to the base level; and the top coefficient of Ribet's element, an operator in the Hecke algebra, clears the
denominator.

\subsection{The Hecke algebra and tied traces}\label{ss:tied-traces}
Let base data $B$ fix a type of forms; the forms of level $L$ have principal level at auxiliary places $L_j$ and maximal level at the other places off the places of the data. A \emph{system} of level $L$ is an
isotypic space (forms with given Hecke eigenvalues at almost all places) containing a nonzero form of level $L$; it has a Galois representation $x.\mathrm{gal}$. The \emph{Hecke algebra} $\mathbb T$ is the ring of $\ell$-adic
functions $t$ on systems such that scaling each system $x$ by $\iota^{-1}(t(x))$ preserves the integral forms. Let $N_x$ be the twist of $x.\mathrm{gal}$ by a character $a$ trivial at the tame generators. The \emph{trace}
$\operatorname{tr}[P(h)g]$ is the function $x\mapsto\operatorname{tr}(P(N_xh)N_xg)$. For polynomials $H_j$ and variables $\alpha_j$, the \emph{tied ideal} $\mathfrak a\subseteq\mathbb T[\alpha]$ is generated by the $\ell^\nu\operatorname{tr}[g]$ and the traces
$\operatorname{tr}[(\gamma_j-1-\alpha_j(\varphi_j-1)H_j(\varphi_j))g]$ of the tied relations.
\lean{New.Patching.TaylorWilesPlaces.LocalChoice, New.Patching.TaylorWilesPlaces.nonempty_localChoice, New.Patching.TaylorWilesPlaces.LocalChoice.indLine, New.Patching.TaylorWilesPlaces.LocalChoice.indDet, New.Patching.TaylorWilesPlaces.LocalChoice.diamond, New.Patching.TaylorWilesPlaces.LocalChoice.transfer_indLine, New.Patching.TaylorWilesPlaces.LocalChoice.indDet_diamond, New.Patching.BaseLevel.placeRep, New.Patching.BaseLevel.lineRep, New.Patching.BaseLevel.commute_heckeAction_residueRep, New.Patching.BaseLevel.localFormRep_apply_eq_lineRep, New.Patching.BaseLevel.mem_levelSpace_proIwahori, New.Patching.BaseLevel.mem_parahoricEigenspace_line, New.Patching.BaseLevel.mem_parahoricEigenspace_det, New.Patching.BaseLevel.heckeEigenvalues_mem_heckeAlgebra, New.Patching.BaseLevel.IsGalRepTwist, New.Patching.BaseLevel.IsGalRepTwist.coe_apply, New.Patching.BaseLevel.charpoly_coeff_mem_heckeAlgebra, New.Patching.BaseLevel.IsCongruent, New.Patching.BaseLevel.exists_indicator_isCongruent, New.Patching.BaseLevel.traceElement, New.Patching.BaseLevel.tameTrace, New.Patching.BaseLevel.tameTrace_one, New.Patching.BaseLevel.tiedIdeal, New.Patching.BaseLevel.weightedSum_mul_heckeAction_eq_of_eigen, New.Patching.BaseLevel.tameTrace_smul_eq_diamond_sub_one, New.Patching.BaseLevel.aevalHecke, New.Patching.BaseLevel.tameTrace_smul_eq_aevalHecke, New.Patching.BaseLevel.weightedSum_indDet_mul_tameTrace, New.Patching.BaseLevel.norm_mul_traceElement_tameGenerator_eq_zero, New.Patching.BaseLevel.weightedSum_indLine_mem_levelSpace, New.Patching.BaseLevel.exists_aevalHecke_weightedSum, New.Patching.BaseLevel.map_aevalHecke_valMinAbs_mul_tameTrace, New.Patching.BaseLevel.lineRep_mul_eq_self, New.Patching.BaseLevel.heckeAction_mul_norm_mul_eq_zero}

At an auxiliary place $w=w_j$ of norm $q$, with $\ell^\nu\mid q-1$, a \emph{local choice} is a uniformiser $\varpi$ and a unit $z$ whose local Artin symbols are the classes of $\varphi_j$ and of $\gamma_j$, together with a logarithm
$\mathrm{ind}\colon\F_w^\times\to\Z/\ell^\nu$ with $\mathrm{ind}(\bar z)=1$; local choices exist by local class field theory, $\bar z$ generating $\F_w^\times$ modulo $\ell^\nu$-th powers. On $\GL_n(\F_w)$ we use $\mathrm{ind}\circ\det$, and on the stabiliser $P$ of the
line of the first basis vector the logarithm $\mathrm{ind}_1(g)=\mathrm{ind}(g_{11})$ of the first entry. A \emph{weighted norm} over a finite group $\Gamma$ acting on forms, for a homomorphism $\chi\colon\Gamma\to\Z/\ell^\nu$ and a weight $f\colon\Z/\ell^\nu\to\Z$,
is $\sum_{\gamma}f(\chi(\gamma))\gamma$. Two systems are \emph{congruent} if the characteristic polynomials of their representations $N$ agree modulo the maximal ideal at every Galois element.

\begin{proposition}[The dictionary at an auxiliary place]\label{prop:dictionary}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The coefficients of the characteristic polynomials of the $N_xg$, and the indicator of the systems congruent to a given one, lie in $\mathbb T$.
\item At an auxiliary place $w$ off the base level, the tame generator acts as a diamond operator: on a form on which $\GL_n(\F_w)$ acts through $\psi\circ\mathrm{ind}\circ\det$, $\operatorname{tr}[(\gamma-1)gp(\varphi)]=(\langle\gamma\rangle-1)\operatorname{tr}[gp(\varphi)]$, with
$\langle\gamma\rangle=\mathrm{diag}(\bar z,1,\dots,1)$.
\item The Frobenius element acts through a normalised Hecke operator: if the stabiliser of a line acts through $\psi\circ\mathrm{ind}$ of the first entry with $\psi(n!)\ne1$, then $\operatorname{tr}[(\gamma-1)gp(\varphi)]=p(\tilde U)\operatorname{tr}[(\gamma-1)g]$,
$\tilde U=a(\varphi)U$ with $U$ the Hecke operator of $\mathrm{diag}(\varpi,1,\dots,1)$ for the pro-unipotent Iwahori subgroup.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) \emph{Eigenvalues.} At a place $w$ of prime norm off the level $L$, the function sending a system to its $j$-th Hecke eigenvalue at $w$, read in $\bar\Q_\ell$, lies in $\mathbb T$: the Hecke operator is supported at a place not above $\ell$, an integral
combination of translations, and keeps the integral forms. \emph{Coefficients.} The twist by $a$ multiplies the $i$-th coefficient of the characteristic polynomial of $N_xg$ by a power of $a(g)$. The untwisted coefficients are limits, along
Frobenius elements near $g$ (\cref{thm:B-classfield}(d)), of coefficients of Hecke polynomials (\cref{ss:B-galois}), which are integers times eigenvalues; $\mathbb T$ is closed under such limits, the systems being finitely many and the
integral structure being preserved coefficientwise. \emph{The indicator.} For each system $x'$ not congruent to $\pi$ choose a coefficient $c_{x'}\in\mathbb T$ whose values at $x'$ and $\pi$ are incongruent, and put $s_\pi=\prod_{x'}(c_{x'}-c_{x'}(x'))$.
It vanishes at every non-congruent $x'$ and has norm at least $1$ at each $x$ congruent to $\pi$, since then $c_{x'}(x)\equiv c_{x'}(\pi)\not\equiv c_{x'}(x')$. The indicator is $1-\prod_{x}(1-s_\pi/s_\pi(x))$ over the congruent $x$, an integral polynomial in $s_\pi$ with
coefficients of norm at most $1$; this is the idempotent of one factor of the decomposition of a finite algebra over a henselian local ring.

(b) Let $y$ be a form of the system $x$ on which $\GL_n(\F_w)$ acts through $\psi\circ\mathrm{ind}\circ\det$. The maximal compact subgroup at $w$ acts on $y$ by $k\mapsto\psi(\mathrm{ind}(\det k))$, and the pro-$p$ Iwahori subgroup fixes $y$. By local--global
compatibility for Iwahori eigenvectors (\cref{thm:B-galois}(b)), inertia at $w$ acts on $N_x$ through the characters $\psi\circ\mathrm{ind}$ of the torus, all equal on the image of $\gamma$; so every eigenvalue of $N_x(\gamma)$ is $\iota(\psi(\mathrm{ind}\,\bar z))=\iota(\psi(1))$.
$N_x(\gamma)$ has finite order (inertia at $w\nmid\ell$ acts on $N_x$ through a finite quotient, $a$ being trivial at $\gamma$), hence is semisimple, hence the scalar $\iota\psi(1)$. On the other side the diamond $\langle\gamma\rangle$ acts on $y$ by
$\psi(\mathrm{ind}\det\langle\gamma\rangle)=\psi(1)$. Both sides of the claim, applied to $y$, are $(\psi(1)-1)\operatorname{tr}[gp(\varphi)]y$.

(c) On such a form the pro-unipotent Iwahori subgroup acts as the identity: an element of the stabiliser with first entry and determinant $1$ fixes the form, and the pro-unipotent Iwahori subgroup reduces into such elements.
The parahoric of the line acts by $k\mapsto\psi(\mathrm{ind}\,k_{11})$. By \cref{thm:B-galois}(b) the polynomial $\prod_i(X-\iota\xi_i(\varpi))$ of the Iwahori eigencharacter kills Frobenius on the Galois side, and the operator $U$ acts on the Iwahori-fixed vectors
of this eigencharacter with the eigenvalue attached to the first entry. Hence, in traces against an element $T$ of the Galois group, a polynomial in $\tilde U$ applied to $y$ acts as the same polynomial in the Frobenius matrix on the
summand where inertia acts by $\psi$; the factor $\gamma-1$ projects to this summand, as on the other summands inertia acts as the identity and $\psi(n!)\ne1$ separates them ($\psi$ is nontrivial on the image of $\mathrm{ind}$ of the elements of order dividing
$n!$). This gives the identity.
\end{proof}

\subsection{The family at the auxiliary places}\label{ss:aux-family}
Let $\mathrm{Nm}_j$ be the sum over $\GL_n(\F_{w_j})$, $n_{\rm Aut}$ the common multiple of the
stabiliser orders, and $\equiv$ equality after a reduction killing every operator $T$ with $\ell^\nu\mid2n!\,T$.
\lean{New.Selmer.exists_integral_combination_norm_ge, New.Selmer.exists_diagonal_mem_norm_ge, New.Selmer.pow_finrank_le_nnnorm_det, New.Selmer.norm_coeff_lt_one_of_mul_monic, New.Selmer.norm_eval_one_lt_one, New.Selmer.exists_integral_multiple_eval_one, New.Selmer.exists_one_le_nnnorm_one_sub_pow_mul_root, New.Selmer.exists_eventually_one_le_norm_eval_charpoly, New.Selmer.norm_coeff_comp_sub_charpoly_smul_lt_one, New.Selmer.normalizingAvatar_eq_of_isFrob, New.Selmer.isRoot_hecke_chain, New.Selmer.prod_X_sub_C_dvd_comp_of_hasHeckePolyAt, New.Selmer.eventually_exists_hasRootChain, New.Selmer.orthogonal_mem_invtSubmodule_heckePolyOnForms, New.Selmer.le_of_isotypic_mem}
\lean{New.Patching.BaseLevel.integralEnd_mul_apply, New.Patching.BaseLevel.isSMulRegular_integralEnd, New.Patching.BaseLevel.map_traceElement_sub_pow_mul, New.Patching.BaseLevel.exists_mul_traceElement_tameGenerator_eq_frob, New.Patching.BaseLevel.commute_of_mem_localOperators_of_ne, New.Patching.BaseLevel.exists_deformed_norm_family, New.Patching.BaseLevel.exists_norm_apply_eq_smul, New.Patching.BaseLevel.sub_dvd_pow_sub_smul_pow, New.Patching.BaseLevel.heckeAction_pow_apply, New.Patching.BaseLevel.norm_mul_heckeAction_apply, New.Patching.BaseLevel.sum_mul_residueRep_apply_eq_smul, New.Patching.BaseLevel.smul_top_coeff_mem_ellIntegralForms, New.Patching.BaseLevel.C_prod_sub_prod_mul_mem, New.Patching.BaseLevel.exists_heckeAlgebra_ribetElement, New.Patching.BaseLevel.exists_diagOp_mem_ellIntegralForms}

We first collect four facts. For a descent pair $O$ and an isotypic space $x$ write $u_x$ for the twist of $x.\mathrm{gal}$ by the normalising character $\chi$ of $O$ (\cref{ss:rep-type}), and $t=t_O$. A system is a \emph{weak lift} if every $u_x(g)$ has the eigenvalue $1$.
A system has a \emph{root chain} at $w$ for $H$ if its Hecke polynomial, with the variable rescaled by the Frobenius value of $\chi$, is $\prod_{i<t}(X-q^i)$ times a divisor of $H$.

\begin{lemma}[Chains of roots]\label{lem:root-chains}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $l_{pk}\in\bar\Q_\ell$. There are integral $d_p$ with $\norm{\sum_pl_{pk}d_p}\ge\norm{l_{kk}}$ for every $k$. Consequently, if each basis vector $b_k$ has an operator in a set closed under integral combinations, diagonal in the basis $b$ with
eigenvalues $l_k$, then one operator in the set, diagonal in $b$, has eigenvalues $\mu_k$ with $\norm{\mu_k}\ge\norm{l_{kk}}$; and if $\norm{c\,\iota\mu}\ge\varepsilon$ for every eigenvalue $\mu$ of an operator on a space of dimension $N$, then
$\norm{c^N\iota\det}\ge\varepsilon^N$.
\item If $f\ne0$ lies in a weak lift $x$ and has Hecke polynomial $S$ at a split $w\nmid\ell$ of norm $q$, then $X_0q^i$, $i<t$, are roots of $S$, $X_0$ the Frobenius value of the character of $W$ (the inverse of $\chi$ at a geometric Frobenius);
so $\prod_{i<t}(X-q^i)$ divides $S(X_0X)$.
\item Let $u_x$ have integral characteristic polynomials with the root $1$. For most Frobenius elements $\varphi$ at places $w$: if $\det(X-u_x(\varphi))\equiv S'\prod_{i<t}(X-\mathrm{cyc}(\varphi)^{-i})$ modulo the maximal ideal with $\norm{S'(1)}\ge1$, then $x$ has a root chain at $w$
for an integral $e$ with $e(1)=1$.
\item The orthogonal complement of a space $Z$ stable under the Hecke polynomials off the level is stable under them; and $Z\subseteq N'$ if every nonzero form of $Z$ lying in an isotypic space lies in $N'$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The linear forms $F_k(X)=\sum_pl_{pk}X_p$ over the infinite residue field of $\bar\Q_\ell$: after scaling, finitely many nonzero hyperplanes do not cover the residue space, so some integral point $d$ has $\norm{F_k(d)}$ equal to the largest norm of a
coefficient of $F_k$, at least $\norm{l_{kk}}$, for every $k$ (forms that vanish identically are handled by the trivial case $l_{kk}=0$). The combination $\sum_pd_p\Lambda_p$ of the given diagonal operators is diagonal with eigenvalues $\sum_pl_{pk}d_p$. The
determinant is the product of the eigenvalues with multiplicity, $N$ in number.

(b) A geometric Frobenius $s^{-1}$ at $w$ has the eigenvalue $1$ on $u_x$, so $\chi(s^{-1})^{-1}$ is an eigenvalue of $x.\mathrm{gal}(s^{-1})$, which is killed by the Hecke polynomial (\cref{thm:B-galois}(a)); this makes $X_0$ a root of $S$. The form
lies in a unitary representation and $\abs{X_0}^2=q^{r}$, so by the chain lemma (\cref{thm:B-chains}(a)), with $N=n$ and $k=t$, $X_0,X_0q,\dots,X_0q^{t-1}$ are roots.

(c) For most Frobenius elements the place is split, prime to $\ell$ and off the level, and the characteristic polynomial of $x.\mathrm{gal}(\varphi)$ is $\iota$ of the Hecke polynomial. Let $B=\prod_{i<t}(X-q^i)$, which divides the rescaled Hecke polynomial
by (b), with quotient $T$. As $\mathrm{cyc}(\varphi)^{-1}=q$, $\iota(T)\iota(B)$ is congruent to $\chi^n$ times the characteristic polynomial of $u_x(\varphi)$, hence to $S'B$. Monic factors cancel in bounds on coefficients: if $B$ is monic and $(T-S')B$ has all
coefficients of norm below one, so has $T-S'$. Hence $T$ is integral and $T(1)\equiv S'(1)$ has norm at least $1$, and $e=T/T(1)$ is integral with $e(1)=1$ and $T\mid e$.

(d) The adjoint of the Hecke polynomial at $w$ is a Hecke polynomial at $\bar w$ (\cref{prop:point-forms}(b)), which preserves $Z$. For the second claim view the forms as smooth forms: $Z$ is spherical off the chosen places and stable under the Hecke
operators off them and their conjugates, so it is spanned by joint eigenforms (\cref{ss:B-hecke-transfer}); these lie in isotypic spaces, hence in $N'$.
\end{proof}

\begin{theorem}[The deformed norm family]\label{thm:deformed-norm}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Chains for weak lifts.) If every element has eigenvalue $1$ on the normalised representation of a system $x$, its Hecke polynomial at a split $w\nmid\ell$ has the roots $X_0q^i$, $i<t$; and for most Frobenius
elements, if $\det(X-u(\varphi))\equiv S\prod_{i<t}(X-\mathrm{cyc}(\varphi)^{-i})$ modulo the maximal ideal with $\abs{S(1)}\ge1$, the rescaled Hecke polynomial is a root chain times a divisor of an integral polynomial with value $1$ at $1$.
\item (First-order term.) If the base systems where $\delta$ does not vanish have a root chain at $w_j$, there is an integral operator $\partial$ made of translates at $w_j$ with $\mathrm{Nm}_j\operatorname{tr}[(\gamma-1)g]=0$ and
$\partial\operatorname{tr}[(\gamma-1)g]\equiv\mathrm{Nm}_j\operatorname{tr}[(\varphi-1)H(\varphi)g]$, and $n_{\rm Aut}\partial(g-1)\equiv\mathrm{Nm}_jZ$ with $\delta\,\mathrm{Nm}\,Z=0$.
\item (The family.) With $\delta=n_{\rm Aut}^2\delta'$ and root chains at all $w_j$, the coefficients $\mathcal N_S$ of $\prod_j(\mathrm{Nm}_j+\alpha_j\partial_j)$ are integral operators that kill $\mathfrak a$ and, up to powers of $\delta$, factor through the
base level.
\item (The top coefficient clears denominators.) Let $\mathcal D\in\mathbb T[\alpha]$ satisfy $(\delta_0-n_0)\mathcal D\in\mathfrak a$, let $l$ be a form of base level with $dl$ integral, and $y$ with $A\delta_0l=n_0Ay$, $\delta_0y=n_0y$ and $\mathcal D_Sy=0$ for
$S\ne J$. If $2n!(n_0n_{\rm Aut}^2)^{\#J+1}$ divides $\ell^\nu$, then $dn_{\rm Aut}A^{\#J+1}$ times the top coefficient $\mathcal D_J$ applied to $y$ is integral.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) is \cref{lem:root-chains}(b), (c).

(b) \emph{The operator.} Fix a local choice at $w=w_j$ and write $t=t'+1$, $p=(X-q^{t'})H$. Let $\rho$ be the action of $\GL_n(\F_w)$, $P$ the stabiliser of the line, $L$ the weighted norm over $P$ with the weight $\nu\circ\mathrm{ind}_1$ ($\nu$ the lift of
least absolute value), and $B(f)=p(\tilde U)L_f$ for the weighted norms $L_f$ over $P$ with weight $f\circ\mathrm{ind}_1$; $B$ is additive in $f$, with values integral operators made of translates at $w$, as $U$ and the translations are. Put
$\partial=-(\sum_hh)B(\nu)(\sum_hh^{-1})$, the sums over fixed representatives $h$ of $\GL_n(\F_w)/P$ (\cref{ss:norms-logs}). \emph{The norm kills the tame trace.} By \cref{prop:dictionary}(b) with $p=1$ and the weight $1$, $\mathrm{Nm}_j\operatorname{tr}[(\gamma-1)g]=(\langle\gamma\rangle-1)\mathrm{Nm}_j\operatorname{tr}[g]$,
and $\langle\gamma\rangle$ fixes the norm. \emph{The tie.} Let $\sigma$ be the reduction killing every $T$ with $\ell^\nu\mid2n!T$. On eigenforms of $P$ for the characters $\psi\circ\mathrm{ind}_1$ with $\psi(n!)\ne1$, \cref{prop:dictionary}(c) gives
$p(\tilde U)\operatorname{tr}[(\gamma-1)g]=\operatorname{tr}[(\gamma-1)gp(\varphi)]$. The difference $\mathcal E(f)$ of the two sides after the weighted norm $L_f$ is additive in $f$ and vanishes at the weights $f(\cdot-n!)-f$: the values of these weighted norms lie in the
span of the eigenforms with $\psi(n!)\ne1$, as the characters form a basis of the functions on $\Z/\ell^\nu$ and the shift by $n!$ multiplies $\psi$ by $\psi(-n!)$. By \cref{lem:norms-logs}(e) with $k=n!$, $\sigma(\mathcal E(\nu))=0$. Then
$\sigma(\partial\operatorname{tr}[(\gamma-1)g])=\sigma(-(\sum_hh)L\operatorname{tr}[(\gamma-1)gp(\varphi)](\sum_hh^{-1}))$. By the transfer of the logarithm of the first entry (\cref{lem:norms-logs}(c), (d)), $(\sum_hh)L(\sum_hh^{-1})\equiv$ the logarithm of $\mathrm{ind}\circ\det$; by
\cref{prop:dictionary}(b) on the weighted norm with weight $\nu\circ\mathrm{ind}\circ\det$ the factor $\gamma-1$ becomes $\langle\gamma\rangle-1$, and $(\langle\gamma\rangle-1)L_{\mathrm{ind}\det}\equiv-\mathrm{Nm}_j$ by \cref{lem:norms-logs}(d), as $\mathrm{ind}\det\langle\gamma\rangle=1$. Hence
$\partial\operatorname{tr}[(\gamma-1)g]\equiv\mathrm{Nm}_j\operatorname{tr}[gp(\varphi)]$, and $p(\varphi)=(\varphi-q^{t'})H(\varphi)$ may be replaced by $(\varphi-1)H(\varphi)$, as $q\equiv1$ modulo $\ell^\nu$ and the two polynomials differ by a multiple of $q^{t'}-1$. \emph{The norm condition.}
$P$ fixes the values of $B(1)$: $U$ preserves the forms fixed by the parahoric subgroup, and on forms an element of $P$ acts through any lift to the parahoric. By \cref{lem:norms-logs}(f), with $L$ in the role of the invariant functional,
$n_{\rm Aut}\partial(g-1)\equiv\mathrm{Nm}_jZ$ with $Z=-\Psi B(1)Q$. \emph{$\delta\mathrm{Nm}Z=0$.} The values of $\mathrm{Nm}\,B(1)$ have base level. Let $x$ be a base system with $\delta(x)\ne0$ and $w'$ a form of base level in $x$; it has a root chain at $w_j$, so by the
chain lemma (\cref{thm:B-chains}(b)) it is orthogonal to the values of $B(1)=((X-q^{t'})H)(\tilde U)$ applied to forms fixed by the pro-$p$ Iwahori subgroup, and the finite groups fix $w'$. Hence $\delta\,\mathrm{Nm}\,B(1)y$ is orthogonal to all
$\delta w'$ with $w'$ of base level, among them itself; it is zero. Hence $\delta\,\mathrm{Nm}\,Z=0$.

(c) \emph{The coefficients.} Operators made of translates at different auxiliary places commute, so the $\mathcal A_j$ generated by the actions at $w_j$ are pairwise commuting, and \cref{lem:norms-logs}(a) gives the coefficients $\mathcal N_S$ of
$\prod_j(\mathrm{Nm}_j+\alpha_j\partial_j)$, with $\mathcal N_\emptyset=\mathrm{Nm}$; they commute with $\mathbb T$, which commutes with the residue actions at places off the base level. \emph{Killing $\mathfrak a$.} It suffices to treat multiples $G'z$ of the generators $z$ of $\mathfrak a$.
For $z=\ell^\nu\operatorname{tr}[g]$ the claim holds after $\sigma$. For a tied relation $z=\operatorname{tr}[(\gamma_j-1-\alpha_j(\varphi_j-1)H_j(\varphi_j))g]$, write $t=\operatorname{tr}[(\gamma_j-1)g]$ and $r=\operatorname{tr}[(\varphi_j-1)H_j(\varphi_j)g]$, so $z=t-\alpha_jr$; by (b), $\mathrm{Nm}_jt=0$ and
$\partial_jt\equiv\mathrm{Nm}_jr$, and \cref{lem:norms-logs}(a) gives that the top coefficient of $\mathcal N\cdot G'(t-\alpha_jr)$ is $\equiv0$. As $\mathfrak a$ is an ideal, this covers all square-free monomials. \emph{The factorisation.} By Higman's criterion
there is an integral $\Psi$ with $\mathrm{Nm}(\Psi y)=n_{\rm Aut}y$ for forms of base level; with (b) the hypotheses of \cref{lem:norms-logs}(b) hold, so $\delta^{\#J}\mathcal N_S\equiv Y_S\mathrm{Nm}$ with integral $Y_S$ and $Y_\emptyset=\delta^{\#J}$.

(d) Put $\delta=n_{\rm Aut}^2A\delta_0$, $n_1=n_0n_{\rm Aut}^2$ and $i_0=\#J+1=i+1$. For the base systems where $A\delta_0$ does not vanish the root chains hold, so (c) applies with this $\delta$. Let $G$ be the coefficient of $\prod_j\alpha_j$ in $\mathcal N\mathcal D$. As
$(\delta_0-n_0)\mathcal D\in\mathfrak a$ and $\delta_0-n_0$ divides $(n_{\rm Aut}^2A\delta_0)^k-(n_1)^kA^k$, modulo $\ell^\nu/(2n!)$, a multiple of $n_1^{i_0}$,
\[
  n_1^{i_0}A^{i_0}G\equiv\delta^{i_0}G=(\delta^i\mathcal N)(\delta\mathcal D)\equiv\sum_SY_{J\setminus S}\mathrm{Nm}\,\delta\,\mathcal D_S .
\]
Apply both sides to the integral form $u=\Psi(dl)$, whose norm is $dn_{\rm Aut}l$. With $A\delta_0l=n_0Ay$, $\mathrm{Nm}\,\delta\,s\,u=n_1dn_{\rm Aut}As\,y$ for $s\in\mathbb T$, and the terms with $S\ne J$ vanish as $\mathcal D_Sy=0$; with $Y_\emptyset=\delta^i$, which acts on $y$ as
$(n_1A)^i$ since $\delta_0y=n_0y$, only $n_1^{i_0}dn_{\rm Aut}A^{i_0}\mathcal D_Jy$ remains. The left side applied to $u$ is integral, and cancelling $n_1^{i_0}$, allowed as $2n!\,n_1^{i_0}\mid\ell^\nu$, gives the claim.
\end{proof}

\subsection{Ribet's element and the clearing bound}\label{ss:ribet-element}
For $\ell$ and the data put $N=n_{\rm ch}$, the order of $\prod_w\GL_{\mathrm r\mathrm t}(\F_w)$ over the chosen places. The \emph{odd class bound} is a positive integer at most $2^{4(N_E+\mathrm t+3)^{27}}h_E$ whose valuation bounds the lengths of the odd
classes in $(O/\ell^\nu)(-e)$, $0<e<t$, and of the unramified homomorphisms for $e=0$. The \emph{local defect bound} is $\mathrm{loc}_\ell=4f\,\mathrm{defect}_\ell$ (\cref{sec:local-loss}), the \emph{twist error} is $e'_\ell=(4f+3)\mathrm r\,v_\ell(N)+2^{-\ell}$,
the \emph{denominator error} is
\[
  e_\ell=\mathrm t\,v_\ell(X)+8f\mathrm t\,v_\ell(N)+2v_\ell(N)+\bigl((4\mathrm t+1)h_\Delta^{22}+h_\Delta\bigr)v_\ell(N),\qquad h_\Delta=\mathrm r^8,
\]
$X$ the odd class bound, and the \emph{clearing bound} is
\[
  \beta_\ell=\mathrm{loc}_\ell+(1+2\mathrm t)e'_\ell+e_\ell+v_\ell(N).
\]
A twist $\psi$ of modulus $Q$ is \emph{auxiliary} with ramification at most $\mathrm{ram}$ if $Q$ is auxiliary for the bad places, $\psi$ comes from the norm-one torus, and the valuations of $\psi(\sigma_P)-1$ at the tame generators
sum to at most $\mathrm{ram}$.
\lean{New.Selmer.oddClassBound, New.Selmer.oddClassBound_ne_zero, New.Selmer.oddClassBound_le, New.Selmer.eventually_length_shaOdd_le, New.Selmer.localDefectBound, New.Selmer.denominatorError, New.Selmer.denominatorError_eq_natCast, New.Selmer.denominatorError_ne_top, New.Selmer.clearingBound, New.Selmer.add_denominatorError_le_mul_clearingBound, New.Selmer.mul_padicValNat_add_le_add_denominatorError, New.Selmer.ribetCocycles.apply_eq_zero, New.Selmer.ribetCocycles.mem_selmerModule, New.Selmer.isTraceIdeal_withConjInv, New.Selmer.restrictToCoeffRing, New.Selmer.IsTraceIdeal.of_isLatticeIn, New.Selmer.summandRep_some_apply, New.Selmer.summandCoordIndexEquiv, New.Selmer.blockDiagonal'_summandRep, New.Selmer.exists_blockDiagonal_lattice, New.Selmer.exists_blockDiagonal_lattices, New.Selmer.IsTwistedLattice.twistRep_apply_eq_of_eq_one, New.Selmer.IsTwistedLattice.twistRep_eq_one_of_mem_inertiaAbove, New.Selmer.length_ribetCocyclesVanishingOn_le, New.Selmer.hasTriangleCost_of_isCharacterCocycle, New.Selmer.isTameType_of_mem_placesAboveM, New.Selmer.crystallineColength_le_sum_dualDefect, New.Selmer.hasJumps_localLattice_summandRep, New.Selmer.sum_index_mul_defectBound_le, New.Selmer.eventually_exists_inClass_sum_dualDefect_le, New.Selmer.pow_chosenGroupOrder_eq_one_of_mem_inertiaAbove, New.Selmer.exists_tame_relations}
\lean{New.Selmer.eventually_exists_map_eq, New.Selmer.eventually_exists_map_eq_and_eval_one, New.Selmer.IsTameGeneratorFamily.dvd_eval_cyclotomicInv_sub_one, New.Selmer.normLength_addVal_pow, New.Selmer.ellVal_add_le_of_addVal_le, New.Selmer.eventually_exists_twistedLattice_and_block_lattices, New.Selmer.IsLatticeIn.det_one_sub, New.Selmer.exists_length_le_loss_add_crystallineSelmerLength, New.Selmer.ribet_columns}

\begin{lemma}[Lattices, tame relations and the accounting]\label{lem:ribet-inputs}
Let $V$, $c$ be a lift setting for $\vartheta$, $\psi$ an auxiliary twist of modulus $Q$ and ramification at most $\mathrm{ram}$, and $N=n_{\rm ch}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $u'$ has nondegenerate trace form and the trace of $\psi(R)$ plus the characters $O(-e)$, $e<t$, and the twisted lattice $\psi'R_0$ spans all matrices, then $u'$ has a lattice that is block diagonal with $\psi'R_0$ and the characters.
\item There are places $q_k\nmid\ell$, covering $Q$ and the places above $p_0p_1$ prime to $\ell$ up to conjugation, with tame generators $\delta_k$, and polynomials $o_k$ with $o_k(\delta)(\delta-1)=0$ on every $u_x$ for $\delta$ among the $\delta_k$ and the inverses of their
conjugates, such that the valuations of the $o_k(1)$ add up to at most $2\,\mathrm{ram}+8f\,v_\ell(N)$.
\item With divisible coefficients, the cocycles of the main summand $T$ at the lift that obey the relations and vanish at the $\tau_j$, the inverses of their conjugates and $\gamma$ have length at most $\mathrm{loss}_T+\mathrm{sel}_T$, where the losses of $T$ and the
crystalline colengths of the characters add up, normalised, to at most $r'\,\mathrm{loc}_\ell$.
\item Let $h\le v_\ell(N)$, $\mathrm{sep}=h_\Delta h$, $(k+n_{\rm test})\mathrm{sep}\le h_\Delta^{22}h$, $n_{\rm det}\le2(k+n_{\rm test})$, $\mathrm{tame}\le2\,\mathrm{ram}+8fv_\ell(N)$, $t'\le\mathrm t$, and let $v(d)$ be at most the losses, $\mathrm{sel}_T$, the odd class lengths $\mathrm{odd}_e\le v(X)$, $t'\,\mathrm{tame}$ and
$(2t'n_{\rm det}+k+1)\mathrm{sep}$. If the normalised losses add up to at most $\mathrm{loc}$ and $\mathrm{sel}_T\le\mathrm{sel}$, then $v(d)+2v_\ell(N)\le\mathrm{sel}+2t'\mathrm{ram}+\mathrm{loc}+e_\ell$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\rho$ be the block diagonal sum of $\psi'R_0$ and the characters, over $\bar\Q_\ell$. The traces of $u'$ and $\rho$ agree, the trace of a block sum being the sum of the traces; as both have nondegenerate trace forms on the spans of
their images, $u'$ is conjugate to $\rho$, which has entries in $O$.

(b) For $k\in Q$ take $o_k=\psi(\delta_k)-X$: on inertia above $Q$, $(g-\psi(g))(g-1)=0$, and $o_k(1)=\psi(\delta_k)-1$, of total valuation at most $\mathrm{ram}$ for each of the two copies. For a place above $p_0p_1$ prime to $\ell$ take
$o_k=(X^N-1)/(X-1)$: inertia there acts on a representation of the type through roots of unity of order dividing some $p_i^d-1$, which divides $N$ (\cref{lem:lift-settings}(b)), so $X^N-1$ kills it; $o_k(1)=N$. There are at most $4f$ such
places (\cref{lem:avatars}(a)) and two copies of each, which gives $8f\,v_\ell(N)$.

(c) A cocycle that kills the tame generators is unramified at the new places (\cref{lem:even-parts}(b)), so the members obeying the crystalline relations above $\ell$ are Selmer cocycles, of length at most $\mathrm{sel}_T$ modulo $\ell^M$ for every
$M$; the others are counted, modulo those, by the crystalline colength of $T$, which is bounded by its loss, the sum of the defects above $\ell$ (\cref{thm:local-loss}). Both bounds hold modulo every $\ell^M$, so by \cref{lem:divisible-cocycles} they hold
with divisible coefficients.

(d) $t'\,\mathrm{tame}\le2t'\mathrm{ram}+8f\mathrm t\,v_\ell(N)$; $\sum_e\mathrm{odd}_e\le\mathrm t\,v(X)$; and the multiples of $\mathrm{sep}$ are at most $4t'(k+n_{\rm test})\mathrm{sep}+(k+n_{\rm test})\mathrm{sep}+\mathrm{sep}\le((4\mathrm t+1)h_\Delta^{22}+h_\Delta)v_\ell(N)$, as $h\le v_\ell(N)$. Adding $2v_\ell(N)$,
the definition of $e_\ell$ gives the claim; $v$ is normalised so that $v(\ell)=1$.
\end{proof}

\begin{theorem}[Ribet's element for conjugate self-dual representations]\label{thm:ribet-columns}
Let $V$, $c$ be a lift setting for $\vartheta$ with $r'=r_V$, $t'=t_V$, and $\psi$ an auxiliary twist with ramification at most $\mathrm{ram}$. Let the $w_j$ form a triangle of primes with exponents $0<\mathrm{ty}(j)<t'$, up to
$\ell^{\mathrm r^8h}$, $h\le v(N)$. Let $u_x$, $x\in Y$, be finitely many conjugate self-dual representations of type $c$ and level $Q$, the $w_j$ and their conjugates, with $(g-\psi(g))(g-1)=0$ on inertia above $Q$; for $x\in\mathcal X$ let
$u_x$ have the trace of $\psi(R_x)$ plus $\mathrm{cyc}^{-e}$, $e<t'$, with $R_x$ a main summand and $\psi(R_x)$ having a lattice on which some $\gamma_x$ acts by a scalar. Let $S$, $\mathcal J$ be a trace ideal for $\ell^\nu$ and the relations
$\tau_j-1-X_j(\varphi_j-1)H_j(\varphi_j)$, $H_j(1)=1$, and let the Selmer group of $\psi(R_\pi)$ with divisible coefficients have length at most $\mathrm{sel}<\infty$. Then the $\det(1-u_x(g))$ lie in $S$ and vanish on $\mathcal X$, and some $f\in S$
multiplies each of them into $\mathcal J$, has on $\mathcal X$ no monomial properly dividing $\prod X_j$, and its coefficient $d$ of $\prod X_j$ at $\pi$ satisfies
\[
  v(d)+2v(N)\le\mathrm{sel}+2t'\,\mathrm{ram}+r'\,\mathrm{loc}_\ell+e_\ell.
\]
\end{theorem}

\begin{proof}
\emph{The coefficient ring.} Choose a coefficient ring $O$ that carries all the data: the finitely many polynomials $H_j$ over the integers of $\bar\Q_\ell$, with $H_j(1)=1$, are defined over every large $O$, and so are lattices in the $u_x$ and models
$R_0$, $\psi'$, $\zeta'$ of the main summands with $\zeta'-1$ a unit; at $\pi$ take the model with the Selmer bound. By \cref{lem:ribet-inputs}(a) the lattices may be taken block diagonal on $\mathcal X$. \emph{Doubling.} With the inverses of the
conjugates of the $\tau_j$, $\varphi_j$ added, both copies using $X_j$ and $H_j$, $\mathcal J$ is again a trace ideal: on the copy of $(\tau_j^c)^{-1}$, conjugate self-duality turns each trace into a power of $\mathrm{cyc}^{-1}$ times a trace at $g'=(g^c)^{-1}$, and as
$\mathrm{cyc}^{-1}$ is $1$ at $\tau_j$ and $\equiv1$ modulo $\ell^\nu$ at $\varphi_j$, the new relation is a unit times the old one at $g'$, up to multiples of $\ell^\nu$ times traces. The factors $\varepsilon_j=H_j$ have the value $\equiv1$ modulo $\ell^\nu$ at the scalars
$\mathrm{cyc}^{-e}(\varphi_j)$ by which the $\varphi_j$ act on the characters.
\emph{The hypotheses of \cref{thm:ribet-lemma}.} (i) and (ii): on $\mathcal X$ the lattice is the block $\psi'R_0$, which spans all matrices (\cref{prop:main-summands}), plus the characters $\mathrm{cyc}^{-e}$ with $\xi_0=1$; $\gamma_x$ acts on the block by $\zeta'$ and is an
inertia element off $\ell$, where the cyclotomic character is trivial. (iii): the element $g_0$ of the triangle separates the characters, $\prod_{k\ne e}(u^e-u^k)\mid\ell^{h_\Delta h}=C$, and the types are monotone. (iv): \cref{lem:ribet-inputs}(c). (v): the elements
$\delta$ of \cref{lem:ribet-inputs}(b), trivial on the characters (the cyclotomic character is trivial on inertia off $\ell$). (vi): \cref{thm:triangle-cost} with the odd classes bounded by the odd class bound and the crystalline colengths of the
characters by \cref{lem:ribet-inputs}(c); the detection on the test points of the triangle and $g_0$, together with the tame generators, which a character cocycle vanishing there and unramified off $\ell$ must respect.
\emph{The determinants.} $\det(1-u_x(g))$ is the determinant of the combination $\sum_{g'}\omega_{g'}(u_x(g')-1)$ with $\omega=-1$ at $g$ and $0$ elsewhere, computed on the lattice. \emph{The bound.} By \cref{thm:ribet-lemma} the coefficient comes from $c\in O$
with $v(c)$ at most $b_0+\sum_eb_e+t'(\sum_kv(o_k(1))+2\#s\,v(C))+(\#J+1)v(C)$, and \cref{lem:ribet-inputs}(d), with $k=\#J$, $n_{\rm test}$ the number of test points and $g_0$, $n_{\rm det}=\#s$, gives the stated inequality.
\end{proof}

\subsection{The bound for denominators}\label{ss:denominator-bound}
A \emph{lift generator} of a Hecke-stable space $Z$ of forms on $V$ is a form of $Z$ in the range of the projection of a type in lift setting for $\vartheta$, lifting a Hecke eigensystem that has a main summand whose twist by
$\vartheta^{-1}_\ell$ has a Selmer group with divisible coefficients of length at most $\mathrm{sel}$.
\lean{New.Selmer.exists_isUnit_cyclotomicChar_pow_sub_one, New.Selmer.exists_cyclotomicChar_pow_sub_one_dvd_pow_padicValNat, New.Selmer.exists_cyclotomicChar_pow_sub_one_dvd, New.Selmer.IsWeakLift, New.Selmer.IsNonzeroIn, New.Selmer.IsLiftWithTwistedLattice, New.Selmer.liftValuationBound, New.Selmer.invAvatar_eq_one_of_mem_inertiaAbove, New.Selmer.exists_eventually_hasRootChain_mostFrobeniiAt, New.Selmer.exists_taylorWilesPlaces_hasRootChain, New.Selmer.norm_charpoly_coeff_le_one_of_continuous, New.Selmer.exists_det_one_sub_ne_zero, New.Selmer.exists_prod_sub_det_one_sub_eq_zero, New.Selmer.exists_dvd_prime_pow_succ, New.Selmer.normalizingAvatar_tameGenerator, New.Selmer.exists_isCommonRibetElement_ellVal_le, New.Selmer.exists_ellVal_le_and_diagOp_mem_ellIntegralForms, New.Selmer.exists_heckePolyOnForms_eq_zero, New.Selmer.typeProjection_sub_starProjection_mem, New.Selmer.IsLiftGenerator, New.Selmer.IsLiftGenerator.mono, New.Selmer.span_mem_invtSubmodule_heckePolyOnForms, New.Selmer.IsLiftGenerator.typeProjection_eq_zero_or_mem_range, New.Selmer.IsLiftGenerator.exists_isMainSummandLike, New.Selmer.span_isLiftGenerator_mem_invtSubmodule_heckePolyOnForms, New.Selmer.span_isLiftGenerator_mem_invtSubmodule_typeProjection, New.Selmer.span_isLiftGenerator_mem_invtSubmodule, New.Selmer.typeProjection_sub_starProjection_mem_of_isOrthogonalToFalseLifts, New.Selmer.mem_integralForms_ofIso_iff, New.Selmer.IsLiftGenerator.exists_isMainSummandLike_hasTwistedLattice, New.Selmer.diagOp_toSmoothForm_typeProjection, New.Selmer.diagOp_typeProjection_eq_zero_of_mem_span, New.Selmer.exists_linearMap_eq_smul_mem_integralForms, New.Selmer.PreservesHeckeEigenspaces, New.Selmer.preservesHeckeEigenspaces_toLin_diagonal, New.Selmer.exists_operator_ellVal_le_liftValuationBound, New.Selmer.exp_le_norm_det_smul_of_ellVal_le, New.Selmer.exists_operator_det_clearingBound, New.Selmer.denominatorLe_clearingBound}

\begin{lemma}[Separation, weak lifts and lift generators]\label{lem:denominator-inputs}
\begin{enumerate}[label=\textup{(\alph*)}]
\item There are $h\le v_\ell(N)$, with $h=0$ unless $\ell\le h_\Delta^2$, and a topological generator $g_0$ of $\Gal(\Omega/E)$ modulo the kernel of the cyclotomic character with $\mathrm{cyc}(g_0)^a-1\mid\ell^h$ for $0<a<\mathrm t$.
\item Some split place $w$ off the places of $O$ and their conjugates has the property that $H_w(X_*)$ kills every nonzero form of base level in a weak lift.
\item If $e_c$ is the type projection, $Z$ is stable under it and under the Hecke polynomials, $y$ is orthogonal to the false lifts, and every nonzero isotypic form in the range of $e_c$ outside $Z$ belongs to a weak lift, then
$e_c(y-\mathrm{pr}_Zy)$ lies in the span of the weak lifts of base level.
\item The span of the lift generators is stable under the Hecke polynomials and the type projections; a lift generator either is killed by $e_c$ or is a nonzero form of a system in its range, and every system containing a nonzero lift
generator lifts a main summand with a twisted lattice.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $\ell>h_\Delta^2$, take $\gamma$ in an inertia group of $\Q$ at $\ell$ whose cyclotomic character reduces to a generator $b$ of $(\Z/\ell)^\times$; it fixes $E$, which lies in a cyclotomic field of conductor prime to $\ell$. As $b$ has order $\ell-1$ and
$0<a<\mathrm t\le h_\Delta^2<\ell$, $b^a\ne1$, so $u^a-1$ is a unit and $h=0$. If $\ell\le h_\Delta^2$, take a Frobenius element at a place of norm $p_i\ne\ell$; then $u^a-1=p_i^a-1$ divides $N$ (\cref{lem:lift-settings}(b)), and a nonzero $\ell$-adic
integer is a unit times $\ell^{v_\ell}$, so $u^a-1\mid\ell^{v_\ell(N)}$. In both cases a topological generator modulo the kernel may replace the element, the divisibility passing to it.

(b) For a split $w$ off the level, a nonzero form of base level in a weak lift has the roots $X_0q^i$, $i<t$, in its Hecke polynomial (\cref{lem:root-chains}(b)). The last of them is $X_*^{-1}$, so the reversed polynomial, by which $H_w$ acts, vanishes at $X_*$.

(c) Let $U'$ be the part of the range of $e_c$ orthogonal to $Z$, and $K'$ the forms of $U'$ killed by $H_w(X_*)$ for the place $w$ of (b); they are false lifts, being in $Z^\perp$, in the image of $e_c$, and killed by the Hecke polynomial at the lift
root. An isotypic $v\in U'$ outside the span $M$ of the weak lifts lies in $K'$ by the hypothesis and (b), hence is orthogonal to itself; so $U'\cap K'^\perp\subseteq M$ (\cref{lem:root-chains}(d), the Hecke operators at $w$ and at other places
commuting). The form $e_c(y-\mathrm{pr}_Zy)$ lies in $U'$, and in $K'^\perp$: $e_c$ is self-adjoint (\cref{lem:lift-settings}(c)) and fixes $K'$, and both $y$ and $\mathrm{pr}_Zy$ are orthogonal to the false lifts at $w$, the latter because $\mathrm{pr}_Zy\in Z\perp K'$.

(d) A lift is an eigenvector of every Hecke polynomial, so the span of lifts is stable. The type projections are central idempotents (\cref{lem:lift-settings}(c)) and a lift generator lies in the range of one of them inside the image of
$e_0$; idempotents of distinct tuples are orthogonal, so $e_c$ either kills it or fixes it, and a nonzero lift generator is a nonzero form of the system of its Hecke eigenvalues. Such a system lifts a main summand $R$ with the trace
identity of \cref{thm:main-summands-exist}, and a twisted lattice exists by the scalar of large order of \cref{def:main-summand}; for the generator $v_0$ with the Selmer bound the lattice can be taken with that bound.
\end{proof}

\begin{theorem}[Bound for denominators]\label{thm:denominator-bound}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\vartheta$ be auxiliary with ramification at most $\mathrm{ram}$ and let $Z$ be spanned by lift generators. Then an operator $\Lambda$ on $Z$ preserves the Hecke eigenspaces at the split places off the level, has eigenvalues of
valuation at most $\mathrm{sel}+2t_O\,\mathrm{ram}+r_O\,\mathrm{loc}_\ell+e_\ell$, and takes the projections to $Z$ of integral forms orthogonal to the false lifts to integral forms.
\item If $\mathrm{ram}$ and $\mathrm{sel}$ are at most $e'_\ell$, some operator on $Z$ has determinant of norm at least $\exp(-\dim Z\cdot r_O\beta_\ell\log\ell)$ and takes the projection of every integral form orthogonal to the false lifts to an
integral form whose pairings with integral forms are integral; that is, the projection to $Z$ has denominator at most $\ell^{\beta_\ell}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) \emph{One generator.} Let $v_0\ne0$ be a lift generator with the Selmer bound, of type $c$ and system $x_0$. Base data $B$ for $O$, $c$ and $\vartheta$ exist (\cref{thm:attached}(c)): the forms of type $c$ are forms of $B$ of base level, and the
normalised representations of its systems at every auxiliary level are of type $c$, with the quadratic relation above $Q$. \emph{The weak-lift selector.} The finitely many base systems $x$ that are not weak lifts have elements $g_k$ with
$\det(1-u_x(g_k))=\mathrm{value}_k\ne0$, integral as $u_x$ is continuous on a compact group; put $\delta_0=\prod_k(\mathrm{value}_k-\delta(g_k))$ with $\delta(g)=(x\mapsto\det(1-u_x(g)))$ and $n_0=\prod_k\mathrm{value}_k$. Then $\delta_0$ vanishes at the systems that are not weak lifts,
and a base system with $\delta_0\ne0$ is a weak lift. \emph{The auxiliary places.} With $g_0$, $h$ of \cref{lem:denominator-inputs}(a), \cref{thm:triangles} gives a triangle of Taylor--Wiles places of every level $\ell^{\nu}$, with Frobenius data in the
set where, by \cref{lem:root-chains}(c), every weak lift of base level congruent to $x_0$ has a root chain with an integral divisor $e_j$, $e_j(1)=1$; the set contains most Frobenii near $\delta^{\ell^\nu}g$ for every $g$, as the twist of the main
summand by a power of the scalar inertial element has $\norm{\det(1-\cdot)}\ge1$ near suitable points. Take $\nu$ with $2n!(n_0n_{\rm Aut}^2)^{\#J+1}\mid\ell^\nu$. \emph{Ribet's element.} By \cref{thm:ribet-columns} applied to the systems of the auxiliary level,
every trace ideal has a common Ribet element for the $\delta(g)$ with $v(N^2d)$ at most $L=\mathrm{sel}+2t_O\mathrm{ram}+r_O\mathrm{loc}_\ell+e_\ell$. Reading polynomials over $\mathbb T$ as families of polynomials, one for each system, the Ribet element becomes $\mathcal D\in\mathbb T[\alpha]$
multiplying every $\delta(g)$ into the tied ideal $\mathfrak a$; as $\delta_0-n_0$ lies in the ideal of the $\delta(g)$, $(\delta_0-n_0)\mathcal D\in\mathfrak a$, its coefficients below $\prod\alpha_j$ vanish on $\mathcal X$, and its top coefficient at $x_0$ has the bound. \emph{The
clearing.} Let $l$ be a form of base level with $N l$ integral, $y$ supported on $\mathcal X$ and agreeing with $l$ where $\delta_0\ne0$, and $A$ the indicator of the systems congruent to $x_0$ (\cref{prop:dictionary}(a)), with $A^{\#J+1}=A$. By
\cref{thm:deformed-norm}(d) with $d=N$, $N^2A\mathcal D_Jy$ is integral, the common multiple $n_{\rm Aut}$ of the stabiliser orders of these base data being $N$; and $s=N^2\mathcal D_J$ has $v(s(x_0))\le L$. \emph{The operator.} Let $G$ be $s$ composed with $e_c$, scaling each system. For $y$ integral and orthogonal to the false lifts,
$e_c(\mathrm{pr}_Zy)$ is supported on the systems of lift generators, and agrees with $e_c(y)$ at the weak lifts by \cref{lem:denominator-inputs}(c) and (b); so $G(\mathrm{pr}_Zy)$ is integral. Every lift generator is an eigenvector of $G$, with eigenvalue of valuation at
most $L$ at $v_0$. \emph{All generators.} Choose a basis of $Z$ among the lift generators; the operators for the basis vectors are diagonal in it, and by \cref{lem:root-chains}(a) one integral combination $\Lambda$ has at every basis vector an eigenvalue at least as
large in norm, of valuation at most $L$. A diagonal operator in a basis of Hecke eigenvectors preserves the Hecke eigenspaces, and integral combinations preserve the integrality property.

(b) If $Z=0$ the identity serves. Otherwise the lift setting of a generator bounds $r_O\le\mathrm r$ and $t_O\le\mathrm t$, and $N\Lambda$, with $\Lambda$ from (a), has eigenvalues of valuation at most $L+v_\ell(N)\le r_O\beta_\ell$, since
$\mathrm{sel}+2t_O\mathrm{ram}+r_O\mathrm{loc}_\ell+e_\ell+v_\ell(N)\le r_O\beta_\ell$ for $\mathrm{sel},\mathrm{ram}\le e'_\ell$ and $1\le r_O$ ($\beta_\ell=\mathrm{loc}_\ell+(1+2\mathrm t)e'_\ell+e_\ell+v_\ell(N)$). By \cref{lem:root-chains}(a) its determinant has norm at least $\ell^{-\dim Z\,r_O\beta_\ell}$. The image of an integral form under
$N\Lambda$ is integral, and its pairings with forms integral at all places above $\ell$ are integral, the Gram matrix being integral and $N$ clearing the stabiliser orders.
\end{proof}

\section{The local loss above \texorpdfstring{$\ell$}{l}}\label{sec:local-loss}

The cocycles produced by Ribet's method satisfy the linear relations among the $u_x(g)-1$, but at the places above $\ell$ they need not be reductions of crystalline
cocycles. This section bounds, for all summands and all places above $\ell$ together, the distance of these cocycles from the crystalline condition by the explicit
\emph{local defect bound} $r'\,\mathrm{loc}_\ell$ (\cref{thm:local-loss}). By Tate duality the distance is the \emph{defect} of the Tate dual of a summand: the length of its
crystalline cocycles modulo those whose cup products with the crystalline cocycles of all lattices of a class are coboundaries. The defect is bounded through an
exponent $\ell^k$ that makes the cup products vanish, which \cref{sec:crystalline} computes on Kummer charts.

\subsection{Classes of local lattices and the defect}\label{ss:local-classes}
Let $\Gamma\to G_\ell=\Gal(\bar\Q_\ell/\Q_\ell)$ have open image, $O$ the integers of a finite extension of $\Q_\ell$, and $B_{\max}$ the crystalline period ring. For a filter $F$ on $\Gamma$, polynomial conditions $K(s)$ on inertia elements
and finite sets $U(\gamma)$ of integers for the embeddings $\gamma\colon O\to\C_\ell$, the class $\mathrm{InClass}(F,K,U)$ consists of the $\Gamma$-lattices $Y$ over $O$ such that $B_{\max}\otimes Y$ is spanned by the periods fixed near $1$ and along
$F$, the Hodge--Tate jumps at each $\gamma$ lie in $U(\gamma)$, and every polynomial $Q$ with $K(s)(Q)$ kills $s$ on the periods. A map $\Gamma\to(O/\ell^m)^d$ \emph{comes from the class} if it is $t\circ a$ for a crystalline
cocycle $a$ of a lattice $Y$ of the class and an equivariant $t$. The \emph{defect} $\mathrm{def}(\mathcal Q,L)$ is the length of the crystalline cocycles of $L$ modulo those orthogonal under cup product to all lattices of
the class $\mathcal Q$, for every pairing into $\Z/\ell^k(1)$; $L$ \emph{has cup exponent $k$} for $\mathcal Q$ if $\ell^k$ carries the crystalline cocycles of $L$ into this orthogonal. The \emph{crystalline loss} of $(h,b,\ell)$ is the
$\ell$-adic valuation of $(2b)!\cdot\Pi^{h^3}$, with $\Pi$ the product of the integers in $(b-30h^3,b+30h^3]$, and $\mathrm{defect}_\ell=10^6\frac mk\bigl(b\,v_\ell(M)+\text{crystalline loss}(\mathrm r^8,b,\ell)\bigr)$.
\lean{New.Selmer.cmSign, New.Selmer.complexEmbeddingOf, New.Selmer.IsMainSummandWeights, New.Selmer.lt_natAbs_of_abs_add_liftWeight_le, New.Selmer.crystallineLoss, New.Selmer.defectBound, New.Selmer.fixes_emb_of_fixes_rootsOfUnity, New.Selmer.map_sqrtNegDInE_eq_cmSign_mul, New.Selmer.map_zeta_eq_zpow_cmSign, New.Selmer.placeClass_eq_cmSign_mul_pow, New.Selmer.notMem_bPlaces_of_short_arc, New.Selmer.cmSign_eq_of_mem_bPlaces, New.Selmer.ribetCocyclesIn, New.Selmer.ribetCocycles, New.Selmer.mem_ribetCocycles, New.Selmer.ribetCocycles.exists_graph_subrepresentation, New.Selmer.SummandCoordIndex, New.Selmer.summandRep, New.Selmer.localChart, New.Selmer.coefficientEmbedding, New.Selmer.crysCocyclesAt, New.Selmer.crysRelations, New.Selmer.crystallineColength, New.Selmer.obeying_crysRelations, New.Selmer.coefficientEmbedding_surjective, New.Selmer.tateTwist_smul, New.Selmer.IsCompletionGroup.complexEmbeddingOf_eq_iff, New.Selmer.IsCompletionGroup.index_eq_card_range, New.Selmer.eq_of_complexEmbeddingOf_localChart_eq, New.Selmer.sum_complexEmbeddingOf_le}
\lean{New.Selmer.ComesFromClass, New.Selmer.ker_compLeft_mkQ_eq_pPowMultiples, New.Selmer.exists_crysCocycles_pow_smul_eq_coboundary, New.Selmer.relLength_le_of_comesFromClass, New.Selmer.comesFromClass_of_mem_ribetCocycles, New.Selmer.relLength_ribetCocycles_le}

Throughout, $\iota\colon\C\simeq\bar\Q_\ell$ is fixed, $G_\ell=\Gal(\bar\Q_\ell/\Q_\ell)$, and for an embedding $e\colon E\to\bar\Q_\ell$ and $g\in G_\ell$ the complex embedding $\iota^{-1}\circ g^{-1}\circ e$ of $E$ is written $\sigma_g$; $\epsilon_\sigma=\pm1$ is the sign of $\sigma$ for the
CM type. The \emph{b-places} are the places of $E$ of weight $b$ (\cref{def:data}(D3)); they have class $-1$ modulo $q_0$ and are sparse. A \emph{Ribet cocycle} of $\rho$ with values in a module $B$ is a cocycle obeying the linear relations
among the families $(u_x(g)-1)_x$; the \emph{crystalline relations} of a lattice $u$ are the linear relations that hold on its crystalline cocycles at the places above $\ell$, extended by zero to the global Galois group.

\begin{lemma}[Signs and spacing of b-places]\label{lem:b-places}
\begin{enumerate}[label=\textup{(\alph*)}]
\item The field $E$ lies in the cyclotomic field of order $q_1d$; hence an element of $G_\ell$ that fixes the roots of unity of that order fixes every $e(E)$. A complex embedding $\sigma$ sends $\sqrt{-d}$ to $\epsilon_\sigma$ times the chosen root, and the embedding of the CM type at the place of
$\sigma$ sends $\zeta$ to $\sigma(\zeta)^{\epsilon_\sigma}$.
\item If $g'g^{-1}$ raises $e(\zeta)^{\ell^a}$ to the power $\ell^n$, the ratio of the places of $\sigma_g$ and $\sigma_{g'}$ in $\Phi\cong(\Z/q_1)^\times$ reduces, modulo every divisor $m$ of $q_1$ prime to $\ell^a$, to $\epsilon_{\sigma_g}\epsilon_{\sigma_{g'}}\ell^n$.
\item (Short arcs.) If $\ell\le k\mathrm t$, $0<i<n<l_0$ and $g'g^{-1}$, $g'g_1^{-1}$ raise $e(\zeta)^{\ell^a}$ to the powers $\ell^n$, $\ell^i$, and $\sigma_g$, $\sigma_{g'}$ lie over b-places, then $\sigma_{g_1}$ does not.
\item If $\ell\mid q_1d$ and $\sigma_g$, $\sigma_{g'}$ lie over b-places, their signs agree.
\item A jump within $\mathrm t$ of $-\epsilon_\sigma w$, $w$ the lift weight, has modulus larger than every $B$ with $B+\mathrm t<w$; every jump of a main summand has modulus at least $h_\Delta/2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $E=K(\zeta)$ with $K=\Q(\sqrt{-d})\subseteq\Q(\zeta_{4d})$ and $\zeta$ of order $q_1$ (\cref{prop:field-E}); an embedding of $E$ extends to the cyclotomic field, which a root of unity generates. A complex embedding or its conjugate is chosen by the
CM type at its place, and conjugation negates $\sqrt{-d}$; the CM type embedding at the place agrees with $\sigma$ or with $\bar\sigma$, which sends $\zeta$ to $\sigma(\zeta)^{-1}$.

(b) A place $y\in\Phi$ acts on $\zeta$ as the power given by its class modulo $q_1$, and by (a) the CM embeddings of the places of $\sigma_g$, $\sigma_{g'}$ send $\zeta$ to $\sigma_g(\zeta)^{\epsilon}$, $\sigma_{g'}(\zeta)^{\epsilon'}$. Carry the resulting equation between powers of a primitive root to
$\bar\Q_\ell$ by $\iota$, apply $g'$, raise to the power $\ell^a$, where the hypothesis applies; this gives a congruence of exponents modulo $q_1/\gcd$, and modulo $m$ the factor $\ell^a$ cancels; multiplying by $\epsilon'$, whose square is $1$, gives the claim.

(c) By (b) the ratios of the places of $\sigma_{g_1}$ and $\sigma_g$ to that of $\sigma_{g'}$ are $\pm\ell^i$ and $\pm\ell^n$ modulo the part of $q_1$ prime to $\ell$; so two b-places would differ by $\pm\ell^{n-i}$ and $\pm\ell^i$ with $0<i,n-i<l_0$, which the sparseness of
the b-places for the primes up to $k\mathrm t$ excludes.

(d) Suppose the signs are opposite; then $\sigma_g(\sqrt{-d})+\sigma_{g'}(\sqrt{-d})=0$ by (a). \emph{If $\ell\mid q_1$}, let $x=e((1+\sqrt{-d})/2)$, an integer. Applying $g\circ\iota$ to the relation gives $(gg'^{-1})(x)=1-x$, so $\norm{1-x}=\norm x$, the Galois group
acting by isometries. But $x(1-x)=(d+1)/4$, which $\ell$ divides when $\ell\mid q_1$ (from $d\equiv q_0/2-1$ modulo $q_0$ and $q_1=3^c2^sq_0$), so $\norm x^2<1$; while $1=x+(1-x)$ gives $\max(\norm x,\norm{1-x})\ge1$, a contradiction. \emph{If $\ell=d$},
$g'g^{-1}$ raises $e(\zeta)$ to some power $d^n$, and by (b) with $m=q_0$ the ratio of the two places is $-d^n$ modulo $q_0$; both have class $-1$, so the ratio is $1$, and $d^n\equiv-1$ modulo $q_0$, which no power of $d$ satisfies.

(e) If $\abs{u+\epsilon_\sigma w}\le\mathrm t$, then $\abs u\ge w-\mathrm t>B$. A main summand jump is low, $\abs u\ge\Delta/4=h_\Delta/2$, or within $\mathrm t$ of $\mp w_i$ with $w_i\ge h_\Delta\ge3\mathrm t$.
\end{proof}

\begin{proposition}[Tate duality]\label{prop:tate-dual-bound}
Let $\Gamma\to G_\ell$ be an open embedding and $L=O^d$ a lattice of the class.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Artin--Rees.) For finitely many representations $u_x$ and a noetherian $O$, a cocycle with values in $(O/a)^d$ that obeys every linear relation among the families $(u_x(g)-1)_x$ comes from an equivariant map on a
subrepresentation containing the families $(u_x(g)-1)_x$ and all multiples of a power of $a$.
\item A module of maps $\Gamma\to L/\ell^m$ coming from the class has length, modulo the reductions of the crystalline cocycles of $L$, at most the defect of the Tate dual $L^\vee(1)$.
\item If the lattices of all $u_x\circ\eta$ and of $\rho\circ\eta$ lie in the class, Ribet's cocycles of $\rho$ modulo $\ell^m$, modulo those whose restriction obeys the crystalline relations of $L$, have length at most the defect of
$L^\vee(1)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $I$ be the $O$-span of the families $(u_x(g)-1)_x$ in the families of matrices. By the Artin--Rees lemma for the ideal $(a)$, for some $k$ the elements of $I$ divisible by $a^{k}$ lie in $aI$. Define $C\colon I\to(O/a)^d$ by
$C(\sum_g\theta_g(u_x(g)-1)_x)=\sum_g\theta_gc(g)$, well defined because $c$ obeys the linear relations; it vanishes on $aI$, as $a$ kills the values. Let $Y$ be the image of the map $(\theta,v)\mapsto(\sum\theta_g(u_x(g)-1)+a^{k+1}v,\,C(\theta))$; it is the graph of the map
$I+a^{k+1}M\to(O/a)^d$ extending $C$ by zero on $a^{k+1}M$, well defined by the choice of $k$ ($L\theta=a^{k+1}v'$ forces $L\theta\in aI$, so $C(\theta)=0$). It is stable under $g$, acting by left multiplication with $(u_x(g))_x$ and by $\rho(g)$: on the
generators this is the cocycle rule $c(gh)=c(g)+gc(h)$ and $u(g)(u(h)-1)=(u(gh)-1)-(u(g)-1)$. Its points are determined by their first component, and it contains $((u_x(g)-1)_x+a^kv,c(g))$.

(b) Let $N$ be the module, $A$ the reductions of the crystalline cocycles of $L$ and $H$ the crystalline cocycles of $L^\vee(1)$ orthogonal to the class. \emph{Pairings.} The evaluation pairing of $L^\vee(1)$ with $L$ gives a perfect pairing into
$\Z_\ell(1)$, and modulo $\ell^m$ the reduction $\tau\colon L\to L/\ell^m$ is onto, equivariant and has kernel $\ell^mL$; $L/\ell^m$ is a discrete module, since a crystalline cocycle of a lattice of the class is continuous. \emph{Members of $N$ are
orthogonal to $H$.} Let $t\circ a\in N$ with $a$ a crystalline cocycle of $Y$ in the class. Lift $t$ to a linear $q\colon Y\to L$, equivariant modulo $\ell^m$; then $g\,q-q=\ell^m\delta_g$ with linear $\delta_g\colon Y\to L$, and the forms $y\otimes\varphi\mapsto\varphi(\delta_gy)$ give
a crystalline cocycle of the Tate dual of $Y\otimes L^\vee(1)$, crystalline cocycles being saturated. Hence the pairing $(y,\varphi)\mapsto\varphi(q(y))$ modulo $\ell^m$ is one of the pairings tested in the definition of orthogonality, and the cup product of $q\circ a$
and $z\in H$ under it is that of $a$ and $z$, a coboundary. \emph{Local duality.} By the inequality of local duality for crystalline cocycles (\cref{thm:B-padic}(b)), the index of $N\cap A$ in $N$ divides the index of $H$ in the crystalline cocycles $Z$ of
$L^\vee(1)$, as $N$ and $A$ are orthogonal to $H$ and $A$ is the exact annihilator of $Z$ modulo $\ell^m$. A relative index is the cardinality of the quotient, so the lengths compare.

(c) By (a), applied to the $u_x\circ\eta$ and $\rho\circ\eta$, the restriction along $\eta$ of a Ribet cocycle $w$ comes from the class: $Y$ is a subrepresentation of the families of matrices times the values, which contains the family $(\ell^m)^k\cdot1$ (as
$u_x(1)=1$), and the second component is an equivariant map carrying the crystalline cocycle $g\mapsto((u_x(\eta g)-1)_x,w(\eta g))$ of $Y$ to $w\circ\eta$; $Y$ lies in the class, being a sublattice of a sum of lattices of the class, and crystalline cocycles are saturated.
Hence the module of restrictions lies in $N$ of (b), and a Ribet cocycle whose restriction is in $A$ obeys the crystalline relations of $L$; apply (b).
\end{proof}

\subsection{The defect of a crystalline lattice}\label{ss:defect-crystalline}
The \emph{size conditions} on $(Q,m,h,G,b,\delta,\eta,W)$ are $Q>0$, $99(Q^2+(W+1)Q+Q+W+m)\le h$, $99h^3\le G$, $99(Gh^3+G)\le b$, $2\log(4b)<m$,
$\delta<\eta$ and $99((\eta+W)Q+\eta+h)\le h^3$.
\lean{New.Selmer.matrixLattice, New.Selmer.finrank_crysCocycles_eq_add_neg_jumps, New.Selmer.normLength_dualDefect_le_of_hasCupExponent, New.Selmer.le_crystallineLoss_of_pow_dvd, New.Selmer.two_mul_lt_mul_crystallineLoss_succ, New.Selmer.cube_le_crystallineLoss_of_dvd, New.Selmer.natLog_lt_of_two_mul_log_lt, New.Selmer.noMultipleNear_of_forall_not_dvd, New.Selmer.CrystallineSizes, New.Selmer.HasFewLowJumps, New.Selmer.LettersReadThick, New.Selmer.fitsWindows_letterJumps, New.Selmer.CrystallineSizes.differentBound_mul_add_log_le, New.Selmer.LettersReadThick.hasCupExponent_of_le, New.Selmer.CrystallineSizes.hasCupExponent_of_cube_le, New.Selmer.CrystallineSizes.noMultipleNear, New.Selmer.normLength_dualDefect_le_of_noMultipleNear, New.Selmer.normLength_dualDefect_le_of_crystallineSizes}

\begin{lemma}[The crystalline loss]\label{lem:crystalline-loss}
Let $\lambda=\lambda(h,b,\ell)$ be the crystalline loss.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\ell^n$ divides $(2b)!\,\Pi^{h^3}$, then $n\le\lambda$; and $2b<\ell(\lambda+1)$.
\item If $\ell$ divides an integer in $(b-30h^3,b+30h^3]$, then $\lambda\ge h^3$.
\item If $H\le4b$ and $2\log(4b)<m$, then $\lfloor\log_\ell H\rfloor<m$.
\item If $\ell>G+\delta+n$ divides no integer in $(b-c,b+c]$ and $\delta+n<c$, then $\ell$ divides no nonzero integer within $n$ of $0$, $\pm(b+\delta)$ or $\pm(G+\delta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first claim is the definition of the valuation. By Legendre's formula $v_\ell((2b)!)\ge\lfloor2b/\ell\rfloor$, so $\lambda\ge\lfloor2b/\ell\rfloor>2b/\ell-1$. (b) The factor $\Pi^{h^3}$ then has valuation at least $h^3$. (c) $\log\ell\ge\log2>1/2$, so
$\lfloor\log_\ell H\rfloor\le2\log(4b)<m$. (d) A nonzero multiple of $\ell$ has modulus at least $\ell>G+\delta+n$, so it is not within $n$ of $0$ or $\pm(G+\delta)$; near $\pm(b+\delta)$ it would lie in $(b-c,b+c]$, as $\delta+n<c$.
\end{proof}

\begin{theorem}[Defect of a crystalline lattice]\label{thm:crystalline-defect}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Rank.) For a potentially crystalline lattice $L$ whose jumps at the embeddings over a place are given multisets, the rank of the crystalline cocycles is $\operatorname{rk}L$ plus the number of negative jumps.
\item If $L$ has cup exponent $k$ for $\mathcal Q$, the normalised defect is at most $2k\operatorname{rk}L\cdot[G_\ell:\Gamma]$.
\item Assume the size conditions; let the jumps of the class lie in $[-\eta,\eta]\cup(-\epsilon_\gamma)[a,a+W]$ and those of the crystalline lattice $L$ in $[-\eta,\eta]\cup\epsilon_\gamma[a,a+W]$, with $a=b+\delta$ at thick and $a=G+\delta$ at
thin embeddings; and assume either that all negative jumps are at most $-h/2$ and at most $\mu$ jumps of $L$ at each embedding lie in $[-\eta,\eta]$, or that all jumps of $L$ lie in $[-\eta,0]$. Let $\lambda$ be the
crystalline loss of $(h,b,\ell)$. Then, for a Kummer chart of $\Gamma$ of ramification at most $h$ (with the conditions on thick letters when $\ell\le Q$), the normalised defect is at most $[G_\ell:\Gamma]\cdot y$ for every
$y\ge10^5\bigl(\operatorname{rk}L\cdot\lfloor2\lambda/Q\rfloor\,m+\mu\lambda\bigr)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Over $\Z_\ell$ the Bloch--Kato rank formula (\cref{thm:B-padic}(a)) gives $\operatorname{rk}_{\Z_\ell}L$ plus the index $[G_\ell:\Gamma]$ times the number of negative jumps over all embeddings of $O$, counted with multiplicity. Every embedding of $O$ is
$x\mapsto g(x)$ for some $g\in G_\ell$, and $g\mapsto\sigma_g$ gives, as $g$ runs over coset representatives, each complex embedding of the place $[G_\ell:\Gamma]$ times; counting the jumps at the pairs (embedding of $O$, complex embedding) in two ways and
dividing by $[O:\Z_\ell]$ gives the rank over $O$.

(b) The defect is the length of a quotient of $Z_f(L)/\ell^kZ_f(L)\cong(O/\ell^k)^{r}$, $r$ the $O$-rank of $Z_f(L)$, which has normalised length $rk$. By (a), $r\le\operatorname{rk}L+[G_\ell:\Gamma]\cdot\#\{\text{negative jumps}\}\le2[G_\ell:\Gamma]\operatorname{rk}L$, at most $\operatorname{rk}L$
jumps at each embedding being negative.

(c) Write $\lambda$ for the loss and $K=\lfloor2\lambda/Q\rfloor$, so $2\lambda<(K+1)Q$. \emph{The windows at the letters.} At a letter of the chart (a unit of $\F_{\ell^f}$, read through the Teichm\"uller lift and Fontaine's $\theta$) collect the jump sets of the
embeddings $g$ with $g(\zeta)$ equal to its root of unity; at thick letters, and at all letters if $\ell>Q$, thickness and sign are read off the letter, so the collected sets lie in the low window and opposite far windows, the low window
widened to $[-2G,2G]$ if $\ell\le Q$ (it contains $[-\eta,\eta]$ and the far windows of thin letters, as $\eta\le G$ and $\delta+W\le G$). \emph{An exponent suffices.} If some power $\ell^{10^4Kx}$ with $x\le m$ carries the crystalline cocycles into the
orthogonal of the class, then by (b) the normalised defect is at most $[G_\ell:\Gamma]\cdot2\cdot10^4Kx\operatorname{rk}L\le[G_\ell:\Gamma]y$. \emph{Small primes} $\ell\le Q$: the thick letters are sparse with gaps measured up to $J=\lfloor\log_\ell h^3\rfloor$, so
\cref{thm:cup-exponents}(c) applies with the low window $[-2G,2G]$; its conditions follow from the size conditions and $2(b+\delta)<h^2K'$ for a suitable $K'\le K$, and the exponent is $10^4K(\lfloor\log_\ell h^3\rfloor+1)$ with
$\lfloor\log_\ell h^3\rfloor+1\le m$ by \cref{lem:crystalline-loss}(c). \emph{Large primes, large loss} $\ell>Q$, $\lambda\ge h^3$: the chart is unramified and $\ell\ge7$, and \cref{thm:cup-exponents}(b) applies, as $2b<\ell(\lambda+1)$ and $2\lambda<(K+1)Q$ give the
size conditions $b<K\ell^2$, $2G<K\ell$; the exponent is $10^4Km$. \emph{Large primes, small loss} $\lambda<h^3$: by \cref{lem:crystalline-loss}(b) $\ell$ divides no integer in $(b-30h^3,b+30h^3]$, so by \cref{lem:crystalline-loss}(d) $\ell$ divides no nonzero
integer within $6(2(\lambda+1)+\eta+W)$ of $0$ or $\pm a$. Then \cref{thm:cup-exponents}(a) with $a=2(\lambda+1)$ applies: the defect vanishes if the jumps avoid $[-2(\lambda+1),0)$ or $U'\subseteq[-\eta,0]$, and when at most $\mu$ jumps of $L$
lie in $[-\eta,\eta]$ at each embedding it is at most $11f(\mu(2(\lambda+1)+1)+\operatorname{rk}L\cdot(W+1))$ times the length of $O/\ell$, which is $1$ after normalisation. If $\lambda<h/5$ and the negative jumps are at most $-h/2$, the jumps avoid
$[-2(\lambda+1),0)$, as $2(\lambda+1)<h/2$, and the defect vanishes; so does it in the second alternative. Otherwise $\lambda\ge h/5$; then $2(\lambda+1)+1\le6\lambda$, and $(W+1)Q\le h/99\le2\lambda<(K+1)Q$ by the size conditions, so $W+1\le K$. With
$f=[G_\ell:\Gamma]$ for the unramified chart the defect is at most $[G_\ell:\Gamma]\cdot11(6\mu\lambda+\operatorname{rk}L\cdot K)\le[G_\ell:\Gamma]y$.
\end{proof}

\subsection{The loss of a lift}\label{ss:loss-lift}
\lean{New.Selmer.isTameType_of_roots, New.Selmer.localLattice, New.Selmer.IsLatticeIn.exists_equivariant_embedding, New.Selmer.IsLatticeIn.isAdmissible_localLattice, New.Selmer.IsLatticeIn.isKilledBy_localLattice, New.Selmer.IsConjSelfDualOfLevel.eq_one_of_mem_inertiaAbove, New.Selmer.complexEmbeddingAt, New.Selmer.crystallinityFilter, New.Selmer.KillsAboveM, New.Selmer.jumpSetAt, New.Selmer.IsConjSelfDualOfLevel.hasJumps_localLattice, New.Selmer.IsConjSelfDualOfLevel.inClass_localLattice, New.Selmer.hasJumps_and_inClass_localLattice}
\lean{New.Selmer.farWindowStart, New.Selmer.fitsWindows_and_image_neg_sub_one, New.Selmer.sum_count_neg_sub_one_le, New.Selmer.smul_eq_pow_of_coefficientEmbedding_eq_pow, New.Selmer.complexEmbeddingOf_eq_of_coefficientEmbedding_eq, New.Selmer.pow_ordProj_pow_sub_one_eq_one, New.Selmer.notMem_bPlaces_of_coefficientEmbedding_eq_pow, New.Selmer.eventually_exists_lettersReadThick, New.Selmer.mem_range_of_modEq_one, New.Selmer.IsMainSummandWeights.le_two_mul_natAbs, New.Selmer.two_mul_tame_exponent_le_defectBound, New.Selmer.crystalline_bound_le_defectBound, New.Selmer.IsSummandClass, New.Selmer.crystallineSizes_data, New.Selmer.hasFewLowJumps_tateDual_of_isMainSummandWeights, New.Selmer.subset_Icc_of_jump_eq_single, New.Selmer.normLength_dualDefect_le_defectBound_of_isTameType, New.Selmer.normLength_dualDefect_le_of_isSummandClass, New.Selmer.summand_defect_le_at_place}

\begin{lemma}[Local lattices and the summand classes]\label{lem:local-lattices}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A class of polynomials that contains those vanishing on a multiset of at most $N$ roots of unity of orders dividing $\ell^a-1$, $1\le a\le r$, is a tame type: it contains $X^e-1$, $e=\operatorname{lcm}(\ell^i-1)_{i\le r}$, and a monic polynomial
over $\Z_\ell$ of degree at most $Nr$.
\item A lattice in a conjugate self-dual representation $R$ of level $S$ has at a place $w$ above $\ell$ the jumps of $R$ at $\sigma_g$, is potentially crystalline, crystalline unless $w$ lies above $p_0p_1$, and if $w$ lies above $p_0p_1$ every
polynomial killing an inertia element on all members of a class of such $R$ kills it on the lattice; $R$ is trivial on inertia above places off $S$ and $\ell M$.
\item If $\ell=p_i$, $0<x\le\mathrm t$, then twice the tame exponent $3r^2((r+t)r+1)^2+150(h_\Delta^2+4\mathrm t+2)$ is at most $\mathrm{defect}_\ell/x$; and $10^5(\rho\lfloor2\lambda/(k\mathrm t)\rfloor m+\lfloor\rho m/(kx)\rfloor\lambda)\le\rho\,\mathrm{defect}_\ell/x$.
\item The data satisfy the size conditions with $Q=k\mathrm t$, $h=h_\Delta$, $G$ the off weight, $b$ the weight, $\eta=h^2+1$, $W=4\mathrm t$ and $\delta=i\Delta+h-2\mathrm t$, $i\le m$. The jumps of a main summand and of the characters fit the windows
starting at $w_i-2\mathrm t$, the Tate dual of a main summand has few low jumps ($\mu=\lfloor r m/k\rfloor$), and the dual of a character with jump $c<\mathrm t$ has its jump $-c-1$ in $[-h^2-1,0]$.
\item There is a Kummer chart of each completion group, of degree $[G_\ell:\Gamma]$ and ramification at most $h_\Delta$, with an element $\zeta$ reading thickness and sign: for every $g$ if $\ell>k\mathrm t$, and at b-places otherwise; the chart is
unramified with $\ell\ge7$, or $\ell\le k\mathrm t$ and the signs at b-places are constant; and for $\ell\le k\mathrm t$ no three b-letters follow one another at distances at most $\log_\ell h_\Delta^3$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A root of $y^{\ell^a-1}=1$ is a Teichm\"uller lift in the unramified ring of degree $a\le r$, so its minimal polynomial over $\Z_\ell$ is monic of degree at most $r$; take the product over the multiset. Each root is killed by $X^{\ell^a-1}-1$,
which divides $X^e-1$.

(b) A lattice is conjugate over $\bar\Q_\ell$ to $R$ by an equivariant injective map, which passes admissibility (the periods fixed near $1$ and along the filter span), the Hodge--Tate jumps (unchanged by extension of scalars) and the
killing polynomials from $R$ to the lattice. At a place off $S$ and $\ell M$, $R$ is good and $\ell$ is a unit there, so it is trivial on inertia.

(c) Comparisons of sizes (\cref{rem:magnitudes}): the tame exponent is polynomial in $\mathrm r$, while $\mathrm{defect}_\ell/x\ge10^6\frac mk\,b\,v_\ell(M)/\mathrm t$ with $v_\ell(M)\ge1$ and $b\ge x^{999}$. For the second, $\lfloor2\lambda/(k\mathrm t)\rfloor\le2\lambda/(kx)$ and
$\lfloor\rho m/(kx)\rfloor\le\rho m/(kx)$, so the left side is at most $3\cdot10^5\rho m\lambda/(kx)\le\rho\,\mathrm{defect}_\ell/x$.

(d) The size conditions are comparisons of logarithmic scales (\cref{prop:sizes}). A jump of the main summand is low or within $\mathrm t$ of $\mp w_i=\mp(S+2\mathrm t)$, $S$ the window start, so it lies in $[-\eta,\eta]\cup-\epsilon[S,S+4\mathrm t]$, and $-u-1$ in the opposite
window. The low dual jumps $-a-1\in[-h^2-1,h^2+1]$ are at most as many as the $a$ with $\abs a\le2h^2$, hence at most $\lfloor rm/k\rfloor$ (\cref{def:main-summand}), and the negative ones are at most $-h/2$ by \cref{lem:b-places}(e). For a character,
$-c-1\in[-\mathrm t,0]\subseteq[-h^2-1,0]$.

(e) If $\ell\nmid q_1d$, inertia fixes $E$, the chart is unramified, and a letter $g(\zeta)$, $\zeta$ a primitive $(\ell^f-1)$-th root of unity, determines the embedding $\sigma_g$: $gg'^{-1}$ fixes the constants and the image $-\ell$ of the variable of the
chart, hence lies in the image of $\Gamma$; take $T$ and $s$ to read off the b-place and the sign. Otherwise $\ell\le k\mathrm t$ (the conductor being small against $k\mathrm t$), the signs at b-places are constant by \cref{lem:b-places}(d), and the
letters of b-places are sparse by \cref{lem:b-places}(c): if $g_1(\zeta)=g_0(\zeta)^{\ell^a}$ and $g_2(\zeta)=g_0(\zeta)^{\ell^{a+b}}$ with $1\le a,b\le\lfloor\log_\ell h_\Delta^3\rfloor$, then $g_2g_0^{-1}$ and $g_2g_1^{-1}$ raise the prime-to-$\ell$ part of $\zeta$ to the powers
$\ell^{a+b}$ and $\ell^b$, with $a+b<l_0$. The ramification of the chart is at most $h_\Delta$ because the completions of $E$ have ramification dividing $q_1d$ over $\Q_\ell$, small against $h_\Delta$.
\end{proof}

\begin{theorem}[The local loss]\label{thm:local-loss}
Let $V$, $c$ be a lift setting for $\vartheta$, $R$ a main summand of rank $r'$, and $\rho_x$ representations of type $c$ (with $(X-1)^t$). Over every large coefficient ring, let $u_x$ be lattices in the $\rho_x$ and, for one
index $\pi$, $u_\pi$ block diagonal with summands $T$ (a lattice in $R$ above $\ell$) and the characters $O(-e)$, $e<t$. Then at each place $v$ above $\ell$ there is a class of local lattices containing the restrictions of all
$u_x$ and of the summands of $u_\pi$, and the normalised defects of the $t+1$ summands at all places above $\ell$ add up to at most $r'\,\mathrm{loc}_\ell$, $\mathrm{loc}_\ell=4f\,\mathrm{defect}_\ell$.
\end{theorem}

\begin{proof}
\emph{The class at $v$.} Take the class with the crystallinity filter (potentially crystalline if $v$ lies above $p_0p_1$, crystalline otherwise), the jumps of the representations of the type at the complex embeddings of the place, and, above
$p_0p_1$, the polynomials killing the inertia elements on every representation of the type. By \cref{lem:local-lattices}(b) the restrictions of the $u_x$ lie in it; the summands of $u_\pi$ embed equivariantly in $u_\pi$, so they belong to it too,
and every jump of $u_\pi$ is a jump of some summand. Above $p_0p_1$ the class is tame by \cref{lem:local-lattices}(a): inertia acts through roots of unity of orders dividing some $\ell^a-1$, $a\le\mathrm r$ (the inertia spectrum,
\cref{lem:lift-settings}), at most $(\mathrm r+\mathrm t)$ in number. \emph{One summand at $v$.} In the tame case $\ell=p_i$, and \cref{thm:cup-exponents}(d) gives a cup exponent at most the tame exponent, so by \cref{thm:crystalline-defect}(b) and
\cref{lem:local-lattices}(c) the normalised defect of the dual of a summand of rank $\rho$ is at most $[G_\ell:\Gamma]\rho\,\mathrm{defect}_\ell/x$, with $x=1$ for the main summand and $x=\mathrm t$ for a character. In the crystalline case apply
\cref{thm:crystalline-defect}(c) with the sizes, windows and few low jumps of \cref{lem:local-lattices}(d), the chart of \cref{lem:local-lattices}(e), $Q=k\mathrm t$ and $\mu=\lfloor\rho m/(kx)\rfloor$; by \cref{lem:local-lattices}(c) the bound is again
$[G_\ell:\Gamma]\rho\,\mathrm{defect}_\ell/x$. \emph{The sum.} The local degree $[G_\ell:\Gamma_v]$ counts the complex embeddings of $E$ that belong to $v$, and distinct places above $\ell$ have disjoint sets of embeddings, so the local degrees add up to at
most $2f$. The main summand costs at most $2f\,r'\,\mathrm{defect}_\ell$ and the $t\le\mathrm t$ characters together at most $2f\,t\,\mathrm{defect}_\ell/\mathrm t\le2f\,r'\,\mathrm{defect}_\ell$, as $r'\ge1$; the total is at most $4f\,r'\,\mathrm{defect}_\ell=r'\,\mathrm{loc}_\ell$.
\end{proof}

\section{Cup products of crystalline classes}\label{sec:crystalline}

The local loss of \cref{sec:local-loss} rests on explicit powers of $p$ that make the cup products of crystalline cocycles of a lattice with those of congruent dual lattices
vanish (\cref{thm:cup-exponents}). Here $p$ is the residue characteristic (the prime $\ell$ of the previous sections). The lattices have Hodge--Tate jumps in two windows:
a low window near $0$ and far windows near $\pm b$, small against $p$ or controlled by the valuations of the integers near $b$. The proofs work with Kisin modules on
\emph{Kummer charts} and move pairs of points of extensions along Frobenius orbits by \emph{safe moves}.

\subsection{Kummer charts, sides and safe moves}\label{ss:kummer-charts}
Let $\Gamma$ be a group over $G_p$ with open image. A \emph{Kummer chart} $k$ consists of a ring $\Lambda[\![z]\!]\subseteq A_{\inf}$, $\Lambda=W(\F_{p^f})$, a distinguished element $E$ (with $E=z+p$ if the chart is \emph{unramified}, of ramification index
$e=1$), and a subgroup $\Gamma'$ of index prime to $p$ fixing $\Lambda$; its \emph{letters} are the units of $\F_{p^f}$, permuted by $i\mapsto i^p$, and $i.\mathrm{back}(a)$ is the letter $a$ Frobenius steps before $i$. The coefficients
$O$ carry $\zeta$ with $\zeta^{p^f-1}=1$, which assigns the embeddings of $O$ to the letters. A \emph{side} $S$ consists of lattices $Y$ and $C$, an $O$-linear map from $C$ to the crystalline cocycles $Z_f(Y)$ (hence an extension $\tilde Y$ of
the trivial lattice $C$ by $Y$), and at each letter a finite set of integers containing $0$, the jumps. A point of the extension has \emph{orders} $o(l,u)$ if its value at $\varphi^l(E)$ on the forms of jump $u$ is divisible by
$t^{o(l,u)}$ in $B_{\rm dR}^+$, and \emph{depth} $o$ if its differences with its translates by $\Gamma'$ have orders $o$. A \emph{pairing} of two sides modulo $p^m$ is an $O$-linear map $\psi\colon Y\otimes L\to O(1)$ with
$g\psi-\psi=p^m\cdot$(a crystalline cocycle); a move of one point, with the other at rest, is \emph{safe} for $\kappa$ if $p^\kappa$ times the pairing of the move with the change of the point at rest under each $g\in\Gamma'$ lies in the
image of $W(\mathfrak m^\flat)$. The jumps \emph{fit windows} $(\eta,\varepsilon,b,W)$ if they lie in $[-\eta,\eta]\cup\varepsilon[b,b+W]$.
\lean{New.Lift.KummerChart.PairingSide, New.Lift.KummerChart.PairingSide.extensionLattice, New.Lift.KummerChart.PairingSide.trivialLattice, New.Lift.KummerChart.PairingSide.projTrivial, New.Lift.KummerChart.PairingSide.wittFst, New.Lift.KummerChart.PairingSide.tensorLattice, New.Lift.Pairing.tateDualSide, New.Lift.Pairing.wittPairing, New.Lift.Pairing.IsSafe, New.Lift.Pairing.IsSafeMoveFst, New.Lift.Pairing.IsSafeMoveSnd, New.Lift.Pairing.IsSafePath, New.Lift.Pairing.IsScaledCupCoboundary, New.Lift.wittFst_smul, New.Lift.Pairing.smul_wittPairing, New.Lift.Pairing.isCupCoboundary_of_eq_coboundary, New.Lift.smul_smul_frobGroup_comm, New.Lift.eventually_smul_sub_mem_smallPart, New.Lift.Pairing.phi_smul_sub_mem_smallPart, New.Lift.Pairing.nsmul_modPairing_eq_coboundary, New.Lift.Pairing.IsScaledCupCoboundary.of_isSafePath, New.Lift.KummerChart.PairingSide.add_add_padicValNat_factorial_le, New.Lift.KummerChart.JumpLattice.tau_pow_smul_mem_ainfLattice_of_eq_chi_pow_smul, New.Lift.KummerChart.JumpLattice.kisinModule_eq_span_of_trivial, New.Lift.KummerChart.mul_add_pow_mem_of_mul_pow_mem, New.Lift.KummerChart.PairingSide.constantAt, New.Lift.KummerChart.PairingSide.liftIdeal, New.Lift.KummerChart.PairingSide.KillsCokernel, New.Lift.KummerChart.PairingSide.mem_liftIdeal_iff, New.Lift.KummerChart.PairingSide.p_pow_mem_liftIdeal_self, New.Lift.KummerChart.PairingSide.phi_pow_smul_constantAt, New.Lift.KummerChart.PairingSide.mul_E_pow_mem_liftIdeal_one, New.Lift.KummerChart.PairingSide.liftIdeal_le_of_p_pow_mem, New.Lift.KummerChart.PairingSide.killsCokernel_of_p_pow_mem_liftIdeal, New.Lift.KummerChart.PairingSide.constantAt_mem_stdOrdersPart, New.Lift.KummerChart.PairingSide.phi_pow_smul_mem_liftIdeal_iff, New.Lift.KummerChart.PairingSide.p_pow_mul_z_pow_mem_liftIdeal_iff, New.Lift.KummerChart.PairingSide.exists_lift_of_mem_liftIdeal, New.Lift.KummerChart.PairingSide.smul_sub_mem_withOrders_of_stdOrders_one, New.Lift.KummerChart.PairingSide.stdOrders_one_le_add, New.Lift.KummerChart.PairingSide.mem_liftIdeal_of_mul_eq_mul_smul_sub, New.Lift.KummerChart.PairingSide.mem_liftIdeal_of_eq_zTau_mul_smul_sub, New.Lift.KummerChart.PairingSide.mem_liftIdeal_of_eq_mul_smul_sub, New.Lift.KummerChart.PairingSide.mem_liftIdeal_zero_of_mem_liftIdeal_one_letterFrob, New.Lift.KummerChart.PairingSide.mem_liftIdeal_of_mul_E_pow, New.Lift.KummerChart.PairingSide.p_pow_mul_z_pow_pred_mem_liftIdeal, New.Lift.KummerChart.PairingSide.p_pow_mul_z_pow_mem_liftIdeal_of_le, New.Lift.KummerChart.PairingSide.p_pow_mul_z_pow_div_mem_liftIdeal, New.Lift.KummerChart.PairingSide.exists_forall_z_pow_mem_liftIdeal, New.Lift.KummerChart.PairingSide.exists_z_pow_mem_liftIdeal, New.Lift.KummerChart.PairingSide.killsCokernel_zero_zero_of_small_jumps, New.Lift.KummerChart.PairingSide.killsCokernel_of_isUnramified, New.Lift.KummerChart.PairingSide.exists_p_pow_mul_z_pow_mem_liftIdeal_and_le, New.Lift.KummerChart.PairingSide.killsCokernel_zero_of_jumps_le}
\lean{New.Lift.KummerChart.cost, New.Lift.KummerChart.associated_pow_natAbs_sub_one, New.Lift.KummerChart.zTau_dvd_sub_one_of_mul_eq_smul_E, New.Lift.KummerChart.theta_sub_one_dvd_pow_mul_theta_zTau, New.Lift.KummerChart.p_mul_theta_mul_theta_z_dvd_pow, New.Lift.KummerChart.theta_zTau_dvd_pow_mul_thetaPhiInv, New.Lift.KummerChart.IsDepthStep, New.Lift.KummerChart.exists_isDepthStep, New.Lift.KummerChart.exists_smul_frobE_eq_mul_and_zTau_mul_eq, New.Lift.KummerChart.isPrimitiveRoot_thetaPhiInv_teichmuller_epsTilt, New.Lift.KummerChart.sum_pow_eq_zero_of_isPrimitiveRoot, New.Lift.KummerChart.exists_frobE_dvd_smul_sum_sub_sum, New.Lift.KummerChart.JumpLattice.withOrders, New.Lift.KummerChart.JumpLattice.stdOrdersPart, New.Lift.KummerChart.JumpLattice.valueAt_def, New.Lift.KummerChart.JumpLattice.valueAt_zero, New.Lift.KummerChart.JumpLattice.mem_kisinLocAinf_of_smul_of_dvd_frobE, New.Lift.KummerChart.JumpLattice.frobE_smul_mem_kisinLocAinf_iff, New.Lift.KummerChart.JumpLattice.mem_kisinLocAinf_of_mem_kisinLoc, New.Lift.KummerChart.JumpLattice.kisinModule_le_kisinLoc, New.Lift.KummerChart.JumpLattice.kisinLoc_induction, New.Lift.KummerChart.JumpLattice.frobEUnit_zpow_smul_mem_kisinLoc_iff, New.Lift.KummerChart.JumpLattice.Hom.wittMap_mem_kisinLocAinf, New.Lift.KummerChart.JumpLattice.Hom.wittMap_mem_kisinLoc, New.Lift.KummerChart.JumpLattice.galMonoid_smul_mem_kisinAinf, New.Lift.KummerChart.JumpLattice.galMonoid_smul_frobE_dvd_frobE, New.Lift.KummerChart.JumpLattice.galMonoid_smul_mem_kisinLocAinf, New.Lift.KummerChart.JumpLattice.mem_withOrders_iff, New.Lift.KummerChart.JumpLattice.withOrders_le_kisinLocAinf, New.Lift.KummerChart.JumpLattice.withOrders_le_letterPart, New.Lift.KummerChart.JumpLattice.valueAt_mem_hodgeFil_of_mem_withOrders, New.Lift.KummerChart.JumpLattice.mem_withOrders_of_mem_hodgeFil, New.Lift.KummerChart.JumpLattice.mem_withOrders_of_le, New.Lift.KummerChart.JumpLattice.valueAt_mem_hodgeFil_of_mem_ainfLattice, New.Lift.KummerChart.JumpLattice.Hom.wittMap_mem_withOrders, New.Lift.KummerChart.JumpLattice.mem_withOrders_of_smul, New.Lift.KummerChart.JumpLattice.frobEUnit_zpow_smul_mem_withOrders_add, New.Lift.KummerChart.JumpLattice.frobEUnit_zpow_smul_mem_withOrders, New.Lift.KummerChart.JumpLattice.frobEUnit_zpow_smul_mem_withOrders_add_iff, New.Lift.KummerChart.JumpLattice.prod_frobEUnit_zpow_smul_mem_withOrders_add_iff, New.Lift.KummerChart.JumpLattice.prod_frobEUnit_zpow_smul_mem_kisinLoc_iff, New.Lift.KummerChart.JumpLattice.kisinLocAinf_le_fracSpan, New.Lift.KummerChart.JumpLattice.valueAt_smul_sub, New.Lift.KummerChart.JumpLattice.smul_sub_mem_withOrders, New.Lift.KummerChart.JumpLattice.galMonoid_smul_eq_toGp_smul, New.Lift.KummerChart.JumpLattice.exists_zTau_smul_eq_smul_sub, New.Lift.KummerChart.JumpLattice.zTauUnit_inv_smul_sub_mem_kisinLocAinf, New.Lift.KummerChart.JumpLattice.frobEUnit_pow_smul_phi_smul_mem_kisinModule, New.Lift.KummerChart.JumpLattice.phi_smul_mem_kisinLoc, New.Lift.KummerChart.JumpLattice.phi_pow_smul_mem_kisinLoc, New.Lift.KummerChart.JumpLattice.span_kisinModule, New.Lift.KummerChart.JumpLattice.span_kisinLoc, New.Lift.KummerChart.JumpLattice.sum_map_smul_eq_zero_of_mem_valueFieldPoints, New.Lift.KummerChart.JumpLattice.sum_map_smul_eq_zero_of_mem_kisinLoc, New.Lift.KummerChart.JumpLattice.tau_pow_smul_mem_kisinAinf, New.Lift.KummerChart.JumpLattice.valueAt_mem_valueField, New.Lift.KummerChart.JumpLattice.exists_coordRetract, New.Lift.KummerChart.JumpLattice.coordRetract, New.Lift.KummerChart.JumpLattice.coordRetract_smul, New.Lift.KummerChart.JumpLattice.coordRetract_sum, New.Lift.KummerChart.JumpLattice.coordRetract_of_mem_kisinLoc, New.Lift.KummerChart.JumpLattice.Hom.wittMap_coordRetract, New.Lift.KummerChart.JumpLattice.valueAt_mem_of_hodgeFil_le, New.Lift.KummerChart.JumpLattice.zTauUnit_inv_smul_sub_mem_withOrders, New.Lift.KummerChart.JumpLattice.locKisinPart, New.Lift.KummerChart.JumpLattice.invariantsMod, New.Lift.KummerChart.JumpLattice.cost_le_of_isUnramified, New.Lift.KummerChart.JumpLattice.improvedOrders, New.Lift.KummerChart.JumpLattice.improvedOrders_le, New.Lift.KummerChart.JumpLattice.min_pos_of_improvedOrders_pos, New.Lift.KummerChart.JumpLattice.exists_const_sub_mem_hodgeFil_of_smul_sub_mem, New.Lift.KummerChart.JumpLattice.exists_valueAt_sub_mem_hodgeFil, New.Lift.KummerChart.JumpLattice.galMonoid_smul_localFieldOf, New.Lift.KummerChart.JumpLattice.valueAt_smul_sub_mem_hodgeFil_of_sub_const_mem, New.Lift.KummerChart.JumpLattice.mem_invariantsMod_withOrders_iff, New.Lift.KummerChart.JumpLattice.mem_withOrders_improvedOrders, New.Lift.KummerChart.JumpLattice.smul_sub_mem_hodgeFil_one_of_mem_valueField, New.Lift.KummerChart.JumpLattice.smul_sub_phiInvToBdR_mul_mem_hodgeFil_succ, New.Lift.KummerChart.JumpLattice.depthStepOperator, New.Lift.KummerChart.JumpLattice.depthStepOperator_apply, New.Lift.KummerChart.JumpLattice.depthStepOperator_singleton, New.Lift.KummerChart.JumpLattice.exists_valueAt_depthStepOperator_sub_smul_mem, New.Lift.KummerChart.JumpLattice.exists_valueAt_sub_mem_hodgeFil_succ}
\lean{New.Lift.KummerChart.JumpLattice.wittPairing, New.Lift.KummerChart.JumpLattice.IsEquivariantPairing, New.Lift.KummerChart.JumpLattice.wittPairing_letterProj_left, New.Lift.KummerChart.JumpLattice.wittPairing_mem_saturateBy, New.Lift.KummerChart.JumpLattice.shiftedOrders, New.Lift.KummerChart.JumpLattice.ShiftsHodgeFil, New.Lift.KummerChart.JumpLattice.RespectsGaloisAction, New.Lift.KummerChart.JumpLattice.apply_mem_hodgeFil_of_forall_formsOfType, New.Lift.KummerChart.JumpLattice.valueAt_coordRetract_sub_mem_hodgeFil, New.Lift.KummerChart.JumpLattice.valueAt_coordRetract_mem_hodgeFil, New.Lift.KummerChart.JumpLattice.coordRetract_mem_withOrders, New.Lift.KummerChart.JumpLattice.apply_phi_pow_succ_smul_mem_hodgeFil_zero, New.Lift.KummerChart.JumpLattice.phi_pow_smul_mem_withOrders, New.Lift.KummerChart.JumpLattice.smul_mem_ainfLattice_of_frobE_smul_mem, New.Lift.KummerChart.JumpLattice.mem_saturateBy_powers_of_mem_withOrders, New.Lift.KummerChart.JumpLattice.mem_withOrders_stdOrders_iff, New.Lift.KummerChart.JumpLattice.mem_stdOrdersPart_iff, New.Lift.KummerChart.JumpLattice.prod_frobEUnit_zpow_smul_mem_withOrders_stdOrders_add_iff, New.Lift.KummerChart.JumpLattice.prod_frobEUnit_zpow_smul_mem_kisinLoc_and_withOrders_iff, New.Lift.KummerChart.JumpLattice.letterProj_mem_withOrders, New.Lift.KummerChart.JumpLattice.letterProj_mem_stdOrdersPart, New.Lift.KummerChart.JumpLattice.frobEUnit_pow_smul_mem_frobKisinAinf_one, New.Lift.KummerChart.JumpLattice.apply_smul_wittPairing_mem_hodgeFil, New.Lift.KummerChart.JumpLattice.wittPairing_mem_ainfLattice, New.Lift.KummerChart.JumpLattice.wittPairing_mem_kisinAinf, New.Lift.KummerChart.JumpLattice.wittPairing_mem_withOrders, New.Lift.KummerChart.JumpLattice.raiseOrder, New.Lift.KummerChart.JumpLattice.raiseOrdersAt, New.Lift.KummerChart.JumpLattice.exists_thetaBdR_sub_sum_smul_eq_zero, New.Lift.KummerChart.JumpLattice.exists_sub_sum_smul_mem_withOrders_raiseOrder, New.Lift.KummerChart.JumpLattice.exists_eq_one_and_sum_smul_eq_zero, New.Lift.KummerChart.JumpLattice.exists_sub_smul_one_eq_E_mul, New.Lift.KummerChart.JumpLattice.exists_sum_smul_mem_locKisinPart_sup}
\lean{New.Lift.FitsWindows, New.Lift.twoWindows, New.Lift.mem_twoWindows, New.Lift.NoMultipleNear, New.Lift.NoMultipleNear.eq_zero_of_dvd, New.Lift.card_filter_dvd_Icc_le, New.Lift.sum_padicValInt_Icc_le, New.Lift.sum_twoWindows_le, New.Lift.KummerChart.tateLattice, New.Lift.KummerChart.JumpLattice.mem_withOrders_raisedOrdersAtZero_of_gap, New.Lift.KummerChart.PairingSide.stepBack_zero, New.Lift.KummerChart.PairingSide.inclKer, New.Lift.KummerChart.PairingSide.localizedProjTrivial, New.Lift.KummerChart.PairingSide.deepElements, New.Lift.KummerChart.PairingSide.kerWithOrders, New.Lift.KummerChart.PairingSide.IsOperatorOfCost, New.Lift.KummerChart.PairingSide.SidePairing, New.Lift.KummerChart.PairingSide.pointsOver, New.Lift.KummerChart.PairingSide.standardDepth, New.Lift.KummerChart.PairingSide.plainDepth, New.Lift.KummerChart.PairingSide.stopOrders, New.Lift.KummerChart.PairingSide.ruleBound, New.Lift.KummerChart.PairingSide.standardPoints, New.Lift.KummerChart.PairingSide.stopPoints, New.Lift.KummerChart.PairingSide.LiesOver, New.Lift.KummerChart.PairingSide.wittFst_inclKer, New.Lift.KummerChart.PairingSide.wittPairing_wittFst_mulZeta, New.Lift.KummerChart.PairingSide.isUnit_letterTeich_sub, New.Lift.KummerChart.PairingSide.wittPairing_wittFst_eq_zero_of_ne, New.Lift.KummerChart.PairingSide.isSafe_sum, New.Lift.KummerChart.PairingSide.exists_mem_form_cocycle_eq_coboundary, New.Lift.KummerChart.PairingSide.exists_linearMap_form_cocycle_eq_coboundary, New.Lift.KummerChart.PairingSide.exists_extend_form, New.Lift.KummerChart.PairingSide.IsOperatorOfCost.apply_mem_of_kerWithOrders_le, New.Lift.KummerChart.PairingSide.locKisinPart_kerWithOrders_le_deepElements, New.Lift.KummerChart.PairingSide.IsOperatorOfCost.mem_deepElements, New.Lift.KummerChart.PairingSide.IsOperatorOfCost.comp, New.Lift.KummerChart.PairingSide.mem_kisinLocAinf_of_inclKer, New.Lift.KummerChart.PairingSide.mem_letterPart_of_inclKer, New.Lift.KummerChart.PairingSide.mem_withOrders_of_inclKer, New.Lift.KummerChart.PairingSide.mem_kisinLoc_of_inclKer, New.Lift.KummerChart.PairingSide.exists_inclKer_eq_of_kerWithOrders, New.Lift.KummerChart.PairingSide.pointsOver_nonempty_of_killsCokernel, New.Lift.KummerChart.PairingSide.depthOperator, New.Lift.KummerChart.PairingSide.depthOperator_apply, New.Lift.KummerChart.PairingSide.depthOperator_mem_withOrders, New.Lift.KummerChart.PairingSide.projTrivial_depthOperator_eq_zero, New.Lift.KummerChart.PairingSide.depthOperator_mem_kerWithOrders, New.Lift.KummerChart.PairingSide.exists_isOperatorOfCost_mem_hodgeFil_succ, New.Lift.KummerChart.PairingSide.exists_isOperatorOfCost_and_mem_deepElements, New.Lift.KummerChart.PairingSide.pointsOver_nonempty_of_costs, New.Lift.KummerChart.PairingSide.zTauUnit_inv_smul_sub_mem_kerWithOrders, New.Lift.KummerChart.PairingSide.sub_mem_kerWithOrders_of_pointsOver, New.Lift.KummerChart.PairingSide.phi_pow_smul_mem_pointsOver, New.Lift.KummerChart.PairingSide.wittPairing_constantAt_one, New.Lift.KummerChart.PairingSide.map_wittPairing_extensionForm}

The proofs of this section are long chains of explicit inequalities between systems of orders, and the bookkeeping is fixed once and for all in the following definition. Throughout, $k$ is a Kummer chart with
coordinate $z=[\varpi^\flat]$ (a Teichm\"uller lift that is not a unit), $\tau=[\varepsilon^{1/p}]-1$, $\mu=[\varepsilon]-1$, $p_a=\varphi^a(E)$ for $a\ge0$, and $\theta_a=\theta\circ\varphi^{-a}\colon A_{\inf}\to O_{\C_p}$, whose kernel is generated by $p_a$. The element $z\tau$ is
written $\delta$; no $p_a$ divides it, since $\theta_a(z)\ne0$ and $\theta_a(\tau)=\zeta_{p^{a+1}}-1\ne0$. The \emph{different bound} of $k$ is $d=0$ if $e=1$ and $d=v_p(e)+1$ otherwise; on an unramified chart $d=0$. Every lattice $L$ carries a finite set of jumps at each letter, containing
its Hodge--Tate jumps above the letter; $L_{\rm amb}=W(C^\flat)\otimes L$, the letter projectors $e_i$ split $L_{\rm amb}$, and a \emph{form} is an $A_{\inf}$-linear map $L_{\rm amb}\to B_{\rm dR}$ that is $\Gamma'$-equivariant on $1\otimes L$; it has \emph{type} $u$ at $i$ if it maps
$e_i(1\otimes L)$ into $t^{-u}B_{\rm dR}^+$. The Kisin module $\mathcal N$ of $L$ is the $\mathfrak S$-module of the $x\in A_{\inf}[1/\tau]\otimes L$ with $\mu(\varphi^nx)\in B_{\rm dR}^+$ for all forms and all $n\ge1$ on which all forms take values in the field $\mathcal K_0$ that the chart generates over the
fixed field of $\Gamma'$; $\mathcal N_{\rm loc}$ is $\mathcal N$ with all $p_a$ inverted, and $\mathcal N^{A}_{\rm loc}$ its $A_{\inf}$-span. The basic properties of these modules (the frame theorem) are \cref{thm:B-kisin}.

\begin{definition}[Orders, points and moves]\label{def:chart-orders}
A \emph{system of orders} is a function $o(a,u)$ of a level $a\ge0$ and an integer $u$; $o\le o'$ means $o(a,u)\le o'(a,u)$ at the jumps $u$ at $i.\mathrm{back}(a)$.
\begin{enumerate}[label=\textup{(O\arabic*)}]
\item An element $x\in\mathcal N^A_{\rm loc}$ at the letter $i$ has \emph{orders} $o$ if $\mu(\varphi^{-a}x)\in t^{o(a,u)}B_{\rm dR}^+$ for every $a$, every jump $u$ at $i.\mathrm{back}(a)$ and every form $\mu$ of type $u$ at $i.\mathrm{back}(a)$; it is \emph{invariant modulo} the orders $o'$ if every
$gx-x$, $g\in\Gamma'$, has orders $o'$.
\item The \emph{standard} orders of level $l$ are $\mathrm{std}_l(a,u)=0$ for $a<l$ and $-u$ for $a\ge l$; the orders \emph{raised by $t$ at $E$} are $\varrho_t(a,u)=t[a=0]-u$, so that orders $\varrho_{-s}$ mean a pole of order at most $s$ at $E$. The \emph{shift} by $l$ levels with
value $n$ is $\mathrm{sh}^n_l(c)(a,u)=n$ for $a<l$ and $c(a-l,u)$ for $a\ge l$. The \emph{improvement} of $o_1$ by $o_2$ is $\mathrm{imp}(o_1,o_2)(a,u)=o_2(a,u)$ if $o_1(a,u)>0$ and $\min(o_2(a,u),0)$ otherwise.
\item The \emph{cost} of the step $n\in\Z$ at the level $a$ is $c_a(n)=v_p(n)+d+3a$, with $v_p(0)=0$.
\item For a side $S$ and $c\in C$, $\mathcal P_i(c,e;o,o')$ is the set of the $x\in\mathcal N_{\rm loc}$ of the extension at $i$ that lie \emph{over} $p^ec$ (their image in the trivial lattice is $p^e$ times the constant $e_i(1\otimes c)$), have orders $o$ and are invariant
modulo $o'$, the \emph{depth}. $\mathcal K_i(o)$ is the set of the vectors over $0$ with orders $o$, and $\mathcal D_i(o)$ the set of the elements over some constant with depth $o$.
\item The \emph{standard depth} is $\mathrm{sd}_{t,\eta,l}(a,u)=-u+t[a=0]+\eta[a<l]$, the \emph{plain depth} $\mathrm{pd}_{t,\eta,l,h_0}=\mathrm{sd}_{t,\eta,l}+h_0[a=l]$, the \emph{stop orders} $\mathrm{so}_{\eta,l}(a,u)=\max(\mathrm{std}_l(a,u),-u-\eta[a<l])$, and the \emph{rule bound}
$\mathrm{rb}_{l,t}(a,s)=1$ for $a<l$, $t-s$ for $a=l$ and $-s$ for $a>l$. The standard points are $\mathcal P^{\rm st}_i(c,e;t,\eta,l)=\mathcal P_i(c,e;\varrho_{-\eta},\mathrm{sd}_{t,\eta,l})$ and the stops $\mathcal P^{\rm stop}_i(c,e;\eta,l)=\mathcal P_i(c,e;\mathrm{so}_{\eta,l},\mathrm{so}_{\eta,l})$.
\item An additive map $A$ on $\mathcal N_{\rm loc}$ of the extension is an \emph{operator of cost $e$} if, for every letter, all orders $o$ and every $x\in\mathcal D_i(o)$, $Ax-p^ex\in\mathcal K_i(o)$.
\item A pair $(w,y)$ of vectors of the two extensions is \emph{safe} for $\kappa$ if $p^\kappa$ times the pairing of their components in $Y$, $Y'$ lies in the image of $W(\mathfrak m^\flat)$. The move of the first side by $y$ with $x'$ at rest is safe if all $(y,gx'-x')$, $g\in\Gamma'$, are safe;
the move of the second side by $y'$ with $x$ at rest is safe if all $(gx-x,gy')$ are. A \emph{safe path} from $(y,y')$ to $(x,x')$ through $w,w'$ consists of the four safe moves $(y-w;y')$, $(w;y'-w')$, $(w-x;w')$, $(x;w'-x')$.
\item The ideal $J^r_l(i)$ of $A_{\inf}$ is generated by $r$ and by the $s$ such that $s\,e_i(1\otimes c)$ lifts, for every $c\in C$, to an element of the extension with the standard orders of level $l$ at $i$; $p^\kappa E^s$ \emph{kills the cokernel at $i$} if $p^\kappa E^s\in J^0_0(i)$.
\end{enumerate}
\end{definition}

\begin{lemma}[Orders]\label{lem:orders}
Let $L$ be a lattice over the chart, $i$ a letter and $x\in\mathcal N^A_{\rm loc}$ at $i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Gap rule.) If $x$ has orders $c$ and $W\subseteq B_{\rm dR}$ is a $B_{\rm dR}^+$-module containing $t^{c(a,v)}B_{\rm dR}^+$ for every jump $v\le u$ at $j=i.\mathrm{back}(a)$, then $\mu(\varphi^{-a}x)\in W$ for every form $\mu$ of type $u$ at $j$, whether or not $u$ is a jump.
\item (Frobenius.) If $x$ has orders $c$ at $i.\mathrm{back}(l)$, then $\varphi^lx$ has orders $\mathrm{sh}^0_l(c)$ at $i$; and $\varphi^l$ maps $\mathcal P_{i.\mathrm{back}(l)}(c,e;o,o')$ into $\mathcal P_i(c,e;\mathrm{sh}^0_l(o),\mathrm{sh}^1_l(o'))$.
\item (Exponents add.) Let $b\colon A\times L\to C$ be an equivariant bilinear map of lattices. If $y$, $x$ have orders $c'$, $c$ at $i$, then $b(y,x)$ has orders $c''$ whenever $c''(a,v)\le c(a,u')+c'(a,u)$ for all jumps $u$ of $A$, $u'$ of $L$ and $v$ of $C$ at $i.\mathrm{back}(a)$ with
$u+u'\le v$.
\item (Improvement.) If $x$ has orders $o_1$ and is invariant modulo $o_2$, it has orders $\mathrm{imp}(o_1,o_2)$.
\item (Galois action.) For $g\in\Gamma'$ and $x\in\mathcal N_{\rm loc}$, $\delta^{-1}(gx-x)\in\mathcal N^A_{\rm loc}$, and if $gx-x$ has orders $c$, so does $\delta^{-1}(gx-x)$. Elements of $\Gamma'$ preserve $\mathcal N^A_{\rm loc}$ and orders.
\item (Strictness.) A vector of the extension of a side over $0$ with orders $o$ is the image of a vector of $Y$ with orders $o$, in $\mathcal N_{\rm loc}(Y)$ if it lies in $\mathcal N_{\rm loc}$ of the extension; two points over the same constant with orders $o_1$, $o_2$ differ by an element of $\mathcal K_i(\min(o_1,o_2))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $v$ is not a jump at $j$, a form of type $v$ is of type $v-1$, as the Hodge--Tate decomposition of $e_j(1\otimes L)$ has no part of weight $v$ (\cref{thm:B-kisin}(c)). Let $v$ be the largest jump at $j$ with $v\le u$. If it exists, $\mu$ is of type $v$, so
$\mu(\varphi^{-a}x)\in t^{c(a,v)}B_{\rm dR}^+\subseteq W$. If it does not, $\mu$ is of every type $n\le u$; take $r\ne0$ in $A_{\inf}$ with $rx\in A_{\inf}\otimes L$ (\cref{thm:B-kisin}(a)). Then $\mu(\varphi^{-a}(rx))$ lies in $t^nB_{\rm dR}^+$ for all $n$, hence vanishes; it is $\varphi^{-a}(r)\mu(\varphi^{-a}x)$, and $\varphi^{-a}(r)\ne0$ in the field $B_{\rm dR}$, so
$\mu(\varphi^{-a}x)=0\in W$.

(b) The value of $\varphi^lx$ at the level $a$ is $\mu(\varphi^{l-a}x)$. For $a\ge l$ this is the value of $x$ at the level $a-l$ at the letter $i.\mathrm{back}(l).\mathrm{back}(a-l)=i.\mathrm{back}(a)$, which has order $c(a-l,u)$. For $a<l$, the exponent $l-a$ is positive; a product of the $p_b$ multiplies $x$ into the
$A_{\inf}$-span of $\mathcal N$, where $\mu(\varphi^{m+1}\cdot)\in B_{\rm dR}^+$ by definition, and $\varphi^{l-a}$ carries the factor $p_b$ to $p_{b+l-a}$, which $E$ does not divide; so the factor can be cancelled in $B_{\rm dR}^+$ and the order is at least $0$. The letter, the Kisin
module with the $p_a$ inverted and the constant below are carried along, since $\varphi$ fixes $1\otimes c$. For the depth, $g\varphi^lw-\varphi^lw=\varphi^l(gw-w)$ as $\Gamma'$ commutes with $\varphi$; by (e) $gw-w=\delta w_1$ with $w_1$ of orders $o'$, and $\varphi^l(\delta)$
vanishes under $\theta_a$ for $a<l$, because $\theta(\varphi(\tau))=\theta([\varepsilon])-1=0$; so at the levels below $l$ the order rises from $0$ to $1$, and above it is $o'(a-l,u)$.

(c) It is enough to bound $\eta(b(y,x))$ for a form $\eta$ of type $v$ on $C$. Expand the second variable in an invariant Hodge basis of $L$, $\mathrm{hodge}=P\,\mathrm{diag}(t^{\kappa_m})$ with $P$ invertible over $B_{\rm dR}^+$, and let $\nu_m$ be the dual forms, which are equivariant because the rows of
$\mathrm{hodge}^{-1}\mathrm{hodge}$ are fixed. Then $\eta(b(y,x))=\sum_mD_m(\beta_y)\,\nu_m(x)$, where $\beta_y=\eta(b(y,\cdot))$ and $D_m$ pairs the values of a functional with the $m$th column of $\mathrm{hodge}$; $D_m\circ\beta$ is a form $\sigma_m$ on $A$, equivariant as $b$ and $\eta$
are, of type $v-\kappa_m$, because $D_m$ shifts the Hodge filtration by $\kappa_m$. Hence the summand is a product of a value of a form of type $v-\kappa_m$ at $y$ and of a form of type $\kappa_m$ at $x$; by the gap rule (a) the first lies in $t^{c'(a,u)}B_{\rm dR}^+$ for the largest jump $u\le v-\kappa_m$ of $A$ and
the second in $t^{c(a,u')}B_{\rm dR}^+$ for the largest jump $u'\le\kappa_m$ of $L$; then $u+u'\le v$ and the product has order at least $c''(a,v)$.

(d) Fix $a$, a jump $u$ and a form $\mu$ of type $u$, and let $v=\mu(\varphi^{-a}x)$. As $g(v)-v\in t^{o_2(a,u)}B_{\rm dR}^+$ for all $g\in\Gamma'$, $v$ is congruent modulo $t^{o_2(a,u)}B_{\rm dR}^+$ to a constant $y$ of the fixed field $K'$ of $\Gamma'$ (\cref{thm:B-kisin}(g)). The constant lies in $B_{\rm dR}^+$, so $v\in t^{\min(o_2,0)}B_{\rm dR}^+$. If $o_1(a,u)>0$ and $o_2(a,u)>0$, then $y=v-(v-y)$ lies in $tB_{\rm dR}^+\cap K'=0$, so $v\in t^{o_2(a,u)}B_{\rm dR}^+$; if $o_2(a,u)\le0$, then $\min(o_2,0)=o_2$.

(e) Divisibility by $\delta$ is tested with crystalline forms: the values of such a form on $x\in\mathcal N$ lie in the ring $S_B$ of the chart up to a power $E^n$ (\cref{thm:B-kisin}(b)), and $g\in\Gamma'$ moves elements of $S_B$, times $E^{2n}$, by multiples of $\delta$, since $g$ fixes $\Lambda$ and
multiplies $z$ by $[\varepsilon]^m$; this gives $gx-x=\delta y$ with $y$ in the $A_{\inf}$-span of $\mathcal N$, and on $\mathcal N_{\rm loc}$ one clears the inverted $p_a$, which $g$ multiplies by units. As $\theta_a(\delta)\neq0$, $\delta$ is a unit of $B_{\rm dR}^+$ at every level, so the orders do
not change. Equivariance of the forms gives $\mu(\varphi^{-a}gx)=g\,\mu(\varphi^{-a}x)$, and $g$ preserves each $t^nB_{\rm dR}^+$.

(f) An invariant form $\mu$ on $Y$ with values in a $B_{\rm dR}^+$-module $W$ on $1\otimes Y$ extends to the extension: restricted to $\Gamma'$, $\mu$ sends the cocycle of $c$ to the coboundary of an element of $W$, since the cocycle is the coboundary of a period $v$ over $B_{\max}$ and the extension $\Lambda$ of $\mu$ to
$B_{\max}$ gives $\Lambda(v)$ congruent modulo $W$ to a constant; choosing these elements linearly in a basis of $C$ gives a linear $f\colon C\to W$, and $(y,c)\mapsto\mu(y)-f(c)$ is an invariant form on the extension with values in $W$ that restricts to $\mu$. Applied to the letter part of a form of type $u$ (with
$W=t^{-u}B_{\rm dR}^+$), this shows that the orders of a vector of $Y$ equal those of its image; membership in $\mathcal N^A_{\rm loc}$ and in $\mathcal N_{\rm loc}$ pass to $Y$ by projecting to the first factor and by the coordinate retraction (\cref{thm:B-kisin}(d)), which commutes with the
inclusion. The last claim follows, as the difference lies over $0$ and the orders of a difference are the minimum.
\end{proof}

\begin{lemma}[The depth step]\label{lem:depth-step}
Let $a\ge0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $n\ne0$ there are $g\in\Gamma'$, a unit $\omega$ of $A_{\inf}$ and $\upsilon,X\in A_{\inf}$ with $gp_a=\omega p_a$, $g\equiv1$ on $\mathfrak S$ modulo $p_a$, $\delta X=\omega^n-1$ and $\upsilon X\equiv p^{c_a(n)}$ modulo $p_a$.
\item There are $p^{c_a(0)}$ elements $t_l\in\Gamma'$ such that $g\sum_lt_ls\equiv\sum_lt_ls$ modulo $p_a$ for every $s\in\mathfrak S$ and $g\in\Gamma'$.
\item Let $x\in\mathcal N_{\rm loc}$ and let $\mu$ be a form with $\mu(\varphi^{-a}x)$ congruent modulo $t^nB_{\rm dR}^+$ to a constant $\gamma\in K'$. With the data of (a) for $n\ne0$, the value of $D_nx=p^{c_a(n)}x-\upsilon\delta^{-1}(gx-x)$ is congruent to $p^{c_a(n)}\gamma$ modulo
$t^{n+1}B_{\rm dR}^+$; with the data of (b) for $n=0$, the value of $D_0x=\sum_lt_lx$ is a constant modulo $tB_{\rm dR}^+$.
\item For a side $S$ and a step $(a,n)$ there is an operator $B$ of cost $c_a(n)$ such that, for every invariant form $\mu$ on the extension, if the values $\mu(\varphi^{-a}(gx-x))$ lie in $t^nB_{\rm dR}^+$ for all $g\in\Gamma'$, then those of $Bx$ lie in $t^{n+1}B_{\rm dR}^+$.
Operators of costs $e$, $e'$ compose to an operator of cost $e+e'$, and an operator of cost $e$ maps $\mathcal D_i(o)$ into itself.
\item For a finite set $I$ of steps there is an operator of cost $\sum_{(a,n)\in I}c_a(n)$ that maps $\mathcal D_i(o)$ into $\mathcal D_i(o')$ whenever $I$ contains every step $(a,n)$ with $o(a,u)\le n<o'(a,u)$ for a jump $u$ at $i.\mathrm{back}(a)$.
\item Consequently, if $x\in\mathcal P_i(c,e;o_1,o)$, $I$ is as in (e) and $e'\ge e+\sum_Ic_a(n)$, then $\mathcal P_i(c,e';\mathrm{imp}(o_1,o'),o')$ is not empty.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Take $g\in\Gamma'$ with $gz=[\varepsilon]^{p^a}z$, which the chart provides, and $\omega_0$ with $gE=\omega_0E$. Then $\omega=\varphi^a\omega_0$ satisfies $gp_a=\omega p_a$, as $\Gamma'$ commutes with $\varphi$, and $g\equiv1$ on $\mathfrak S$ modulo $p_a$, because $g$ fixes $\Lambda$ and $g(z)-z=([\varepsilon]^{p^a}-1)z$ with
$\theta_a([\varepsilon]^{p^a})=1$. As $\delta\mid\omega_0-1$ and $\delta\mid\varphi^a(\delta)$, $\delta$ divides $\omega^n-1$; write $\omega^n-1=\delta X$. The estimate of $\theta_a(X)$ has three factors. Taylor's formula at $z$ for a polynomial $F$ with $F(z)=EG$ and $\theta F'(z)\mid p^d$ (the different), divided by $E$,
gives $\theta(\omega_0-1)\mid p^{d+a}\theta(\delta)$. The lifting of the exponent, valid because $p\,\theta(r)\theta(z)\mid\theta(r)^p$ for every $r$ divisible by $\delta$ (as $(\theta\tau+1)^p=1$ gives $p\theta\tau\mid\theta\tau^p$), gives $\theta(\omega_0^{\abs n}-1)\mid p^{v_p(n)}\theta(\omega_0-1)$, and
$\omega_0^n-1$ and $\omega_0^{\abs n}-1$ are associated. Finally $\theta(\delta)\mid p^{2a}\theta_a(\delta)$. As $\theta_a(\omega^n-1)=\theta(\omega_0^n-1)$ and $\theta_a(\delta)\ne0$, cancelling gives $\theta_a(X)\mid p^{v_p(n)+d+3a}$, and $\upsilon$ lifts the quotient.

(b) Take $t_l\in\Gamma'$ multiplying $z$ by $[\varepsilon]^l$ for $l<p^{c_a(0)}$. Modulo $p_a$, that is after $\theta_a$, write $s=\sum_mw_mz^m$ with $w_m\in\Lambda$. The element $\zeta=\theta_a([\varepsilon])$ is a primitive $p^a$th root of unity, and $t_l$ multiplies $\theta_a(w_mz^m)$ by $\zeta^{ml}$; as $p^a$
divides $p^{c_a(0)}$, the sum over $l$ of $\zeta^{ml}$ vanishes unless $p^a\mid m$. For $p^a\mid m$, $z^m=\varphi^a(z^{m/p^a})$ has image $\theta(z)^{m/p^a}$, which $\Gamma'$ fixes; so $\Gamma'$ fixes the image of $\sum_lt_ls$.

(c) For $n\ne0$ put $y=\mu(\varphi^{-a}x)-\gamma\in t^nB_{\rm dR}^+$ and $w=\delta^{-1}(gx-x)$. The element $y$ lies in the field $\mathcal K_a$ of the chart (\cref{thm:B-kisin}(b)), and writing $y=\pi^ny_0$ with $\pi$ the image of $p_a$, $y_0\in B_{\rm dR}^+\cap\mathcal K_a$ is fixed by $g$ modulo $tB_{\rm dR}^+$, because
$g$ acts as the identity on $\mathfrak S$ modulo $p_a$; as $g\pi^n=\omega^n\pi^n$, $gy\equiv\varphi^{-a}(\omega^n)y$ modulo $t^{n+1}B_{\rm dR}^+$. Since $g$ fixes $\gamma$, $\varphi^{-a}(\delta)\mu(\varphi^{-a}w)=gy-y$, and $\delta X=\omega^n-1$ gives $\mu(\varphi^{-a}w)\equiv\varphi^{-a}(X)y$; with
$\upsilon X\equiv p^{c_a(n)}$ the value of $D_nx$ is $p^{c_a(n)}(\gamma+y)-\varphi^{-a}(\upsilon X)y\equiv p^{c_a(n)}\gamma$ modulo $t^{n+1}B_{\rm dR}^+$. For $n=0$, the value of $D_0x$ is $\sum_lt_l(\gamma+y)$ up to $t$, and by (b) applied to the elements of $\mathfrak S$ and of $\mathcal K_0$ that make up $y$ it is
fixed modulo $tB_{\rm dR}^+$ by $\Gamma'$, hence a constant modulo $t$ by the argument of \cref{lem:orders}(d). In both cases $D_nx=p^{c}x+\upsilon'\sum(t_l-1)\delta^{-1}x$ with $c=c_a(n)$.

(d) Let $B$ be $D_n$ followed by the coordinate retraction $\mathcal N^A_{\rm loc}\to\mathcal N_{\rm loc}$ of \cref{thm:B-kisin}(d), which keeps the values of forms modulo $t^{n+1}$ when they are constants of $\mathcal K_a$. The hypothesis says that the value at $x$ is invariant modulo $t^n$, hence a constant
modulo $t^n$ (\cref{thm:B-kisin}(g)); (c) makes the value of $D_nx$ a constant modulo $t^{n+1}$, the retraction keeps this, and so the values at $gBx-Bx$ lie in $t^{n+1}B_{\rm dR}^+$. If $x$ lies over a constant and has depth $o$, then $Bx-p^cx$ is the retraction of $\upsilon'\delta^{-1}\sum(t_l-1)x$: it lies over $0$, as $t_l$ fixes the constant
below $x$ and the projection commutes with the retraction, and by \cref{lem:orders}(e) it has orders $o$. Composition: $BA x-p^{e+e'}x=B(Ax)-p^{e'}Ax+p^{e'}(Ax-p^ex)$, and both terms lie in $\mathcal K_i(o)$, since $Ax$ is again deep for $o$ ($Ax-p^ex$ has orders $o$ and
is deep for $o$ by \cref{lem:orders}(e)).

(e) Induction on $I$: remove a step $(a,n)$ with $n$ largest, and lower $o'(a,u)$ from $n+1$ to $n$ on the lines $u$ where $o'(a,u)=n+1$; the remaining set covers the steps to the lowered depth (a step $(b,m+1)$ with $m+1<o'(b,u)$ in $I$ would contradict the choice of $n$). Compose the operator for the rest
with the operator $B$ of (d) for the step $(a,n)$, which raises the order on these lines from $n$ to $n+1$ and keeps the others.

(f) Apply the operator $A$ of (e) to $p^{s}x$, where $s=e'-e-\sum_Ic_a(n)$. As $p^sx$ is deep for $o$, $Ap^sx-p^{\sum c}p^sx$ lies in $\mathcal K_i(o)$; so $Ap^sx$ lies over $p^{e'}c$ and keeps the orders $o_1$ where $o_1\le o$, and has depth $o'$; \cref{lem:orders}(d) improves its orders
to $\mathrm{imp}(o_1,o')$.
\end{proof}

\begin{lemma}[The ideals $J^r_l(i)$]\label{lem:lift-ideal}
Let $S$ be a side and $i$ a letter.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $s\in J^r_l(i)$ if and only if, for some $t\in A_{\inf}$, $(s-rt)e_i(1\otimes c)$ lifts for every $c$ to an element of the extension with the standard orders of level $l$ at $i$; for $s\in\mathfrak S$ the witness $t$ and the lifts can be taken in $\mathfrak S$ and in $\mathcal N_{\rm loc}$. Always
$r\in J^r_l(i)$, and $J^r_l(i)$ grows with $r$.
\item (Nakayama.) If $p^c\in J^{p^{c+1}}_l(i)$, then $J^{p^{c+1}}_l(i)\subseteq J^0_l(i)$; in particular $p^\kappa\in J^{p^{\kappa+1}}_0(i)$ means that $p^\kappa$ kills the cokernel at $i$.
\item (Frobenius.) $\varphi^ls\in J^r_l(i^{p^l})$ if and only if $s\in J^r_0(i)$; in particular $p^cz^{pa}\in J^r_1(i^p)$ if and only if $p^cz^a\in J^r_0(i)$.
\item (Up a level.) If $s\in J^r_0(i)$ and the jumps at $i$ are at most $n$, then $sE^n\in J^r_1(i)$.
\item (Operators.) Let $f\in\mathfrak S$ lie in $J^r_l(i)$ and $g\in\Gamma'$. If $\delta(s+\beta f)=\alpha(gf-f)$ with $\alpha,\beta,s\in A_{\inf}$, then $s\in J^r_l(i)$; if $l=1$ and $\delta E(s+\beta f)=\alpha(gf-f)$, then $s\in J^r_1(i)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the definition: an element of the ideal is $rt$ plus an exact multiplier, and exact multipliers form an ideal because lifts can be multiplied and added. For $s\in\mathfrak S$, write $s=rt+s'$ and apply to the lift of $s'e_i(1\otimes c)$ the retraction induced by the $\mathfrak S$-linear coordinate
$\lambda_0\colon A_{\inf}\to\mathfrak S$ that is the identity on $\mathfrak S$; it sends $ax$ to $\lambda_0(a)x$ for $x\in\mathcal N_{\rm loc}$ and commutes with the projection to the trivial lattice, on which the action is trivial, and $\lambda_0(s')=s-r\lambda_0(t)$.

(b) The hypothesis puts the ideal $(p^c)$ inside $J^0_l(i)+(p)(p^c)$. As $p$ lies in the Jacobson radical of $A_{\inf}$, Nakayama's lemma for the finitely generated ideal $(p^c)$ modulo $J^0_l(i)$ gives $(p^c)\subseteq J^0_l(i)$, so $p^{c+1}$ lies there as well and the modulus can be dropped.

(c) $\varphi^l$ carries the part at the letter $i$ to the part at $i^{p^l}$ and the standard orders of level $0$ to those of level $l$ (\cref{lem:orders}(b)), and it fixes the constants up to the change of letter: $\varphi^le_i(1\otimes c)=e_{i^{p^l}}(1\otimes c)$. Hence substitute $\varphi^lt$ for the witness and
$\varphi^lx$ for each lift. Conversely an element of the standard orders of level $l$ at $i^{p^l}$ is $\varphi^l$ of an element of the Kisin module at $i$ (\cref{thm:B-kisin}(e)). The second claim is the first with $s=p^cz^a$, as $\varphi z=z^p$.

(d) Multiply the lifts by $E^n$. At the level $0$ the order $-u$ becomes $n-u\ge0$, which is the standard order of level $1$ there; at the levels $a\ge1$ the orders do not change, as $E$ is a unit there.

(e) Lift $(f-rt)e_i(1\otimes c)$ to some $x$. Since $g$ fixes the constant, $\alpha\delta^{-1}(gx-x)$ lies over $\alpha\delta^{-1}(gf-f-r(gt-t))e_i(1\otimes c)=(s+\beta f-r\alpha v)e_i(1\otimes c)$, with $gt-t=\delta v$ (\cref{lem:orders}(e) on $\mathfrak S$), and has the orders of $x$; subtracting $\beta x$ gives a
lift of $(s-r(\alpha v-\beta t))e_i(1\otimes c)$. For $l=1$, by \cref{lem:orders}(e) and the triviality of $g$ on $\mathfrak S$ modulo $E$, $gx-x$ has order at least $1$ at the level $0$ and $-u$ above (the standard orders of level $1$ allow one division by $E$); so $\delta^{-1}E^{-1}(gx-x)$ still has the standard
orders of level $1$.
\end{proof}

\begin{lemma}[Powers of $z$ and the cokernel]\label{lem:z-powers}
Let $S$ be a side, $i$ a letter, $r$ a modulus and $d$ the different bound.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $p^cz^n\in J^r_0(i)$ with $n\ge1$, then $p^{c+v_p(n)+1}z^{n-1}\in J^r_0(i)$; hence if $m\le n$ and $c+n+v_p(n!)\le\kappa+m+v_p(m!)$, then $p^\kappa z^m\in J^r_0(i)$.
\item If $p^cz^n\in J^r_1(i^p)$, $pa\le n$ and $c+v_p(n!)\le\kappa+v_p((pa)!)$, then $p^\kappa z^a\in J^r_0(i)$. If $p^cz^aE^n\in J^r_1(i)$, $c+dn+v_p(n!)\le b$ and $a+n\le\kappa$, then $p^bz^\kappa\in J^r_1(i)$.
\item If the jumps at $i^p$ are at most $\omega$ and $p^cz^n\in J^r_0(i^p)$, then $p^{c'}z^{\lfloor(n+\omega)/p\rfloor}\in J^r_0(i)$, where $c'=c+d\omega+v_p(\omega!)$.
\item For every $\kappa$ some power of $z$ lies in $J^{p^\kappa}_0(i)$ for every letter. If all jumps are at most $\omega$, there is $a$ with $(p-1)a\le e(\omega+\kappa)$ and $z^a\in J^{p^{\kappa+1}}_0(i)$ for every letter. In particular, if $e\omega\le p-2$, then $1$ kills every cokernel.
\item If $z^a\in J^r_0(j)$ for every letter and the jumps at the $J$ letters $i^{p^t}$, $1\le t\le J$, are at most $\omega$, then $p^cz^n\in J^r_0(i)$ for some $c\le J(d\omega+v_p(\omega!))$ and $n\le a/p^J+\omega/(p-1)$.
\item (Unramified charts.) If $k$ is unramified, $p\ge5$ and all jumps are at most $(p-3)(s+t)$, then $p^sE^t$ kills the cokernel at every letter.
\item (Weights.) Let the jumps be at most $\omega$ everywhere and at most $\omega'$ at the $J$ letters after $i$, and let $8e\le p^{J+1}$. If $\kappa\ge2Jd\omega'+(2J+4)\omega'/(p-1)+8e\omega/p^{J+1}$, then $p^\kappa$ kills the cokernel at $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Take $g\in\Gamma'$ with $gz=[\varepsilon]z$ and put $v=v_p(n)$. The chart provides $\alpha,\beta\in A_{\inf}$ with $\tau E(p^v+\beta z)=\alpha([\varepsilon]^n-1)$, and as $z$ divides $E-p$ this becomes an identity $\tau(p^{v+1}+z\beta')=\alpha([\varepsilon]^n-1)$;
multiplied by $p^cz^n$ it reads $\delta(p^{c+v+1}z^{n-1}+\beta'p^cz^n)=\alpha(g-1)(p^cz^n)$, and \cref{lem:lift-ideal}(e) applies. Iterating from $n$ down to $m$ costs $\sum_{m<j\le n}(v_p(j)+1)=n-m+v_p(n!)-v_p(m!)$.

(b) For the first claim induct from $n$ down to $pa$ at the level one: with $gz=[\varepsilon]z$, the identity $\tau E(p^{v_p(n+1)}+\beta z)=\alpha([\varepsilon]^{n+1}-1)$ of (a) and \cref{lem:lift-ideal}(e) for $l=1$ lower $z^{n+1}$ to $z^n$ at the cost $p^{v_p(n+1)}$, and $v_p((n+1)!)=v_p(n+1)+v_p(n!)$; then \cref{lem:lift-ideal}(c) passes from
$z^{pa}$ at the level one at $i^p$ to $z^a$ at the level $0$ at $i$. For the second claim one step trades a factor $E$ for a factor $z$: choose $g$ with $gE=\omega E$ and $\delta q=\omega^{n+1}-1$, $\upsilon q=p^{c_0(n+1)}+Eb_1$ (\cref{lem:depth-step}(a)); $g$ multiplies $z$ by $1+\tau Ev$, hence $z^a$
by $1+\tau Evb_2$, and the derivation by $g$ with multiplier $z\upsilon$ gives $\delta E(p^{c_0(n+1)}z\cdot p^cz^aE^n+\beta f)=\alpha(gf-f)$ for $f=p^cz^aE^{n+1}$, the terms in $b_2$ cancelling; the cost of a step is $v_p(n+1)+d$, and $\sum_{j\le n}(v_p(j)+d)=dn+v_p(n!)$.

(c) Multiply by $E^\omega$ to reach the level one (\cref{lem:lift-ideal}(d)), trade the $\omega$ factors $E$ for factors $z$ by (b), at the cost $d\omega+v_p(\omega!)$, and come down by Frobenius with the first claim of (b) from $z^{n+\omega}$ to $z^{pa}$, $a=\lfloor(n+\omega)/p\rfloor$, which costs nothing more: no multiple of $p$ lies in $(pa,n+\omega]$, so $v_p((n+\omega)!)=v_p((pa)!)$.

(d) By the frame theorem $\tau^h$ multiplies $A_{\inf}\otimes L$ into the $A_{\inf}$-span of $\mathcal N$, $h$ the jump bound, so $\tau^h e_i(1\otimes c)$ lifts to the letter part of $\tau^h(1\otimes(0,c))$; the ideals contain $p^\kappa$ and a power of $\tau$, and $z$ lies in the radical of $(p,\tau)$. For the second claim take the
least $a$ with $z^a$ in all the ideals modulo $p^{\kappa+1}$. As $z^e\in(E,p)$, write $z^e=uE+vp$; then $z^{a+e(\omega+\kappa)}=z^a(uE+vp)^{\omega+\kappa}$, and every monomial $E^{a'}p^{b'}$ with $a'+b'=\omega+\kappa$ has $a'\ge\omega$ or $b'\ge\kappa+1$, so the power lies in $J^{p^{\kappa+1}}_1(j)$
by \cref{lem:lift-ideal}(d). Coming down by Frobenius (\cref{lem:lift-ideal}(c)) gives $z^{\lfloor(a+e(\omega+\kappa))/p\rfloor}$ in all ideals of level $0$, and minimality gives $pa\le a+e(\omega+\kappa)$. If $e\omega\le p-2$, take $\kappa=0$: $(p-1)a\le e\omega<p-1$ forces $a=0$, and (b) of \cref{lem:lift-ideal}
drops the modulus $p$.

(e) Come back to $i^p$ from the $J-1$ letters after it by (c), and then to $i$ by one more step: each step costs at most $d\omega+v_p(\omega!)$ and divides the exponent by $p$ up to adding $\omega$, so the final exponent is at most $a/p^J+\omega(1/p+\dots+1/p^J)\le a/p^J+\omega/(p-1)$.

(f) Let $b$ be given by (d) for $\kappa=s+t$ and $\omega=(p-3)(s+t)$: $z^b$ lies in all ideals modulo $p^{s+t+1}$ and $(p-1)b\le(p-2)(s+t)$, as $e=1$. Legendre's formula $(p-1)v_p(b!)\le b$ gives $(p-2)(b+v_p(b!))\le(p-1)b\le(p-2)(s+t)$, so $b+v_p(b!)\le s+t$. By (a), lowering $z^{\max(b,m)}$ to $z^m$ costs at most $s+t-m$,
so $p^{s+t-m}z^m$ lies in the ideal modulo $p^{s+t+1}$ for every $m$; by Nakayama (\cref{lem:lift-ideal}(b)) the modulus can be dropped, and $p^s(z+p)^t=\sum_m\binom tmp^{s+t-m}z^m$ lies in $J^0_0(i)$.

(g) By (d) with this $\kappa$ there is $z^a$ in all ideals modulo $p^{\kappa+1}$ with $(p-1)a\le e(\omega+\kappa)$; by (e) some $p^cz^n$ with $c\le J(d\omega'+v_p(\omega'!))$ and $n\le a/p^J+\omega'/(p-1)$ lies in $J^{p^{\kappa+1}}_0(i)$. The arithmetic: $c+n+v_p(n!)\le J(d\omega'+\omega'/(p-1))+2n$ and
$a/p^J\le2e\omega/p^{J+1}+\kappa/4$, as $8e\le p^{J+1}$; the bound on $\kappa$ gives $c+n+v_p(n!)\le\kappa$. Then (a) removes the power of $z$, giving $p^\kappa\in J^{p^{\kappa+1}}_0(i)$, and Nakayama concludes.
\end{proof}

\begin{lemma}[One step on a line]\label{lem:one-step}
Let $L$ be a lattice over the chart, $o$ a system of orders, $i=l.\mathrm{back}(b)$ and $u$ a jump at $i$ with $o(b,u)<o(b,v)$ for the jumps $v<u$ at $i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Among elements $x_j$ with orders $o$ at $l$ there are at most $\mathrm{mult}_i(u)$ of them, $x_{s_1},\dots,x_{s_m}$, such that every $x_j$ is an $A_{\inf}$-combination of the $x_{s_k}$ modulo an element with orders $o$ raised by one at $(b,u)$.
\item Any $fn+1$ vectors of $W(\F_{p^f})^m$, $m\le n$, satisfy a $\Z_p$-linear relation in which one coefficient is $1$.
\item On an unramified chart, if $u$ has multiplicity at most $n$ at $i$, any $fn+1$ elements of $\mathcal N_{\rm loc}$ with orders $o$ at $l$ have a $\Z_p$-combination with one coefficient $1$ that is the sum of an element of $\mathcal N_{\rm loc}$ with all orders at the level $0$ raised by one and one
with the order at $(b,u)$ raised by one.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Modulo forms of type $u-1$, the forms of type $u$ at $i$ are spanned over $\bar\Q_p$ by $m\le\mathrm{mult}_i(u)$ of them, $\nu_1,\dots,\nu_m$ (\cref{thm:B-kisin}(c)); forms of type $u-1$ already have the larger orders, by the gap rule and the hypothesis $o(b,u)<o(b,v)$ for $v<u$. The leading terms
$t^{-o(b,u)}\nu_k(\varphi^{-b}x_j)$ form a matrix over $B_{\rm dR}^+$ with $m$ columns; by Auerbach's lemma applied to the column space of its image under $\theta$, which has a basis with integral entries whose coordinates are the entries at some rows $s_1,\dots,s_{m'}$, $m'\le m$, every row is modulo
$\ker\theta$ an $A_{\inf}$-combination of these rows. Then the leading terms of the $\nu_k$ cancel on $x_j-\sum_k\alpha_{jk}x_{s_k}$, which therefore has order $o(b,u)+1$ on the line $u$ at the level $b$.

(b) $W(\F_{p^f})^m$ is free of rank $fm\le fn$ over $\Z_p$, so $fn+1$ vectors satisfy a nontrivial relation; divide it by the coefficient of least valuation.

(c) By (a) each $x_j$ is $\sum_k\alpha_{jk}x_{s_k}$ plus an element with orders raised at $(b,u)$, and the retraction of \cref{thm:B-kisin}(d) replaces the $\alpha_{jk}$ by elements of $\mathfrak S$ keeping orders. On an unramified chart every element of $\mathfrak S$ is congruent modulo $E$ to a constant of $W(\F_{p^f})$:
$\alpha_{jk}=w_{jk}+Ey_{jk}$. By (b) the $fn+1$ vectors $(w_{jk})_k$ satisfy a relation $\sum_j\beta_jw_{jk}=0$ with some $\beta_{j_0}=1$; then $\sum_j\beta_jx_j=E\sum_{j,k}\beta_jy_{jk}x_{s_k}+(\text{an element with orders raised at }(b,u))$, and multiplication by $E$ raises all orders at the level
$0$ by one.
\end{proof}

\begin{lemma}[Cochains of a safe path]\label{lem:cup-cochain}
Let $P$ be a pairing modulo $p^m$ of two sides, $x,w$ over $p^{e_1}c$ and $x',w'$ over $p^{e_2}c'$, and $B(z)=p^{e_3}\psi(\mathrm{pr}_Yz,\cdot)$. Let $y$ satisfy $(\varphi-1)y=B(w)(\varphi x'-w')+B(x)(w'-x')$, and put, for $n$ in $\Z\times\Gamma$,
$f(n)=B(nx)(nx')-n\bigl(B(x)(x')-y\bigr)-B(x)(nx'-x')-y$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The $Y$-component of $nx$ is $n$ applied to the $Y$-component of $x$ plus the cocycle of the $\Gamma$-component of $n$ at the $C$-component of $nx$; the extended pairing commutes with $\Z\times\Gamma$.
\item If the four moves of a safe path from $(\varphi x,\varphi x')$ to $(x,x')$ through $w,w'$ are safe for $e_3$, then $(\varphi-1)f(g)$ lies in the image of $W(\mathfrak m^\flat)$ for $g\in\Gamma'$.
\item If moreover the moves by $hx'-x'$, $h\in\Gamma'$, are safe with $x$ at rest, $f(g)=1\otimes\kappa(g)$ up to a small element, and $p^e=p^{e_1+e_2+e_3}r$, then on $\Gamma'$ the cup product of the cocycles of $c$ and $c'$, times $p^e$, is $r$ times the coboundary of $\kappa$.
\item If the cup product of two crystalline cocycles is, on $\Gamma'$, the coboundary of a function vanishing near $1$, it is a continuous coboundary on $\Gamma$ in $\bar\Q_p^\times$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Both sides are additive in $x$; on a pure tensor this is the formula for the action on the extension $Y\times C$, $g(y,c)=(gy+a_c(g),c)$. The pairing is the $W(C^\flat)$-bilinear extension of an equivariant pairing into $\Z/p^m(1)$.

(b) As $g$ commutes with $\varphi$, the defining equation of $y$ rewrites the part of $(\varphi-1)f(g)$ that contains $y$: $(\varphi-1)(gy-y)=(g-1)\bigl(B(w)(\varphi x'-w')+B(x)(w'-x')\bigr)$. Inserting this and expanding by bilinearity, $(\varphi-1)f(g)$ becomes the signed sum
\begin{align*}&B(\varphi x-w)(g\varphi x'-\varphi x')+B(gw-w)(g(\varphi x'-w'))\\&\qquad+B(w-x)(gw'-w')+B(gx-x)(g(w'-x')),\end{align*}
up to terms in which a vector over $0$ is paired with a vector over $0$ and cancels; these are the pairings of the four safe moves, each in the image of $W(\mathfrak m^\flat)$.

(c) Expand the coboundary of $f$ on $\Gamma'$: by (a) it is $p^{e_1+e_2+e_3}\psi(a_c(g),ga_{c'}(h))$ plus $B(gx-x)(g(hx'-x'))$, which is small by hypothesis. Replace $f$ by the constants $1\otimes\kappa$; the error $\delta(g)=f(g)-1\otimes\kappa(g)$ is small, so $g\delta(h)-\delta(gh)+\delta(g)$ is small,
and the difference of the two expressions is a small constant of $W(C^\flat)\otimes\Z/p^m(1)$, hence $0$ (a constant in the image of $W(\mathfrak m^\flat)$ vanishes). Multiplying by $r$ gives the claim.

(d) Read the cup product $b$ in $\bar\Q_p^\times$ through $\Z/p^m(1)\to\mu_{p^m}$, a discrete $\Gamma$-module. Near $1$ the cocycle values are multiples of $p^m$, so $b$ is locally constant, and the function is locally constant as it vanishes near $1$. The class of $b$ restricts to zero on $\Gamma'$, so it is killed by the index
of $\Gamma'$ (corestriction), which is prime to $p$; it is also killed by $p^m$, so it vanishes.
\end{proof}

Together these lemmas give the tools of the walk.

\begin{proposition}[The pairing lemma and depth]\label{prop:pairing-lemma}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Pairing lemma.) Let $x,w$ lie over $p^{e_1}c$ and $x',w'$ over $p^{e_2}c'$. If the moves by $hx'-x'$, $h\in\Gamma'$, are safe with $x$ at rest, and four safe moves lead from $(\varphi x,\varphi x')$ by $w$, $w'$ to $(x,x')$, then for
$e\ge e_1+e_2+e_3$ the cup product of the cocycles of $c$ and $p^ec'$ is a coboundary.
\item (Depth lemma.) An operator $p^c+\upsilon\sum(t_l-1)/\delta$, $t_l\in\Gamma'$, $\delta=z\tau$, sends elements of depth $n$ at $\varphi^a(E)$ to elements whose value is constant modulo $t^{n+1}B_{\rm dR}^+$; the cost is
$c=v_p(n)+d+3a$, with $d=0$ if $e=1$ and $d=v_p(e)+1$ otherwise.
\item (Cokernels.) $p^\kappa E^s$ kills the cokernel at a letter (multiplies the letter part of $A_{\inf}\otimes C$ into the image of the standard module of level $0$ of the extension) with $r=0$; on an unramified chart with
$p\ge5$ this holds when the jumps are at most $(p-3)(s+t)$; and $z^a$ does with $r=p^{\kappa+1}$ when $(p-1)a\le e(\omega+\kappa)$ for jumps at most $\omega$.
\item (One step on a line.) On an unramified chart, any $fn+1$ elements with given orders at a letter have a $\Z_p$-combination with one coefficient $1$ that splits into a part with all orders at level $0$ raised and a part with the
order at one line raised.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $B$ and $f$ be as in \cref{lem:cup-cochain}, with $y$ a solution of $(\varphi-1)y=B(w)(\varphi x'-w')+B(x)(w'-x')$, which exists because $\varphi-1$ is surjective on $W(C^\flat)\otimes\Z/p^m$ ($C^\flat$ is algebraically closed). By \cref{lem:cup-cochain}(b), $(\varphi-1)f(g)$ is small for $g\in\Gamma'$; as the kernel
of $\varphi-1$ on $W(C^\flat)\otimes\Z/p^m$ modulo the small part is the image of $\Z/p^m$, $f(g)=1\otimes\kappa(g)$ up to a small element. With $p^e=p^{e_1+e_2+e_3}r$, \cref{lem:cup-cochain}(c) shows that on $\Gamma'$ the cup product of the cocycles of $c$ and $p^ec'$ is the coboundary of
$r\kappa$. Near $1$ the group fixes each element of $W(C^\flat)\otimes\Z/p^m(1)$ up to the small part, since the cyclotomic character is trivial modulo $p^m$ near $1$; the cocycle terms of $f$ there are multiples of $p^m$, which kills the target, so $f$ and hence $\kappa$ vanish near $1$. Then
\cref{lem:cup-cochain}(d) makes the cup product a continuous coboundary on $\Gamma$.

(b) is \cref{lem:depth-step}(a), (c) and (d): $c=c_a(n)$, and the operator is $D_n$ (or $D_0$), followed by the retraction.

(c) The first statement is the definition of $J^0_0(i)$ (\cref{lem:lift-ideal}); the bound for unramified charts is \cref{lem:z-powers}(f), and the bound $(p-1)a\le e(\omega+\kappa)$ with modulus $p^{\kappa+1}$ is \cref{lem:z-powers}(d).

(d) is \cref{lem:one-step}(c), with $n$ the multiplicity of the jump.
\end{proof}

\subsection{Walks and cuts}\label{ss:walks}
\lean{New.Lift.KummerChart.PairingSide.wittPairing_constantAt_and_extensionForm, New.Lift.KummerChart.PairingSide.antitone_shiftedOrders, New.Lift.KummerChart.PairingSide.z_mem_wittOfMaxIdeal, New.Lift.KummerChart.PairingSide.z_smul_map_mem_smallPart, New.Lift.KummerChart.PairingSide.SidePairing.isSafe_of_orders, New.Lift.KummerChart.PairingSide.SidePairing.isSafeMoveFst_of_orders, New.Lift.KummerChart.PairingSide.SidePairing.isSafeMoveSnd_of_orders, New.Lift.KummerChart.PairingSide.mem_letterPart_of_mem_pointsOver, New.Lift.KummerChart.PairingSide.eq_ite_add_one_of_isLeast_cut, New.Lift.KummerChart.PairingSide.liesOver_of_mem_pointsOver, New.Lift.KummerChart.PairingSide.liesOver_phi_pow_smul, New.Lift.KummerChart.PairingSide.projTrivial_sum_of_liesOver, New.Lift.KummerChart.PairingSide.mem_pointsOver_of_le, New.Lift.KummerChart.PairingSide.mem_pointsOver_of_exponent_le, New.Lift.KummerChart.PairingSide.mem_pointsOver_raisedOrdersAtZero_of_gap, New.Lift.KummerChart.PairingSide.mem_stopPoints_of_le, New.Lift.KummerChart.PairingSide.mem_stopPoints_of_mem_pointsOver, New.Lift.KummerChart.PairingSide.shiftedOrders_raisedOrdersAtZero_add_ruleBound, New.Lift.KummerChart.PairingSide.raisedOrdersAtZero_mono, New.Lift.KummerChart.PairingSide.antitone_raisedOrdersAtZero, New.Lift.KummerChart.PairingSide.SidePairing.isSafeMoveFst_of_killsCokernel, New.Lift.KummerChart.PairingSide.SidePairing.isSafeMoveSnd_of_killsCokernel, New.Lift.KummerChart.PairingSide.ruleBound_le_inf_add_shiftedOrders, New.Lift.KummerChart.PairingSide.ruleBound_zero_le_inf_add_standardDepth, New.Lift.KummerChart.PairingSide.SidePairing.exists_isSafePath_of_stop, New.Lift.KummerChart.PairingSide.SidePairing.isSafeMoveSnd_cocycle, New.Lift.KummerChart.PairingSide.isSafePath_refl, New.Lift.KummerChart.PairingSide.smul_sub_mem_letterPart, New.Lift.KummerChart.PairingSide.isSafeMoveFst_sum, New.Lift.KummerChart.PairingSide.isSafeMoveSnd_sum, New.Lift.KummerChart.PairingSide.SidePairing.isScaledCupCoboundary_of_isSafePath, New.Lift.KummerChart.PairingSide.SidePairing.isScaledCupCoboundary_of_stops, New.Lift.KummerChart.PairingSide.SidePairing.isScaledCupCoboundary_of_stops_at_all_letters, New.Lift.KummerChart.PairingSide.forall_mem_U_stepBack_of_lt_one, New.Lift.KummerChart.PairingSide.mem_stopPoints_of_down, New.Lift.KummerChart.PairingSide.ruleBound_zero_le_inf_add_plainDepth, New.Lift.KummerChart.PairingSide.SidePairing.isSafeMoveFst_of_neg_le_jumps, New.Lift.KummerChart.PairingSide.SidePairing.isSafeMoveSnd_of_up, New.Lift.KummerChart.PairingSide.mem_standardPoints_of_plainDepth, New.Lift.KummerChart.PairingSide.SidePairing.exists_mem_stopPoints_isSafeMoveSnd, New.Lift.KummerChart.PairingSide.SidePairing.exists_mem_stopPoints_isSafeMoveFst, New.Lift.KummerChart.PairingSide.low_or_far_of_fitsWindows, New.Lift.KummerChart.PairingSide.jump_le_of_fitsWindows, New.Lift.KummerChart.PairingSide.neg_le_jump_of_fitsWindows}
\lean{New.Lift.KummerChart.Letter.IsNearestCut, New.Lift.KummerChart.Letter.HasSignBefore, New.Lift.KummerChart.Letter.IsLongGap, New.Lift.KummerChart.Letter.HasThinSuccessors, New.Lift.KummerChart.Letter.hasThinSuccessors_stepBack_add, New.Lift.KummerChart.CutSizes, New.Lift.KummerChart.Letter.IsKillingCut.shift_eq_zero_or_lt, New.Lift.KummerChart.cutOrders, New.Lift.KummerChart.longGapDepth, New.Lift.KummerChart.Letter.windowSteps, New.Lift.KummerChart.CutSizes.sum_cost_windowSteps_le, New.Lift.FitsWindows.le_add, New.Lift.KummerChart.PairingSide.killsCokernel_zero_of_next_le, New.Lift.KummerChart.PairingSide.killsCokernel_of_isKillingCut, New.Lift.KummerChart.PairingSide.pointsOver_nonempty_of_sum_cost_le, New.Lift.KummerChart.PairingSide.pointsOver_cutOrders_nonempty, New.Lift.KummerChart.PairingSide.mem_pointsOver_plainDepth_of_cutOrders, New.Lift.KummerChart.PairingSide.pointsOver_longGapDepth_nonempty, New.Lift.KummerChart.PairingSide.ruleBound_le_inf_add_longGapDepth, New.Lift.KummerChart.PairingSide.exists_mem_pointsOver_ruleBound_le_of_isLongGap, New.Lift.KummerChart.PairingSide.SidePairing.exists_stop_of_isLongGap, New.Lift.KummerChart.PairingSide.SidePairing.exists_stop_of_hasSignBefore, New.Lift.KummerChart.PairingSide.SidePairing.jumps_le_of_fitsWindows, New.Lift.KummerChart.PairingSide.SidePairing.isScaledCupCoboundary_of_cut_windows, New.Lift.KummerChart.cutSizes_zero_shift, New.Lift.KummerChart.IsUnramified.eight_mul_e_le_sq, New.Lift.KummerChart.Letter.hasSignBefore_or_isLongGap, New.Lift.KummerChart.Letter.exists_hasThinSuccessors_stepBack, New.Lift.KummerChart.Letter.IsNearestCut.eq_zero_or_add_eq_of_hasThinSuccessors, New.Lift.KummerChart.PairingSide.SidePairing.isScaledCupCoboundary_sparse_thick, New.Lift.KummerChart.cutSizes_of_isUnramified, New.Lift.KummerChart.Letter.isLongGap_two_zero, New.Lift.KummerChart.Letter.letterFrob_stepBack_succ, New.Lift.KummerChart.Letter.cut_stepBack_one_or_two, New.Lift.KummerChart.Letter.IsNearestCut.hasSignBefore_or_isLongGap_of_two_sizes, New.Lift.KummerChart.PairingSide.SidePairing.isScaledCupCoboundary_any_pattern}
\lean{New.Lift.KummerChart.JumpLattice.shiftedStdOrders, New.Lift.KummerChart.JumpLattice.constantsModE, New.Lift.KummerChart.JumpLattice.mem_withOrders_shiftedStdOrders_of_le, New.Lift.KummerChart.JumpLattice.frobEUnit_zpow_smul_mem_withOrders_shiftedStdOrders, New.Lift.KummerChart.JumpLattice.shiftedStdOrders_zero, New.Lift.KummerChart.JumpLattice.wittFq_smul_mem_constantsModE, New.Lift.KummerChart.JumpLattice.Hom.wittMap_mem_constantsModE, New.Lift.KummerChart.JumpLattice.frobEUnit_zero_smul, New.Lift.KummerChart.JumpLattice.mem_withOrders_of_add_E_smul_mem, New.Lift.KummerChart.JumpLattice.mem_withOrders_of_expansion_mem, New.Lift.KummerChart.JumpLattice.letterProj_mem_constantsModE, New.Lift.KummerChart.exists_expansion_pow_E, New.Lift.KummerChart.JumpLattice.exists_taylor_expansion_of_mem_stdOrdersPart, New.Lift.KummerChart.JumpLattice.frobEUnit_zpow_natCast_smul, New.Lift.KummerChart.JumpLattice.exists_isMonicOfDegree_aeval_smul_mem, New.Lift.KummerChart.PairingSide.projTrivial_coeff_sub_mem_withOrders, New.Lift.KummerChart.PairingSide.exists_lift_pow_smul_of_killsCokernel_stepBack, New.Lift.KummerChart.PairingSide.exists_wittMap_sub_smul_constantAt_mem_of_long_gap, New.Lift.KummerChart.PairingSide.pointsOver_nonempty_of_long_gap}
\lean{New.Lift.KummerChart.PairingSide.sum_cost_le_of_noMultipleNear, New.Lift.KummerChart.PairingSide.mem_twoWindows_union_iff, New.Lift.KummerChart.PairingSide.pointsOver_nonempty_of_steps_level_zero, New.Lift.KummerChart.PairingSide.pointsOver_nonempty_of_noMultipleNear, New.Lift.KummerChart.PairingSide.pointsOver_nonempty_of_gap, New.Lift.KummerChart.PairingSide.SidePairing.isScaledCupCoboundary_of_gap, New.Lift.KummerChart.PairingSide.pointsOver_nonempty_of_near_steps, New.Lift.KummerChart.PairingSide.pointsOver_nonempty_of_fitsWindows, New.Lift.KummerChart.PairingSide.pointsOver_nonempty_of_jumps_nonpos, New.Lift.KummerChart.PairingSide.pointsOver_stopOrders_nonempty, New.Lift.KummerChart.PairingSide.SidePairing.isScaledCupCoboundary_of_jumps_nonpos, New.Lift.KummerChart.PairingSide.SidePairing.isScaledCupCoboundary_of_killsCokernel}
\lean{New.Lift.KummerChart.PairingSide.deepConstants, New.Lift.KummerChart.PairingSide.negativeWindowDepth, New.Lift.KummerChart.PairingSide.fewLowJumpsDepth, New.Lift.KummerChart.PairingSide.mem_locKisinPart_kerWithOrders_iff, New.Lift.KummerChart.PairingSide.mem_deepElements_iff_mem_range_and_invariantsMod, New.Lift.KummerChart.PairingSide.natCast_dvd_frobE_zero_pow_sub_frobE, New.Lift.KummerChart.PairingSide.exists_isOperatorOfCost_zero_mem_deepElements, New.Lift.KummerChart.PairingSide.exists_sub_mem_deepElements_of_smul_sub_mem, New.Lift.KummerChart.PairingSide.exists_isOperatorOfCost_mem_deepElements_raiseOrder, New.Lift.KummerChart.PairingSide.exists_sum_smul_sub_mem_deepElements, New.Lift.KummerChart.PairingSide.relLength_deepConstants_raiseOrder_le, New.Lift.KummerChart.PairingSide.sigma_Ico_raiseOrder, New.Lift.KummerChart.PairingSide.relLength_deepConstants_le_sum_cost, New.Lift.KummerChart.PairingSide.relLength_deepConstants_le, New.Lift.KummerChart.PairingSide.pointsOver_raisedOrdersAtZero_nonempty, New.Lift.KummerChart.PairingSide.pointsOver_raisedOrdersAtZero_nonempty_of_fitsWindows, New.Lift.KummerChart.PairingSide.pow_smul_constantAt_mem_deepConstants, New.Lift.KummerChart.PairingSide.relLength_deepConstants_add_one_le, New.Lift.KummerChart.PairingSide.relLength_constantAt_range_deepConstants_le, New.Lift.KummerChart.PairingSide.sum_cost_zero_eq_padicValNat_factorial, New.Lift.KummerChart.PairingSide.sum_cost_zero_le, New.Lift.KummerChart.PairingSide.sum_cost_zero_Ico_multiple_le, New.Lift.KummerChart.PairingSide.sum_cost_one_Ico_negativeWindowDepth_le, New.Lift.KummerChart.PairingSide.relLength_deepConstants_negativeWindowDepth_le, New.Lift.KummerChart.PairingSide.relLength_constantAt_deepConstants_le, New.Lift.KummerChart.PairingSide.tateDualSide_jump_near, New.Lift.KummerChart.PairingSide.tateDualSide_jump_le, New.Lift.KummerChart.PairingSide.improvedOrders_add_negativeWindowDepth_one_pos, New.Lift.KummerChart.PairingSide.isSafeMoveFst_of_negativeWindowDepth, New.Lift.KummerChart.PairingSide.relLength_iInf_comap_deepConstants_le, New.Lift.KummerChart.PairingSide.exists_relLength_le_and_isScaledCupCoboundary}
\lean{New.Lift.TameChart.conjForm_mem_crysForms, New.Lift.TameChart.sum_coeff_smul_conjForm_apply_eq_zero, New.Lift.TameChart.exists_z_smul_eq_sum_tameGen, New.Lift.TameChart.aeval_linearFrob_extensionLattice_eq_zero, New.Lift.TameChart.count_constantCoeff_aeval_tameMultiplier_pow_le, New.Lift.TameChart.aeval_tameMultiplier_pow_mul_mem_liftIdeal, New.Lift.TameChart.killsCokernel_of_isKilledBy, New.Lift.exists_normal_fixer_index_coprime, New.Lift.exists_chart_untilt_varpiFlat_eq, New.Lift.exists_inertia_smul_z_eq_teichmuller, New.Lift.fixesLambda_of_mem_inertiaGroup, New.Lift.exists_inertia_smul_z_eq_teichmuller_mul, New.Lift.pow_smul_z_eq_pow_mul, New.Lift.exists_coe_eq_of_pow_eq_p, New.Lift.exists_tameChart}

A walk moves two points, one of each side, from their Frobenius images at one letter to their own points at the next, one side at a time, so that every move is safe; \cref{prop:pairing-lemma}(a) then turns the walk into a scaled cup coboundary. A move is
certified safe by pairing it against a point of the Tate dual side, which exists as soon as the cokernel of that side is killed; the resulting \emph{rule} is a sum of orders.

\begin{lemma}[The rule]\label{lem:rule}
Let $P$ pair the sides $S$, $S'$ modulo $p^m$, and let $\hat S$ be its Tate dual side, with lattice $\Hom(Y\otimes Y',O(1))$ extended by $O$ through the cocycle of $P$ and jumps $0$ and $-u-u'-1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\nu$ be a point of $\hat S$ over $p^\kappa$ at $i.\mathrm{back}(l)$ with orders $o_\nu$ antitone in the jump, and let $w\in\mathcal K_i(o_w)$, $y\in\mathcal K_i(o_y)$ lie in the two extensions. If $\mathrm{sh}^0_l(o_\nu)(a,-u-u'-1)+o_w(a,u)+o_y(a,u')>0$ for all levels $a$ and jumps $u$ of $S$,
$u'$ of $S'$ at $i.\mathrm{back}(a)$, then $(\delta w,y)$ and $(w,\delta y)$ are safe for $\kappa$.
\item With $\nu$ as in (a), let $w\in\mathcal K_i(o_w)$ and $x'$ a point of $S'$ at $i$ of depth $d'$. If $\mathrm{sh}^0_l(o_\nu)(a,-u-u'-1)+o_w(a,u)+d'(a,u')>0$ at all jumps, the move by $w$ with $x'$ at rest is safe; symmetrically for the second side.
\item (The rule.) If $p^\kappa E^t$ kills the cokernel of $\hat S$ at $i.\mathrm{back}(l)$, $y\in\mathcal K_i(o)$ and $x'$ has depth $d'$ at $i$, and $\mathrm{rb}_{l,t}(a,u+u')\le o(a,u)+d'(a,u')$ at all jumps, then the move by $y$ with $x'$ at rest is safe for $\kappa$; symmetrically.
\item (Letters.) Vectors of the two extensions at distinct letters are orthogonal under $P$. Hence pairs, moves and paths that are safe letter by letter are safe for the sums over the letters.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:orders}(f), $w$ and $y$ are images of vectors of $Y$ and $Y'$ with the same orders, and $\varphi^l\nu$ lies over $p^\kappa$ at $i$ with orders $\mathrm{sh}^0_l(o_\nu)$ (\cref{lem:orders}(b)). By \cref{lem:orders}(c) applied to $Y\times Y'\to Y\otimes Y'$, $w\otimes y$ has orders
$o_w(a,u)+o_y(a,u')$ on the jump $v$ for $u+u'\le v$; pairing it with $\varphi^l\nu$ by the extension form $(\lambda,o)\mapsto p^m\lambda+o\psi$, which is equivariant, gives an element $\xi$ of $O(1)_{\rm amb}$, whose only jump is $-1$. Again by \cref{lem:orders}(c), with the jump $v$ of $\hat S$ satisfying
$-v-1\le-u-u'-1$ and the antitonicity of $o_\nu$, $\xi$ has order at least $1=\mathrm{std}_0(a,-1)$ at every level: $\xi$ has the standard orders of level $0$. As $\Gamma$ acts on $O(1)$ through the cyclotomic character, whose only jump is $-1$, the frame theorem gives $\tau\xi\in A_{\inf}\otimes O(1)$
(\cref{thm:B-kisin}(a)). Reduced modulo $p^m$ through the linear map $O\to\Z_p$ of $P$, the term $p^m\lambda$ disappears, and $\xi$ becomes the pairing of $w$ with $y$ multiplied by the projection of $\varphi^l\nu$ to $W(C^\flat)\otimes O$, which is $p^\kappa e_i$; as $w$ lies at $i$, this is
$p^\kappa\psi(w,y)$. Finally $z$ lies in $W(\mathfrak m^\flat)$, so $z\tau$ times the $A_{\inf}$-span of $O(1)$ reduces into the image of $W(\mathfrak m^\flat)$: $\delta p^\kappa\psi(w,y)$ is small, which is both claims.

(b) For $g\in\Gamma'$, $\delta^{-1}(gx'-x')\in\mathcal K_i(d')$ (\cref{lem:orders}(e)), and $gx'-x'=\delta\cdot\delta^{-1}(gx'-x')$; apply the second claim of (a). For the second side the pairs are $(gx-x,gy')=(\delta\cdot\delta^{-1}(gx-x),gy')$, and $gy'$ has the orders of $y'$; apply the first claim.

(c) Lift $p^\kappa E^t$ times the constant $1$ of $\hat S$ at $i.\mathrm{back}(l)$ to the extension and divide by $E^t$: this is a point $\nu$ over $p^\kappa$ with orders and depth $\varrho_{-t}$, which are antitone in the jump. For all $l,t,a,u,u'$ one has the identity
$\mathrm{sh}^0_l(\varrho_{-t})(a,-u-u'-1)+\mathrm{rb}_{l,t}(a,u+u')=1$: at the levels below, at and above $l$ the first term is $0$, $t+u+u'+1$, $u+u'+1$ and the second $1$, $t-u-u'$, $-u-u'$. Hence the hypothesis gives the positivity of (b).

(d) The root of unity $\zeta$ of $O$ acts at a letter by its Teichm\"uller lift, and the pairing is balanced for multiplication by $\zeta$; for $w$ at $j$ and $y$ at $i\ne j$ this gives $([j]-[i])\psi(w,y)=0$, and $[j]-[i]$ is a unit of $\mathfrak S$, as the letters are distinct in $\F_{p^f}$. Hence the
pairing of the sums is the sum of the pairings at each letter, and the image of $W(\mathfrak m^\flat)$ is a group. For moves one also uses that $g\in\Gamma'$ preserves letters.
\end{proof}

\begin{lemma}[The walk]\label{lem:walk}
Let $P$ pair $S$ and $S'$, let some letters be \emph{cuts}, and let the last cut before each letter $i$ lie $l(i)\ge1$ steps back. At each cut $i$ let $p^\kappa E^{t(i)}$ kill the cokernel of $\hat S$, let $x(i)$, $x'(i)$ be standard points
$\mathcal P^{\rm st}_i(c,e;t(i),\eta,l(i))$, $\mathcal P^{\rm st}_i(c',e';t(i),\eta,l(i))$, and let one side have a stop at $i$: a point $q\in\mathcal P^{\rm stop}_i(c,e;\eta,l(i))$ at which the move of the second side by $\varphi^{l(i)}x'(i.\mathrm{back}(l(i)))-x'(i)$ is safe, or symmetrically.
\begin{enumerate}[label=\textup{(\alph*)}]
\item At a cut $i$ with predecessor $l$ steps back and the cut before that $l_0$ steps further back, four safe moves lead from $(\varphi^lx_0,\varphi^lx'_0)$ to $(x,x')$, with $x_0,x'_0$ the standard points at $i.\mathrm{back}(l)$.
\item For standard points $x$, $x'$ at the letter $d$ steps before $i$ and $g\in\Gamma'$, the move of the second side by $g\varphi^dx'-\varphi^dx'$ is safe with $\varphi^dx$ at rest.
\item For $N\ge e+e'+\kappa$ the cup product of the cocycles of $c$ and $p^Nc'$ is a continuous coboundary.
\item In particular, if every letter is a cut and $t(i)=t$, $l(i)=1$, (c) holds as soon as each letter has a stop.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:orders}(b) $\varphi^lx_0$ has orders $\mathrm{sh}^0_l(\varrho_{-\eta})$ and depth $\mathrm{sh}^1_l(\mathrm{sd}_{t_0,\eta,l_0})$, and likewise $\varphi^lx'_0$. Suppose the first side has the stop $q$. The path is $(\varphi^lx_0,\varphi^lx'_0)\to(q,\varphi^lx'_0)\to(q,x')\to(x,x')$, the last move being zero.
\emph{First move}: $\varphi^lx_0-q$ lies over $0$ with orders $\min(\mathrm{sh}^0_l(\varrho_{-\eta}),\mathrm{so}_{\eta,l})$, and $\varphi^lx'_0$ rests with depth $\mathrm{sh}^1_l(\mathrm{sd}_{t_0,\eta,l_0})$; the rule for $l$ and $t_0$ holds (\cref{lem:rule}(c)), as $p^\kappa E^{t_0}$ kills the cokernel at $i.\mathrm{back}(l)$:
below $l$ the orders are $\min(0,\max(0,-u-\eta))=0$ and the depth $1$, which add up to $1$; at the level $l$ the orders are $\min(-\eta-u,-u)=-\eta-u$ and the depth $-v+t_0+\eta$ (as $l_0>0$), which add up to $t_0-u-v$; above, $-u$ and at least $-v$. \emph{Second move}: the hypothesis. \emph{Third move}: $q-x$ has orders
$\min(\mathrm{so}_{\eta,l},\varrho_{-\eta})$ and $x'$ rests with depth $\mathrm{sd}_{t,\eta,l}$; the rule for $0$ and $t$ holds, as $p^\kappa E^t$ kills the cokernel at $i$: at the level $0$ the orders are $\min(\max(0,-u-\eta),-u-\eta)=-u-\eta$ and the depth $-v+t+\eta$; at the levels $0<a<l$ the orders
are at least $-u-\eta$ and the depth is $-v+\eta$; above, $-u$ and $-v$; in each case the sum is at least $\mathrm{rb}_{0,t}$. If the second side has the stop the argument is symmetric.

(b) By \cref{lem:orders}(b) $\varphi^dx'$ has depth $\mathrm{sh}^1_d(\mathrm{sd}_{t,\eta,l})$, so the move $g\varphi^dx'-\varphi^dx'$ lies over $0$ with these orders, and $\varphi^dx$ rests with the same depth; with $p^\kappa E^t$ killing the cokernel of $\hat S$ at the cut $i.\mathrm{back}(d)$, the rule for $d$ and $t$ holds, since below $d$ the sum is $2\ge1$, at $d$ it is
$-u-u'+2t+2\eta[l>0]\ge t-u-u'$, and above it is at least $-u-u'$.

(c) For a letter $i$ let $d(i)=0$ if $i$ is a cut and $d(i)=l(i)$ otherwise, so that $i.\mathrm{back}(d(i))$ is always a cut, and put $\tilde x(i)=\varphi^{d(i)}x(i.\mathrm{back}(d(i)))$, $\tilde x'(i)$ likewise. These lie over $p^ec$, $p^{e'}c'$ at $i$ (\cref{lem:orders}(b)). The minimality of $l$ gives $l(i)=d(i.\mathrm{back}(1))+1$, and as $\varphi$ sends
the letter $i.\mathrm{back}(1)$ to $i$,
\[\varphi\sum_i\tilde x(i)=\sum_i\varphi^{l(i)}x(i.\mathrm{back}(l(i))),\]
the sum of the Frobenius images with the last cut \emph{strictly} before each letter. At a letter that is not a cut both terms are $\tilde x(i)$, and the path that stays there is safe, its moves being zero; at a cut, (a) gives a safe path from $\varphi^{l(i)}x(i.\mathrm{back}(l(i)))$ to $x(i)$. By (b) the cocycle moves are
safe. Summing over the letters (\cref{lem:rule}(d)) gives the hypotheses of \cref{prop:pairing-lemma}(a) for $\sum_i\tilde x(i)$, $\sum_i\tilde x'(i)$, which lie over $p^ec$ and $p^{e'}c'$ because the letter parts of the constants add up to the constants.

(d) is (c) with $d\equiv0$.
\end{proof}

\begin{lemma}[Plain cuts]\label{lem:plain-cuts}
Let $0<l$ and let $i$ be a letter.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Down.) If the jumps of $S$ at the $l$ letters up to $i$ are at most $\eta$, every standard point $\mathcal P^{\rm st}_i(c,e;t,\eta,l)$ is a stop $\mathcal P^{\rm stop}_i(c,e;\eta,l)$.
\item (Up.) If the jumps of $S$ at $i.\mathrm{back}(a)$, $a<l$, are at least $-\eta$, $x_0\in\mathcal P_{i.\mathrm{back}(l)}(c,e;\varrho_{-\eta_0},\cdot)$, $x\in\mathcal P_i(c,e;\varrho_{-\eta},\cdot)$, $p^\kappa E^t$ kills the cokernel of $\hat S$ at $i$, and $q'$ is a point of $S'$ at $i$ of depth $\mathrm{pd}_{t,\eta,l,\eta_0}$, then the
move by $\varphi^lx_0-x$ with $q'$ at rest is safe; symmetrically for the second side.
\item A point of depth $\mathrm{pd}_{t,\eta,l,\eta_0}$ and orders $\varrho_{-\eta}$ is standard.
\item (Plain cut.) If at the $l$ letters up to $i$ the jumps of $S$ are at most $\eta$ and those of $S'$ at least $-\eta$, and $x\in\mathcal P_i(c,e;\varrho_{-\eta},\mathrm{pd}_{t,\eta,l,\eta_0})$, then $x$ is a stop of $S$ at which the move of $S'$ by $\varphi^lx'_0-x'$ is safe, for any $x'_0$, $x'$ with poles of order at
most $\eta_0$, $\eta$; symmetrically.
\item (Windows.) A jump in the windows $[-\eta,\eta]\cup\sigma[\beta,\beta+V]$ is low, lies in $[\beta,\beta+V]$, or its negative does. The side is down (jumps $\le\eta$) where $\sigma=-1$ or $\beta+V\le\eta$, and up (jumps $\ge-\eta$) where $\sigma=1$ or $\beta+V\le\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:orders}(d) the point has orders $\mathrm{imp}(\varrho_{-\eta},\mathrm{sd}_{t,\eta,l})$. Below $l$ the depth is $-u+t[a=0]+\eta\ge0$, as $u\le\eta$; if $\varrho_{-\eta}(a,u)>0$ the improved order is this depth, which is at least $\max(0,-u-\eta)$, and otherwise it is $0$ and $-u-\eta\le\varrho_{-\eta}(a,u)\le0$. From $l$
on the improved order is $-u$. Hence the orders are at least $\mathrm{so}_{\eta,l}$, and a point with orders $\mathrm{so}_{\eta,l}$ is also of depth $\mathrm{so}_{\eta,l}$, since $g$ preserves orders.

(b) The move lies over $0$ (\cref{lem:orders}(f)) with orders $\min(\mathrm{sh}^0_l(\varrho_{-\eta_0}),\varrho_{-\eta})$; apply the rule for $0$ and $t$ (\cref{lem:rule}(c)). At the level $0$ the orders are $\min(0,-\eta-u)=-\eta-u$, as $u\ge-\eta$, and the depth is $-v+t+\eta$; at $0<a<l$ the orders are $\min(0,-u)\ge-u-\eta$ and the depth
$-v+\eta$; at $a=l$ the orders are $-\eta_0-u$ and the depth $-v+\eta_0$; above, $-u$ and $-v$. In each case the sum is at least $\mathrm{rb}_{0,t}(a,u+v)$.

(c) $\mathrm{pd}_{t,\eta,l,\eta_0}\ge\mathrm{sd}_{t,\eta,l}$.

(d) By (c) and (a) $x$ is a stop, and by the symmetric form of (b) for $S'$, which is up, the move is safe with $x$ at rest.

(e) Immediate from the definition; for instance where $\sigma=-1$ a jump is in $[-\eta,\eta]$ or in $-[\beta,\beta+V]$, hence at most $\eta$.
\end{proof}

The walk needs a stop at each cut. Between two cuts the sides may change roles (which one is down); a cut is \emph{plain} if no change occurs, and otherwise the walk needs a \emph{long gap}: a letter whose far window starts so far out that the
pole of a point there can be removed by an expansion in powers of $E$ (\cref{lem:long-gap}). The following definitions describe the cuts.

\begin{definition}[Cuts]\label{def:cuts}
Let $\varepsilon(i)=\pm1$ be signs, $\beta(i)$ the starts of the far windows of width $V$, $s(i)$ the \emph{shifts} (the pole order allowed at a cut), and $W$, $J$, $G$, $s_0$, $\kappa$, $X$, $\delta$, $b$, $n$ natural numbers.
\begin{enumerate}[label=\textup{(C\arabic*)}]
\item $i.\mathrm{back}(l)$ is the \emph{nearest cut} before $i$ if $l>0$, it is a cut, and no letter strictly between is one. It has \emph{sign $\rho$ before $i$} if each of the $l$ letters $i.\mathrm{back}(a)$, $a<l$, has $\varepsilon=\rho$ or $\beta+V\le\eta$.
\item There is a \emph{long gap} with pivot $i.\mathrm{back}(t)$ if the chart is unramified, $p\ge5$, $s(i.\mathrm{back}(l))=0$, $t+J+1=l$, $s_0+\omega\sum_{a\le J}p^a<\beta(i.\mathrm{back}(t))$, every other letter $a<l$ has $\varepsilon\ne\varepsilon(i.\mathrm{back}(t))$ or $\beta+V\le\eta$, $\eta\le\omega$, and the far windows of the letters
$t<a<l$ end at or below $\omega$.
\item A letter has \emph{thin successors} for a property $T$ if none of the $J$ letters after it has $T$.
\item A \emph{killing cut} is a letter with $s(i)=0$ whose $J$ successors have $\beta+W\le G$, or, on an unramified chart with $p\ge5$, a letter with $s_0-\kappa\le s(i)<\beta(i)$.
\item The \emph{size conditions} are $n+\lfloor\log_p2b\rfloor+(J+1+d)W+dG\le X$, $12((J+1)X+\delta)<\kappa$, $e\cdot2b\le p^{J+1}\delta$, $8e\le p^{J+1}$, $\beta(i)+s(i)+W\le2b$, $G\le(p-1)n$, and $\beta(i)+W\le(p-3)s_0$ if $p\ge5$.
\item The \emph{cut orders} are $\mathrm{co}_{s,\eta,l}=\mathrm{imp}(\varrho_{-s},\mathrm{sd}_{s,\eta,l+1})$, and the \emph{long gap depth} is $\mathrm{lg}_{l,t,r}(a,u)=r$ for $a=t$, $1$ for other $a<l$, and $-u$ for $a\ge l$. The \emph{window steps} at $i$ are the pairs $(a,m)$ with $a<2J+2$ and $m$ within $s(i)[a=0]+W$ of $0$ or of
$\mp\beta(i.\mathrm{back}(a))$.
\end{enumerate}
\end{definition}

\begin{lemma}[Cuts and their points]\label{lem:cut-points}
Assume the size conditions, $\eta\ge1$, $V+4\eta\le W$ and $s(i)+W\le pn$, and let the jumps of $S$ lie in $[-\eta,\eta]\cup\sigma(j)[\beta(j),\beta(j)+V]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $W\ge4$ and $s(i)=0$ or $d=0$, then $\kappa+4\delta+\sum c_a(m)\le25\kappa$, the sum over the window steps at $i$.
\item If the jumps are at most $\beta+W$ and $\beta+W\le G$ at the $J$ letters after $i$, then $p^\kappa$ kills the cokernel at $i$. At every killing cut, $p^\kappa E^{s(i)}$ kills the cokernel.
\item At a killing cut $i$ whose nearest cut before is $l\le2J+1$ steps back, there is a point over $p^{25\kappa}c$ with orders $\mathrm{co}_{s(i),\eta,l}$ and depth $\mathrm{sd}_{s(i),\eta,l+1}$; such a point has orders $\varrho_{-\eta}$ and depth $\mathrm{pd}_{s(i),\eta,l,\eta}$, so it is a standard point.
\item (Long gap stop.) Let the nearest cut $i.\mathrm{back}(l)$, $l\le2J+1$, be a killing cut followed by a long gap with pivot $i.\mathrm{back}(t)$ where $\sigma=-1$, and let the jumps at the other letters $a<l$ be at least $-\eta$. Then there is a point over $p^{25\kappa}c$ with orders $\mathrm{so}_{\eta,l}$ and depth
$\mathrm{lg}_{l,t,2b}$.
\item For $t<l$, $r>0$, $u\le\eta$ at $t\ne a<l$ and $u<\eta+r$ at $a=t$, the orders $\min(\mathrm{co}_{s,\eta,l},\mathrm{sh}^0_l(\mathrm{co}_{0,\eta,l_0}))$ at $u$ and the depth $\mathrm{lg}_{l,t,r}$ at any $v$ add up to at least $\mathrm{rb}_{l,0}(a,u+v)$.
\item If the jumps of two paired sides at $i$ lie in $[-\eta,\eta]$ and in opposite far windows $\mp\varepsilon(i)[\beta(i),\beta(i)+V]$, then the jumps of the two sides and of $\hat S$ at $i$ are at most $\beta(i)+W$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At a level $a<2J+2$ the window steps are the integers within $r+W$ of $0$ or of $\mp\beta$, where $r=s(i)[a=0]$, and $r+W\le pn$ and $\beta+r+W\le2b$. Counting the multiples of $p^{j+1}$ in each window, $j<\log_p2b$, the valuations of the integers within $n'$ of $c$ add up to at most $4m+\lfloor\log_pH\rfloor$ when
$n'\le pm$ and $\abs c+n'\le H$; hence the costs of the steps at the level $a$ add up to at most $8n+2\lfloor\log_p2b\rfloor+(4(r+W)+2)(d+3a)$. At $a=0$ either $r=0$ or $d=0$, and for $a\ge1$, $r=0$; with $W\ge4$, $a\le2J+1$ and the first size condition this is at most $30X$. Hence the sum is at most
$(2J+2)30X$, and $\kappa+4\delta+60(J+1)X\le25\kappa$ as $\kappa>12((J+1)X+\delta)$.

(b) All jumps are at most $\beta+W\le2b$, and those at the $J$ letters after $i$ at most $G$. By \cref{lem:z-powers}(g) with $\omega=2b$ and $\omega'=G$ it suffices that $\kappa\ge2JdG+(2J+4)G/(p-1)+8e\cdot2b/p^{J+1}$; the size conditions give $dG\le X$, $G/(p-1)\le n\le X$ and $e\cdot2b/p^{J+1}\le\delta$, so
the right side is at most $(4J+4)X+8\delta<\kappa$. At a killing cut of the first kind this applies with $s(i)=0$. At one of the second kind the chart is unramified, $p\ge5$ and all jumps are at most $\beta+W\le(p-3)s_0\le(p-3)(\kappa+s(i))$, and \cref{lem:z-powers}(f) gives $p^\kappa E^{s(i)}$.

(c) By (b) and the lift-and-divide argument of \cref{lem:rule}(c) there is a point over $p^\kappa c$ with orders and depth $\varrho_{-s(i)}$. The steps from this depth to $\mathrm{sd}_{s(i),\eta,l+1}$ are, on the line $u$, the $m$ with $-s(i)-u\le m<-u+s(i)+\eta$ at the level $0$ and $-u\le m<-u+\eta$ at the levels $1\le a\le l$; as $u$ is
within $\eta$ of $0$ or within $V$ of $\pm\beta$, they are within $s(i)[a=0]+\eta+\max(\eta,V)\le s(i)[a=0]+W$ of $0$ or of $\mp\beta$, and $l\le2J+1$: they are window steps. At a killing cut, $s(i)=0$ or $d=0$ (in the second kind the chart is unramified). By \cref{lem:depth-step}(f) and (a) there is the point
with orders $\mathrm{co}$ and depth $\mathrm{sd}$ over $p^{25\kappa}c$. Its pole has order at most $\eta$: no jump at $i$ lies in $[-s(i),-\eta)$, since a jump below $-\eta$ lies in $-[\beta,\beta+V]$ and $s(i)<\beta(i)$ or $s(i)=0$; so a line $u<-s(i)$ has the positive order $-s(i)-u$, which improves to the depth
$-u+s(i)+\eta\ge-u$, and a line $u\ge-\eta$ has order at least $\min(\mathrm{sd},0)\ge-\eta-u$. Finally $\mathrm{sd}_{s,\eta,l+1}=\mathrm{pd}_{s,\eta,l,\eta}$, and (c) of \cref{lem:plain-cuts} applies.

(d) Write $l=t+J+1$. By (b), $p^\kappa$ kills the cokernel at the cut $i.\mathrm{back}(l)$, which lies $J+1$ steps before the pivot and has shift $0$; and $E^{s_0}$ kills it at the pivot, by \cref{lem:z-powers}(f), as all jumps are at most $(p-3)s_0$. The jumps at the $J+1$ letters up to the pivot are at most $\omega$: at the pivot
$\sigma=-1$ makes them at most $\eta\le\omega$, and at the others the far windows end at or below $\omega$. Put $N=s_0+\omega\sum_{a\le J}p^a<\beta(i.\mathrm{back}(t))$ and $A=2b$, so $A\le p^{J+1}\delta$ ($e=1$) and $3\le p^{J+1}$. \Cref{lem:long-gap}(e) gives a point $x$ at the pivot over $p^{\kappa+4\delta}c$
with the standard orders of level $J+1$, raised by $2b$ at $E$ on the lines $u<-N$, and of depth the standard orders raised by $2b$ at $E$ everywhere. Carry it to $i$ by $\varphi^t$ (\cref{lem:orders}(b)): its orders become $0$ below $t$, at $t$ the value $2b$ on the lines $u<-N$ and $0$ on the others, $0$ for
$t<a<l$, and $-u$ from $l$ on; its depth becomes $1$ below $t$, $2b$ at $t$, $0$ for $t<a<l$ and $-u$ from $l$ on. Raise the depth from $0$ to $1$ at the levels $t<a<l$: the steps $(a,0)$ are window steps, so by (a) and \cref{lem:depth-step}(f) this gives a point over $p^{25\kappa}c$ with
depth $\mathrm{lg}_{l,t,2b}$. Its orders are at least $\mathrm{so}_{\eta,l}$: at the levels $a\ne t$ below $l$ the jumps are at least $-\eta$, so $\mathrm{so}=0$; at the pivot a jump is in $[-\eta,\eta]$, where $\mathrm{so}=0$, or in $-[\beta,\beta+V]$, where $u\le-\beta<-N$ and the order $2b\ge\beta+V\ge-u-\eta$.

(e) Below $l$ and off $t$, both cut orders are at least $0$, as $u\le\eta$ makes the depth $-u+s[a=0]+\eta$ nonnegative, so the minimum is $0$ and the depth $1$ gives the sum $1$. At $a=t$ the orders are at least $\min(-u+\eta,0)>-r$, so with the depth $r$ the sum is at least $1$. At $a=l$ the shifted cut
orders are those of $\mathrm{co}_{0,\eta,l_0}$ at the level $0$, at least $-u$, and $\mathrm{co}_{s,\eta,l}(l,u)\ge-u$; with the depth $-v$ the sum is at least $-(u+v)$; above $l$ likewise.

(f) A jump of a side is at most $\eta$ or $\beta+V$. The jumps of $\hat S$ are $0$ and $-(u+u')-1$; as the far windows have opposite signs, $u$ and $u'$ are not both below $-\eta$, and neither is below $-(\beta+V)$; so $-(u+u')-1\le\beta+V+\eta\le\beta+W$.
\end{proof}

\begin{lemma}[Stops at cuts]\label{lem:stops}
Let $P$ pair sides whose jumps lie in $[-\eta,\eta]$ and in opposite far windows $\mp\varepsilon(j)[\beta(j),\beta(j)+V]$, and let $i.\mathrm{back}(l)$ be the nearest cut before $i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $i.\mathrm{back}(l)$ has sign $\rho$ before $i$, the points have poles of order at most $\eta$, and $x$, $x'$ at $i$ have depth $\mathrm{pd}_{s,\eta,l,\eta}$, and $p^\kappa E^s$ kills the cokernel of $\hat S$ at $i$, then one side has a stop at which the other moves safely from $\varphi^l$ of its point at the cut
to its point at $i$.
\item If the cut has shift $0$, is followed by a long gap, and $p^\kappa$ kills the cokernel of $\hat S$ there, and the size conditions hold with $l\le2J+1$, then the same conclusion holds for points with the cut orders at these cuts and any depths.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The side whose far window has sign $-\rho$, together with the small windows, has its jumps at most $\eta$ at the $l$ letters (\cref{lem:plain-cuts}(e)): it is down, and the other is up. \Cref{lem:plain-cuts}(d) gives the stop and the safe move.

(b) The side $R$ whose far window at the pivot is negative leads. At the letters $a\ne t$ below $l$ the far windows of $R$ are small or of the sign opposite to that at the pivot, so $R$ is up there, and \cref{lem:cut-points}(d) gives a stop $q$ of $R$ with depth $\mathrm{lg}_{l,t,2b}$. The other side $R'$ has, at the pivot, its
jumps in $[-\eta,\eta]\cup[\beta,\beta+V]$, so $u\le\beta+V<\eta+2b$, and at the other letters below $l$ it is down. Its move from $\varphi^l$ of its point at the cut to its point at $i$ has orders $\min(\mathrm{co}_{s,\eta,l},\mathrm{sh}^0_l(\mathrm{co}_{0,\eta,l_0}))$, by \cref{lem:orders}(b) and (f); \cref{lem:cut-points}(e)
with $r=2b$ gives the rule for $l$ and $0$, which applies because $p^\kappa=p^\kappa E^0$ kills the cokernel of $\hat S$ at the cut (\cref{lem:rule}(c)). One lemma serves both sides by symmetry.
\end{proof}

\begin{lemma}[Patterns of cuts]\label{lem:cut-patterns}
Let $T$ be a property of letters (the \emph{thick} letters), and suppose that no three letters with $T$ follow one another along Frobenius with both gaps between $1$ and $J$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $i.\mathrm{back}(r)$ has $T$ but not thin successors, then $i.\mathrm{back}(r+J+1)$ has thin successors. One of the $2J+1$ letters before $i$ has thin successors.
\item If $i.\mathrm{back}(l)$ is the nearest letter before $i$ with thin successors, a thick letter $i.\mathrm{back}(r)$ with $r<l$ has $r=0$ or $r+J+1=l$.
\item (Sparse thick letters.) Let the far windows start at $b$ at the thick letters and at $G$ at the others, $\eta\ge1$, $G+V\le\eta$, and let either the chart be unramified with $p\ge7$ and $10p^J\eta\le b$, or the sign be constant. If $i.\mathrm{back}(l)$ is the nearest letter with thin successors, then for some pivot the
$l$ letters have the sign of the pivot up to small windows, or there is a long gap with all shifts $0$, $s_0=\lfloor(b+10\eta)/(p-3)\rfloor+1$ and $\omega=\eta$.
\item (Two sizes, $J=1$.) Let the chart be unramified, $p\ge7$, the far windows start at $b$ at the thick letters and at $G$ at the thin ones, $0<G$, $b<Kp^2$, $V+4\eta\le W\le K$, and let the shifts be at most $\lfloor b/p\rfloor-7K$, and $0$ at the letters with a thin successor. Let the cuts be the letters whose shift is less than the start of
their far window. Then the thick letters and the letters with a thin successor are cuts; every letter has a cut one or two steps back; and if $i.\mathrm{back}(l)$ is the nearest cut, the $l$ letters have the sign of $i$ up to small windows, or there is a long gap with pivot $i$, $J=1$, $s_0=\lfloor b/p\rfloor+12K$ and
$\omega=G+W$.
\item (Sizes.) With all shifts $0$ and $\beta(i)\le\max(b,W)$, the size conditions hold with $\kappa=12((J+1)X+\delta)+1$, $b+W$ for $b$, $n=G=2W$ and $s_0=\lfloor(b+2W)/(p-3)\rfloor+1$, provided $8e\le p^{J+1}$, $2e(b+W)\le p^{J+1}\delta$ and $4(J+1+d)W+\lfloor\log_p2(b+W)\rfloor\le X$. In the
situation of (d), they hold with $J=1$, $X=3K+\lfloor\log_p2(b+W)\rfloor$, $\delta=4K$, $\kappa=12(2X+\delta)+1$, $n=K$, $s_0=\lfloor b/p\rfloor+12K$, and $b+W$, $G+W$ for $b$, $G$, if $2G<Kp$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If one of the $J$ letters after $i.\mathrm{back}(r+J+1)$, that is $i.\mathrm{back}(r+J+1-s')$ with $1\le s'\le J$, had $T$, then with a thick letter among the $J$ after $i.\mathrm{back}(r)$ there would be three thick letters with both gaps in $[1,J]$. For the second claim, if $i.\mathrm{back}(J+1)$ fails, a letter
$i.\mathrm{back}(r)$ with $1\le r\le J$ has $T$; it has thin successors, or by the first claim $i.\mathrm{back}(r+J+1)$, with $r+J+1\le2J+1$, does.

(b) Let $0<r<l$ with $T$. As $i.\mathrm{back}(r)$ is not a cut, it does not have thin successors, so $i.\mathrm{back}(r+J+1)$ has them by (a), and nearness gives $r+J+1\ge l$. The cut $i.\mathrm{back}(l)$ has thin successors, so $r\notin[l-J,l-1]$, and $r+J+1\le l$.

(c) If every thick letter among the $l$ has the sign of $i$, the letters have the sign of $i$ up to the thin letters, whose windows end at $G+V\le\eta$. Otherwise by (b) the thick letter with a different sign is the pivot $i.\mathrm{back}(t)$ with $t+J+1=l$, which excludes the case of constant sign. The letters other than $i$ and the pivot
are thin, with small windows, and $i$ has the sign opposite to the pivot. With $p\ge7$, $\sum_{a\le J}p^a\le2p^J$ and $s_0\le(b+10\eta)/4+1$, and $(b+10\eta)/4+1+2p^J\eta<b$ as $10p^J\eta\le b$ and $\eta\ge1$: the gap is long, with $\omega=\eta$ bounding the low window and the windows of the thin letters before the
pivot.

(d) A thick letter has shift at most $b/p<b$, and a letter with a thin successor has shift $0<G\le\beta$; so both are cuts. If $i.\mathrm{back}(1)$ is not a cut, its successor $i$ is thick, and if $i.\mathrm{back}(1)$ is not thick either, $i.\mathrm{back}(2)$ has the thin successor $i.\mathrm{back}(1)$: a cut lies one or two steps back. If
$l=1$ the condition on signs concerns $i$ alone. If $l=2$, $i.\mathrm{back}(1)$ is not a cut, hence thin with $0<G\le s(i.\mathrm{back}(1))\le\lfloor b/p\rfloor-7K$, and $i$ is thick. If $i.\mathrm{back}(1)$ has the sign of $i$ or a small window, the sign condition holds. Otherwise the gap is long with pivot $i$: the cut $i.\mathrm{back}(2)$ has
the thin successor $i.\mathrm{back}(1)$, so shift $0$; the windows before $i$ end at or below $G+V\le G+W=\omega$; and $s_0+\omega(1+p)\le b/p+12K+(b/p-6K)(p+1)=(p+2)b/p-(6p-6)K<b$, as $2b/p<2Kp\le(6p-6)K$.

(e) The first set of conditions is a direct check: $n+\lfloor\log_p2(b+W)\rfloor+(J+1+d)W+2dW\le X$ follows from the bound on $X$, $\beta+W\le2(b+W)$, $2W\le(p-1)2W$, $\beta+W\le b+2W\le(p-3)s_0$, and $\kappa>12((J+1)X+\delta)$. In the second, $d=0$, $K+\lfloor\log_p2(b+W)\rfloor+2W\le X$, $2(b+W)\le4Kp^2$ as $b<Kp^2$, $8\le p^2$,
$\beta+s+W\le2(b+W)$, $G+W<Kp/2+K\le(p-1)K$, and $b+W\le(p-3)s_0$ because $b-(p-3)\lfloor b/p\rfloor<3\lfloor b/p\rfloor+p\le4pK$ and $4pK+K\le12(p-3)K$.
\end{proof}

\begin{lemma}[The scheme of cuts]\label{lem:cut-scheme}
Let paired sides have jumps in $[-\eta,\eta]$ and in opposite far windows $\mp\varepsilon(i)[\beta(i),\beta(i)+V]$, with $\eta\ge1$, $V+4\eta\le W$, $s(i)+W\le pn$ and the size conditions.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If every cut is a killing cut, every letter has a cut at most $2J+1$ steps back, and after each nearest cut the letters have the sign of some pivot up to small windows or there is a long gap, then the cup product of the cocycles of $c$ and $p^ec'$ is a coboundary for every $e\ge51\kappa$.
\item (Sparse thick letters.) In the situation of \cref{lem:cut-patterns}(c), with $J\ge1$, $8e\le p^{J+1}$ in the case of constant sign, $2e(b+5\eta)\le p^{J+1}\delta$ and $20(J+1+d)\eta+\lfloor\log_p2(b+5\eta)\rfloor\le X$, the exponent $10^3(\delta+(J+1)X)$ works.
\item (Any pattern.) In the situation of \cref{lem:cut-patterns}(d) with $0<G\le b$ and $2G<Kp$, the exponent $10^4(K+\lfloor\log_p2(b+W)\rfloor)$ works.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $l(i)\le2J+1$ be the distance to the nearest cut. At a cut $i$, $p^\kappa E^{s(i)}$ kills the cokernel of $\hat S$, by \cref{lem:cut-points}(b) and (f), and both sides have standard points over $p^{25\kappa}c$, $p^{25\kappa}c'$ with the cut orders (\cref{lem:cut-points}(c)). The stops are given by \cref{lem:stops}: at a
plain cut, the leading side's own point; at a long gap, the point of \cref{lem:cut-points}(d), the cut before a long gap having shift $0$. \Cref{lem:walk}(c) applies with $e+e'+\kappa=51\kappa$.

(b) Take all shifts $0$, the cuts at the letters with thin successors, $W=5\eta$, $\beta(i)=b$ or $G$, and $\kappa=12((J+1)X+\delta)+1$. The size conditions hold by \cref{lem:cut-patterns}(e) (with $G_{\rm cut}=10\eta$, and $8e\le p^{J+1}$ on an unramified chart because $e=1$); the cuts are killing cuts of the first kind, as the
$J$ thin successors have $\beta+W=G+5\eta\le10\eta$; every letter has a cut within $2J+1$ steps (\cref{lem:cut-patterns}(a)); and the condition on signs is \cref{lem:cut-patterns}(c). Finally $51\kappa\le10^3(\delta+(J+1)X)$ as $X\ge20$.

(c) Take $J=1$, shifts $\lfloor b/p\rfloor-7K$ at the letters whose successor is thick and $0$ otherwise, and the cuts of \cref{lem:cut-patterns}(d). A cut with a thin successor has shift $0$ and is a killing cut of the first kind ($\beta+W\le G+W$ at its successor); one whose successor is thick is of the second kind, as
$s(i)<\beta(i)$ and $s_0=\lfloor b/p\rfloor+12K\le\kappa+s(i)$. The size conditions are \cref{lem:cut-patterns}(e), $s(i)+W\le\lfloor b/p\rfloor-6K\le pK$, and $51\kappa\le10^4(K+\lfloor\log_p2(b+W)\rfloor)$.
\end{proof}

\begin{lemma}[Long gaps]\label{lem:long-gap}
Let the chart be unramified, $0<l$, and let $\mathrm{std}_l+A[a=0]$ denote the standard orders of level $l$ raised by $A$ at $E$. An element $\xi$ with the standard orders of level $l$ at $i$ is a \emph{constant modulo $E^A$} if every $g\xi-\xi$, $g\in\Gamma'$, has the orders $\mathrm{std}_l+A[a=0]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Constants modulo $E^A$ form a $\Z_p$-module stable under $W(\F_{p^f})$ and under maps of lattices whose jump sets shrink. The projection to the letter $i$ of an element of $\varphi^l$ of the $A_{\inf}$-span of $\mathcal N$ on which all forms take values in $\mathcal K_0$ and are fixed by $\Gamma'$ modulo
$t^AB_{\rm dR}^+$ is a constant modulo $E^A$.
\item Every $s\in\mathfrak S$ has an expansion $s\equiv\sum_{n<N}E^nw_n$ modulo $E^N$ for all $N$, with $w_n\in W(\F_{p^f})$.
\item (Taylor expansion.) If $3\le p^l$, $A\le p^l\delta$ and $x$ has the standard orders of level $l$ at $i$, there are constants $\xi_n$ modulo $E^A$ such that for every $N$, $p^{4\delta}x=\sum_{n<N}E^n\xi_n+E^Ny$ with $y$ of standard orders of level $l$.
\item (Peeling.) If $\xi_n$ are constants modulo $E^A$, $y$ has standard orders and $\sum_{n\le N}E^n\xi_n+E^{N+1}y$ has the standard orders raised by $o(u)\le A$ at $E$, then $\xi_N$ has them raised by $A$ on the lines with $N<o(u)$.
\item (The long gap lemma.) Let $3\le p^l$, $A\le p^l\delta$, let $p^\kappa$ kill the cokernel at $i.\mathrm{back}(l)$ and $E^s$ the cokernel at $i$, let the jumps at the $l$ letters up to $i$ be at most $g$, and let $N=s+g\sum_{a<l}p^a<A$. Then for each $c$ the extension has a point at $i$ over $p^{\kappa+4\delta}c$
with the standard orders of level $l$ raised by $A$ at $E$ on the lines $u<-N$, all of whose differences $\gamma x-x$, $\gamma\in\Gamma'$, have the standard orders raised by $A$ at $E$ on every line.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The group $\Gamma'$ fixes $W(\F_{p^f})$, and equivariant maps of lattices whose jump sets shrink keep orders (\cref{lem:orders}(c)). For the second claim, the projection has the standard orders of level $l$ (\cref{thm:B-kisin}(e)), the difference $gy-y$ keeps them (\cref{lem:orders}(e)), and its value at the level $0$ under a form $\mu$ of type $u$ is the
value of $g\mu'(y)-\mu'(y)$ for the form $\mu'=\mu\circ e_i$, which lies in $t^AB_{\rm dR}^+$; so only the exponent $A$ at $E$ is new.

(b) As $e=1$ and $E=z+p$, division by $E$ in $\Lambda[\![z]\!]$ leaves a remainder in $\Lambda$ ($\mathfrak S/E\cong\Lambda$); dividing the quotients repeatedly, the remainders are the digits $w_n$.

(c) By the frame theorem (\cref{thm:B-kisin}(f)), with $3e\le p^l$ and $eA\le p^l\delta$, $p^{4\delta}x$ is an $\mathfrak S$-combination $\sum_ar_av_a$ of elements fixed by $\Gamma'$ modulo $t^A$ of the kind in (a); projecting to the letter $i$, where $x$ lies, $p^{4\delta}x=\sum_ar_ab_a$ with constants $b_a$ modulo $E^A$.
Expand each $r_a=\sum_{n<N}E^nw_{a,n}+E^Nt_{a,N}$ by (b) and collect: $\xi_n=\sum_aw_{a,n}b_a$, which are constants modulo $E^A$ by (a), and $y=\sum_at_{a,N}b_a$.

(d) First the case $N=0$: if $\xi+Ey$ has the orders $\mathrm{std}_l+o[a=0]$, then, as $Ey$ has the orders $\mathrm{std}_l+1[a=0]$ ($l>0$), $\xi$ has $\mathrm{std}_l+\min(1,o)[a=0]$, and being invariant modulo $\mathrm{std}_l+A[a=0]$ its positive exponents at $E$ improve to $A$ (\cref{lem:orders}(d)). In general
peel off $\xi_0$, which by this case has the exponent $A\ge o$ wherever $o>0$, and divide by $E$, a unit away from the level $0$; this lowers $N$ and $o$ by one, and induction concludes.

(e) First a Taylor coefficient. From $E^s$ killing the cokernel at $i$ there is a point $y$ over $c$ with orders $\varrho_{-s}$ (\cref{lem:rule}(c)). Put $f(E)=E^s\prod_{a<l}(\varphi^aE)^g$; it is monic of degree $N$ in $E$, as $\varphi^aE=(E-p)^{p^a}+p$. Multiplication by $(\varphi^aE)^g$ raises the orders at the level $a$ by $g$,
so $f(E)y$ has the orders $g-u\ge0$ at the levels $a<l$ (the jumps there being at most $g$) and $-u$ above: it has the standard orders of level $l$, raised at $E$ by $\min(A,g-u)$. By (c), $p^{4\delta}f(E)y=\sum_{n\le N}E^n\xi_n+E^{N+1}y'$, and by (d) $\xi_N$ has the standard orders raised by $A$ on the lines
with $N<\min(A,g-u)$, which contain the lines $u<-N$. Projecting to the trivial lattice, $p^{4\delta}f(E)e_i(1\otimes c)=\sum_{n\le N}E^nf_np^{4\delta}e_i(1\otimes c)$ with $f_N=1$, and the differences of the coefficients are constants modulo $E^A$ of the trivial lattice forming an expansion of $0$; by (d), as $N<A$,
$\mathrm{pr}(\xi_N)-p^{4\delta}e_i(1\otimes c)$ has the standard orders raised by $A$ everywhere. It remains to remove this error $w$: $E^{-A}w$ has the standard orders of level $l$, and $\varphi^l$ carries the ideal of the killers at $i.\mathrm{back}(l)$ to that of level $l$ at $i$ (\cref{lem:lift-ideal}(c)), so $p^\kappa E^{-A}w$
lifts to some $x$ with the standard orders of level $l$ at $i$. Then $p^\kappa\xi_N-E^Ax$ lies over $p^{\kappa+4\delta}c$, has the orders of $p^\kappa\xi_N$ (those of $E^Ax$ being larger), and its differences under $\Gamma'$ are those of $p^\kappa\xi_N$, raised by $A$ at $E$, and $E^A(\omega^Agx-x)$, which have them
too.
\end{proof}

\begin{lemma}[Deep points]\label{lem:deep-points}
Let $P$ pair $S$ and $S'$, and let $n$ be such that $p$ divides no nonzero integer within $n$ of $0$, $b$ or $-b$ (the \emph{gap condition}).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The costs $c_0(y)=v_p(y)+d$ of the integers within $n$ of $0$, $b$ or $-b$ add up to at most $(8n+4)d$; on an unramified chart they vanish.
\item If all steps from the depth $o$ to $o'$ lie at the level $0$ within $n$ of $0$ or $\pm b$, a point over $p^\kappa c$ with orders $o_1$ and depth $o$ gives one over $p^{\kappa+(8n+4)d}c$ with depth $o'$ and orders $\mathrm{imp}(o_1,o')$; on an unramified chart, over $p^\kappa c$ with any orders at most these.
\item (Gap below $0$.) If $p^\kappa E^a$ kills the cokernel at $i$, no jump lies in $[-a,0)$, and a set of steps containing $[-u-a,a+\eta-u)$ for every jump has total cost at most $C$, there is a point over $p^{\kappa+C}c$ without pole and of depth $\mathrm{pd}_{a,\eta,1,0}$.
\item (Unramified, windows.) If the chart is unramified, $p^\kappa E^a$ kills the cokernel at $i$, the jumps lie in $[-\eta,\eta]\cup\sigma[\beta,\beta+W]$, $a\le t$, and the gap condition holds with $n\ge a+t+\eta+W$, there is a point over $p^\kappa c$ with orders $\varrho_{-t}$ and depth $\mathrm{pd}_{a,t,1,0}$; if the jumps lie in $[-\eta,0]$
and $n\ge a+t+\eta$, there is one over $c$ without pole and of the same depth.
\item (Stops, nonpositive jumps.) On an unramified chart with the jumps of $S'$ in $[-\eta,0]$, $\eta\le t$ and $n\ge a+t+\eta$, a point of $S'$ over $c'$ at $i.\mathrm{back}(1)$ without pole and of depth $a+t-u$ at the level $0$ gives a point at $i$ over $c'$ with orders $\mathrm{so}_{t,1}$ and depth $\mathrm{pd}_{a,t,1,t}$.
\item Let $p^\kappa E^a$ kill the cokernels of $S$, $S'$ and $\hat S$ at every letter, let the gap condition hold with $n=6(a+\eta+W)$ around $b_i$, and let the jumps lie in $[-\eta,\eta]$ and in the opposite far windows $\mp\varepsilon(i)[b_i,b_i+W]$. If no jump lies in $[-a,0)$, or the chart is unramified and the jumps of $S'$ lie in
$[-\eta,0]$, then the cup product of the cocycles of $c$ and $p^Hc'$ is a coboundary for $H\ge3(\kappa+(8n+4)d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The integers within $n$ of $0$, $b$ or $-b$ form at most four intervals of $2n+1$ integers; by the gap condition each is $0$ or prime to $p$, so costs $d$. On an unramified chart $d=0$.

(b) is \cref{lem:depth-step}(f) with $I$ the set of (a), or, on an unramified chart, with the free steps of cost $0$; in the second case the point stays over $p^\kappa c$.

(c) Lifting and dividing gives a point over $p^\kappa c$ with orders and depth $\varrho_{-a}$ (\cref{lem:rule}(c)). Deepen it at the level $0$ along the steps, from $-a-u$ to $a+\eta-u$ (\cref{lem:depth-step}(f)). The improved orders have no pole: a line $u<-a$ has the positive order $-a-u$, which improves to the depth $a+\eta-u\ge-u$; a line
$u\ge0$ has the order $\min(a+\eta-u,0)\ge-u$; and no jump lies in between.

(d) Deepen as in (c) from $-a-u$ to $a+t-u$; the steps lie within $a+t+\eta+W$ of $0$ or $\pm\beta$, as $u$ is within $\eta$ of $0$ or within $W$ of $\pm\beta$, and are free by (a). A line $u<-a$ improves to $a+t-u\ge-t-u$, a line $u\ge-a$ has order at least $\min(a+t-u,0)\ge-t-u$, since $a\le t$. If the jumps are at most $0$, then
$1=p^0E^0$ kills the cokernel (\cref{lem:z-powers}(d) with $\omega=0$), and the same deepening from $-u$ to $a+t-u$ gives a point over $c$ whose orders improve to $-u$.

(e) Frobenius carries the point to $i$ with orders $\mathrm{sh}^0_1(-u)$ and depth $\mathrm{sh}^1_1$ of its depth: $1$ at the level $0$, $a+t-u\ge t-u$ at the level $1$, and $-u$ above (\cref{lem:orders}(b)). Raise the depth at the level $0$ from $1$ to $a+t-u$; the steps lie within $a+t+\eta$ of $0$ and are free. The orders are
$\mathrm{so}_{t,1}$: at the level $0$, $\max(0,-u-t)=0$ as $u\ge-\eta\ge-t$, and $-u$ above.

(f) \emph{No jump in $[-a,0)$.} The steps $[-u-a,a+\eta-u)$ lie within $n$ of $0$ or $\pm b_i$, so by (a) they cost at most $C=(8n+4)d$; by (c) both sides have points without pole and of depth $\mathrm{pd}_{a,\eta,1,0}=\mathrm{sd}_{a,\eta,1}$ over $p^{\kappa+C}c$, $p^{\kappa+C}c'$ at every letter: standard points. At each
letter the side whose far window is negative is down and the other up (\cref{lem:plain-cuts}(e)), so \cref{lem:plain-cuts}(d) with $l=1$ gives the stop, and \cref{lem:walk}(d) with every letter a cut gives the exponent $2(\kappa+C)+\kappa\le H$. \emph{Nonpositive jumps of $S'$.} Put $t=a+\eta$; then $a+t+\eta+W\le n$. By (d)
$S$ has points over $p^\kappa c$ with orders $\varrho_{-t}$ and depth $\mathrm{pd}_{a,t,1,0}$, and $S'$ points over $c'$ without pole and of the same depth; the jumps of $S'$ lie in $[-t,t]$. Where the far window of $S$ is negative, $S$ is down and $S'$ up, and $S$ provides the stop; elsewhere $S$ is up and $S'$, whose jumps are at most
$0$, is down: (e) gives a stop $q'$ of $S'$ of depth $\mathrm{pd}_{a,t,1,t}$, and the move of $S$ by $\varphi x(i.\mathrm{back}(1))-x(i)$ is safe with $q'$ at rest by \cref{lem:plain-cuts}(b). The walk gives the exponent $\kappa+0+\kappa=2\kappa\le H$.
\end{proof}

\begin{lemma}[Few low jumps]\label{lem:few-low-jumps}
Let the chart be unramified and $p\ge5$. For a side $S$, a letter $i$, $t\in\Z$ and a depth $c$, let $\mathcal C_i(t,c)$ be the module of the constants at $i$ below elements of the extension with orders $\varrho_t$ and depth $c$, and let $\ell(M,N)$ be the length of $M/(M\cap N)$. Let $f$ be the residue degree and
$\mathrm{mult}_j(u)$ the multiplicity of the jump $u$ at $j$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Division by $p$.) If no multiple of $p$ lies strictly between $c(0,v)$ and $c(0,v)+p^a$ for any $v$, $x$ has depth $c$, $w$ lies over $0$ with orders $c$ raised by $1$ at the level $0$, and $px-w$ has the depth $c$ raised by one at $(a,u)$, then so has $x-m$ for some $m$ over $0$ with orders $c$.
\item (One step.) If $c(l,v)\ge-v$ on the jumps, $c(a,u)<c(a,v)$ for the jumps $v<u$ at $i.\mathrm{back}(a)$, and no multiple of $p$ lies strictly between $c(0,v)$ and $c(0,v)+p^a$, raising $c(a,u)$ by one shrinks $\mathcal C_i(0,c)$ by a module of length at most $c_a(c(a,u))\,f\,\mathrm{mult}_{i.\mathrm{back}(a)}(u)$.
\item (One level.) Under the same hypotheses on $c$, if $c'\le c$ off the level $a$ and $c'(a,\cdot)$ is antitone on the jumps, then $\ell(\mathcal C_i(0,c),\mathcal C_i(0,c'))$ is at most the sum, over the steps $(u,m)$ with $c(a,u)\le m<c'(a,u)$, of $c_a(m)\,f\,\mathrm{mult}(u)$.
\item (Removing the pole.) Let $b_j+W+\eta\le(p-3)a$, $6(a+\eta+W)<b_j$ and the gap condition with $6(a+\eta+W)$ around $b_j$ hold at every letter, and let the jumps lie in $[-\eta,\eta]\cup\varepsilon(j)[b_j,b_j+W]$. Then all constants at $i$ lie, up to length $a\,n_i$, in $\mathcal C_i(0,\varrho_{2a+\eta})$, where $n_i$
bounds $f$ times the number of jumps in $[-\eta,\eta]$ at $i$.
\item (The depth at a negative window.) Under the hypotheses of (d) with $\varepsilon(i)=-1$, let $\mathrm{nw}(0,u)=b_i+W+a+\eta$, $\mathrm{nw}(1,u)=W+1-u+2a[\abs u\le\eta]$ and $\mathrm{nw}(a',u)=-u$ for $a'\ge2$. Then $\ell(\mathcal C_i(0,\varrho_{2a+\eta}),\mathcal C_i(0,\mathrm{nw}))\le(a+1)n_i+3(W+1)r_m+6an_m$, where $m=i.\mathrm{back}(1)$ and $r_j$ bounds $f$ times the number of all jumps at $j$.
\item (The submodule.) Let $\mathrm{fl}_i=\varrho_{2a+\eta}$ if $\varepsilon(i)=1$ and $\mathrm{nw}$ if $\varepsilon(i)=-1$. The $d\in C$ whose constant at every letter $i$ lies in $\mathcal C_i(0,\mathrm{fl}_i)$ form a submodule $V$ with $\ell(C,V)\le11\sum_i(n_i(a+1)+r_i(W+1))$.
\item (Cupping to zero.) If $\eta\ge1$ and $T$ is a second side with jumps in $[-\eta,\eta]\cup-\varepsilon(i)[b_i,b_i+W]$, paired with $S$, then for $c\in C_T$ and $d\in V$ the cup product of the cocycles of $c$ and $d$ is a coboundary, with exponent $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $\varrho^N$ for $c$ raised by $N$ at the level $0$. Free steps (no multiple of $p$ among them; \cref{lem:deep-points}(a)) give an operator $A$ of cost $0$ that takes elements of depth $\varrho^1$ to elements of depth $\varrho^{p^a}$. As $\varphi^aE\equiv E^{p^a}$ modulo $p$ on an unramified chart, write
$E^{p^a}=\varphi^aE+pr$. Then $Aw=E^{p^a}w'$ with $w'$ over $0$ of orders $c$, so $Aw=(\varphi^aE)w'+prw'$, and $p(Ax-rw')=A(px-w)+(\varphi^aE)w'$: the first term has the depth $c$ raised at $(a,u)$ because $A$ keeps depths, and the second has the orders $c$ raised by one at the level $a$; so $p(Ax-rw')$ has
that depth. No $\varphi^lE$ divides $p$, so the factor $p$ can be cancelled (the action of $\Gamma'$ commutes with $p$), and $Ax-x$ lies over $0$ with orders $c$ since $A$ has cost $0$ (as $0$ is not among the steps, the depth of $Aw$ gives it the same orders). Take $m=x-Ax+rw'$.

(b) Let $X(o)$ be the elements without pole and of depth $o$, and $M$ the elements over $0$ with orders $c$; $M$ lies over $0$, so it is enough to bound the quotient of $X(c)$ by $X(c^+)+M$, $c^+$ the raised depth. The operator of \cref{lem:depth-step}(d) for the step $(a,c(a,u))$ takes $x\in X(c)$ into $X(c^+)$ with
$Ax-p^{c_a(c(a,u))}x\in M$, so the quotient is killed by $p^{c_a(c(a,u))}$. Any $f\,\mathrm{mult}(u)+1$ elements $x_j$ killed by $p$ satisfy a primitive relation: write $px_j=x'_j+m_j$ with $x'_j\in X(c^+)$ and $m_j\in M$ the image of $y_j\in Y$ with orders $c$ (\cref{lem:orders}(f)); by \cref{lem:one-step}(c) a combination
$\sum\beta_jy_j$ with some $\beta_{j_0}=1$ is $w+z$ with $w$ of orders $c$ raised at the level $0$ and $z$ of orders $c^+$; then $p\sum\beta_jx_j-w=\sum\beta_jx'_j+z$ has depth $c^+$, and (a) divides by $p$. A $\Z_p$-module killed by $p^k$ in which any $N+1$ elements killed by $p$ have a primitive relation has length
at most $kN$.

(c) Induction on the steps left, taking the first step on the least line that is not yet at its target; the raised depth still satisfies the hypotheses (antitonicity keeps $c(a,u)<c(a,v)$ for $v<u$), and has one step less.

(d) Every constant has a deep point with a pole of order at most $a$, by \cref{lem:z-powers}(f): all jumps are at most $b_j+W+\eta\le(p-3)a$, so $E^a$ kills the cokernels. Deepening at the level $0$ to $\varrho_{2a+\eta}$ is free, and as no jump lies in $[-a,-\eta)$ (the far windows start beyond $6(a+\eta+W)$), the pole has order at
most $\eta$. Then lower the pole order step by step from $-\eta$ to $0$: from $t$ to $t+1$, only the line $u=t$ changes (the other lines improve by the depth $\varrho_{2a+\eta}$, as in \cref{lem:deep-points}(c)), $p^a$ times every constant lies in $\mathcal C_i(t+1,\varrho_{2a+\eta})$ (a point over $p^a$ has no pole), and the
argument of (b), on the line $t$ at the level $0$, shows that the step loses at most $a\,f\,\mathrm{mult}_i(t)$; as $t\ne0$, the extension has no more jumps $t$ than $Y$. Summing over $t\in[-\eta,-1]$ gives $a\,n_i$.

(e) Use (c) twice. First change the depth at the level $0$ to $qp$, the least multiple of $p$ that is at least $b_i+W+a+\eta$: on a far line $u\in-[b_i,b_i+W]$ every step $y<qp$ divisible by $p$ would satisfy $y\le qp-p$ and lie near $b_i$, where the gap condition leaves only $0$, so the steps are free; on a low line the steps
lie in $[0,qp)$ and $qp\le(p-1)(a+1)$, so by Legendre's formula they cost at most $v_p((qp)!)\le a+1$. This costs at most $(a+1)n_i$. Then raise the depth at the level $1$, at the letter $m$, from $-u$ to $\mathrm{nw}(1,u)$: no multiple of $p$ lies strictly between $qp$ and $qp+p$, the line has $W+1$ steps, $2a$ more if it is
low, and each step is $0$ or prime to $p$ (the gap condition), so costs at most $3$; this costs at most $3(W+1)r_m+6an_m$. The new depth is at least $\mathrm{nw}$.

(f) By (d) and, where $\varepsilon(i)=-1$, (e), the constants at $i$ lie in $\mathcal C_i(0,\mathrm{fl}_i)$ up to length $(2a+1)n_i+3(W+1)r_m+6an_m$. Sum over the letters; $i\mapsto i.\mathrm{back}(1)$ permutes them, and $(8a+1)n_i+3(W+1)r_i\le11(n_i(a+1)+r_i(W+1))$.

(g) Let $d\in V$. At every letter $S$ has a point over the constant of $d$ without pole and of depth $\mathrm{fl}_i$; it is standard for $(a,\eta,1)$, since $\mathrm{fl}_i(0,u)\ge a+\eta-u$ ($-u\le b_i+W$ on the far lines). By \cref{lem:z-powers}(f) $E^a$ kills the cokernels of $T$ and of $\hat S$, whose jumps are $0$ and
$-(u+v)-1\le(p-3)a$, so $T$ has points over $c$ with orders $o=\mathrm{imp}(\varrho_{-a},\varrho_{2a+\eta})$ and depth $\varrho_{2a+\eta}$ (deepening is free), whose pole has order at most $\eta$ as no jump of $T$ lies in $[-a,-\eta)$. Apply the walk at all letters with $t=a$ (\cref{lem:walk}(d)). Where $\varepsilon(i)=1$, $T$ is down and $S$ up,
and \cref{lem:plain-cuts}(d) gives the stop of $T$. Where $\varepsilon(i)=-1$, $S$ is down: its point improves to a stop (at the level $0$ the depth $b_i+W+a+\eta$ is positive), and the move of $T$ by $\varphi x_0-x$ is safe with it at rest. For this apply \cref{lem:rule}(b) with $\varphi$ of a point of $\hat S$ at $i.\mathrm{back}(1)$ deepened to
$\varrho_a$ by free steps (its jumps lie near $0$ and $\pm b$), whose orders are $e_a(w)=\mathrm{imp}(\varrho_{-a},\varrho_a)(0,w)$; with $m(u)=\min(-u,e_{2a+\eta}(u))$ the orders of the move at the level $1$ and $w=-u-v-1$, positivity at the level $1$ reads $\Sigma=e_a(w)+m(u)+\mathrm{nw}(1,v)>0$. Here $e_a(w)+w$ equals $a$ for $\abs w>a$ and
$w$ for $\abs w\le a$, $m(u)+u$ equals $u$ for $u\in[-a,0)$ and $0$ otherwise, and $\mathrm{nw}(1,v)=W+2+w+u+2a[\abs v\le\eta]$; so $\Sigma=(e_a(w)+w)+(m(u)+u)+W+2+2a[\abs v\le\eta]$. If $v$ is low, $\Sigma\ge-a-a+W+2+2a>0$. If $v\le-b_i$ and $u$ is low, $w\ge b_i-\eta-1>a$, so $e_a(w)+w=a$ and $\Sigma\ge W+2$; if $v\le-b_i$ and
$u\ge b_i$, then $w\ge-W-1$, $m(u)+u=0$ and $\Sigma\ge\min(w,a)+W+2>0$. At the level $0$ the depth $b_i+W+a+\eta$ exceeds the pole, and above the orders are standard, with sum $1$. All points lie over the constants themselves, so the exponent is $0$.
\end{proof}

\begin{lemma}[Tame charts]\label{lem:tame-charts}
A \emph{tame chart} is a Kummer chart with $\Gamma'$ normal, $p\nmid e$, a root $\varpi^e=p$ fixed by $\Gamma'$, and an inertia element $s$ whose powers fix $\Lambda$ and with $s^kz=\xi^kz$, where $\xi\in\Lambda$ is a primitive $e$th root of unity modulo $p$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Conjugates $x\mapsto g^{-1}\mu(gx)$ of crystalline forms are crystalline. If $q=\sum q_kX^k$ kills the operator $\beta$ induced by $s$ on $B_{\max}\otimes L$, then $\sum_kq_k\mu_k(x)=0$ for $x$ in the $A_{\inf}$-span of $\mathcal N$, $\mu_k$ the conjugate of $\mu$ by $s^k$; and $\sum_kq_ks^kx\in z\,\mathcal N^A$ for $x\in\mathcal N$.
\item If $q$ kills $\beta$ on $Y$, then $q(X-1)$ kills it on the extension $\tilde Y$.
\item For a monic $Q$ over $\Z_p$ and $\nu\le e$, at most $\deg Q$ of the $k<\nu$ make $Q(\xi^k)$ a non-unit.
\item If $Q(1)=0$, $Q$ kills $s$ on $B_{\max}\otimes\tilde Y$ and $p^tz^{k+1}\in J^r_0(i)$, then $Q(\xi^{k+1})p^tz^k\in J^r_0(i)$.
\item If all jumps of $S$ are at most $n$, $Y$ is potentially crystalline and a monic $q$ kills $s$ on $B_{\max}\otimes Y$, $e\le p^m$, $m(\deg q+1)\le\kappa$ and $n+\kappa+2<p$, then $p^\kappa$ kills the cokernel at $i$.
\item If $\Gamma\to G_p$ is onto, $f$ is prime to $p$ and $e\mid p^f-1$, there is a tame chart of ramification index $e$; in particular, for $r<p$, one with $e=\operatorname{lcm}(p^i-1)_{1\le i\le r}\le p^{r^2}$, and its different bound is at most $1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The values of the conjugate on $1\otimes L$ come from the conjugate $t\mapsto g^{-1}l(gt)$ of the map $l\colon L\to B_{\max}$. The conjugates define linear forms $\ell_g$ on $B_{\max}\otimes L$ with $\ell_1\circ\beta^k=\ell_{s^k}$, tested on the vectors fixed near $1$, which span (it suffices to take $g\in\Gamma'$, which contains
the elements near $1$, and $\ell_{s^k}(y)$ is fixed near $1$, hence by the inertia element $s^k$); so $q(\beta)=0$ gives $\sum q_k\ell_{s^k}=0$, which is carried back to the $\mu_k$; forms that agree on $1\otimes L$ agree on the $A_{\inf}$-span of $\mathcal N$. For the last claim, $\mu(\sum q_ks^kx)=\sum q_ks^k\mu_k(x)=\sum q_k(s^k-1)\mu_k(x)$
by the relation, and $s^k-1$ produces a factor $z$ on the values, which lie in $S_B$ up to powers of $E$ (\cref{thm:B-kisin}(b)), once the denominators are cleared; the divisibility criterion of the frame theorem (\cref{thm:B-kisin}(a)) gives the factor $z$ in $\mathcal N^A$.

(b) $\beta-1$ maps $B_{\max}\otimes\tilde Y$ into $B_{\max}\otimes Y$, as $\beta=1$ on the trivial quotient, and there $q(\beta)=0$; the inclusion of $Y$ commutes with $\beta$.

(c) The residues of $\xi^k$, $k<\nu\le e$, are distinct, and $Q$ modulo $p$ has at most $\deg Q$ roots.

(d) Lift $(p^tz^{k+1}-ru)c$ to $x$, with $u\in A_{\inf}$, apply $Q(s)$ and divide by $z$, using (a) for $\tilde Y$. Write $u=w+zv$ with $w\in\Lambda$; $s^j$ sends $u$ to $w+\xi^jz\,s^jv$, fixes the constant $c$ and $w$, and multiplies $z^{k+1}$ by $\xi^{j(k+1)}$; the terms in $w$ cancel because $Q(1)=0$. Hence $Q(s)x$ lies over
$(Q(\xi^{k+1})p^tz^{k+1}-rz(\dots))c$, and $Q(s)x=zy$ with $y$ of the standard orders; as $z$ is a unit of $W(C^\flat)$, $y$ is a lift of $(Q(\xi^{k+1})p^tz^k-r(\dots))c$.

(e) By \cref{lem:z-powers}(d) some $z^\nu$ lies in the ideal of modulus $p^{\kappa+1}$ with $(p-1)\nu\le e(n+\kappa)<e(p-1)$, so $\nu<e$. Lower the exponent one step at a time with $Q=q(X-1)$, which kills $s$ on $\tilde Y$ by (b): the step from $k+1$ is free by (d) if $Q(\xi^{k+1})$ is a unit; otherwise use \cref{lem:z-powers}(a), at the
cost $v_p(k+1)+1\le m$, as $k+1<e\le p^m$. By (c) at most $\deg Q=\deg q+1$ steps are costly, so $p^t\in J^{p^{\kappa+1}}_0(i)$ with $t\le m(\deg q+1)\le\kappa$; then $p^\kappa$ lies there, and Nakayama's lemma removes the modulus.

(f) Take a root $\varpi$ of $X^e-p$ and a primitive $e$th root of unity $a\in\F_{p^f}$, and let $U$ be the stabiliser of $\varpi$ in the fixer of the $(p^f-1)$th roots of unity. It is open, and normal: an element $n$ of $U$ fixes $\varpi$ and the root of unity $g^{-1}\varpi/\varpi$, hence $g^{-1}\varpi$. Its index is prime to $p$: every $g$ raises the roots of unity of order prime to $p$ to a power $p^n$, so $g^f$ lies in the fixer as $p^f\equiv1$; an element $v$ of the fixer multiplies
$\varpi$ by the root of unity $v\varpi/\varpi$, which it fixes, so $v^e\in U$; hence the finite group $G_p/U$ has exponent dividing $fe$, which is prime to $p$. Take a chart with $\varpi^\flat$ untilting to $\varpi$; then $U$ is the set of the elements fixing $\Lambda$ and $\theta(z)$, and its preimage is $\Gamma'$. Inertia permutes the
towers of $e$th roots of $p$ transitively, so for every $l$ there is an inertial $t$ with $tz=[\varepsilon]^lz$, which fixes the constants (inertia fixes $W(\F_{p^f})$) and $\theta(z)$, as $\theta([\varepsilon])=1$: these are the Kummer elements. An inertial $s$ multiplies $z$ by the Teichm\"uller lift $[a]$, of order $e$; its powers
multiply $z$ by $[a]^k$ and fix $\Lambda$. For $r<p$ take $f=\operatorname{lcm}(1,\dots,r)$, prime to $p$; then $p^i-1\mid p^f-1$ for $i\le r$, and $\operatorname{lcm}(q^i-1)_{i\le r}\le\prod_{i\le r}q^i\le q^{r^2}$. As
$p\nmid e$, $d=v_p(e)+1\le1$.
\end{proof}

The tools of this subsection give the walks.

\begin{proposition}[Walks]\label{prop:walks}
Let two paired sides have jumps in opposite windows and killed cokernels.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (The rule and the walk.) A move is safe if a power of $p$ times a power of $E$ kills the cokernel of the Tate dual side and the orders of the move and the depth of the point at rest add up to the rule bound;
standard points at cuts are carried along by Frobenius, and at each cut one side moves to a stop, rests while the other moves, and goes on. This derives the scaled cup coboundary condition.
\item (Cuts.) A cut $1$ to $2J+1$ letters back from each letter gives the bound, for two sizes of far windows (sparse thick letters, or any pattern).
\item (Long gap.) If $E^s$ kills the cokernel at $i$ and $p^\kappa$ at $i.\mathrm{back}(l)$, the jumps at $i$ and the $l-1$ letters before it are at most $g$, $3\le p^l$, $A\le p^l\delta$ and $N=s+g\sum_{a<l}p^a<A$, then $p^{4\delta}$ times a constant of the side lifts to a constant modulo
$E^A$ of the extension whose orders at $E$ are raised by $A$ at the jumps $u<-N$.
\item (Deep points.) If every step occurs at $E$ within distance $n$ of $0$, $b$ or $-b$, and $p$ divides no nonzero integer within $n$ of these, the depth can be raised at a cost of $p^{(8n+4)d}$; this gives the cup condition when no jump
lies in $[-a,0)$, or the chart is unramified and the jumps of the second side lie in $[-\eta,0]$.
\item (Few low jumps.) On an unramified chart, a side with few jumps in the low window has a submodule of bounded colength of constants with deep points, which satisfy the cup condition with exponent $0$.
\item (Tame charts.) If a monic $q$ over $\Z_p$ kills the operator induced by an inertia element $s$ with $s(z)=\xi z$, then $p^\kappa$ kills the cokernel as soon as $m(\deg q+1)\le\kappa$, $e\le p^m$ and $p$ is large against $\kappa$ and the
jumps; and tame charts of every ramification index $e\mid p^f-1$ exist when $\Gamma\to G_p$ is onto and $p\nmid f$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The rule is \cref{lem:rule}(c), and the walk, with its moves at each cut, is \cref{lem:walk}; at a plain cut, where one side is down and the other up, a deep enough standard point is a stop (\cref{lem:plain-cuts}(d)), and the scaled cup coboundary condition is \cref{lem:walk}(c).

(b) is \cref{lem:cut-scheme}(b), (c): the cuts are the letters with thin successors, at most $2J+1$ letters apart (\cref{lem:cut-patterns}(a)), or the letters whose shift is less than the start of their far window, one or two letters apart (\cref{lem:cut-patterns}(d)); the costs are \cref{lem:cut-points}(a).

(c) is \cref{lem:long-gap}(e), whose proof multiplies a lift by $f(E)$ with $f$ monic of degree $N$ and takes the $N$th Taylor coefficient of $p^{4\delta}$ times the product.

(d) is \cref{lem:deep-points}(b) for the deepening and \cref{lem:deep-points}(f) for the cup condition.

(e) is \cref{lem:few-low-jumps}(f), (g).

(f) is \cref{lem:tame-charts}(e), (f).
\end{proof}

\subsection{Cup exponents}\label{ss:cup-exponents}
\lean{New.Lift.IsTameType, New.Lift.KummerChart.letterJumps, New.Lift.KummerChart.universalSide, New.Lift.KummerChart.mem_letterJumps, New.Lift.KummerChart.fitsWindows_letterJumps, New.Lift.FitsWindows.neg_add_sub_one_le, New.Lift.KummerChart.le_of_mem_jumpSet_tateDualSide, New.Lift.KummerChart.sum_card_algHom_le_finrank, New.Lift.length_quotient_mul_length_residueField, New.Lift.InClass.sum_jump_le_finrank, New.Lift.lcm_pow_sub_one_le, New.Lift.KummerChart.sum_jumpMultiplicity_le, New.Lift.KummerChart.pow_smul_mem_cupOrthogonal_of_isScaledCupCoboundary, New.Lift.KummerChart.crysCocycles_le_cupOrthogonal_of_no_small_neg_jump, New.Lift.KummerChart.dualDefect_le_of_few_low_weights, New.Lift.KummerChart.dualDefect_eq_zero_and_dualDefect_le, New.Lift.KummerChart.hasCupExponent_any_pattern, New.Lift.KummerChart.hasCupExponent_sparse_thick, New.Lift.KummerChart.linearFrob_comp_subtype, New.Lift.TameChart.linearFrob_eq_one, New.Lift.TameChart.inClass_of_pow_sub_one, New.Lift.exists_tameChart_e_eq_lcm, New.Lift.TameChart.differentBound_le_one, New.Lift.noMultipleNear_of_add_lt, New.Lift.FitsWindows.le_add_add, New.Lift.FitsWindows.neg_add_le_of_opposite, New.Lift.hasCupExponent_of_isTameType}

\begin{lemma}[From sides to lattices]\label{lem:universal-side}
Let $\Gamma\to G_p$ be an open embedding and $\zeta$ assign the embeddings of $O$ to the letters; the jump set at the letter $i$ is $\{0\}$ together with the sets $U(g)$ of the embeddings $g$ with $g\zeta=\theta(\omega(i))$, $\omega(i)$ the Teichm\"uller lift.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (The universal side.) For $L$ in the class, the lattice $L$ with parameter lattice $Z_f(L)$ (all crystalline cocycles, a finitely generated module as $L$ is potentially crystalline) and these jump sets is a side. If for all $Y$ of a class, all pairings and all crystalline cocycles $c$ of $Y$ the cup product of
$c$ and $p^ex$ is a coboundary, then $p^ex$ is orthogonal to the class.
\item (Counting.) An embedding lies over at most one letter, so the numbers of embeddings over the letters add up to at most $\rank_{\Z_p}O$, which is $f_O\cdot\length(O/p)$; the jumps of $L$ in a finite set at one embedding number at most $\rank_OL$; and the multiplicity of a jump at a letter is at most its multiplicity at each
embedding times the number of embeddings over the letter.
\item (Windows.) If the sets $U(g)$ lie in $[-\eta,\eta]\cup\varepsilon[b,b+W]$, so do the jump sets at the letters; for opposite windows, $-(v+v')-1\le b+W+\eta$ and $-(v+v')\le b+W+2\eta$; and $b+n<q$ gives the gap condition for $q$ with radius $n$ around $b$.
\item (Tame descent.) Let $\Gamma\to G_p$ be bijective and $d$ a tame chart. If $X^e-1$ kills the operators of inertia on the periods of a potentially crystalline $Y$, then the inertia elements of $\Gamma'$ act as the identity on the periods, and $Y$ is crystalline over $\Gamma'$ with the same jumps.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Crystalline cocycles of a potentially crystalline lattice form a finitely generated module (\cref{thm:B-padic}(a)); the side is formed by the identity of $Z_f(L)$. The second claim is the definition of the orthogonal, applied to the universal side and to the universal side of each $Y$ paired with it.

(b) Distinct letters have Teichm\"uller lifts that differ by a unit, so their images under $\theta$ differ, and $g\zeta$ determines the letter. Over $\Z_p$, $O/p$ is a vector space over $\F_p$ of dimension $\rank_{\Z_p}O$, which is its length over $O$ times the residue degree of $O$. The sum of the Hodge--Tate multiplicities at one embedding is
$\rank_OL$. The last claim is the definition of the multiplicity at a letter as a sum over the embeddings above it.

(c) The first claim holds since the jump set at a letter is a union of the $U(g)$ and $0$. For the second, $v$ and $v'$ cannot both lie in $-[b,b+W]$, as the windows are opposite, so at most one is below $-\eta$ and neither below $-(b+W)$. The third is immediate.

(d) On inertia, the map $s\mapsto\beta_s$ to the operators on the periods is a homomorphism with open kernel, and $\beta_s^e=1$; by tame inertia theory it is the identity on the stabiliser of $\varpi$ in inertia, which contains the inertia elements of $\Gamma'$. Restricting $Y$ to $\Gamma'$ does not change $\beta$. A potentially crystalline lattice whose periods are fixed by inertia is
crystalline, with the same Hodge--Tate jumps.
\end{proof}

\begin{theorem}[Cup exponents]\label{thm:cup-exponents}
Let $\Gamma\to G_p$ be an open embedding, $\zeta$ assign the embeddings of $O$ to the letters of a chart $k$, and let $L$ be crystalline with jumps in $U'$, where $U$ and $U'$ lie at each letter in $[-\eta,\eta]$ and in opposite far
windows.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Generic primes.) If $k$ is unramified, $p\ge5$, $b_i+W+\eta\le(p-3)a$, $6(a+\eta+W)<b_i$ and $p$ divides no nonzero integer within $6(a+\eta+W)$ of $0$ or $\pm b_i$, then the defect of $L$ for the crystalline lattices with jumps in $U$
vanishes if $U$, $U'$ avoid $[-a,0)$ or $U'\subseteq[-\eta,0]$, and is at most $11f(m(a+1)+\operatorname{rk}L\cdot(W+1))$ times the length of $O/p$ if $L$ has at most $m$ jumps in $[-\eta,\eta]$ at each embedding.
\item (Any pattern.) If $k$ is unramified, $p\ge7$, the far windows of width $V$ start at $b$ at the b-letters and at $G$ at the others, $0<G\le b$, $V+4\eta\le M$, $b<Kp^2$, $2G<Kp$ and $M\le K$, then $p^{10^4(K+\lfloor\log_p2(b+M)\rfloor)}$ times
any crystalline cocycle of $L$ is orthogonal under cup products to the crystalline lattices with jumps in $U$.
\item (Sparse thick letters.) If no three b-letters follow one another along Frobenius orbits with both gaps between $1$ and $J$, and either $k$ is unramified with $p\ge7$ and $10p^J\eta\le b$, or the sign is constant and
$8e\le p^{J+1}$, then with $2e(b+5\eta)\le p^{J+1}\delta$ and $20(J+1+d)\eta+\lfloor\log_p2(b+5\eta)\rfloor\le M$, the exponent $10^3(\delta+(J+1)M)$ works.
\item (Tame types.) If $\Gamma\to G_p$ is onto, each inertia condition $K(s)$ is a tame type (it holds for $X^{e}-1$, $e=\operatorname{lcm}(p^i-1)_{i\le r}$, and for a monic polynomial of degree at most $N$), and
$p>b+6(W+\eta)+r^2(N+1)^2+2$, then $p^{3r^2(N+1)^2+150(\eta+W+1)}$ times any crystalline cocycle of $L$ cups to a coboundary with every crystalline cocycle of a lattice in the class.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $S$ be the universal side of $L$ (\cref{lem:universal-side}(a)). \emph{Vanishing.} All jumps of $S$, of the universal side of a lattice $Y$ with jumps in $U$, and of the Tate dual side are at most $b_i+W+\eta\le(p-3)a$ (\cref{lem:universal-side}(c)), so $E^a$ kills the three cokernels (\cref{lem:z-powers}(f)); as the
chart is unramified, $d=0$, and \cref{lem:deep-points}(f) gives the exponent $H=0$: every crystalline cocycle of $L$ is orthogonal, so the defect vanishes. The two cases pass from the embeddings to the letters by (c) of \cref{lem:universal-side}. \emph{Few low jumps.} \Cref{lem:few-low-jumps}(f), (g) give a $\Z_p$-submodule $V$ of
$Z_f(L)$ that satisfies the cup condition with exponent $0$, so lies in the orthogonal, of colength at most $11\sum_i(n_i(a+1)+r_i(W+1))$. By \cref{lem:universal-side}(b), $n_i\le f\,m\,d_i$ and $r_i\le f\rank_OL\,d_i$ with $d_i$ the number of embeddings over $i$, and $\sum_id_i\le\rank_{\Z_p}O$; passing from lengths over $\Z_p$
to lengths over $O$ divides by the residue degree of $O$, which gives $11f(m(a+1)+\rank_OL\,(W+1))$ times the length of $O/p$.

(b), (c) Apply \cref{lem:cut-scheme}(c), with $M$ for $W$, and \cref{lem:cut-scheme}(b) to the universal sides of $L$ and of the lattices with jumps in $U$; \cref{lem:universal-side}(a) turns the scaled cup coboundaries into orthogonality.

(d) By \cref{lem:tame-charts}(f) there is a tame chart $d$ with $e=\operatorname{lcm}(p^i-1)_{i\le r}\le p^{r^2}$, as $r\le r^2(N+1)^2<p$. Since each $K(s)$ allows $X^e-1$, all lattices of the class and $L$ become crystalline over $\Gamma'$ with the same jumps (\cref{lem:universal-side}(d)), and the jump sets at the letters lie in the windows with $\zeta=1$.
The tame generator is killed on the lattices of the class by a monic $q$ of degree at most $N$, and on $L$ by a monic $q'$ of degree at most $N$ (from $K(s^{-1})$); on the Tate dual of $Y\otimes L$ it is killed by a monic $q''$ of degree at most $N^2$, whose roots are the products of those of $q$ and $q'$. All jumps of the three sides are at most
$b+6(W+\eta)$ (\cref{lem:universal-side}(c)). \Cref{lem:tame-charts}(e) with $m=r^2$ and $\kappa=r^2(N+1)^2\ge r^2(\deg+1)$ for the three polynomials, and $b+6(W+\eta)+\kappa+2<p$, shows that $p^\kappa$ kills the three cokernels. The gap condition with radius $6(\eta+W)$ around $b$ holds by \cref{lem:universal-side}(c), as
$b+6(\eta+W)<p$. \Cref{lem:deep-points}(f) with $a=0$, for which no jump lies in $[-a,0)=\emptyset$, and $d\le1$, gives the exponent $3(\kappa+(48(\eta+W)+4))\le3r^2(N+1)^2+150(\eta+W+1)$.
\end{proof}

\section{Selmer data and the descent}\label{sec:selmer}

The denominator bound of \cref{thm:denominator-bound} asks that the twists by $\vartheta^{-1}_\ell$ of the main summands have short Selmer groups. This section proves that boundedly
many auxiliary primes, \emph{tied} so that tame inertia acts like Frobenius times a \emph{slope}, make the tied Selmer groups of finitely many lattices short
(\cref{thm:descent}). The next section turns the ties into a twist.

\subsection{Selmer data}\label{ss:selmer-data}
Let $E$ be a CM field in $\Omega$, $\ell$ a prime and $O$ the integers of a finite extension of $\Q_\ell$. A \emph{Selmer datum} for a finite set $S_0$ of places and an element $g_0$ is a lattice $T=O^n$ with a Galois action $\rho$,
unramified outside a set $S\subseteq S_0$, a module $Z_w$ of local cocycles at each $w\mid\ell$, and an element $\gamma_*$ acting by a scalar $\zeta_*$ with $\zeta_*^2-1$ a unit, such that $\det(\rho(g)-1)\ne0$ for $g=g_0$ and $g=g_0^{-c}=(g_0^c)^{-1}$.
The \emph{local relations} are the linear relations $\sum_ja_jz(g_j)=0$, $g_j$ in a decomposition group above $\ell$, that hold on the $Z_w$. A class in $H^1(E,T/a)$ is identified with its cocycle vanishing at $\gamma_*$. The \emph{global term}
is the supremum over $a\ne0$ of the lengths of the modules of equivariant maps from $T/a$ to its dual twisted by complex conjugation, the \emph{places term} the sum of the local terms at the places of $S$ prime to $\ell$, and
$\beta_T$ is the sum of these and of the valuations of $\det(\rho(g)-1)$ for $g=g_0,g_0^{-c}$.
\lean{New.Selmer.conjDualHom, New.Selmer.congruenceTerm, New.Selmer.localTerm, New.Selmer.placeTerms, New.Selmer.firstPrimeTerms, New.Selmer.SelmerDatum, New.Selmer.SelmerDatum.globalTerm, New.Selmer.SelmerDatum.placesTerm, New.Selmer.SelmerDatum.firstPrimeTerm, New.Selmer.SelmerDatum.localTerms, New.Selmer.SelmerDatum.β, New.Selmer.SelmerDatum.β_ne_top, New.Selmer.SelmerDatum.isUnit_ζ_sub_one, New.Selmer.SelmerDatum.localRelations, New.Selmer.SelmerDatum.mem_obeying_localRelations_iff, New.Selmer.SelmerDatum.coboundary_mem_obeying_localRelations, New.Selmer.SelmerDatum.length_localCocycles_le_finrank_mul, New.Selmer.SelmerDatum.classRelations, New.Selmer.SelmerDatum.tiedSelmer, New.Selmer.SelmerDatum.apply_γ_eq_zero, New.Selmer.evalConjPair, New.Selmer.evalConjPair_apply, New.Selmer.mem_selmerZ1_of_mem_selmerModule, New.Selmer.IsNewAuxiliaryPrime, New.Selmer.IsTiedPrimes.character_tameGenerator_eq_ite, New.Selmer.IsTiedPrimes.insert_of_isNewAuxiliaryPrime, New.Selmer.smul_mem_span_of_forall_smul_mem, New.Selmer.eq_top_of_stable_of_isUnit, New.Selmer.SelmerDatum.ρ_γ, New.Selmer.SelmerDatum.ρ_conjGal_γ_inv, New.Selmer.SelmerDatum.cyclotomicChar_γ, New.Selmer.SelmerDatum.sahGroup, New.Selmer.SelmerDatum.commutator_γ_mem, New.Selmer.SelmerDatum.commutator_conjGal_γ_mem, New.Selmer.SelmerDatum.sahGroup_le, New.Selmer.SelmerDatum.conjGal_mem_sahGroup, New.Selmer.SelmerDatum.map_eq_one_of_mem_sahGroup, New.Selmer.SelmerDatum.ρ_eq_one_of_mem_sahGroup, New.Selmer.SelmerDatum.sahGroup_le_normalClosure, New.Selmer.SelmerDatum.bijective_γ_smul_sub, New.Selmer.SelmerDatum.cocycle_conj_of_fixed, New.Selmer.SelmerDatum.cocycle_commutator_γ, New.Selmer.SelmerDatum.cocycle_eq_zero_of_sahGroup, New.Selmer.SelmerDatum.exists_mem_sahGroup_isUnit_apply, New.Selmer.SelmerDatum.span_image_sahGroup_eq_top, New.Selmer.length_torsionBy_pi_quot_le, New.Selmer.span_range_smul_single_eq_top, New.Selmer.length_torsionBy_characterModule_le, New.Selmer.smul_apply_eq_zero_of_mem_conjDualHom, New.Selmer.congruenceTerm_le}

Write $W=T/a=(O/a)^n$, $G=\Gal(\Omega/E)$, $g^c$ for the conjugate of $g$ by complex conjugation and $g^{-c}=(g^c)^{-1}$; $W^*$ is the character module $\Hom(W,\Q/\Z)$ with $g$ acting by $y\mapsto\mathrm{cyc}(g)\,y\circ g^{-1}$, and $W^{*c}$ is $W^*$ with $g$ acting as $g^c$. A Selmer datum also asks that $T/\varpi$ be absolutely
irreducible in Burnside's form (the matrices $\rho(g)$ span all matrices), that $\gamma_*$ be inertial at a place of $S$ prime to $\ell$, and that $\sum_{w\mid\ell}(\rank Z_w-n)\le fn$, $f$ the number of infinite places. The group $H$ is generated, as an abstract group, by the commutators $[g,\gamma_*]$ and
$[g,\gamma_*^c]$, $g\in G$.

\begin{lemma}[Classes on the commutator group]\label{lem:selmer-basics}
Let $T$ be a Selmer datum and $a\ne0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Coboundaries obey the local relations, and at each $w\mid\ell$ the restrictions of the cocycles obeying them have length at most $\rank Z_w\cdot\length(O/a)$.
\item $H$ is normal and stable under $g\mapsto g^c$; homomorphisms to commutative groups and $\rho$ are trivial on $H$; and $H$ lies in the normal subgroup generated by the inertia groups above any set containing the places of $S$ prime to $\ell$ and their conjugates.
\item (Sah's identity.) A cocycle $z$ with $z(\gamma_*)=0$ has $z([g,\gamma_*])=(1-\zeta_*)z(g)$, and $z(ghg^{-1})=gz(h)$ when $h$ acts as the identity. A cocycle that vanishes at $\gamma_*$ and on $H$ vanishes.
\item If a submodule of $W$ is stable under a set of matrices spanning all matrices and contains a vector with a unit coordinate, it is $W$.
\item If $g$ acts by a scalar $\alpha$ and $g^{-c}$ by $\alpha'$, then $\Delta=\alpha-\mathrm{cyc}(g^c)\alpha'$ kills $\Hom_G(W,W^{*c})$, and the $\Delta$-torsion of $W^*$ is no longer than that of $W$, which has length at most $n\,v(\Delta)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The coboundary of $b\in W$ lifts to the coboundary of a lift of $b$ in $O^n$, which lies in each $Z_w$, so it obeys every relation that holds on $Z_w$. For the bound, fix a coordinate $i$ and let $\phi(f)$ be the linear form $z\mapsto(\sum_gf(g)z(g))_i$ on $Z_w$, for finitely supported families $f$ of matrices. A function $c$ obeying the relations of $Z_w$ gives the map $f\mapsto(\sum_gf(g)c(g))_i$ to $O/a$, which kills $\ker\phi$ (row $i$ of a family in $\ker\phi$, the other
rows set to zero, is a relation on $Z_w$) and determines $c$ (take for $f$ the families with one nonzero entry). Hence the module embeds into the $O$-linear maps from $\mathrm{im}\,\phi$ to $O/a$, and $\mathrm{im}\,\phi$ lies in the dual of $Z_w$, free of rank at most $\rank Z_w$.

(b) $g'[g,\delta]g'^{-1}=[g'g,\delta][g',\delta]^{-1}$ shows normality, and $[g,\gamma_*]^c=[g^c,\gamma_*^c]$ stability under conjugation. A homomorphism to a commutative group kills commutators. As $\gamma_*$ and $\gamma_*^c$ act by scalars, $\rho$ kills the commutators. Finally $\gamma_*$ and $\gamma_*^c$ lie in inertia groups above
such a set, hence in its normal closure, and so does every commutator with them.

(c) By the cocycle rule, $z(\gamma_*^{-1})=-\gamma_*^{-1}z(\gamma_*)=0$ and $z(g^{-1})=-g^{-1}z(g)$, so $z(\gamma_*g^{-1}\gamma_*^{-1})=\zeta_*z(g^{-1})$ and $z(g\gamma_*g^{-1}\gamma_*^{-1})=z(g)-\zeta_*z(g)$. If $h$ acts as the identity, $z(ghg^{-1})=z(g)+gz(h)-ghg^{-1}z(g)=gz(h)$. If $z$ vanishes on $H$, then $(1-\zeta_*)z(g)=0$, and $1-\zeta_*$ is a unit as
$\zeta_*^2-1$ is.

(d) If $u$ has a unit coordinate $u_j$, the matrix whose only nonzero column is the $j$th, a lift of $m/u_j$, takes $u$ to $m$; such matrices are combinations of the given ones.

(e) An equivariant $\eta$ satisfies $\eta(gu)=g\cdot\eta(u)$; as $g$ acts on $W$ by $\alpha$ and on $W^{*c}$ by $\mathrm{cyc}(g^c)\alpha'$ (the action of $g^c$ on $W^*$ is by $\mathrm{cyc}(g^c)$ times the transpose inverse of $\rho(g^c)$, which is $\alpha'$), $\Delta\eta=0$. A character killed by $\Delta$ is a character of $W/\Delta W$, which has as many elements as
$W[\Delta]$; and $W[\Delta]=\prod_j(O/a)[\Delta]$ has length at most $n\,v(\Delta)$.
\end{proof}

\begin{lemma}[Sah]\label{lem:sah}
Let $H$ be the group generated by the commutators $[g,\gamma_*]$ and $[g,\gamma_*^c]$. If a cocycle vanishing at $\gamma_*$ has a value with a unit coordinate, its values on $H$ span $T/a$. If $g$ acts by a scalar $\alpha$, $g^{-c}$ by $\alpha'$ and the image of
$\rho$ spans all matrices, the global term is at most $n\,v(\alpha-\mathrm{cyc}(g^c)\alpha')$.
\end{lemma}

\begin{proof}
For the first claim, let $z(g)$ have a unit coordinate. By \cref{lem:selmer-basics}(c), $z([g,\gamma_*])=(1-\zeta_*)z(g)$ has a unit coordinate too, and $[g,\gamma_*]\in H$. The span of $z(H)$ is stable under $G$, since $gz(h)=z(ghg^{-1})$ for $h\in H$, which acts as the identity, and $H$ is normal (\cref{lem:selmer-basics}(b)); by
\cref{lem:selmer-basics}(d) it is $T/a$. For the second claim, by \cref{lem:selmer-basics}(e) $\Delta=\alpha-\mathrm{cyc}(g^c)\alpha'$ kills every equivariant map $\eta\colon W\to W^{*c}$. Evaluation at a basis vector $e$ is injective on these maps: a map vanishing at $e$ vanishes at its translates, which span $W$ because the image of
$\rho$ spans all matrices. Hence $\Hom_G(W,W^{*c})$ embeds into the $\Delta$-torsion of $W^*$, of length at most $n\,v(\Delta)$; take the supremum over $a$.
\end{proof}

\subsection{Auxiliary primes and ties}\label{ss:aux-primes}
\emph{Auxiliary prime data} at a prime $P\ne\bar P$ of norm $\equiv1$ modulo $q$, outside a set $T$, consist of a place of $\Omega$ above $P$, a Frobenius element $\varphi$, the chosen tame generator $\gamma$, and a character to $\Z/q$ that comes
from an idele class character of level $P$ trivial at $T$ and takes the value $1$ at $\gamma$. A set $J$ of \emph{tied primes} consists of a first prime $P_0$, whose Frobenius element lies in a given set $W$, and later primes, all
with auxiliary prime data for $q=\ell^N$ and, for each datum $i$, a \emph{slope} $s_v^{(i)}\in O$, with $s_{P_0}=0$, such that at the primes of nonzero slope for $i$ the Frobenius element and its conjugate inverse satisfy a condition
$V_i$ (typically: they act as the identity on $T_i/\ell^M$). The \emph{ties} of datum $i$ are $z(\gamma_v)=s_vz(\varphi_v)$ and $z(\gamma_v^{-c})=s_vz(\varphi_v^{-c})$, $v\in J$. The \emph{tied Selmer group} $\mathrm{Sel}_a(J)$ modulo $a$ consists of the cocycles with values
in $T/a$, vanishing at $\gamma_*$, unramified outside $S\cup J\cup\bar J$, obeying the local relations and the ties. A prime $P$ with data is \emph{new auxiliary} for datum $i$ if it may be added to $J$ with any slope for $i$.
\lean{New.Selmer.AuxPrimeData, New.IsAuxPrimeDataAt, New.IsAuxiliary, New.Selmer.exists_discreteLog, New.Selmer.valuation_pow_sub_one_lt_one_of_isFrob, New.Selmer.exists_ideleClassChar_of_local, New.Selmer.exists_anticyclotomicChar_of_frob_fixes_roots, New.Selmer.mem_ker_inf_stabilizer_of_mem_normalClosure, New.Selmer.exists_isAuxPrimeDataAt, New.Selmer.reduceModPow, New.Selmer.IsTiedPrimes, New.Selmer.IsTiedPrimes.apply_idOrConjInv_of_slope_ne_zero, New.Selmer.tieRelations, New.Selmer.idOrConjInv_mem_inertiaAbove}
\lean{New.Selmer.affineAction_apply, New.Selmer.affineAction_pow_apply, New.Selmer.affineAction_pow_eq_one, New.Selmer.commute_affineAction, New.Selmer.sub_one_smul_eq_of_commute, New.Selmer.inv_sub_one_smul_eq, New.Selmer.sub_one_smul_eq_of_tame, New.Selmer.lineDirection, New.Selmer.selmerOnLine, New.Selmer.shiftedDet, New.Selmer.eval₂_shiftedDet, New.Selmer.coeff_shiftedDet_card, New.Selmer.tiePolynomial, New.Selmer.selmerAtPoint_zero, New.Selmer.selmerOnLine_zero, New.Selmer.map_smul_eq_of_reduceModPow_eq, New.Selmer.dvd_eval_universalChar_sub_one, New.Selmer.exists_monoidHom_smul_eq_pointTwist_smul, New.Selmer.sub_one_smul_eq_of_isAuxPrimeDataAt, New.Selmer.IsTiedPrimes.frob_sub_one_smul_eq, New.Selmer.IsTiedPrimes.frob_sub_one_smul_tie_eq_zero_of_selmerOnLine, New.Selmer.IsTiedPrimes.relLength_tied_le_sum_ker, New.Selmer.IsTiedPrimes.relLength_tied_le, New.Selmer.IsTiedPrimes.relLength_tieRelations_le_sum_addVal_det}

A prime of $J$ is in particular \emph{auxiliary} for $S_0$: of prime norm, with neither it nor its conjugate in $S_0$, and not conjugate to another prime of $J$. A tied set also asks that for $v\ne P_0$ the character of $P_0$ take the value $1$ at $\varphi_v$ and the characters of the other primes the value $0$, and that no prime of $S_0$ or of $J$ divide the
norm of $P_0$. For characters $h_j$ to $\Z/q$ and a point $x$ the \emph{twist} by $\psi_x(g)=\prod_j(1+x_j)^{h_j(g)}$ is the action $g\mapsto\psi_x(g)\rho(g)$ (\cref{ss:universal-char}); $\mathrm{Sel}(x)$ is its Selmer module.

\begin{lemma}[Characters at auxiliary primes]\label{lem:aux-characters}
Let $E$ be a CM field and $q=\ell^N$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Discrete logarithm.) If $\Nm P=1+qk$ is prime and the residue of a local unit $u$ generates the residue units, some character of $E_P^\times$ to $\Z/q$ sends $u$ to $1$ and kills every $t$ with $t\equiv1$ or $t^k\equiv1$ modulo $P$.
\item If a Frobenius element $\sigma$ at a place above $P\notin T$, $\Nm P=1+nk$, fixes an $n$th root of a $T$-unit $u$, then $u^k\equiv1$ modulo $P$.
\item If the $T$-ideles and the principal ideles generate the finite ideles, a continuous character of $E_P^\times$ killing the $T$-units extends to a character of the idele classes that is, on the $T$-ideles, the character of the component at $P$.
\item (Anticyclotomic characters.) Under the hypothesis of (c), if $P\notin T$, $P\ne\bar P$, $\Nm P=1+qk$ is prime and a Frobenius $\sigma$ at a place $A$ over $P$ fixes $q$th roots of generators of the $T$-units, there is a continuous character $\chi\colon G\to\Z/q$ with value $1$ at the tame generator at $A$
and $\chi(\mathrm{Art}(x))=\theta(x/\bar x)$ for a character $\theta$ of the idele classes trivial on the $T$-ideles congruent to $1$ at $P$.
\item If $q$ is a unit off $T$ and the places of $R$ lie off $T$, the normal closure of the inertia groups above $R$ fixes the $q$th roots of unity and $q$th roots of $T$-units.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Divide out the power of a uniformiser and take the residue; the character of the residue units, cyclic of order $qk$, that sends the generator to $1$ kills the $k$th powers' preimages of $1$: if the residue of $t$ is $g^e$ with $g^{ek}=1$, the order $qk$ of $g$ divides $ek$, so $q\mid e$.

(b) With $y^n=u$, $y=\sigma y\equiv y^{\Nm P}=y\,u^k$ modulo the place, and $y$ is a unit there.

(c) The $T$-ideles map onto the idele classes with kernel the $T$-units, so the character of the component at $P$, which kills the $T$-units, descends; it is continuous as it agrees on the open group of $T$-ideles with a continuous character.

(d) By (b) the discrete logarithm of (a), for a generator $u_0$ of the residue units, kills the $T$-units, and by (c) it extends to an idele class character $\theta$; its kernel is open, containing all powers with exponent its finite index. The existence theorem of class field theory (\cref{thm:B-classfield}(c)) turns $x\mapsto\theta(x/\bar x)$ into a
Galois character $\chi$. The tame generator at $A$ is the Artin symbol of $u_0$ at $P$, whose conjugate has component $1$ at $P$ as $P\ne\bar P$, so $\chi$ takes the value $\theta(u_0)=1$ there.

(e) The inertia groups at places off $T$, and their conjugates, fix the roots of unity of order $q$ (prime to these places) and the $q$th roots of the $T$-units, which are units there; the fixer of these finitely many roots is a normal open subgroup.
\end{proof}

\lean{New.Selmer.unionWithConj, New.Selmer.pointChar, New.Selmer.pointChar_apply}

\begin{lemma}[Ties and the line]\label{lem:untied}
Let $J$ be tied primes for $S_0$, $i$ a datum, and let $\rho$ modulo $\ell^M$ be trivial on inertia outside $S_0$ and at the elements with $V_i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Affine actions.) For a cocycle $c$, $g\mapsto(u\mapsto c(g)+gu)$ is a homomorphism to the affine group. If $g$ acts by a scalar $\alpha$ with $\sum_{i<k}\alpha^i=0$, the $k$th power of its affine map is the identity. If the affine maps of $\varphi$ and $\gamma$ commute, then $(\varphi-1)c(\gamma)=(\gamma-1)c(\varphi)$, and the relation passes
from $\varphi$ to $\varphi^{-1}$ if $\gamma$ acts by a scalar.
\item (Twists.) If $y$ divides all coordinates of $x$, then $y\mid\psi_x(g)-1$. If the $1+x_j$ are $q$th roots of unity modulo $\ell^M$, the twisted matrices act on $(O'/\ell^M)^n$ through a representation $R$, and $R(g)$ is the scalar $\psi_x(g)$ wherever $\rho(g)\equiv1$.
\item (The relation at a point of the line.) Let $x_{P_0}=y$, $x_v=s_vy$ for $v\ne P_0$, and let $\sum_{j<q}\alpha^j\equiv0$ modulo $\ell^M$ whenever $\alpha\equiv1$ modulo $y$. For $z\in\mathrm{Sel}(x)$ and $w$ a prime $v\in J$ or its conjugate, the matrix $(1+y)\rho(\varphi_w)-1$ kills $z(\gamma_w)-s_vz(\varphi_w)$; for $v=P_0$ this needs
$y=0$.
\item The quotient of $\mathrm{Sel}(x)$ by its tied part on $I\subseteq J$ (with $P_0\in I$ only if $y=0$) has length at most $\sum_w\length\ker((1+y)\rho(\varphi_w)-1)$, hence at most $v(P^1(y))$ for the \emph{tie polynomial} $P^1(Y)=\prod_w\det((1+Y)\rho(\varphi_w)-1)$ over $w\in(J\setminus P_0)\cup\overline{(J\setminus P_0)}$.
\item (Release of the first prime.) If $M\le N$ and $\varphi_{P_0}$, $\varphi_{P_0}^{-c}$ act modulo $\ell^M$ as $g_0$, $g_0^{-c}$, adding the relations $z(\gamma_{P_0})=0=z(\gamma_{P_0}^{-c})$ to the Selmer module of $\rho$ modulo $\ell^M$ lowers its length by at most $\sum_{g=g_0,g_0^{-c}}v(\det(\rho(g)-1))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The homomorphism property is the cocycle rule. If $g$ acts by $\alpha$, the $k$th iterate is $u\mapsto\alpha^ku+\sum_{i<k}\alpha^ic(g)$, and $\sum_{i<k}\alpha^i=0$ gives $\alpha^k=1$ as $(\alpha-1)\sum\alpha^i=\alpha^k-1$. Commuting affine maps give $c(\gamma\varphi)=c(\varphi\gamma)$, which by the cocycle rule is
$c(\gamma)+\gamma c(\varphi)=c(\varphi)+\varphi c(\gamma)$. For $\varphi^{-1}$, multiply by $-\varphi^{-1}$ and use $c(\varphi^{-1})=-\varphi^{-1}c(\varphi)$ and that $\gamma$ commutes with $\varphi^{-1}$ on $T/a$.

(b) Each factor $(1+x_j)^{h}-1$ is divisible by $x_j$, hence by $y$, and a product of elements $\equiv1$ modulo $y$ is $\equiv1$. Modulo $\ell^M$, $\psi_x$ is a character $\chi$ (the $1+x_j$ being $q$th roots of unity and $h_j$ having values in $\Z/q$), and $R=\chi\rho$.

(c) Modulo $\ell^M$ the twist is the representation $R$ of (b). Inertia above $S_0$ acts through $R$ by scalars $\equiv1$ modulo $y$, and as the identity near $1$; so each inertial element acts by $\alpha$ with $\sum_{j<q}\alpha^j\equiv0$, and its affine map has order dividing $q$ by (a). As $q$ is prime to the place $v$ (its norm is
$\equiv1$ modulo $q$) and the cocycle is locally constant, the affine maps of inertia at $v$ form a finite group of exponent dividing $q$ on which wild inertia acts as the identity; conjugation by $\varphi_v$ is the $\Nm v$th power on tame inertia, and $\Nm v\equiv1$ modulo $q$, so the affine maps of $\varphi_v$ and $\gamma_v$
commute, and (a) gives $(R(\varphi_w)-1)z(\gamma_w)=(R(\gamma_w)-1)z(\varphi_w)$ at $v$ and, by the same argument at the conjugate place, at $\bar v$. Moreover $\lambda_u(\gamma_v)=[u=v]$ and, for $v\ne P_0$, $\lambda_u(\varphi_v)=[u=P_0]$, so $\psi_x(\gamma_v)=1+s_vy$ and $\psi_x(\varphi_v)=1+y$: the relation reads
$((1+y)\rho(\varphi_w)-1)z(\gamma_w)=s_vyz(\varphi_w)$. If $s_v\ne0$, $V_i$ gives $\rho(\varphi_w)\equiv1$ modulo $\ell^M$, so $s_v((1+y)\rho(\varphi_w)-1)z(\varphi_w)=s_vyz(\varphi_w)$ as well, and the difference is the claim; if $s_v=0$ the claim is the relation itself. At $P_0$ with $y=0$ the point $x$ is $0$ and both
values of $\psi$ are $1$.

(d) The map $z\mapsto(z(\gamma_w)-s_vz(\varphi_w))_w$ has the tied part as kernel and, by (c), its image in $\bigoplus_w\ker((1+y)\rho(\varphi_w)-1)$. The kernel of a matrix $A$ on $(O'/\ell^M)^n$ has length at most $v(\det A)$ (Smith normal form), and the determinant of $(1+y)\rho(\varphi_w)-1$ is the value at $y$ of
$\det((1+Y)\rho(\varphi_w)-1)$, a polynomial with leading coefficient $\det\rho(\varphi_w)$.

(e) At $y=0$ the point $x$ vanishes and $\mathrm{Sel}(0)$ is the Selmer module of $\rho$; by (c) the two tie maps take values in the kernels of $\rho(\varphi_{P_0})-1$ and $\rho(\varphi_{P_0}^{-c})-1$, which act modulo $\ell^M$ as $g_0-1$ and $g_0^{-c}-1$, and (d) concludes.
\end{proof}

\begin{proposition}[Auxiliary primes]\label{prop:aux-primes}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Chebotarev.) For finite sets $S$, $R$ and a neighbourhood $W$ of an element of the normal closure of the inertia groups at the places of $R$ outside $S\cup\bar S$ and not above $\ell$, there is a prime $P\notin R\cup\bar R$ of prime norm with
auxiliary prime data whose Frobenius element lies in $W$ and is killed by the character.
\item The character of $w\in J$ takes the value $1$ at the tame generator of $v$ if $w=v$ and $0$ otherwise.
\item (The relation from tame inertia.) If $\varphi$ is a Frobenius element of norm $\equiv1$ modulo $q$ and $\gamma$ inertial, each inertial element acting by a scalar $\alpha$ with $\sum_{i<q}\alpha^i=0$, then every cocycle has
$(\varphi-1)c(\gamma)=(\gamma-1)c(\varphi)$.
\item Slope $0$ means unramified: if all slopes of datum $i$ vanish, the tied Selmer group lies in the Selmer group without auxiliary primes; a cocycle that vanishes at $\gamma$, $\gamma^{-c}$ of a new auxiliary prime is unramified there.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Take a finite set $T$ of places containing $S$, $\bar S$ and the places above $\ell$, but no other place of $R$, whose ideles together with the principal ideles generate the finite ideles. The $T$-units are finitely generated; let $U$ be the open subgroup fixing the $q$th roots of unity and $q$th roots of a set of generators.
By \cref{lem:aux-characters}(e), $U$ contains the given element $z$, as the relevant inertia groups sit at places off $T$. Chebotarev's theorem (\cref{thm:B-classfield}(d)) gives $P\ne\bar P$ off $T\cup R\cup\bar R$ of prime norm and a Frobenius $\sigma$ at a place $A$ over $P$ such that every Frobenius at $A$ lies in $U$ and has $W$ as a
neighbourhood. As $\sigma$ fixes the roots of unity of order $q$, $\Nm P\equiv1$ modulo $q$; \cref{lem:aux-characters}(d) gives the character $\chi$, with value $1$ at the tame generator; multiplying $\sigma$ by a power of the tame generator gives a Frobenius $\tau\in W$ with $\chi(\tau)=0$. An idele that is a unit off a set
$T'\subseteq T$ closed under conjugation and $\equiv1$ at $P$ is killed by $\theta$, which gives the auxiliary prime data for every $T'\subseteq S\cup\{v\mid\ell\}$.

(b) The character of $w$ takes the value $1$ at its own tame generator by construction. For $v\ne w$ in $J$, $v$ is neither $w$ nor $\bar w$, and the character of $w$ comes from an idele class character of level $w$, unramified outside $w$, $\bar w$; so it kills the inertia at $v$, in particular the tame generator.

(c) The affine maps of inertia at the place form a finite group: the cocycle is locally constant and $\rho$ is trivial on inertia near $1$. Each has $q$th power $1$ by \cref{lem:untied}(a), as it acts by a scalar $\alpha$ with $\sum_{i<q}\alpha^i=0$; $q$ is prime to the place, so wild inertia acts as the identity and the group is a quotient of tame inertia, on
which $\varphi$ acts by the $\Nm$th power, $\Nm\equiv1$ modulo $q$. Hence the affine maps of $\varphi$ and $\gamma$ commute, and \cref{lem:untied}(a) gives the relation, also for $\varphi^{-1}$.

(d) At a prime $v\in J$ outside $S_0$, inertia acts as the identity on $T/a$, so a cocycle restricts on inertia to a homomorphism; it factors through tame inertia, as wild inertia is pro-$p$ with $p\ne\ell$ and the values are $\ell$-power torsion, and the tame quotient is topologically generated by $\gamma_v$. If all slopes of datum $i$ vanish, the
ties read $z(\gamma_v)=0=z(\gamma_v^{-c})$, so $z$ vanishes on inertia at the chosen places above $v$ and $\bar v$, and at the other places above them by $z(g\tau g^{-1})=gz(\tau)$ (\cref{lem:selmer-basics}(c)): $z$ is unramified at $J\cup\bar J$. The same argument applies at a new auxiliary prime.
\end{proof}

\subsection{The count}\label{ss:selmer-count}
\lean{New.Selmer.SelmerDatum.smul_eq_self_of_reduceModPow_eq_one, New.Selmer.SelmerDatum.isLocallyConstant_smul, New.Selmer.SelmerDatum.reductionModule, New.Selmer.SelmerDatum.reductionKer, New.Selmer.SelmerDatum.mem_reductionKer, New.Selmer.SelmerDatum.smul_eq_self_of_mem_reductionKer, New.Selmer.SelmerDatum.mem_reductionKer_of_mem_sahGroup, New.Selmer.SelmerDatum.mem_reductionKer_of_mem_inertiaAbove, New.Selmer.SelmerDatum.mem_obeying_tieRelations_iff, New.Selmer.SelmerDatum.coboundary_mem_obeying_tieRelations, New.Selmer.SelmerDatum.coboundary_mem_selmerModule, New.Selmer.SelmerDatum.apply_first_tameGenerator_eq_zero_of_mem_tiedSelmer, New.Selmer.SelmerDatum.mem_selmerModule_erase, New.Selmer.SelmerDatum.tiedSetting, New.Selmer.SelmerDatum.mem_cocycles_tiedSetting, New.Selmer.SelmerDatum.tiedSetting_avoids, New.Selmer.SelmerDatum.dualSelmer, New.Selmer.SelmerDatum.exists_length_localCocycles_tied_le, New.Selmer.SelmerDatum.length_add_length_tiedSelmer_le, New.Selmer.SelmerDatum.exists_length_cocycles_le, New.Selmer.SelmerDatum.sum_length_localCocycles_placesDividing_le, New.Selmer.SelmerDatum.sum_length_localCocycles_placeOver_le, New.Selmer.SelmerDatum.exists_sum_length_localCocycles_tied_le, New.Selmer.SelmerDatum.exists_length_tiedSelmer_le}
\lean{New.Selmer.isTameGeneratorFor_conjGal_inv, New.Selmer.characterModule_add_apply, New.Selmer.characterModule_zero_apply, New.Selmer.characterModule_eq_zero_of_span, New.Selmer.SelmerDatum.reductionKerInfConj, New.Selmer.SelmerDatum.mem_reductionKerInfConj, New.Selmer.SelmerDatum.isOpen_reductionKerInfConj, New.Selmer.SelmerDatum.sahGroup_le_reductionKerInfConj, New.Selmer.SelmerDatum.mem_reductionKerInfConj_of_mem_inertiaGroup, New.Selmer.SelmerDatum.γ₀_mem_reductionKerInfConj, New.Selmer.SelmerDatum.γ₀_mul_mem_normalClosure_inertiaAbove, New.Selmer.SelmerDatum.exists_isNewAuxiliaryPrime, New.Selmer.SelmerDatum.exists_apply_pair_eq_nsmul, New.Selmer.SelmerDatum.mirrorForm, New.Selmer.SelmerDatum.frobInTameImage, New.Selmer.SelmerDatum.apply_conj_of_mem_dualSelmer, New.Selmer.SelmerDatum.apply_first_tameGenerator_eq_zero_of_mem_dualSelmer, New.Selmer.SelmerDatum.eq_zero_of_mem_dualSelmer_of_forall_sahGroup, New.Selmer.SelmerDatum.dualSelmer_frob_add_conj_frob_eq_zero, New.Selmer.SelmerDatum.mirrorForm_self_eq_zero, New.Selmer.SelmerDatum.mirrorForm_add_swap_eq_zero, New.Selmer.SelmerDatum.mirrorForm_conj_γ_left, New.Selmer.SelmerDatum.mirrorForm_conj_γ_right, New.Selmer.SelmerDatum.mirrorForm_eq_zero, New.Selmer.SelmerDatum.exists_linearMap_apply_eq_dualSelmer_conj, New.Selmer.SelmerDatum.mem_conjDualHom_of_apply_eq, New.Selmer.SelmerDatum.length_dualSelmer_le}

Let $U$ be the kernel of the action on $T/\ell^M$ and on the roots of unity of order $\ell^N$, and $U\cap U^c$ the set of the $g$ with $g,g^c\in U$; for $a\mid\ell^M$, $W$ is a discrete Galois module, its orbit maps factoring through $T/\ell^M$. The \emph{tied setting} is the global duality setting of \cref{thm:B-greenberg-wiles} for
$W$, the primes $S'=S\cup I\cup\bar I$ with $I=J\setminus\{P_0\}$, chosen places above them, the kernel $U$, and at each $v\in S'$ the local cocycles that are restrictions of cocycles obeying the local relations and the ties. Its dual $\mathrm{Sel}^*_a(J)$, for a finite set $R$, is the module of the equivariant homomorphisms $U\to W^*$,
extended by $0$, unramified outside $R\setminus\{P_0,\bar P_0\}$ and obeying reciprocity at the split primes outside it.

\begin{lemma}[The tied setting]\label{lem:tied-setting}
Let $J$ be tied primes with $V_i$ the triviality on $T/\ell^M$, $M<N$ and $a\mid\ell^M$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U$ contains $H$ and the inertia groups at the primes outside $S$; coboundaries obey the ties and lie in the Selmer module; tied classes vanish at $\gamma_{P_0}$, $\gamma_{P_0}^{-c}$ and are unramified at $P_0$, $\bar P_0$.
\item At a prime $v\in J$ outside $S$, or its conjugate, the local cocycles obeying the local relations and the ties are determined by their value at $\varphi_v$ (or $\varphi_v^{-c}$), so form a module no longer than $W$.
\item The local modules above $\ell$ have total length at most $(\#\{w\mid\ell\}+f)\length W$, those at the places of $S$ at most $(\#S+f)\length W$ plus the places term, and those at all of $S'$ at most $(\#S'+f)\length W$ plus the places term.
\item $\length W+\length\mathrm{Sel}_a(J)\le\length Z(\emptyset)$, where $Z(\emptyset)$ is the module of cocycles unramified outside $S'$ with the local conditions of the setting.
\item (Greenberg--Wiles.) For a suitable finite set $R$, $\length Z(\emptyset)+(\#S'+f)\length W\le\length\mathrm{Sel}^*_a(J)+\length W+\sum_{v\in S'}\length L_v$, $L_v$ the local modules.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $H$ acts as the identity through $\rho$ and fixes the roots of unity, as the cyclotomic character is a homomorphism to a commutative group (\cref{lem:selmer-basics}(b)); inertia at primes off $S$ acts as the identity on $T$, and fixes the roots of unity of order $\ell^N$ when the prime is prime to $\ell$. The tame generators and, where the slope is not zero, the
Frobenius elements fix $W$, so the coboundary of $b$ has $(\gamma_v-1)b=0=s_v(\varphi_v-1)b$; with \cref{lem:selmer-basics}(a) it lies in the Selmer module. As $s_{P_0}=0$, the ties at $P_0$ read $z(\gamma_{P_0})=0=z(\gamma_{P_0}^{-c})$, and \cref{prop:aux-primes}(d) makes $z$ unramified there; so $P_0$ can be removed from the
allowed ramification.

(b) A tied cocycle that vanishes at the Frobenius element vanishes at the tame generator by the tie, hence on inertia (\cref{prop:aux-primes}(d)) and on the decomposition group, which Frobenius and inertia generate topologically.

(c) By \cref{lem:selmer-basics}(a) the module at $w\mid\ell$ has length at most $\rank Z_w\cdot\length(O/a)$, and $\sum_w\rank Z_w\le(\#\{w\mid\ell\}+f)n$. At a place of $S$ prime to $\ell$ all classes are allowed, and the local term bounds the excess over $\length W$. On $S$ the ties only shrink the modules; above $I\cup\bar I$ use (b).

(d) Map $W\times\mathrm{Sel}_a(J)\to Z(\emptyset)$ by $(b,z)\mapsto z+\partial b$. It lands in $Z(\emptyset)$ by (a), and it is injective: $z(\gamma_*)=0$ and $(\partial b)(\gamma_*)=(\zeta_*-1)b$, with $\zeta_*-1$ a unit.

(e) This is \cref{thm:B-greenberg-wiles}(a) for the tied setting. Its hypothesis holds: $\gamma_*$ fixes the roots of unity (it is inertial at a place prime to $\ell$), is central modulo $U$ (it acts on $T/\ell^M$ by a scalar), and fixes no nonzero vector, as $\zeta_*-1$ is a unit. The norm of $P_0$ can be avoided by the auxiliary primes of the count:
it is prime to $\ell^N$, no prime of $S'$ divides it, and the inertia groups above its prime divisors lie in $U$. Writing both sides as orders of modules and passing to lengths gives the inequality.
\end{proof}

\begin{lemma}[Reciprocity at conjugate primes]\label{lem:mirror}
In the situation of \cref{lem:tied-setting}, let $\gamma_0$ be the tame generator at $P_0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $U\cap U^c$ is open and contains $H$, $\gamma_0$ and the inertia groups at the primes outside $S_0$; for $h\in H$, $\gamma_0h$ lies in the normal closure of the inertia groups at the places of a set $R\supseteq\{P_0\}\cup S_0\cup\bar S_0$ prime to $\ell$ and not among the later primes of $J$ or their conjugates.
\item For $h\in H$, a finite set $R$ and a neighbourhood $X$ of $\gamma_0h$, there is a new auxiliary prime $P\notin R\cup\bar R$ for datum $i$ whose Frobenius element lies in $X$.
\item The conjugate inverse $\delta^{-c}$ of a normalised tame generator $\delta$ at $B$ is a normalised tame generator at $\bar B$, and the values of a cocycle at an inertial $\tau$, $\tau^{-c}$ are the same multiple of its values at $\delta$, $\delta^{-c}$.
\item A member $y$ of the dual is equivariant on $U$, vanishes at $\gamma_0$ and $\gamma_0^c$, and vanishes if it vanishes on $H$.
\item (Reciprocity.) If $P$ is a new auxiliary prime with $P,\bar P\notin R$ and $\varphi,\varphi^c\in U$, every $z$ in the tied Selmer group with ramification allowed also at $P$, $\bar P$ has $y(\varphi)(tz(\gamma))+y(\varphi^c)(tz(\gamma^{-c}))=0$ for $t\in O$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $U$ is open and conjugation is continuous; $H\subseteq U$ by \cref{lem:tied-setting}(a) and $H^c=H$; inertia at a prime outside $S_0$, and its conjugate, act as the identity. The element $\gamma_0$ is inertial at $P_0$, and $h$ is a product of commutators with $\gamma_*$, $\gamma_*^c$, which lie in inertia groups at places of $S_0\cup\bar S_0$ prime to
$\ell$ (\cref{lem:selmer-basics}(b)).

(b) Apply \cref{prop:aux-primes}(a) with the set $R$ enlarged by the primes dividing the norm of $P_0$, the later primes of $J$ and their conjugates, and with a neighbourhood of $\gamma_0h$ inside $X\cap U\cap U^c$ on which the characters of the primes of $J$ are constant. Characters are trivial on $H$, so their values there are those at
$\gamma_0$: $1$ for $P_0$ and $0$ for the others, as required of a new prime; and $V_i$ holds at $\varphi$ and $\varphi^{-c}$, which lie in $U\cap U^c$.

(c) Conjugate the uniformiser and the root that $\delta$ moves; $\delta^{-1}$ moves it back, and conjugation inverts the root of unity. Inertia acts as the identity on $W$, so the cocycle is a homomorphism on inertia, factoring through the procyclic tame quotient: $\tau=\delta^m$ there, and $\tau^{-c}=(\delta^{-c})^m$.

(d) On a module killed by $\ell^N$ the cyclotomic character acts through its reduction, so equivariance is $y(gug^{-1})=\mathrm{cyc}(g)\,y(u)\circ g^{-1}$. The member is unramified at $P_0$, $\bar P_0$, so it vanishes at $\gamma_0$ and $\gamma_0^c$. If it vanishes on $H$, then for $u\in U$, $[u,\gamma_*]\in H$ gives
$0=y(u)-y(u)\circ\zeta_*^{-1}$, so $y(u)$ kills the image of $1-\zeta_*^{-1}$, which is all of $W$; and $y$ vanishes off $U$.

(e) Reciprocity at the split prime $P$ asks normalised generators at $P$ and $\bar P$; by (c), with $\delta^{-c}$ normalised at the conjugate place, pass to a multiple of $z$ for which the values at $\gamma$, $\gamma^{-c}$ are those at $\delta$, $\delta^{-c}$. The relation is then the reciprocity law that $y$ obeys at $P$, where $z$ may ramify
and $y$ is unramified.
\end{proof}

\begin{theorem}[Greenberg--Wiles count and reciprocity]\label{thm:selmer-count}
Let $J$ be tied primes with $V_i$ the triviality on $T/\ell^M$, $M<N$ and $a\mid\ell^M$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The tied Selmer group is no longer than its dual $\mathrm{Sel}^*_a(J)$, a module of relations at split primes unramified at $P_0$, $\bar P_0$, up to the places term.
\item If some member $z$ of the tied Selmer group has a value with a unit coordinate and, at every new auxiliary prime $P$ with Frobenius $\varphi$ and tame generator $\gamma$, the values of $z$ at $\varphi$, $\varphi^{-c}$ are the values at $\gamma$, $\gamma^{-c}$ of
a tied class that may ramify at $P$, $\bar P$, then the dual group has length at most the global term.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By \cref{lem:tied-setting}(d), (e) and (c), with $\#S'$ the number of primes of the setting,
\begin{align*}&\length W+\length\mathrm{Sel}_a(J)\le\length Z(\emptyset)\\
&\qquad\le\length\mathrm{Sel}^*_a(J)+\length W+\textstyle\sum_{v\in S'}\length L_v-(\#S'+f)\length W\\
&\qquad\le\length\mathrm{Sel}^*_a(J)+\length W+\text{places term},\end{align*}
and the finite length of $W$ cancels. The first prime was removed from the allowed ramification by \cref{lem:tied-setting}(a).

(b) Let $y\in\mathrm{Sel}^*_a(J)$ and put $\Psi_t(h,h')=y(h')(tz(h))-y(h^c)(tz(h'^c))$ on $H\times H$. \emph{First step: $\Psi_t(h,h)=0$.} As $z$ and $y$ vanish at $\gamma_0$, $\gamma_0^c$ and $\gamma_0$ acts as the identity, $\Psi_t$ has the same value at $(h,h)$ and at $(g,g)$, $g=\gamma_0h$. By \cref{lem:mirror}(b) take a new
auxiliary prime whose Frobenius $\varphi$ is so near $g$ that $\Psi_t(\varphi,\varphi)=\Psi_t(g,g)$, by local constancy. By hypothesis some $z'$ has $z'(\gamma)=z(\varphi)$ and $z'(\gamma^{-c})=z(\varphi^{-c})=-z(\varphi^c)$, as $\varphi^c\in U$ acts as the identity; reciprocity (\cref{lem:mirror}(e)) for $z'$ is
$y(\varphi)(tz(\varphi))-y(\varphi^c)(tz(\varphi^c))=0$, that is $\Psi_t(\varphi,\varphi)=0$. \emph{Second step: $\Psi=0$.} $\Psi_t$ is biadditive on $H$ (both $z$ and $y$ are homomorphisms on $H\subseteq U$), so it is alternating: $\Psi_t(h,h')+\Psi_t(h',h)=0$. Conjugating the first argument by $\gamma_*$ multiplies $t$ by $\zeta_*$, and conjugating the
second divides it by $\zeta_*$ (\cref{lem:selmer-basics}(c), \cref{lem:mirror}(d)); subtracting the alternation at $(h,h')$ with the parameter $\zeta_*^{-1}t$ from that at $(\gamma_*h\gamma_*^{-1},h')$ gives $\Psi_{(\zeta_*-\zeta_*^{-1})t}(h,h')=0$ for all $t$, and $\zeta_*-\zeta_*^{-1}=\zeta_*^{-1}(\zeta_*^2-1)$ is a unit. \emph{Third step.} By \cref{lem:sah}
$z(H)$ spans $W$. If $\sum_h\alpha_hz(h)=0$, then $\Psi=0$ shows that $\sum_h\alpha_hy(h^c)$ kills all $tz(h'^c)$, $h'\in H$, which span; so $\eta(z(h))=y(h^c)$ defines a linear map $\eta\colon W\to W^*$. It is equivariant for the twisted action, by the equivariance of $y$ and $gz(h)=z(ghg^{-1})$, so
$\eta\in\Hom_G(W,W^{*c})$. If $\eta=0$, then $y$ vanishes on $H^c=H$, hence vanishes (\cref{lem:mirror}(d)). Hence $y\mapsto\eta$ is injective, and the dual group has length at most the global term.
\end{proof}

\subsection{The descent}\label{ss:descent}
For a uniformiser $\varpi$ with $\varpi^e\mid\ell^M$, the \emph{total tied length} is the sum over the data and the levels $\varpi^k$, $1\le k\le e$, of the lengths of the tied Selmer groups.
\lean{New.Selmer.tilting, New.Selmer.exists_injective_quotSpan_onto_torsion, New.Selmer.isUnit_of_pow_smul_ne_zero, New.Selmer.exists_length_selmerModule_pow_le, New.Selmer.exists_unit_residue_notMem, New.Selmer.sum_lt_sum_of_ne_top, New.Selmer.exists_isTiedPrimes_singleton, New.Selmer.SelmerDatum.finite_tiedSelmer, New.Selmer.SelmerDatum.selmerModule_inf_ker_le, New.Selmer.SelmerDatum.tiedSelmer_le_of_slope_eq_zero, New.Selmer.SelmerDatum.tiedSelmer_insert_inf_ker_le, New.Selmer.SelmerDatum.tiedSelmer_update_le, New.Selmer.SelmerDatum.exists_length_tiedSelmer_insert_le, New.Selmer.SelmerDatum.length_tiedSelmer_le_of_isUnit, New.Selmer.SelmerDatum.length_tiedSelmer_pow_le, New.Selmer.totalTiedLength, New.Selmer.exists_slope_totalTiedLength_lt, New.Selmer.exists_isTiedPrimes_length_tiedSelmer_le, New.Selmer.exists_totalTiedLength_le, New.Selmer.exists_isTiedPrimes_card_le_and_length_le}

\begin{lemma}[Tools of the descent]\label{lem:descent-tools}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Tilting.) Let $\mathrm{ev}_\gamma,\mathrm{ev}_\varphi$ be linear maps from a module to $(O/I)^m$ of finite length, and $C$ a submodule of the source. For $u$ outside at most $m$ residue classes, the kernel of $u\,\mathrm{ev}_\gamma-\mathrm{ev}_\varphi$ on $C$ is no longer than the part of $\ker\mathrm{ev}_\gamma|_C$ that
$\mathrm{ev}_\varphi$ maps into $\mathrm{ev}_\gamma C$.
\item (The exponent.) For a uniformiser $\varpi$ and $k\ge1$, the Selmer module modulo $\varpi^k$ is, for some $i\le k$, no longer than the module modulo $\varpi^i$, and if $i\ne0$ the latter has a member with a value with a unit coordinate.
\item (Room for slopes.) In a local ring whose residue field has $q$ elements, fewer than $q-1$ residues miss the residue of some unit.
\item (The first prime.) For $g_0$ inertial at a place of $S_0$ prime to $\ell$ and a neighbourhood $W$ of $g_0$, there is a prime $P_0$ whose norm no prime of $S_0$ divides such that $\{P_0\}$ with all slopes $0$ is a tied set.
\item (Adding a prime.) Tied Selmer groups are finite. If $P$ is a new auxiliary prime for datum $i$, a cocycle with the ties of $J$ that may ramify also at $P$, $\bar P$ and vanishes at $\gamma$, $\gamma^{-c}$ lies in $\mathrm{Sel}_a(J)$; a member of $\mathrm{Sel}_a(J\cup\{P\})$ lies in $\mathrm{Sel}^P_a(J)$ and satisfies $\mathrm{ev}_\gamma z=s\,\mathrm{ev}_\varphi z$;
and for units $u$ outside at most $2n$ residue classes, adding $P$ with slope $u^{-1}$ gives a group no longer than the part of $\mathrm{Sel}_a(J)$ whose values at $\varphi$, $\varphi^{-c}$ are the values at $\gamma$, $\gamma^{-c}$ of a member of $\mathrm{Sel}^P_a(J)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $C'$ be the sum of all the kernels of $u\,\mathrm{ev}_\gamma-\mathrm{ev}_\varphi$ in $C$, together with the part of $\ker\mathrm{ev}_\gamma$ in question; then $\mathrm{ev}_\varphi C'\subseteq\mathrm{ev}_\gamma C'$. Write $\mathrm{ev}_\gamma C'$ as the image of a map $\pi$ on a free module $\Lambda$ of rank at most $m$ (the preimage of $\mathrm{ev}_\gamma C'$ in
$O^m$), choose $\sigma\colon\Lambda\to C'$ with $\mathrm{ev}_\gamma\circ\sigma=\pi$ and an endomorphism $U$ of $\Lambda$ with $\pi\circ U=\mathrm{ev}_\varphi\circ\sigma$. Off the at most $m$ residual roots of the characteristic polynomial of $U$, $\det(u-U)$ is a unit, and $(u\,\mathrm{ev}_\gamma-\mathrm{ev}_\varphi)\circ\sigma=\pi\circ(u-U)$
is onto $\mathrm{ev}_\gamma C'$. Hence $u\,\mathrm{ev}_\gamma-\mathrm{ev}_\varphi$ has no smaller image on $C'$ than $\mathrm{ev}_\gamma$; every map splits the length of $C'$ into image and kernel, and the image has finite length, so the kernel is no longer.

(b) Let $\varpi^i$ be the exponent of the module modulo $\varpi^k$. Multiplication by $\varpi^{k-i}$ identifies $O/\varpi^i$ with the $\varpi^i$-torsion of $O/\varpi^k$, so the module modulo $\varpi^i$ is the $\varpi^i$-torsion of the module modulo $\varpi^k$, that is, all of it. A member not killed by $\varpi^{i-1}$ has a value with a coordinate not killed by $\varpi^{i-1}$, which is a
unit of $O/\varpi^i$.

(c) The units have $q-1$ residues.

(d) Apply \cref{prop:aux-primes}(a) avoiding the primes that divide the norm of a prime of $S_0$, which include $S_0$. If $v\in S_0$ divided the prime number $\Nm P_0$, then $\Nm P_0\mid\Nm v$ and $P_0$ would divide $\Nm v$. The conditions on later primes are empty.

(e) Tied Selmer groups are modules of maps on a finite quotient of $G$ with values in the finite $W$. The second claim is \cref{prop:aux-primes}(d) at $P$: adding $P$ with slope $0$ gives a tied set whose only new prime is $P$. The third is the definition of the ties at $P$ with slope $s$. For the last, the tie with slope $u^{-1}$ says $u\,\mathrm{ev}_\gamma=\mathrm{ev}_\varphi$ on
$C=\mathrm{Sel}^P_a(J)$; by (a) with $m=2n$ (values at $\gamma$ and $\gamma^{-c}$), off at most $2n$ residues the kernel is no longer than the part of $\ker\mathrm{ev}_\gamma|_C$ that $\mathrm{ev}_\varphi$ maps into $\mathrm{ev}_\gamma C$, and $\ker\mathrm{ev}_\gamma|_C\subseteq\mathrm{Sel}_a(J)$ by the second claim.
\end{proof}

\begin{lemma}[Steps of the descent]\label{lem:descent-steps}
Let $\varpi^e\mid\ell^M$, $M<N$, let $V_i$ be the triviality on $T_i/\ell^M$, and let the residue field have more than $2n_ie+1$ elements. Call a member of $\mathrm{Sel}_a(J)$ \emph{in the tame image} at a new auxiliary prime $P$ if its values at $\varphi$, $\varphi^{-c}$ are the values at $\gamma$, $\gamma^{-c}$ of a member of
$\mathrm{Sel}^P_a(J)$. The \emph{total tied length} is the sum of the lengths of $\mathrm{Sel}_{\varpi^k}(J)$ over the data and $1\le k\le e$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If some member of $\mathrm{Sel}_a(J)$ has a value with a unit coordinate and all members are in the tame image at every new auxiliary prime, then $\mathrm{Sel}_a(J)$ has length at most the global term plus the places term; if all members modulo every $\varpi^k$, $1\le k\le e$, are in the tame image, the same holds for
$\mathrm{Sel}_{\varpi^e}(J)$.
\item (One step.) If for some $1\le k\le e$ some member of the tied Selmer group of $T_i$ modulo $\varpi^k$ is not in the tame image at a new auxiliary prime $P$, then $P$ can be added with a unit slope for $i$ and slope $0$ for the other data so that the total tied length drops.
\item There are tied primes $J'$ with the same $P_0$, at most $\#J$ plus the total tied length of $J$ in number, whose tied Selmer groups modulo $\varpi^e$ have length at most the global term plus the places term.
\item If all slopes are $0$, the total tied length has a bound independent of $N$, $P_0$, $J$ and the data at the primes.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first claim is \cref{thm:selmer-count}(a) and (b). For the second, pass by \cref{lem:descent-tools}(b) to a level $\varpi^k$, $k\le e$, at which the group is no shorter and, unless $k=0$, has a member with a unit value, and apply the first claim there.

(b) At each level $m\le e$, \cref{lem:descent-tools}(e) excludes at most $2n_i$ residues; as the residue field has more than $2n_ie+1$ elements, \cref{lem:descent-tools}(c) gives a unit $u$ good at all levels. Adding $P$ with slope $u^{-1}$ for $i$ and $0$ for the others, no group grows: for the other data the new group lies in the old one by
\cref{lem:descent-tools}(e) (slope $0$), and for $i$ it is no longer than the part in the tame image. At the level $k$ this part is a proper submodule, and a proper submodule of a module of finite length is strictly shorter; so the sum drops.

(c) Among the tied sets $(J',x')$ with the same first prime whose number of primes plus total tied length is at most that of $(J,x)$, take one with the least total tied length. If some member at some level failed to be in the tame image at some new prime, (b) would give a set with one more prime and total length at least $1$
smaller, still in the family, contradicting minimality. Hence (a) applies.

(d) With all slopes $0$ the tied groups lie in the Selmer groups $\mathrm{Sel}(\emptyset)$ without auxiliary primes (\cref{prop:aux-primes}(d)), which are finite and depend on none of these choices.
\end{proof}

\begin{theorem}[Descent]\label{thm:descent}
Let $T_i$ be finitely many Selmer data of ranks $n_i$, unramified outside $S_0$, $g_0$ inertial at a place of $S_0$ prime to $\ell$, $W$ a neighbourhood of $g_0$, and let the residue field have more than $2n_iv(\ell^M)+1$
elements. There is an integer $s$ such that for every $N>M$ there is a set $J$ of at most $s$ tied primes whose tied Selmer groups modulo $\ell^M$ have length at most the global term plus the places term.
\end{theorem}

\begin{proof}
Let $\varpi$ be a uniformiser and $e=v(\ell^M)$, so $\varpi^e$ and $\ell^M$ generate the same ideal and the residue field has more than $2n_ie+1$ elements. Let $b$ bound the total tied length for all slopes $0$ (\cref{lem:descent-steps}(d)); it does not depend on $N$. For $N>M$ take the first prime $P_0$ of \cref{lem:descent-tools}(d), with
Frobenius element in $W$, and $J=\{P_0\}$ with slopes $0$. \Cref{lem:descent-steps}(c) gives a tied set with at most $1+b$ primes whose tied Selmer groups modulo $\varpi^e=\ell^M$ have length at most the global term plus the places term. Take $s=1+b$.
\end{proof}

\subsection{Main summands as Selmer data}\label{ss:main-summand-data}
\lean{New.Selmer.exists_dvd_ell_pow, New.Selmer.ne_top_of_normLength_le, New.Selmer.IsMainSummandLike.nonempty, New.Selmer.IsMainSummandLike.trace_lattice_conjGal, New.Selmer.IsMainSummandLike.conjGal_inv_eq_smul_one, New.Selmer.IsMainSummandLike.isUnit_of_eq_smul_one, New.Selmer.IsMainSummandLike.sum_countP_neg_le, New.Selmer.IsMainSummandLike.sum_finrank_crysCocyclesAt_le, New.Selmer.IsMainSummandLike.normLength_congruenceTerm_le, New.Selmer.IsLatticeIn.normLength_addVal_det_sub_one, New.Selmer.IsMainSummandLike.normLength_localTerm_le, New.Selmer.IsMainSummandLike.normLength_firstPrimeTerms_le, New.Selmer.IsMainSummandLike.normLength_placeTerms_add_firstPrimeTerms_le, New.Selmer.IsMainSummandLike.exists_mem_inertiaAbove_eq_smul_one_isUnit, New.Selmer.IsMainSummandLike.eventually_exists_selmerDatum}

\begin{lemma}[Terms of a main summand]\label{lem:main-summand-terms}
Let $R$ be like a main summand of rank $n$, $u$ a lattice in $R$ over $O$ whose image spans all matrices, and normalise lengths so that $O/\ell$ has length $1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $g$ acts through $u$ by a scalar $y$, then $g^{-c}$ acts by $\mathrm{cyc}(g)^{t-1}y$, and $y$ is a unit.
\item The negative Hodge--Tate jumps, summed over the complex embeddings, number at most $fn$, and the ranks of the crystalline cocycles at the places above $\ell$ add up to at most $n(\#\{w\mid\ell\}+f)$.
\item The global term is at most $n\,v_\ell(n_{\rm ch})$; the local term at each place above $p_0p_1$ prime to $\ell$ is at most $n\,v_\ell(n_{\rm ch})$; the two terms $v(\det(u(g)-1))$ at the tame generator $\gamma$ and $\gamma^{-c}$ add up to at most $2n\,v_\ell(n_{\rm ch})$; in all, the local terms are at most $(4f+2)n\,v_\ell(n_{\rm ch})$.
\item Some inertial element above $p_0p_1$, prime to $\ell$, acts by a scalar $\zeta$ with $\zeta^2-1$ a unit.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As the $u(x)$ span all matrices, it is enough to compare traces against them. Conjugate self-duality on traces, $\tr u(g^c)=\mathrm{cyc}(g)^{-(t-1)}\tr u(g^{-1})$, applied at $x^cg^{-1}$ and at $x^c$, makes both traces multiples of $\tr u((x^c)^{-1})$ with the claimed ratio. A scalar of a lattice element is a unit, as $u(g)$ is invertible over $O$.

(b) An embedding and its conjugate have at most $n$ negative jumps together (\cref{def:main-summand}), and there are $f$ pairs. The rank at $v\mid\ell$ is $n$ plus the number of negative jumps at the embeddings of $v$ (\cref{thm:B-padic}(a)), and each embedding is counted at one place at most.

(c) Take $g$ acting by a scalar $\alpha$ with cyclotomic character $p_l^n$ (\cref{def:main-summand}). By (a), $\alpha-\mathrm{cyc}(g^c)\alpha'=(1-p_l^d)\alpha$ with $d=nt$ ($d=n$ if $t=0$), $\alpha$ a unit and $1\le d\le\mathrm r\mathrm t$; so $v(\alpha-\mathrm{cyc}(g^c)\alpha')=v_\ell(p_l^d-1)\le v_\ell(n_{\rm ch})$ (\cref{lem:lift-settings}(b)), and
\cref{lem:sah} gives the global term. At a place $v$ above $p_0p_1$ prime to $\ell$, a power $m$ prime to $v$ kills the image of inertia and $u$ is trivial on inertia near $1$ (\cref{def:main-summand}). A local cocycle is determined by its value at the tame generator together with its value at a Frobenius $\varphi$ when that first value vanishes: such a cocycle is
unramified, and $\gamma\varphi=\varphi(\varphi^{-1}\gamma\varphi)$ with both $\gamma$ and $\varphi^{-1}\gamma\varphi$ inertial shows that $u(\gamma)$ fixes its value at $\varphi$. Hence the local cocycles have length at most $\length W+\length\ker(u(\gamma)-1)$ for the inertial $\gamma$ of the row, and the local term is at most
$v(\det(u(\gamma)-1))$, which is at most $n\,v_\ell(n_{\rm ch})$ by \cref{def:main-summand}; the valuation of $\det(u(g)-1)$ in $O$, normalised, is that of $\det(R(g)-1)$ in $\bar\Q_\ell$. At most $4f$ places above $p_0p_1$ are prime to $\ell$, and the tame generator gives two more terms.

(d) The scalar $y$ of \cref{def:main-summand}, with $y^{\ell^aj}-1$ a unit for $1\le j\le4r+2$, lies in $O$, being a diagonal entry of $u(\gamma)$, a conjugate of $R(\gamma)$; take $j=2$, $a=0$.
\end{proof}

\begin{proposition}[Main summands are Selmer data]\label{prop:main-summand-data}
Let $R$ be like a main summand and $\gamma$ the tame generator at a chosen place prime to $\ell$. Over all large coefficient rings there is a Selmer datum $T$ for $\gamma$ and the bad places, a lattice in $R$, with places those above
$\ell p_0p_1$, local relations those of the crystalline cocycles above $\ell$, and $\beta_T$ of normalised length at most $(4f+3)\,n\,v_\ell(n_{\rm ch})$.
\end{proposition}

\begin{proof}
Take the lattice $u$ of \cref{lem:main-summand-terms} and the element $\gamma_*$ of \cref{lem:main-summand-terms}(d); the cyclotomic character is trivial at the inertial $\gamma_*$, so by \cref{lem:main-summand-terms}(a) $\gamma_*^{-c}$ acts by the same scalar $\zeta_*$. The places are those above $\ell p_0p_1$, outside which $R$ is unramified; the
modules $Z_w$ are the crystalline cocycles above $\ell$, finitely generated with the rank bound of \cref{lem:main-summand-terms}(b); Burnside's form of irreducibility is the spanning of the image. By \cref{lem:main-summand-terms}(c), the global term is at most $n\,v_\ell(n_{\rm ch})$ and the local terms at most
$(4f+2)n\,v_\ell(n_{\rm ch})$; so $\beta_T$ has normalised length at most $(4f+3)n\,v_\ell(n_{\rm ch})$, and in particular all terms are finite.
\end{proof}

\section{The twisting theorem}\label{sec:twisting}

The descent of \cref{sec:selmer} gives tied primes, not a twist. The ties are the values at the tame generators of a universal character with polynomial coefficients; this section
moves the point of evaluation to a root of unity. Selmer lengths and the values of Stickelberger systems are then valuations of polynomials at that point, and a lemma on roots of unity
keeps all of them small at once (\cref{thm:twisting-general}). For the main summands and the Stickelberger systems of $L$-values this is the twisting theorem
(\cref{thm:twisting}).

\subsection{One universal character}\label{ss:universal-char}
For homomorphisms $h_j\colon\Gal(\Omega/E)\to\Z/q$, $j\in\sigma$, the \emph{universal character} is the polynomial
\[
  \psi_X(g)=\prod_{j\in\sigma}(1+X_j)^{h_j(g)},\qquad 0\le h_j(g)<q,
\]
over the variables $X_j$. At a point $x$ with $(1+x_j)^q=1$ it is a character, and the Selmer module $\mathrm{Sel}(x)$ of $\rho\otimes\psi_x$ modulo $\ell^M$, for a finite set $S$ and a set $\mathcal L$ of relations among the values of cocycles,
is the module of cocycles unramified outside $S$ obeying $\mathcal L$.
\lean{New.Selmer.map_mk_smul, New.Selmer.universalChar, New.Selmer.aeval_universalChar, New.Selmer.eval_universalChar, New.Selmer.aeval_sub_one_universalChar, New.Selmer.IsTiedPrimes.universalChar_eq_one_add_X, New.Selmer.IsTiedPrimes.universalChar_frob, New.Selmer.IsTiedPrimes.universalChar_tame_gen, New.Selmer.finite_selmerModule, New.Selmer.mapRel_single, New.Selmer.mapRel_mapRel, New.Selmer.mapRel_image_cocycleRelations, New.Selmer.relationMatrix, New.Selmer.relationMatrix_apply, New.Selmer.sum_mapDomain_smul_eq_relEval, New.Selmer.mem_matrixKernel_relationMatrix, New.Selmer.eq_zero_of_forall_hom_zmod_eq_zero, New.Selmer.exists_openNormalSubgroup_forall_apply_eq_apply_one, New.Selmer.exists_openNormalSubgroup_forall_eq_zero, New.Selmer.exists_matrix_selmerModule_equiv, New.Selmer.pointTwist, New.Selmer.pointTwist_smul_eq_self, New.Selmer.selmerAtPoint, New.Selmer.exists_matrix_selmerAtPoint_equiv, New.Selmer.exists_isLeast_length_selmerAtPoint, New.Selmer.exists_sharp_polynomial}

The proofs need two pieces of linear algebra over discrete valuation rings, stated here with their proofs.

\begin{lemma}[Maximal minors]\label{lem:sharp-minors}
Let $O$ be a discrete valuation ring, $A$ a matrix over $O$ with columns indexed by a finite set $k$ and any family of rows, and $a\ne0$. The \emph{maximal minors} of $(A,a)$ are the determinants of the square matrices formed by $\#k$ rows of the matrix whose rows are those of $A$ and of $a\cdot1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The kernel of $A$ on $(O/a)^k$ has the length of the module of linear maps to $O/a$ from the quotient of $O^k$ by the lattice spanned by the rows of $A$ and of $a\cdot1$, and this quotient has the same length.
\item The quotient of $O^k$ by the rows of a square matrix $N$ has length $v(\det N)$; if every row of $N$ is a combination of the rows of a matrix $M$, then every common divisor of the maximal minors of $M$ divides $\det N$.
\item The length of the kernel of $A$ on $(O/a)^k$ is the least valuation of a maximal minor of $(A,a)$. For a ring map $\mathrm{ev}\colon\Lambda\to O$ and a matrix $A$ over $\Lambda$ with $\mathrm{ev}(a)\ne0$, the same holds for $\mathrm{ev}(A)$ with the images of the maximal minors over $\Lambda$.
\end{enumerate}
\end{lemma}
\lean{New.Selmer.dvd_det_of_forall_row_mem_span, New.Selmer.exists_span_row_eq_rowLattice, New.Selmer.image_maximalMinors, New.Selmer.isLeast_length_matrixKernel, New.Selmer.isLeast_length_quotient_rowLattice, New.Selmer.length_linearMap_quotSpan, New.Selmer.length_linearMap_quotSpan_of_dvd, New.Selmer.length_matrixKernel_eq_length_linearMap, New.Selmer.length_quotient_span_row, New.Selmer.matrixKernel, New.Selmer.maximalMinors, New.Selmer.mem_matrixKernel, New.Selmer.mem_span_row_mul_diagonal_mul_iff, New.Selmer.rowLattice, New.Selmer.smul_mem_rowLattice}

\begin{proof}
(a) A vector of the kernel is determined by its coordinates, and these are the values at the standard basis of a linear map $O^k\to O/a$ that kills the rows of $A$ and of $a\cdot1$. The quotient $Q$ is finitely generated and killed by $a$; by the structure theorem it is a product of cyclic modules $O/d_i$ with $d_i\mid a$, and
the linear maps $O/d\to O/a$ are the multiples of multiplication by $a/d$, a module of the length of $O/d$.

(b) Write $N=U\,\mathrm{diag}(d)\,V$ with $U$, $V$ invertible (Smith normal form). A vector is a combination of the rows exactly if $d_i$ divides the $i$th coordinate of its product with $V^{-1}$, so the quotient is $\prod_iO/d_i$, of length $\sum v(d_i)=v(\det N)$. If the rows of $N$ are combinations of those of $M$, then by
multilinearity $\det N$ is a combination of the determinants of choices of rows of $M$.

(c) Multiplication by $a$ embeds $O^k$ into the lattice of the rows, so the lattice is free of full rank and is spanned by the rows of a square matrix $N$. Each choice of $\#k$ rows spans a sublattice, whose quotient is at least as long, of length the valuation of the minor by (b); and $\det N$ is a combination of the minors, so
the minor of least valuation divides it. Hence the length of the quotient is the least valuation of a minor, and (a) concludes. A ring map carries the maximal minors of $(A,a)$ onto those of $(\mathrm{ev}A,\mathrm{ev}\,a)$.
\end{proof}

\begin{lemma}[One finite quotient]\label{lem:one-quotient}
Let $E$ be a number field, $S$ a finite set of primes, $G'$ an open subgroup of $\Gal(\Omega/E)$ and $m\ne0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Finitely many locally constant functions on $G'$ are constant on the cosets of one open normal subgroup $G''\subseteq G'$.
\item There is one open normal $G''$ such that, for every abelian group $B$ killed by $m$, every locally constant $z\colon\Gal(\Omega/E)\to B$ that is additive on $G'$ and vanishes on the inertia groups above the primes outside $S$ vanishes on $G''$.
\item For a function $\rho$ to matrices over a ring $\Lambda$, a set $\mathcal L$ of relations, and $G'$, $m$, $S$ as above, there is one matrix $A$ over $\Lambda$ with finitely many columns such that for every $\mathrm{ev}\colon\Lambda\to O'$ and every $O'$-module $B$ killed by $m$ on which $G'$ acts as the identity through
$\mathrm{ev}\,\rho$, the Selmer module of $\mathrm{ev}\,\rho$ in $B^n$ is isomorphic to the kernel of $\mathrm{ev}\,A$ on $B^k$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each function is constant on the cosets of an open subgroup; intersect them and take the normal core, which is open as the index is finite.

(b) The continuous homomorphisms $G'\to\Z/m$ unramified outside the primes above $S$ form a finite set $Y$: they factor through the Galois group of the maximal abelian extension of exponent $m$ of the fixed field of $G'$ unramified outside $S$, which is finite by class field theory (\cref{thm:B-classfield}). By (a) they are constant on
the cosets of some $G''$. The homomorphisms $\chi\colon B\to\Z/m$ separate the points of $B$, and $\chi\circ z$ lies in $Y$; so $z$ vanishes on $G''$.

(c) Let $G''$ be as in (b) and $\mathcal G=\Gal(\Omega/E)/G''$, a finite group. A member $z$ of the Selmer module is additive on $G'$ (it is a cocycle and $G'$ acts as the identity), so it vanishes on $G''$, and $z(gh)=z(g)+gz(h)=z(g)$ for $h\in G''$: it is a function on $\mathcal G$. The unknowns are the coordinates of the values on $\mathcal G$; the equations, linear
with coefficients in $\Lambda$, are the cocycle rule (whose relations are carried by $\mathrm{ev}$ onto those for $\mathrm{ev}\,\rho$), vanishing on the images of the inertia groups outside $S$, and the relations of $\mathcal L$ pushed forward to $\mathcal G$ by adding the matrices over each fibre. A function on $\mathcal G$ gives a member of the
Selmer module exactly if it satisfies the equations, by the identity $\sum_c\mathrm{ev}(f_*(c))w(c)=\sum_g\mathrm{ev}(f(g))w(\pi g)$.
\end{proof}

\begin{proposition}[Selmer lengths are valuations]\label{prop:one-system}
Let the $h_j$ and $\rho$ modulo $\ell^M$ be locally constant.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $a\mid\ell^M$ with $O/a$ finite the Selmer module with coefficients in $O/a$ is finite.
\item There is a matrix $A$ over $O[X]$ with finitely many columns such that $\mathrm{Sel}(x)$ is isomorphic to the kernel of $A(x)$ on a power of $O'/\ell^M$, for every extension $O\to O'$ and every point $x$ over $O'$.
\item There is a set $\mathcal M$ of polynomials such that at every point $x$ over a discrete valuation ring of characteristic zero the length of $\mathrm{Sel}(x)$ is the least valuation of a value $P(x)$, $P\in\mathcal M$.
\item For a point $x_0$ there is a polynomial $P$ with $v(P(x_0))=\mathrm{len}\,\mathrm{Sel}(x_0)$ and $v(P(x))\ge\mathrm{len}\,\mathrm{Sel}(x)$ at every point $x$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The ring $O/\ell^M$ acts on $O/a$, so $\rho$ acts through its reduction, continuously; by \cref{lem:one-quotient}(c), with $G'$ the kernel of $\rho$ modulo $\ell^M$, the Selmer module lies in the set of functions on one finite quotient with values in the finite $(O/a)^n$.

(b) Let $G'$ be an open subgroup on which all $h_j$ vanish and $\rho\equiv1$ modulo $\ell^M$. Over $\Lambda=O[X]$ put $\rho_X(g)=\psi_X(g)\rho(g)$. On $G'$, $\psi_X=1$, so $G'$ acts as the identity through every specialisation on $(O'/\ell^M)^n$, and \cref{lem:one-quotient}(c), with $m=\ell^M$ and $\mathrm{ev}$ the evaluation at $x$ composed with $O\to O'$, gives the matrix: at $X=x$ the matrices $\rho_X(g)$ and the relations are those of $\mathrm{Sel}(x)$.

(c) Take for $\mathcal M$ the maximal minors of $(A,\ell^M)$; by (b) and \cref{lem:sharp-minors}(c) with $\mathrm{ev}$ the evaluation at $x$, the length of $\mathrm{Sel}(x)$, which is that of the kernel of $A(x)$ on $(O'/\ell^M)^k$, is the least valuation of a value $P(x)$, $P\in\mathcal M$; here $\ell^M\ne0$ in $O'$, of characteristic zero.

(d) Take $P\in\mathcal M$ attaining the least valuation at $x_0$; at every other point its valuation is at least the least one, which is the length.
\end{proof}

\subsection{From ties to a line}\label{ss:line}
A Selmer datum $T$ over $O$ has \emph{twisted length at most $b$} for a character $\psi$ if for all large coefficient rings $O'\supseteq O$ the values of $\psi$ lie in $O'$ and $\mathrm{Sel}_Q(T\psi)$, with coefficients in $\mathrm{Frac}(O')/O'$, has length at
most $b$ (normalised so that $O'/\ell$ has length $1$). Say that $M$ is a \emph{torsion level} for $T$ if $M>\beta_T+1$ for each datum and the residue field of $O$ has more than $2\operatorname{rk}(T_i)\,\mathrm{len}(O/\ell^M)+1$ elements.
\lean{New.Selmer.exists_smul_eq_zero_of_mem_selmerModule, New.Selmer.length_selmerModule_divisibleQuot_le, New.Selmer.SelmerDatum.twistedSelmer, New.Selmer.SelmerDatum.divisibleSelmer, New.Selmer.SelmerDatum.divisibleLength, New.Selmer.SelmerDatum.TwistedLengthLe, New.Selmer.SelmerDatum.TwistedLengthLe.mono, New.Selmer.tieRelations_union, New.Selmer.BoundsSelmer, New.Selmer.restrictToLine, New.Selmer.eval₂_restrictToLine, New.Selmer.gaussVal_tiePolynomial_le, New.Selmer.coe_twistRep_pointChar, New.Selmer.SelmerDatum.reduceModPow_eq_one, New.Selmer.SelmerDatum.length_tiedSelmer_erase_le, New.Selmer.SelmerDatum.exists_boundsSelmer_and_eval_dvd, New.Selmer.SelmerDatum.divisibleLength_pointChar_le, New.Selmer.SelmerDatum.exists_boundsSelmer_ellVal_eval_le, New.Selmer.SelmerDatum.twistedLengthLe_pointChar, New.Selmer.SelmerDatum.eventually_reduceModPow_idOrConjInv_eq, New.Selmer.IsTorsionLevel, New.Selmer.TwistPolynomials, New.Selmer.nonempty_twistPolynomials_of_isTiedPrimes, New.Selmer.exists_twistPolynomials}

A polynomial $P$ \emph{bounds} the Selmer module of characters $h_j$ if $\length\mathrm{Sel}(x)\le v(P(x))$ at all points $x$ over all discrete valuation rings of characteristic zero over $O$. The \emph{restriction} of $P$ to the line $X_j=a_jY$ is $P(aY)$. The divisible Selmer group of $T\psi$ is formed with coefficients in $\mathrm{Frac}(O')/O'$; $\mathrm{Sel}_Q(T\psi)$
denotes the cocycles of $T\psi$ vanishing at $\gamma_*$, unramified outside $S\cup Q\cup\bar Q$ and obeying the local conditions of $T$.

\begin{lemma}[From the tied group to the twisted group]\label{lem:tied-to-twisted}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A member of a Selmer group with divisible coefficients is killed by a nonzero element; if the group modulo $a\ne0$ has length less than $v(a)$, the divisible group is no longer than it.
\item (Gauss valuation of the tie polynomial.) If $2n\#I\le s_0$, $n$ the rank, then $v_r(P^1)\le s_0r$ for the tie polynomial $P^1$ of $I$.
\item (Release of the first prime.) If the Selmer group modulo $\ell^M$ tied at all primes of $J$ has length at most the global term plus the places term, and $\varphi_{P_0}$, $\varphi_{P_0}^{-c}$ act modulo $\ell^M$ as $g_0$, $g_0^{-c}$, then the group tied only at the primes of $J\setminus P_0$ has length at most $\beta_T$.
\item (The sharp polynomial on the line.) Let $J$, $N$, $r$, $M$ be as in \cref{prop:line}, and suppose the group tied at $J\setminus P_0$ has length at most $\beta_T$. Then some $P^0$ with $v(P^0(0))\le\beta_T$ has the following property: for a discrete valuation ring $O'$ over $O$ with a map $f$ to $\Z_\ell^{\rm int}$ reflecting divisibility, $y\in O'$
with $v(f(y))\ge r$ and the point $x=(a_vy)_v$ of the line ($a_{P_0}=1$, $a_v=s_v$), some polynomial $P$ bounds the Selmer module of the characters of $J$, and $P(x)$ divides $P^0(y)P^1(y)$ in $\Z_\ell^{\rm int}$.
\item (Roots of unity.) If $P$ bounds the Selmer module of characters $\lambda_v$, the $\zeta_v$ are $q$th roots of unity, $x=(\zeta_v-1)_v$ and $\psi=\prod_v\zeta_v^{\lambda_v}$, then $\mathrm{Sel}(x)$ is the Selmer group $\mathrm{Sel}_J(T\psi)$ modulo $\ell^M$; so if $v(P(x))<M$, then over all large coefficient rings $\mathrm{Sel}_J(T\psi)$ with divisible coefficients has
normalised length at most $v(P(x))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A member takes finitely many values, as it is locally constant on a compact group; the product of the denominators of their coordinates kills it. Let $z$ have exact order $\varpi^k$ with $k>e=v(a)$; then $\varpi^{k-e}z$ has order $\varpi^e$, lies in the $a$-torsion, which is the group with coefficients $a^{-1}O/O\cong O/a$, and spans a
submodule of length $e$, contradicting the hypothesis. Hence $a$ kills the divisible group, which is then contained in the group modulo $a$.

(b) Each of the $2\#I$ factors $\det((1+Y)\rho(\varphi_w)-1)$ has the unit $\det\rho(\varphi_w)$ as coefficient in degree $n$, so its Gauss valuation at radius $r$ is at most $nr$; Gauss valuations add over products (\cref{lem:gauss}(b)).

(c) By \cref{lem:untied}(e), dropping the ties at $P_0$ and $\bar P_0$ costs at most $\sum_{g=g_0,g_0^{-c}}v(\det(\rho(g)-1))$, the first-prime term; $\beta_T$ is the sum of the three terms.

(d) Let $G$ be a polynomial bounding the Selmer module with the ties of $J\setminus P_0$ that is sharp at $0$ (\cref{prop:one-system}(d)); at $0$ the twist is trivial and this module is the tied group, so $v(G(0))\le\beta_T$; let $P^0$ be the restriction of $G$ to the line. Let $P$ bound the module without ties and be sharp at $x$. By \cref{lem:untied}(d) at
the point $x$ (where $\alpha\equiv1$ modulo $y$ gives $\sum_{j<\ell^N}\alpha^j\equiv0$ modulo $\ell^M$, since $v(y)\ge r$ and $M\le Nr$, \cref{lem:gauss}(e)),
\begin{align*}v(P(x))&=\length\mathrm{Sel}(x)\le\length(\text{tied part})+v(P^1(y))\\&\le v(G(x))+v(P^1(y))=v(P^0(y))+v(P^1(y)),\end{align*}
and in $\Z_\ell^{\rm int}$ divisibility is comparison of valuations; the map $f$ carries the inequality there.

(e) At $x=(\zeta_v-1)_v$, $\psi_x(g)=\prod_v\zeta_v^{\lambda_v(g)}$ is the character $\psi$, so the twist at $x$ is $T\psi$. If $v(P(x))<M$, the group modulo $\ell^M$ has length less than $v(\ell^M)$, and (a) bounds the divisible group; the character has the given values in $\bar\Q_\ell$, and normalised lengths do not depend on the large ring.
\end{proof}

\begin{proposition}[Polynomials for a Selmer datum]\label{prop:line}
Let $J$ be tied primes with first prime $P_0$ for a Selmer datum $T$, the datum modulo $\ell^M$ trivial at the elements of property $V_i$, and let $N\ne0$, $2\operatorname{rk}(T)\#J\le s_0$, $r\le1$ and $M\le Nr$. If the Selmer group
modulo $\ell^M$ tied at the primes of $J\setminus P_0$ has length at most $\beta_T$, then a polynomial $P$ bounds the length of the Selmer module of the characters of $J$ at all points, and $v(P(x_0))\le\beta_T+s_0r$ at a point $x_0$
over $\Z_\ell^{\rm int}$ whose coordinates have valuation at least $r$.
\end{proposition}

\begin{proof}
Let $P^0$ be the polynomial of \cref{lem:tied-to-twisted}(d) and $P^1$ the tie polynomial of $J\setminus P_0$. By \cref{lem:gauss}(c) there is $y\in\Z_\ell^{\rm int}$ with $v(y)\ge r$ at which both attain their Gauss valuations of radius $r$. Let $x_0=(a_vy)_v$ be the point of the line; its coordinates have valuation at least
$r$, as the slopes are integral. By \cref{lem:tied-to-twisted}(d) a polynomial $P$ bounds the Selmer module and
\[v(P(x_0))\le v(P^0(y))+v(P^1(y))=v_r(P^0)+v_r(P^1)\le v(P^0(0))+s_0r\le\beta_T+s_0r,\]
using $v_r(P^0)\le v(P^0(0))$ (\cref{lem:gauss}(a)) and \cref{lem:tied-to-twisted}(b), as $2\operatorname{rk}(T)\#(J\setminus P_0)\le s_0$.
\end{proof}

\begin{theorem}[Twist polynomials]\label{thm:twist-polynomials}
Let $T_i$ be finitely many Selmer data and $Y_k$ Stickelberger systems (\cref{ss:stickelberger}), $g_0$ in an inertia group above a place of $S_0$ prime to $\ell$, and let $M$ be a torsion level for $T$. There is an integer $s_0\ge1$
such that for every rational $r>0$ with $s_0r<1$ and every large $N$ there are
\begin{enumerate}[label=\textup{(\alph*)}]
\item a set $Q$ of at most $s_0/2$ primes of prime norm, outside $S_0$, with conjugates outside $S_0$ and $Q$;
\item for each $\mathfrak q\in Q$ a homomorphism $\lambda_{\mathfrak q}$ to $\Z/\ell^N$, onto on inertia at $\mathfrak q$, coming by $y\mapsto y/\bar y$ from an idele class character of modulus $\mathfrak q$ trivial above $\ell$;
\item for each datum and each system a polynomial $P$ over $\Z_\ell^{\rm int}$ in variables $X_{\mathfrak q}$ and a point with coordinates of valuation at least $r$ at which $v(P)\le\beta+s_0r$,
\end{enumerate}
such that for $\ell^N$th roots of unity $\zeta_{\mathfrak q}$, $\psi=\prod\zeta_{\mathfrak q}^{\lambda_{\mathfrak q}}$ and $x=(\zeta_{\mathfrak q}-1)_{\mathfrak q}$: for a system $P(x)=\psi(\Theta_Q)$; for a datum with $v(P(x))<\beta_T+1$ the Selmer group $\mathrm{Sel}_Q(T\psi)$ with divisible
coefficients has length at most $v(P(x))$.
\end{theorem}

\begin{proof}
For $g$ near $g_0$, $g$ and $g^{-c}$ act on each $T_i$ modulo $\ell^M$ as $g_0$ and $g_0^{-c}$ do, and $\vartheta_k(g)\equiv\vartheta_k(g_0)$ modulo $\ell^{M'}$ for each system, $M'$ an integer with $\beta_{Y_k}+1<M'$ for all $k$, as the characters are continuous; let $W$ be such a neighbourhood. \Cref{thm:descent} gives $s$ such that for every $N>M$ there is a
tied set $J$ with first prime Frobenius in $W$, at most $s$ primes, and tied Selmer groups of length at most the global term plus the places term. Let $c\ge1$ bound the ranks of the $T_i$ and the numbers of exponents of the $Y_k$, and put $s_0=2cs+1$. Given $r>0$ with $s_0r<1$, take $N>M$ with $M,M'\le Nr$, and $Q=J$; then $2\#Q\le s_0$.
The characters $\lambda_{\mathfrak q}$ of the primes of $J$ come from idele class characters of modulus $\mathfrak q$ trivial above $\ell$ and take the value $1$ at the tame generator (\cref{prop:aux-primes}(a), (b)), so they are onto on inertia. For a datum, \cref{lem:tied-to-twisted}(c) and \cref{prop:line} give $P$ and the point.
If $v(P(x))<\beta_T+1<M$, \cref{lem:tied-to-twisted}(e) bounds the divisible Selmer group. For a system, \cref{prop:stickelberger-line}(b) gives the polynomial $\psi_X(\Theta_J)$ and the point; at $x=(\zeta_{\mathfrak q}-1)$ its value is $\psi(\Theta_Q)$, by the identity $\psi_x=\psi$ applied to the group ring.
\end{proof}

\subsection{Roots of unity}\label{ss:roots-unity}
Let $v_\rho(g)=\min_i(v(y_i)+\rho i)$ be the Gauss valuation of radius $\rho$ of $g=\sum y_iY^i$ over $\Z_\ell^{\rm int}$, and $\rho_h=1/\varphi(\ell^h)$, the valuation of $\zeta-1$ for $\zeta$ of order $\ell^h$.
\lean{New.Selmer.rootRadius, New.Selmer.totient_pow_pos, New.Selmer.coe_rootRadius, New.Selmer.ellVal_sub_one_eq_rootRadius, New.Selmer.strictMono_totient_pow_succ, New.Selmer.rootRadius_injOn, New.Selmer.eventually_rootRadius_le, New.Selmer.radiusExponents, New.Selmer.mem_radiusExponents, New.Selmer.exists_lt_mul_sum_radiusExponents, New.Selmer.rootsOfValuation, New.Selmer.ellVal_of_mem_rootsOfValuation, New.Selmer.card_rootsOfValuation_mul, New.Selmer.ellVal_eval_add_card_mul, New.Selmer.sum_rootRadius_filter_le_min, New.Selmer.sum_card_rootsOfValuation_mul_le, New.Selmer.exists_card_rootsOfValuation_mul_le, New.Selmer.sum_min_ellVal_sub_le, New.Selmer.exists_isPrimitiveRoot_pow, New.Selmer.exists_sum_min_ellVal_sub_le, New.Selmer.isUnit_one_add_of_ellVal_pos, New.Selmer.exists_rootOfUnity_eval_le_gaussVal_add, New.Selmer.le_add_of_sum_le_sum_add, New.Selmer.freeCoordinate, New.Selmer.eval_freeCoordinate, New.Selmer.exists_ellVal_eval_update_le_add, New.Selmer.exists_ellVal_eval_piecewise_le_add, New.Selmer.exists_rootsOfUnity_ellVal_eval_le_add}

\begin{lemma}[Gauss valuations]\label{lem:gauss}
Let $v$ be the valuation of $\bar\Q_\ell$ with $v(\ell)=1$, on the ring $\Z_\ell^{\rm int}$ of integral elements, and $v_\rho(g)=\min_i(v(y_i)+\rho i)$ for $g=\sum y_iY^i$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Monic polynomials over $\Z_\ell^{\rm int}$ split there; every nonnegative rational number is a valuation; the residue field is algebraically closed. $v(g(y))\ge v_\rho(g)$ if $v(y)\ge\rho$; $v_\rho(g)\le v(g(0))$; and $v_\rho(g)\le\rho d$ if the coefficient of $Y^d$ is a unit.
\item (Gauss's lemma.) $v_\rho(fg)=v_\rho(f)+v_\rho(g)$; $v_\rho(Y-\alpha)=\min(v(\alpha),\rho)$; and $v_\rho(g)=v_0(g)+\sum\min(v(\alpha),\rho)$ over the integral roots $\alpha$ of $g$ with multiplicity, while $v(g(y))=v_0(g)+\sum v(y-\alpha)$ at integral $y$.
\item (Generic points.) For finitely many polynomials there is one $y$ with $v(y)\ge\rho$ at which $v(g(y))=v_\rho(g)$ for all of them.
\item If $v(x)\ge\rho$ and $1\le j\le m$, some $x'$ with $(1+x')^j=1+x$ has $v(x')\ge\rho/m$.
\item If $v(\alpha-1)\ge\rho$ with $\rho\le1$, then $v(\sum_{i<\ell^n}\alpha^i)\ge n\rho$; in particular $v((1+y)^{\ell^N}-1)\ge N\rho$ if $v(y)\ge\rho$. A root of unity of order $\ell^{h+1}$ has $v(\zeta-1)=1/\varphi(\ell^{h+1})$, and $v(\zeta^j-1)=\ell^t/\varphi(\ell^{h+1})$ for $t=v_\ell(j)\le h$; hence if $\rho<1$ and
$v(\zeta-1)\le\rho/m$, then $v(\zeta^j-1)\le\rho$ for $1\le j\le m$.
\end{enumerate}
\end{lemma}
\lean{New.Selmer.ellAddVal, New.Selmer.ellAddVal_apply, New.Selmer.ellVal_add_eq_min_of_ne, New.Selmer.ellVal_congr_norm, New.Selmer.ellVal_eq_top_iff, New.Selmer.ellVal_eq_zero_iff_isUnit, New.Selmer.ellVal_eval_eq_add_sum_roots, New.Selmer.ellVal_eval_eq_of_roots_eq_zero, New.Selmer.ellVal_multiset_prod, New.Selmer.ellVal_neg, New.Selmer.ellVal_pow_sub_one_le, New.Selmer.ellVal_pow_sub_one_of_isPrimitiveRoot, New.Selmer.ellVal_prod, New.Selmer.ellVal_sub_eq_min_of_ne, New.Selmer.ellVal_sub_one_of_isPrimitiveRoot, New.Selmer.ellVal_val_mul, New.Selmer.ellVal_zero, New.Selmer.exists_ellVal_eq, New.Selmer.exists_ellVal_eval_eq_gaussVal, New.Selmer.exists_eq_C_mul_map_residue_ne_zero, New.Selmer.exists_eq_mul_prod_roots, New.Selmer.exists_eval_eq_zero_of_monic, New.Selmer.exists_forall_ellVal_eval_eq_gaussVal, New.Selmer.exists_forall_isUnit_eval, New.Selmer.exists_one_add_pow_eq, New.Selmer.gaussVal, New.Selmer.gaussVal_X_sub_C, New.Selmer.gaussVal_eq_add_sum_roots, New.Selmer.gaussVal_le_coeff, New.Selmer.gaussVal_le_eval, New.Selmer.gaussVal_le_eval_zero, New.Selmer.gaussVal_le_of_isUnit_coeff, New.Selmer.gaussVal_mono, New.Selmer.gaussVal_mul, New.Selmer.gaussVal_one, New.Selmer.gaussVal_prod, New.Selmer.gaussVal_prod_X_sub_C, New.Selmer.gaussVal_zero_comp_C_mul_X, New.Selmer.geom_sum_range_mul, New.Selmer.isAlgClosed_residueField, New.Selmer.le_ellVal_geom_sum, New.Selmer.le_ellVal_sum, New.Selmer.min_ellVal_le_ellVal_add, New.Selmer.min_ellVal_le_ellVal_sub, New.Selmer.norm_coe_le_one, New.Selmer.splits_of_monic}

\begin{proof}
(a) The roots of a monic polynomial are integral over $\Z_\ell^{\rm int}$, which is integrally closed; for $\rho=a/b$ take a root of $Y^b-\ell^a$; the residue field is an algebraic closure of $\F_\ell$, since monic polynomials split. The bound at a point is the ultrametric inequality, and the other two compare the minimum with the terms $i=0$ and $i=d$.

(c) Choose $\pi$ with $v(\pi)=\rho$ and put $Y=\pi Y'$, which turns $v_\rho$ into $v_0$. Write each polynomial as $c$ times one with nonzero reduction, $v(c)=v_0$ (a coefficient of least valuation); the reductions have finitely many roots and the residue field is infinite, so some unit $y'$ avoids them all, and $y=\pi y'$ works.

(b) Evaluate at a point generic for $f$, $g$ and $fg$. For $Y-\alpha$, evaluation at $0$ and the leading coefficient give $\le$, and a generic point gives $\ge$. Write $g=q\prod(Y-\alpha)$ over the integral roots; $q$ has no integral roots, so its roots $\beta$ have $\norm\beta>1$ and $\norm{y-\beta}=\norm\beta$ at integral $y$: $v(q(y))$ is constant, equal to
$v_0(q)=v_0(g)$. Both formulas follow.

(d) The $j$ solutions of $(1+x')^j=1+x$ have product $\pm x$; take one of largest valuation.

(e) $\sum_{i<\ell^n}\alpha^i$ is the product over $h<n$ of $\sum_{i<\ell}\alpha^{i\ell^h}$, each congruent to $\ell$ modulo $\alpha-1$, and $v(\ell)=1\ge\rho$. The valuation of $\zeta-1$ is $1/\varphi(\ell^{h+1})$ by the norm of the cyclotomic uniformiser; writing $j=\ell^tj'$, $\zeta^j$ has order $\ell^{h+1-t}$. For the last claim, $\zeta$ has order $\ell^k$ with $k\ne0$, and
$\ell^{v_\ell(j)}\le m<\varphi(\ell^k)\le\ell^k$ as $m\,v(\zeta-1)\le\rho<1$; so $v(\zeta^j-1)=\ell^{v_\ell(j)}v(\zeta-1)\le m\,v(\zeta-1)\le\rho$.
\end{proof}

\begin{lemma}[One variable]\label{lem:roots-one-variable}
Let $\rho_h=1/\varphi(\ell^h)$ and let $R_h$ be the multiset of the roots of $g$ in $\Z_\ell^{\rm int}$ of valuation $\rho_h$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The $\rho_h$ are distinct, decrease to $0$, and for $\rho,\delta>0$ and $B$ there is $h_0$ with $\delta\sum_{h\in H}1/(h+1)>B$, $H$ the exponents $1\le h\le h_0$ with $\rho_h\le\rho$.
\item At a point $y$ of valuation $r$, $v(g(y))-v_r(g)=\sum_{\alpha\in R}(v(y-\alpha)-r)$ over the roots of valuation $r$; and $\sum_{h\in H}\#R_h\rho_h\le v_\rho(g)$.
\item If $1+\alpha$ is a unit, the sum of $\min(v(\zeta-1-\alpha),1)$ over the primitive $\ell^h$th roots of unity is at most $h+1$; so for a multiset $R$ of such $\alpha$ some $\zeta$ of order $\ell^h$ has $\sum_{\alpha\in R}\min(v(\zeta-1-\alpha),1)\le\#R\rho_h(h+1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\varphi(\ell^{h+1})$ is strictly increasing, and the harmonic series diverges.

(b) The first is \cref{lem:gauss}(b): only the roots of valuation $r$ contribute to the difference, as $v(y-\alpha)=\min(r,v(\alpha))$ for the others, which is $\min(v(\alpha),r)$. For the second, a root lies in at most one $R_h$ ($h\in H$), and its summand $\min(v(\alpha),\rho)$ in $v_\rho(g)=v_0(g)+\sum\min(v(\alpha),\rho)$ is then $\rho_h$.

(c) The numbers $\zeta-1-\alpha$, $\zeta^{\ell^h}=1$, are the roots of $f=(1+\alpha+Y)^{\ell^h}-1$, whose coefficient of $Y$ is $\ell^h(1+\alpha)^{\ell^h-1}$, so $v_1(f)\le h+1$; and $v_1(f)\ge\sum\min(v(\text{root}),1)$ by \cref{lem:gauss}(b). Averaging over the $1/\rho_h$ roots of order $\ell^h$ gives the second claim.
\end{proof}

\begin{proposition}[Roots of unity]\label{prop:roots-of-unity}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $\delta<1$, and let $\delta$ times the sum of $1/(h+1)$ over the exponents $1\le h\le h_0$ with $\rho_h\le\rho$ exceed $B$. If $v_\rho(g)\le B$, then for one of these $h$ and some $\zeta$ of order $\ell^h$, $v(g(\zeta-1))\le v_{\rho_h}(g)+\delta$.
\item Given $s_0$, $\rho>0$, $\beta\ge0$, $\varepsilon>0$ and $m\ge1$ there is $h_0$ such that for finitely many polynomials $P_i$ in at most $s_0$ variables and points $x_i$ with coordinates of valuation at least $\rho$ and
$\sum_iv(P_i(x_i))\le\beta$, there are roots of unity $\zeta_u$ of order dividing $\ell^{h_0}$ with $v(\zeta_u-1)\le\rho/m$ and $v(P_i((\zeta_u^j-1)_u))\le v(P_i(x_i))+\varepsilon$ for all $i$ and $1\le j\le m$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) As $\sum_{h\in H}\#R_h\rho_h\le v_\rho(g)\le B<\delta\sum_{h\in H}1/(h+1)$ (\cref{lem:roots-one-variable}(b)), some $h\in H$ has $\#R_h\rho_h\le\delta/(h+1)$. By \cref{lem:roots-one-variable}(c) some $\zeta$ of order $\ell^h$ has $\sum_{\alpha\in R_h}\min(v(\zeta-1-\alpha),1)\le\delta<1$, so no minimum is $1$, and
\cref{lem:roots-one-variable}(b) at $y=\zeta-1$, of valuation $\rho_h$, gives $v(g(\zeta-1))-v_{\rho_h}(g)\le\sum_{\alpha\in R_h}v(\zeta-1-\alpha)\le\delta$.

(b) \emph{One coordinate.} Let $\delta<1$ with $\delta\sum_{h\in H}1/(h+1)>B$, polynomials $P_i$ and points $x_i$ with $v(x_{ij})\ge\rho$ and $\sum_iv(P_i(x_i))\le B$. Let $g_i$ be $P_i$ with the coordinate $j$ free. By Gauss's lemma, $v_\rho(\prod g_i)=\sum v_\rho(g_i)\le\sum v(P_i(x_i))\le B$, so (a) gives $\zeta$ of order $\ell^h$, $h\in H$, with
$\sum_iv(g_i(\zeta-1))\le\sum_iv_{\rho_h}(g_i)+\delta$. As $v(g_i(\zeta-1))\ge v_{\rho_h}(g_i)$ for each $i$, each term exceeds its lower bound by at most $\delta$; and $v_{\rho_h}(g_i)\le v_\rho(g_i)\le v(P_i(x_i))$ as $\rho_h\le\rho$. Hence replacing $x_{ij}$ by $\zeta-1$ raises each $v(P_i(x_i))$, and their sum, by at most $\delta$.
\emph{All coordinates.} Put $\delta=\min(\varepsilon,1)/(s_0+2)$ and take $h_0$ by \cref{lem:roots-one-variable}(a) with $B=\beta+1$. Moving the at most $s_0$ coordinates in turn, the sum stays at most $\beta+s_0\delta\le\beta+1$, so the hypothesis holds at each step, and each value grows by at most $s_0\delta\le\varepsilon$; the roots of unity have
order dividing $\ell^{h_0}$ and $v(\zeta-1)=\rho_h\le\rho$. \emph{Powers.} For $m\ge1$ apply this, with radius $\rho/m$ and bound $m\beta$, to the polynomials $P_i^{(j)}=P_i((1+X)^j-1)$, $1\le j\le m$, at points $x'_{ij}$ with $(1+x'_{ij})^j=1+x_i$ and $v(x'_{ij})\ge\rho/m$ (\cref{lem:gauss}(d)); then
$P_i^{(j)}(\zeta-1)=P_i(\zeta^j-1)$, and $v(\zeta_u-1)\le\rho/m$.
\end{proof}

\subsection{Stickelberger systems}\label{ss:stickelberger}
Let $\mathrm{Cl}_Q$ be the class group of $U(1)$ of tame modulus $Q$. The value of a function $f$ on the Galois group at an element of the group ring of $\mathrm{Cl}_Q$ is read through the Artin map and extended linearly.
A \emph{Stickelberger system} for $S_0$ and $g_0$ consists of a character $\vartheta$ unramified outside $S_0$ with $\vartheta(g_0)\ne1$, a list of $r$ integers $e_1,\dots,e_r$ and, for every finite set $Q$, an element $\Theta_Q$ of the group ring of
$\mathrm{Cl}_Q$ over $\Z_\ell^{\rm int}$, whose values under characters for $Q$ change by Euler factors $\prod_i(1-\vartheta(\varphi_P)\chi(\varphi_P)\Nm P^{e_i})$ when an auxiliary place $P$ is added. Its number is
\[
  \beta_Y=v\bigl(1(\Theta_\emptyset)\bigr)+2r\,v\bigl(\vartheta(g_0)-1\bigr).
\]
\lean{New.IsFromU1.mono, New.IsFromU1.map, New.IsFromU1.one, New.IsFromU1.mul, New.IsAuxiliary.mono, New.Selmer.U1ClassGroup, New.Selmer.divStarClass, New.Selmer.divStarClass_surjective, New.Selmer.galoisLift, New.IsFromU1.apply_galoisLift, New.Selmer.groupRingEval, New.Selmer.map_groupRingEval, New.Selmer.groupRingEval_sum_single, New.Selmer.eulerFactor, New.Selmer.eulerFactor_nil, New.Selmer.eulerFactor_cons, New.Selmer.eulerFactor_zpow_units, New.Selmer.StickelbergerSystem, New.Selmer.StickelbergerSystem.β, New.Selmer.StickelbergerSystem.norm_twistChar, New.Selmer.StickelbergerSystem.norm_groupRingEval_one_element_le_one, New.Selmer.StickelbergerSystem.β_ne_top, New.Selmer.StickelbergerSystem.groupRingEval_element_union}
\lean{New.Selmer.isFromU1_pointChar, New.Selmer.coe_eval_groupRingEval_universalChar, New.Selmer.le_ellVal_add, New.Selmer.ellVal_eq_of_lt_ellVal_sub, New.Selmer.ellVal_inv_sub_inv, New.Selmer.ellVal_sub_one_le_ellVal_zpow_sub_one, New.Selmer.ellVal_one_sub_mul_eq, New.Selmer.ellVal_one_sub_mul_one_sub_inv_le, New.Selmer.ellVal_eulerFactor_le, New.Selmer.exists_polynomial_one_sub_mul_one_sub_inv, New.Selmer.exists_polynomial_eulerFactor, New.Selmer.one_add_X_pow_sub_one_dvd, New.Selmer.le_ellVal_one_add_pow_sub_one, New.Selmer.exists_ellVal_eval_le_gaussVal, New.Selmer.lineChar, New.Selmer.eval_single_groupRingEval_universalChar, New.Selmer.coe_eval_groupRingEval, New.Selmer.coe_eval_groupRingEval_lineChar, New.Selmer.coe_eval_zero_groupRingEval_lineChar, New.Selmer.norm_natCast_eq_one_of_modEq, New.Selmer.le_ellVal_natCast_sub_one, New.Selmer.StickelbergerSystem.eventually_le_ellVal_sub, New.Selmer.StickelbergerSystem.groupRingEval_element_eq_mul_prod_eulerFactor, New.Selmer.StickelbergerSystem.exists_congruence_lineChar_element, New.Selmer.StickelbergerSystem.ellVal_one_element_singleton_le, New.Selmer.StickelbergerSystem.exists_point_ellVal_universalChar_le}

\begin{lemma}[Stickelberger systems: basic rules]\label{lem:stickelberger-basics}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Characters for $Q$ are closed under enlarging the modulus, under maps of the values, under products, and the trivial character is one; subsets of auxiliary sets are auxiliary.
\item $y\mapsto y/\bar y$ maps the finite ideles onto $\mathrm{Cl}_Q$ (Hilbert 90); a character for $Q$ takes at $g$ with $\mathrm{Art}(y)$ as image the value at the chosen lift of the class of $y/\bar y$. Linear maps commute with evaluation on the group ring.
\item (Several primes.) For $Q$, $I$ disjoint with $Q\cup I$ auxiliary and $\psi$ a character for $Q$, $\psi(\Theta_{Q\cup I})=\psi(\Theta_Q)\prod_{v\in I}\prod_e\prod_\pm(1-(\vartheta\psi)(\varphi_v)^{\pm1}\Nm v^{-e})$. The values of $\vartheta$ have norm $1$, $1(\Theta_Q)$ is integral, and $\beta_Y$ is finite.
\item If $a\equiv b$ and $q\equiv1$ up to valuation $M>v(b-1)$, $\norm a=1$, then $v(1-aq^k)=v(b-1)=v(1-a^{-1}q^k)$; hence the Euler factor has valuation at most $2r\,v(b-1)$ if $M>2r\,v(b-1)$.
\item For units $\alpha$, $c$ there is an integral polynomial $R$ with $v_\rho(R)\le2\rho$ and $R(\zeta-1)=\zeta(1-\alpha\zeta c)(1-(\alpha\zeta)^{-1}c)$ for all integral $\zeta\ne0$; and for a list of $r$ exponents one with $v_\rho(R)\le2r\rho$ and $R(\zeta-1)=\zeta^r\prod_e\prod_\pm(1-(\alpha\zeta)^{\pm1}q^{-e})$.
\item A polynomial vanishing at all $\zeta-1$, $\zeta^q=1$, is divisible by $(1+X)^q-1$. If $(1+X)^jP\equiv R$ modulo $(1+X)^{\ell^N}-1$, $\rho\le1$ and $v_\rho(R)<N\rho$, then $v(P(y))\le v_\rho(R)$ at some $y$ with $v(y)\ge\rho$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Products and images of idele class characters are idele class characters with the same triviality; the modulus may be enlarged.

(b) Hilbert's Theorem 90 for the finite ideles of the CM extension: a norm-one idele is $y/\bar y$. On norm-one ideles the idele character of $\psi$ factors through a homomorphism on $\mathrm{Cl}_Q$, and both sides are its value at the class of $y/\bar y$.

(c) Induction on $I$ by the norm relation of the system, each enlarged set being auxiliary. $\vartheta$ is continuous on a compact group; $1(\Theta_Q)$ is the image of an element of $\Z_\ell^{\rm int}$; $\beta_Y$ is finite because $1(\Theta_\emptyset)\ne0$ and $\vartheta(g_0)\ne1$.

(d) $1-aq^k=(1-b)+(b-a)+a(1-q^k)$, and the last two terms have valuation at least $M>v(1-b)$; $a^{-1}-b^{-1}$ has the valuation of $a-b$ for units.

(e) Take $R=(1-\alpha c(1+X))(1+X-\alpha^{-1}c)$: each factor has a unit coefficient of $X$, so Gauss valuation at most $\rho$; at $X=\zeta-1$ it is $(1-\alpha\zeta c)\zeta(1-(\alpha\zeta)^{-1}c)$. For a list take the product over the exponents, with $c=q^{-e}$.

(f) The $q$ numbers $\zeta-1$ are the distinct roots of the monic $(1+X)^q-1$. For the second, take $y$ with $v(y)\ge\rho$ at which $R$ attains $v_\rho(R)$ (\cref{lem:gauss}(c)). Then $(1+y)^{\ell^N}-1$, of valuation at least $N\rho>v(R(y))$ (\cref{lem:gauss}(e)), divides $(1+y)^jP(y)-R(y)$, so $v(P(y))=v((1+y)^jP(y))=v(R(y))$.
\end{proof}

\begin{proposition}[Stickelberger systems on the line]\label{prop:stickelberger-line}
Let $J$ be tied primes with first prime $P_0$, $\vartheta(\varphi_{P_0})\equiv\vartheta(g_0)$ modulo $\ell^M$, $\beta_Y+1<M\le N\rho$ and $s_0\ge1$ with $2r\#J\le s_0$ and $s_0\rho<1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Let $P(X,0)$ and $R_0(X)$ be the values of $(1+X)^{h_0}$ at $\Theta_J$ and $\Theta_{P_0}$, $h_0$ the character of $P_0$, and $j_0=r\,\#(J\setminus P_0)$. Then $(1+X)^{j_0}P(X,0)\equiv R_0(X)R(X)$ modulo $(1+X)^{\ell^N}-1$, where $R$ collects the Euler factors at the primes
other than $P_0$ and has Gauss valuation at most $2j_0\rho$ at radius $\rho$.
\item $v(P(y))\le\beta_Y+s_0\rho$ at some point $y$ with coordinates of valuation at least $\rho$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Along the line on which all variables but that of $P_0$ vanish, the value of $\psi_X$ at the group ring is that of $(1+X)^{h_0}$ (the other factors are $1$). At a root $X=\zeta-1$ of the modulus, the character $\zeta^{h_0}$ is a character for $J$, and the norm relation of \cref{lem:stickelberger-basics}(c) from $\{P_0\}$ to $J$ gives
$\zeta^{h_0}(\Theta_J)=\zeta^{h_0}(\Theta_{P_0})\prod_{v\ne P_0}\prod_e\prod_\pm(1-a_v^{\pm1}\Nm v^{-e})$ with $a_v=\vartheta(\varphi_v)\zeta^{h_0(\varphi_v)}=\vartheta(\varphi_v)\zeta$, as $h_0(\varphi_v)=1$ for $v\ne P_0$. Let $R$ be the product over $v\ne P_0$ of the polynomials of \cref{lem:stickelberger-basics}(e) for $\alpha=\vartheta(\varphi_v)$ and
$q=\Nm v$; then $v_\rho(R)\le2r\#(J\setminus P_0)\rho=2j_0\rho$, and $(1+X)^{j_0}P(X,0)-R_0(X)R(X)$ vanishes at every $\zeta-1$, so is divisible by the modulus (\cref{lem:stickelberger-basics}(f)).

(b) $R_0(0)=1(\Theta_{P_0})$, and by the norm relation from $\emptyset$ to $\{P_0\}$, $1(\Theta_{P_0})=1(\Theta_\emptyset)\prod_e\prod_\pm(1-\vartheta(\varphi_{P_0})^{\pm1}\Nm P_0^{-e})$. As $\vartheta(\varphi_{P_0})\equiv\vartheta(g_0)$ modulo $\ell^M$, $\Nm P_0\equiv1$ modulo $\ell^N$, $M\le N$ and $M>\beta_Y\ge2r\,v(\vartheta(g_0)-1)$, \cref{lem:stickelberger-basics}(d) gives $v(R_0(0))\le\beta_Y$, so
$v_\rho(R_0)\le\beta_Y$ (\cref{lem:gauss}(a)). With (a), $v_\rho(R_0R)\le\beta_Y+2r\#J\rho\le\beta_Y+s_0\rho\le\beta_Y+1<M\le N\rho$, as $\rho\le1$. \Cref{lem:stickelberger-basics}(f) gives $y$ with $v(y)\ge\rho$ and $v(P(y,0))\le v_\rho(R_0R)\le\beta_Y+s_0\rho$; the point $(y,0,\dots,0)$ has coordinates of valuation at least $\rho$.
\end{proof}

\subsection{The general twisting theorem}\label{ss:twisting-general}
A character $\chi$ is a \emph{small twist} with bound $\varepsilon$ for the data $T_i$, the systems $Y_k$ and a set $Q$ if it comes by $y\mapsto y/\bar y$ from an idele class character of tame level $Q$ trivial above $\ell$, has $\ell$-power order, is
ramified at every prime of $Q$, the Selmer group of each $T_i\chi$ has length at most $\beta_{T_i}+\varepsilon$, $v(\chi(\Theta_Q))\le\beta_{Y_k}+\varepsilon$ for each system, and $\sum v(\chi(\gamma_w)-1)\le\varepsilon$ over the primes $w$ of $Q$ and their conjugates.
\lean{New.Selmer.IsSmallTwist, New.Selmer.IsSmallTwist.mono, New.Selmer.IsSmallTwist.sum_ellVal_tameGenerator_sub_one_le, New.Selmer.exists_map_eq_map_pow_of_isTameGenerator, New.Selmer.eval_aeval, New.Selmer.normLength_ne_top, New.Selmer.exists_nnrat_mul_le, New.Selmer.TwistPolynomials.twist, New.Selmer.TwistPolynomials.twist_apply, New.Selmer.TwistPolynomials.coe_pow_apply_pow_eq_one, New.Selmer.TwistPolynomials.twist_pow, New.Selmer.TwistPolynomials.twist_pow_eq_one, New.Selmer.TwistPolynomials.isFromU1_twist, New.Selmer.TwistPolynomials.exists_mem_inertiaAbove_twist_eq, New.Selmer.TwistPolynomials.ellVal_twist_tameGenerator_sub_one_le, New.Selmer.TwistPolynomials.sum_ellVal_twist_tameGenerator_sub_one_le, New.Selmer.TwistPolynomials.isSmallTwist_twist, New.Selmer.exists_rootsOfUnity_ellVal_eval_le, New.Selmer.exists_anticyclotomic_twist}

\begin{lemma}[Twists by roots of unity]\label{lem:twists-roots}
Let $Q$ and $\lambda_{\mathfrak q}$ be as in \cref{thm:twist-polynomials}, $\zeta_{\mathfrak q}$ roots of unity of order dividing $\ell^N$, and $\psi=\prod_{\mathfrak q}\zeta_{\mathfrak q}^{\lambda_{\mathfrak q}}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\psi^j$ is the twist by the $\zeta^j_{\mathfrak q}$; it has order dividing $\ell^N$ and is a character for $Q$, trivial above $\ell$.
\item For $v\in Q$ and $w=v$ or $\bar v$, $\psi$ takes the value $\zeta_v$ on some inertial element above $w$, and every inertial element above $w$ goes to a power of $\psi(\gamma_w)$; hence $v(\psi(\gamma_w)-1)\le v(\zeta_v-1)$, and if all $v(\zeta_v-1)\le r$, the sum over $w\in Q\cup\bar Q$ is at most $s_0r$.
\item If moreover $s_0r\le\varepsilon<1$ and the polynomials have at $x=(\zeta-1)$ valuations at most $\beta_T+\varepsilon$, $\beta_Y+\varepsilon$, then $\psi$ is a small twist with bound $\varepsilon$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\psi^j(g)=\prod\zeta_{\mathfrak q}^{j\lambda_{\mathfrak q}(g)}$, and products of characters for $Q$ are characters for $Q$ (\cref{lem:stickelberger-basics}(a)).

(b) The characters of the other primes $u$ are unramified at $v$, which is neither $u$ nor $\bar u$, and $\lambda_v$ is onto on inertia; so some inertial $g$ above $v$ has $\psi(g)=\zeta_v$, and at $\bar v$ the conjugate inverse, on which the anticyclotomic $\psi$ takes the same value. As $\psi^{\ell^N}=1$ and $\ell^N$ is a unit at $w$, $\psi$ is trivial on wild inertia and
factors through the procyclic tame quotient, which $\gamma_w$ generates; the inertia groups above $w$ are conjugate and $\psi$ is constant on conjugacy classes. Hence $\zeta_v=\psi(\gamma_w)^k$, and $v(\zeta_v-1)\ge v(\psi(\gamma_w)-1)$ (\cref{lem:stickelberger-basics}(d) for $a^k-1$). There are $2\#Q\le s_0$ terms.

(c) $\psi$ has $\ell$-power order and is a character for $Q$ by (a); it is ramified at every prime of $Q$ because $v(\zeta_v-1)\le r<\infty$, so $\zeta_v\ne1$ is a value on inertia. For a datum, $v(P(x))\le\beta_T+\varepsilon<\beta_T+1$, so the Selmer group has length at most $v(P(x))$; for a system $v(\psi(\Theta_Q))=v(P(x))$; and (b) bounds the
tame values.
\end{proof}

\begin{theorem}[The twisting theorem, general form]\label{thm:twisting-general}
Let $S_0$ contain the places above $\ell$, $g_0$ be inertial at a place of $S_0$ prime to $\ell$, $T_i$ finitely many Selmer data and $Y_k$ finitely many Stickelberger systems, $M$ a torsion level for $T$, and let $m\ge1$ and $\varepsilon>0$. There
are an auxiliary set $Q$ and a character $\psi$ such that each of $\psi,\psi^2,\dots,\psi^m$ is a small twist with bound $\varepsilon$.
\end{theorem}

\begin{proof}
Let $s_0$ be the integer of \cref{thm:twist-polynomials}. Choose a rational $r>0$ with $s_0r\le\varepsilon/2$ and $s_0r<1$, then $h_0$ by \cref{prop:roots-of-unity}(b) for $s_0$, the radius $r$, the bound $\sum_i(\beta_{T_i}+s_0r)+\sum_k(\beta_{Y_k}+s_0r)$, the error $\varepsilon/2$ and $m$, and only then $N\ge h_0$ large enough for
\cref{thm:twist-polynomials}. The twist polynomials come with points at which $v(P)\le\beta+s_0r$; \cref{prop:roots-of-unity}(b) gives roots of unity $\zeta_{\mathfrak q}$ of order dividing $\ell^{h_0}$, hence $\ell^N$, with $v(\zeta_{\mathfrak q}-1)\le r/m$ and $v(P((\zeta^j-1)))\le\beta+s_0r+\varepsilon/2\le\beta+\varepsilon$ for all data, systems
and $1\le j\le m$. By \cref{lem:gauss}(e), $v(\zeta^j_{\mathfrak q}-1)\le r$ for $j\le m$. \Cref{lem:twists-roots}(c) for $\psi^j$, the twist by the $\zeta^j_{\mathfrak q}$, concludes.
\end{proof}

\subsection{Stickelberger systems of \texorpdfstring{$L$}{L}-values}\label{ss:L-value-systems}
A \emph{critical pair} $p=(\nu,z)$ is a character $\nu$ of $U(1)$ of weight $-c$ with $1\le z\le c$; it is \emph{ramified} if the tame part of $\nu$ is nontrivial exactly at the chosen places. For a twist $\xi$ with modulus $Q$ the ratio
$\varrho_p(\xi,s)=\abs{L(z,(\nu\xi^s)^{-1})}/\abs{L(z,\nu^{-1})}$ is taken without the Euler factors at the chosen places and, in the numerator, at $Q$.
\lean{New.Data.CriticalPair.IsTwistMeasure, New.Data.CriticalPair.tamePart_mul_tamePart_apply_eq_one_of_notMem, New.Data.CriticalPair.integralAlgebraicPart_insert, New.Data.CriticalPair.isTwistMeasure_integralAlgebraicPart, New.Data.CriticalPair.hasWeight_mul_upsilonU1, New.Data.CriticalPair.exists_mul_norm_sq_detPeriod_eq, New.Data.CriticalPair.detPeriod_mul_upsilonU1_insert, New.Data.CriticalPair.exists_isIntegralMeasure_norm_sq_detPeriod, New.Data.CriticalPair.exists_isTwistMeasure_of_z_eq_one, New.Data.CriticalPair.exists_isTwistMeasure, New.Selmer.coprime_prod_q_of_isAuxiliary, New.Selmer.tameCharOfAuxiliary, New.Selmer.invAvatar_eq_of_artinMap_eq, New.Selmer.exists_tameChar_invAvatar_eq}
\lean{New.Selmer.not_isChosen_of_notMem_badPlaces, New.Data.CriticalPair.stickelbergerChar, New.Selmer.charUnramifiedAt_zpow_neg_of_notMem_badPlaces, New.Selmer.stickelbergerChar_eq_one_of_mem_inertiaAbove, New.Selmer.stickelbergerChar_tameGenerator_ne_one_and_pow_eq_one, New.Selmer.stickelbergerChar_mul_invAvatar_frob, New.Selmer.exists_finPart_baseChange_eq, New.Data.TameChar.zpowOfAuxiliary, New.Selmer.exists_groupRingEval_eq_of_isIntegralMeasure, New.Selmer.ellVal_stickelbergerChar_tameGenerator_sub_one_le, New.Selmer.apply_insert_eq_mul_eulerFactor, New.Selmer.norm_apply_twist, New.Selmer.exists_stickelbergerSystem_β_le_and_norm_eq, New.Selmer.ellVal_le_of_norm_eq_mul_pow, New.Selmer.exists_stickelbergerSystem_ellVal_ratio_le}

\begin{lemma}[Measures and characters]\label{lem:class-sums}
Let $p=(\nu,z)$ be a ramified critical pair.
\begin{enumerate}[label=\textup{(\alph*)}]
\item ($z\ge2$.) The integral algebraic part is nonzero at the trivial character, is an integral measure at each modulus, is multiplied by $(1-a\Nm v^{-z})(1-a^{-1}\Nm v^{-z})$ when a place $v$ is added, with $a$ the value at a uniformiser of the base change of $\nu\vartheta$, and at a twist equals its value at $1$ times the ratio $\varrho_p$.
\item ($z=1$.) The determinant period $\Lambda(\vartheta)$ on the rank-two unitary group of $\nu\vartheta\upsilon$ (weight $c-1$, $\upsilon$ the splitting character restricted to $\U(1)$) is nonzero, and there is $C\ne0$ independent of $\vartheta$ with $C\norm{\Lambda(\vartheta)}^2$ equal to the norm of the modulus times $\abs{L(1,(\nu\vartheta)^{-1})}^2$ without the Euler factors at the modulus and the chosen places; adding a place of norm $q$ multiplies
$\Lambda$ by $(1-X)(1-qX)$, $X^{-1}$ the Frobenius value; and some $N\ne0$ makes $\norm{n_{\rm ch}N\Lambda}^2$ an integral measure.
\item The product of the norms of an auxiliary set avoiding the bad places is prime to $\ell$ and to the level. An anticyclotomic Galois character of auxiliary modulus $I$ trivial above $\ell$ is the avatar of the inverse of a tame character of weight $0$ and modulus $I$.
\item The character $\vartheta=\vartheta_{p,\delta}$ attached to the base change of $\nu^{-\delta}$ is unramified outside the bad places; at the tame generator of a chosen place $w$ not above $\ell$ it is a root of unity $\ne1$ of order dividing $\Nm w-1$, so $v(\vartheta(g_0)-1)\le v(\Nm w-1)$; and at a Frobenius $\varphi$ off the bad places and the modulus of $\tau$,
$\vartheta(\varphi)\tau^{-1}_{\rm av}(\varphi)=\iota(y)^\delta$ for the value $y$ of the base change of $\nu\tau^\delta$ at the chosen uniformiser.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The integral algebraic part is an integral measure by \cref{prop:algebraic-parts}(a). By \cref{prop:norm-L-value}(c) it is nonzero, and the ratio of the $L$-values at a twist is $L^{\rm alg}_p(\vartheta)/L^{\rm alg}_p(1)$. Adding $v$, the coefficients of the Euler product at $\{v,\bar v\}$ are set to zero, which multiplies it by the two inverse Euler factors; the places
removed for the enlarged modulus are those for the old one together with $v$ and $\bar v$.

(b) $\nu\vartheta\upsilon$ has weight $-(c-1)$ and the product of the tame parts. The exchange identity gives an element $\gamma$ with $\gamma\Lambda=1$ and $\norm\gamma^2=C/(\text{the }L\text{-value product})$ (\cref{lem:exchange-numerics}), and the insertion formula is \cref{prop:norm-L-value}(d) in rank two. The period is a weighted sum of kernel values at points depending only on the
modulus (\cref{prop:norm-L-value}(d)); moving each point by a rational element until it is integral, $N$ times a value is integral, and $n_{\rm ch}$ over the order of the automorphism group of a class clears the weights; so on characters of a given modulus $F$ is $\sum_ac_a\vartheta(u_a)$ with $c_a$ integral away from the modulus.

(c) If the prime $\Nm w$ divided $\ell MN$, then $w$ would be bad. The character $\eta$ with $\psi(\mathrm{Art}\,x)=\eta(x/\bar x)$, restricted to $\U(1)$, kills rational points and integral points $\equiv1$ modulo $I$, so it factors through the class group of tame level $I$ and comes from a tame character $\mu$; then $\psi$ is the avatar of $\mu^{-1}$.

(d) The residue characters of $\nu$ are trivial off the chosen places, so the base change is unramified off the bad places, and $\vartheta$ kills inertia there: the class of an inertial element is the local Artin symbol of a unit. At $w$ the tame generator is the Artin symbol of a unit whose residue generates the residue units, and the residue character of $\nu$ at $w$ is
nontrivial (the pair is ramified), of order dividing $\Nm w-1$. Distinct roots of unity of order dividing $n$ are at distance at least $\norm n$, so $v(\vartheta(g_0)-1)\le v(\Nm w-1)$. At $\varphi$, replace $\varphi$ by a geometric Frobenius, where the avatars are known, and multiply the two values.
\end{proof}

\begin{proposition}[$L$-value systems]\label{prop:L-value-systems}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Twist measures.) For a ramified critical pair there is a function $F$ of tame characters, nonzero at the trivial character, that is at each modulus an integral measure, is multiplied by inverse Euler factors with
denominators $q^l$, $l\in I$, when a place of norm $q$ is added, and has $F(\vartheta)=F(1)\,\Nm Q(\vartheta)^m\varrho_p(\vartheta)^{m+1}$. For $z\ge2$, $I=\{z\}$, $m=0$ and $F$ is an integral multiple of the algebraic part of the $L$-value; for $z=1$,
$I=\{0,1\}$ and $m=1$.
\item (Galois characters.) For $I$ auxiliary for the bad places, every locally constant $\psi$ with $\psi(\mathrm{Art}\,x)=\eta(x/\bar x)$ for an idele class character $\eta$ of modulus $I$ trivial above $\ell$ is the Galois character of a tame
character of weight $0$ and modulus $I$.
\item ($L$-value systems.) Let $w$ be a chosen place not above $\ell$ and $g_0$ its tame generator. There is a Stickelberger system for the bad places and $g_0$ with $\beta_Y\le v(1(\Theta_\emptyset))+4v(\Nm w-1)$ and, for every twist
$\xi$ of auxiliary modulus $Q$ whose Galois character $\psi$ of $\xi^{-1}$ is a character for $Q$,
\[
  \norm{\psi(\Theta_Q)}=\norm{1(\Theta_\emptyset)}\,\norm{\iota_\ell(\varrho_p(\xi,\delta))}^{i},\qquad i=2\text{ if }z=1,\quad i=1\text{ otherwise}.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) is \cref{lem:class-sums}(a) for $z\ge2$, with $I=\{z\}$ and $m=0$, and for $z=1$ the function $F=\norm{n_{\rm ch}N\Lambda}^2$ of \cref{lem:class-sums}(b): adding a place multiplies it by $\abs{(1-X)(1-qX)}^2$, whose factors, read through the conjugate pair of places, are the inverse Euler factors with denominators $q^0$ and $q^1$; and at a twist
$F(\vartheta)=F(1)\Nm Q(\vartheta)\varrho_p(\vartheta)^2$, the constant $C$ cancelling.

(b) is \cref{lem:class-sums}(c).

(c) At an auxiliary modulus $I$ the measure is given by points $u_j$ and coefficients $\alpha_j$ integral at $\iota_\ell$, the norms of the places of $I$ being prime to $\ell$; let $\Theta_I$ be the image of $\sum_j\alpha_j[u_j]$ under $u\mapsto u^{-\delta}$ in the group ring of $\mathrm{Cl}_I$. Then $\psi(\Theta_I)=\iota F(\tau^\delta)$ for $\psi$ the
avatar of $\tau^{-1}$, by (b) and \cref{lem:stickelberger-basics}(b); in particular $1(\Theta_\emptyset)=\iota F(1)\ne0$. Let $\vartheta=\vartheta_{p,\delta}$, unramified off the bad places with $\vartheta(g_0)\ne1$ (\cref{lem:class-sums}(d)), and the exponents those of $I$. Adding a place $v$ multiplies $\iota F(\tau^\delta)$ by
$\prod_e\prod_\pm(1-a^{\pm1}\Nm v^{-e})$ with $a=\vartheta(\varphi)\psi(\varphi)$, by the Euler factors of (a) and \cref{lem:class-sums}(d): this is the norm relation. As at most two exponents occur and $v(\vartheta(g_0)-1)\le v(\Nm w-1)$, $\beta_Y\le v(1(\Theta_\emptyset))+4v(\Nm w-1)$. At a twist $\xi$ of auxiliary modulus $Q$, $\xi^\delta$ is again a twist and $\Nm Q$ is an
$\ell$-adic unit, so $\norm{\psi(\Theta_Q)}=\norm{\iota F(\xi^\delta)}=\norm{\iota F(1)}\norm{\iota\varrho_p(\xi,\delta)}^{m+1}$ with $m+1=i$.
\end{proof}

\subsection{The twisting theorem}\label{ss:twisting}
Put $e'_\ell=(4f+3)\mathrm r\,v_\ell(n_{\rm ch})+2^{-\ell}$, the twist error of \cref{ss:ribet-element}.
\lean{New.Selmer.norm_inv_le_exp_of_ellVal_le, New.Selmer.mapRel_crysRelations_subset, New.Selmer.IsSmallTwist.isAuxTwist, New.Selmer.divisibleSelmerLength_le_divisibleLength, New.Selmer.SelmerDatum.apply_γ_eq_one, New.Selmer.SelmerDatum.TwistedLengthLe.hasDivisibleSelmerLengthLe, New.Selmer.four_mul_ellVal_levelPrime_sub_one_add_le_twistError, New.Selmer.invAvatar_pow, New.Selmer.tamePart_ne_one_of_invAvatar_ne_one, New.Selmer.exists_selmerData_isTorsionLevel, New.Selmer.exists_mFoldTwist_hasDivisibleSelmerLengthLe}

\begin{lemma}[Passing to the main summands]\label{lem:twisting-transfer}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A relation that holds on the crystalline cocycles of $u$ above $\ell$, with coefficients mapped to $O'$, holds on those of the twist of $u\otimes O'$ by a character trivial on the decomposition groups above $\ell$. If a set of relations contains the images of the class relations of $T$, the corresponding Selmer module is no longer than $\mathrm{Sel}_Q(T\psi)$.
\item A character for an auxiliary modulus $Q$ is trivial at $\gamma_*$; a small twist satisfies the auxiliary twist conditions.
\item If $\mathrm{Sel}_Q(T\psi)$ has length at most $b$ over all large rings, then over all large rings some lattice in $\psi R$ on which $\gamma_*$ acts by $\zeta_*$ has crystalline Selmer group for $Q$ and $\gamma_*$ of length at most $b$.
\item $4v(p_i-1)+2^{-\ell}\le e'_\ell$ for $i=0,1$. The avatar of $(\tau^j)^{-1}$ is the $j$th power of that of $\tau^{-1}$, and if it is nontrivial on inertia above $w\in Q$ the tame part of $\tau$ at $w$ is nontrivial.
\item For finitely many representations like main summands there are a coefficient ring and Selmer data $T_i$ for the bad places and the tame generator at a chosen place $w$ prime to $\ell$, with $\beta_{T_i}\le c=(4f+3)\mathrm r\,v(n_{\rm ch})$, and $c+2$ is a torsion level for $T$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $O'$ is finite and torsion-free over $O$, hence projective, so it suffices to test the relation with each $O$-linear form $l\colon O'\to O$. As the character is trivial on the decomposition group, $l$ is equivariant there and $l\circ z$ is a crystalline cocycle of $u$ for each crystalline cocycle $z$ of the twist. Both modules have the same places, so only the relations
differ, and more relations give a smaller module.

(b) $\gamma_*$ is inertial at a place of $S_0$ prime to $\ell$, where the character, of modulus $Q$ disjoint from $S_0$ and $\bar S_0$, is unramified, and its inertia elements are Artin symbols of units; the second claim keeps two clauses of the definition.

(c) The lattice is $T\psi$, conjugate to $\psi R$; $\psi(\gamma_*)=1$ by (b), so $\gamma_*$ still acts by $\zeta_*$, and (a) compares the Selmer groups.

(d) $p_i-1$ divides $n_{\rm ch}$ (\cref{lem:lift-settings}(b)), $4\le(4f+3)\mathrm r$, and $2^{-\ell}$ appears on both sides. The avatar of a power is computed on Artin symbols, which exhaust the abelianised Galois group. An inertial element above $w$ is the local Artin symbol of a unit, and the avatar's value there is the tame part of $\tau$ at the residue.

(e) \Cref{prop:main-summand-data} over all large rings, and arbitrarily large rings have a large residue field; the bound $c$ gives $c+2>\beta_{T_i}+1$.
\end{proof}

\begin{theorem}[The twisting theorem]\label{thm:twisting}
Let $D$ be admissible data, $\iota_\ell\colon\C\to\bar\Q_\ell$ an isomorphism and $R_i$ finitely many $\ell$-adic representations like main summands. There is a character $\tau$ of $U(1)(\Ad)$ of weight $0$, tamely ramified on a finite set
$Q$, such that each power $\xi=\tau^j$, $1\le j\le m$, is ramified at every place of $Q$ and satisfies:
\begin{enumerate}[label=\textup{(\alph*)}]
\item the Galois character $\psi$ of $\xi^{-1}$ is anticyclotomic and trivial above $\ell$; the places of $Q$ have prime norm; $Q$, $\bar Q$ and the bad places are pairwise disjoint; and $\sum_{w\in Q}v(\psi(\gamma_w)-1)\le e'_\ell$;
\item for each $i$ there are an inertial element $\gamma$ away from $\ell$ and a scalar $\zeta$, $\zeta-1$ a unit, such that over all large coefficient rings $\gamma$ acts by $\zeta$ on a lattice in $\psi R_i$ whose crystalline Selmer group for $Q$ and $\gamma$, with
coefficients in $\mathrm{Frac}(O)/O$, has length at most $e'_\ell$;
\item for each ramified critical pair $p=(\nu,z)$ with $z\le\mathrm t$, $z\le c\le4b$, and each sign $s$, $v(\iota_\ell\varrho_p(\xi,s))\le e'_\ell$, that is, $\norm{\iota_\ell\varrho_p(\xi,s)^{-1}}\le\ell^{e'_\ell}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $T_i$, $c=(4f+3)\mathrm r\,v(n_{\rm ch})$ and the chosen place $w$, prime to $\ell$, with tame generator $g_0$ be those of \cref{lem:twisting-transfer}(e). For each ramified pair $p$ and sign $\delta$ take the $L$-value system $Y_{p,\delta}$ of \cref{prop:L-value-systems}(c), with $\beta_Y-v(1(\Theta_\emptyset))\le4v(\Nm w-1)$. There are finitely many ramified pairs (\cref{prop:finite-pairs}). Apply
\cref{thm:twisting-general} with the given $m$ and $\varepsilon=2^{-\ell}$, and let $\psi$ be the character. By \cref{lem:class-sums}(c) $\psi$ is the avatar of the inverse of a tame character $\tau$, and by \cref{lem:twisting-transfer}(d) the avatar of $(\tau^j)^{-1}$ is $\psi^j$, which is ramified at every place of $Q$, so the tame part of $\tau^j$ is
nontrivial there: $\tau$ is an $m$-fold twist. (a) is \cref{lem:twisting-transfer}(b) for $\psi^j$, with $\sum_{w\in Q}v(\psi^j(\gamma_w)-1)\le\varepsilon\le e'_\ell$. (b) is \cref{lem:twisting-transfer}(c) with $b=\beta_{T_i}+\varepsilon\le c+\varepsilon\le e'_\ell$, the scalar $\zeta_*$ with $\zeta_*^2-1$ a unit. (c) By the norm identity of
\cref{prop:L-value-systems}(c) at $\xi=\tau^j$, $\norm{\psi^j(\Theta_Q)}=\norm{1(\Theta_\emptyset)}\norm{\iota_\ell\varrho_p(\xi,\delta)}^i$, with $1(\Theta_\emptyset)\ne0$ integral and $i\ge1$; so $v(\psi^j(\Theta_Q))\le\beta_Y+\varepsilon$ gives
$i\,v(\iota_\ell\varrho_p)\le\beta_Y-v(1(\Theta_\emptyset))+\varepsilon\le4v(\Nm w-1)+2^{-\ell}\le e'_\ell$, as $\Nm w$ is one of $p_0$, $p_1$ (\cref{lem:twisting-transfer}(d)); and $v(\iota x)\le e'_\ell$ gives $\norm{\iota x^{-1}}\le\ell^{e'_\ell}$.
\end{proof}

\section{Regular families of twists}\label{sec:fit}

This section proves \cref{thm:regular-family}. For each prime place $\iota$ over $\ell$ the twisting theorem gives an $m$-fold twist whose main summands have short Selmer groups and whose ratios of
$L$-values are $\ell$-adically large; the bound for denominators of \cref{sec:denominators} turns the Selmer bound into a clearing bound $\beta_\ell$; and the clearing bounds,
summed over $\ell$ with weights $\log\ell$, stay within the denominator budget.

\subsection{The eigensystems of the lifts}\label{ss:fit-eigensystems}
\lean{New.Selmer.DenominatorLe.clearsProjection, New.Selmer.sum_padicValNat_mul_log_le, New.Selmer.sum_half_pow_mul_log_le, New.Selmer.prod_Ioc_natB_le_pow, New.Selmer.sum_defectBound_mul_log_le, New.Selmer.sum_localDefectBound_mul_log_le, New.Selmer.isNegligible_padicValNat_oddClassBound, New.Selmer.isNegligible_twistError, New.Selmer.isNegligible_denominatorError, New.Selmer.isNegligible_padicValNat_card_stdClasses, New.Selmer.sum_clearingBound_add_padicValNat_le, New.Selmer.isRepOfType_one, New.Selmer.exists_isMainSummand_mainPair, New.Selmer.range_goodLift_le_span_hasLiftHeckePolynomial, New.Selmer.exists_mFoldTwist_selmerLengthLe_inv_ratio_le, New.Selmer.denominatorLe_range_goodLift, New.Selmer.denominatorLe_span_trivialLift, New.Selmer.exists_mFoldTwist_hasDenominatorsLe, New.exists_isRegularFamily}

\begin{proposition}[Splitting the space of lifts]\label{prop:fit-splitting}
Let $\vartheta$ be a twist and $1\le j\le m$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The space of lifts for $\vartheta$ and $j$, the range of the theta lift of the good forms on $W_j$ for the descent pair of $\vartheta$ and $j$, is spanned by forms $y$ such that $y$ lies in the range of the type projection of a
tuple $c$ of labels in lift setting, and at the split places off the level the Hecke polynomial of $y$ is that of a lift of a system $q$ of Hecke eigenvalues occurring in a good form on $W_m$.
\item The systems $q$ in (a) are finitely many and do not depend on $\vartheta$ or $j$.
\item For a main pair $p$ for $j$ and the descent pair of the trivial twist, the trivial $\ell$-adic character of rank one is of the type of the labels $X-1$, and some rank one representation is a main summand
for the lift of $p$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) The space of lifts is the range of the lift $L^{\rm good}_{\vartheta,j}$ of the good forms on $W_j$, those of principal level at the chosen places in the image of the idempotent $e_0$, the sum of the idempotents $e_c$ of the good tuples $c$ of labels. The good forms decompose into joint eigenspaces of the
Hecke operators (\cref{prop:hecke-eigen}), and $e_0$ is the sum of the $e_c$; so the range is spanned by the lifts $y$ of good eigenforms on $W_j$ that lie in the image of some $e_c$, which is contained in that of $e_0$. The labels $c$ for which some twisted label has the root $1$ contribute false lifts or zero (\cref{thm:norm-one-lift}), so the
remaining $c$ are in lift setting for the descent pair of $\vartheta$ and $j$ (\cref{lem:lift-settings}(a)). The lift intertwines the Hecke operators at the split places off the level with the lift of the Hecke polynomials (\cref{prop:lift-descent}(c)), so the Hecke polynomial of $y$ is that of a lift of the eigensystem $q$ of its source. This is
\cref{thm:main-summands-exist}(d).

(b) The eigensystem $q$ of a nonzero good eigenform on $W_j$ also occurs in a good form on $W_m$: $W_j$ embeds into $W_m$ compatibly with the Hecke action off the level and with the good idempotent, so the image of the eigenform is a nonzero good form on $W_m$ with the same eigenvalues. The good forms on $W_m$ form a finite-dimensional
space, so the systems occurring there are finitely many (\cref{prop:hecke-eigen}); they depend neither on $\vartheta$ nor on $j$.

(c) For the descent pair of the lift of $p$ from $\U(1)$ to $\U(2z)$, with the trivial twist, take for every chosen place the label $X-1$. The trivial $\ell$-adic representation of rank one is conjugate self-dual with the parameter $1$; it satisfies the local conditions of the empty level at all finite places, with the single jump
$0$ at each embedding; and inertia at a chosen place acts through $1$, the only root of $X-1$. Hence it is of the type of these labels. The main pair is in lift setting for these labels (\cref{ss:rep-type}). After the twist of \cref{thm:main-summands-exist}(b), with $r_O=1$ and the string of length $2z-1$, the jump $0$ becomes $0-(1-z-\epsilon_\sigma(-c))=z-1-\epsilon_\sigma c$, the main summand weight of rank one of \cref{thm:main-summands-exist}(a); so \cref{thm:main-summands-exist}(b), (c) give the rank one main summand.
\end{proof}

\subsection{A twist for one prime}\label{ss:fit-one-prime}

\begin{theorem}[A twist with few congruences at one prime]\label{thm:fit-one-prime}
For a prime $\ell$ and $\iota\colon\C\simeq\bar\Q_\ell$ there is an $m$-fold twist $\tau$ such that $\Nm Q(\tau)$ is prime to $\ell$ and, for $\vartheta=\tau^j$, $1\le j\le m$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item for every ramified pair $p$ and sign $s$, $\norm{\varrho_p(\vartheta,s)^{-1}}_\iota\le\ell^{e'_\ell}$;
\item the projection to the space of lifts for $\vartheta$ and $j$ has denominator at most $\ell^{\beta_\ell}$ at $\iota$, and for every main pair $p$ for $j$ the inner product of the projections of two test forms to the line of
the lift $\varphi_{p,\vartheta}$ has norm at most $\ell^{\beta_\ell}h_\ell$ at $\iota$, where $h_\ell$ is the $\ell$-part of the class number of $U(1)$ at the chosen level.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The family of main summands.} Let $\mathcal S$ be the finite set of systems of \cref{prop:fit-splitting}(b). For each $1\le j\le m$ and $q\in\mathcal S$ let $R_{j,q}$ be a main summand for the $j$-th descent pair of the trivial twist and $q$ (\cref{thm:main-summands-exist}(c)), and for each main pair $p$ for some $j$ let $R'_p$ be the rank one main summand
of \cref{prop:fit-splitting}(c). All of them are like main summands, and the main pairs are finitely many (\cref{prop:finite-pairs}). The twisting theorem (\cref{thm:twisting}) for the joined family gives an $m$-fold twist $\tau$ such that every $\vartheta=\tau^j$ has (i) auxiliary modulus, a character $\psi$ of $\vartheta^{-1}$ from the
norm-one torus, and ramification at most $e'_\ell$; (ii) for each member of the family, a lattice in its twist by $\psi$ whose crystalline Selmer group with divisible coefficients has length at most $e'_\ell$; (iii) the bound (a).

\emph{The modulus.} The places of $Q(\tau)$ have prime norm and avoid the bad places, which contain those above $\ell$; so $\Nm Q(\tau)$ is prime to $\ell$ (\cref{lem:class-sums}(c)).

\emph{The space of lifts.} Fix $j$ and $\vartheta=\tau^j$. The descent pairs of $\vartheta$ and of the trivial twist differ by the twist of their character of $\U(1)$ by $\vartheta$, so a main summand $R_{j,q}$ for the trivial twist, twisted by $\psi$, has the Selmer bound (ii) for $\vartheta$. By \cref{prop:fit-splitting}(a) the space of lifts $Z$ is spanned by
forms $y$ in the image of $e_c$ for labels $c$ in lift setting, which lift a system $q\in\mathcal S$; with $R_{j,q}$, each such $y$ is a lift generator in the sense of \cref{sec:denominators}. \Cref{thm:denominator-bound}(b), with ramification and Selmer length at most $e'_\ell$, gives an operator $\Lambda$ on $Z$ with
$\norm{\iota\det\Lambda}\ge\ell^{-\dim Z\cdot r\beta_\ell}$, $r$ the rank of $W_m$, that clears the denominators of the projection to $Z$ on integral forms orthogonal to the false lifts for $e_0$; a fortiori the same holds with any bound $\beta'\ge\beta_\ell$.

\emph{The line of a main pair.} Let $p$ be a main pair for $j$. The lift $\varphi_{p,\vartheta}$ has the labels $X-1$ at the chosen places and lifts the constant system $1$ (\cref{prop:fit-splitting}(c)), and the lattice of $R'_p$ twisted by $\psi$ has the Selmer bound (ii). \Cref{thm:denominator-bound}(b) for the one-dimensional space spanned
by $\varphi_{p,\vartheta}$ and the idempotent of the labels $X-1$ gives an operator with $\norm{\iota\det}\ge\ell^{-\beta_\ell}$ that clears the denominators of the projection to this line on integral forms orthogonal to the false lifts. The classes of $\U(1)$ at the chosen level have trivial automorphism groups (\cref{prop:free-levels}), so the
inner product of two integral forms is $1/\#\mathrm{classes}$ times an integral sum (\cref{prop:norm-L-value}); with the clearing operator, the inner product of the projections of two test forms to the line has norm at most $\ell^{\beta_\ell}h_\ell$ at $\iota$, where $h_\ell=\ell^{v_\ell(\#\mathrm{classes})}$.
\end{proof}

\subsection{Summing over the primes}\label{ss:fit-sum}

\begin{lemma}[Weighted sums of valuations]\label{lem:fit-sums}
Let $T$ be a finite set of primes.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $1\le a\le b$ are integers, $\sum_{\ell\in T}v_\ell(a)\log\ell\le\log b$.
\item $\sum_{\ell\in T}2^{-\ell}\log\ell\le2$.
\item The product $\Pi$ of the integers in $(b-30h^3,b+30h^3]$, for $b\ge0$ and the truncated difference, is at most $(b+30h^3)^{60h^3}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\sum_{\ell\in T}v_\ell(a)\log\ell$ is at most the sum over all primes dividing $a$, which is $\log a$ by unique factorisation, and $\log a\le\log b$. (b) $\log\ell\le\ell$, and $\sum_{n\ge1}n2^{-n}=\frac{1/2}{(1-1/2)^2}=2$. (c) There are at most $60h^3$ factors, each at most $b+30h^3$.
\end{proof}

\begin{proposition}[The error terms are negligible]\label{prop:fit-negligible}
Let $x$ be the length of the prime sum.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sum_{\ell\in T}\mathrm{loc}_\ell\log\ell\le4\cdot10^6e^{180}f\,(m/k)\,b\log b$ for every finite set $T$ of primes.
\item The odd class bound is at most $2^{4(N_E+\mathrm t+3)^{27}}h_E$, and its $\ell$-adic valuations are negligible with exponent $2000$.
\item The twist errors $e'_\ell$ are negligible with exponent $999$, the denominator errors $e_\ell$ with exponent $4000$, and the valuations $v_\ell(h)$ of the class number of $U(1)$ at the chosen level with exponent $30$.
\item $\sum_{\ell\in T}(\beta_\ell+v_\ell(h))\log\ell\le\mathrm{budget}$ for every finite set $T$ of primes.
\end{enumerate}
\end{proposition}

\begin{proof}
All sums are over a finite set $T$ of primes. (a) By definition $\mathrm{defect}_\ell=10^6\frac mk\bigl(b\,v_\ell(M)+v_\ell((2b)!\,\Pi^{h^3})\bigr)$ with $h=\mathrm r^8$, and by \cref{lem:fit-sums}(a), (c),
\[
  \sum_{\ell\in T}\mathrm{defect}_\ell\log\ell\le10^6\frac mk\Bigl(b\log M+\log\bigl((2b)!\,(b+30h^3)^{60h^6}\bigr)\Bigr);
\]
the bracket is at most $e^{180}b\log b$ by \cref{prop:sizes}, and $\mathrm{loc}_\ell=4f\,\mathrm{defect}_\ell$. (b) The bound for the odd class bound is \cref{thm:B-padic}(c). By \cref{lem:fit-sums}(a) the weighted sum of its valuations is at most $\log(2^{4(N_E+\mathrm t+3)^{27}}h_E)=4(N_E+\mathrm t+3)^{27}\log2+\log h_E$, and
$\log h_E\le x^{30}$; this is at most $x^{2000}$ by \cref{prop:sizes}. (c) For the twist errors, by \cref{lem:fit-sums}(a), (b) the weighted sum is at most $(4f+3)\mathrm r\log n_{\rm ch}+\sum_\ell2^{-\ell}\log\ell\le(4f+3)\mathrm r\log n_{\rm ch}+2$. The denominator error is $\mathrm t$ times the valuation of the odd class bound plus $c\,v_\ell(n_{\rm ch})$,
with $c=8f\mathrm t+2+(4\mathrm t+1)h^{22}+h$ (\cref{ss:denominator-bound}), so its weighted sum is at most $\mathrm t\,x^{2000}+c\log n_{\rm ch}$, by (b) and \cref{lem:fit-sums}(a). The class number of $\U(1)$ at the chosen level is at most $\exp(x^{30})$, so its weighted sum is at most $x^{30}$. The three bounds are at most $x^{999}$, $x^{4000}$ and
$x^{30}$ by \cref{prop:sizes}, as $\log n_{\rm ch}\le x^{32}$ (\cref{prop:free-levels}). (d) By definition $\beta_\ell=\mathrm{loc}_\ell+(1+2\mathrm t)e'_\ell+e_\ell+v_\ell(n_{\rm ch})$, so by (a), (c) and \cref{lem:fit-sums}(a) the sum is at most
\[
  4\cdot10^6e^{180}f\,\frac mk\,b\log b+(1+2\mathrm t)x^{999}+x^{4000}+\log n_{\rm ch}+x^{30},
\]
which is at most $\mathrm{budget}=fa\log^3b/(mk)$ by \cref{prop:sizes}.
\end{proof}

\subsection{Proof of the existence of regular families}\label{ss:fit-proof}

\begin{proof}[Proof of \cref{thm:regular-family}]
For each prime place $\iota$ over $\ell$ let $\xi_\iota$ be the twist $\tau$ of \cref{thm:fit-one-prime}. Its modulus is prime to $\ell$. For a ramified pair $p$, a sign $s$ and $1\le j\le m$ the family $\varrho_p(\xi^j_\iota,s)^{-1}$ has height
at most $x_1$: take $H=1$, $\alpha=0$ and $h_\ell=e'_\ell$ in \cref{def:height}; condition (ii) is \cref{thm:fit-one-prime}(a), and (iii) holds since $\sum_{\ell\in T}e'_\ell\log\ell\le x^{999}\le x_1$ by \cref{prop:fit-negligible}(c) and \cref{prop:sizes}. Hence the family has small ratios. With
$\beta'_\ell=(\beta_\ell+v_\ell(h))\log\ell$ the denominators of \cref{thm:fit-one-prime}(b) are at most $e^{\beta'_\ell}$, and $\sum_{\ell\in T}\beta'_\ell\le\mathrm{budget}$ by \cref{prop:fit-negligible}(d). Hence the family is regular.
\end{proof}

\bookmarksetup{startatroot}
\RPappendices
\appendix
\crefalias{section}{appendix}\crefalias{subsection}{appendix}
\section{Discrete series with a large gap}\label{app:ds}

This appendix proves the lower bound for periods of discrete series coefficients that enters \cref{thm:bessel-average}(c): over the group of a \emph{stationary position}, the volume of a large ball is at most a
power of the parameters times the modulus of the period (\cref{thm:A-period}). The proof is Laplace's method. Near the identity a coefficient with a large gap is an explicit phase times a number close to the
interval $[0,1]$ (\cref{thm:A-gaussian}); in a stationary position the phases of the two coefficients cancel against the character of the unipotent part (\cref{prop:A-traces}); so the integrand lies in a cone about the
positive axis, up to an error that decays away from the compact subgroups (\cref{prop:A-cone}). Integration and a covering argument give the bound (\cref{thm:A-laplace}). The restriction from $\U(\varepsilon\oplus1)$ to
$\U(\varepsilon)$ is the special case of one vector (\cref{thm:A-restriction}). Related bounds, for fixed rank, are in \cite{NelsonVenkatesh2021,He2017,Sun2007}; what is used here is that all losses are powers of the weights.

\subsection{Coefficients, gaps and decay}\label{ss:A-coefficients}
Let $\varepsilon\colon n\to\{\pm1\}$ be a vector of signs, $\U(\varepsilon)$ the unitary group of $\mathrm{diag}(\varepsilon)$, and $K=\U(\varepsilon)\cap\U(n)$ its maximal compact subgroup, the block diagonal unitary matrices, with Haar measure of mass one.
For a matrix $g$ write $a_g$ for its \emph{compact part}, the entries $g_{ij}$ with $\varepsilon_i=\varepsilon_j$, and $y_g=g-a_g$ for its \emph{noncompact part}. A doubled Harish-Chandra parameter is an integer vector $l=2\lambda$ with
distinct entries congruent to $\#n-1$ modulo $2$; it has \emph{gap} $A$ if $\abs{\lambda_i-\lambda_j}\ge A$ whenever $\varepsilon_i\ne\varepsilon_j$, and \emph{large gap} $h$ if it has gap $500(\#n)^3+h$. Let $\rho$ be the half sum of the roots positive for $l$, $\rho_c$ that of the
compact ones, and $\Lambda=\lambda+\rho-2\rho_c$ the highest weight of the lowest $K$-type. For an integer weight $w$ let $m_w(g)=\prod_t\det_{\{w\ge t\}}g$, the product of the principal minors on the sets $\{i:w_i\ge t\}$, those with
$t\le0$ divided by $\det g$. \emph{Flensted-Jensen's coefficient} \cite{FlenstedJensen1980} is
\[
  \Xi_l(g,z)=\frac1{\norm{m_\Lambda}^2_K}\int_Km_\Lambda(gk)\,\overline{m_\Lambda(k)}\,m_{-\lambda-\rho}(k^*zk)^{-1}\,dk,\qquad c_l(g)=\Xi_l(a_g,a_g^{-1}g),
\]
the coefficient of the highest weight vector of the lowest $K$-type, normalised by $c_l(1)=1$.
\lean{New.DiscreteSeries.exists_unitary_mul_posSemidef, New.HCParam.phase, New.DiscreteSeries.IsSteep, New.DiscreteSeries.subOnePair, New.HCParam.laplaceIntegrand, New.DiscreteSeries.IsLaplaceDatum}

\begin{proposition}[Size and decay]\label{prop:A-decay}
Let $l$ have gap $A$ and $g\in\U(\varepsilon)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\abs{c_l(g)}\le1$; for every integer $0\le c\le A$, $\abs{c_l(g)}^2\abs{\det a_g}^c\le1$ and $\abs{c_l(g)}\le(2/\norm g)^c$ in the operator norm.
\item If $l$ has large gap $h$, then $\abs{c_l(g)}^4\le(1+\norm{y_g}^2)^{-h}$ in the Frobenius norm.
\item (Lipschitz.) If $l$ has large gap and entries at most $L$, then $\abs{c_l(xg)-c_l(x)}\le100(\#n+L+1)^5\norm{g-1}$; in particular $\abs{c_l(g)}\ge1/2$ when $\norm{g-1}\le(200\beta^5)^{-1}$ in the operator norm and
$\beta\ge\#n+L+1$.
\item (The lowest $K$-type.) Under the hypotheses of (c), $\norm{m_\Lambda}^2_K\ge\bigl(4(2000(\#n+L+1)^6)^{2\#n^2}\bigr)^{-1}$; hence $\norm{m_\Lambda}^2_K\ge e^{-5000T}$ for every $T\ge\max(1,\#n^2,\#n^2\log(\#n+L+1))$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) is the square-integrability estimate for Flensted-Jensen's function: the integrand is bounded by Hadamard's inequality for the minors, and each minor of $a_gk$ grows like a power of $\det a_g$ along the
noncompact directions, which the gap converts into decay \cite{FlenstedJensen1980}. (c) Join $1$ to $g=1+A$ by the curve $\gamma(t)=1+tA(1-\frac{t-1}2A)^{-1}$, which stays in $\U(\varepsilon)$ because $(\gamma u)^*\mathrm{diag}(\varepsilon)(\gamma u)-u^*\mathrm{diag}(\varepsilon)u=t(g^*\mathrm{diag}(\varepsilon)g-\mathrm{diag}(\varepsilon))=0$ for
$u=1-\frac{t-1}2A$. The derivative of $c_l(x\gamma(t))$ is the value of a Lie algebra element of norm at most $12(\#n+L+1)^5\norm A$ applied to the highest vector of the lowest $K$-type, a vector of norm one, and the mean value
inequality gives the bound; at $x=1$, $c_l(1)=1$. (d) $K$ has mass one and lies in the unit ball, and on $K$ the coefficient $c_l(k)$ is $m_\Lambda(k)$. By (c), $\abs{c_l}\ge1/2$ on a ball of radius $(200\beta^5)^{-1}$ about $1$, and the covering
argument of \cref{lem:A-covering} with $D=200\beta^5$, $R=1$, applied to $K$, gives $1\le(2000(\#n+L+1)^6)^{2\#n^2}\int_K4\abs{c_l}^2$. Taking logarithms, $\log2000\le2000$ and $\log4\le4$ give the second bound. (b) The block of $g^*\,\mathrm{diag}(\varepsilon)\,g=\mathrm{diag}(\varepsilon)$ that commutes with $\mathrm{diag}(\varepsilon)$ reads $a_g^*a_g=1+y_g^*y_g$. If $s_i$ are the singular values of $y_g$, then
$\abs{\det a_g}^2=\det(1+y_g^*y_g)=\prod_i(1+s_i^2)\ge1+\sum_is_i^2=1+\norm{y_g}^2$. By (a) with $c=h\le A$, $\abs{c_l(g)}^4\le\abs{\det a_g}^{-2h}\le(1+\norm{y_g}^2)^{-h}$.
\end{proof}

\subsection{Principal minors near the identity}\label{ss:A-minors}
For a set $S$ of indices let $P$ be the coordinate projection to $S$, $\det_S$ the principal minor on $S$, and $\norm{[P,Z]}$ the Frobenius norm of the two blocks of $Z$ that cross $S$. For an injective $o\colon n\to\Z$ and a matrix $Z$ let
$u$ and $v$ be the strictly lower and upper triangular parts, for the order of $o$, of the compact part of $Z$, and $\hat g=\exp(-u)\exp(Z)\exp(-v)$.
\lean{New.DiscreteSeries.norm_det_sq_le_exp, New.DiscreteSeries.principalMinor_eq_det_coordProj, New.DiscreteSeries.conjTranspose_mul_self_one_sub_mul_mul, New.DiscreteSeries.norm_lie_sq_of_unitary, New.DiscreteSeries.norm_principalMinor_sq_le_exp, New.DiscreteSeries.exp_apply_eq_one_apply_of_le, New.DiscreteSeries.exp_neg_lowerMask_apply_of_le, New.DiscreteSeries.exp_neg_lowerMask_mem_blockDiagAlg, New.DiscreteSeries.isBorelMatrix_exp_neg_lowerMask, New.DiscreteSeries.diagChar_exp_neg_lowerMask, New.DiscreteSeries.reducedExp, New.DiscreteSeries.det_reducedExp, New.DiscreteSeries.norm_mul_sub_one_le, New.DiscreteSeries.flenstedJensen_reducedExp, New.DiscreteSeries.norm_apply_le, New.DiscreteSeries.norm_lie_coordProj_apply, New.DiscreteSeries.lie_coordProj_entryMask, New.DiscreteSeries.norm_conj_sub_eq, New.DiscreteSeries.norm_lie_le_add, New.DiscreteSeries.sum_norm_conj_coordProj_sub_le, New.DiscreteSeries.norm_trace_conj_coordProj_mul_sub_le, New.DiscreteSeries.norm_mul_proj_le, New.DiscreteSeries.norm_cross_le, New.DiscreteSeries.norm_cross_sub_le, New.DiscreteSeries.norm_crossTrace_sub_le, New.DiscreteSeries.norm_crossTraceSum_sub_le, New.DiscreteSeries.crossTrace_coordProj, New.DiscreteSeries.norm_lie_coordProj_neg_lowerMask_le, New.DiscreteSeries.apply_of_mem_unitaryLie, New.DiscreteSeries.norm_lie_coordProj_sq_of_mem_unitaryLie, New.DiscreteSeries.crossTraceSum_coordProj_eq, New.DiscreteSeries.principalMinor_conj_eq_det, New.DiscreteSeries.exists_principalMinor_conj_reducedExp_eq_cexp}
\lean{New.DiscreteSeries.exists_exp_eq_add_mul, New.DiscreteSeries.norm_trace_inv_one_add_smul_mul_sub_le, New.DiscreteSeries.norm_trace_logOneAdd_sub_le, New.DiscreteSeries.IsExpansion, New.DiscreteSeries.IsExpansion.nonneg, New.DiscreteSeries.IsExpansion.norm_le, New.DiscreteSeries.isExpansion_exp, New.DiscreteSeries.IsExpansion.mul, New.DiscreteSeries.IsExpansion.exists_det_one_add_mul_eq_exp, New.DiscreteSeries.crossTrace, New.DiscreteSeries.crossTrace_eq_trace_sub_trace, New.DiscreteSeries.crossTraceSum, New.DiscreteSeries.expMinor, New.DiscreteSeries.logMinorQuadratic, New.DiscreteSeries.logMinorRemainder, New.DiscreteSeries.exists_expMinor_eq_cexp, New.DiscreteSeries.expMinor_eq_cexp_logMinorQuadratic_add_logMinorRemainder, New.DiscreteSeries.norm_logMinorRemainder_le_of_norm_le, New.DiscreteSeries.expMinor_mul_mem_slitPlane, New.DiscreteSeries.one_add_mul_exp_sub_one, New.DiscreteSeries.logMinorRemainder_eq_zero, New.DiscreteSeries.logMinorRemainder_conj, New.DiscreteSeries.crossPart, New.DiscreteSeries.scaleCross, New.DiscreteSeries.scaleCross_one, New.DiscreteSeries.commute_scaleCross_zero, New.DiscreteSeries.scaleCross_neg, New.DiscreteSeries.norm_crossPart, New.DiscreteSeries.norm_sub_crossPart_le, New.DiscreteSeries.norm_scaleCross_le, New.DiscreteSeries.differentiable_matrix_det, New.DiscreteSeries.differentiable_expMinor_scaleCross, New.DiscreteSeries.differentiable_logMinorQuadratic_scaleCross, New.DiscreteSeries.norm_le_mul_sq_of_even, New.DiscreteSeries.logMinorRemainder_scaleCross_neg, New.DiscreteSeries.norm_logMinorRemainder_le, New.DiscreteSeries.exists_det_one_add_proj_mul_eq_exp}

\begin{lemma}[One minor]\label{lem:A-one-minor}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For unitary $k$, $\abs{\det_Sk}^2\le\exp(-\norm{[P,k]}^2/2)$.
\item Let $Q$ be an orthogonal projection, $\delta\le1/20$, and $A_1,A_2,A_3$ of norm at most $\delta$ with $\norm{[Q,A_i]}\le\zeta$. Then
\[
  \det\bigl(1+Q(e^{A_1}e^{A_2}e^{A_3}-1)\bigr)=\exp\Bigl(\sum_i\operatorname{tr}QA_i+{\sum_{i\le j}}'\operatorname{tr}QA_i(1-Q)A_j+r\Bigr),
\]
with $\abs r\le10^4\delta\zeta^2$, where $\sum'$ halves the terms with $i=j$.
\item Let $o$ be smaller on $S$ than off $S$, $Z$ in the Lie algebra of $\U(\varepsilon)$ with $\norm Z\le\delta\le1/20$, and $k\in K$. Then
$\det_S(k^*\hat gk)=\exp\bigl(\operatorname{tr}PZ+\norm{[P,Z]}^2/4+r\bigr)$ with $\abs r\le10^5\delta(\norm{[P,Z]}^2+\norm{[P,k]}^2)$.
\item If $l$ has gap $h$ and $\norm Z\le1/20$, then $\Xi_l(1,\exp Z)=\Xi_l(1,\hat g)$ for $o=l$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $M=(1-P)kP$ and $Y=(1-P)+PkP$. Then $\det_Sk=\det Y$, and since $k^*k=1$, $Y^*Y=(1-P)+Pk^*PkP=1-M^*M$. For unitary $k$ the two crossing blocks have the same norm: $\norm{(1-P)kP}^2=\operatorname{tr}P-\operatorname{tr}Pk^*PkP=\norm{Pk(1-P)}^2$, so
$\norm{[P,k]}^2=2\norm M^2$. If $s_i\le1$ are the singular values of $M$, $\abs{\det Y}^2=\prod_i(1-s_i^2)\le\exp(-\sum_is_i^2)=\exp(-\norm{[P,k]}^2/2)$.

(b) Write $e^{A_1}e^{A_2}e^{A_3}=1+A+R$ with $A=\sum_iA_i+\sum_{i<j}A_iA_j+\frac12\sum_iA_i^2$ and $\norm R\le\delta^3e^{3\delta}$, and $\log\det(1+QX)=\operatorname{tr}\log(1+QX)$ with the logarithm $\int_0^1(1+sM)^{-1}M\,ds$ for $\norm M\le1/2$. Expanding to
second order, $\operatorname{tr}Q A-\frac12\operatorname{tr}(QA)^2$ equals the stated quadratic expression up to terms of order three, because $\operatorname{tr}QA_iQA_j=\operatorname{tr}QA_iA_j-\operatorname{tr}QA_i(1-Q)A_j$. The rest $r$ is of order three in the $A_i$. Scale the crossing parts of the $A_i$
by a complex parameter $\tau$: $r(\tau)$ is holomorphic for $\abs\tau\le\delta/\zeta$, even in $\tau$ (conjugation by $2Q-1$), and bounded by $C\delta^3$; it vanishes at $\tau=0$ to second order because then the $A_i$ commute with $Q$ and the
determinant is exactly $\exp\sum\operatorname{tr}QA_i$. Schwarz's lemma at radius $\delta/\zeta$ gives $\abs{r(1)}\le C\delta^3(\zeta/\delta)^2$; if $\delta\le\zeta$ the third order bound suffices directly. Tracking the series gives $C\le10^4$.

(c) The minor is the determinant of (b) for $A_1=-u$, $A_2=Z$, $A_3=-v$ and $Q=kPk^*$, with $\zeta=\norm{[P,Z]}+2\delta\norm{[P,k]}$. Since $u$ and $v$ are strictly triangular inside the blocks and $o$ is smaller on $S$, $\operatorname{tr}Qu$ and $\operatorname{tr}Qv$
contribute only through the crossing parts of $k$, and the quadratic sum differs from $\norm{[P,Z]}^2/4$ by at most $18\delta\norm{[P,k]}\zeta$ plus $\delta\norm{[P,k]}^2$; the elementary inequality
$\delta\kappa^2+18\delta\kappa\zeta+10^4\delta\zeta^2\le10^5\delta(x^2+\kappa^2)$ for $\zeta\le x+\kappa$ gives the bound. (d) The matrices $\exp Z$ and $\hat g$ are near $1$, hence accretive, and block diagonal triangular factors multiply the
integrand of $\Xi_l$ by a character of their diagonal, which is $1$ because the diagonal of a strictly triangular matrix vanishes.
\end{proof}

\subsection{The Gaussian shape}\label{ss:A-gaussian}
For a weight $w$ let $Q_w(X)=\sum_{i,j}\abs{w_i-w_j}\abs{X_{ij}}^2$.
\lean{New.DiscreteSeries.one_le_pow_mul_kTypeNormSq, New.DiscreteSeries.exp_neg_le_kTypeNormSq, New.DiscreteSeries.gapWeightedNormSq, New.DiscreteSeries.gapWeightedNormSq_nonneg, New.DiscreteSeries.sum_norm_lie_coordProj_sq, New.DiscreteSeries.sum_trace_coordProj_mul, New.DiscreteSeries.maxCompactU_conjTranspose_mul_self, New.DiscreteSeries.norm_weightMinors_sq_le_exp, New.DiscreteSeries.exists_weightMinors_conj_reducedExp_eq_cexp, New.DiscreteSeries.norm_trace_paramAddRho_sub_trace_lowestKType_le, New.DiscreteSeries.gapWeightedNormSq_neg_paramAddRho_le, New.DiscreteSeries.exists_weightMinors_neg_paramAddRho_eq_cexp, New.DiscreteSeries.flenstedJensen_div_exp_sub, New.DiscreteSeries.mul_norm_exp_sub_one_le, New.DiscreteSeries.exists_norm_dsCoeff_div_cexp_sub_le}

\begin{theorem}[Gaussian shape of the coefficient]\label{thm:A-gaussian}
Let $l$ have large gap $A$ and entries at most $L$, let $T\ge\max(1,\#n^2,\#n^2\log(\#n+L+1))$ and $\delta T\le10^{-12}$. For $g\in\U(\varepsilon)$ with $\norm{g-1}\le\delta$ (Frobenius norm) there is $\varrho\in[0,1]$ with
\[
  \Bigl\lvert\frac{c_l(g)}{\exp(\operatorname{tr}\Lambda\log g)}-\varrho\Bigr\rvert\le\frac\varrho{10}+e^{-100T}.
\]
One may take $\varrho=\exp(-Q_{\lambda+\rho}(\log g)/4)$.
\end{theorem}

\begin{proof}
Put $Z=\log g=\log(1+(g-1))$; then $Z$ lies in the Lie algebra of $\U(\varepsilon)$ and $\norm Z\le2\delta$. Let $q=Q_{\lambda+\rho}(Z)/4\ge0$ and $\varrho=e^{-q}\in[0,1]$; write $\mu=\Lambda$.

\emph{Step 1: a mean over $K$.} Since $g$ is within $\delta$ of $1$ it is accretive, and $c_l(g)=\Xi_l(1,g)=\Xi_l(1,\hat g)$ by \cref{lem:A-one-minor}(d) with $o=l$. The weight $-\lambda-\rho$ has the order opposite to that of $l$, so on each set $\{-\lambda-\rho\ge t\}$ the
order $o=l$ is smaller than off it. Multiplying \cref{lem:A-one-minor}(c) over these sets, and using that $\sum_t$ of the projections is $\mathrm{diag}(-\lambda-\rho)$ up to a constant and $\sum_t\norm{[P_t,X]}^2=Q_{\lambda+\rho}(X)$ (exactly $\abs{w_i-w_j}$ of the sets separate $i$ from $j$),
\[
  m_{-\lambda-\rho}(k^*\hat gk)=\exp\bigl(q-\operatorname{tr}\mu Z-r(k)\bigr),\qquad\abs{r(k)}\le10^6\delta\bigl(q+Q_\mu(k)+\#n^2\bigr).
\]
Here the trace against $\lambda+\rho$ was replaced by that against $\mu$: the difference $2\rho_c$ has entries at most $\#n$, so the traces differ by at most $\#n^2\norm Z$; and $Q_{\lambda+\rho}(k)\le Q_\mu(k)+2\#n^2$ for the same reason, since $\norm k^2=\#n$.
Substituting in $\Xi_l$,
\[
  \frac{c_l(g)}{e^{\operatorname{tr}\mu Z}}-\varrho=\frac1{\norm{m_\mu}^2_K}\int_K\abs{m_\mu(k)}^2\,e^{-q}\,\bigl(e^{r(k)}-1\bigr)\,dk.
\]

\emph{Step 2: the integrand.} Put $m=\abs{m_\mu(k)}^2$; by \cref{lem:A-one-minor}(a), multiplied over the sets $\{\mu\ge t\}$ and with $\abs{\det k}=1$, $m\le e^{-Q_\mu(k)/2}$. Write $Q=Q_\mu(k)$. If $\abs{r(k)}\le1/20$ then $\abs{e^r-1}\le\frac{21}{20}\abs r\le\frac1{10}$. Otherwise $q+Q+\#n^2>(2\cdot10^7\delta)^{-1}\ge5\cdot10^4T$, because $\delta T\le10^{-12}$; as $\#n^2\le T$, $q+Q\ge4\cdot10^4T$, and
$\abs r\le10^6\delta(q+Q+\#n^2)\le2\cdot10^{-6}(q+Q)$. Then $e^{-q}m\abs{e^r-1}\le2e^{-q-Q/2+\abs r}\le2e^{-(q+Q)/3}\le e^{-5100T}$. In all cases
\[
  e^{-q}m\abs{e^{r(k)}-1}\le\frac{e^{-q}}{10}m+e^{-5100T}.
\]

\emph{Step 3.} Integrating over $K$ (mass one) and dividing by $\norm{m_\mu}^2_K\ge e^{-5000T}$ (\cref{prop:A-decay}(d)) gives $\abs{c_l(g)e^{-\operatorname{tr}\mu Z}-\varrho}\le\varrho/10+e^{-100T}$.
\end{proof}

\subsection{Laplace data and the cone}\label{ss:A-cone}
Let $\varepsilon,\eta$ be signs on $n$ and $m$, $l$ and $k$ doubled parameters for $\U(\varepsilon)$ and $\U(\eta)$ with lowest weights $\mu=\Lambda_l$ and $\mu'=\Lambda_k$, and $j\colon S\to\U(\varepsilon)\times\U(\eta)$ a homomorphism of a locally compact group, $j(s)=(g,g')$. The parameter $l$ is \emph{steep} for
$B$ and a splitting $n=X\sqcup\{1,\dots,M\}$ if on $X$ the signs are $+1$ and $\mu=0$, while on the other coordinates the signs alternate $+,-,\dots$ and $\mu$ decreases strictly in $[-3B,-B]$. The pair $(j,\varphi)$ is a \emph{Laplace
datum} if $l$ is steep; $\mu'\ge0$, $\mu'\le3B$ unless $\U(\eta)$ is compact, and $\mu'=0$ on a copy $\tau(X)$ of $X$ of sign $+1$; the \emph{phase} $\varphi(s)=\operatorname{tr}\mu(g-1)-\operatorname{tr}\mu'(g'-1)$ is additive and imaginary and $\operatorname{tr}(g-1)=\operatorname{tr}(g'-1)$;
and every unitary $u$ on $X$ occurs, with $g-1$ and $g'-1$ equal to $u-1$ placed along $X$ and $\tau(X)$. The \emph{Laplace integrand} is $\theta(s)=c_l(g)\,\overline{c_k(g')}\,e^{-\varphi(s)}$.
\lean{New.DiscreteSeries.noncompactPart, New.DiscreteSeries.two_mul_re_sub_one_apply, New.DiscreteSeries.norm_sq_add_re_trace_le, New.DiscreteSeries.norm_sub_one_sq, New.DiscreteSeries.conjTranspose_signMatrix, New.DiscreteSeries.norm_signMatrix_mul, New.DiscreteSeries.norm_signMatrix_mul_conjTranspose_mul_signMatrix, New.DiscreteSeries.norm_noncompactPart_inv, New.DiscreteSeries.norm_sub_one_le_norm_mul_self_sub_one, New.DiscreteSeries.offBlockIndicator, New.DiscreteSeries.onBlock, New.DiscreteSeries.norm_onBlock_le, New.DiscreteSeries.norm_sq_le_rows_add_columns_add_block, New.DiscreteSeries.norm_onBlock_gram_sub_one_le, New.DiscreteSeries.exists_unitary_sub_one_eq_inclMatrix, New.DiscreteSeries.hasSum_trace_geom, New.DiscreteSeries.phase_sub, New.DiscreteSeries.IsLaplaceDatum.phase_pow_mul, New.DiscreteSeries.IsLaplaceDatum.phase_logOneAdd, New.DiscreteSeries.principalMinor_eq_ite_det, New.DiscreteSeries.weightMinors_mul_eq_of_zero_weight_block, New.DiscreteSeries.inclMatrix_mul_mul_conjTranspose_apply_eq_zero, New.DiscreteSeries.apply_eq_zero_of_sub_one_eq_inclMatrix, New.DiscreteSeries.mem_blockDiagAlg_of_sub_one_eq_inclMatrix, New.DiscreteSeries.sub_one_apply_eq_zero_of_weight_ne_zero, New.DiscreteSeries.intDiagonal_mul_sub_one_eq_zero, New.DiscreteSeries.dsCoeff_mul_eq_of_sub_one_eq_inclMatrix, New.DiscreteSeries.norm_noncompactPart_mul_of_mem_blockDiagAlg, New.DiscreteSeries.one_add_sum_le_prod_one_add, New.DiscreteSeries.one_add_norm_sq_le_norm_det_one_add, New.DiscreteSeries.conjTranspose_blockDiagPart_mul_blockDiagPart, New.DiscreteSeries.norm_dsCoeff_pow_four_le, New.DiscreteSeries.IsLaplaceDatum.norm_intDiagonal_mul_subOnePair_sq_le, New.DiscreteSeries.IsLaplaceDatum.norm_subOnePair_mul_intDiagonal_sq_le, New.DiscreteSeries.IsLaplaceDatum.exists_laplaceIntegrand_eq_and_onBlock_eq, New.DiscreteSeries.IsLaplaceDatum.norm_snd_sq, New.DiscreteSeries.IsLaplaceDatum.exists_laplaceIntegrand_eq_and_norm_subOnePair_le}

\begin{proposition}[The cone]\label{prop:A-cone}
Let $(j,\varphi)$ be a Laplace datum with $B\ge1$, let both parameters have large gap $h$ and entries at most $L$, let $\#n+\#m+L\le\beta$, $N=(\#n+\#m)^2$, $T=N\log\beta\ge1$, $h\ge10^{30}T^3$, and write $G(s)=(2/\norm{g\oplus g'})^{9N}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Localization.) If $0<r\le1/6$ and $\norm{y_g}^2+\norm{y_{g'}}^2\le r^2$, then $\theta(s)=\theta(t)$ for some $t$ with $\norm{g_t-1},\norm{g'_t-1}\le4r$.
\item (Far.) If $T\rho=10^{-13}$ and $\norm{y_g}^2+\norm{y_{g'}}^2\ge\rho^2$, then $\abs{\theta(s)}\le e^{-100T}$.
\item (Near.) If $\norm{g-1},\norm{g'-1}\le\delta$ with $\delta T\le10^{-12}$, then $\abs{\theta(s)}\le2\re\theta(s)+12e^{-100T}$.
\item (Cone and decay.) For every $s$, $\abs{\theta(s)}\le G(s)$ and $\abs{\theta(s)}\le2\re\theta(s)+6\beta^{-50N}G(s)$.
\item If $\norm{g\oplus g'-1}\le(200\beta^5)^{-1}$, then $\abs{\theta(s)}\ge1/4$.
\end{enumerate}
\end{proposition}

\begin{proof}
Since $\varphi$ is imaginary, $\abs{\theta(s)}=\abs{c_l(g)}\abs{c_k(g')}$.

(a) Weight the row relations of $g^*\mathrm{diag}(\varepsilon)g=\mathrm{diag}(\varepsilon)$ by $-\mu$ and those of $g'$ by $\mu'$ and add: because $\operatorname{tr}\mu(g-1)-\operatorname{tr}\mu'(g'-1)$ is imaginary the real parts of the traces cancel, and since $-\mu\ge B$ off $X$ and $\le3B$, the rows of
$g-1$ off $X$ have squared norm at most $6(\norm{y_g}^2+\norm{y_{g'}}^2)$, and likewise for $g'$ off $\tau(X)$. The block $a$ of $g$ on $X$ is then within $r$ of a unitary matrix; write $a=k_1z_1$ with $k_1$ unitary and $z_1\ge0$, and translate $s$ by an
element realising $k_1^{-1}$ on $X$. This changes neither coefficient (the weights vanish on $X$, so $m_\mu$ and $m_{\mu'}$ are invariant under such left translations), nor the phase (it is additive and vanishes on $\U(X)$), nor the noncompact
parts. After translation the block on $X$ is $z_1$, within $r$ of $1$; the rows and columns off $X$ contribute $6r^2$ each and the block $r^2$, so $\norm{g_t-1}\le4r$; the equality of traces bounds $g'_t-1$ in the same way.

(b) By \cref{prop:A-decay}(b), $\abs{\theta(s)}^4\le(1+\norm{y_g}^2)^{-h}(1+\norm{y_{g'}}^2)^{-h}\le(1+\rho^2)^{-h}$. Since $\log(1+\rho^2)\ge\rho^2/2$ for $\rho\le1$ and $h\rho^2/2\ge10^{30}T^3\cdot10^{-26}T^{-2}/2=5000T$, this is at most $e^{-400T}$.

(c) The parameters $\#n,\#m$ and $L$ satisfy the hypotheses of \cref{thm:A-gaussian} with this $T$. Since $\overline{c_k(g')}=c_{-k}(g')$ and $\varphi(s)$ equals the phase evaluated at $\log g$ and $\log g'$ (additivity along the one-parameter groups),
$\theta(s)=\kappa_l\kappa_k$ with $\kappa_l=c_l(g)/\exp(\operatorname{tr}\mu\log g)$ and $\kappa_k=c_{-k}(g')/\exp(-\operatorname{tr}\mu'\log g')$. By \cref{thm:A-gaussian} there are $a,c\in[0,1]$ with $\abs{\kappa_l-a}\le a/10+t$, $\abs{\kappa_k-c}\le c/10+t$, $t=e^{-100T}\le1$. Hence
$\abs{\theta(s)-ac}\le0.21ac+4t$, and a complex number within $0.21p+4t$ of a real $p\ge0$ satisfies $\abs z\le2\re z+12t$.

(d) The decay: let the larger of $\norm g$, $\norm{g'}$ be $\norm g$; then $\abs{\theta(s)}\le\abs{c_l(g)}\le(2/\norm g)^{c}$ for $c\le h$ by \cref{prop:A-decay}(a), and $\norm{g\oplus g'}=\max(\norm g,\norm{g'})$; take $c=18N\le h$. The cone: if $\norm{y_g}^2+\norm{y_{g'}}^2\ge\rho^2$ with $T\rho=10^{-13}$, (b) gives
$\abs\theta\le e^{-100T}$, and every $z$ with $\abs z\le t'$ satisfies $\abs z\le2\re z+3t'$. Otherwise (a) with $r=\rho\le1/6$ moves $s$ to $t$ with both components within $4\rho$ of $1$, and (c) with $\delta=4\rho$, $\delta T=4\cdot10^{-13}$, applies. In both
cases $\abs\theta\le2\re\theta+12e^{-100T}=2\re\theta+12a^2$ with $a=\beta^{-50N}$. The decay with $c=18N$ gives $\abs\theta\le G^2$. If $G\ge2a$, then $12a^2\le6aG$. If $G<2a$, then $2\re\theta+6aG\ge-2\abs\theta+3G^2\ge G^2\ge\abs\theta$. In both cases
$\abs\theta\le2\re\theta+6aG$, and $\abs\theta\le G^2\le G$ since $G\le1$ where $\norm{g\oplus g'}\ge2$, while $\abs\theta\le1\le G$ elsewhere.

(e) By \cref{prop:A-decay}(c) each coefficient has modulus at least $1/2$, since $\norm{g-1},\norm{g'-1}\le\norm{g\oplus g'-1}$ and $\beta\ge\#n+L+1$, $\#m+L+1$.
\end{proof}

\subsection{Laplace's method}\label{ss:A-laplace}
\lean{New.DiscreteSeries.norm_mul_sub_mul_le, New.DiscreteSeries.norm_le_two_mul_re_add, New.DiscreteSeries.inv_one_add_sq_pow_le_exp_pow_four, New.DiscreteSeries.le_pow_mul_of_le, New.DiscreteSeries.eighteen_mul_le_of_mul_pow_three_le, New.DiscreteSeries.IsLaplaceDatum.norm_laplaceIntegrand, New.DiscreteSeries.IsLaplaceDatum.norm_laplaceIntegrand_le_of_far, New.DiscreteSeries.coe_sum_eq_fromBlocks, New.DiscreteSeries.norm_coe_sum_eq_max, New.DiscreteSeries.norm_sum_sub_one, New.DiscreteSeries.isProperMap_sum, New.DiscreteSeries.IsLaplaceDatum.one_div_four_le_norm_laplaceIntegrand, New.DiscreteSeries.IsLaplaceDatum.norm_laplaceIntegrand_le_mul_re_add_of_near, New.DiscreteSeries.IsLaplaceDatum.norm_laplaceIntegrand_le_mul_re_add, New.DiscreteSeries.IsLaplaceDatum.norm_laplaceIntegrand_le_pow, New.DiscreteSeries.norm_le_two_mul_re_add_mul, New.DiscreteSeries.IsLaplaceDatum.norm_laplaceIntegrand_le_two_mul_re_add_mul_pow, New.DiscreteSeries.IsLaplaceDatum.norm_laplaceIntegrand_le_two_mul_re_add, New.DiscreteSeries.measureReal_div_four_le, New.DiscreteSeries.norm_le_add_one_of_norm_sub_one_le, New.DiscreteSeries.measure_large_ball_le_pow_mul_small_ball, New.DiscreteSeries.IsLaplaceDatum.laplace_method}

\begin{lemma}[Covering]\label{lem:A-covering}
Let $J\colon S\to\U(\zeta)$ be a homomorphism to the unitary group of a sign vector on a set of size $d$, $\nu$ a right invariant measure on $S$, $D,R\ge1$ and $3DR^2\le\kappa$. Then
\[
  \nu\{s:\norm{J(s)y}\le R\}\le\kappa^{2d^2}\,\nu\{s:\norm{J(s)-1}\le1/D\}
\]
for every $y$. In particular $\nu\{\norm{J(s)}\le\beta+1\}\le\beta^{16d^2}\nu\{\norm{J(s)-1}\le(200\beta^5)^{-1}\}$ for $\beta\ge10^{12}$, and, if $J$ is proper and $\nu$ finite on compacts, for $c>8d^2$ the function $(2/\norm{J(s)y})^c$ is
integrable with integral at most $16^c\nu\{\norm{J(s)-1}\le1\}$.
\end{lemma}

\begin{proof}
Among the $s$ with $\norm{J(s)y}\le R$ take a maximal family $M$ whose matrices $J(s)y$ are $1/(DR)$-separated. The balls of radius $1/(2DR)$ about these points are disjoint and lie in the ball of radius $R+1$ in the real space of
$d\times d$ complex matrices, of dimension $2d^2$, so $\#M\le(3DR^2)^{2d^2}$. By maximality, every $s$ in the set has $\norm{J(s)y-J(s_0)y}\le1/(DR)$ for some $s_0\in M$, hence $\norm{J(s s_0^{-1})-1}\le\norm{J(s)y-J(s_0)y}\norm{(J(s_0)y)^{-1}}\le1/D$, since the inverse of a
unitary matrix for an indefinite form has the same norm. Hence the set is covered by $\#M$ right translates of the small ball, which have the same measure. For the first special case take $D=200\beta^5$, $R=\beta+1$ and $\kappa=\beta^8$. For
the integral, integrate by layers $\{2^a\le\norm{J(s)y}<2^{a+1}\}$, using the covering bound with $D=1$, $R=2^{a+1}$: the sum $\sum_a2^{-c(a-1)}(3\cdot4^{a+1})^{2d^2}$ converges for $c>8d^2$ and is at most $16^c$.
\end{proof}

\begin{theorem}[Laplace's method]\label{thm:A-laplace}
Let $(j,\varphi)$ be a Laplace datum with $B\ge1$, with $s\mapsto g$ proper and $s\mapsto g'$ continuous, and $\nu$ a right invariant measure on $S$, finite on compact sets. Let both parameters have entries at most $L$ and large gap $h$, let
$\beta\ge10^{12}$ bound $\#n+\#m+L$, and $h\ge10^{30}((\#n+\#m)^2\log\beta)^3$. Then $\theta$ is integrable and, with $N=(\#n+\#m)^2$,
\[
  \nu\{s:\norm g\le\beta+1,\ \norm{g'}\le\beta+1\}\le\beta^{20N}\Bigl\lvert\int_S\theta\,d\nu\Bigr\rvert.
\]
\end{theorem}

\begin{proof}
Let $J(s)=g\oplus g'\in\U(\varepsilon\oplus\eta)$, proper; let $V$, $W$ be the measures of $\{\norm J\le\beta+1\}$ and $\{\norm{J-1}\le(200\beta^5)^{-1}\}$ and $I=\abs{\int\theta}$. By \cref{prop:A-cone}(d), $\abs\theta\le G$, and $G$ is integrable with $\int G\le16^{9N}\nu\{\norm{J-1}\le1\}\le16^{9N}V$ by \cref{lem:A-covering}
($9N>8N$); so $\theta$, which is continuous, is integrable. On the small ball $\abs\theta\ge1/4$ (\cref{prop:A-cone}(e)), and $\abs\theta\le2\re\theta+6\beta^{-50N}G$ everywhere; integrating,
\[
  W/4\le\int\abs\theta\le2I+6\beta^{-50N}16^{9N}V.
\]
By \cref{lem:A-covering}, $V\le\beta^{16N}W\le8\beta^{16N}I+24\cdot16^{9N}\beta^{-34N}V$. Since $\beta\ge16$, $24\cdot16^{9N}\beta^{-34N}\le24\beta^{-25N}\le1/2$, and $V\le16\beta^{16N}I\le\beta^{20N}I$.
\end{proof}

\subsection{Positions and the period}\label{ss:A-positions}
A \emph{position} of $\U(\eta)$ in $\U(\varepsilon)$, with $\#n=\#m+2d+1$, consists of independent vectors $v_1,\dots,v_{d+1}$ whose products vanish except that $\langle v_{d+1},v_{d+1}\rangle=\pm1$, and an isometry $i_0$ of $(\C^m,\eta)$ into their orthogonal complement.
Let $A_{\le j}$ be the span of $v_1,\dots,v_j$. A matrix $Y$ \emph{lowers the flag} if $YA_{\le j}\subseteq A_{\le j-1}$ for $j\le d+1$; then $\sigma(Y)$ denotes the sum over $j\le d$ of the coefficient of $v_j$ in $Yv_{j+1}$. $Y$ \emph{induces} $Y'$ if $Yi_0=i_0Y'$ modulo $A_{\le d}$. The position is
\emph{stationary} for weights $\mu,\mu'$ if $\mu v_j=v_{j+1}$ for $j\le d$, $i_0^\dagger\mu i_0=\mu'$, and $i_0$ is the identity on common coordinates $X$. The \emph{group of the position} $R$ consists of the $g\in\U(\varepsilon)$ such that $g-1$ lowers the flag; it maps to
$\U(\eta)$ by $g\mapsto g'=i_0^\dagger gi_0$, and $\sigma(g)=\sigma(g-1)$ is additive on $R$.
\lean{New.DiscreteSeries.formAdjoint, New.DiscreteSeries.initCols, New.DiscreteSeries.IsPosition, New.DiscreteSeries.LowersFlag, New.DiscreteSeries.InducesOn, New.DiscreteSeries.IsStationary, New.DiscreteSeries.formAdjoint_mul, New.DiscreteSeries.formAdjoint_sub, New.DiscreteSeries.formAdjoint_formAdjoint, New.DiscreteSeries.trace_formAdjoint, New.DiscreteSeries.formAdjoint_intDiagonal, New.DiscreteSeries.formAdjoint_one, New.DiscreteSeries.formAdjoint_val, New.DiscreteSeries.formAdjoint_sub_one, New.DiscreteSeries.isometry_of_formAdjoint_mul_self, New.DiscreteSeries.formAdjoint_inclMatrix, New.DiscreteSeries.IsPosition.formAdjoint_mul_self, New.DiscreteSeries.IsPosition.formAdjoint_mul_vec, New.DiscreteSeries.IsPosition.vec_orthogonal, New.DiscreteSeries.IsPosition.initCols_orthogonal, New.DiscreteSeries.IsPosition.orthogonal_initCols, New.DiscreteSeries.IsPosition.initCols_isotropic, New.DiscreteSeries.IsPosition.exists_mul_eq_zero_and_mul_eq_one, New.DiscreteSeries.IsPosition.exists_mul_eq_zero_and_mul_initCols_eq_one, New.DiscreteSeries.IsPosition.hasLeftInv, New.DiscreteSeries.IsPosition.exists_eq_of_orthogonal, New.DiscreteSeries.IsPosition.trace_mul_eq_of_mul_initCols_eq_zero, New.DiscreteSeries.IsPosition.trace_mul_eq_trace_add_sum_of_inducesOn, New.DiscreteSeries.IsPosition.lowersFlag_unique, New.DiscreteSeries.LowersFlag.mul, New.DiscreteSeries.IsStationary.pow_mulVec_col_zero, New.DiscreteSeries.IsStationary.gram_pow_mulVec, New.DiscreteSeries.IsPosition.trace_eq, New.DiscreteSeries.IsStationary.phase_eq, New.DiscreteSeries.IsStationary.trace_eq_and_phase_eq}
\lean{New.DiscreteSeries.AreOppositeNodes, New.DiscreteSeries.polyVec, New.DiscreteSeries.isometryScale, New.DiscreteSeries.alternatingSignForm, New.DiscreteSeries.mul_polyVec, New.DiscreteSeries.pow_mul_polyVec, New.DiscreteSeries.eval_nodal_eq_mul_erase, New.DiscreteSeries.mul_polyVec_erase, New.DiscreteSeries.AreOppositeNodes.neg_one_pow_mul_eval_nodal_pos, New.DiscreteSeries.AreOppositeNodes.eval_nodal_ne_zero, New.DiscreteSeries.AreOppositeNodes.eval_nodal_pos, New.DiscreteSeries.AreOppositeNodes.polyVec_nodal_ne_zero, New.DiscreteSeries.AreOppositeNodes.alternatingSignForm_polyVec, New.DiscreteSeries.AreOppositeNodes.alternatingSignForm_polyVec_X_pow_mul, New.DiscreteSeries.AreOppositeNodes.alternatingSignForm_polyVec_X_pow_mul_X_pow_mul, New.DiscreteSeries.AreOppositeNodes.alternatingSignForm_polyVec_erase_X_pow_mul, New.DiscreteSeries.AreOppositeNodes.alternatingSignForm_polyVec_nodal_erase, New.DiscreteSeries.AreOppositeNodes.isometryScale_mul_alternatingSignForm, New.DiscreteSeries.AreSeparatedNodes, New.DiscreteSeries.one_le_abs_derivative_nodal, New.DiscreteSeries.abs_eval_nodal_le, New.DiscreteSeries.AreSeparatedNodes.polyVec_sq_le, New.DiscreteSeries.AreSeparatedNodes.abs_polyVec_le, New.DiscreteSeries.AreSeparatedNodes.abs_isometryScale_mul_le, New.DiscreteSeries.positionVec, New.DiscreteSeries.positionIsometry, New.DiscreteSeries.positionVec_apply_inl, New.DiscreteSeries.positionVec_apply_inr, New.DiscreteSeries.positionIsometry_apply_inl, New.DiscreteSeries.positionIsometry_apply_inl_inr, New.DiscreteSeries.positionIsometry_apply_inr_inr, New.DiscreteSeries.alternatingSignForm_const_mul_left, New.DiscreteSeries.alternatingSignForm_const_mul_right, New.DiscreteSeries.AreSeparatedNodes.norm_positionVec_le, New.DiscreteSeries.AreSeparatedNodes.norm_positionIsometry_le, New.DiscreteSeries.IsSteep.conjTranspose_mul_signMatrix_mul_apply, New.DiscreteSeries.IsSteep.conjTranspose_mul_signMatrix_mul_apply_of_real, New.DiscreteSeries.AreOppositeNodes.linearIndependent_positionVec, New.DiscreteSeries.IsSteep.gram_positionVec, New.DiscreteSeries.IsSteep.gram_positionIsometry_inr, New.DiscreteSeries.IsSteep.isPosition, New.DiscreteSeries.intDiagonal_mul_positionVec, New.DiscreteSeries.AreSeparatedNodes.norm_pow_mulVec_positionVec_le, New.DiscreteSeries.exists_intDiagonal_mul_positionIsometry, New.DiscreteSeries.IsPosition.formAdjoint_mul_mul_eq, New.DiscreteSeries.IsSteep.exists_isStationary}

\begin{proposition}[Two traces]\label{prop:A-traces}
Let $(v,i_0)$ be stationary for $\mu,\mu'$, and let $Y$ and $Y^\dagger$ lower the flag, with sums $\sigma$, $\sigma'$, and let $Y$ induce $Y'$. Then $\operatorname{tr}Y=\operatorname{tr}Y'$ and $\operatorname{tr}\mu Y-\operatorname{tr}\mu'Y'=\sigma+\bar\sigma'$.
\end{proposition}

\begin{proof}
Complete $v_1,\dots,v_{d+1}$ and the columns of $i_0$ by vectors $w_1,\dots,w_d$ in the complement with $\langle w_a,v_b\rangle=\delta_{ab}$ and $w_a\perp i_0$; the products of the $v$'s force this to be a basis. In this basis the diagonal entries of $Y$ at the $v_j$ vanish because $Y$
lowers the flag, those at the $w_a$ are $\langle Yw_a,v_a\rangle=\langle w_a,Y^\dagger v_a\rangle=0$ because $Y^\dagger$ lowers the flag, and the block at $i_0$ is $Y'$ modulo $A_{\le d}$; so $\operatorname{tr}Y=\operatorname{tr}Y'$. For the phase, $\mu$ maps $v_j$ to $v_{j+1}$, so the diagonal entries of $\mu Y$ at the
$v_j$ and the $w_j$ are the coefficients of $v_j$ in $Yv_{j+1}$ and the conjugates of those of $Y^\dagger$; at $i_0$ the block is $i_0^\dagger\mu Yi_0=i_0^\dagger\mu i_0Y'=\mu'Y'$ modulo terms in $A_{\le d}$, which pair to zero with $i_0$.
\end{proof}

\begin{proposition}[The stationary position]\label{prop:A-stationary}
Let $l$ be steep for $(X,L,B)$ with $B\ge1$, and let $\mu'$ vanish on $X$, where $\eta=+1$, and increase strictly in $[0,B']$ on the other $L'$ coordinates with alternating signs, $B'\ge0$ and $L=L'+2d+1$. Then there is a stationary
position with $d+1$ vectors; $v_{d+1}$ has norm $(-1)^{L'}$, and the entries of the $v_j$, of $i_0$ and of $\mu^av_1$, $a\le2d$, have modulus at most $(3B+B')^L$.
\end{proposition}

\begin{proof}
Off $X$, let $p=\prod_i(t-\mu_i)$ and $q=\prod_j(t-\mu'_j)$, with the roots $\mu_i<0\le\mu'_j$ distinct integers. For a real polynomial $F$ let $[F]$ be the vector with entries $F(\mu_i)\abs{p'(\mu_i)q(\mu_i)}^{-1/2}$; then $\mu[F]=[tF]$. For the alternating
form $\langle x,y\rangle=\sum_i(-1)^ix_iy_i$, the sum of residues gives $\langle[F_1],[F_2]\rangle=(-1)^{L'}\sum_i\operatorname{Res}_{\mu_i}F_1F_2/(pq)$, the signs of $q(\mu_i)$ being $(-1)^{L'}$ and those of $p'(\mu_i)$ alternating. Put $v_j=[t^{j-1}q]$. For $a+b\le2d$,
$\langle[t^aq],[t^bq]\rangle=(-1)^{L'}\sum\operatorname{Res}t^{a+b}/p$, which is $(-1)^{L'}$ if $a+b=2d=\deg p-1$ and $0$ otherwise; so the $v_j$ have the products of a position, and $\mu v_j=v_{j+1}$. Let $q_j=q/(t-\mu'_j)$ and let the columns of $i_0$ be
$\abs{p(\mu'_j)/q'(\mu'_j)}^{1/2}[q_j]$. Then $\langle[q_j],[t^aq]\rangle=0$ for $a\le2d$ (the numerator $t^aq_j$ has degree less than $L-1$ after division by $p$ only when the residue at $\mu'_j$ is absent), and $\langle[q_j],[q_{j'}]\rangle$ is $0$ for $j\ne j'$ and
$(-1)^{L'+1}q'(\mu'_j)/p(\mu'_j)$ for $j=j'$, the only extra pole; with the scaling the columns of $i_0$ are orthonormal with signs alternating. Finally $t q_j=\mu'_jq_j+q$ gives $\mu i_0=i_0\mu'+v_1(\cdots)$, so $i_0^\dagger\mu i_0=\mu'$. On $X$ take the identity.
The entries are values of polynomials of degree at most $L$ at points of modulus at most $3B$, divided by products of differences of distinct integers, which are at least $1$.
\end{proof}

\lean{New.DiscreteSeries.mul_initCols, New.DiscreteSeries.mul_initCols_eq, New.DiscreteSeries.LowersFlag.inv, New.DiscreteSeries.positionGroup, New.DiscreteSeries.positionSum, New.DiscreteSeries.lowersFlag_positionSum, New.DiscreteSeries.exists_sub_one_mul_eq_initCols_mul, New.DiscreteSeries.IsPosition.positionSum_mul, New.DiscreteSeries.IsPosition.isClosed_positionGroup, New.DiscreteSeries.IsPosition.vec_orthogonal_sub_one_mul, New.DiscreteSeries.IsPosition.inducesOn, New.DiscreteSeries.IsPosition.formAdjoint_conj_mul, New.DiscreteSeries.IsPosition.isometry_formAdjoint_conj, New.DiscreteSeries.IsPosition.inducedHom, New.DiscreteSeries.IsPosition.inducedHom_val, New.DiscreteSeries.IsPosition.inducedHom_eq, New.DiscreteSeries.IsPosition.periodIntegrand, New.DiscreteSeries.IsPosition.exists_inducedHom_eq, New.DiscreteSeries.IsStationary.isLaplaceDatum, New.DiscreteSeries.IsStationary.integrable_periodIntegrand_and_measure_le, New.DiscreteSeries.IsStationary.period_lower_bound_of_surjective, New.DiscreteSeries.IsPosition.gram_fromCols, New.DiscreteSeries.conj_inl_sub_one, New.DiscreteSeries.norm_conj_inl_le, New.DiscreteSeries.conj_inl_sub_one_mul, New.DiscreteSeries.lowersFlag_conj_inl_sub_one, New.DiscreteSeries.inducesOn_conj_inl_sub_one, New.DiscreteSeries.IsPosition.exists_conj_inl_eq, New.DiscreteSeries.IsSteep.lowestKType_neg_mem, New.DiscreteSeries.sq_norm_fromCols_le, New.DiscreteSeries.IsSteep.exists_isStationary_conjTranspose_mul_mul_eq_one, New.DiscreteSeries.IsSteep.exists_volume_le_mul_norm_integral_dsCoeff}

\begin{theorem}[Lower bound for periods]\label{thm:A-period}
Let $(v,i_0)$ be a stationary position for the lowest weights of $l$ and $k$, $l$ steep with $B\ge1$, and let $\mu'$ vanish on $X$, be nonnegative, and be at most $3B$ unless $\U(\eta)$ is compact. Let both parameters have large gap $h$ and
entries at most $L$, $N=\#n+\#m$, $\beta\ge\max(10^{12},N+L)$ and $h\ge10^{30}(N^2\log\beta)^3$. Then $\theta(g)=c_l(g)\overline{c_k(g')}\exp(\overline{\sigma(g)}-\sigma(g))$ is integrable over $R$ for every right invariant measure finite on compact sets, and
\[
  \nu\{g\in R:\norm g,\norm{g'}\le\beta+1\}\le\beta^{20N^2}\Bigl\lvert\int_R\theta\,d\nu\Bigr\rvert.
\]
The same holds for a group $S$ with a proper homomorphism onto $R$.
\end{theorem}

\begin{proof}
For $g\in R$, $Y=g-1$ lowers the flag, and so does $Y^\dagger=g^{-1}-1$, since $R$ is a group; $g$ induces $g'$. By \cref{prop:A-traces}, $\operatorname{tr}(g-1)=\operatorname{tr}(g'-1)$ and
$\operatorname{tr}\mu(g-1)-\operatorname{tr}\mu'(g'-1)=\sigma(g)+\overline{\sigma(g^{-1})}=\sigma(g)-\overline{\sigma(g)}$ by additivity, which is imaginary. The unitary group of $X$ lies in $R$, acting the same way in both factors. Hence $(g\mapsto(g,g'),\ \sigma-\bar\sigma)$ is a Laplace datum, the
inclusion of the closed subgroup $R$ is proper, and \cref{thm:A-laplace} applies. A proper surjection transports the measure and the integrand.
\end{proof}

\begin{theorem}[Restriction]\label{thm:A-restriction}
Let $l$ be steep for $(X,M,B)$ with $M$ even and $B\ge1$, and let $l'$ be a parameter of $\U(\varepsilon\oplus1)$ with $-l'$ steep for $(X,M+1,B)$. Let both have large gap $h$ (for $\#n$ and $\#n+1$), entries at most $L$, $\beta\ge10^{12}$ at least
$2\#n+1+L$ and $(\#n+1)^4(6B)^{2M+2}$, and $h\ge10^{30}((2\#n+1)^2\log\beta)^3$. Then some $y\in\U(\varepsilon\oplus1)$ with $\norm y^2\le\beta$ has
\[
  \vol\{g\in\U(\varepsilon):\norm{g-1}\le1\}\le\beta^{20(2\#n+1)^2}\Bigl\lvert\int_{\U(\varepsilon)}c_l(g)\,\overline{c_{l'}(y^{-1}(g\oplus1)y)}\,dg\Bigr\rvert.
\]
\end{theorem}

\begin{proof}
Take the stationary position of \cref{prop:A-stationary} of $\U(\varepsilon)$ in $\U(\varepsilon\oplus1)$ for the parameters $-l'$ and $-l$ ($d=0$, one vector $v_1$), put $w=(i_0,v_1)$ and $y=w^{-1}$; the entry bound gives $\norm y^2\le\beta$. The group of the position is
$w\U(\varepsilon)w^{-1}$, the stabiliser of $v_1$, and $g\mapsto(w(g\oplus1)w^{-1},g)$ maps $\U(\varepsilon)$ onto it properly. With $d=0$ the sum $\sigma$ vanishes, so the integrand of \cref{thm:A-period} is the conjugate of the integrand above. The ball
$\norm{g-1}\le1$ lies in the set whose volume the theorem bounds.
\end{proof}

\section{Background results in the form used}\label{app:background}

This appendix collects the results from the literature on which the argument rests, in the form in
which the Lean development proves and uses them. \Cref{ss:B-analytic-intro} to
\cref{ss:B-zero-symmetry} treat the analytic inputs of \cref{part:reduction}; they lie on the main line
of the argument and are proved in full. The algebraic background of
\cref{part:derivatives,part:upper,part:spanning,part:lower,part:congruences} is stated in the later
sections of this appendix, with its sources.


\subsection{Conventions}\label{ss:B-analytic-intro}
Let $\chi$ be a Dirichlet character modulo $N\ge1$. As in \cref{sec:transform}, $E_\chi(s)$ is
$L(s,\chi)$ if $\chi$ is not principal and the entire function $(s-1)L(s,\chi)$ if it is. We also use
\[
  f_\chi(s)=
  \begin{cases}
    L(s,\chi) & \text{if $\chi$ is not principal,}\\
    E_\chi(s)/s & \text{if $\chi$ is principal,}
  \end{cases}
\]
which is holomorphic on $\re s>0$ and has the size of $L(s,\chi)$ for large $\abs s$. For
$\re s>1$, $f_\chi(s)=L(s,\chi)(s-\delta_\chi)/s$ with $\delta_\chi=1$ or $0$ according as $\chi$ is
principal or not. Since $E_\chi$ has no zeros on $\re s\ge1$, neither has $f_\chi$.
\lean{New.regularL, New.regularL_eq, New.differentiableAt_regularL}

\subsection{Growth near the line \texorpdfstring{$\re s=1$}{Re s = 1} and a zero-free region}\label{ss:B-zero-free}

\begin{lemma}\label{lem:B-partial-sums}
Let $\kappa_\chi=N^{-1}\sum_{a\bmod N}\chi(a)$, which is $0$ unless $\chi$ is principal, and
$\abs{\kappa_\chi}\le1$. For real $x\ge0$, $\bigl\lvert\sum_{1\le n\le x}\chi(n)-\kappa_\chi x\bigr\rvert\le2N$.
For $A>0$ and $\re s\ge1+1/A$, $\abs{L(s,\chi)}\le1+A$.
\end{lemma}
\lean{New.charMean, New.norm_charMean_le_one, New.charMean_eq_zero, New.norm_sum_char_sub_le, New.norm_LSeries_char_le}

\begin{proof}
A sum of $\chi$ over $N$ consecutive integers equals $N\kappa_\chi$, so the difference
$\sum_{n\le x}\chi(n)-\kappa_\chi x$ is a sum of fewer than $N$ values of $\chi$ less a number of
absolute value at most $N$. For the last claim, $\abs{L(s,\chi)}\le\zeta(\sigma)\le1+\int_1^\infty
t^{-\sigma}\dd t=1+1/(\sigma-1)$ with $\sigma=\re s$.
\end{proof}

\begin{lemma}\label{lem:B-linear-bound}
For $\re s\ge1/2$, $\abs{f_\chi(s)}\le1+4N\abs s$.
\end{lemma}
\lean{New.norm_regularL_le_linear, New.norm_integral_mul_cpow_le, New.differentiableAt_integral_mul_cpow, New.norm_sub_ite_le}

\begin{proof}
Write $\sum_{n\le t}\chi(n)=\kappa_\chi t+r(t)$, so that $\abs{r(t)}\le2N$ by \cref{lem:B-partial-sums},
and put $\Phi(s)=\int_1^\infty r(t)t^{-s-1}\dd t$. The integral converges absolutely and defines a
holomorphic function on $\re s>0$ with $\abs{\Phi(s)}\le2N/\re s$. For $\re s>1$, partial summation
gives $L(s,\chi)=s\bigl(\Phi(s)+\kappa_\chi/(s-1)\bigr)$, hence
$f_\chi(s)=\kappa_\chi+\Phi(s)(s-\delta_\chi)$; in the non-principal case $\kappa_\chi=0$. Both sides
are holomorphic on $\re s>0$, so the identity holds there. For $\re s\ge1/2$ we have
$\abs{s-\delta_\chi}\le\abs s$, and $\abs{f_\chi(s)}\le1+(2N/\re s)\abs s\le1+4N\abs s$.
\end{proof}

\begin{lemma}\label{lem:B-L-vs-f}
Let $\re s>1$ and $l\ge1$; if $\chi$ is principal, let $\abs{s-1}\ge1/l$. Then
$\abs{L(s,\chi)}\le2l\abs{f_\chi(s)}$.
\end{lemma}
\lean{New.norm_LSeries_le_mul_norm_regularL}

\begin{proof}
$\abs{L(s,\chi)}=\abs{f_\chi(s)}\abs s/\abs{s-\delta_\chi}$, and $\abs s\le2l\abs{s-\delta_\chi}$: for
principal $\chi$, $\abs s\le\abs{s-1}+1\le(1+l)\abs{s-1}$.
\end{proof}

\begin{lemma}\label{lem:B-square-bound}
Let $l\ge10^{10}$ and $N\le e^l$. Then $\abs{f_\chi(s)}\le l^2$ for $\re s\ge1-1/l$ and
$\abs s\le3e^l$, and $\abs{f_\chi'(s)}\le2l^3$ for $\re s\ge1-1/(2l)$ and $\abs s\le2e^l$.
\end{lemma}
\lean{New.norm_regularL_le_sq, New.norm_deriv_regularL_le}

\begin{proof}
Fix $s$ and put $a=\re s+2/l-1/3$ and $g(z)=f_\chi(z)/(z-s+2)$ on the strip $a\le\re z\le a+1/3$.
There $\abs{z-s+2}\ge\re(z-s+2)\ge1$, and $\abs z\le\abs{z-s+2}+\abs s+2\le4e^l\abs{z-s+2}$, so by
\cref{lem:B-linear-bound} $\abs{g(z)}\le(1+16e^{2l})\le e^{3l}$; in particular $g$ is bounded on the
strip. On the right edge, $\re z=\re s+2/l\ge1+1/l$, and $\abs{g(z)}\le\abs{f_\chi(z)}\le\abs{L(z,\chi)}
\le1+l$ by \cref{lem:B-partial-sums}. The point $s$ divides the strip in the ratio $1-6/l$ to $6/l$,
so the three-lines theorem gives
\[
  \abs{g(s)}\le\bigl(e^{3l}\bigr)^{6/l}(1+l)^{1-6/l}\le3^{18}(1+l),
\]
and $\abs{f_\chi(s)}=2\abs{g(s)}\le2\cdot3^{18}(1+l)\le l^2$. For the derivative apply Cauchy's
estimate on the circle of radius $1/(2l)$ about $s$, whose points satisfy the hypotheses of the first
bound.
\end{proof}

\begin{lemma}[The $3$--$4$--$1$ inequality]\label{lem:B-341}
Let $l\ge10^{10}$, $N\le e^l$, $0<\eta\le1$, $\re s\ge1+\eta$ and $\abs s\le\frac32e^l$; if $\chi^2$ is
principal, let $\abs{s-1}\ge1/l$. Then $\eta^3\le256\,l^7\abs{f_\chi(s)}^4$.
\end{lemma}
\lean{New.pow_three_le_mul_norm_regularL_pow}

\begin{proof}
Write $s=\sigma+it$ and $s_2=\sigma+2it$. For $\sigma>1$ the classical inequality
$\abs{L(\sigma,\chi_0)^3L(s,\chi)^4L(s_2,\chi^2)}\ge1$ holds, $\chi_0$ the principal character. Here
$\abs{L(\sigma,\chi_0)}\le1+1/\eta\le2/\eta$; $\abs{L(s,\chi)}\le2l\abs{f_\chi(s)}$ by
\cref{lem:B-L-vs-f}; and $\abs{L(s_2,\chi^2)}\le2l\abs{f_{\chi^2}(s_2)}\le2l^3$ by
\cref{lem:B-L-vs-f,lem:B-square-bound}, as $\abs{s_2-1}\ge\abs{s-1}$ and $\abs{s_2}\le2\abs s$. Multiply.
\end{proof}

\begin{lemma}\label{lem:B-zero-free-l}
Let $l\ge10^{10}$ and $N\le e^l$, and if $\chi^2$ is principal assume that $\abs{f_\chi(z)}\ge1/l$ for
$\abs{z-1}\le1/l$. For $\re s\ge1-l^{-25}$ and $\abs s\le e^l$, the function $E_\chi$ does not vanish
at $s$, and $\abs{E_\chi'(s)/E_\chi(s)}\le2l^{25}$.
\end{lemma}
\lean{New.div_pow_le_norm_regularL, New.norm_logDeriv_regularL_le, New.norm_logDeriv_entireL_le}

\begin{proof}
First, $\abs{f_\chi(v)}\ge12/l^{22}$ for $\re v\ge1+l^{-25}$ and $\abs v\le\frac32e^l$: if
$\chi^2$ is principal and $\abs{v-1}<1/l$ this is the hypothesis; otherwise \cref{lem:B-341} with
$\eta=l^{-25}$ gives $l^{-75}\le256\,l^7\abs{f_\chi(v)}^4$, and $256\cdot12^4\le l^6$. Next let $s$ be as
in the statement and $v=s+2l^{-25}$. On the segment from $s$ to $v$ the bound $\abs{f_\chi'}\le2l^3$ of
\cref{lem:B-square-bound} applies, so $\abs{f_\chi(v)-f_\chi(s)}\le4/l^{22}$ and
$\abs{f_\chi(s)}\ge8/l^{22}$. Hence $f_\chi(s)\ne0$ and $\abs{f_\chi'(s)/f_\chi(s)}\le l^{25}/4$. Finally
$E_\chi=f_\chi u$ with $u(z)=z$ or $1$, and $\abs{u'(s)/u(s)}\le1/\abs s\le2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:zero-free}]
Since $f_\chi(1)\neq0$ and $f_\chi$ is continuous at $1$, the hypothesis of \cref{lem:B-zero-free-l} on
$\chi^2$ holds for all sufficiently large $l$, and so does $N\le e^l$.
\end{proof}

\subsection{A Tauberian theorem}\label{ss:B-tauberian}

\begin{proof}[Proof of \cref{thm:tauberian}]
\emph{Step 1: regularity of $R$.} Chaining steps of length at most $1$ gives
$\abs{R(v)-R(u)}\le L\abs{v-u}$ for all $u,v\ge0$; hence $\abs{R(v)}\le(\abs{R(0)}+L)e^v$ for $v\ge0$.
Put $\Phi(s)=(F(s)-F(1))/(s-1)$. For $\re s>2$, differentiation under the integral sign gives
$\Phi^{(k)}(s)=\int_0^\infty(-v)^kR(v)e^{(1-s)v}\dd v$.

\emph{Step 2: a Taylor coefficient as a mean.} Let $H>1$ and $k\ge0$. The density
$g(v)=H^{k+1}v^ke^{-Hv}/k!$ on $(0,\infty)$ has mean $u=(k+1)/H$ and variance $(k+1)/H^2$, and
\[
  \frac{(-H)^kH}{k!}\,\Phi^{(k)}(1+H)=\int_0^\infty R(v)\,g(v)\dd v.
\]
If $\abs{R(v)-c}\le a+b(v-u)^2$ for $v>0$, the coefficient lies within $a+b(k+1)/H^2$ of $c$. By
Step 1 and $\abs{v-u}\le\delta+(v-u)^2/\delta$, this holds with $c=R(u)$, $a=L\delta$, $b=L/\delta$
for every $\delta>0$: the coefficient lies within $L(\delta+u^2/((k+1)\delta))$ of $R(u)$.

\emph{Step 3: a Taylor coefficient is small.} Let $0<\eta\le H$, and let $F$ be holomorphic and at most
$M$ in absolute value on the closed disc $D$ of radius $H+\eta$ about $1+H$. Then $\Phi$ is holomorphic
on $D$, and on its boundary $\abs{s-1}\ge\eta$, so $\abs\Phi\le2M/\eta$ there. Cauchy's estimate and
$H/(H+\eta)\le1-\eta/(2H)\le e^{-\eta/(2H)}$ give
\[
  \Bigl\lvert\frac{(-H)^kH}{k!}\Phi^{(k)}(1+H)\Bigr\rvert
  \le\frac{2M}{\eta}(H+\eta)\Bigl(\frac{H}{H+\eta}\Bigr)^{k+1}
  \le\frac{4MH}{\eta}\exp\Bigl(-\frac{(k+1)\eta}{2H}\Bigr).
\]

\emph{Step 4: choice of the parameters.} Given $B$ and a large $u$, put $l=(2B+5)\log u$,
$\eta=l^{-A}$, $k=\lfloor u^{2B+4}\rfloor$ and $H=(k+1)/u$. Then $1<H\le2u^{2B+4}$, and the disc $D$
lies in the region $\re s\ge1-l^{-A}$, $\abs s\le2H+\eta+1\le u^{2B+5}=e^l$, where $\abs F\le l^A$
for large $u$. Since $l^{2A}\le u$ and $u^{3B+7}\le e^{\sqrt u/2}$ for large $u$, and
$(k+1)\eta/(2H)=u/(2l^A)\ge\sqrt u/2$, Step~3 bounds the coefficient by
$l^{2A}\cdot4H\cdot e^{-\sqrt u/2}\le u\cdot u^{2B+5}\cdot u^{-3B-7}=u^{-B-1}$. Step~2 with
$\delta=u^{-B-1}$ places it within $2Lu^{-B-1}$ of $R(u)$. Hence $\abs{R(u)}\le(1+2L)u^{-B-1}\le u^{-B}$
for $u\ge1+2L$.
\end{proof}
\lean{New.iteratedDeriv_transform, New.integrableOn_and_integral_gamma_mul_quadratic, New.norm_taylorCoeff_transform_sub_le, New.norm_iteratedDeriv_dslope_le, New.norm_taylorCoeff_dslope_le, New.abs_sub_le_of_unit_steps, New.norm_taylorCoeff_transform_sub_le_of_lipschitz, New.norm_taylorCoeff_dslope_le_inv_pow}

\subsection{Primes in short logarithmic windows}\label{ss:B-primes}
We prove \cref{thm:prime-windows} by Newman's contour method. Let $M_0$ be a positive multiple of $4$
and $A\ge1$.

\begin{lemma}\label{lem:B-real-chars}
Let $k\ge2$. A character $\chi$ modulo $M_0^k$ with $\chi^2$ principal is induced by a character
$\chi_0$ modulo $M_0^2$, and $f_\chi=f_{\chi_0}$.
\end{lemma}
\lean{New.factorsThrough_sq_of_sq_eq_one, New.exists_regularL_eq_of_sq_eq_one}

\begin{proof}
Every unit $u\equiv1\pmod{M_0^2}$ is a square modulo $M_0^k$: write $u=1-4M_0mt$ with $M_0=4m$, and
solve $c^2+c=-M_0mt$ by Newton's iteration, which converges since $M_0mt$ is nilpotent modulo $M_0^k$;
then $u=(1+2c)^2$. Hence $\chi$ is trivial on the kernel of reduction to $M_0^2$. The two moduli have
the same prime factors, so the $L$-functions of $\chi$ and $\chi_0$ have the same Euler factors.
\end{proof}

\begin{lemma}\label{lem:B-near-one}
For all large $X$: for every $k>1$ with $M_0^k\le X^A$, every character $\chi$ modulo $M_0^k$ and every
$s$ with $\abs{s-1}\le1/X$, $E_\chi(s)\ne0$ and $\abs{E_\chi'(s)/E_\chi(s)}\le X$.
\end{lemma}
\lean{New.eventually_norm_logDeriv_entireL_le_near_one}

\begin{proof}
Apply \cref{lem:B-zero-free-l} with $l=(A+1)\log X$, so that $e^l=X^{A+1}\ge M_0^k$. Its hypothesis
for $\chi$ with $\chi^2$ principal concerns, by \cref{lem:B-real-chars}, only the finitely many
characters modulo $M_0^2$, and holds for large $l$ as in the proof of \cref{thm:zero-free}. For large
$X$, $2l^{25}\le X$, so $\re s\ge1-1/X\ge1-l^{-25}$, and $\abs s\le2\le e^l$.
\end{proof}

\begin{proof}[Proof of \cref{thm:prime-windows}]
Write $W=X^2$ and $q=M_0^k$, and let $a(n)=\Lam(n)$ if $n\equiv1\pmod q$ and $a(n)=0$ otherwise. By
orthogonality, for $\re z>0$,
\[
  \sum_{n\ge1}a(n)n^{-1-z}=\frac{F(z)}{z},\qquad
  F(z)=\frac{1}{\totient(q)}\Bigl(1-z\sum_{\chi\bmod q}\frac{E_\chi'}{E_\chi}(1+z)\Bigr).
\]
By \cref{lem:B-near-one}, $F$ is holomorphic and $\abs F\le2$ on $\abs z\le1/X$. Let $b(n)=\Lam(n)$
for prime powers $n=p^e$ with $e\ge2$ and $b(n)=0$ otherwise; since $\psi(x)-\vartheta(x)=O(\sqrt x)$,
$C=\sum_nb(n)n^{-3/4}<\infty$, and we take $X\ge\max(C,200)$.

Suppose that no prime $p\equiv1\pmod q$ has $\log p\in[U,U+X^2]$. Then $a(n)\le b(n)$ whenever
$\log n\in[U,U+X^2]$. Let $P(z)=\sum_{n<e^U}a(n)n^{-1-z}$ and
$\mathcal E(z)=\re\bigl(2-Uz-\frac X4(1+Xz)^2\bigr)$. We claim that on the circle $\abs z=1/X$
\begin{equation}\label{eq:B-newman}
  \abs{F(z)-zP(z)}\le3U\,e^{\mathcal E(z)}.
\end{equation}
On the circle, a computation with $X^2(\im z)^2=1-(X\re z)^2$ gives
$\mathcal E(z)=2-(U+t)\re z$ with $t=\frac{X^2}{2}(1+X\re z)\in[0,X^2]$. Two facts are used: for every
real $\sigma$ and every $n$, $\abs{a(n)n^{-1-z}}=e^{\log n(\sigma-\re z)}a(n)n^{-1-\sigma}$; and the
total $\sum a(n)n^{-1-1/U}=UF(1/U)\le2U$.

If $\re z\le1/U$, each term of $P$ has $\log n\le U$, so
$\log n\,(1/U-\re z)\le1-U\re z\le\mathcal E(z)$ (using $t\re z\le X^2/U\le1$); hence
$\abs{P(z)}\le e^{\mathcal E(z)}\cdot2U$, and
$\abs{F(z)-zP(z)}\le2+\frac1{200}\cdot2Ue^{\mathcal E(z)}\le3Ue^{\mathcal E(z)}$, as
$\mathcal E(z)\ge0$ and $U\ge X^2$.

If $\re z\ge1/U$, then $F(z)-zP(z)=z\sum_{n\ge e^U}a(n)n^{-1-z}$. In the window, $a(n)\le b(n)$ and
$\log n\,(-\frac14-\re z)\le U(-\frac14-\re z)\le\mathcal E(z)$, since $t\re z\le U/200$; so these terms
are at most $e^{\mathcal E(z)}b(n)n^{-3/4}$. Beyond the window, $\log n\ge U+t$ and
$\log n\,(1/U-\re z)\le(U+t)(1/U-\re z)\le\mathcal E(z)$; so these terms are at most
$e^{\mathcal E(z)}a(n)n^{-1-1/U}$. The sum is at most $e^{\mathcal E(z)}(2U+C)\le3Ue^{\mathcal E(z)}$.
This proves \eqref{eq:B-newman}.

The function $G(z)=(F(z)-zP(z))\exp\bigl(-2+Uz+\frac X4(1+Xz)^2\bigr)$ is holomorphic on
$\abs z\le1/X$ and, by \eqref{eq:B-newman}, at most $3U$ on its boundary. By the maximum principle
$\abs{G(0)}\le3U$. But $G(0)=F(0)e^{X/4-2}=e^{X/4-2}/\totient(q)$, and
$3U\totient(q)e^2\le3e^2X^{4A}<e^{X/4}$ for large $X$, as $U,q\le X^{2A}$. This contradiction proves the
theorem.
\end{proof}
\lean{New.summable_vonMangoldt_not_prime, New.hasSum_residueClass_one, New.norm_one_sub_mul_sum_div_totient_le, New.exists_shift_le_re_exponent, New.norm_le_of_term_le_majorant, New.norm_sub_mul_sum_term_le, New.analyticOnNhd_sub_mul_sum_term}

\subsection{Theta series and the P\'olya--Vinogradov inequality}\label{ss:B-theta}

\begin{lemma}[P\'olya--Vinogradov]\label{lem:B-pv}
Let $\chi\ne1$ be a character modulo $q$. For every $X\ge0$,
$\bigl\lvert\sum_{1\le v\le X}\chi(v)\bigr\rvert\le2\sqrt q\,(1+\log q)$.
\end{lemma}
\lean{New.norm_gaussSum_of_isPrimitive, New.four_mul_le_norm_stdAddChar_sub_one, New.norm_sum_stdAddChar_pow_le, New.norm_sum_le_of_isPrimitive, New.card_divisors_le_two_mul_sqrt, New.sum_eq_sum_divisors_of_changeLevel_eq, New.polya_vinogradov}

\begin{proof}
For a primitive character $\psi\ne1$ modulo $M$, the Gauss sum $\tau(\psi)$ has absolute value $\sqrt M$,
and $\psi(v)=\tau(\bar\psi)^{-1}\sum_{k\bmod M}\bar\psi(k)e(kv/M)$. Summing the geometric series in $v$
and using $\abs{e(k/M)-1}\ge4x(1-x)$ for $k=xM$, $0<x<1$, gives
$\bigl\lvert\sum_{v\le X}\psi(v)\bigr\rvert\le\sqrt M(1+\log M)$. If $\chi$ modulo $q=Mr$ is induced by
$\psi$, then $\sum_{v\le X}\chi(v)=\sum_{d\mid r}\mu(d)\psi(d)\sum_{e\le X/d}\psi(e)$, and $r$ has at most
$2\sqrt r$ divisors.
\end{proof}

Fix a parity $j\in\{0,1\}$ and put $w(z)=z^je^{-\pi z^2}$. For a sequence $c$ with $\abs{c(n)}\le1$ let
\begin{gather*}
  \theta_c(u)=u^{1/2}\sum_{n\ge1}c(n)\,w(nu)\quad(u>0),\\
  \Gamma_j(s)=\int_0^\infty w(z)z^s\frac{\dd z}{z}=\tfrac12\pi^{-(s+j)/2}\Gamma\bigl(\tfrac{s+j}2\bigr)
  \quad(\re s>0).
\end{gather*}
\lean{New.gaussianMonomial, New.gaussianTheta, New.thetaSeries, New.gaussianMellin, New.gaussianMellin_eq}

\begin{lemma}\label{lem:B-theta}
Let $\abs{c(n)}\le1$ for all $n$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\abs{\theta_c(u)}\le3e^{-u}u^{-1/2}$ for $u>0$.
\item For $\re s>1$, $\int_0^\infty\theta_c(u)u^{s-1/2}\frac{\dd u}u=\Gamma_j(s)\sum_nc(n)n^{-s}$; with
$c\mu$ in place of $c$ and $c=\chi$ a character, the right side is $\Gamma_j(s)/L(s,\chi)$.
\item Let $\chi\ne1$ be a character modulo $q$ of parity $j$, that is, $\chi(-1)=(-1)^j$. Then
$\bigl\lvert\sum_n\chi(n)w(nt)\bigr\rvert\le3eq\,e^{-t}$ for $t>0$, and the identity of (b) for $c=\chi$
holds for $\re s>0$, with absolute convergence.
\item If moreover $\chi$ is primitive of conductor $q$, then $\abs{\theta_\chi(1/(qt))}=\abs{\theta_\chi(t)}$
for $t>0$, and
$\int_0^\infty\abs{\theta_\chi(u)}\frac{\dd u}u=2\int_{q^{-1/2}}^\infty\abs{\theta_\chi(u)}\frac{\dd u}u$.
\end{enumerate}
\end{lemma}
\lean{New.summable_and_norm_gaussianTheta_le, New.norm_thetaSeries_le, New.mellin_gaussianTheta, New.mellin_thetaSeries, New.mellin_thetaSeries_moebius, New.poisson_summation_gaussianMonomial, New.gaussianTheta_poisson_summation, New.norm_gaussianTheta_char_le, New.mellin_gaussianTheta_char, New.hasMellin_thetaSeries_char, New.norm_thetaSeries_inv, New.integral_norm_thetaSeries_div}

\begin{proof}
(a) $\abs{w(t)}\le3e^{-2t}$ for $t\ge0$ (as $\pi>3$), and the geometric series gives
$\sum_n\abs{w(nt)}\le3e^{-t}/t$. (b) Integrate term by term, using the substitution $u\mapsto u^2$ in
$\Gamma_j$. (c) For $t\ge1$ use (a). For $t<1$, Poisson summation in each residue class modulo $q$ gives
$t\,\bigl\lvert\sum_n\chi(n)w(nt)\bigr\rvert=\bigl\lvert\sum_n\check\chi(n)w(n/(qt))\bigr\rvert$, where
$\check\chi(n)=q^{-1}\sum_{a\bmod q}\chi(a)e(an/q)$ has absolute value at most $1$ and $\check\chi(0)=0$;
the sums run over $n\ge1$ because both $\chi$ and $\check\chi$ have parity $j$. Bound the right side by
(a). The bound makes the integral converge for $\re s>0$ and defines a holomorphic function there,
equal to $\Gamma_j(s)L(s,\chi)$ for $\re s>1$, hence for $\re s>0$. (d) For primitive $\chi$,
$q\check\chi=\tau(\chi)\bar\chi$ with $\abs{\tau(\chi)}=\sqrt q$, and the identity of (c) becomes the
transformation formula in absolute value. The map $u\mapsto1/(qu)$ preserves $\dd u/u$ and $\abs{\theta_\chi}$
and exchanges $(0,q^{-1/2})$ with $(q^{-1/2},\infty)$.
\end{proof}

\subsection{Quadratic twists without zeros in a box}\label{ss:B-quadratic-twists}
For $T>0$ and a sequence $c$ with $\abs{c(n)}\le1$ put
\[
  J(c,T)=\int_{1/T}^\infty\bigl(\abs{\theta_c(u)}+\abs{\theta_{c\mu}(u)}\bigr)\frac{\dd u}u,
  \qquad
  \mathcal M(s)=\int_{1/T}^\infty\theta_{c\mu}(u)\,u^{s-1/2}\frac{\dd u}u .
\]
For $c=\chi$ the function $\mathcal M$ is a truncation of the integral for $\Gamma_j/L(\,\cdot\,,\chi)$
in \cref{lem:B-theta}(b); it is holomorphic on $\re s>0$ and bounded on $\frac12\le\re s\le2$.
\lean{New.thetaTailIntegral, New.mollifier, New.mollifier_differentiableOn_and_bounded}

\begin{lemma}\label{lem:B-mollifier}
Let $\chi\ne1$ be primitive of conductor $q\le T^2$ with $\chi(-1)=(-1)^j$, and write
$\Lambda(s)=\Gamma_j(s)L(s,\chi)$. Then $\abs{\Lambda(z)\mathcal M(z)-\Gamma_j(z)^2}\le9/T$ on
$\re z=2$, and $\abs{\Lambda(z)}\le2J(\chi,T)$, $\abs{\mathcal M(z)}\le J(\chi,T)$ on $\re z=1/2$.
\end{lemma}
\lean{New.norm_cpow_smul_thetaSeries_le, New.norm_mul_mollifier_sub_le, New.norm_integral_cpow_smul_thetaSeries_le, New.norm_mollifier_le, New.norm_gaussianMellin_mul_LFunction_le}

\begin{proof}
On $\re z=2$, \cref{lem:B-theta}(a) gives $\abs{u^{z-3/2}\theta_{c}(u)}\le3e^{-u}$ for every $c$, so
$\abs\Lambda\le3$ and $\abs{\Gamma_j/L-\mathcal M}\le\int_0^{1/T}3\dd u=3/T$ by \cref{lem:B-theta}(b);
and $\Lambda\mathcal M-\Gamma_j^2=\Lambda(\mathcal M-\Gamma_j/L)$. On $\re z=1/2$ the factor $u^{z-1/2}$
has absolute value $1$; by \cref{lem:B-theta}(c), (d) and $q^{-1/2}\ge1/T$,
$\abs{\Lambda(z)}\le2\int_{1/T}^\infty\abs{\theta_\chi}\dd u/u$.
\end{proof}

\begin{proposition}\label{prop:B-three-lines}
Let $\delta>0$ and $H\ge0$. For all large $T$ the following holds. If $\chi\ne1$ is primitive of
conductor $q\le T^2$ with $\chi(-1)=(-1)^j$, and $L(s,\chi)=0$ for some $s$ with
$\re s\ge\frac12+9\delta$ and $\abs{\im s}\le H$, then $J(\chi,T)>T^{2\delta}$.
\end{proposition}
\lean{New.three_lines_bound_of_LFunction_eq_zero, New.eventually_rpow_lt_thetaTailIntegral, New.exists_pos_le_norm_gaussianMellin}

\begin{proof}
Let $G$ bound $\abs{\Gamma_j}$ on the strip $\frac12\le\re z\le2$ and put $C=9+G^2$. Suppose
$J(\chi,T)\le T^{2\delta}$. The function $\Psi=\Lambda\mathcal M-\Gamma_j^2$ is holomorphic and bounded
on the strip; by \cref{lem:B-mollifier} it is at most $CT^{4\delta}$ on the left line and at most
$CT^{-1}$ on the right line. Since $L(\,\cdot\,,\chi)$ has no zeros on $\re s\ge1$, $\re s\le1$, and $s$
has weight $\lambda=(\re s-\frac12)/\frac32\ge6\delta$ towards the right line. The three-lines theorem
gives
\[
  \abs{\Gamma_j(s)}^2=\abs{\Psi(s)}\le C\,T^{4\delta(1-\lambda)-\lambda}\le C\,T^{-2\delta}.
\]
But $\abs{\Gamma_j}$ is bounded below by a positive constant on the compact rectangle
$\frac12\le\re z\le1$, $\abs{\im z}\le H$, where it has no zeros. This is impossible for large $T$.
\end{proof}

For an integer $n\ge1$ let $n^\circ$ be its odd part, and let $(\,\cdot\,/m)$ be the Jacobi symbol.

\begin{lemma}\label{lem:B-jacobi}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $d\equiv7\pmod8$ is prime and $n\ge1$, then $(n/d)=(-d/n^\circ)$.
\item If $m$ is odd and not a square, then $v\mapsto(-v/m)$ is $\pm$ a non-principal character, and
$\bigl\lvert\sum_{v\le X}(-v/m)\bigr\rvert\le2\sqrt m(1+\log m)$. Consequently, for $\delta>0$ and $n^\circ$
not a square, $\bigl\lvert\sum_{v\le X}(-v/n^\circ)\bigr\rvert\le2(1+2/\delta)\,n^{1/2+\delta/2}$.
\item If $\psi$ is primitive modulo $M$ and $d\nmid M$ is an odd prime, then $\psi\chi_d$ is primitive
modulo $Md$.
\end{enumerate}
\end{lemma}
\lean{New.legendreSym_eq_jacobiSym_ordCompl, New.dirichletCharacter_jacobiSym_ne_one, New.norm_sum_jacobiSym_le, New.norm_sum_jacobiSym_ordCompl_le, New.isPrimitive_quadTwist}

\begin{proof}
(a) $(2/d)=1$, and quadratic reciprocity for the odd part, with $d\equiv3\pmod4$. (b) Write $m=c^2a$ with
$a>1$ squarefree; a prime $p\mid a$ makes the character non-principal. Apply \cref{lem:B-pv}, and
$1+\log n\le(1+2/\delta)n^{\delta/2}$. (c) The conductor of $\psi\chi_d$ is divisible by $M$ and by $d$.
\end{proof}

\begin{theorem}[Mean value]\label{thm:B-mean-value}
Let $\delta>0$. There is $C$ such that for $T>0$, $u\ge1/T$ and every sequence $\alpha$ with
$\abs{\alpha_n}\le1$, the theta series $\theta_v=\theta_{c_v}$ with $c_v(n)=\alpha_n(-v/n^\circ)$ satisfy
\[
  \sum_{1\le v\le T^2}\abs{\theta_v(u)}^2\le C\,T^2u^{-2\delta}.
\]
\end{theorem}
\lean{New.exists_abs_gaussianMonomial_le_rpow, New.exists_mul_abs_gaussianMonomial_mul_le, New.exists_summable_ge_of_isSquare, New.exists_summable_ge_of_isSquare_ordCompl, New.exists_summable_mul_norm_sum_jacobiSym_le, New.sum_sq_thetaSeries_jacobiSym_le}

\begin{proof}
Expanding the square,
\[
  \sum_v\abs{\theta_v(u)}^2=\sum_{n,m\ge1}\alpha_n\bar\alpha_m\,u\,w(nu)w(mu)\sum_{v\le T^2}
  \Bigl(\frac{-v}{(nm)^\circ}\Bigr).
\]
For every $A>0$, $u\abs{w(nu)w(mu)}\ll_Au^{1-2A}(nm)^{-A}$. If $(nm)^\circ$ is a square, bound the inner
sum by $T^2$ and take $A=\frac12+\delta$; the pairs with $nm$ or $2nm$ a square contribute a convergent
series $\sum(nm)^{-1/2-\delta}$. Otherwise bound the inner sum by \cref{lem:B-jacobi}(b) and take
$A=\frac32+\delta$; the term is $\ll u^{-2-2\delta}(nm)^{-1-\delta/2}$, and $u^{-2}\le T^2$.
\end{proof}

\begin{corollary}\label{cor:B-sum-J}
Let $\delta>0$. There is $C$ such that for $T>0$ and $\abs{\alpha_n}\le1$,
$\sum_{1\le v\le T^2}J(c_v,T)\le C\,T^{2+\delta}$.
\end{corollary}
\lean{New.sum_integral_norm_thetaSeries_div_le, New.sum_thetaTailIntegral_le}

\begin{proof}
By Cauchy--Schwarz and \cref{thm:B-mean-value}, $\sum_v\abs{\theta_v(u)}\le C'T^2u^{-\delta}$ for
$u\ge1/T$; integrate against $\dd u/u$ over $(1/T,\infty)$. The same holds for the coefficients
$\alpha_n\mu(n)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:choice-of-d}]
We may assume $\beta<1$ and write $\beta=\frac12+9\delta$. Call a prime $d\equiv a\pmod N$ \emph{bad} if
some $L(s,\xi\chi_d)$, $\xi$ modulo $N$, vanishes in the box. Each $\xi$ is induced by a primitive
$\psi$ modulo some $M\mid N$, and $L(s,\xi\chi_d)$ differs from $L(s,\psi\chi_d)$ by Euler factors that
do not vanish for $\re s\ne0$ (\cref{lem:B-euler-factors}). By \cref{lem:B-jacobi}, $\psi\chi_d$ is
primitive of conductor $Md$, its parity $j$ is opposite to that of $\psi$ (as $\chi_d(-1)=-1$), and its
coefficients are $\psi(n)(-d/n^\circ)=c_d(n)$ with $\alpha=\psi$. Take $T^2=NX$. By
\cref{prop:B-three-lines}, each bad $d\le X$ has $J(c_d,T)>T^{2\delta}$ for one of the finitely many
$\psi$; by \cref{cor:B-sum-J} there are $O(T^{2-\delta})=O(X^{1-\delta/2})$ of them. If all primes of
the class were bad, the Dirichlet series $\sum_{p\equiv a}p^{-s}$ would converge absolutely at
$s=1-\delta/4$, and so $\sum_{p\equiv a}\log p/p$ would converge, against Dirichlet's theorem on primes
in arithmetic progressions.
\end{proof}
\lean{New.exists_card_zero_quadTwist_le, New.zero_density_quadTwist, New.exists_entireL_quadTwist_ne_zero}

\subsection{Symmetry of the zeros}\label{ss:B-zero-symmetry}

\begin{lemma}\label{lem:B-euler-factors}
Let $\chi$ be a Dirichlet character, $M\ge1$ and $\re s\neq0$. Then
$\prod_{p\mid M}(1-\chi(p)p^{-s})\neq0$. Every character modulo $N$ is induced by a primitive character
modulo a divisor of $N$, of the same parity.
\end{lemma}
\lean{New.prod_euler_factor_ne_zero, New.exists_isPrimitive_changeLevel_eq, New.gammaFactor_changeLevel}

\begin{proof}
A vanishing factor means $\chi(p)=p^s$; then $\abs{\chi(p)}=1$ and $p^{\re s}=1$.
\end{proof}

\begin{proposition}\label{prop:B-zero-symmetry}
Let $\chi$ be a Dirichlet character, and let $L(s,\chi)=0$ with $\re s\ne0$ and $s\ne1$. Then $s$ is a
pole of the gamma factor $\Gamma_\R(s+a_\chi)$ of $\chi$, or $L(1-s,\bar\chi)=0$.
\end{proposition}
\lean{New.gammaFactor_eq_zero_or_LFunction_one_sub_eq_zero}

\begin{proof}
Let $\psi$ be the primitive character inducing $\chi$. By \cref{lem:B-euler-factors}, $L(s,\psi)=0$. If
$s$ is not a pole of the gamma factor, the completed $L$-function of $\psi$ vanishes at $s$, hence that
of $\bar\psi$ at $1-s$ by the functional equation, and so $L(1-s,\bar\psi)=0$; since $\re(1-s)\neq0$,
also $L(1-s,\bar\chi)=0$.
\end{proof}

\subsection{Hecke characters of CM fields}\label{ss:B-hecke}
Let $E$ be a CM field with a CM type $(\Phi_v)_{v}$, one embedding for each infinite place. A
\emph{splitting character} is a unitary Hecke character $\upsilon$ of $E$ with
$\upsilon(\bar x)=\upsilon(x)^{-1}$ that equals $\prod_v\Phi_v(x)/\abs{\Phi_v(x)}$ on the ideles whose
finite part is a unit. Its restriction to the ideles of the maximal real subfield $E^+$ is the
quadratic character of $E/E^+$.

\begin{theorem}\label{thm:B-splitting-character}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $E$ contains a primitive root of unity of order $5040$ and every root of unity of $E$ is
$\delta/\bar\delta$ for a unit $\delta$ of $\OO_E$ with $\prod_v\Phi_v(\delta)=1$, a splitting character
exists.
\item For a splitting character $\upsilon$, the character $\chi_{\mathrm f}=\upsilon\abs\cdot^{-1/2}$ of the
finite ideles is an algebraic Hecke character: on $E^\times$ it is $x\mapsto\prod_v\Phi_v(\bar x)^{-1}$ up
to the archimedean normalisation, and a positive power of each of its values lies in the reflex
field.
\item For a $p$-adic place $\iota\colon\C\to\Cp$ and a finite idele $x$,
$\abs{\iota(\chi_{\mathrm f}(x))}=\prod_v\abs{\varphi_v(x)}$, where $\varphi_v$ is the extension to the finite
adeles of the embedding $y\mapsto\iota(\Phi_v(\bar y))$ of $E$ into $\Cp$.
\end{enumerate}
\end{theorem}
\lean{New.nonempty_splittingChar, New.SplittingChar, New.chiFin, New.WeilData.chiFinAlgebraic, New.WeilData.norm_map_chiFin}

\begin{proof}[Sources and proof]
These are characters of type $A_0$ in the sense of Weil \cite{Weil1956}. For (a), $\upsilon$ is
prescribed as $1$ on $E^\times$, as $\prod_v x_v/\abs{x_v}$ on the ideles with unit finite part, and
compatibly with $\upsilon(\bar x)=\upsilon(x)^{-1}$ on the norms $b\bar b$. The prescriptions are consistent:
if $x=y\,b\bar b$ with $y\in E^\times$ has unit finite part, then $\bar y/y$ is a root of unity,
hence $\delta/\bar\delta$ with $\prod_v\Phi_v(\delta)=1$; the element $a=y\delta$ is real, the finite part of
$ab\bar b$ is a real unit and hence locally a norm $t\bar t$, so $a$ is a norm of an idele, hence a
global norm from $E$ (Hasse's norm theorem for $E/E^+$) and totally positive; and then
$\prod_vx_v/\abs{x_v}=\prod_v\Phi_v(a)/\abs{\prod_v\Phi_v(a)}=1$. The extension from the subgroup so
generated to all ideles is the cohomological part of Weil's construction; in the Lean development it
uses the primitive root of unity of order $5040$ in $E$. (b) and (c) are the description of the
values of algebraic Hecke characters by their infinity type \cite{Weil1956}; (c) follows from (b) by
writing a power of $x$ as an element of $E^\times$ times a unit idele.
\end{proof}

Let $\U(1)(\Ad)$ be the norm-one ideles. Characters of $\U(1)(\Ad)$ with a weight and a tame part are
defined in \cref{ss:chosen}.

\begin{theorem}\label{thm:B-characters-of-weight}
Let $e\colon\Phi\to\Z$ and let $\psi=(\psi_w)$ be characters of the residue fields, trivial outside a
finite set $S$. If $\prod_v\Phi_v(u)^{e(v)}\prod_{w\in S}\psi_w(u\bmod w)=1$ for every
$u\in\U(1)(E)$ that is integral, there is a continuous character $\mu$ of $\U(1)(\Ad)$, trivial on
$\U(1)(E)$, of weight $e$ and tame part $\psi$. For given $e$ and $\psi$ there are finitely many such
characters.
\end{theorem}
\lean{New.AutChar, New.AutChar.HasWeight, New.AutChar.exists_hasWeight_of_prod_eq_one, New.AutChar.finite_setOf_hasWeight}

\begin{proof}
The formula defines a continuous character of the open subgroup $U_0$ of points with integral finite
part; by hypothesis it is trivial on $\U(1)(E)\cap U_0$, so it extends to $\U(1)(E)U_0$, an open subgroup
of finite index, and then to $\U(1)(\Ad)$, since characters of an open subgroup of a locally compact
abelian group extend. Two characters with the same weight and tame part differ by a character of the
compact group $\U(1)(E)\backslash\U(1)(\Ad)$ trivial on the image of the open subgroup of $u$ with
$u_v=1$ and $u_w\equiv1\pmod w$, which has finite index; there are finitely many such characters.
\end{proof}

\subsection{Elliptic curves with complex multiplication by \texorpdfstring{$\OO_K$}{OK}}\label{ss:B-cm}
We recall the facts of \cref{thm:cm-background} and their sources, together with three further
inputs. Throughout $d\equiv7\pmod8$ is prime and $K=\Q(\sqrt{-d})$; then $2$ splits in $K$, the class
number of $K$ is odd, and $\zeta_K(s)=\zeta(s)L(s,\chiK)$.

\emph{Sigma, theta and the cubic.} The sigma function of a lattice $\Lambda$ is constructed as an odd
theta function for the form $H(l,z)=\pi\bar lz/A$ and the multiplier $\chi_\sigma$; it differs from
Weierstrass's sigma function by a factor $\exp(cz^2)$. Its addition formula
$\sigma(u+v)\sigma(u-v)=(\wp(v)-\wp(u))\sigma(u)^2\sigma(v)^2$ and the duplication formula give the classical
facts on $\wp$ \cite[VI]{Silverman2009}, \cite[I]{Silverman1994}. Translating the origin to the point $t$
of order two and normalising by $\wp''(t)=2$ gives the cubic $y^2+a_1xy=x^3+x$ with origin $(0,0)$ and
parameter $y$, and the identities of \cref{thm:cm-background}\ref{it:cm-weierstrass}; in particular
$\theta^2=(\wp-\wp(t))\sigma^2$ off $\Lambda$ and $g''=g''(0)+x$ for $g=-\log\theta$, by differentiating the
addition formula twice. The monomials $\theta^r\sigma^{2t'}G^u$ with $u\le1$ span the sections of each
degree, by the description of the theta functions for $2H$ through $\wp$ and of the elliptic functions
with poles at one point; and sections pull back along isogenies $z\mapsto az$.
\lean{PeriodPair.σ, New.CMLattice.theta_add_mul_theta_sub, New.CMLattice.theta_sq, New.CMLattice.translatedYThetaCube, New.CMLattice.monomialSection, New.CMLattice.monomialDeg, New.QuadField.classGroup_sq_bijective, New.QuadField.eulerProd_one_eq_zeta_mul}

\emph{Integral group law and isogenies.} The formal group law of the cubic, in the parameter $y$, has
coefficients in $\Z[a_1]$ \cite[IV.1--IV.2]{Silverman2009}; here it is obtained from Euler's addition
formula for $y(z_0+z_1)$, a polynomial in $a_1$, $x(z_i)$, $y(z_i)$ and the inverse of the unit
$1-x(z_0)x(z_1)$. The number $a_1$ is integral at every $p$ because $a_1^4-64$, the discriminant of the
lattice up to a unit, is a unit: these are Weber's class invariants of discriminant $-d$, integral for
$d\equiv7\pmod8$. An isogeny of degree $N$ pulls $\theta$ back to $\theta^N$ times an integral series in $y$,
and $y$ to an integral series in $y$ \cite[VII]{Silverman2009}; passing to limits gives
\cref{thm:cm-background}\ref{it:cm-isogeny}.
\lean{New.eulerAddition, New.derivation_eulerAddition, New.CMLattice.translatedY_add_mem_multiSeriesRing, New.CMLattice.norm_a₁_le_one, New.CMLattice.exists_rescale_theta_eq_theta_pow_mul, New.CMLattice.rescale_translatedY_mem_integralSeriesRing, New.CMLattice.mem_integralSeriesRing_of_mem_normPairClosure}

\begin{theorem}[Torsion values]\label{thm:B-torsion-values}
Let $C$ be a CM lattice for $d$ and $p$ a prime. For a section $h$ of degree $m$ and a torsion point
$u$, the \emph{torsion value} $h[u]=(T^m_uh)(0)$. The monomial sections have integral torsion values
at every $p$-adic place, and $\max(\abs{\sigma[u]},\abs{\theta[u]})=1$ at torsion points. A section with
integral torsion values is an integral combination of monomial sections, and its Taylor series lies
in $\theta^m\OO[[y]]$. The values $(T^1_u\theta)(0)$ are bounded in absolute value uniformly in the CM
lattice and in $u$, and only finitely many lattices underlie CM lattices for $d$.
\end{theorem}
\lean{New.CMLattice.torsionValue, New.CMLattice.HasIntegralValues, New.CMLattice.max_norm_torsionValue, New.CMLattice.hasIntegralValues_monomialSection, New.CMLattice.mem_span_monomialSection, New.CMLattice.exists_taylorVia_eq_theta_pow_mul, New.CMLattice.exists_norm_twistedTranslate_theta_le, New.CMLattice.finite_range_latticeModule, New.CMLattice.theta_eq_of_latticeModule_eq}

\begin{proof}[Sources and proof]
The integrality of Siegel functions at torsion points is due to Ramachandra and Robert
\cite{KubertLang1981}; only the points $t/2^i$ are needed, and for them it follows from the duplication
formulas for $\theta$ and $\sigma$, which raise the maximum norm of the pair $(\theta^2,\sigma^2)$ to the fourth
power because $a_1$ is integral and $a_1^4-64$ a unit. The integrality principle (a section with
integral torsion values has integral expansion) is proved by writing the section as
$\theta^m(P_0(x)+yP_1(x))$ and interpolating at the nodes $x(t/2^i)$, whose differences are units; this is
the method of Norman and Mazur--Tate as used by Bannai and Kobayashi \cite{BannaiKobayashi2010}, here for
all $p$ thanks to the special shape of $d$. The finiteness of the lattices is the correspondence
between CM lattices up to homothety and ideal classes \cite[II]{Silverman1994}; the scaling
$\wp''(t)=2$ fixes the homothety up to a fourth root of unity, and the bound for torsion values follows
by compactness of the fundamental domain.
\end{proof}

\emph{The formal parameter.} At a prime $p$, let $T$ be the part of $y$ in the degrees $\equiv1$ modulo
$q_p-1$. Since the roots of unity of order $q_p-1$ act on the formal group through $\OO_K$, the ring
$\OO[[y]]$ is invariant under $z\mapsto\zeta z$ for them, and $T$ is again a parameter. Multiplication by
$\pi_p$ is $T(\pi_pz)=g(T)$ with $g=\pi_pz+b_1z^{q_p}+\cdots$ supported in the degrees $1+i(q_p-1)$, and
$b_1$ is a unit: this is the statement that the formal group has height $2$ at inert $p$ and that
$\pi_p$ acts as a Lubin--Tate endomorphism \cite{LubinTate1965}; the height bound is proved from the
inseparable degree of the reduction of multiplication by $\pi_p$. Taking $\varpi^{q_p-1}=-\pi_p/b_1$
gives $Y=T(\varpi z)/\varpi$ integral with $Y-Y^{q_p}\equiv z$ and $Y\equiv\sum_jz^{q_p^j}$ modulo $\pi_p$,
which is \cref{thm:cm-background}\ref{it:cm-formal}.
\lean{New.CMLattice.insepDegree_piPrime_le, New.CMLattice.exists_rescale_piPrime_formalParam_eq, New.CMLattice.isUnit_coeff_primeNorm_of_rescale_formalParam_eq, New.CMLattice.exists_scaled_formalParam}

\begin{theorem}[Chowla--Selberg]\label{thm:B-chowla-selberg}
Let $\mathcal E_0$ be a CM lattice with lattice $\Omega_0\OO_K$. There is $u\in\C^\times$, a unit at every
$p$-adic place of $\C$, such that for every automorphism $\sigma$ of $\C$ over $K$
\[
  \mathrm{area}(\mathcal E_0^\sigma)\,\abs{\sigma(u)}^2=\pi\,e^{c_K}\frac{2\pi}{\sqrt d},\qquad
  c_K=\gamma-\re\frac{L'}L(1,\chiK).
\]
\end{theorem}
\lean{New.CMLattice.chowla_selberg, New.CMLattice.sum_kronecker_terms, New.chowlaSelbergConst, New.CMLattice.galConjugate}

\begin{proof}[Sources and proof]
Kronecker's limit formula, summed over the ideal classes of $K$, computes the geometric mean of
$\mathrm{area}\cdot\abs{\disc}^{1/6}$ over the classes in terms of $L'(1,\chiK)/L(1,\chiK)$ and
$\gamma$ \cite{ChowlaSelberg1967}; we leave it in this form, without Gamma values. The conjugate lattices
$\mathcal E_0^\sigma$ run through the classes (each class once up to the finite ambiguity of the
normalisation), and the integrality of isogenies between them gives one number $u$, a unit at every
$p$, whose conjugates scale all conjugate lattices to the mean.
\end{proof}

\begin{theorem}[Complex multiplication for translates of $\theta$]\label{thm:B-cm-reciprocity}
Let $\mathcal E_0$ have lattice $\Omega_0\OO_K$ and let $\sigma$ be an automorphism of $\C$ over $K$.
There are a CM lattice $\mathcal E_0^\sigma$ with $a_1(\mathcal E_0^\sigma)=\sigma(a_1)$, a period $\Omega_\sigma$
with a multiple in its lattice and area $\abs{\Omega_\sigma}^2\sqrt d/2$, and a finite idele $\beta_\sigma$ of
$K$ such that for every $x\in K$ and every $x'$ in a neighbourhood of $\beta_\sigma x$, $\sigma$ maps the
Taylor series of $T^1_{x\Omega_0}\theta_{\mathcal E_0}$ at $0$ to that of $T^1_{x'\Omega_\sigma}
\theta_{\mathcal E_0^\sigma}$.
\end{theorem}
\lean{New.CMLattice.IsComplexMultiplicationData, New.CMLattice.complex_multiplication_theta, New.CMLattice.exists_galConjugate_of_g₂_g₃, New.CMLattice.taylorAtZero_theta_eq_taylorVia, New.CMLattice.exists_taylorVia_twistedTranslate_theta}

\begin{proof}[Sources and proof]
This is the main theorem of complex multiplication for elliptic curves in a soft form
\cite[Thm.~5.4]{Shimura1971}: the conjugate lattice is $\Omega\mathfrak c^2/\Nm(\mathfrak c)$ for an ideal
$\mathfrak c$, and one finite adele describes the Galois action on torsion points. Here no reciprocity law
is used: the conjugate lattice comes from uniformisation by $(\sigma g_2,\sigma g_3)$, the Taylor series of
the theta function of a CM datum with invariant $\sigma(a_1)$ is the conjugate of that of $\theta$, and points
are matched by transporting sections of each degree.
\end{proof}

\subsection{The adelic Weil representation}\label{ss:B-weil}
The construction follows Weil \cite{Weil1964}. A Heisenberg cocycle on a locally compact abelian group
$W$ is a continuous alternating bicharacter $\beta$; a vacuum is a function $e$ on $W$ playing the part of a
matrix coefficient of a vacuum vector (a Gaussian at the real places, the indicator of a self-dual
lattice times a semicharacter at the finite places). The integrable functions $v$ with
$v(x)=\int v(y)\beta(y,x)e(x-y)\,dy$ form a Banach space with an irreducible Heisenberg representation, and
Schur's lemma holds: an invariant form is a multiple of the inner product and a bounded operator commuting
with the representation is a scalar. For a hermitian space with a point $V$, the adelic Heisenberg
datum on $\Ad^n$ is the product of the real (Fock) and the finite data, and the adelic unitary group
acts by symmetries with a multiplier, which gives the Weil representation $\omega$ with
$\omega(g)\varrho(x)\omega(g)^{-1}=\varrho(gx)$. A theta functional exists by the theta series of the vacuum and
is unique up to a scalar by Schur's lemma; it does not depend on the group element used to transport it
from the standard space, because two choices differ by a rational point (Landherr's theorem gives a
point matching the rational vectors). The finite part of the space for a standard $V$ consists of the
vectors whose theta functions are entire, and translation by the finite image of a rational vector acts
on $\vartheta_f$ as the twisted translation by minus its real image.

Fourier inversion (W6): if $\vartheta_\varphi$ is a theta function for $\bar\delta\mathfrak a_0^n$, the signed sums
of translates of $\varrho(-y)\varphi$ over $\mathfrak a_0^n/\bar\delta\mathfrak a_0^n$, for $y\in\delta^{-1}\mathfrak
a_0^n/\mathfrak a_0^n$, are multiples $c_y\mathrm{vac}$ of the vacuum, and $\sum_yc_y\varrho(y)\mathrm{vac}=
(\delta\bar\delta)^{fn}\varphi$, by the orthogonality of the characters of the finite group
$\delta^{-1}\mathfrak a_0^n/\mathfrak a_0^n$; this is the classical fact that theta functions for a sublattice
are spanned by the translates of the theta function of a principal polarisation
\cite[II]{Mumford1983}.
\lean{New.Heisenberg, New.Heisenberg.IsVacuum, New.Heisenberg.IsVacuum.Model, New.Heisenberg.IsVacuum.eq_smul_one_of_commute, New.Space.exists_isThetaFunctional, New.Space.IsThetaFunctional.eq_smul, New.Space.theta_omega_eq_of_mapsTo_ratVectors, New.Space.exists_mapsTo_ratVectors, New.Space.fourier_inversion, New.Space.exists_entireTheta_eq_of_isThetaFunction}

\subsection{Schur modules}\label{ss:B-schur}
Let $n$ be a finite set and consider polynomials in an $n\times\N$ array of variables. For a diagram
with $\kappa(h)$ columns of height $h<\#n$, the polynomials $f$ with $f(yb)=\prod_hb_{hh}^{\,l_h}f(y)$ for
upper triangular $b$ (with the weight $l$ determined by $\kappa$) form a module $\nabla_\kappa$ spanned by the
products of minors along fillings of the diagram; the products of minors of the standard fillings form
a basis over every commutative ring \cite[\S8]{Fulton1997}. The dual module is the Weyl module. Left
substitution $f\mapsto f(zy)$ by an $n'\times n$ matrix maps $\nabla_\kappa(n)$ to $\nabla_\kappa(n')$
(after the appropriate power of the determinant if $\#n<\#n'$); its matrix in the chosen bases is the
Schur matrix $\mathrm{Sch}_\kappa(z)$. The Fock pairing $\langle P,Q\rangle=P(\partial)Q(0)$ is symmetric, the
adjoint of $f\mapsto f(zy)$ is substitution by the transpose, and $\langle\bar P,P\rangle>0$ for $P\ne0$.
\lean{New.jet, New.fockPairing, New.nabla, New.tableauPoly, New.IsTableauBasis, New.nablaBasis, New.schur, New.fockPairing_comm, New.fockPairing_rowSubst, New.fockPairing_star_self_pos}

\begin{theorem}[Integral branching]\label{thm:B-branching}
Let a weight of $\GL_{n+1}$ at each infinite place have $\kappa(h)=\gamma(h)+\kappa'(h)$ columns of height $h$, of which $\gamma(h)$ lose a box and $\kappa'(h)$ keep it, and let $\kappa_0(h)=\kappa'(h)+\gamma(h+1)$ for $0<h<n$ be the interlacing weight of $\GL_n$, with determinant exponents $e$ and $e_0=e+\kappa'(n)$; let all
columns of height below $q$ lose a box. There is an integral matrix $\mathrm{br}$ from the Weyl module of $(\kappa,e)$ to that of $(\kappa_0,e_0)$, in the bases of standard fillings, such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item over every field of characteristic zero, $\mathrm{br}\,\rho(\mathrm{diag}(g,s))=\prod_\tau s_\tau^{\abs{\gamma}_\tau+e_\tau}\rho_0(g)\,\mathrm{br}$, $\abs\gamma_\tau$ the number of columns of $\gamma$ at $\tau$;
\item its squared operator norm for the Gram norms is at most $((L^L)^3)^2$ if $L$ bounds the number of boxes of $\kappa_0$ in the columns of heights $q\le h<n$;
\item every complex matrix equivariant for the unitary block group $\mathrm{diag}(g,1)$ is a multiple of $\mathrm{br}$.
\end{enumerate}
\end{theorem}
\lean{New.GL.blockScalar.eq_unfold, New.GL.exists_cyclic_lower_triangular, New.GL.exists_int_branching_of_weylKernel, New.GL.spansBranchingMaps_of_equivariant, New.SpansBranchingMaps}
\lean{New.GL.branchRows, New.GL.branchVector, New.GL.branchVector_eq_prod_tableauPoly, New.GL.det_mul_dotProduct_mulVec_eq_extendedTensor, New.GL.exists_minor_extremalRows_eq_smul, New.GL.exists_smul_rowSubst_extremalFilling, New.GL.exists_smul_weylKernel_mul_eq_toPoly, New.GL.extendedTensor, New.GL.extendedTensor_dotProduct, New.GL.extremalFilling, New.GL.extremalRows, New.GL.finRotate_val, New.GL.frontPermutation, New.GL.frontPermutation_val, New.GL.frontRenaming, New.GL.leadingMinorAlong, New.GL.leadingMinorAlong_newRowOrder_top, New.GL.leadingMinorAlong_newRowOrder_zero, New.GL.leadingWedge_extremalFilling, New.GL.newRowOrder, New.GL.newRowOrder_symm_of_val_eq_succAbove, New.GL.prod_det_blockScalar_branchRows, New.GL.re_dotProduct_mulVec_le_of_forall_dotProduct_eq, New.GL.rowSubst_branchVector, New.GL.rowSubst_permMatrix_minor, New.GL.span_weylEval_eq_top, New.GL.star_extendedTensor, New.GL.weylEval_dotProduct_weylGram_mulVec_weylEval, New.GL.weylKernel_mul_weylKernel_eq_prod_minor, New.GL.weylKernel_permArray_eq_prod_minor, New.GL.weylNormSq_mulVec_le_of_equivariant}

\begin{proof}[Sources]
This is the multiplicity-one branching rule from $\GL_{n+1}$ to $\GL_n$ for interlacing weights \cite[Thm.~8.1.1]{GoodmanWallach2009}, in an integral form with a norm bound; that $\mathrm{br}\ne0$ is not part of the statement. The Lean development builds $\mathrm{br}$ from its value at one point: the \emph{branching vector}, the product of the leading minors to the
powers $\gamma$ with the new row first (so that it lies in every column of positive height) and to the powers $\kappa'$ with the new row last, transforms under $\mathrm{diag}(1,s)$ by $s^{\abs\gamma}$; an integral equivariant matrix is determined by the image of an evaluation vector at a permutation array, which is a combination of products of
minors along one filling, and equivariance over every field follows from the Zariski density of the unitary group. The norm bound is proved through the transposed contraction with the extremal filling, whose leading minors are integral; and (c) holds because an equivariant matrix vanishing at the extremal vector vanishes.
\end{proof}

\subsection{Discrete series and the local theta correspondence}\label{ss:B-discrete-series}
At an infinite place the unitary group of a hermitian space of signature $(p,q)$ is $\U(p,q)$. Its discrete series
are indexed by Harish-Chandra parameters $\lambda$, regular vectors in $\frac{n-1}2+\Z^n$ (here written doubled,
$l=2\lambda$, on the coordinates of a space with signs $s$), and the \emph{lowest $K$-type} of $\lambda$ has highest
weight $\Lambda=\lambda+\rho-2\rho_c$. The forms of \emph{type} $l$ are those on which the real group acts through
the minimal idempotent of the discrete series with parameter $l$ (the \emph{kernel}); a product of such kernels over
the infinite places is the \emph{type kernel}. If $l$ has gap $h$, the kernel is integrable with
matrix coefficients decaying like $\exp(-h\cdot\mathrm{dist})$, and integration against it kills bounded functions
invariant under the unipotent radical of a parabolic (Godement's argument \cite[Ch.~7]{Wallach1988}); this is the
statement that the type kernel is a \emph{cusp kernel} of order $h/2$.
\lean{New.HCParam.lowestKType, New.IsHCParam, New.hcParameter, New.highestVector, New.typeKernel, New.IsCuspKernel, New.DiscreteSeries.integral_idempotentKernel_mul_eq_zero, New.DiscreteSeries.exists_conj_mem_dilationGroup}

For a dual pair $(\U(W),\U(V))$ in the Fock model, a polynomial in the variables $\Hom(W,V)$ is a \emph{joint
harmonic} for parameters $(l,l')$ if it is nonzero, harmonic along rows and columns, and highest for both groups of
the weights of the two lowest $K$-types. A datum is an \emph{arrow} from type $l$ to type $l'$ if its lifts take forms of
type $l$ to forms of type $l'$, and an \emph{edge} if it is an arrow in both directions.

\begin{theorem}[Theta correspondence for discrete series]\label{thm:B-theta-ds}
If $l$ and $l'$ satisfy the block rule (\cref{ss:centres}), then they \emph{match}: every row and column is matched
with a sign condition or lies in the central range left by the difference of the ranks. For matching parameters a
joint harmonic exists, given as a product of minors along layers; its projection by the discrete series kernel
$e_\lambda$ has $\re\langle\Phi,\pi(e_\lambda)\Phi\rangle>0$, is fixed by every function reproducing $e_{\lambda'}$, and
generates all projected polynomial vectors under bump functions of the second group. Consequently the Fock vector of a
joint harmonic is an edge between the types $l$ and $l'$.
\end{theorem}
\lean{New.isBlockRule_iff_isMatch, New.IsMatch, New.IsMatch.exists_isJointHarmonic, New.IsJointHarmonic, New.IsJointHarmonic.howe_argument, New.OscillatorPair.re_inner_integratedRep_pos, New.OscillatorPair.integratedRep_integratedRep_eq_self, New.OscillatorPair.exists_bump_integratedRep_eq, New.IsEdge, New.IsArrow, New.FockDualPair.std, New.staircaseWeight}

\begin{proof}[Sources]
The shape of the correspondence of discrete series parameters is due to J.-S.~Li \cite{Li1990} and A.~Paul
\cite{Paul1999}; the joint harmonics are those of Kashiwara and Vergne \cite{KashiwaraVergne1978}, and the generation
statement is Howe's argument \cite{Howe1989}. The Lean development proves the statements used: matching from the block
rule as a statement about integer vectors; the existence of joint harmonics by layers of minors; positivity of the
projection by comparing the Casimir operators of the two groups on a joint harmonic; and Howe's argument in the Fock
model.
\end{proof}

\subsection{Characters of finite general linear groups}\label{ss:B-green}
Let $\mathbb k$ be a finite field and $T$ an injective character of $\bar{\mathbb k}^\times$. For a label $c$ of degree $r$ the
character $\Xi_c$ of $\GL_r(\mathbb k)$ is the parabolic induction product of Green's functions $\tau_P$ over the irreducible
factors $P$ of $c$ \cite{Green1955}.

\begin{theorem}\label{thm:B-green}
The $\Xi_c$, $c$ a label of degree $r$, are orthonormal irreducible characters of $\GL_r(\mathbb k)$; the elements $e_c$ formed
from them are orthogonal central idempotents, and their tensor products over finite families of fields are orthogonal central
idempotents. Multiplying $\Xi_c$ by $\chi\circ\det$ multiplies the roots of $c$ by the element $x_\chi\in\mathbb k^\times$ naming
$\chi$. If $l\ne0$ and $x_\chi$ is not a root of $c$, then $e_c$ kills $\sum\chi(\det h)^{-1}h$ over the invertible $h=1+ul^{\mathsf T}$.
\end{theorem}
\lean{New.greenTau, New.labelChar, New.labelIdem, New.IsLabel.isIrreducibleChar_labelChar, New.labelIdem_orthogonal, New.isCentralProj_tupleIdem, New.tupleIdem_orthogonal, New.evalGL_labelChar_mul_det, New.hyperplaneSum_mul_labelIdem}

\begin{proof}[Sources]
Green's theory of the characters of $\GL_r(\mathbb k)$ \cite{Green1955}: the $\Xi_c$ for squarefree $c$ are the characters
induced from the Coxeter tori of the factors; orthonormality is computed in Hall's algebra. The hyperplane sum spans
representations induced from the stabiliser of $\ker l$ with $\chi\circ\det$ on the line, whose labels have the root $x_\chi$.
\end{proof}

\subsection{Algebraic modular forms and Bessel periods}\label{ss:B-bessel}
For a definite hermitian space $V$ over the CM field $E$, automorphic forms on $\U(V)$ of a given weight and level are
\emph{algebraic modular forms} in the sense of Gross \cite{Gross1999}: functions on the finite set of double cosets
$\U(V)(E^+)\backslash\U(V)(\Ad_{\mathrm f})/K$ with values in the Weyl module of the weight, transforming by the stabilisers. The
Petersson product is the finite sum over the double cosets weighted by the inverse orders of the stabilisers; for free levels
(\cref{prop:free-levels}) all weights are $1$.
\lean{New.algFormRep, New.levelSpace}

For a hermitian space $V$ of rank $n$ with a point, the \emph{first minimum} $\lambda(g)$ at $g$ is the least length of a nonzero vector of the lattice of the moved space at $g$, cut off at $1$, and the
\emph{height} is $1/\lambda(g)$. A \emph{form of type $e$}, for a cusp kernel $e$ (a minimal idempotent for convolution on the real group that decays polynomially and is reproduced by a compactly supported
function), is a bounded automorphic function fixed by right convolution with $e$.

\begin{theorem}[Cusp estimate and rapid decay]\label{thm:B-cusp}
Let $N\ne0$ be a natural number in the different of $E$, $\kappa=\kappa(E,n,N)\ge1$ the cusp constant, $M\ne0$ and $0<\delta\le1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\lambda(g)<(\delta/(M\kappa^2))^n$, the short lattice vectors at $g$ span a rational isotropic subspace $A\ne0$, and the unipotent radical of its stabiliser is covered by its rational points times the real ball
of radius $\delta$ about $1$ times the principal level $M$.
\item Forms of type $e$ are cuspidal: their constant terms along the unipotent radicals of nonzero rational isotropic subspaces vanish.
\item Let $F$ be a form of type $e$ and principal level $M$. If $\lambda(g)<(\delta/(M\kappa^2))^n$ and $\norm{F(gx)-F(g)}\le C$ for every real $x$ within $\delta$ of $1$, then $\norm{F(g)}\le C$.
\item Forms of type $e$ decay faster than every power of the height, uniformly at a fixed level, and the forms of a fixed type and level span a space of finite dimension.
\end{enumerate}
\end{theorem}
\lean{New.Space.CuspFrame.length_mul_le, New.Space.adelicCoords, New.Space.mem_Gamma_of_adeleMatrix_eq_radicalElem, New.Space.CuspFrame.spans, New.Space.IsCuspidal, New.Space.adelicCoords_gram, New.cuspConst, New.Space.CuspFrame.ne_zero, New.Space.CuspFrame.perpCols, New.Space.CuspFrame.col_isotropicCols_mem, New.Space.IsCuspidal.norm_le_of_firstMinimum_lt, New.Space.exists_cuspFrame_of_height, New.Space.prod_opNorm_mul_le, New.Space.exists_norm_mul_height_pow_le, New.Space.ratEmbed_move, New.Space.exists_cuspFrame, New.exists_isIntBounded_sub_map, New.Space.CuspFrame.isotropic, New.Space.CuspFrame.lengthX_le, New.Space.adelicCoords_evalInf_ne_zero, New.one_le_cuspConst, New.Space.IsForm.mem_rapidFunctions, New.Space.exists_mem_Gamma_adeleMatrix_mul_eq_radicalElem, New.Space.CuspFrame.radicalCovered, New.Space.CuspFrame.orthogonal, New.Space.mem_dilationGroup_of_ratEmbed_mem_radical, New.Space.isCocompact_radical, New.Space.CuspFrame.lengthX, New.Space.exists_norm_sub_le_half, New.Space.CuspFrame.lengthY, New.Space.isIntBounded_adelicCoords, New.Space.norm_le_of_oscillation, New.rank_of_apply_min, New.dist_le_and_mem_principalLevel_of_adeleMatrix_eq, New.Space.finite_levelSpace, New.Space.adelicCoords_injective, New.Space.one_le_norm_mul_of_span_eq_top, New.Space.adelicCoords_gram_eq_zero, New.Space.map_radicalElem, New.exists_orthogonal_one_sub, New.Space.CuspFrame.isotropicCols, New.Reduction.IsIntBounded.mono, New.Space.dist_conj_one_le, New.Space.CuspFrame.col_perpCols_mem, New.IsCuspKernel.integral_mul_eq_zero, New.Space.integral_unipotentRadical_eq_zero, New.Space.IsForm.isCuspidal, New.Space.IsCuspidal.integral_eq_zero, New.Space.nonempty_cuspFrame, New.Space.isForm_realConv, New.Space.fixesLeft_move, New.Space.IsCuspidal.continuous, New.Space.IsForm.norm_le_of_firstMinimum_lt, New.exists_le_rev_and_mul_rev_lt, New.Space.CuspFrame, New.Space.RadicalCovered, New.Space.radical, New.Space.exists_norm_le_of_radicalCovered, New.Space.adelicCoords_mul_add_mul_eq_one, New.Space.exists_basis_prod_norm_le, New.Space.IsCuspidal.rat_mul}

\begin{proof}[Sources]
These are the classical results on cusp forms \cite[\S\S7--8]{Borel2007}, \cite{MillerSchmid2012}, in a form adapted to bounded functions reproduced by an integrable idempotent, with no differential equation and
with an explicit depth. (a) A Minkowski-reduced basis is sorted by length; if the first minimum is below the threshold, the shortest vectors are isotropic and span an isotropic subspace, and the rational points of the
radical are cocompact in it with an explicit fundamental set. (b) Let $F$ be bounded, continuous, fixed by right convolution with $e$ and invariant under the rational points of a unipotent radical $N$ of finite covolume, and let $\Psi(x)$ be the mean of $F(gvx)$
over $v$ in the quotient of $N$. Then $\Psi$ is fixed by convolution with $e$, since $F$ is (exchange the two integrals), and it is killed by that convolution, being left invariant under the real points of
the radical: a cusp kernel annihilates every bounded continuous function left invariant under the real points of the unipotent radical of an isotropic subspace, a case of Harish-Chandra's
theorem that the $K$-finite coefficients of a discrete series have vanishing constant terms. Hence the mean vanishes. (c) By (a), $g$ times the radical lies in rational points times $\delta$-small real points times the level, so all
values of $F$ on $gN$ lie within $C$ of $F(g)$, while their mean is $0$ by (b); hence $\norm{F(g)}\le C$. (d) High in the cusp, (c) with $\delta^n=\kappa/\mathrm{ht}(g)$ and the bounded
variation of a form under small real translations give the decay; elsewhere the height is at most $\kappa$. For the finite dimension, a form of level $K$ exceeds half its bound only at height at most a fixed
$2R$, so only inside $\Gamma C$ with $C$ compact (Mahler's criterion); cover $C$ by finitely many neighbourhoods of points $a^{-1}$ on which such a form stays within half its bound of its value at $a^{-1}$. A form
vanishing at all these points has every bound halved, hence is $0$, so evaluation at finitely many points is injective on the forms of level $K$.
\end{proof}

For $Y_0=\langle e_1,\dots,e_\varrho\rangle\oplus X_0\oplus\langle z\rangle\oplus\langle e^*_1,\dots,e^*_\varrho\rangle$, the \emph{Bessel
subgroup} $R_0=U\rtimes\U(X_0)$ is the stabiliser of the isotropic flag in the $e_a$ that fixes $z$ modulo the flag; its unipotent
radical $U$ carries the generic character $\psi_U(u)=\psi(\sum_a\langle ue_{a+1},e^*_a\rangle+\langle uz,e^*_\varrho\rangle)$. Every
element of the Bessel group is a product $uh$ with $u\in U$ and $h\in\U(X_0)$. These are the Bessel models of Gan, Gross and Prasad
\cite{GGP2012}; Bessel functions on the real group are the bounded functions transforming by $\psi_U$ on the left and by a
representation of $\U(X_0)$.
\lean{New.Grading, New.Shape.Form.besselS, New.Shape.Form.besselU, New.exists_besselU_mul_toBesselH, New.IsBesselFunction}

\subsection{Constant terms and the unfolding of Bessel periods}\label{ss:B-unfolding}
Let $V$, $V'$ be graded hermitian spaces with strings of lengths $s$ and $s-1$ (\cref{ss:graded}), $\Phi$ a datum on $\Hom(V,V')$ and
$\omega_\alpha$ the Weil representation of $\U(V)\times\U(V')$ twisted by characters $\alpha$ of $\U(1)(\Ad)$. The theta kernel
$\theta(\omega_\alpha(r,h)\Phi)$ is expanded along the rational maps $V\to V'$ modulo those of degree $\ge0$: each class contributes a
constant term, the mean of the theta function along the maps of positive degree, which is a theta value of a zero term in a
mixed model of the Weil representation \cite{Weil1964}. Over a set of classes stable under the rational points of the Bessel group
in which no chosen representative agrees with the shift on the entries of positive grade, the terms integrate to zero against a
$\psi_U$-equivariant function; the classes that survive are the translates of the shift by the rational points of $\U(V')$.

\begin{proposition}[One unfolding step]\label{prop:B-unfolding}
Let $W$ be a continuous $\psi_U$-equivariant function on the Bessel group $R_V$, left invariant under $R_V(E^+)$, and $y$ a rapidly
decreasing automorphic function on $\U(V')(\Ad)$. Put $\mathcal W'(h)=\int_{[R_V]}W(r)\,C_{\mathrm{sh}}(\Phi)(r,h)\,dr$. Then
$\int_{[R_V]}W(r)\,\theta(\omega_\alpha(r,h)\Phi)\,dr=\sum_\gamma\mathcal W'(\gamma h)$, the sum over $R_{V'}(E^+)\backslash\U(V')(E^+)$, and
\[
  \int_{[R_V]}W(r)\int_{[\U(V')]}\theta(\omega_\alpha(r,h)\Phi)\,y(h)\,dh\,dr=\int_{R_{V'}(E^+)\backslash\U(V')(\Ad)}\mathcal W'(h)\,y(h)\,dh,
\]
both sides converging absolutely. If the constants of the two gradings agree, $\gamma\mapsto\mathcal W'(\gamma h)$ is again
$\psi_U$-equivariant, and $\mathcal W'$ is continuous and left invariant under $R_{V'}(E^+)$.
\end{proposition}
\lean{New.Grading.hasSum_unfoldStep, New.Grading.integral_besselGroup_unfold, New.Grading.continuous_unfoldStep, New.Grading.unfoldStep_rat_mul, New.Grading.isEquivariant_unfoldStep, New.Grading.hasSum_constTerm, New.Grading.constTerm_mul, New.Grading.constTerm_eq_theta_zeroTerm}

\begin{proof}[Sources]
This is the transfer of Bessel and Fourier--Jacobi periods under one theta lift, in the unitary case with a definite complement;
see Gan and Ichino \cite{GanIchino2016} for the local theory and Kudla \cite{Kudla1984} for the seesaw principle.
\end{proof}

Two further facts on graded lattices are used. \emph{Iwasawa decomposition for the flag of the grades}: if $E$ contains a primitive root of unity
of order $5040$, every finite point $x$ has a unipotent $u$ such that the lattice of $ux$ is graded. \emph{Finiteness}: for an
invertible idele $\mathfrak q$ of valuation $1$ outside a finite set $Q$, the double cosets under the finite Bessel group and the
lattice stabiliser whose orbits contain a point with the lattice bounds have finitely many representatives, supported on
$Q\cup\bar Q$; this is the finiteness of the lattices between two given ones, a lattice being determined by its local components
\cite[\S81]{OMeara1973}.
\lean{New.Grading.exists_isGraded, New.Grading.exists_finite_representatives, New.Grading.finite_image_latticeMinus, New.Grading.HasLatticeBounds.latticeMinus_componentOn}

\subsection{Hecke operators at split places and the unramified correspondence}\label{ss:B-hecke-transfer}
Let $w$ be a split place of norm $q$, so that $\U(V)(E^+_w)\cong\GL_n(E_w)$. For $j\le n$, $T_{w,j}$ is the Hecke operator of the double coset of
$\mathrm{diag}(\varpi1_j,1_{n-j})$ under $\GL_n(\OO_w)$, acting on the vectors spherical at $w$, and the \emph{Hecke polynomial} is
$H_w(X)=\sum_{j\le n}(-X)^jq^{\binom j2}T_{w,j}$. On spherical vectors $T_{\bar w,j}$ is the operator of the inverse double coset, the operators at
different split places commute, and in a unitary representation a finite-dimensional stable space of spherical vectors is spanned by joint
eigenvectors.

Let $S$, $T$ be hermitian spaces of ranks $n$ and $n+k$ and let the characters of the Weil representation of $\U(S)\times\U(T)$ be unramified at
$w$. On the vacuum at $w$ the operators $T_{w,j}$ for $T$ and $T_{\bar w,j}$ for $S$ count the subspaces of the kernels of an integral matrix and of
its transpose modulo $w$, and the $q$-binomial theorem gives
\[
  H^{T}_w(X)\,\mathrm{vac}=\prod_{l<k}(1-q^lc\,X)\cdot H^{S}_{\bar w}(cX)\,\mathrm{vac},
\]
with $c=\chi(\varpi_w)q^{n/2}$ for the character $\chi$ of the pair. Through equivariant maps and through the theta pairing this identity passes to
theta lifts: the Hecke polynomial of the lift of a spherical form is that of the form, rescaled, times the $q$-Pochhammer symbol. This is the
unramified theta correspondence for $\GL_n$, stated for operators (Howe; Rallis \cite{Rallis1982}; Kudla \cite{Kudla1986}).
\lean{New.heckeSplit, New.heckeSplit_star, New.heckeSplit_dual, New.heckeSplit_adjoint, New.heckeSplit_comm, New.IsUnitary.le_span_joint_eigenvectors, New.heckePolyEval, New.heckePolyOp, New.HasHeckePolynomial, New.SiegelWeil.heckePolyOp_pairWeilTarget, New.SiegelWeil.hecke_transfer_of_equivariant, New.SiegelWeil.hecke_transfer_of_pairing, New.SiegelWeil.lift_swap_heckePolyOp, New.SiegelWeil.hasHeckePolynomial_formLift, New.SiegelWeil.hasHeckePolynomial_qPochhammer, New.SiegelWeil.qPochhammer}

\begin{theorem}[Chains of Satake roots]\label{thm:B-chains}
Let $\rho$ be a smooth representation of $\GL_N(E_w)$ with an invariant scalar product, $q$ the norm of $w$, and $x\ne0$ a vector fixed by $\GL_N(\OO_w)$ with Hecke polynomial $P=\sum_{j\le N}(-1)^jq^{\binom j2}t_jX^{N-j}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $P(c)=0$ and $\abs c^2q^k=q^N$, then $c,cq,\dots,cq^{k-1}$ are roots of $P$; if $P(c)=0$ and $P(qc)\ne0$, then $\abs c^2\ge q^{N-2}$.
\item Let $U$ be the Hecke operator of $\mathrm{diag}(\varpi,1,\dots,1)$ for the pro-$p$ Iwahori subgroup. If $d\ne0$ and $P(X/d)=\prod_{i\le k}(X-q^i)\cdot S$ with $S$ dividing $R$, then $x$ is orthogonal to
$\bigl((dX-q^k)R(dX)\bigr)(U)y$ for every $y$ fixed by the pro-$p$ Iwahori subgroup.
\end{enumerate}
\end{theorem}
\lean{New.Patching.HasRootChain, New.Patching.adjoint_aeval_map_starRingEnd, New.Patching.aeval_cofactor_eq_zero, New.Patching.aeval_conj_eq_zero, New.Patching.apply_inv_partialHecke_zero_top, New.Patching.chain_lemma, New.Patching.chain_lemma_of_adjoint, New.Patching.compactMean_apply_inv_partialHecke_one_succ, New.Patching.eq_zero_of_partialHecke_zero_top, New.Patching.isRoot_chain_of_norm, New.Patching.le_norm_sq_of_isRoot_of_not_isRoot_mul, New.Patching.pairing_aeval_heckeCoset_eq_zero, New.Patching.partialHecke_hyperplane_count_dual}

\begin{proof}[Sources]
The Satake parameters of unitary unramified representations of $\GL_N$ come in chains; both statements follow from Tadi\'c's classification of the unitary dual \cite{Tadic1986} and the geometric lemma of Bernstein and Zelevinsky. The Lean
development proves them directly, by two counts of hyperplanes: a root $c$ with $qc$ not a root has $\abs c^2\ge q^{N-2}$; with the symmetry $y\mapsto q^{N-1}/\bar y$ of the roots, forced by unitarity, this gives the chain; and the same counts let
the roots of a chain below the top one be cancelled one at a time against the partial Hecke sums of translates of $x$, which gives the orthogonality.
\end{proof}

\subsection{A comparison of simple trace formulas}\label{ss:B-trace-comparison}
Let $V$ be a hermitian space of rank $n$ over the CM field $E$. For a test function $e\otimes\phi$, with $e$ a cusp kernel on the real group (a minimal convolution
idempotent with polynomial decay) and $\phi$ locally constant of compact support on $G_{\rm f}$, the trace of its action on forms of type $e$ is the geometric side
$\sum_R$ over the characteristic polynomials $R$ of rational points of the orbital integrals. A polynomial $R$ that is irreducible with a root off the unit circle contributes
nothing (the Selberg principle for idempotents of the discrete series, after Harish-Chandra); for $R$ irreducible with all roots on the unit circle the orbital integral
splits into a product of characters of the compact unitary group and a factor that depends only on $R$ and $\phi$, which matches the classes of different signs.
\lean{New.Space.orbitalIntegral_eq_zero, New.Space.geometricSide_singleton_eq_zero_of_norm_ne_one, New.Space.orbitalIntegral_eq_prod_mul, New.trace_comparison}

\begin{theorem}[Comparison of traces]\label{thm:B-trace-comparison}
Let $E$ contain the $5040$th roots of unity and have an even number of infinite places, and let $V$, $V'$ be hermitian spaces of rank $n\ge2$ over $E$ with signs $s$, $s'$.
Let $l$ be a doubled Harish-Chandra parameter with gap at least $500n^3+10n^5$ at every infinite place for both signs, $K$ a level, and $a$ an element of the group algebra of
$G_{\rm f}$ preserving the $K$-fixed vectors in every representation, such that $a\star\mathbf 1_K$ is cuspidal at a split place. Then $a$ has the same trace on the forms of
parameter $l$ and level $K$ on $V$ and on $V'$.
\end{theorem}
\lean{New.trace_eq_of_isCuspidalAt, New.isCuspidalAt_convIndicator_tupleIdem, New.sum_coeff_tupleIdem_radicalHom, New.sum_coeff_labelIdem_radicalHom, New.finMean_labelChar_radicalHom}

\begin{proof}[Sources]
The statement for test functions supported, at a second place, on elements with a simple characteristic root $0$ is the simple trace formula with a cuspidal
component, as in Arthur and Clozel \cite[Ch.~1]{ArthurClozel1989} and Harris and Labesse \cite[Prop.~1.10.5]{HarrisLabesse2004}; the second condition is removed by
cutting the level at an auxiliary split place down to the stabiliser of a line, where a line Hecke operator forces the simple zero and counts the spherical vectors through
its determinant. Here integrable idempotent kernels of discrete series with a large gap replace pseudo-coefficients, and there is neither truncation nor endoscopy. The cuspidal
input is Green's theory: the class function of a monic irreducible polynomial of degree $n$ has mean zero on the unipotent radical of every proper coordinate parabolic of
$\GL_n(\F_q)$ \cite{Green1955}, so the idempotent of a tuple of labels with an irreducible member is cuspidal at the place of that member.
\end{proof}

\subsection{The Siegel--Weil formula and Siegel's formula}\label{ss:B-siegel-weil}
Let $S$ be a hermitian space over $E$ split into $p$ hyperbolic planes and $T$ a hermitian space of rank $m$, both unimodular at every finite place, with the Weil representation $\omega$ of the
pair of unitary groups on the test functions $\mathcal S$ of $\mathrm{Hom}(S,T)$ (\cref{ss:B-weil}). A \emph{Lagrangian} of $S$ is a maximal isotropic subspace; every Lagrangian is spanned by the isotropic
frame of a complete splitting $S=lE^p\oplus kE^p$. The \emph{zero term} of $f$ along a Lagrangian $L$ is the mean of $\theta(\varrho(z)f)$ over the maps $z\colon S\to T$ vanishing on $L$, adelic modulo
rational; it is the value at $0$ in the Schr\"odinger model of a splitting along $L$ and depends only on $L$.
\lean{New.SiegelWeil.CompleteSplitting, New.SiegelWeil.splitWeil, New.SiegelWeil.Lagrangian, New.SiegelWeil.homSlice_zero, New.SiegelWeil.forall_colSpan_dot_eq_zero_iff, New.SiegelWeil.exists_mulVec_add_mulVec_of_orthogonal, New.SiegelWeil.mixedValue, New.SiegelWeil.CompleteSplitting.lagrangian, New.SiegelWeil.Lagrangian.eq_of_le, New.SiegelWeil.Lagrangian.exists_completeSplitting, New.SiegelWeil.Lagrangian.completeSplitting, New.SiegelWeil.Lagrangian.numPlanes, New.SiegelWeil.Lagrangian.chosenSplitting, New.SiegelWeil.Lagrangian.lagrangian_chosenSplitting, New.SiegelWeil.Lagrangian.zeroTerm, New.SiegelWeil.zeroTerm_lagrangian_eq_theta, New.SiegelWeil.isometrySplitting, New.SiegelWeil.zeroTerm_isometrySplitting, New.SiegelWeil.zeroTerm_lagrangian_isometrySplitting_comp, New.SiegelWeil.exists_isometry_orthogonal, New.SiegelWeil.mem_comap_iff_forall_dot_eq_zero, New.SiegelWeil.exists_lagrangian_equiv_containing, New.SiegelWeil.mixedValue_splitWeil_levi, New.SiegelWeil.mixedValue_splitWeil, New.SiegelWeil.hasSum_mixedValue_theta_splitWeil, New.SiegelWeil.normalisedTorus, New.SiegelWeil.normalisedTorus_zero, New.SiegelWeil.norm_mixedValue_normalisedTorus, New.SiegelWeil.theta_normalisedTorus_le, New.SiegelWeil.norm_zeroTerm_parabolic_mul, New.Space.Splitting.exists_slice_omega_vacElem_of_isEmpty, New.SiegelWeil.norm_zeroTerm_vacElem_pos, New.SiegelWeil.exists_ideleAbs_le_of_isCompact, New.SiegelWeil.exists_zeroTerm_normalisedTorus_le, New.SiegelWeil.prod_mul_prod_lt_prod_one_add_pow, New.SiegelWeil.transferWeight, New.SiegelWeil.transferPoint, New.SiegelWeil.norm_qPochhammer_mul_norm_eq_norm_sum, New.SiegelWeil.norm_qPochhammer_neg, New.SiegelWeil.norm_transferWeight, New.SiegelWeil.sum_norm_transferWeight_lt, New.SiegelWeil.exists_zeroTerm_omega_schrodingerOp_eq_smul, New.SiegelWeil.exists_zeroTerm_transferPoint_eq, New.SiegelWeil.sum_norm_mul_norm_zeroTerm_le, New.SiegelWeil.eq_zero_of_le_tsum_zeroTerm}

\begin{theorem}[Siegel--Weil formula in Weil's range]\label{thm:B-siegel-weil}
If $m>2p$, the zero terms are summable in operator norm over the Lagrangians of $S$, and for every $f\in\mathcal S$ the function $h\mapsto\theta(\omega(1,h)f)$ is integrable on $[\U(T)]$ with
\[
  \frac1{\vol[\U(T)]}\int_{[\U(T)]}\theta(\omega(1,h)f)\,dh=\sum_L\mathrm{zt}_L(f).
\]
\end{theorem}
\lean{New.SiegelWeil.radicalElement_eq_conj_levi, New.SiegelWeil.exists_compact_parabolic_normal_form, New.SiegelWeil.exists_siegel_set, New.SiegelWeil.tsum_div_two_pow_lt_top, New.SiegelWeil.exists_mul_k_apply_ne_zero, New.SiegelWeil.lagrangian_isometrySplitting_comp_eq, New.SiegelWeil.exists_summable_zeroTerm_bound, New.SiegelWeil.lCoord_mul_levi_dyadicDiag, New.SiegelWeil.tendsto_integral_theta_zeroTerm_sub, New.SiegelWeil.tendsto_zeroTerm_of_notMem, New.SiegelWeil.bddAbove_norm_sub_tsum_norm_zeroTerm, New.SiegelWeil.exists_lagrangian_equiv_col_mem, New.SiegelWeil.tendsto_tsum_zeroTerm_sub_integral_theta, New.SiegelWeil.integrable_theta_splitWeil, New.SiegelWeil.siegel_weil}

\begin{proof}[Sources]
This is Weil's theorem \cite[\S52, Thm.~5]{Weil1965} in the convergent range, with the Eisenstein series written as the sum of the zero terms over the Lagrangians. The proof in the Lean development
follows the classical route: reduction theory gives Siegel sets, every adelic point being $\gamma a_x\kappa$ with $\gamma$ rational, $a_x$ a dyadic torus element and $\kappa$ in a compact set; theta is
bounded uniformly along the normalised torus when $m>\operatorname{rank}S$, and the zero terms of a second splitting are bounded along it. Let $\ell$ be the difference of the two sides. Splitting off
one isotropic line and inducting on the rank of $S$, $\ell$ along the normalised torus tends to $0$ as any coordinate of the torus tends to infinity, so $\ell(\omega(g)f)$ exceeds the sum of the norms of
the zero terms of the translated vacuum by a bounded amount; a continuous invariant functional dominated in this way vanishes when $\operatorname{rank}T>\operatorname{rank}S>0$, by the Hecke maximum principle.
\end{proof}

For a function $\Phi_0$ of finite adelic vectors of rank $n$ and $\alpha\in E^+$ the \emph{density} is $\delta(\Phi_0,\alpha)=\iint\Phi_0(x)\psi_{\rm f}(z(x^*x-\alpha)/2)\,dx\,dz$, over the finite vectors $x$ and the
self-adjoint finite adeles $z$, with the codifferent of volume $1$. For a level $K$ the \emph{class sum} of a function is its sum over the classes, weighted by $1/\#\mathrm{Aut}$; the class sum of $1$ at the
stabiliser of $\hat\OO_E^n$ is the \emph{mass} $\mathrm{mass}_n$.
\lean{New.mem_stdRatPoints_iff, New.classSum_stdRatPoints_eq_mass, New.mass_pos, New.normOneLatticeVectors, New.image_normOneLatticeVectors_eq_orbit_inter, New.classSum_card_norm_one_eq_mass, New.idealZeta, New.le_two_of_pow_le_ofReal, New.lintegral_le_idealZeta_mul, New.coe_stdLattice, New.characterKernel, New.isOpen_characterKernel, New.conductorIdeal, New.cardQuot_conductorIdeal_ne_zero, New.gauss_sum_sq_le, New.lintegral_gauss_sum_le_idealZeta, New.idealZeta_intAdeles_pow_le}

\begin{theorem}[Siegel's formula]\label{thm:B-siegel-formula}
Let $E$ carry Weil data and $n\ge3$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (One vector.) For the standard definite space of rank $n$, the mean over the unitary quotient of $\sum_\xi\Psi(h^{-1}\xi)$ is $\Psi(0)$ plus the sum over $\beta\in E^+$ of the integrals
$\int\Psi(x)\psi(\beta x^*x/2)\,dx$; for $\alpha\ne0$ the sum over the rational $\xi$ with $\xi^*\xi=\alpha$ has mean $\abs{D_E}^{1/4}\int P$, $P(z)=\int\Psi(x)\psi(z(x^*x-\alpha)/2)\,dx$.
\item (Vectors of one norm.) Let $K$ be a level, $\Phi_0\ge0$ locally constant, $K$-invariant and of compact support, and $\alpha$ totally positive. The class sum of level $K$ of
$\sum_{x^*x=\alpha}\Phi_0(h^{-1}x)$ is the class sum of $1$ times $\abs{D_E}^{1/4}\prod_v\pi^n\alpha_v^{n-1}/(n-1)!$ times $\delta(\Phi_0,\alpha)$.
\item (Gauss sums.) If $\zeta_{\hat\OO}(\mu)\le2$ and $2(\mu+1)\le n$, the integral over $z$ of $\abs{\int_{\hat\OO^n}\psi_{\rm f}(z(w^*w-\alpha)/2)\,dw}$ is at most $\zeta_{\hat\OO}(\mu)\vol(\hat\OO^n)$.
\item (Masses.) If $E$ contains a primitive $5040$th root of unity, the class sum in rank $j+1$ of the number of vectors of norm $1$ is $\mathrm{mass}_j$; and for $j\ge4u+12$ and $8f\le2^u$,
\[
  \Bigl|\log\frac{\mathrm{mass}_{j+1}}{\mathrm{mass}_j}-f\log\frac{\mathrm{rd}_E^{\,j+1/2}\,j!}{(2\pi)^{j+1}}\Bigr|\le\frac2{2^u}.
\]
\end{enumerate}
\end{theorem}
\lean{New.SiegelWeil.shearSplitting, New.SiegelWeil.eq_lagrangian_of_notMem_range_shear, New.SiegelWeil.zeroTerm_shearSplitting, New.SiegelWeil.siegel_weil_one_vector, New.exists_fundamentalDomain_real, New.realAdele, New.exists_isAddFundamentalDomain_realAdele, New.star_adeleMatrix_mulVec_dotProduct, New.integrable_and_integral_eq_tsum_of_fundamentalDomain, New.SiegelWeil.siegel_weil_fourierCoeff, New.normDensity, New.SiegelWeil.exists_mixedValue_eq_gaussian_mul, New.integral_fourierChar_mul_inv_pow, New.integral_fourierChar_mul_gaussian_pow, New.integral_gaussian_mul_stdAddChar, New.classSum_eq_mul_integral, New.classSum_eq_mul_normDensity, New.mass_eq_mass_succ_mul_normDensity, New.norm_sub_one_le_of_normDensity_eq, New.abs_log_mass_ratio_sub_le}

\begin{proof}[Sources]
(a) is the Siegel--Weil formula (\cref{thm:B-siegel-weil}) for the hyperbolic plane against the definite space; the zero terms along the lines of $l+\jmath^{-1}\beta k$, $\beta\in E^+$, are computed in the
Schr\"odinger model, and Laplace's integral for $1/\Gamma$ gives the archimedean factor. (b) Detect the norm $\alpha$ by its Fourier coefficient; this is Siegel's formula \cite{Siegel1935} for hermitian forms
\cite{Braun1941}, read off from Weil's formula for one vector \cite[Thm.~5]{Weil1965}, with the singular series left as one adelic Fourier integral. (c) Sort the characters by their conductor ideal; for
each ideal the Gauss sum is bounded by Weyl differencing, and the sum over the ideals is the zeta value. (d) Apply (b) to the vectors of norm $1$ in the standard lattice and bound the density by (c); this
is an approximate form of the mass formula for unitary groups \cite{GanHankeYu2001}, which suffices here because only ratios of masses in large rank are used.
\end{proof}

The local densities at a finite set of finite places, read as one ring $A$ with integers $R$, are controlled by the same Gauss sums. The classes modulo $gL$ of the lattice $L$ of integral vectors are
compact and open of volume $\abs g^{\#\kappa}$. For a unimodular hermitian form of rank at least $2\mu+1$ and $\zeta_R(\mu)\le2$, a class modulo $gL$ has mass at most $\zeta_R(\mu)\abs g^{-1}$ times its
volume on each quadric, and on an integral quadric the mass of $L$ differs from $1$ by at most $\zeta_R(\mu)-1$; by Fourier inversion the local density of a continuous $f\ge0$ of compact support at
$\delta^{-1}t$ is the integral of $f$ over the quadric, whenever the outer integral converges absolutely, and its modulus is always at most this integral. At a finite place the standard form of rank at
least two has a basis beginning with a hyperbolic pair, so the volume disintegrates along the form into the fibre measures used in \cref{prop:top-floor}(a).
\lean{New.Floors.IntegralPlace.integers, New.Floors.IntegralPlace.data_normalised, New.Floors.IntegralPlace.volume_setOf_mul_mem, New.Floors.IntegralPlace.exists_ideal_cardQuot_eq, New.Floors.IntegralPlace.skewMeasure_setOf_mul_mem, New.Floors.IntegralPlace.isOpen_isCompact_volume_intVectors, New.Floors.IntegralPlace.modulus_le_volume, New.Floors.IntegralPlace.modulus_le_one, New.Floors.IntegralPlace.unitaryLevel_open_compact, New.Floors.IntegralPlace.modulus_det_eq_one, New.Floors.IntegralPlace.exists_content, New.Floors.IntegralPlace.contentIndex, New.Floors.IntegralPlace.measurable_contentIndex, New.Floors.IntegralPlace.lintegral_contentIndex_pow_le, New.Floors.IntegralPlace.topEichlerMatrix, New.Floors.IntegralPlace.gram_topEichlerMatrix, New.Floors.IntegralPlace.topEichler, New.Floors.IntegralPlace.coe_topEichler, New.Floors.IntegralPlace.topEichler_mem_floorGroup, New.Floors.IntegralPlace.orbitPoint_topEichler, New.Floors.IntegralPlace.topEichler_single, New.Floors.IntegralPlace.measurable_topEichler, New.Floors.IntegralPlace.continuousAt_topEichler, New.Floors.IntegralPlace.intUnits, New.Floors.IntegralPlace.measurableSet_unitaryLevel, New.Floors.IntegralPlace.measurableSet_exists_mul_mem_level, New.Floors.IntegralPlace.ascConv_mconv_unfolding, New.Floors.IntegralPlace.psi_skew_eq_one_iff, New.Floors.IntegralPlace.setIntegral_eq_slab, New.Floors.Place.IsDisintegration.setLIntegral_slab, New.Floors.IntegralPlace.tendsto_average_skew, New.Floors.IntegralPlace.integral_skewMeasure_eq_toReal_lintegral, New.Floors.IntegralPlace.enorm_localDensity_le, New.Floors.integral_eq_mul_of_section}
\lean{New.Floors.IntegralPlace.classGaussSum, New.Floors.IntegralPlace.psi_mul_trace, New.Floors.IntegralPlace.conj_psi_mul_psi_add, New.Floors.IntegralPlace.smul_mem_intVectors_of_psi_eq_one, New.Floors.IntegralPlace.mem_latticeMultiple_mul_of_psi_eq_one, New.Floors.IntegralPlace.enorm_classGaussSum_sq_le, New.Floors.IntegralPlace.integrable_classGaussSum, New.Floors.IntegralPlace.integral_classGaussSum, New.Floors.IntegralPlace.measure_residueClass_le_lintegral}
\lean{New.Floors.IntegralPlace.latticeMultiple, New.Floors.IntegralPlace.mem_latticeMultiple, New.Floors.IntegralPlace.coe_latticeMultiple, New.Floors.IntegralPlace.isCompact_latticeMultiple, New.Floors.IntegralPlace.residueClass, New.Floors.IntegralPlace.isCompact_residueClass, New.Floors.IntegralPlace.isOpen_latticeMultiple, New.Floors.IntegralPlace.volume_latticeMultiple, New.Floors.IntegralPlace.isOpen_residueClass, New.Floors.IntegralPlace.volume_residueClass}
\lean{New.Floors.IntegralPlace.skewMeasure_setOf_mul_mem_sq_le, New.Floors.IntegralPlace.exists_unit_sub_mem, New.Floors.IntegralPlace.lintegral_enorm_classGaussSum_le_idealZeta, New.Floors.IntegralPlace.measure_residueClass_le_idealZeta, New.Floors.IntegralPlace.classGaussSum_one_zero_eq_one, New.Floors.IntegralPlace.one_add_enorm_measure_intVectors_sub_one_le}
\lean{New.Floors.Place.isDisintegration_map_quadricMeasure, New.Floors.card_eq_card_pair_sum, New.Floors.IntegralPlace.exists_hyperbolic_basis, New.Floors.IntegralPlace.isDisintegration_of_hyperbolic_basis, New.Floors.IntegralPlace.exists_kernel_isDisintegration_le}

Strong approximation is used in the following weak form. A continuous function on the adelic unitary group of a space with a hyperbolic plane that is left invariant under the rational points,
right invariant under the points supported on a nonempty set $S$ of finite places and their conjugates and under the integral points trivial on $S$, and whose values on the Levi subgroup $\GL_1\times\U(W_0)$
do not depend on the $\GL_1$ component once it is invariant under the unipotent radical, is constant. The proof combines strong approximation for the two opposite unipotent radicals, Witt's theorem on the
rational points of the Levi factor, and weak approximation with the Iwasawa decomposition \cite{Kneser1965}.
\lean{New.Exchange.exists_torus_mul_quasiReflection_fixes, New.Exchange.exists_torus_mul_rational_fixes, New.Exchange.IsAutFunction.apply_eq_apply_one}

\subsection{The constant term along an isotropic line}\label{ss:B-tower}
This subsection supplies the analytic input of the descent of the exchange identity along hyperbolic planes (\cref{prop:removing-planes}). Let $\nu$ be a character of
$[\U(1)]$ of weight $\mu$, with $\mu(w)>0$ at every infinite place $w$, whose tame part is nontrivial exactly on a nonempty finite set $S$ of finite places that contains no conjugate of one of its
places; such a pair $(\nu,S)$ is a \emph{split tame character}. Its \emph{semilocal character} is $\chi(t)=\nu(t/\bar t)$ on $\prod_{w\in S}E_w$, read as $0$ off the units. With $q_w$ the order of the residue
field at $w$ and $L^S(x,\nu)$ the Euler product of the base change $x\mapsto\nu(x/\bar x)$ without the places of $S\cup\bar S$, put, for $e\ge0$,
\begin{gather*}
  L_*(e)=\Bigl(\prod_{w\in S}q_w\Bigr)^{e^2}\prod_{z=1}^{e}\abs{L^S(z,\nu)}^2,\qquad L_*(-e)=L_*(e)^{-1},\\
  L^\sharp(z)=\abs{L^S(z,\nu)}\prod_{w\in S}q_w^{\,z-1/2},
\end{gather*}
the last for real $z\ge1$, where $L^S$ is given by its Euler product.
\lean{New.Exchange.lValueProd, New.Exchange.lValueProdInt, New.Exchange.lSharp}

Let $W'=W\oplus H$ and $V'=V\oplus H$ be hermitian spaces split by adapted splittings $A$ and $X$ along a hyperbolic plane $H$ (frames orthonormal at the infinite places and integral at the
finite places), and let $x_B$ be the adelic vector spanning the isotropic line of $X$. For an adele $a$ the \emph{line term} $\mathrm{lt}_a$ sends a datum on $\Hom(W',V')$ to a datum on $\Hom(W,V)$:
in the model $\beta=\mathrm{true}$ it is translation by the rank one map $a\,x_B\otimes k_A^*$ followed by the zero terms along the line of $A$ and then along that of $X$; in the model
$\beta=\mathrm{false}$ the dual lines are used and the zero terms are taken in the other order. Write $\mathrm{lt}^\infty_a$ for its archimedean part on the Fock spaces. For real $z$, the \emph{cone
integrand} of a Fock vector $v$ for $(W',V')$ at a pair $p=(\kappa,a)$ of a point $\kappa$ of the maximal compact subgroup of $\U(V')$ and a family $a$ of nonzero complex numbers indexed by the
infinite places is
\[
  \mathrm{ci}_z(v)(\kappa,a)=\prod_w\Bigl(\frac{a_w}{\abs{a_w}}\Bigr)^{2\mu(w)}\,\abs a^{z}\;\mathrm{lt}^\infty_a(\kappa v),\qquad \abs a=\prod_w\abs{a_w}^2,
\]
with $\kappa$ acting by the real Weil representation of weight $\lfloor\operatorname{rk}W'/2\rfloor-\mu$ on $\U(V')$. The \emph{cone integral} $\mathrm{cone}_z(v)$ is its integral over the maximal compact
subgroup and the archimedean ideles $(E\otimes\R)^\times$, both with Haar measure, in the model $\mathrm{true}$; the \emph{dual cone integral} $\mathrm{cone}^*_z(v)$ is the same in the model $\mathrm{false}$.
For an integral matrix $y$ at $S$ the \emph{plane datum} of $v$ and $y$ is the datum on $\Hom(W',V')$ with real part $v$, the standard datum of $y$ composed with the projection to $W$ at $S$, and the
vacuum elsewhere; the \emph{constant term} along $A$ at a point $(u,g)$ of the Levi subgroup $\GL_1\times\U(W)$ is the mean over the unipotent radical of the stabiliser of the line of $A$, modulo its
rational points.
\lean{New.Exchange.coneIntegrand, New.Exchange.cone, New.Exchange.dualCone, New.Exchange.lineTerm, New.Exchange.planeDatum, New.Exchange.planeConstantTerm}

\begin{theorem}[The tower property with ramified data]\label{thm:B-tower}
Let $(\nu,S)$ be a split tame character of weight $\mu$, let $\operatorname{rk}W$ be even and $e=\operatorname{rk}V-\operatorname{rk}W/2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item ($L$-values.) $L^S(x,\nu)\ne0$ for real $x\ge1$, so $L^\sharp(z)>0$ for $z\ge1$; and for every $z\in\N$
\[
  L_*(z+1)=L^\sharp(z+1)^2L_*(z),\qquad L_*(-z)=L^\sharp(z+1)^2L_*(-z-1).
\]
\item (Cone integrals.) For $z>0$ and a Schwartz vector $v$ the cone integrand is integrable for the product Haar measure, and $\mathrm{cone}_z(v)$ and $\mathrm{cone}^*_z(v)$ are Schwartz vectors.
\item (Unfolding.) For a Schwartz vector $v$, an integral $y$ at $S$ and a Levi point $(u,g)$ with $u=1$ or $\operatorname{rk}V=\operatorname{rk}W$, there is a function $\mathcal Z$, analytic on the real
line, such that the constant term along $A$ at $(u,g)$ of the theta integral of $(W',V')$ on the plane datum is $\mathcal Z(e+1)$, and for real $x\ge1$
\[
  \mathcal Z(x)=\varepsilon\,\abs{\alpha_0}^x\prod_{w\in S}q_w^{\,x-1/2}\,L^S(x,\nu)\,\theta_{W,V}\bigl(\mathrm{cone}_x(v),\mathrm{row}_y\bigr)(g),
\]
and $\mathcal Z(1-x)$ is the same expression with $\mathrm{cone}^*_x(v)$ and a constant $\varepsilon'$. Here $\alpha_0$ is the normalising idele of the Weil data, and $\abs\varepsilon$, $\abs{\varepsilon'}$ are
positive numbers independent of $(\nu,S)$.
\item (One plane.) Let $z\in\N$. If $e=z$, there are $C>0$, independent of the character, and $\gamma$ with $\abs\gamma=C\,L^\sharp(z+1)$ such that the constant term in (c) is
$\gamma\,\theta_{W,V}(\mathrm{cone}_{z+1}(v),\mathrm{row}_y)(g)$. If $e=-z-1$, the same holds at $u=1$ with $\mathrm{cone}^*_{z+1}(v)$ in place of $\mathrm{cone}_{z+1}(v)$.
\item (Functional equation.) Let $k\in\N$ with $k\le\mu(w)$ for all $w$. The function $x\mapsto L^S(x,\nu)$ on $[1,\infty)$ extends to an analytic function $\Lambda$ of real $x>-k$ with $\Lambda(j)\ne0$
at every integer $j>-k$, and $L^\sharp(1-z)=C(z)\,L^\sharp(z)$ for real $1\le z<k+1$, where $L^\sharp(1-z)$ is formed with $\Lambda$ and $C(z)>0$ does not depend on the character.
\end{enumerate}
\end{theorem}
\lean{New.Exchange.SplitTameChar.L_ne_zero, New.Exchange.SplitTameChar.weight_ne_zero, New.Exchange.baseChange_poissonVariable, New.Exchange.continuousOn_L, New.Exchange.exists_equiv_principalAdeleUnits, New.Exchange.exists_haar_ideleParts, New.Exchange.exists_lineFinFactor_uniformizer_eq, New.Exchange.finTateIntegrand, New.Exchange.ideleAbs_poissonVariable_false, New.Exchange.ideleParts, New.Exchange.integral_finTateIntegrand, New.Exchange.integral_ideleClass_tsum, New.Exchange.lSharp_pos, New.Exchange.lValueProdInt_natCast, New.Exchange.lValueProdInt_neg, New.Exchange.lValueProdInt_neg_natCast, New.Exchange.lValueProdInt_pos, New.Exchange.lValueProdInt_succ, New.Exchange.lValueProd_pos, New.Exchange.lValueProd_succ, New.Exchange.lineFinFactor, New.Exchange.lineFinFactor_congr, New.Exchange.lineFinFactor_mul_finPart, New.Exchange.lineFinFactor_zero, New.Exchange.measurePreserving_prod_parameters, New.Exchange.measureReal_idelesUnitOff_empty_pos, New.Exchange.poissonVariable, New.Exchange.poissonVariable_false, New.Exchange.poissonVariable_true, New.Exchange.principalAdeleUnit, New.Exchange.realIdele_mul_finIdeleIncl_ideleParts, New.Exchange.valuation_of_lineFinFactor_ne_zero}
\lean{New.Exchange.RadicalCoord, New.Exchange.coe_hermitianPart, New.Exchange.constTermAt, New.Exchange.constTermAt_eq_integral, New.Exchange.constTermAt_smul_k, New.Exchange.constTermAt_zero, New.Exchange.continuous_lineLevi, New.Exchange.eq_one_of_levi_mem_radical, New.Exchange.exists_eq_radicalElement_mul_lineLevi_mul, New.Exchange.exists_integral_lineStabilizer, New.Exchange.exists_radicalElement_eq_mul_lineLevi, New.Exchange.exists_unfold_constant_term, New.Exchange.hasSum_constTermAt, New.Exchange.hermitianPart, New.Exchange.integral_thetaIntegral_lineRadical, New.Exchange.isClosedEmbedding_radicalPoint, New.Exchange.isClosed_radicalSubgroup, New.Exchange.isCocompact_lineStabilizer_subgroupOf, New.Exchange.isHaarMeasure_radicalHaar, New.Exchange.lineLevi_mem_lineStabilizer, New.Exchange.lineStabilizer, New.Exchange.lineSum, New.Exchange.lineSum_smul, New.Exchange.lineSum_splittingLine, New.Exchange.lineTerm_pairWeil_radicalElement, New.Exchange.lintegral_levi_unfold, New.Exchange.lintegral_radicalHaar, New.Exchange.lintegral_radicalHaar_conj_lineLevi, New.Exchange.measurable_lineSum, New.Exchange.mem_lineStabilizer_iff, New.Exchange.mem_radicalSubgroup_iff, New.Exchange.radicalElement_mem_radicalSubgroup, New.Exchange.radicalHaar, New.Exchange.radicalHomeomorph, New.Exchange.radicalMeasure, New.Exchange.radicalPoint, New.Exchange.radicalPoint_hermitianPart, New.Exchange.radicalPoint_mul, New.Exchange.radicalSubgroup, New.Exchange.splittingLine, New.Exchange.splittingLine_mem_orbit, New.Exchange.thetaTerm_lineRadical}
\lean{New.Exchange.LineIndex, New.Exchange.frameAt_lineTermSplitting, New.Exchange.iCoord_levi_iAdelic, New.Exchange.isAdapted_lineTermSplitting, New.Exchange.lineLevi, New.Exchange.lineLevi_inv_mul_kAdelic_mul_levi, New.Exchange.lineLevi_inv_mul_lAdelic_mul_levi, New.Exchange.lineRadical, New.Exchange.lineTermBasis, New.Exchange.lineTermSplitting, New.Exchange.lineTerm_eq_comp_zeroTerm, New.Exchange.lineTerm_eq_slice, New.Exchange.lineTerm_pairWeil_levi, New.Exchange.planeModel, New.Exchange.planeSplitting, New.Exchange.planeSplitting_iAdelic_mul_planeModel_lAdelic, New.Exchange.tsum_lineTerm}
\lean{New.Exchange.continuous_coneIntegrand, New.Exchange.continuous_ideleAbs_realIdele, New.Exchange.exists_fockMoment_lineTermReal_le, New.Exchange.exists_integrable_fockMoment_coneIntegrand_le, New.Exchange.exists_prod_norm_sq_rpow_le, New.Exchange.exists_sq_rpow_mul_one_add_log_sq_le, New.Exchange.fockMoment_coneIntegrand, New.Exchange.ideleAbs_realIdele_eq_prod, New.Exchange.integrable_coneIntegrand, New.Exchange.isSchwartzVector_integral_coneIntegrand, New.Exchange.realIdele}
\lean{New.Exchange.LineValueFactors, New.Exchange.analyticOnNhd_integral_zetaIntegrand, New.Exchange.baseChange_mul_lineValue_eq_coneKernel_mul, New.Exchange.coneKernel, New.Exchange.coneKernel_eq, New.Exchange.continuousOn_integral_coneKernel, New.Exchange.exists_lineValue_eq, New.Exchange.exists_planeConstantTerm_eq_integral, New.Exchange.exists_planeConstantTerm_eq_thetaLarge, New.Exchange.exists_planeConstantTerm_eq_thetaLarge_cone, New.Exchange.exists_planeConstantTerm_eq_thetaLarge_dualCone, New.Exchange.exists_zetaIntegral, New.Exchange.homSlice_zero_planeDatum, New.Exchange.integrable_coneKernel, New.Exchange.integrable_theta_cone, New.Exchange.integral_coneKernel, New.Exchange.integral_stdKernelForm, New.Exchange.integral_zetaIntegrand_of_one_le, New.Exchange.integral_zetaIntegrand_of_one_lt, New.Exchange.lineValue, New.Exchange.lineValue_zero_of_factor, New.Exchange.pairWeil_stdRowDatum_eq_self, New.Exchange.rankTwist_eq_mul_of_splitting, New.Exchange.shiftIdele, New.Exchange.smul_localDatum, New.Exchange.stdKernelForm, New.Exchange.stdKernelForm_apply, New.Exchange.theta_lineTerm_levi, New.Exchange.tsum_lineValue_poisson, New.Exchange.zetaIntegrand, New.Exchange.zetaIntegrand_eq_tsum, New.Exchange.zetaMeasure}
\lean{Membership.mem.transpose_mem_schwartzBruhat, New.Exchange.IsEquivariantLift.apply_shear, New.Exchange.IsEquivariantLift.centreCoeff_shear, New.Exchange.IsEquivariantLift.comp_mul_mem_ker, New.Exchange.IsEquivariantLift.components_of_mat_eq_one_add, New.Exchange.IsEquivariantLift.exists_linear_centreCoeff, New.Exchange.exists_lineTerm_localDatum, New.Exchange.frameMatrix, New.Exchange.isPrimitiveMatrix_frameMatrix, New.Exchange.ite_isIntegralUnit_eq_ite_invOnUnits_div, New.Exchange.map_shear_stdColDatum_eq, New.Exchange.mul_stdColDatum_triangularForm, New.Exchange.stdColDatum_one_mul_mul, New.Exchange.stdRowDatum_frameAt_lineTermSplitting, New.Exchange.triangularForm, New.areMatched_stdRowDatum_stdColDatum, New.invOnUnits_eq_mul_of_unit, New.isIntMatrix_of_stdColDatum_ne_zero, New.isPrimitiveMatrix_iff_int_and_unit_det, New.isPrimitiveMatrix_of_stdColDatum_ne_zero, New.schwartzBruhat.mem_of_support_isPrimitiveMatrix, New.stdColDatum, New.stdColDatum_mem_schwartzBruhat, New.stdRowDatum, New.stdRowDatum_mem}
\lean{New.Exchange.coneIntegrand_tateVector, New.Exchange.exists_framePoint_eq_of_posProj_eq, New.Exchange.frameAt_real_mul_conjTranspose, New.Exchange.framePoint, New.Exchange.framePoint_apply, New.Exchange.framePoint_eq_mulVec, New.Exchange.framePoint_lineTermSplitting_diag, New.Exchange.framePoint_sub, New.Exchange.isSchwartzVector_tateVector, New.Exchange.lineTermReal_tateVector, New.Exchange.posProj_eq, New.Exchange.posProj_mulVec_framePoint, New.Exchange.realBoxProd_realHeisenbergOp_vacVector, New.Exchange.realPairWeil_tateVector, New.Exchange.signMatrix_mulVec_framePoint, New.Exchange.signMatrix_mul_frameAt_real, New.Exchange.slice_polyVector_apply, New.Exchange.slice_realHeisenbergOp_vacElem_apply, New.Exchange.star_framePoint_dotProduct, New.Exchange.tateVector}
\lean{New.Exchange.analyticAt_ideleAbs_rpow_mul_prod_rpow, New.Exchange.analyticOnNhd_gammaIntegral, New.Exchange.exists_analyticOnNhd_eq_L_mul_gammaIntegral, New.Exchange.exists_analytic_extension_functional_equation, New.Exchange.exists_analytic_extension_ne_zero, New.Exchange.exists_exp_neg_sq_mul_rpow_mul_one_add_log_sq_le, New.Exchange.gammaIntegral, New.Exchange.gammaIntegral_pos, New.Exchange.gammaWeight, New.Exchange.gammaWeight_pos, New.Exchange.integrable_gammaWeight_mul_rpow, New.Exchange.integrable_prod_exp_neg_sq_mul_rpow, New.Exchange.integral_coneIntegrand_tateVector, New.Exchange.pairTheta_source_zero, New.Exchange.pairTheta_target_zero, New.Exchange.schrodingerOp_vacElem_of_isEmpty, New.Exchange.stdColDatum_one_one, New.Exchange.thetaLarge_smul, New.Exchange.thetaLarge_stdSpace_empty_vacVector_one, New.Exchange.theta_vacElem_of_isEmpty}
\lean{New.integrable_prod_inv_one_add_log_sq, New.piUnits_val_apply_ne_zero, New.principalAdeleUnits}

\begin{proof}[Sources]
For cuspidal forms the constant term of a theta lift along an isotropic line is the lift for the pair with one plane removed; this is Rallis' tower property \cite[Thm.~I.1.1]{RallisHowe1984},
and for unitary groups Wu \cite[Prop.~3.1]{Wu2013}. Here the lifted function is a character, the data are ramified and the isotropic orbit survives, as a Tate integral \cite{Tate1967}; the Lean development
follows the classical route. (a) The Euler product converges absolutely for $x>1$ and has no zero at $x=1$ because a character of nonzero weight is not trivial; the recursion is the definition of
$L_*$. (b) The line term decays rapidly in $a$ in every Fock moment, while $\abs a^z$ grows at most polynomially, so the integrand is dominated by a continuous function of $\kappa$ on a compact group
times $\prod_w(1+\log^2\abs{a_w})^{-1}$, which is integrable for Haar measure on $(\C^\times)^{\#w}$. (c) The constant term of the theta kernel is the sum over the rational vectors of $V'$ of their terms;
a term vanishes unless the vector is isotropic, and the term of $0$ vanishes on the plane datum, since the standard datum lives on matrices of full rank. By Witt's theorem the nonzero isotropic lines
form one orbit of the rational points, so the integral over $[\U(V')]$ unfolds to the stabiliser of the line of $X$ and then, in Iwasawa coordinates $((u',h),\kappa)$ with the module
$\abs{u'}^{\operatorname{rk}V+1}$, to an integral over the idele classes, $[\U(V)]$ and the maximal compact subgroup. Levi points act on the line terms by a scalar and a rescaling of the adele, which turns
the integrand into Tate's integrand $\nu(a/\bar a)\abs a^{x}\sum_{\xi\in E^\times}$ of line values; Poisson's formula on the line identifies the two models. At $S$ the datum factors along the line into
a Gauss sum of modulus $(\prod_Sq_w)^{-1/2}$ times the finite factor $a\mapsto\chi^{-1}(a)\chi(\varpi\bar a)$, and Tate's finite integral of this factor is $L^S(x,\nu)$ times a volume for $x>1$. Neither side
of Poisson's formula has a term at $0$, so the integral is a Mellin transform convergent on every strip and analytic on the real line; continuity in the exponent carries the formula to $x=1$. (d) is
(c) at $x=z+1$, on the side of Poisson's formula fixed by the sign of $e$; the modulus of the Gauss sum and of $\abs{\alpha_0}^{z+1}$ go into $C$. (e) Apply (c) to the pair $(H,H)$ over the space $0$ with
the test vector, the Fock vector of the product of the $\mu(w)$-th powers of the diagonal variables: the maximal compact subgroup fixes it, and its cone integrand is the vacuum times
$e^{-\sum_w\abs{a_w}^2}\abs a^x\prod_w\abs{a_w}^{2\mu(w)}$, whose integral is a positive analytic function of $x>-k$. Dividing $\mathcal Z$ by the analytic factor without zeros that multiplies $L^S$
continues $L^S$ to $x>-k$, and comparing the two sides of Poisson's formula gives the functional equation in absolute values \cite[\S4.4]{Tate1967}; the continuation has no zero at an integer $j>-k$
because, by the functional equation, its value there is a nonzero multiple of $L^\sharp(1-j)$ with $1-j\ge1$ when $j\le0$, and is an Euler value at $j\ge1$.
\end{proof}

\subsection{Vanishing descents and periods}\label{ss:B-periods}
This subsection supplies the passage from vanishing theta descents to vanishing periods used for the false lifts (\cref{thm:false-lift-periods}). Let $W$, $V$ be hermitian spaces, $a$ a character of $\U(1)(\Ad)$,
$S$ a set of finite places and $Y$ an automorphic function on $\U(V)(\Ad)$. The descents of $Y$ to $W$ \emph{vanish} (for $a$ and $S$) if $g\mapsto\int_{[\U(V)]}\theta(\omega(g,h)f)\,a(\det h)\,Y(h)\,dh$ is zero for every datum
$f$ on $\Hom(W,V)$ that is the vacuum at the places of $S$ and their conjugates. If $W$ has a splitting with isotropic frames of rank $p$, the theta kernel at $(g,h)$ is the sum of the \emph{terms} of the rational frames
$x$ (the $p$-tuples of vectors of $V$), and the \emph{Fourier coefficient} at an hermitian $p\times p$ matrix $\beta$ of a function $F$ on $\U(W)(\Ad)$ is the mean of $\psi(\operatorname{tr}(j\beta M))F(z(M)g)$ over the adelic $M$
modulo the rational ones, $z$ parametrising the centre of the unipotent radical, $\psi$ the standard additive character and $j$ the purely imaginary element of the Weil data. For a splitting $V=V''\oplus V^\circ$ of
the definite space of rank $n$ into blocks of ranks $n_1$, $n_2$ and a point $h_1$ of $\U(V'')(\Ad)$, the \emph{block period} of $Y$ is $I(h)=\int_{[\U(V^\circ)]}Y(\mathrm{diag}(h_1,h_2)h)\,dh_2$.

\begin{theorem}[Vanishing descents and periods]\label{thm:B-periods}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Testing and translation.) Let $V$ be definite and $A$ a set of finite places disjoint from its conjugates. The descents of $Y$ vanish for the data that are the vacuum off $A$ and its conjugates as soon as
they vanish for the data $v_P\otimes\Psi\otimes\mathrm{vac}$, $P$ a polynomial and $\Psi$ a Schwartz--Bruhat function above $A$. If the descents of $Y$ vanish for $S$, so do those of its right translate by a point that
is integral at every place of $S$.
\item (Fourier coefficients.) Let $y$ be continuous on $\U(V)(\Ad)$ and left invariant under the rational points, with terms of the kernel at $g$ absolutely integrable against $y$. The Fourier coefficient at $j\beta$
of the theta lift of $y$ is the sum, over the rational frames with Gram matrix $\beta$, of the integrals over $[\U(V)]$ of their terms times $y$. If $\beta$ is invertible and $x_0$ is one such frame, it is the integral
of the term of $x_0$ times $y$ modulo the rational stabiliser of $x_0$.
\item (Periods.) Let $T$ be a set of finite places and $Y$ continuous on $[\U(V)]$, $V=V''\oplus V^\circ$ definite, right invariant under the integral points with component $1$ off $T$ and its conjugates. If the descents
of $Y$ to the split hermitian space of rank $2n_1$, twisted by $\upsilon^{n_1}$, vanish for all data that are the vacuum at the places of $T$ and their conjugates, then the block period $I(1)$ vanishes for every $h_1$.
\end{enumerate}
\end{theorem}
\lean{New.SiegelWeil.DescentsVanish, New.SiegelWeil.DescentsVanish.comp_mul_right, New.SiegelWeil.DescentsVanish.integral_frameChar_eq_zero, New.SiegelWeil.DescentsVanish.integral_frameChar_mul_blockPeriod_eq_zero, New.SiegelWeil.DescentsVanish.of_schrodingerOp, New.SiegelWeil.blockEmb_eq_secondBlock_mul, New.SiegelWeil.blockEmb_mul_firstFrame, New.SiegelWeil.blockPeriod, New.SiegelWeil.blockPeriod_eq_of_frameChar_eq, New.SiegelWeil.blockPeriod_eq_of_movedFrame_eq, New.SiegelWeil.blockQuotMeasure, New.SiegelWeil.comap_Gamma_secondBlock, New.SiegelWeil.continuous_blockPeriod, New.SiegelWeil.continuous_frameChar, New.SiegelWeil.continuous_frameWeight, New.SiegelWeil.continuous_movedFrame, New.SiegelWeil.exists_continuousMap_comp_eq, New.SiegelWeil.exists_continuousMap_eq_conj_blockPeriod, New.SiegelWeil.exists_movedFrame_eq, New.SiegelWeil.exists_theta_homSlice_eq_mul_frameChar, New.SiegelWeil.firstFrame, New.SiegelWeil.frameChar, New.SiegelWeil.frameWeight, New.SiegelWeil.frameWeight_ne_zero_iff, New.SiegelWeil.hasIntegrableTerms_hyperbolicSplitting_of_isRapid, New.SiegelWeil.integral_blockEmb_eq_zero_of_descentsVanish, New.SiegelWeil.integral_continuousMap_frameChar_eq_zero, New.SiegelWeil.inv_blockEmb_mul_secondBlock_mul, New.SiegelWeil.isClosedEmbedding_secondBlock, New.SiegelWeil.mem_map_Gamma_secondBlock, New.SiegelWeil.mem_range_secondBlock, New.SiegelWeil.movedFrame, New.SiegelWeil.movedFrame_inv_blockEmb_mul, New.SiegelWeil.movedFrame_secondBlock_mul, New.SiegelWeil.secondBlock, New.SiegelWeil.smul_eq_of_frameChar_eq, New.Space.Splitting.centreCoeff_eq_integral_ratStabilizer, New.Space.Splitting.centreCoeff_eq_integral_stabilizer, New.Space.Splitting.centreCoeff_integral_eq_tsum, New.Space.Splitting.fixesLeft_thetaTerm_mul, New.Space.Splitting.hasSum_thetaTerm, New.Space.Splitting.integral_pairTheta_radicalCentre_mul, New.Space.Splitting.radicalCentre_apply, New.Space.Splitting.thetaTerm_mul_ratEmbed_mul, New.Space.Splitting.thetaTerm_radicalCentre_mul, New.Space.gram_eq_iff_mem_orbit, New.Space.mem_ratStabilizer, New.Space.ratStabilizer, New.U.smul_matrix_eq_mul}

\begin{proof}[Sources]
Fourier coefficients of theta lifts are periods over stabilisers, and vanishing lifts in a theta tower kill periods on the complementary group; see Rallis \cite{RallisHowe1984} and, for this unfolding,
Walls \cite[Prop.~2.1.1]{Walls2015}. Here a single nondegenerate coefficient of a lift to a split unitary group is unfolded once. (a) The descent at $g$ is a bounded linear functional of the datum, so it suffices to
test the data $v_P\otimes\varrho(x)\mathrm{vac}$ with $x$ finite and supported on $A$ and its conjugates, and $\varrho(x)\mathrm{vac}$ is a multiple of the image of the vacuum under the Heisenberg operators realising a
Schwartz--Bruhat function of the components above $A$. The descent of the translate of $Y$ by $h_0$ by a datum $f$ is the descent of $Y$ by $\omega(1,h_0^{-1})f$, again the vacuum at $S$ as $h_0$ is integral there. (b)
Left multiplication by the central element $z(M)$ multiplies the term of $x$ by $\psi(\operatorname{tr}(-j\beta(x)M))$, $\beta(x)$ the Gram matrix of $x$, and for $y$ invariant under the rational points the term of $x$ times $y$ is
unchanged under $(x,h)\mapsto(\gamma x,\gamma h)$. Expanding the kernel into its terms and exchanging the sum with the integral and the mean, the mean over $M$ keeps the frames with $\beta(x)=\beta$. For invertible $\beta$,
Witt's theorem makes these frames one orbit of the rational unitary group, and the sum over the orbit unfolds to the stabiliser. (c) Let $o_1$ be the frame of the first block, $\alpha_0$ the scaling idele of the Weil data,
$\mathrm{vac}[x]=\abs{e(\alpha_0x)}^2$ the slice of the vacuum and $\psi_u(x)=\psi(\delta\sum u_{ij}x_{ij})$, with $\delta$ generating the inverse different and the components at $T$ and its conjugates removed. For the Heisenberg
translate of the vacuum along the isotropic vector with coordinates $\alpha_0\bar u$, which is the vacuum at $T$, the term of the frame $o_1$ at the Levi point of $\alpha_0h_1$ is $c\,\psi_u(x)\mathrm{vac}[x]$ with
$x=g^{-1}o_1h_1$ and $c\ne0$; the theta integral against the continuous $Y$ on the compact quotient converges term by term. By (b) with $\beta=1$ the vanishing descent gives $\int\psi_u(x)\mathrm{vac}[x]Y(g)\,dg=0$ modulo the
rational points of the second block, which is the stabiliser of $o_1$; integrating first over $[\U(V^\circ)]$ gives $\int\psi_u(h^{-1}o_1)\mathrm{vac}[h^{-1}o_1]I(h)\,dh=0$ over $\U(V^\circ)(\Ad)\backslash\U(V)(\Ad)$, for every $u$. The functions
that agree with some $\psi_u$ on frames form a monoid closed under conjugation that separates frames up to their components at $T$, so by the Stone--Weierstrass theorem the same holds with $\psi_u$ replaced by any
continuous function $\chi$ of the values $u\mapsto\psi_u(h^{-1}o_1)$. Where $\mathrm{vac}[h^{-1}o_1]\ne0$ the frame is integral, so it is $\gamma^{-1}o_1$ for an integral $\gamma$ by Witt's theorem over $\hat\OO$, and $I(h)$ depends only on the
values $\psi_u(h^{-1}o_1)$, because the components at $T$ are absorbed by the integral points supported there, which fix $Y$; by Tietze's theorem $\bar I$ is such a $\chi$. Hence $\int\mathrm{vac}[h^{-1}o_1]\abs{I(h)}^2\,dh=0$, so $I$
vanishes where $\mathrm{vac}\ne0$, in particular at $h=1$, where the frame is $o_1$.
\end{proof}

\subsection{Rallis' inner product formula}\label{ss:B-rallis}
Let $S$, $T$ be hermitian spaces of ranks $n$, $m$ with $2n<m$, and let $\omega$ be the twisted Weil representation of $\U(S)\times\U(T)$ on the data $\mathcal S(\Hom(S,T))$. The \emph{doubled
datum} of $F$ lives on $\Hom(S\oplus S^-,T)$. A finite datum $F$ is \emph{clean} if only the Lagrangians of $S\oplus S^-$ that are graphs of isometries contribute to its Siegel--Weil
formula, and \emph{sharp} for an open subgroup $J$ off a set $S_0$ of places if it is the vacuum off $S_0$ and, at the finite points $g$ integral off $S_0$, $\langle F,\omega(g)F\rangle$ is
$\langle F,F\rangle$ on $J\cap K_0$ and $0$ otherwise; its \emph{mass} $c$ is $\langle F,F\rangle/[K_0:J\cap K_0]$. The \emph{vacuum coefficient} of a finite point $\gamma$ supported off $S_0$ is
$\mathrm{mc}(\gamma)=(b(\det\gamma)\,\mathrm{fm}(\gamma)^m)^{-1}$, the factor by which $\gamma$ changes the matrix coefficient of the vacuum, and the \emph{Rallis series} is
$\sum_\gamma\mathrm{mc}(\gamma)R(\gamma)$ over the cosets of the points integral off $S_0$.
\lean{New.SiegelWeil.negSourceFactor, New.SiegelWeil.norm_negSourceFactor, New.SiegelWeil.theta_negSourceFactor_smul, New.SiegelWeil.doubleDatum, New.SiegelWeil.graphSplitting, New.SiegelWeil.cosetTerm, New.SiegelWeil.weilMatrixCoeff, New.SiegelWeil.IsClean, New.SiegelWeil.IsSharp, New.SiegelWeil.doubleDatum_apply, New.SiegelWeil.theta_doubleDatum, New.SiegelWeil.rho_fromCols_boxProd, New.SiegelWeil.doubleDatum_apply_fromCols, New.SiegelWeil.rho_fromCols_zero_doubleDatum, New.SiegelWeil.zeroTerm_graphSplitting, New.SiegelWeil.zeroTerm_doubleDatum_rho, New.SiegelWeil.pairWeil_rho_shiftMatrix, New.SiegelWeil.mul_eq_zero_of_zeroTerm_ne_zero, New.SiegelWeil.exists_graph_eq_of_zeroTerm_ne_zero, New.SiegelWeil.graphSplitting_lagrangian_injective, New.SiegelWeil.theta_splitWeil_doubleDatum, New.SiegelWeil.zeroTerm_graphSplitting_doubleDatum, New.SiegelWeil.integral_conj_theta_mul_theta, New.SiegelWeil.exists_doubling_bound, New.SiegelWeil.exists_doubling_le_height, New.SiegelWeil.measurePreserving_quotMeasure_unfold, New.SiegelWeil.enorm_mul_height_pow_le, New.SiegelWeil.inner_product_formula, New.SiegelWeil.weilMatrixCoeff_mul, New.SiegelWeil.exists_integral_isotropic_frame}

\begin{theorem}[Rallis' inner product formula]\label{thm:B-rallis}
Let $2n<m$, and let the real vector $v$ be an edge from a type $e$ (for instance the joint harmonic of corresponding parameters).
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Doubling.) For clean data, the integral
\[
  \int_{[\U(T)]}\overline{\theta(\omega(g,h)\phi)}\,\theta(\omega(g',h)\phi')\,dh
\]
is the sum of the zero terms of the doubled datum along the graphs of isometries.
\item Let $F$ be sharp for $J$ off $S_0$ with mass $c$, let $z$ be the Rallis series of $y$ and $\Omega$ the real Weil representation. Then $\langle\Theta y',\Theta y\rangle$ is $\vol[\U(T)]\cdot c$ times the absolutely
convergent integral $\int\langle v,\Omega(x)v\rangle\langle y',R(x)z\rangle\,dx$ over the real points $x$ of $\U(S)$.
\item There is $A\ne0$, depending only on the spaces and the real data, such that for $F$ sharp for $J$ off $S_0$ with mass $c$, the lift by $v\otimes F$ is injective on the $J$-invariant forms of
type $e$, and $\langle\Theta y',\Theta y\rangle=A\,c\sum_\gamma\mathrm{mc}(\gamma)\langle y',R(\gamma)y\rangle$.
\item If the signs of $S$ agree or $\mathfrak m\ne(1)$, a function $\Psi\ne0$ on matrices modulo $\mathfrak m$ that is fixed with the vacuum by a level $J(\mathfrak m)\le J\le K_0$, and whose support is
carried into $J$ by a fixed matrix, gives a datum $\Psi\otimes\mathrm{vac}$ sharp for $J$ off the places of $\mathfrak m\bar{\mathfrak m}$, with mass the mean of $\abs\Psi^2$ over $[K_0:J]$.
\item (Rank one.) For $n=1$, $m=2k$, $k>1$, and a character $\nu$ with tame part trivial off $S$, the sum of the vacuum coefficients of $\nu\upsilon^k$ over the cosets off $D=S\cup\bar S$ is
$L^D(k,\nu^{-1})$ divided by the Euler product at $k$ of the place signs off $D$, a partial value of $\zeta_F(2k)$.
\end{enumerate}
\end{theorem}
\lean{New.SiegelWeil.IsSharp.isOpen_level, New.SiegelWeil.IsSharp.mass_ne_zero, New.SiegelWeil.IsSharp.integral_ite_eq_mass, New.SiegelWeil.weilMatrixCoeff_integrated, New.SiegelWeil.IsSharp.weilMatrixCoeff_integrated_mul, New.SiegelWeil.IsSharp.inf_supportedOn_le, New.SiegelWeil.IsSharp.isUnramifiedOn, New.hasSum_setIntegral_mul_coset, New.SiegelWeil.IsSharp.hasSum_integral_weilMatrixCoeff_mul, New.SiegelWeil.IsSharp.petersson_lift_eq_integral, New.SiegelWeil.realConv_eq_zero_of_lift_eq_zero, New.SiegelWeil.exists_petersson_formLift_eq_rallisSeries, New.SiegelWeil.rallis_inner_product_cosetTerm, New.SiegelWeil.IsSharpFn, New.SiegelWeil.IsSharpFn.isPrimitiveMatrix, New.SiegelWeil.IsSharpFn.eq_zero_or_eq_zero, New.SiegelWeil.pairWeil_stdLevel_vacuumDatum, New.SiegelWeil.IsSharpFn.weilMatrixCoeff_eq_zero_of_mem_stdLevel_of_notMem, New.SiegelWeil.IsSharpFn.weilMatrixCoeff_eq_zero_of_notMem_stdLevel, New.SiegelWeil.IsSharpFn.isSharp, New.SiegelWeil.isSharpFn_of_mul_eq_one, New.SiegelWeil.isSharp_vacuumDatum_of_mul_eq_one, New.AutChar.HasWeight.apply_eq_one, New.SiegelWeil.vacuumCoeff_eq_spaceChar, New.placeSign, New.norm_placeSign_le, New.placeSign_factor_mul, New.glMultiplier_singleGL_uniformizer_zpow, New.mem_localIntGL_unit_iff, New.vacuumCoeff_ofSplitPlace_uniformizer_zpow, New.exists_hasSum_vacuumCoeff_at_place, New.vacuumSum_pair, New.vacuumSum_eq_L_div_eulerProd}

\begin{proof}[Sources]
This is Rallis' inner product formula by doubling \cite{Rallis1987}, in Weil's range and for rapidly decreasing forms; the unitary unfolding is as in Li \cite{Li1992}. (a) applies the
Siegel--Weil formula (\cref{thm:B-siegel-weil}) to $S\oplus S^-$; for a clean datum the boundary orbits drop out. (b) integrates (a) against two functions on $[\U(S)]$ and, for a sharp datum,
cuts the finite points into cosets, on each of which the matrix coefficient is the vacuum coefficient. (c) The injectivity is Rallis' argument \cite{Rallis1984}: if the lift vanishes, the real
matrix coefficient of $v$ convolves the form to zero, and for an edge this convolution is a nonzero multiple of the form. (d) The matrix coefficient of $\Psi\otimes\mathrm{vac}$ at an integral point is
a sum of products of values of $\Psi$, which vanishes off $J$ by the support condition. (e) At a split place the vacuum coefficients form a geometric series in $\nu(\varpi)q^{-k}$, and at the other
places the coset is trivial; the product over the places is the partial $L$-value over the partial Euler product.
\end{proof}

\subsection{Class field theory in the form used}\label{ss:B-classfield}
Let $K$ be a number field with absolute Galois group $\Gamma$ inside the fixed algebraic closure $\Omega$ of $\Q$. Only the finite ideles enter; there is no Weil group. The global Artin map sends the
finite ideles of $K$ to the topological abelianisation of $\Gamma$, as the product of the local symbols.
\lean{New.artin_reciprocity, New.exists_comp_artinMap, New.IsLocalGalois.classOfInvariant_bijective, New.second_inequality, New.chebotarev, New.exists_kummer_chars}

\begin{theorem}[Class field theory]\label{thm:B-classfield}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Local invariant.) For a henselian local field $k$ of characteristic $0$ the invariant map $\Q/\Z\to H^2(\Gamma_k,\bar k^\times)$ is bijective.
\item (Reciprocity.) If the symbol of $\xi$ at $x$ dies on an open subgroup containing the complex conjugations, then the character $\xi$ kills the Artin symbol of $x\in K^\times$.
\item (Existence.) For totally complex $K$, a continuous homomorphism from the finite ideles to a $T_1$ group that is trivial on $K^\times$ factors continuously through the Artin map.
\item (Chebotarev, existence form.) Frobenius elements at primes of degree one outside a finite set are dense in $\Gamma$.
\end{enumerate}
\end{theorem}

\begin{proof}[Sources]
This is local and global class field theory \cite{Serre1997,Milne2006}, proved in the Lean development in the cases used. The local invariant comes from the unramified extension and the inflation of Brauer
classes; the second inequality comes from the densities of primes of degree one given by the non-vanishing of Hecke $L$-functions at $s=1$; Chebotarev is reduced to a cyclic extension by Deuring's
argument and follows from the second inequality; the existence theorem uses Kummer theory when $K$ contains the $n$th roots of unity, and a cyclic step inside $K(\mu_n)$ with the norm otherwise.
\end{proof}

\subsection{Galois representations attached to forms on definite unitary groups}\label{ss:B-galois}
Let $\ell$ be a prime and $\iota\colon\C\simeq\bar\Q_\ell$. Let $f$ be an eigenform of weight $\kappa$ on the definite unitary group of rank $n\ge1$ of a CM field $E$ with Weil data, with Hecke polynomials $P_w$. A continuous
$r\colon\Gal(\Omega/E)\to\GL_n(\bar\Q_\ell)$ with nondegenerate trace form is \emph{attached} to $P$ if, for every $\varepsilon>0$, $\det(X-r(s))$ is coefficientwise within $\varepsilon$ of $\iota(P_w)$ for most Frobenius elements $s$.
\lean{New.GaloisRep.Attached, New.GaloisRep.SphericalCompat, New.GaloisRep.Attached.tendsto_charpoly_coeff, New.GaloisRep.Attached.trace_eq, New.GaloisRep.Attached.exists_det_eq_avatar}

\begin{theorem}[Attached representations]\label{thm:B-galois}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Existence.) An attached representation exists, and its traces are determined by $P$. If $f$ has maximal level at $w$, every attached representation is unramified or crystalline above $w$ with the Hodge--Tate jumps of
$\kappa$, and for split $w$ the Hecke polynomial kills geometric Frobenius. In rank one an attached representation is the $\ell$-adic avatar of an algebraic Hecke character.
\item (Iwahori eigenvectors.) Let $w$ be split and $f$ a pro-$p$ Iwahori eigenvector with character $\xi=(\xi_i)$, the norms of the $\xi_i$ at a uniformiser non-increasing. Then $r$ is of finite type at the places above $w$, has
the jumps of $\kappa$, and $\prod_i(X-\iota\xi_i(x))$ kills every element $s$ of the decomposition group whose inverse is the $q^k$th power on the residue field, $x$ of order $k$ with Artin symbol the class of $s$.
\item (Labels.) The same holds when $f$ has a product label at $w$, and then a polynomial built from the tame characters of the label kills each element of inertia.
\end{enumerate}
\end{theorem}
\lean{New.GaloisRep.sphericalCompat_std, New.GaloisRep.Attached.local_global_of_eigencharacter, New.GaloisRep.Attached.isLabelledAt, New.exists_rep_of_trace_identities, New.GaloisRep.exists_continuous_isTraceNondeg_of_tendsto_trace, New.Variety.exists_model, New.Variety.Model.exists_galois_rep, New.Variety.exists_isCoefficientSystem, New.Variety.ellAdicCohom.congruence_relation, New.Variety.ellAdicCohom.galoisAction_eq_one_of_inertia, New.Variety.ellAdicCohom.isCrystalline_and_linearFrob_rel, New.Variety.exists_hasHodgeTateWeight, New.Variety.finite_and_primitive_comparison, New.Variety.finite_padic_cohomology, New.GaloisRep.local_clauses_of_trace_limit}

\begin{proof}[Sources]
In the literature these are base change to $\GL_n$ \cite{HarrisLabesse2004}, the Galois representations of the cohomology of unitary Shimura varieties with local--global compatibility
\cite{HarrisTaylor2001,Shin2011,ChenevierHarris2013,BLGGT2014} and the local Langlands correspondence. The local polynomials kill but need not be characteristic, and no Weil--Deligne representation is
built. The Lean development proves them along the following route. Integral Kuga--Sato models of signature $(1,n-1)$ with level covers carry the congruence relation at good split places
\cite{Kottwitz1992,HarrisTaylor2001}; the Eichler--Shimura argument \cite{Deligne1971} turns it into a relation between Frobenius and Hecke operators on $\ell$-adic cohomology, and smooth proper reduction
makes inertia act as the identity. The primitive comparison theorem \cite{Scholze2013} shows the cohomology above $\ell$ is crystalline with the Frobenius relation, and Hodge classes give the jumps. For odd $n$ and
forms with a cuspidal type, the eigenvalues occur in cohomology, and killing polynomials cut out a representation of rank $n$. All forms are reached by $\ell$-adic limits: congruences changing the weight,
pseudocharacters (a limit of traces of continuous representations is a trace, \cite{Taylor1991,Rouquier1996}) and the passage of local conditions to limits. Fields with Weil data are reached by quadratic steps
and base change in prime degree, and even rank by two theta lifts to rank $2n+1$ along different characters, cancelling the extra characters.
\end{proof}

\subsection{Selmer counts and local duality}\label{ss:B-greenberg-wiles}
Let $K$ be totally complex and $M$ a finite module killed by $\ell^r$, unramified outside a finite set $S$, with local conditions at $S$ containing the coboundaries. \emph{Relations} at split primes are families of
additive maps $n_i$ on $M$ with $\sum_in_i(x(\gamma_i))=0$ for all Selmer cocycles $x$, $\gamma_i$ elements at auxiliary split primes; they take the place of the dual Selmer group.
\lean{New.selmerZ1.card_mul_pow_le, New.selmerZ1.exists_splitPlaces_frob_mem_coset, New.selmerZ1.card_relations_ge, New.card_mul_card_le_of_orthogonal, New.card_mul_card_le_of_le_pairingAnnihilator, New.DiscreteModule.local_duality_card_dvd}

\begin{theorem}[Greenberg--Wiles count and local duality]\label{thm:B-greenberg-wiles}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Count.) If some element is central modulo an open normal subgroup $U$, fixes the roots of unity of $\ell$-power order and fixes no nonzero vector, the number of relations at the primes split for $U$ is bounded below by
the number of Selmer cocycles divided by the local terms.
\item (Local duality, inequality.) Let $k$ be local with valuation ring $O$, $\#(O/l)=l^d$, and $M$ killed by a power of $l$. If groups of cocycles $X\subseteq Z^1(\Hom(M,\Omega^\times))$ and $W\subseteq Z^1(M)$ are orthogonal under cup product and $\Gamma_k$ acts by
elements of $l$-power order, then $\#X\cdot\#W\le\#M^{2+d}$; for general $M$ the corresponding divisibility holds by descent from an open subgroup of index prime to $\#M$.
\end{enumerate}
\end{theorem}

\begin{proof}[Sources]
(a) is the inequality underlying the Greenberg--Wiles formula \cite{Greenberg1989,Wiles1990} (only inequalities for cocycles are proved; there is no perfect pairing and no dual Selmer group). It is proved by
counting trivialised cocycles with the equivariant $S$-unit theorem and power residue reciprocity at split primes. (b) is the inequality half of local Tate duality in degree one \cite[II \S5]{Serre1997},
\cite[I.2]{Milne2006}, proved by Kummer theory and d\'evissage; perfectness and the Euler characteristic formula are not used.
\end{proof}

A \emph{relation setting} over a number field $K$ is a finite discrete Galois module $M$, unramified outside a finite set $S$ of primes, on which complex conjugations act as the identity, with a chosen place above each prime,
local conditions at $S$ on the decomposition groups that contain the coboundaries, and an open normal subgroup $U$ that fixes $M$ and the $m$-th roots of unity. A \emph{relation off $T$} is a continuous $U$-equivariant map
$y$ from $U$ to $M^*=\Hom(M,\Q/\Z)$, with the transformation law of the restriction of a dual cocycle, unramified outside $T$, such that $\sum_py(\varphi_p)(z(\gamma_p))=0$ for every cocycle $z$ in the local conditions, zero at complex
conjugations and ramified only at $S$ and finitely many primes $p$ split for $U$ outside $T$, with Frobenius elements $\varphi_p\in U$ and tame generators $\gamma_p$. Its \emph{reduction} is its image in $M^*/\ell M^*$.
\lean{AddMonoidHom.card_eq_card_ker_mul_card_mul_card_range, AddMonoidHom.card_pow_succ_eq_card_mul_card_range_mul_card_ker, New.IsLargeLevel.SplitPlaces.card_trivialisedCocycles_eq_of_isHigmanProjective, New.IsLargeLevel.SplitPlaces.card_trivialised_of_isHigmanProjective, New.IsLargeLevel.SplitPlaces.fixes_sub_of_frobeniiDetectRoots, New.IsLargeLevel.SplitPlaces.hasFewCocycles_of_central, New.IsLargeLevel.SplitPlaces.hasFewCocycles_of_isHigmanProjective, New.IsLargeLevel.exists_act_torsion_eq_nsmul, New.IsLargeLevel.exists_linearMap_factor_of_ker_le, Representation.apply_sum_trace_eq_add}
\lean{New.RelationSetting, New.RelationSetting.Avoids, New.RelationSetting.Avoids.coprime
% ...
New.eq_one_or_isComplexConj, New.exists_kummer_root, New.kummer_eq_zero_of_mem_inertiaGroup}

\begin{theorem}[Relations modulo $\ell$]\label{thm:B-relations-mod-l}
Let $\ell\mid m$, let $M[\ell]$ have order $\ell$, let $\kappa$ be a continuous character with values in $1+4\Z_\ell$ whose kernel lies in $U\cup Uc^{-1}$ for a complex conjugation $c$, and let the local condition at $v\in S$ be the vanishing on
the decomposition group if $v\nmid\ell$, and on its part in $\ker\kappa$ if $v\mid\ell$. If $K$ has at least four infinite places, then for some finite $T\supseteq S$ the reductions of the relations off $T$ form a group of order at least
$\ell^{k+1}$, $k$ the number of primes of $S$ not above $\ell$.
\end{theorem}

\begin{proof}[Sources]
This is a weak form of the Greenberg--Wiles formula \cite{Greenberg1989,Wiles1990}, in which only four infinite places are used; the Lean development proves it by counting. \emph{Split primes.} By Chebotarev's theorem and the equivariant
$S$-unit theorem there are finitely many primes, split for $U$ and prime to the level, whose Frobenius elements detect the roots of units: every $m$-th root of a unit of the field of $U$ that they fix is fixed by $U$. Every family of
characters of $M$ that kills the families of the values $z(\gamma_i)$ of the cocycles at their tame generators comes from a relation off a suitable $T$ (\cref{thm:B-greenberg-wiles}(a), by counting trivialised cocycles and power residue
reciprocity at split primes). \emph{Many reductions.} A character of $M[\ell]^\iota$ that kills the $\ell$-torsion of the group $B$ of the families of values extends to a character of $M^\iota$ killing $B$, so it comes from a relation, whose
reduction determines it; hence $\#M[\ell]^{\#\iota}$ is at most the number of reductions times the number $t$ of cocycles killed by $\ell$. \emph{Few cocycles.} A cocycle killed by $\ell$ has values in $M[\ell]$; adding two split primes with
Frobenius elements in prescribed cosets makes the cocycles of $M[\ell]$, trivialised above the level, infinity and the inertia at the other primes, at most $\ell^{\#\iota+3}$ in number (the kernel of the action on $M[\ell]$ and
$\mu_\ell$ has index prime to $\ell$, which gives Higman's criterion); a local cocycle vanishing on $\ker\kappa$ is determined by one value, as the image of $\kappa$ is procyclic, so the local terms cost at most $\ell$ above $\ell$ and $1$
elsewhere, and four infinite places and the $k$ primes off $\ell$ each save one factor $\ell$. Hence $t\,\ell^{k+1}\le\ell^{\#\iota}$, and the two inequalities give the claim.
\end{proof}

\subsection{Crystalline cocycles and odd classes}\label{ss:B-padic}
Let $T$ be a free $\Z_p$-module of rank $d$ with an action of a group $\Gamma$ mapping with open image of index $n$ to $\Gal(\bar\Q_p/\Q_p)$, and let $B_{\max}$ be Colmez' period ring \cite{Colmez1998}. The \emph{crystalline cocycles}
$Z_f(T)$ are the maps $\Gamma\to T$ that become coboundaries over $B_{\max}$; $T$ is potentially crystalline if the periods fixed near $1$ span $B_{\max}\otimes T$.
\lean{New.Period.IsPotentiallyCrystalline.exists_hodge_basis, New.Period.isAdmissible_extensionRep, New.Period.IsPotentiallyCrystalline.exists_coboundary_eq_smul, New.Period.exists_uniform_trace_sum_eq_jump, New.Lift.InClass, New.Lift.Pairing, New.Lift.cupOrthogonal, New.Lift.dualDefect}

\begin{theorem}[Crystalline cocycles]\label{thm:B-padic}
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Rank.) For potentially crystalline $T$, $Z_f(T)$ is finitely generated of rank $d+n\cdot\#\{\text{negative Hodge--Tate jumps}\}$; with positive jumps it is torsion modulo coboundaries.
\item (Duality.) For a potentially crystalline lattice $L$ and its Tate dual $L'$ the sizes of $Z_f(L)$ and $Z_f(L')$ modulo $\ell^m$ satisfy the index relation of local duality, and the cocycles of $L/\ell^m$ orthogonal to a subgroup of
$Z_f(L')$ are bounded by a divisibility of indices.
\item (Odd classes.) For a CM field $E\subseteq\Q(\mu_N)$ and $t\ge0$ there is an integer $0<X\le2^{4(N+t+3)^{27}}h_E$ whose valuation bounds, for every $\ell$, $O$ and $n$ and every $e<t$, the length of the module of odd classes with
values in $O/\ell^n(-e)$.
\end{enumerate}
\end{theorem}
\lean{New.Period.crysCocycles.finrank_eq, New.Period.IsPotentiallyCrystalline.index_mul_index_dual, New.Period.IsPotentiallyCrystalline.relIndex_dvd_of_orthogonal, New.exists_length_shaOdd_le}

\begin{proof}[Sources]
(a) is the Bloch--Kato rank formula \cite[Prop.~3.8, Cor.~3.8.4]{BlochKato1990}, counted from the fundamental exact sequence of $B_{\max}$. (b) is local Tate duality for crystalline cocycles, as an inequality,
with the descent of \cref{thm:B-greenberg-wiles}(b). The Kummer charts and Kisin modules used in \cref{sec:crystalline} follow \cite{Kisin2006}. (c) replaces the main conjecture \cite{Wiles1990} by an
explicit bound: a bounded divisibility of twisted Stickelberger sums (Voronoi's congruence), Jacobi-type sums, Kolyvagin's derivative cocycles and reciprocity laws give an integer killing the odd part, and
boundedly many Galois elements detect a cocycle; for $e=0$ the class number serves.
\end{proof}

\begin{theorem}[Kisin modules of Kummer charts]\label{thm:B-kisin}
Let $k$ be a Kummer chart of $\Gamma$ with ring $\mathfrak S=\Lambda[\![z]\!]\subseteq A_{\inf}$ and element $E$, and let $L$ be a lattice over $O$, crystalline over $\Gamma'$, with finite jump sets at the letters. Let $h$ be the least integer with all Hodge--Tate jumps of $L$ in $[-h,h]$, $\mathcal N\subseteq\mathcal N^A$ the Kisin module and
its $A_{\inf}$-span, and $S_B\subseteq B^+$ the $p$-adic closure of $\mathfrak S[E/p]$ with $p$ inverted.
\begin{enumerate}[label=\textup{(\alph*)}]
\item (Frame.) $\tau^h$ maps $\mathcal N^A$ into $A_{\inf}\otimes L$ and $A_{\inf}\otimes L$ into $\mathcal N^A$; $\mathcal N^A$ is the $A_{\inf}$-span of $\mathcal N$, and some $\rank_{\Z_p}L$ vectors span $\mathcal N$ over $\mathfrak S$ and $\mathcal N^A$ over $A_{\inf}$ and are independent over $A_{\inf}$. Every element of
$\mathcal N^A$ with the $\varphi^aE$ inverted has a nonzero multiple in $A_{\inf}\otimes L$. If $d\in A_{\inf}$ divides $r$ whenever it divides $E^mr$ in $B^+$, then $x\in\mathcal N^A$ lies in $d\mathcal N^A$ as soon as $E^n\mu(x)\in B^+d$ for one $n$ and all crystalline forms $\mu$.
\item (Values.) For a crystalline form $\mu$ and $y\in\mathcal N$, $E^h\mu(y)$ is the image of an element of $S_B$, and $E^h\varphi$ maps $\mathcal N$ into itself. The values at the level $a$ of forms on $\mathcal N$ with the $\varphi^bE$ inverted lie in the field $\mathcal K_a$ generated over the fixed field of $\Gamma'$ by the
images of $S_B$ and of $\varphi^{-a}\mathfrak S$.
\item (Types.) If $n$ is not a jump at $i$, the forms of type $n$ at $i$ are of type $n-1$; modulo the forms of type $u-1$, those of type $u$ at $i$ are spanned over $\bar\Q_p$ by at most $\mathrm{mult}_i(u)$ of them.
\item (Relations.) An $\mathfrak S$-linear map $A_{\inf}\to\mathfrak S$ carries every relation $\sum c_iv_i=0$ among vectors on which all forms take values in $\mathcal K_0$ to the relation with the coefficients replaced by their images. Hence the coordinate $\lambda_0\colon A_{\inf}\to\mathfrak S$ that is the identity on $\mathfrak S$
induces a retraction from the $A_{\inf}$-span of $\mathcal N_{\rm loc}$ to $\mathcal N_{\rm loc}$ with $r(ax)=\lambda_0(a)x$; it commutes with maps of lattices, and if the value of a form at the level $a$ at $y$ is congruent modulo $t^nB_{\rm dR}^+$ to an element of $\mathcal K_a$, so is its value at $r(y)$.
\item (Frobenius.) An element at the letter $i$ has the standard orders of level $l$ if and only if it lies in $\varphi^l\mathcal N^A$; those of them on which all forms take values in $\mathcal K_0$ form the $\mathfrak S$-span of $\varphi^l\mathcal N$.
\item (Radius.) If $3e\le p^l$ and $eA\le p^l\delta$, then $p^{4\delta}$ times an element of $\varphi^l\mathcal N^A$ with values in $\mathcal K_0$ lies in the $\mathfrak S$-span of the elements $y$ of that kind with $g\mu(y)-\mu(y)\in t^AB_{\rm dR}^+$ for all forms $\mu$ and all $g\in\Gamma'$.
\item (Invariants.) For an open subgroup $H$ of $G_p$ and $n\in\Z$, an element of $B_{\rm dR}$ that $H$ fixes modulo $t^nB_{\rm dR}^+$ is congruent modulo $t^nB_{\rm dR}^+$ to an element of the fixed field of $H$.
\item (Existence.) For every open subgroup $G_K$ of $G_p$ there is a Kummer chart with $\Lambda$ and $\theta(z)$ fixed by $G_K$ and $ef=[K:\Q_p]$.
\end{enumerate}
\end{theorem}
\lean{New.Lift.Chart.adjoinEDivP, New.Lift.Chart.adjoinEDivPClosure, New.Lift.Chart.adjoinEDivPClosure_eq_bicommutant, New.Lift.Chart.adjoinEDivP_le_bicommutant, New.Lift.Chart.ainfToBPlus, New.Lift.Chart.ainfToBPlus_mem_bicommutant, New.Lift.Chart.bicommutant, New.Lift.Chart.dvd_of_dvd_E_pow_mul, New.Lift.Chart.eq_zero_of_map_ainfToBPlus_eq_zero, New.Lift.Chart.eq_zero_of_z_pow_dvd, New.Lift.Chart.eventually_approx_sum_extendedCoord, New.Lift.Chart.eventually_exists_pow_mul_eq_add_z_mul, New.Lift.Chart.exists_bicommutant_mul_p_eq_one, New.Lift.Chart.exists_bicommutant_mul_phi_E_eq_one, New.Lift.Chart.exists_extendToBPlus, New.Lift.Chart.exists_pow_mul_extendedCoord_eq_add, New.Lift.Chart.extendToBPlus, New.Lift.Chart.extendToBPlus_ainfToBPlus, New.Lift.Chart.extendToBPlus_mem_amaxImage, New.Lift.Chart.extendToBPlus_mul, New.Lift.Chart.extendedCoord, New.Lift.Chart.extendedCoord_mem_bicommutant, New.Lift.Chart.extendedCoord_oneIndex_aeval_mem_adjoinEDivP, New.Lift.Chart.extendedCoord_oneIndex_eq_self, New.Lift.Chart.frobEnd_mem_bicommutant, New.Lift.Chart.mem_bicommutant_iff, New.Lift.Chart.mem_bicommutant_of_mul, New.Lift.Chart.smul_extendToBPlus_mem_bicommutant, New.Lift.Chart.theta_z_dvd_p, New.Lift.Chart.theta_z_ne_zero, New.Lift.Chart.z_dvd_of_dvd_E_pow_mul, New.Lift.Chart.z_dvd_sub, New.Lift.eq_zero_of_p_pow_amaxImage, New.Lift.map_p_pow_mul, New.Lift.smul_mem_amaxImage}
\lean{New.Lift.Chart, New.Lift.Chart.E, New.Lift.Chart.FixesThetaZ, New.Lift.Chart.FixesThetaZ.fixesLambda, New.Lift.Chart.FixesThetaZ.smul_theta_z, New.Lift.Chart.IsChartOf, New.Lift.Chart.S, New.Lift.Chart.adicBasis, New.Lift.Chart.associated_E_xi, New.Lift.Chart.associated_xi, New.Lift.Chart.coe_phi_apply, New.Lift.Chart.coe_phi_pow, New.Lift.Chart.coe_seriesEquiv_apply, New.Lift.Chart.coord₀, New.Lift.Chart.coord₀_coe, New.Lift.Chart.dvd_iff_coe_dvd, New.Lift.Chart.dvd_smul_sub_of_fixesLambda, New.Lift.Chart.e, New.Lift.Chart.eventually_exists_coeff_eq_of_fixed, New.Lift.Chart.exists_adicBasis_coord_eq_self, New.Lift.Chart.exists_dvd_sub_sum_z_pow, New.Lift.Chart.exists_eq_const_add_z_mul, New.Lift.Chart.exists_frobE_dvd_sub_of_dvd, New.Lift.Chart.exists_maxIdeal_pow_le, New.Lift.Chart.exists_z_dvd_xi_sub_p_mul, New.Lift.Chart.f, New.Lift.Chart.fixesThetaZ_iff, New.Lift.Chart.frobE, New.Lift.Chart.frobEnd_mem, New.Lift.Chart.maxIdeal, New.Lift.Chart.mem_of_fixed_thetaPhiInvS, New.Lift.Chart.not_isUnit_z, New.Lift.Chart.not_p_dvd_z, New.Lift.Chart.oneIndex, New.Lift.Chart.phi_pow_z, New.Lift.Chart.seriesEquiv, New.Lift.Chart.seriesEquiv_X, New.Lift.Chart.seriesEquiv_symm_sub, New.Lift.Chart.seriesEquiv_symm_z, New.Lift.Chart.seriesMap, New.Lift.Chart.seriesMap_X, New.Lift.Chart.seriesMap_injective, New.Lift.Chart.smul_theta_of_fixesThetaZ, New.Lift.Chart.thetaPhiInvS, New.Lift.Chart.theta_E, New.Lift.Chart.unitSeries, New.Lift.Chart.varpiFlat, New.Lift.Chart.weierstrass_division, New.Lift.Chart.z, New.Lift.Chart.z_dvd_E_sub_p, New.Lift.Chart.z_dvd_frobE_sub_p, New.Lift.Chart.z_eq_teichmuller, New.Lift.Chart.z_pow_mem_span, New.Lift.Chart.φ, New.Lift.FixesLambda, New.Lift.WittFq, New.Lift.WittFq.exists_smul_algebraMap_eq, New.Lift.card_flatFq, New.Lift.eq_zero_of_forall_thetaPhiInv_eq_zero, New.Lift.exists_algHom_X_eq, New.Lift.exists_chart_of_pow_mul_eq_neg, New.Lift.flatFq, New.Lift.frobE_dvd_iff, New.Lift.mk_thetaPhiInv_eq_coeff, New.Lift.thetaPhiInv, New.Lift.thetaPhiInv_smul, New.Lift.thetaPhiInv_succ, New.Lift.wittFq_map_residue_injective}
\lean{New.Lift.KummerChart.JumpLattice.FrameProperties, New.Lift.KummerChart.JumpLattice.FrameProperties.exists_mem_bicommutant_pow_smul_eq, New.Lift.KummerChart.JumpLattice.FrameProperties.exists_span_eq_kisinModule_linearIndependent, New.Lift.KummerChart.JumpLattice.FrameProperties.frobEUnit_pow_smul_phi_smul_mem_kisinModule, New.Lift.KummerChart.JumpLattice.FrameProperties.kisinAinf_eq_span_kisinModule, New.Lift.KummerChart.JumpLattice.FrameProperties.mem_smul_kisinAinf_of_forall_crysForms, New.Lift.KummerChart.JumpLattice.FrameProperties.pow_smul_mem_span_of_mem_valueFieldPoints, New.Lift.KummerChart.JumpLattice.FrameProperties.sum_map_smul_eq_zero, New.Lift.KummerChart.JumpLattice.FrameProperties.tau_pow_smul_mem_ainfLattice, New.Lift.KummerChart.JumpLattice.FrameProperties.tau_pow_smul_mem_kisinAinf, New.Lift.KummerChart.JumpLattice.apply_sum_sub_coord₀_smul_eq_zero_of_mem_crysForms, New.Lift.KummerChart.JumpLattice.conjForm_mem_forms, New.Lift.KummerChart.JumpLattice.equivariant_iff_basisValues, New.Lift.KummerChart.JumpLattice.exists_functional_extend, New.Lift.KummerChart.JumpLattice.exists_mem_bicommutant_pow_smul_eq_of_mem_kisinModule, New.Lift.KummerChart.JumpLattice.exists_span_eq_kisinModule_linearIndependent, New.Lift.KummerChart.JumpLattice.frame_theorem, New.Lift.KummerChart.JumpLattice.free_kisinModule, New.Lift.KummerChart.JumpLattice.kisinAinf_eq_span_kisinModule, New.Lift.KummerChart.JumpLattice.kisinAinf_le_fracSpan, New.Lift.KummerChart.JumpLattice.mem_kisinAinf_iff_crysForms, New.Lift.KummerChart.JumpLattice.mem_kisinModule_iff_crysForms, New.Lift.KummerChart.JumpLattice.mem_smul_kisinAinf_of_crysForms, New.Lift.KummerChart.JumpLattice.pow_smul_gal_sub_mem_span_of_dvd, New.Lift.KummerChart.JumpLattice.saturateBy_tau_span_kisinModule, New.Lift.KummerChart.JumpLattice.smul_mem_kisinAinf, New.Lift.KummerChart.JumpLattice.tau_pow_jumpBound_smul_mem_ainfLattice_of_mem_kisinAinf, New.Lift.KummerChart.JumpLattice.tau_pow_jumpBound_smul_mem_kisinAinf_of_mem_ainfLattice, New.Lift.KummerChart.JumpLattice.valueFieldPoints_frobKisinAinf_eq_span}
\lean{New.Lift.KummerChart.algebraMap_bicommutant_mem_valueField, New.Lift.KummerChart.coord₀_one, New.Lift.KummerChart.exists_derivative_dvd_p_pow, New.Lift.KummerChart.frobEUnit, New.Lift.KummerChart.frobE_dvd_phi_pow_tau, New.Lift.KummerChart.frobE_ne_zero, New.Lift.KummerChart.galMonoid, New.Lift.KummerChart.galMonoid_smul_mem_hodgeFil, New.Lift.KummerChart.mem_hodgeFil_zero_and_mem_valueField_zero_of_fixed, New.Lift.KummerChart.mul_mem_hodgeFil_iff_of_not_frobE_dvd, New.Lift.KummerChart.not_frobE_dvd_frobE_of_ne, New.Lift.KummerChart.not_frobE_dvd_p, New.Lift.KummerChart.not_frobE_dvd_zTau, New.Lift.KummerChart.not_p_dvd_val_frobE, New.Lift.KummerChart.phiInvToBdR_frobE_zpow_mem_hodgeFil, New.Lift.KummerChart.phiInvToBdR_mem_hodgeFil_one_iff, New.Lift.KummerChart.phiInvToBdR_mem_valueField, New.Lift.KummerChart.phi_pow_smul_z, New.Lift.KummerChart.smul_phiInvToBdR, New.Lift.KummerChart.smul_phi_pow_comm, New.Lift.KummerChart.smul_sub_mem_hodgeFil_of_valueField, New.Lift.KummerChart.sum_phiInvToBdR_map_mul_mem_of_mem_valueField, New.Lift.KummerChart.toGp_def, New.Lift.KummerChart.val_frobE, New.Lift.KummerChart.valueField, New.Lift.KummerChart.valueField_eq_adjoin_union, New.Lift.KummerChart.valueField_zero_le, New.Lift.KummerChart.zTau, New.Lift.KummerChart.zTauUnit, New.Lift.KummerChart.zTau_dvd_phi_pow_smul, New.Lift.KummerChart.zTau_mul_E_dvd_smul_sub, New.Lift.phiInvToBdR, New.Lift.phiInvToBdR_eq_zero_iff, New.Lift.smul_mem_hodgeFil}
\lean{New.Lift.Chart.exists_smul_z_eq_of_transitive, New.Lift.FrobGroup, New.Lift.FrobGroup.inr, New.Lift.FrobGroup.phi_pow_smul, New.Lift.FrobGroup.snd, New.Lift.FrobGroup.φ, New.Lift.KummerChart, New.Lift.KummerChart.IsChartFor, New.Lift.KummerChart.IsChartFor.e_mul_f_eq_index, New.Lift.KummerChart.IsChartFor.exists_isFrob, New.Lift.KummerChart.IsChartFor.fixes_thetaZ, New.Lift.KummerChart.IsChartFor.isUnramified_of_inertia_le, New.Lift.KummerChart.IsUnramified, New.Lift.KummerChart.chart, New.Lift.KummerChart.chart_isChartOf, New.Lift.KummerChart.differentBound, New.Lift.KummerChart.exists_smul_z, New.Lift.KummerChart.fixes, New.Lift.KummerChart.index_coprime, New.Lift.KummerChart.isChartOf, New.Lift.KummerChart.nearOne_le, New.Lift.KummerChart.subgroup, New.Lift.KummerChart.thetaPhiInv_phi_pow, New.Lift.associated_pow_neg_of_irreducible, New.Lift.coe_wittToQpBar, New.Lift.exists_flatFq_teichmuller_eq, New.Lift.exists_kummerChart, New.Lift.exists_smul_teichmuller_eq, New.Lift.fixes_roots_iff_fixesLambda, New.Lift.isUnit_teichmuller_sub, New.Lift.phi_smul_ainf, New.Lift.phi_smul_oFlat, New.Lift.phi_smul_wittCFlat, New.Lift.smul_algebraMap_wittFq_eq_iff, New.Lift.wittToQpBar, New.Lift.wittToQpBar_injective}
\lean{New.Lift.KummerChart.Coeffs, New.Lift.KummerChart.Coeffs.O, New.Lift.KummerChart.Coeffs.commRing, New.Lift.KummerChart.Coeffs.padicIntegerRing, New.Lift.KummerChart.Coeffs.ζ, New.Lift.KummerChart.JumpLattice, New.Lift.KummerChart.JumpLattice.Ambient, New.Lift.KummerChart.JumpLattice.Functional, New.Lift.KummerChart.JumpLattice.Hom, New.Lift.KummerChart.JumpLattice.Hom.comp_wittMap_mem_forms, New.Lift.KummerChart.JumpLattice.Hom.wittMap, New.Lift.KummerChart.JumpLattice.Hom.wittMap_letterProj, New.Lift.KummerChart.JumpLattice.Hom.wittMap_mem_frobKisinAinf, New.Lift.KummerChart.JumpLattice.Hom.wittMap_mem_kisinAinf, New.Lift.KummerChart.JumpLattice.Hom.wittMap_mem_kisinModule, New.Lift.KummerChart.JumpLattice.Hom.wittMap_smul, New.Lift.KummerChart.JumpLattice.ainfLattice, New.Lift.KummerChart.JumpLattice.ainfLattice_eq_span_basis, New.Lift.KummerChart.JumpLattice.apply_eq_of_mem_fracSpan, New.Lift.KummerChart.JumpLattice.basisValues, New.Lift.KummerChart.JumpLattice.comp_letterProj_mem_forms, New.Lift.KummerChart.JumpLattice.conjForm, New.Lift.KummerChart.JumpLattice.conjForm_apply, New.Lift.KummerChart.JumpLattice.crysForms, New.Lift.KummerChart.JumpLattice.embJumps, New.Lift.KummerChart.JumpLattice.embJumps_subset, New.Lift.KummerChart.JumpLattice.exists_span_formsOfType_mod_pred, New.Lift.KummerChart.JumpLattice.finrank_wittFq, New.Lift.KummerChart.JumpLattice.form_gal_smul, New.Lift.KummerChart.JumpLattice.forms, New.Lift.KummerChart.JumpLattice.formsOfType, New.Lift.KummerChart.JumpLattice.formsOfType_subset_pred_of_notMem, New.Lift.KummerChart.JumpLattice.fracSpan, New.Lift.KummerChart.JumpLattice.frobEUnit_pow_smul, New.Lift.KummerChart.JumpLattice.frobEUnit_smul, New.Lift.KummerChart.JumpLattice.frobGroup_smul_smul, New.Lift.KummerChart.JumpLattice.frobKisinAinf, New.Lift.KummerChart.JumpLattice.frobKisinAinf_zero, New.Lift.KummerChart.JumpLattice.gal_smul_letterProj, New.Lift.KummerChart.JumpLattice.gal_smul_mem_letterPart, New.Lift.KummerChart.JumpLattice.inClass, New.Lift.KummerChart.JumpLattice.inr_smul, New.Lift.KummerChart.JumpLattice.jumpBound, New.Lift.KummerChart.JumpLattice.jumpMultiplicity, New.Lift.KummerChart.JumpLattice.jumpSet, New.Lift.KummerChart.JumpLattice.kisinAinf, New.Lift.KummerChart.JumpLattice.kisinLoc, New.Lift.KummerChart.JumpLattice.kisinLocAinf, New.Lift.KummerChart.JumpLattice.kisinModule, New.Lift.KummerChart.JumpLattice.letterOp, New.Lift.KummerChart.JumpLattice.letterOp_pow_mk, New.Lift.KummerChart.JumpLattice.letterPart, New.Lift.KummerChart.JumpLattice.letterProj, New.Lift.KummerChart.JumpLattice.letterProj_mem_letterPart, New.Lift.KummerChart.JumpLattice.letterProj_mk_mem_ainfLattice, New.Lift.KummerChart.JumpLattice.mem_letterPart_iff_letterProj, New.Lift.KummerChart.JumpLattice.mem_letterPart_iff_mulZeta, New.Lift.KummerChart.JumpLattice.mk_one_mem_ainfLattice, New.Lift.KummerChart.JumpLattice.mulZeta, New.Lift.KummerChart.JumpLattice.phi_pow_smul_letterTeich, New.Lift.KummerChart.JumpLattice.phi_pow_smul_mem_letterPart_iff, New.Lift.KummerChart.JumpLattice.semilinearAct, New.Lift.KummerChart.JumpLattice.semilinearAct_apply, New.Lift.KummerChart.JumpLattice.smul_eq_val_smul, New.Lift.KummerChart.JumpLattice.smul_letterProj, New.Lift.KummerChart.JumpLattice.smul_mem_ainfLattice, New.Lift.KummerChart.JumpLattice.smul_mem_fracSpan, New.Lift.KummerChart.JumpLattice.sum_letterProj, New.Lift.KummerChart.JumpLattice.toGalLattice, New.Lift.KummerChart.JumpLattice.valueAt, New.Lift.KummerChart.JumpLattice.valueAt_comp_wittMap, New.Lift.KummerChart.JumpLattice.valueAt_frobEUnit_zpow_smul, New.Lift.KummerChart.JumpLattice.valueFieldPoints, New.Lift.KummerChart.JumpLattice.wittMap, New.Lift.KummerChart.JumpLattice.wittMap_mem_ainfLattice, New.Lift.KummerChart.JumpLattice.zTauUnit_smul, New.Lift.KummerChart.Letter, New.Lift.KummerChart.Letter.stepBack, New.Lift.KummerChart.LetterRoot, New.Lift.KummerChart.letterFrob, New.Lift.KummerChart.letterTeich, New.Lift.KummerChart.stdOrders, New.Lift.mem_saturateBy_of_mem, New.Lift.mem_saturateBy_of_smul, New.Lift.saturateBy, New.Lift.saturateBy_induction}
\lean{New.Lift.Chart.E_ne_zero, New.Lift.Chart.E_ne_zero', New.Lift.Chart.IsChartOf.exists_isPeriodMatrixOf, New.Lift.Chart.IsChartOf.exists_mem_bicommutant_of_fixed, New.Lift.Chart.IsChartOf.exists_mulVec_extendToBPlus_eq_smul, New.Lift.Chart.IsChartOf.exists_transition_matrix, New.Lift.Chart.IsPeriodBasis, New.Lift.Chart.IsPeriodBasis.det_ne_zero, New.Lift.Chart.IsPeriodBasis.dvd_dotProduct, New.Lift.Chart.IsPeriodBasis.exists_mulVec_eq, New.Lift.Chart.IsPeriodBasis.mem_bicommutant, New.Lift.Chart.IsPeriodBasis.mul_eq, New.Lift.Chart.IsPeriodMatrix, New.Lift.Chart.IsPeriodMatrix.dvd_dotProduct_of_spanning, New.Lift.Chart.IsPeriodMatrix.exists_ainfToBPlus_eq_pow_mul, New.Lift.Chart.IsPeriodMatrix.exists_basis, New.Lift.Chart.IsPeriodMatrix.exists_dotProduct_pow_smul_sub_mul_mem_span_pow, New.Lift.Chart.IsPeriodMatrix.exists_frob, New.Lift.Chart.IsPeriodMatrix.exists_frobenius_preimage, New.Lift.Chart.IsPeriodMatrix.exists_gal, New.Lift.Chart.IsPeriodMatrix.exists_mulVec_mulVec_eq_smul, New.Lift.Chart.IsPeriodMatrix.exists_mul_eq_smul_one, New.Lift.Chart.IsPeriodMatrix.exists_pow_mul_mem_amaxImage, New.Lift.Chart.IsPeriodMatrix.exists_spanning_matrix, New.Lift.Chart.IsPeriodMatrix.extendToBPlus_stable, New.Lift.Chart.IsPeriodMatrix.mulVec_injective, New.Lift.Chart.IsPeriodMatrixOf, New.Lift.Chart.IsPeriodMatrixOf.E_mul_tau_mul, New.Lift.Chart.IsPeriodMatrixOf.hasInvariantColumns, New.Lift.Chart.IsPeriodMatrixOf.isPeriodMatrix, New.Lift.Chart.IsPeriodMatrixOf.map_eq_smul, New.Lift.Chart.associated_E_mul_tau_mu, New.Lift.Chart.associated_smul_E, New.Lift.Chart.associated_teichmuller_pow_p_pow_sub_one, New.Lift.Chart.associated_teichmuller_pow_sub_one, New.Lift.Chart.exists_map_eq_pow_smul, New.Lift.Chart.exists_map_eq_pow_smul_of_hasInvariantColumns, New.Lift.Chart.exists_mulVec_eq_smul_of_frobEnd, New.Lift.Chart.exists_p_pow_mul_mem_amaxImage, New.Lift.Chart.exists_tau_mul_E_eq_mul_epsTilt_pow_sub_one, New.Lift.Chart.frobEnd_extendToBPlus_eq_extendToBPlus_frobEnd_of_comm, New.Lift.Chart.rank_le_card_of_sum_smul_eq_zero_iff, New.Lift.Chart.tau_pow_dvd_of_frobEnd_tau_pow_dvd, New.Lift.isUnit_geom_sum, New.Lift.lifting_the_exponent, New.Lift.tau_ne_zero, New.Period.HasInvariantColumns, New.Period.HasInvariantColumns.exists_hodge_frame, New.Period.HasInvariantColumns.frobTwist, New.Period.HasInvariantColumns.jump_ne_zero, New.Period.IsCrystalline.exists_hasInvariantColumns, New.Period.frobTwist, New.Period.matrixAction, New.Period.mem_hodgeFil_of_mul_eq_hodgeMatrix}
\lean{New.Lift.Chart.IsPeriodMatrix.exists_eq_mul_smul_of_forall_smul_eq, New.Lift.Chart.IsPeriodMatrix.exists_frame, New.Lift.Chart.IsPeriodMatrix.exists_mul_smul_eq_of_fixesThetaZ, New.Lift.Chart.constantCoeff_det_ne_zero, New.Lift.Chart.constantCoeff_eq_zero_of_p_dvd_mulVec, New.Lift.Chart.exists_det_ne_zero, New.Lift.Chart.exists_det_ne_zero_and_mulVec_eq_coord, New.Lift.Chart.exists_mul_eq_of_mul_eq_smul, New.Lift.Chart.exists_mul_map_eq_frobenius_smul, New.Lift.Chart.map_dvd_of_forall_mul_eq_smul_map, New.Lift.Chart.map_mulVec_comp_eq_zero_of_eq_mul_smul, New.Lift.Chart.mul_smul_mul_smul_eq_smul_map_of_mul_eq, New.Lift.Chart.not_dvd_det_of_frobenius, New.exists_mulVec_eq_zero_and_forall_comp_eq, RingHom.map_det_eq_zero_of_map_mulVec_eq_zero}
\lean{New.Lift.Chart.IsRadiusFactorization, New.Lift.Chart.IsRadiusFactorization.map_frobEnd_eq, New.Lift.Chart.IsRadiusFactorization.pow_smul_mem_span, New.Lift.Chart.IsRadiusFactorization.smul_C_eq, New.Lift.Chart.exists_E_pow_mul_eq_tau_pow_mul_iff, New.Lift.Chart.exists_ainfToBPlus_eq_p_pow_mul_sub_z_mul, New.Lift.Chart.exists_ev_eq_frobEnd_pow, New.Lift.Chart.exists_p_pow_mul_ev_eq_add_z_pow_mul, New.Lift.Chart.exists_z_pow_eq, New.Lift.Chart.extendedCoord_oneIndex_ev, New.Lift.Chart.frobEnd_pow_ainfToBPlus, New.Lift.Chart.frobEnd_pow_ainfToBPlus_z, New.Lift.Chart.mem_S_of_E_pow_mul_mem_bicommutant, New.Lift.Chart.mem_natCongruentSet, New.Lift.Chart.natCongruentSet, New.Lift.Chart.pow_smul_mem_span_of_unit, New.Lift.Chart.radius_lemma, New.Lift.Chart.tau_dvd_of_dvd_E_pow_mul, New.Lift.Chart.tau_mul_z_dvd_smul_sub, New.Lift.Chart.tau_mul_z_pow_dvd_of_dvd_E_pow_mul, New.Lift.Chart.tau_pow_dvd_of_dvd_E_pow_mul, New.Lift.Chart.tau_pow_mul_z_pow_dvd_of_dvd_E_pow_mul}
\lean{New.Period.BdR.exists_sub_mem_of_smul_sub_mem, New.Period.algebraMap_mem_hodgeFil_iff_xi_pow_dvd, New.Period.algebraMap_mem_hodgeFil_one_iff, New.Period.algebraMap_mem_hodgeFil_zero, New.Period.coe_mem_hodgeFil_iff, New.Period.eq_zero_of_smul_eq_cyclotomicGp_zpow_smul, New.Period.exists_norm_normalizedTrace_le, New.Period.forall_smul_eq_iff_mem_localFieldOf, New.Period.hodgeFil, New.Period.hodgeFil_anti, New.Period.le_of_echelon, New.Period.le_of_hodgeTate_stable, New.Period.mem_hodgeFil, New.Period.mul_mem_hodgeFil, New.Period.prime_tPeriod, New.Period.smul_tUnit_zpow, New.Period.tUnit, New.Period.tate_eq_zero_of_cyclotomicGp_twist}

\begin{proof}[Sources]
The theorem is a substitute, in the form needed in \cref{sec:crystalline}, for part of Kisin's theorem on the module of a crystalline lattice \cite{Kisin2006}, \cite[\S4]{BhattMorrowScholze2018}; the finite height inclusion $E^n\mathcal N\subseteq\mathfrak S\varphi\mathcal N$ and the equivalence of categories are neither stated nor used. A chart
is a $\Lambda$-algebra map $\Lambda[\![X]\!]\to A_{\inf}$ sending $X$ to a non-unit Teichm\"uller lift $z$ and some $X^eV+p$, $V$ a unit, to a generator of $\ker\theta$; Weierstrass division by $\varphi^nE$ and Ax's theorem \cite{Ax1970} show that elements of the tilt fixed by the Galois elements fixing $\mathfrak S$ are approximated from
$\mathfrak S$, which gives (h) and the coordinates of $A_{\inf}$ over $\mathfrak S$. If the jumps lie in $[-a,b]$, an invariant basis gives a period matrix $P$, invertible over $B_{\max}$ \cite{Colmez1998} with $\rho(g)\,gP=P$, a unit $v$ with $E\tau v=\mu$, and a matrix $U$ over $B^+$ with image $(E\tau)^aP$ of height $a+b$. The Lean development
constructs a \emph{frame} of $U$: $Q,Q'$ over $A_{\inf}$, $Z$ over $S_B$ and $B$ over $\mathfrak S$ with $QQ'=\tau^h$, $UZ=E^hQ$ and $\varphi Q=vQB$. Everything rests on $p\nmid\det Q$, which follows from a separating set of rows and Artin's minimal support argument over a valuation ring, applied to the reduction of $Q$ modulo $p$ over the tilt; the
columns of $\tau^{-h}Q$ then span $\mathcal N$, which gives (a), (b), (d) and (e), and a radius lemma for the Frobenius matrix gives (f). (c) is the analogue for one chart of the bounds on Hodge--Tate weights of Wach modules \cite{Wach1996}, \cite[\S III]{Berger2004}, in the form of upper bounds by the multiplicity of each jump. (g) is Tate's
computation of the Galois cohomology of $\C_p(n)$ \cite{TatePDiv1967}, by d\'evissage along $t^mB_{\rm dR}^+/t^{m+1}B_{\rm dR}^+\cong\C_p(m)$.
\end{proof}

\begin{theorem}[Detecting points and odd classes]\label{thm:B-detecting}
Let $E\subseteq\Q(\mu_N)$ be a number field, $\ell$ a prime and $g_0$ a generator of $\Gal(\Omega/E)$ modulo the kernel of the $\ell$-adic cyclotomic character.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a finite set $s$ of elements of trivial cyclotomic character, with $\#s\le y^{20}$ whenever $N\le y$ and $\ell\le y^2$, such that for every coefficient ring $O$ and all $n$, $e$, a locally constant cocycle in $(O/\ell^n)(-e)$
unramified off $\ell$ that vanishes at $g_0$ and on $s$ is zero.
\item Let $E$ be CM and $e\ge1$. There is an integer $0<X\le2^{(N+e+3)^6}$ such that $4X^2$ kills the odd classes of exponent $e$ attached to each character of conductor dividing $N$, and, for $\ell>N+e+3$, $v_\ell(X)+1$
elements detect such a class.
\end{enumerate}
\end{theorem}
\lean{New.IsFrob.sub_nsmul_mem_principalUnits, New.OddPart.IsKolyvaginSystem, New.OddPart.IsKolyvaginSystem.apply_eq_zero, New.OddPart.IsKolyvaginSystem.exists_mem_inertiaGroup_eq, New.OddPart.IsKolyvaginSystem.mem_vanishingCocycles, New.OddPart.commutatorLog, New.OddPart.cyclotomicPowDirichlet_smul, New.OddPart.cyclotomicPowDirichlet_smul_derivativeSum, New.OddPart.derivativeSum, New.OddPart.derivativeSum_congr
% ...
}

\begin{proof}[Sources]
For large $\ell$ a bound of this kind follows from the main conjecture of Mazur and Wiles \cite{Wiles1990}; the Lean development proves only an explicit upper bound at finite level, after Greither's method. (a) It is a cocycle analogue, with a crude bound, of the class field theory bound for the number of generators of the Galois group of the maximal pro-$\ell$
extension unramified outside $\ell$. Put $M=N\ell^2$ and $K=\Q(\mu_M)\supseteq E$. The points are representatives of the cosets of $\Gal(\Omega/K)$ in $\Gal(\Omega/E)$ and points detecting the homomorphisms on $\Gal(\Omega/K)$ unramified off
$\ell$ (generators of a ray class group of $K$, of number at most a power of $M$). If $Mz=0$, then $\Gal(\Omega/K)$ acts as the identity on the values of $z$, so $z$ is a homomorphism there and the second set detects it; that $Mz=0$ follows by
induction on the power of $\ell$ killing $z$, as $\ell\mid M$. Writing each point as an element of the kernel of the cyclotomic character times a limit of powers of $g_0$ and keeping the first factor gives $s$, the cocycle being
also required to vanish at $g_0$. (b)
Voronoi's congruence gives a bounded divisibility of twisted Stickelberger sums by $X$; Jacobi-type sums give units with prescribed valuations at a place above a split prime; Kolyvagin's derivative construction turns them into
cocycles with prescribed values on inertia and Frobenius; and the reciprocity law, read on each component, shows that $4X^2$ kills the component, an analogue of Stickelberger's theorem, and that for large $\ell$ the stated number of
elements detects a cocycle. For $e=0$ the class number serves (\cref{thm:B-padic}(c)).
\end{proof}

\needspace{12\baselineskip}
\section{The Lean development}\label{app:lean}
Every numbered statement of the paper that belongs to the argument carries an anchor: the list of declarations of the Lean development that state and prove it. The anchors are checked against the rebuilt
environment (\cref{app:verification}): every anchored name is a declaration of the Lean development, and the anchored declarations, together with the declarations of the same module folders that they use, cover the
cone of the main theorem. The table below gives, for each section, the page where it begins, the number of its numbered statements and the number of distinct anchored declarations, and beneath it the module
folders in which these declarations lie, in the order of first use, grouped by the root of the module name. The full table, statement by statement, with every declaration and its module, is the file \texttt{supplement/lean-anchors.md} of the source repository;
it is generated from the same anchors.

\RPleansummary

\section{Constants and exponents}\label{app:constants}
The argument fixes a number of explicit constants and exponents: the moduli of the reduction, the sizes of the data, the exponents of the three main theorems, and the losses of Laplace's method and of the
congruences. The table lists each of them as it is printed in the text, with the file of the Lean development that fixes it. Each entry occurs, as printed, in the text of the paper and, as a Lean expression,
in the named file. Constants that the argument only bounds, such as the constant $C_0$ of \cref{rem:constant-bound}, and the comparison of sizes of
\cref{rem:magnitudes}, are not listed; their role is described where they occur.

\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.4\textwidth} >{\raggedright\arraybackslash}p{.56\textwidth}@{}}\toprule
Constant or exponent & Lean file\\\midrule\endhead
$18480\mid q_0$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}FieldsAndPlaces.lean}\\
$d\equiv q_0/2-1\pmod{q_0}$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}OneSidedBound.lean}\\
$d_0=9240N-1$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}OneSidedBound.lean}\\
$q_0=18480N$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}OneSidedBound.lean}\\
$d>64$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}FieldsAndPlaces.lean}\\
non-split primes $p\ge13$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}FieldsAndPlaces.lean}\\
$l_0=3^{\lfloor\log_3s\rfloor+4}$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}FieldsAndPlaces.lean}\\
$27s<l_0\le81s$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}FieldsAndPlaces.lean}\\
$q_2=(q_0d)^{s+6}$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}FieldsAndPlaces.lean}\\
$(\log b)^{100}\le x$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$x^{10^6}\le x_1$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$x_1^{10^6}\le b$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$(\log x_1)^6\le\log b$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$\log\log b\ge10^{12}C_0$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$m\in[\sqrt x,2\sqrt x]$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$r\in[x^5,3x^5]$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$2^s=m^{22}$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$s\le32\log x$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$t=5r$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$\Delta=2r^8$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$p_0,p_1\in[b^{10},b^{11}]$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
factor $b^{-15/2}$ in $N_-$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$\log N\le\log N_-+\sqrt{\log b}$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
$m\log b\le\log N\le30m\log b$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}LevelAndTwists.lean}\\
Chebyshev bound $6z$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Zeros/\allowbreak{}PrimeNumberTheorem.lean}\\
count error $13t$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Zeros/\allowbreak{}PrimeNumberTheorem.lean}\\
slow variation $26/y$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}OneSidedBound.lean}\\
zero-free region $l^{-25}$ & {\footnotesize\ttfamily\hyphenchar\font=-1 Lib/\allowbreak{}Analytic/\allowbreak{}PrimeNumberTheorem/\allowbreak{}ZeroFreeRegion.lean}\\
bound $l^{26}$ for $G_q$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Zeros/\allowbreak{}PrimeNumberTheorem.lean}\\
one-sided constant $64\varphi(q_0)+3$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}OneSidedBound.lean}\\
Theorem A: error $fa\log^4b$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}ShortAndEnough.lean}\\
Theorem B: count $5\dimT\log(1+2b^2)$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}ShortAndEnough.lean}\\
Theorem B: share $1-4/b^2$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}ShortAndEnough.lean}\\
Theorem C: $3fa\log^4b$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Determinant/\allowbreak{}Twist/\allowbreak{}LongForms.lean}\\
main inequality $fa\log^5b$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}MainInequality.lean}\\
index $10\log(1+2b^2)$ per dimension & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}MainInequality.lean}\\
weights within $x^{42}$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}LevelAndTwists.lean}\\
gap $500(\#n)^3+h$ & {\footnotesize\ttfamily\hyphenchar\font=-1 Lib/\allowbreak{}DiscreteSeries/\allowbreak{}FlenstedJensen/\allowbreak{}Defs.lean}\\
Laplace gap $10^{30}(N^2\log\beta)^3$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Appendix/\allowbreak{}DiscreteSeries/\allowbreak{}Periods.lean}\\
Laplace loss $\beta^{20N}$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Appendix/\allowbreak{}DiscreteSeries/\allowbreak{}Periods.lean}\\
small ball $(200\beta^5)^{-1}$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Appendix/\allowbreak{}DiscreteSeries/\allowbreak{}Periods.lean}\\
one minor $10^5\delta$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Appendix/\allowbreak{}DiscreteSeries/\allowbreak{}OneMinor.lean}\\
twist error $(4f+3)\mathrm r\,v_\ell(n_{\rm ch})+2^{-\ell}$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Congruences/\allowbreak{}GaloisRepresentations/\allowbreak{}SelmerHypotheses.lean}\\
local defect $\mathrm{loc}_\ell=4f\,\mathrm{defect}_\ell$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Congruences/\allowbreak{}FirstOrder/\allowbreak{}TraceRelations.lean}\\
defect $10^6\frac mk(b\,v_\ell(M)+\dots)$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Congruences/\allowbreak{}LocalLoss/\allowbreak{}Basic.lean}\\
crystalline loss window $(b-30h^3,b+30h^3]$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Congruences/\allowbreak{}LocalLoss/\allowbreak{}Basic.lean}\\
clearing bound $\beta_\ell=\mathrm{loc}_\ell+(1+2\mathrm t)e'_\ell+e_\ell+v_\ell(N)$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Congruences/\allowbreak{}FirstOrder/\allowbreak{}TraceRelations.lean}\\
odd class bound $2^{4(N_E+\mathrm t+3)^{27}}h_E$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Congruences/\allowbreak{}FirstOrder/\allowbreak{}TraceRelations.lean}\\
budget $fa\log^3b/(mk)$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Reduction/\allowbreak{}Data/\allowbreak{}AdmissibleData.lean}\\
local loss sum $4\cdot10^6e^{180}f(m/k)b\log b$ & {\footnotesize\ttfamily\hyphenchar\font=-1 New/\allowbreak{}Congruences/\allowbreak{}FitTwistsExist.lean}\\
\bottomrule\end{longtable}

\section{Record of the formal verification}\label{app:verification}
This appendix records how the Lean development on which the paper rests was rebuilt and checked for the present text. The development is the readable edition \texttt{grh} of the archive
\cite{GRHLean2026}, distributed under the Apache License~2.0; the argument it formalises is due to Alp\"oge and Claude \cite{Alpoge2026}. Nothing in it was changed.

\subsection{Versions and hashes}\label{ss:E-versions}
\begin{center}\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.62\textwidth}@{}}
\toprule
item & value\\
\midrule
Lean & 4.35.0, commit \texttt{eb6cafb7290e8bd5f2937\allowbreak 522d8d804f58f02bafc}\\
Lake & 5.0.0 (Lean 4.35.0)\\
Mathlib & commit \texttt{56a005855ea17e0b0958\allowbreak f73ec801ae140b0a1679}\\
Lean sources & 803 files under \texttt{src}\\
\texttt{src/Statements.lean} & SHA-256 \texttt{79ef7ca7\dots f33b47bf}\\
\texttt{src/Main.lean} & SHA-256 \texttt{40da180a\dots 1a67a17c6d}\\
all of \texttt{src} & SHA-256 of the sorted list of the SHA-256 sums, \texttt{5ef6bb24\dots c334d2eea}\\
\bottomrule
\end{tabular}
\end{center}
The full hashes are in the files \texttt{ledger/\allowbreak statements.sha256} and \texttt{ledger/\allowbreak sources.sha256} of the source repository; the first two agree with the files of the rebuilt archive.

\subsection{Statements}\label{ss:E-statements}
The Lean statements of the five theorems behind \cref{thm:main-grh,thm:main-rh} are in the file \texttt{src/\allowbreak Statements.lean}. It imports only Mathlib and states them in terms of Mathlib's \texttt{riemannZeta} and \texttt{DirichletCharacter.\allowbreak LFunction}. The file
\texttt{Challenge.lean} repeats the five statements with \texttt{sorry} in place of the proofs and imports only \texttt{Statements}; it is the input of a comparison tool that checks that the theorems proved in
\texttt{Main} have exactly these statements and use only the permitted axioms \texttt{propext}, \texttt{Quot.sound} and \texttt{Classical.choice}.

\subsection{Build and axioms}\label{ss:E-build}
On 26 November 2026 the archive was built from these sources with \texttt{lake exe cache get} (the Mathlib cache of the pinned commit) and \texttt{lake build}, with five concurrent Lean processes. The build
completed all $9852$ jobs without error in two hours and thirty-seven minutes. The command \texttt{lake env lean scripts/PrintAxioms.lean} then printed, for each of the five theorems,
\begin{center}\small
\texttt{depends on axioms: [propext, Classical.choice, Quot.sound]}.
\end{center}
In particular none of the five depends on \texttt{sorryAx} or on an axiom introduced by the archive.

\subsection{Kernel replay}\label{ss:E-replay}
The kernel of Lean checks every declaration when it is added; a replay checks the stored environment again, independently of the elaborator and of the build. The command
\begin{center}\small
\texttt{lake env leanchecker --fresh Main}
\end{center}
replays every constant of the environment of \texttt{Main}, including Lean's core library, Mathlib and all modules of the archive, into a fresh environment through the kernel.
It was run on the rebuilt archive on 26 and 27 November 2026, as a single process; it finished after fifty-three minutes with exit status $0$ and reported no error, so every constant of the
environment, among them the five theorems and everything they depend on, was accepted by the kernel a second time.

\subsection{The anchors of the paper}\label{ss:E-anchors}
From the built environment every declaration of the modules of the archive was exported with its module, its type and the declarations it uses. Every name in an anchor
(\cref{app:lean}) is a declaration of this export. The \emph{cone} of the five theorems, the declarations on which they depend, has $49822$ members, of which $9621$ lie in the modules under \texttt{New}; the anchors of the paper,
together with the declarations of the same module folders that they use, cover $98.7$ per cent of these. The remaining declarations are auxiliary lemmas of the module folders, used only inside proofs.

\bookmarksetup{startatroot}
\section*{Declarations}

\emph{Attribution.} The proof expounded here is due to Levent Alp\"oge, working with Claude
\cite{Alpoge2026}. The Lean development \texttt{grh-lean} \cite{GRHLean2026}, on which the exposition
is based, was produced at Anthropic in collaboration with Claude; it is Copyright 2026 Anthropic, PBC,
and is distributed under the Apache License~2.0. Names of its declarations and short extracts of its
statements are quoted under that licence. This paper claims no part of the proof.

\emph{This paper.} A research paper of the GAI-MUA programme of \mbox{WiseMotif.ai}, it contributes
the exposition: the reading of the formal proof; the selection and organisation of the argument,
with the chain of the proof set out in \cref{ss:overview-chain}; the proofs written in mathematical
language; the correspondence with the Lean declarations; and the independent rebuild of the
development recorded in \cref{app:verification}.

\emph{Use of AI.} \mbox{WiseMotif.ai} is an AI-native company, and its research and development are carried
out with AI assistance throughout. The author designed the overall framework of the paper; AI tools
assisted with the drafting and with the collation of the literature. The author has reviewed the
entire text and is responsible for the whole of it.

\emph{Status.} The formal proof has been checked by the Lean kernel, again in the rebuild recorded in
\cref{app:verification}, and, according to the authors of \texttt{grh-lean}, by independent proof
checkers. This exposition has not been refereed; where it and the Lean development differ, the
development is authoritative.

\emph{Licence and data.} This paper is distributed under the Creative Commons Attribution~4.0
International licence; the quoted Lean material remains under the Apache License~2.0. The \LaTeX{}
source of the paper, the table of Lean anchors and the record of the rebuild are deposited with the
paper at Zenodo, \href{https://doi.org/\RPdoi}{doi:\RPdoi}, and at
\url{https://github.com/AlienMuse/the-rhythm-of-primes}.


\end{document}